\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath}
\usepackage{amssymb}
\providecommand{\fint}{\mathop{\rlap{\,-\,}\int}}
\usepackage{mathrsfs}
\usepackage{stmaryrd}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{authblk}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage[export]{adjustbox}
\usepackage{float}
\usepackage{longtable}
\usepackage{calc}
\usepackage{newunicodechar}
\usepackage{listings}
\usepackage{xurl}
\usepackage[numbers]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black]{hyperref}

\let\origtextunderscore\_
\renewcommand{\_}{\origtextunderscore\allowbreak}

\usepackage{fancyhdr}
\fancypagestyle{plain}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\shortstack{\textcopyright\ 2026 Lars Warren Ericson: own text only, CC~BY~4.0.\\ Quoted passages: openai/math, Apache License~2.0.}}%
  \fancyfoot[R]{\thepage}%
}

\usepackage[breakable,skins]{tcolorbox}
\definecolor{LeanGreen}{RGB}{20,120,80}
\newtcolorbox{sourcequote}[1]{%
  breakable,
  enhanced,
  colback=LeanGreen!5,
  colframe=LeanGreen!55!black,
  boxrule=0.45pt,
  arc=1.5pt,
  left=8pt, right=8pt, top=2pt, bottom=5pt,
  before skip=0.2\baselineskip,
  after skip=0.65\baselineskip,
  fontupper=\small,
  before upper={\setlength{\parindent}{1em}\setlength{\parskip}{0.35em}},
  title={#1},
  fonttitle=\sffamily\bfseries\scriptsize,
  colbacktitle=LeanGreen!14,
  coltitle=LeanGreen!80!black,
  toptitle=1.6pt,
  bottomtitle=1.6pt,
}

\definecolor{keywordcolor}{rgb}{0.7, 0.1, 0.1}
\definecolor{tacticcolor}{rgb}{0.0, 0.1, 0.6}
\definecolor{commentcolor}{rgb}{0.4, 0.4, 0.4}
\definecolor{symbolcolor}{rgb}{0.0, 0.1, 0.6}
\definecolor{sortcolor}{rgb}{0.1, 0.5, 0.1}
\definecolor{attributecolor}{rgb}{0.7, 0.1, 0.1}

\lstdefinelanguage{lean} {
mathescape=false,
texcl=false,
morekeywords=[1]{
import, prelude, protected, private, noncomputable, definition, meta, renaming,
hiding, parameter, parameters, begin, constant, constants,
lemma, variable, variables, theory,
print, theorem, example,
open, as, export, override, axiom, axioms, inductive, with,
structure, record, universe, universes,
alias, help, precedence, reserve, declare_trace, add_key_equivalence,
match, infix, infixl, infixr, notation, postfix, prefix, instance,
eval, reduce, check, end, this,
using, using_well_founded, namespace, section,
attribute, local, set_option, extends, include, omit, class,
raw, replacing,
calc, have, show, suffices, by, in, at, let, forall, Pi, fun,
exists, if, dif, then, else, assume, obtain, from, register_simp_ext, unless, break, continue,
mutual, do, def, run_cmd, const,
partial, mut, where, macro, syntax, deriving,
return, try, catch, for, macro_rules, declare_syntax_cat, abbrev},
morekeywords=[2]{Sort, Type, Prop},
morekeywords=[3]{
assumption,
apply, intro, intros, allGoals,
generalize, clear, revert, done, exact,
refine, repeat, cases, rewrite, rw,
simp, simp_all, contradiction,
constructor, injection,
induction,
},
literate=
{α}{{\ensuremath{\mathrm{\alpha}}}}1
{β}{{\ensuremath{\mathrm{\beta}}}}1
{γ}{{\ensuremath{\mathrm{\gamma}}}}1
{δ}{{\ensuremath{\mathrm{\delta}}}}1
{ε}{{\ensuremath{\mathrm{\varepsilon}}}}1
{ζ}{{\ensuremath{\mathrm{\zeta}}}}1
{η}{{\ensuremath{\mathrm{\eta}}}}1
{θ}{{\ensuremath{\mathrm{\theta}}}}1
{ι}{{\ensuremath{\mathrm{\iota}}}}1
{κ}{{\ensuremath{\mathrm{\kappa}}}}1
{μ}{{\ensuremath{\mathrm{\mu}}}}1
{ν}{{\ensuremath{\mathrm{\nu}}}}1
{ξ}{{\ensuremath{\mathrm{\xi}}}}1
{π}{{\ensuremath{\mathrm{\mathnormal{\pi}}}}}1
{ρ}{{\ensuremath{\mathrm{\rho}}}}1
{σ}{{\ensuremath{\mathrm{\sigma}}}}1
{τ}{{\ensuremath{\mathrm{\tau}}}}1
{φ}{{\ensuremath{\mathrm{\varphi}}}}1
{χ}{{\ensuremath{\mathrm{\chi}}}}1
{ψ}{{\ensuremath{\mathrm{\psi}}}}1
{ω}{{\ensuremath{\mathrm{\omega}}}}1
{Γ}{{\ensuremath{\mathrm{\Gamma}}}}1
{Δ}{{\ensuremath{\mathrm{\Delta}}}}1
{Θ}{{\ensuremath{\mathrm{\Theta}}}}1
{Λ}{{\ensuremath{\mathrm{\Lambda}}}}1
{Σ}{{\ensuremath{\mathrm{\Sigma}}}}1
{Φ}{{\ensuremath{\mathrm{\Phi}}}}1
{Ξ}{{\ensuremath{\mathrm{\Xi}}}}1
{Ψ}{{\ensuremath{\mathrm{\Psi}}}}1
{Ω}{{\ensuremath{\mathrm{\Omega}}}}1
{ℵ}{{\ensuremath{\aleph}}}1
{≤}{{\ensuremath{\leq}}}1
{≥}{{\ensuremath{\geq}}}1
{≠}{{\ensuremath{\neq}}}1
{≈}{{\ensuremath{\approx}}}1
{≡}{{\ensuremath{\equiv}}}1
{≃}{{\ensuremath{\simeq}}}1
{≤}{{\ensuremath{\leq}}}1
{≥}{{\ensuremath{\geq}}}1
{∂}{{\ensuremath{\partial}}}1
{∆}{{\ensuremath{\triangle}}}1 
{∫}{{\ensuremath{\int}}}1
{∑}{{\ensuremath{\mathrm{\Sigma}}}}1
{Π}{{\ensuremath{\mathrm{\Pi}}}}1
{⊥}{{\ensuremath{\perp}}}1
{∞}{{\ensuremath{\infty}}}1
{∂}{{\ensuremath{\partial}}}1
{∓}{{\ensuremath{\mp}}}1
{±}{{\ensuremath{\pm}}}1
{×}{{\ensuremath{\times}}}1
{⊕}{{\ensuremath{\oplus}}}1
{⊗}{{\ensuremath{\otimes}}}1
{⊞}{{\ensuremath{\boxplus}}}1
{∇}{{\ensuremath{\nabla}}}1
{√}{{\ensuremath{\sqrt}}}1
{⬝}{{\ensuremath{\cdot}}}1
{•}{{\ensuremath{\cdot}}}1
{∘}{{\ensuremath{\circ}}}1
{⁻}{{\ensuremath{^{-}}}}1
{▸}{{\ensuremath{\blacktriangleright}}}1
{∧}{{\ensuremath{\wedge}}}1
{∨}{{\ensuremath{\vee}}}1
{¬}{{\ensuremath{\neg}}}1
{⊢}{{\ensuremath{\vdash}}}1
{⟨}{{\ensuremath{\langle}}}1
{⟩}{{\ensuremath{\rangle}}}1
{↦}{{\ensuremath{\mapsto}}}1
{←}{{\ensuremath{\leftarrow}}}1
{<-}{{\ensuremath{\leftarrow}}}1
{→}{{\ensuremath{\rightarrow}}}1
{↔}{{\ensuremath{\leftrightarrow}}}1
{⇒}{{\ensuremath{\Rightarrow}}}1
{⟹}{{\ensuremath{\Longrightarrow}}}1
{⇐}{{\ensuremath{\Leftarrow}}}1
{⟸}{{\ensuremath{\Longleftarrow}}}1
{∩}{{\ensuremath{\cap}}}1
{∪}{{\ensuremath{\cup}}}1
{⊂}{{\ensuremath{\subseteq}}}1
{⊆}{{\ensuremath{\subseteq}}}1
{⊄}{{\ensuremath{\nsubseteq}}}1
{⊈}{{\ensuremath{\nsubseteq}}}1
{⊃}{{\ensuremath{\supseteq}}}1
{⊇}{{\ensuremath{\supseteq}}}1
{⊅}{{\ensuremath{\nsupseteq}}}1
{⊉}{{\ensuremath{\nsupseteq}}}1
{∈}{{\ensuremath{\in}}}1
{∉}{{\ensuremath{\notin}}}1
{∋}{{\ensuremath{\ni}}}1
{∌}{{\ensuremath{\notni}}}1
{∅}{{\ensuremath{\emptyset}}}1
{∖}{{\ensuremath{\setminus}}}1
{†}{{\ensuremath{\dag}}}1
{ℕ}{{\ensuremath{\mathbb{N}}}}1
{ℤ}{{\ensuremath{\mathbb{Z}}}}1
{ℝ}{{\ensuremath{\mathbb{R}}}}1
{ℚ}{{\ensuremath{\mathbb{Q}}}}1
{ℂ}{{\ensuremath{\mathbb{C}}}}1
{⌞}{{\ensuremath{\llcorner}}}1
{⌟}{{\ensuremath{\lrcorner}}}1
{⦃}{{\ensuremath{\{\!|}}}1
{⦄}{{\ensuremath{|\!\}}}}1
{‖}{{\ensuremath{\|}}}1
{₁}{{\ensuremath{_1}}}1
{₂}{{\ensuremath{_2}}}1
{₃}{{\ensuremath{_3}}}1
{₄}{{\ensuremath{_4}}}1
{₅}{{\ensuremath{_5}}}1
{₆}{{\ensuremath{_6}}}1
{₇}{{\ensuremath{_7}}}1
{₈}{{\ensuremath{_8}}}1
{₉}{{\ensuremath{_9}}}1
{₀}{{\ensuremath{_0}}}1
{ᵢ}{{\ensuremath{_i}}}1
{ⱼ}{{\ensuremath{_j}}}1
{ₐ}{{\ensuremath{_a}}}1
{¹}{{\ensuremath{^1}}}1
{ₙ}{{\ensuremath{_n}}}1
{ₘ}{{\ensuremath{_m}}}1
{ₚ}{{\ensuremath{_p}}}1
{↑}{{\ensuremath{\uparrow}}}1
{↓}{{\ensuremath{\downarrow}}}1
{...}{{\ensuremath{\ldots}}}1
{·}{{\ensuremath{\cdot}}}1
{▸}{{\ensuremath{\triangleright}}}1
{Σ}{{\color{symbolcolor}\ensuremath{\Sigma}}}1
{Π}{{\color{symbolcolor}\ensuremath{\Pi}}}1
{∀}{{\color{symbolcolor}\ensuremath{\forall}}}1
{∃}{{\color{symbolcolor}\ensuremath{\exists}}}1
{λ}{{\color{symbolcolor}\ensuremath{\mathrm{\lambda}}}}1
{\$}{{\color{symbolcolor}\$}}1
{:=}{{\color{symbolcolor}:=}}1
{=}{{\color{symbolcolor}=}}1
{<|>}{{\color{symbolcolor}<|>}}1
{<\$>}{{\color{symbolcolor}<\$>}}1
{+}{{\color{symbolcolor}+}}1
{*}{{\color{symbolcolor}*}}1,
morecomment=[s][\color{commentcolor}]{/-}{-/},
morecomment=[l][\itshape \color{commentcolor}]{--},
showstringspaces=false,
keepspaces=true,
morestring=[b]",
morestring=[d],
tabsize=3,
extendedchars=false,
sensitive=true,
breaklines=true,
breakatwhitespace=true,
basicstyle=\ttfamily\small,
captionpos=b,
columns=[l]fullflexible,
identifierstyle={\ttfamily\color{black}},
keywordstyle=[1]{\ttfamily\color{keywordcolor}},
keywordstyle=[2]{\ttfamily\color{sortcolor}},
keywordstyle=[3]{\ttfamily\color{tacticcolor}},
keywordstyle=[4]{\ttfamily\color{attributecolor}},
stringstyle=\ttfamily,
commentstyle={\ttfamily\footnotesize },
}

\lstdefinestyle{leanbox}{
  language=lean,
  basicstyle=\footnotesize\ttfamily,
  columns=fullflexible,
  keepspaces=true,
  breaklines=true,
  breakatwhitespace=false,
  showstringspaces=false,
  upquote=true,
  extendedchars=true,
  inputencoding=utf8,
  morekeywords=[1]{opaque, elab, elab_rules, module, public, section},
  morekeywords=[3]{
    rfl, ext, obtain, use, change, convert, congr, ring, linarith, norm_num,
    decide, native_decide, aesop, omega, gcongr, funext, congrArg, exact_mod_cast,
    push_neg, by_cases, by_contra, left, right, rcases, rintro,
    simp_rw, dsimp, unfold, fold, delta, rename_i,
    simpa, positivity, filter_upwards, fun_prop, field_simp, push_cast, norm_cast,
    nlinarith, ring_nf, bound, rwa, linear_combination, split_ifs, subst, trivial,
    choose, all_goals, any_goals, measurability, continuity, abel, lift,
    infer_instance, classical, specialize, exacts, haveI, nth_rw, nth_rewrite,
    interval_cases, exfalso, contrapose
  },
  literate=
    {ℵ}{{\ensuremath{\aleph}}}1
    {µ}{{\ensuremath{\mu}}}1
    {ϵ}{{\ensuremath{\epsilon}}}1
    {⋖}{{\ensuremath{\lessdot}}}1
    {↾}{{\ensuremath{\upharpoonright}}}1
    {𝒜}{{\ensuremath{\mathcal{A}}}}1
    {≫}{{\ensuremath{\gg}}}1
    {ᴸ}{{\textsuperscript{L}}}1
    {𝒱}{{\ensuremath{\mathcal{V}}}}1
    {∆}{{\ensuremath{\Delta}}}1
    {ₒ}{{\textsubscript{o}}}1
    {ₛ}{{\textsubscript{s}}}1
    {⌢}{{\ensuremath{\frown}}}1
    {ᵒ}{{\textsuperscript{o}}}1
    {⊊}{{\ensuremath{\subsetneq}}}1
    {⟦}{{\ensuremath{\llbracket}}}1
    {⟧}{{\ensuremath{\rrbracket}}}1
    {𝒰}{{\ensuremath{\mathcal{U}}}}1
    {★}{{\ensuremath{\star}}}1
    {𝒞}{{\ensuremath{\mathcal{C}}}}1
    {≍}{{\ensuremath{\asymp}}}1
    {ℶ}{{\ensuremath{\beth}}}1
    {˙}{{\ensuremath{^{\cdot}}}}1
    {ᴮ}{{\textsuperscript{B}}}1
    {ő}{{\H{o}}}1
    {ś}{{\'{s}}}1
    {／}{{/}}1
    {⇔}{{\ensuremath{\Leftrightarrow}}}1
    {Π}{{\ensuremath{\Pi}}}1
    {§}{{\S}}1
    {¬}{{\ensuremath{\neg}}}1
    {·}{{\ensuremath{\cdot}}}1
    {×}{{\ensuremath{\times}}}1
    {Γ}{{\ensuremath{\Gamma}}}1
    {Δ}{{\ensuremath{\Delta}}}1
    {Η}{{\ensuremath{H}}}1
    {Θ}{{\ensuremath{\Theta}}}1
    {Κ}{{\ensuremath{K}}}1
    {Σ}{{\color{symbolcolor}\ensuremath{\Sigma}}}1
    {α}{{\ensuremath{\alpha}}}1
    {β}{{\ensuremath{\beta}}}1
    {λ}{{\color{symbolcolor}\ensuremath{\lambda}}}1
    {σ}{{\ensuremath{\sigma}}}1
    {τ}{{\ensuremath{\tau}}}1
    {φ}{{\ensuremath{\varphi}}}1
    {χ}{{\ensuremath{\chi}}}1
    {ψ}{{\ensuremath{\psi}}}1
    {ᵢ}{{\textsubscript{i}}}1
    {ⱼ}{{\textsubscript{j}}}1
    {—}{{\textemdash}}1
    {–}{{\textendash}}1
    {…}{{\ldots}}1
    {′}{{\ensuremath{^{\prime}}}}1
    {⁺}{{\textsuperscript{+}}}1
    {⁻}{{\textsuperscript{\ensuremath{-}}}}1
    {ⁱ}{{\textsuperscript{i}}}1
    {¹}{{\textsuperscript{1}}}1
    {₀}{{\textsubscript{0}}}1
    {₁}{{\textsubscript{1}}}1
    {₂}{{\textsubscript{2}}}1
    {₃}{{\textsubscript{3}}}1
    {₊}{{\textsubscript{+}}}1
    {ₙ}{{\textsubscript{n}}}1
    {ₚ}{{\textsubscript{p}}}1
    {ₖ}{{\textsubscript{k}}}1
    {ₘ}{{\textsubscript{m}}}1
    {ₜ}{{\textsubscript{t}}}1
    {ι}{{\ensuremath{\iota}}}1
    {ω}{{\ensuremath{\omega}}}1
    {ḡ}{{\={g}}}1
    {ē}{{\={e}}}1
    {ń}{{\'{n}}}1
    {ˢ}{{\textsuperscript{s}}}1
    {⦃}{{\textbraceleft\textbraceleft}}2
    {⦄}{{\textbraceright\textbraceright}}2
    {𝒵}{{\ensuremath{\mathcal{Z}}}}1
    {𝓕}{{\ensuremath{\mathcal{F}}}}1
    {ℕ}{{\ensuremath{\mathbb{N}}}}1
    {←}{{\ensuremath{\leftarrow}}}1
    {↑}{{\ensuremath{\uparrow}}}1
    {→}{{\color{symbolcolor}\ensuremath{\rightarrow}}}1
    {↓}{{\ensuremath{\downarrow}}}1
    {↔}{{\ensuremath{\leftrightarrow}}}1
    {↥}{{\ensuremath{\Uparrow}}}1
    {↦}{{\color{symbolcolor}\ensuremath{\mapsto}}}1
    {↪}{{\ensuremath{\hookrightarrow}}}1
    {↟}{{\ensuremath{\Uparrow}}}1
    {⇄}{{\ensuremath{\rightleftarrows}}}1
    {⇑}{{\ensuremath{\Uparrow}}}1
    {⇒}{{\color{symbolcolor}\ensuremath{\Rightarrow}}}1
    {⨆}{{\ensuremath{\bigcup}}}1
    {𝕆}{{\ensuremath{\mathbb{O}}}}1
    {∀}{{\color{symbolcolor}\ensuremath{\forall}}}1
    {∃}{{\color{symbolcolor}\ensuremath{\exists}}}1
    {∅}{{\ensuremath{\emptyset}}}1
    {∈}{{\ensuremath{\in}}}1
    {∉}{{\ensuremath{\notin}}}1
    {∘}{{\ensuremath{\circ}}}1
    {∋}{{\ensuremath{\ni}}}1
    {∩}{{\ensuremath{\cap}}}1
    {∏}{{\ensuremath{\prod}}}1
    {∞}{{\ensuremath{\infty}}}1
    {⋂}{{\ensuremath{\bigcap}}}1
    {⋃}{{\ensuremath{\bigcup}}}1
    {∧}{{\ensuremath{\wedge}}}1
    {∨}{{\ensuremath{\vee}}}1
    {∪}{{\ensuremath{\cup}}}1
    {∼}{{\ensuremath{\sim}}}1
    {≠}{{\color{symbolcolor}\ensuremath{\neq}}}1
    {≤}{{\ensuremath{\leq}}}1
    {≥}{{\ensuremath{\geq}}}1
    {≪}{{\ensuremath{\ll}}}1
    {≃}{{\ensuremath{\simeq}}}1
    {≅}{{\ensuremath{\cong}}}1
    {⊆}{{\ensuremath{\subseteq}}}1
    {⊑}{{\ensuremath{\sqsubseteq}}}1
    {⊔}{{\ensuremath{\sqcup}}}1
    {⊓}{{\ensuremath{\sqcap}}}1
    {⊢}{{\ensuremath{\vdash}}}1
    {⊣}{{\ensuremath{\dashv}}}1
    {⊤}{{\ensuremath{\top}}}1
    {⊥}{{\ensuremath{\bot}}}1
    {⊨}{{\ensuremath{\vDash}}}1
    {⊬}{{\ensuremath{\nvdash}}}1
    {⊭}{{\ensuremath{\nvDash}}}1
    {⋀}{{\ensuremath{\bigwedge}}}1
    {⋁}{{\ensuremath{\bigvee}}}1
    {─}{{\ensuremath{-}}}1
    {│}{{\ensuremath{|}}}1
    {└}{{+}}1
    {├}{{+}}1
    {□}{{\ensuremath{\square}}}1
    {▸}{{\ensuremath{\blacktriangleright}}}1
    {◇}{{\ensuremath{\lozenge}}}1
    {⟨}{{\ensuremath{\langle}}}1
    {⟩}{{\ensuremath{\rangle}}}1
    {⟶}{{\color{symbolcolor}\ensuremath{\longrightarrow}}}2
    {⟷}{{\ensuremath{\longleftrightarrow}}}2
    {⟹}{{\color{symbolcolor}\ensuremath{\Longrightarrow}}}2
    {}{{\ensuremath{\tilde{t}}}}1
    {}{{\ensuremath{\tilde{\varphi}}}}1
    {}{{\ensuremath{\bar{x}}}}1
    {}{{\ensuremath{\bar{b}}}}1
    {}{{\ensuremath{\bar{a}}}}1
    {}{{\ensuremath{\widehat{\mathfrak{M}}}}}1
    {}{{\ensuremath{\hat{f}}}}1
    {}{{\ensuremath{\bar{B}}}}1
    {}{{\ensuremath{\tilde{f}}}}1
    {}{{\ensuremath{\hat{\varphi}}}}1
    {}{{\ensuremath{\tilde{h}}}}1
    {}{{\ensuremath{\hat{\psi}}}}1
    {}{{\ensuremath{\tilde{F}}}}1
    {}{{\ensuremath{\tilde{\nabla}}}}1
    {}{{\ensuremath{\hat{v}}}}1
    {}{{\ensuremath{\tilde{g}}}}1
    {}{{\ensuremath{\hat{p}}}}1
    {}{{\ensuremath{\tilde{G}}}}1
    {∸}{{\ensuremath{\dot{-}}}}1
    {⨁}{{\ensuremath{\oplus}}}1
    {⊙}{{\ensuremath{\odot}}}1
    {⊖}{{\ensuremath{\ominus}}}1
    {⊛}{{\ensuremath{\circledast}}}1
    {𝓛}{{\ensuremath{\mathcal{L}}}}1
    {ℳ}{{\ensuremath{\mathcal{M}}}}1
    {ℛ}{{\ensuremath{\mathcal{R}}}}1
    {ℱ}{{\ensuremath{\mathcal{F}}}}1
    {𝒢}{{\ensuremath{\mathcal{G}}}}1
    {𝒟}{{\ensuremath{\mathcal{D}}}}1
    {𝔐}{{\ensuremath{\mathfrak{M}}}}1
    {𝔻}{{\ensuremath{\mathbb{D}}}}1
    {Ł}{{\L}}1
    {ï}{{\"{\i}}}1
    {°}{{\ensuremath{^{\circ}}}}1
    {⋯}{{\ensuremath{\cdots}}}1
    {⌜}{{\ensuremath{\ulcorner}}}1
    {⌝}{{\ensuremath{\urcorner}}}1
    {⌊}{{\ensuremath{\lfloor}}}1
    {⌋}{{\ensuremath{\rfloor}}}1
    {ﬁ}{{fi}}2
    {ℝ}{{\ensuremath{\mathbb{R}}}}1
    {ℂ}{{\ensuremath{\mathbb{C}}}}1
    {ℤ}{{\ensuremath{\mathbb{Z}}}}1
    {ℚ}{{\ensuremath{\mathbb{Q}}}}1
    {𝕜}{{\ensuremath{\Bbbk}}}1
    {𝓝}{{\ensuremath{\mathcal{N}}}}1
    {ℜ}{{\ensuremath{\Re}}}1
    {ℑ}{{\ensuremath{\Im}}}1
    {ℓ}{{\ensuremath{\ell}}}1
    {∫}{{\ensuremath{\int}}}1
    {∬}{{\ensuremath{\iint}}}1
    {∂}{{\ensuremath{\partial}}}1
    {√}{{\ensuremath{\surd}}}1
    {∑}{{\ensuremath{\sum}}}1
    {−}{{\ensuremath{-}}}1
    {±}{{\ensuremath{\pm}}}1
    {≡}{{\ensuremath{\equiv}}}1
    {≈}{{\ensuremath{\approx}}}1
    {⊗}{{\ensuremath{\otimes}}}1
    {⌈}{{\ensuremath{\lceil}}}1
    {⌉}{{\ensuremath{\rceil}}}1
    {‖}{{\ensuremath{\Vert}}}1
    {•}{{\ensuremath{\bullet}}}1
    {‹}{{\ensuremath{\langle}}}1
    {›}{{\ensuremath{\rangle}}}1
    {’}{{\textquoteright}}1
    {ν}{{\ensuremath{\nu}}}1
    {Ω}{{\ensuremath{\Omega}}}1
    {π}{{\ensuremath{\pi}}}1
    {θ}{{\ensuremath{\theta}}}1
    {μ}{{\ensuremath{\mu}}}1
    {δ}{{\ensuremath{\delta}}}1
    {ε}{{\ensuremath{\varepsilon}}}1
    {κ}{{\ensuremath{\kappa}}}1
    {Φ}{{\ensuremath{\Phi}}}1
    {ρ}{{\ensuremath{\rho}}}1
    {Ψ}{{\ensuremath{\Psi}}}1
    {γ}{{\ensuremath{\gamma}}}1
    {ϕ}{{\ensuremath{\phi}}}1
    {ζ}{{\ensuremath{\zeta}}}1
    {υ}{{\ensuremath{\upsilon}}}1
    {η}{{\ensuremath{\eta}}}1
    {ξ}{{\ensuremath{\xi}}}1
    {Ι}{{\ensuremath{\mathrm{I}}}}1
    {²}{{\textsuperscript{2}}}1
    {³}{{\textsuperscript{3}}}1
    {⁴}{{\textsuperscript{4}}}1
    {ⁿ}{{\textsuperscript{n}}}1
    {½}{{\ensuremath{\tfrac{1}{2}}}}1
    {ᵐ}{{\textsuperscript{m}}}1
    {ᶠ}{{\textsuperscript{f}}}1
    {ᵗ}{{\textsuperscript{t}}}1
    {ᵏ}{{\textsuperscript{k}}}1
    {ᵈ}{{\textsuperscript{d}}}1
    {ᵖ}{{\textsuperscript{p}}}1
    {ᵀ}{{\textsuperscript{T}}}1
    {ᶻ}{{\textsuperscript{z}}}1
    {ᵇ}{{\textsuperscript{b}}}1
    {ᶜ}{{\textsuperscript{c}}}1
    {ₓ}{{\textsubscript{x}}}1
    {ₐ}{{\textsubscript{a}}}1
    {ᵧ}{{\textsubscript{\ensuremath{\gamma}}}}1
    {ₗ}{{\textsubscript{l}}}1
    {ô}{{\^{o}}}1
    {é}{{\'{e}}}1
    {ö}{{\"{o}}}1
    {⨅}{{\ensuremath{\bigsqcap}}}1
    {≻}{{\ensuremath{\succ}}}1
    {≼}{{\ensuremath{\preccurlyeq}}}1
    {“}{{\textquotedblleft}}1
    {”}{{\textquotedblright}}1
    {∣}{{\ensuremath{\mid}}}1
    {⊕}{{\ensuremath{\oplus}}}1
    {⊇}{{\ensuremath{\supseteq}}}1
    {⊂}{{\ensuremath{\subset}}}1
    {⊃}{{\ensuremath{\supset}}}1
    {⟺}{{\ensuremath{\Longleftrightarrow}}}2
    {⟸}{{\ensuremath{\Longleftarrow}}}2
    {◁}{{\ensuremath{\triangleleft}}}1
    {✓}{{\ensuremath{\checkmark}}}1
    {æ}{{\ae}}1
    {ₑ}{{\textsubscript{e}}}1
    {⟪}{{\ensuremath{\langle\!\langle}}}2
    {⟫}{{\ensuremath{\rangle\!\rangle}}}2
    {⋆}{{\ensuremath{\star}}}1
    {∇}{{\ensuremath{\nabla}}}1
    {ℙ}{{\ensuremath{\mathbb{P}}}}1
    {⨍}{{\ensuremath{\fint}}}1
    {⁰}{{\textsuperscript{0}}}1
    {𝓔}{{\ensuremath{\mathcal{E}}}}1
    {𝔼}{{\ensuremath{\mathbb{E}}}}1
    {Ξ}{{\ensuremath{\Xi}}}1
    {Λ}{{\ensuremath{\Lambda}}}1
    {ĝ}{{\^{g}}}1
    {≲}{{\ensuremath{\lesssim}}}1
    {⇀}{{\ensuremath{\rightharpoonup}}}1
    {𝓗}{{\ensuremath{\mathcal{H}}}}1
    {𝓦}{{\ensuremath{\mathcal{W}}}}1
    {ó}{{\'{o}}}1
    {ŵ}{{\^{w}}}1
    {𝓢}{{\ensuremath{\mathcal{S}}}}1
    {ĥ}{{\^{h}}}1
    {∙}{{\ensuremath{\bullet}}}1
    {ᗮ}{{\ensuremath{\perp}}}1
    {û}{{\^{u}}}1
    {𝓑}{{\ensuremath{\mathcal{B}}}}1
    {𝔅}{{\ensuremath{\mathfrak{B}}}}1
    {⇐}{{\ensuremath{\Leftarrow}}}1
    {𝓜}{{\ensuremath{\mathcal{M}}}}1
    {ł}{{\l}}1
    {₄}{{\textsubscript{4}}}1
    {ŷ}{{\^{y}}}1
    {∖}{{\ensuremath{\setminus}}}1
    {∓}{{\ensuremath{\mp}}}1
    {:=}{{\color{symbolcolor}:=}}2
    {=}{{\color{symbolcolor}=}}1
}
\newunicodechar{α}{\ensuremath{\alpha}}
\newunicodechar{β}{\ensuremath{\beta}}
\newunicodechar{σ}{\ensuremath{\sigma}}
\newunicodechar{φ}{\ensuremath{\varphi}}
\newunicodechar{μ}{\ensuremath{\mu}}
\newunicodechar{χ}{\ensuremath{\chi}}
\newunicodechar{ψ}{\ensuremath{\psi}}
\newunicodechar{Γ}{\ensuremath{\Gamma}}
\newunicodechar{Δ}{\ensuremath{\Delta}}
\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{ℝ}{\ensuremath{\mathbb{R}}}
\newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{¬}{\ensuremath{\neg}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\newunicodechar{□}{\ensuremath{\square}}
\newunicodechar{◇}{\ensuremath{\lozenge}}
\newunicodechar{∼}{\ensuremath{\sim}}
\newunicodechar{∸}{\ensuremath{\dot{-}}}
\newunicodechar{→}{\ensuremath{\rightarrow}}
\newunicodechar{←}{\ensuremath{\leftarrow}}
\newunicodechar{↔}{\ensuremath{\leftrightarrow}}
\newunicodechar{↦}{\ensuremath{\mapsto}}
\newunicodechar{⇒}{\ensuremath{\Rightarrow}}
\newunicodechar{⟶}{\ensuremath{\longrightarrow}}
\newunicodechar{⟷}{\ensuremath{\longleftrightarrow}}
\newunicodechar{⟹}{\ensuremath{\Longrightarrow}}
\newunicodechar{⟺}{\ensuremath{\Longleftrightarrow}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{⊢}{\ensuremath{\vdash}}
\newunicodechar{⊨}{\ensuremath{\vDash}}
\newunicodechar{≠}{\ensuremath{\neq}}
\newunicodechar{≈}{\ensuremath{\approx}}
\newunicodechar{≅}{\ensuremath{\cong}}
\newunicodechar{≪}{\ensuremath{\ll}}
\newunicodechar{⊆}{\ensuremath{\subseteq}}
\newunicodechar{⊇}{\ensuremath{\supseteq}}
\newunicodechar{⊋}{\ensuremath{\supsetneq}}
\newunicodechar{⊑}{\ensuremath{\sqsubseteq}}
\newunicodechar{⊔}{\ensuremath{\sqcup}}
\newunicodechar{⊓}{\ensuremath{\sqcap}}
\newunicodechar{⊤}{\ensuremath{\top}}
\newunicodechar{⊥}{\ensuremath{\bot}}
\newunicodechar{⊣}{\ensuremath{\dashv}}
\newunicodechar{↪}{\ensuremath{\hookrightarrow}}
\newunicodechar{↟}{\ensuremath{\Uparrow}}
\newunicodechar{⇄}{\ensuremath{\rightleftarrows}}
\newunicodechar{⇑}{\ensuremath{\Uparrow}}
\newunicodechar{⨆}{\ensuremath{\bigcup}}
\newunicodechar{𝕆}{\ensuremath{\mathbb{O}}}
\newunicodechar{∪}{\ensuremath{\cup}}
\newunicodechar{⊕}{\ensuremath{\oplus}}
\newunicodechar{×}{\ensuremath{\times}}
\newunicodechar{⟨}{\ensuremath{\langle}}
\newunicodechar{⟩}{\ensuremath{\rangle}}
\newunicodechar{₀}{\textsubscript{0}}
\newunicodechar{₁}{\textsubscript{1}}
\newunicodechar{ₙ}{\textsubscript{n}}
\newunicodechar{⁺}{\textsuperscript{+}}
\newunicodechar{′}{\ensuremath{^{\prime}}}
\newunicodechar{¹}{\textsuperscript{1}}
\newunicodechar{ⁱ}{\textsuperscript{i}}
\newunicodechar{⁻}{\textsuperscript{-}}
\newunicodechar{ⁿ}{\textsuperscript{n}}
\newunicodechar{₂}{\textsubscript{2}}
\newunicodechar{₃}{\textsubscript{3}}
\newunicodechar{ₖ}{\textsubscript{k}}
\newunicodechar{ₘ}{\textsubscript{m}}
\newunicodechar{ₚ}{\textsubscript{p}}
\newunicodechar{ₜ}{\textsubscript{t}}
\newunicodechar{ᵢ}{\textsubscript{i}}
\newunicodechar{ⱼ}{\textsubscript{j}}
\newunicodechar{₊}{\textsubscript{+}}
\newunicodechar{Η}{\ensuremath{\mathrm{H}}}
\newunicodechar{Θ}{\ensuremath{\Theta}}
\newunicodechar{Κ}{\ensuremath{\mathrm{K}}}
\newunicodechar{Σ}{\ensuremath{\Sigma}}
\newunicodechar{ι}{\ensuremath{\iota}}
\newunicodechar{λ}{\ensuremath{\lambda}}
\newunicodechar{τ}{\ensuremath{\tau}}
\newunicodechar{ω}{\ensuremath{\omega}}
\newunicodechar{≤}{\ensuremath{\leq}}
\newunicodechar{≥}{\ensuremath{\geq}}
\newunicodechar{≃}{\ensuremath{\simeq}}
\newunicodechar{∉}{\ensuremath{\notin}}
\newunicodechar{∋}{\ensuremath{\ni}}
\newunicodechar{∅}{\ensuremath{\emptyset}}
\newunicodechar{∘}{\ensuremath{\circ}}
\newunicodechar{∞}{\ensuremath{\infty}}
\newunicodechar{∨}{\ensuremath{\vee}}
\newunicodechar{∩}{\ensuremath{\cap}}
\newunicodechar{∏}{\ensuremath{\prod}}
\newunicodechar{⋀}{\ensuremath{\bigwedge}}
\newunicodechar{⋁}{\ensuremath{\bigvee}}
\newunicodechar{⋂}{\ensuremath{\bigcap}}
\newunicodechar{⊬}{\ensuremath{\nvdash}}
\newunicodechar{⊭}{\ensuremath{\nvDash}}
\newunicodechar{↑}{\ensuremath{\uparrow}}
\newunicodechar{↓}{\ensuremath{\downarrow}}
\newunicodechar{↥}{\ensuremath{\Uparrow}}
\newunicodechar{⟸}{\ensuremath{\Longleftarrow}}
\newunicodechar{⨅}{\ensuremath{\bigcap}}
\newunicodechar{◁}{\ensuremath{\triangleleft}}
\newunicodechar{▸}{\ensuremath{\blacktriangleright}}
\newunicodechar{𝓕}{\ensuremath{\mathcal{F}}}
\newunicodechar{─}{\-}
\newunicodechar{└}{\textasciigrave{}|}
\newunicodechar{├}{\textbar{}}
\newunicodechar{ē}{\={e}}
\newunicodechar{ń}{\'{n}}
\newunicodechar{ḡ}{\={g}}
\newunicodechar{·}{\textperiodcentered{}}
\newunicodechar{—}{\textemdash{}}
\newunicodechar{–}{\textendash{}}
\newunicodechar{…}{\ldots}
\newunicodechar{§}{\S}
\newunicodechar{│}{\ensuremath{\mid}}
\newunicodechar{✓}{\ensuremath{\checkmark}}
\newunicodechar{æ}{\ae}
\newunicodechar{ö}{\"o}
\newunicodechar{ˢ}{\textsuperscript{s}}
\newunicodechar{Φ}{\ensuremath{\Phi}}
\newunicodechar{Ψ}{\ensuremath{\Psi}}
\newunicodechar{Ω}{\ensuremath{\Omega}}
\newunicodechar{γ}{\ensuremath{\gamma}}
\newunicodechar{δ}{\ensuremath{\delta}}
\newunicodechar{ε}{\ensuremath{\varepsilon}}
\newunicodechar{ζ}{\ensuremath{\zeta}}
\newunicodechar{θ}{\ensuremath{\theta}}
\newunicodechar{κ}{\ensuremath{\kappa}}
\newunicodechar{ν}{\ensuremath{\nu}}
\newunicodechar{ξ}{\ensuremath{\xi}}
\newunicodechar{π}{\ensuremath{\pi}}
\newunicodechar{ϕ}{\ensuremath{\phi}}
\newunicodechar{ᵀ}{\ensuremath{^{T}}}
\newunicodechar{ᵇ}{\ensuremath{^{b}}}
\newunicodechar{ᵈ}{\ensuremath{^{d}}}
\newunicodechar{ᵏ}{\ensuremath{^{k}}}
\newunicodechar{ᵖ}{\ensuremath{^{p}}}
\newunicodechar{ᵗ}{\ensuremath{^{t}}}
\newunicodechar{ᵧ}{\ensuremath{_{\gamma}}}
\newunicodechar{ᶻ}{\ensuremath{^{z}}}
\newunicodechar{ₐ}{\ensuremath{_{a}}}
\newunicodechar{ₓ}{\ensuremath{_{x}}}
\newunicodechar{ℂ}{\ensuremath{\mathbb{C}}}
\newunicodechar{ℑ}{\ensuremath{\Im}}
\newunicodechar{ℜ}{\ensuremath{\Re}}
\newunicodechar{∂}{\ensuremath{\partial}}
\newunicodechar{∑}{\ensuremath{\sum}}
\newunicodechar{−}{\ensuremath{-}}
\newunicodechar{∓}{\ensuremath{\mp}}
\newunicodechar{√}{\ensuremath{\surd}}
\newunicodechar{∫}{\ensuremath{\int}}
\newunicodechar{∬}{\ensuremath{\iint}}
\newunicodechar{⊗}{\ensuremath{\otimes}}
\newunicodechar{𝒜}{\ensuremath{\mathcal{A}}}
\newunicodechar{𝒯}{\ensuremath{\mathcal{T}}}
\newunicodechar{𝒱}{\ensuremath{\mathcal{V}}}

\usepackage{tikz}
\definecolor{linkblue}{RGB}{25,65,105}
\usetikzlibrary{arrows.meta,positioning,fit,calc,shapes.geometric,decorations.pathreplacing}
\providecommand{\K}{K}
\providecommand{\Q}{\mathbb Q}
\providecommand{\Z}{\mathbb Z}

\providecommand{\LS}{\operatorname{LS}}

\providecommand{\tp}{\operatorname{tp}}
\providecommand{\cl}{\operatorname{cl}}
\providecommand{\cf}{\operatorname{cf}}
\providecommand{\ci}{\operatorname{ci}}

\providecommand{\id}{\operatorname{id}}
\providecommand{\Aut}{\operatorname{Aut}}

\providecommand{\ran}{\operatorname{ran}}
\providecommand{\rk}{\operatorname{rk}}
\providecommand{\otp}{\operatorname{otp}}

\providecommand{\Lim}{\operatorname{Lim}}
\providecommand{\Ord}{\operatorname{Ord}}
\usepackage{mathtools}
\graphicspath{{./}}
\hypersetup{pdftitle={Lean formalization of OpenAI English proof of AEC eventual categoricity},pdfauthor={Lars Warren Ericson}}
\title{\textbf{Lean formalization of OpenAI English proof of AEC eventual categoricity}}
\author[1]{\textbf{Lars Warren Ericson}}
\affil[1]{Catskills Research Company}
\affil[1]{\url{https://github.com/catskillsresearch/aec}}
\affil[1]{\texttt{lars.ericson@catskillsresearch.com}}
\date{\today}

\newunicodechar{±}{\ensuremath{\pm}}
\newunicodechar{²}{\textsuperscript{2}}
\newunicodechar{µ}{\ensuremath{\mu}}
\newunicodechar{Ł}{\L}
\newunicodechar{ő}{\H{o}}
\newunicodechar{ś}{\'{s}}
\newunicodechar{˙}{\ensuremath{^{\cdot}}}
\newunicodechar{̄}{?}
\newunicodechar{̸}{?}
\newunicodechar{Λ}{\ensuremath{\mathrm{\Lambda}}}
\newunicodechar{Μ}{?}
\newunicodechar{Ν}{?}
\newunicodechar{Π}{\ensuremath{\mathrm{\Pi}}}
\newunicodechar{Ρ}{?}
\newunicodechar{η}{\ensuremath{\mathrm{\eta}}}
\newunicodechar{ρ}{\ensuremath{\mathrm{\rho}}}
\newunicodechar{ϵ}{\ensuremath{\epsilon}}
\newunicodechar{ᴮ}{\textsuperscript{B}}
\newunicodechar{ᴸ}{\textsuperscript{L}}
\newunicodechar{ᵒ}{\textsuperscript{o}}
\newunicodechar{ᶜ}{\textsuperscript{c}}
\newunicodechar{‖}{\ensuremath{\|}}
\newunicodechar{’}{\textquoteright}
\newunicodechar{“}{\textquotedblleft}
\newunicodechar{”}{\textquotedblright}
\newunicodechar{ₗ}{\textsubscript{l}}
\newunicodechar{ₛ}{\textsubscript{s}}
\newunicodechar{ℓ}{\ensuremath{\ell}}
\newunicodechar{ℚ}{\ensuremath{\mathbb{Q}}}
\newunicodechar{ℵ}{\ensuremath{\aleph}}
\newunicodechar{ℶ}{\ensuremath{\beth}}
\newunicodechar{↾}{\ensuremath{\upharpoonright}}
\newunicodechar{∆}{\ensuremath{\Delta}}
\newunicodechar{∖}{\ensuremath{\setminus}}
\newunicodechar{≍}{\ensuremath{\asymp}}
\newunicodechar{≡}{\ensuremath{\equiv}}
\newunicodechar{≫}{\ensuremath{\gg}}
\newunicodechar{⊂}{\ensuremath{\subseteq}}
\newunicodechar{⊊}{\ensuremath{\subsetneq}}
\newunicodechar{⋃}{\ensuremath{\bigcup}}
\newunicodechar{⋖}{\ensuremath{\lessdot}}
\newunicodechar{⋯}{\ensuremath{\cdots}}
\newunicodechar{⌢}{\ensuremath{\frown}}
\newunicodechar{★}{\ensuremath{\star}}
\newunicodechar{⟦}{\ensuremath{\llbracket}}
\newunicodechar{⟧}{\ensuremath{\rrbracket}}
\newunicodechar{／}{/}
\newunicodechar{𝒞}{\ensuremath{\mathcal{C}}}

\begin{document}
\maketitle

\begin{center}
  \small
  \textbf{ORCID:} 0000-0001-8299-9361 \\
  \textbf{Palomar Registration:} \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-19-000069&version=1}{PALOMAR-2026-12-19-000069 (version 1)}
\end{center}

\begin{center}\begin{minipage}{0.92\textwidth}\small
\textbf{Copyright and licence.} The passages quoted in the green boxes, and the preprint abstract quoted below, come from the \href{https://github.com/openai/math/tree/1581d4cbdd69a0faf34b2089614fe2a814316a6a/preprints/Eventual-Categoricity-for-Abstract-Elementary-Classes-September-24-2026}{\LaTeX{} source of the preprint} in the \texttt{openai/math} repository at commit \texttt{1581d4cbdd69a0faf34b2089614fe2a814316a6a}, and remain under the \href{https://www.apache.org/licenses/LICENSE-2.0}{Apache License, Version~2.0} (\url{https://www.apache.org/licenses/LICENSE-2.0}; the \href{https://github.com/openai/math/blob/1581d4cbdd69a0faf34b2089614fe2a814316a6a/LICENSE}{licence file at that commit}). That repository has no NOTICE file and no copyright notice beyond the licence. The passages are verbatim, except that the text is divided into pieces and cross-references are resolved to their printed numbers. The copyright line \textquotedblleft\textcopyright\ 2026 Lars Warren Ericson\textquotedblright{} and the CC~BY~4.0 licence of this record apply only to the author's own text (introduction, mathematical-English expositions of the Lean modules, notes, headings) and the blueprint diagrams, not to the quoted passages.
\end{minipage}\end{center}

\begin{abstract}
This is a Lean~4 formalization, carried out with AI assistance, of the English text of the OpenAI preprint \emph{Eventual categoricity for abstract elementary classes} (September 24, 2026) \cite{OpenAI2026Eventual}, whose abstract reads:

\begin{quote}\emph{We prove Shelah's eventual categoricity conjecture for abstract elementary classes in ZFC. For each infinite bound on the L\"owenheim--Skolem number there is a uniform threshold such that categoricity in any one cardinal at or above that threshold implies categoricity in every cardinal at or above the same threshold.}\end{quote}

The formalization is complete. The uniform eventual categoricity theorem (Theorem~1.2), its qualitative form (Theorem~1.3) and the numbered definitions, lemmas, propositions, claims and theorems on which their proofs rest are stated and proved in Lean~4 on top of Mathlib (Theorem~9.3 in the restricted form that the later results use, and the results of Section~13, which the Lean proofs do not use, in narrower forms; see the introduction), with no \texttt{sorry} and no axiom beyond \texttt{Classical.choice}, \texttt{Quot.sound}, \texttt{propext}. The development has 1,390 Lean files, 8,148 declarations and 233,430 lines; \texttt{lake build} finishes with no errors and no warnings.

No counterexample to a theorem of the paper, read with the paper's standing hypotheses and conventions, was found. Several formal statements as first written turned out to be over-general and were refuted in Lean; they are kept as audit theorems (Appendix~\ref{sec:audit}) and the statements were brought back to the text. The system-level reversal step of Proposition~11.7, which the text gives only by reference to Section~3, was written out as new formalization, and three steps of the English proofs of Claims~11.11 and~11.12 were repaired. Every workaround and divergence from the text is itemized in the introduction.

The reference text is the author's original \LaTeX{} source of the preprint, which this writeup quotes verbatim, piece by piece, each followed by an AI-generated mathematical-English translation of the Lean code that verifies it and by a hyperlink to that Lean file on GitHub at commit \texttt{f36c8aa7}; the Lean source itself is not printed. OpenAI and the authors of the preprint did not participate in, review or endorse this formalization.
\end{abstract}

\clearpage
\tableofcontents
\clearpage
\listoffigures
\clearpage
\section*{Introduction to the formalization}\addcontentsline{toc}{section}{Introduction to the formalization}

This writeup accompanies a Lean~4 \cite{AecRepo} formalization of the OpenAI preprint \emph{Eventual categoricity for abstract elementary classes} \cite{OpenAI2026Eventual}. The preprint proves Shelah's eventual categoricity conjecture in ZFC: for every infinite cardinal $\lambda$ there is a cardinal $\mu(\lambda)\ge\lambda$ such that an abstract elementary class $K$ with $\mathrm{LS}(K)\le\lambda$ that is categorical in one cardinal $\kappa\ge\mu(\lambda)$ is categorical in every cardinal $\kappa'\ge\mu(\lambda)$.

The formalization is complete: every statement of the paper on the route to Theorems~1.2 and~1.3 is verified by Lean code, with no \texttt{sorry} and only Lean's standard axioms. The statements of Section~13 are formalized only in narrower forms, which the Lean proofs of Theorems~1.2 and~1.3 do not use; each is noted below and beside the result. The divergences listed below are all the places where the Lean development reads, restricts, repairs or re-proves something differently from the text; none of them is smoothed over.

\subsection*{Reference text and method}\addcontentsline{toc}{subsection}{Reference text and method}

The reference text is the author's original \LaTeX{} source of the preprint, from the \texttt{openai/math} repository at commit \texttt{1581d4cb}, vendored in \texttt{source/\allowbreak openai-tex/} together with its provenance record; the compiled PDF is at \url{https://raw.githubusercontent.com/openai/math/1581d4cbdd69a0faf34b2089614fe2a814316a6a/preprints/Eventual-Categoricity-for-Abstract-Elementary-Classes-September-24-2026/paper.pdf}. The formalization started from that source: earlier convenience copies of the text obtained by OCR were checked against it, and wherever they disagreed the author's source governs.

The body of the writeup follows the paper section by section and subsection by subsection. The author's text is chopped into small pieces (a paragraph, an enumerated clause, or a few sentences of a proof). Each piece is reproduced verbatim in a green box whose header gives the source file and its line numbers; only cross-references are resolved to their printed numbers and citations to the paper's own labels. A piece that is verified by Lean code is followed by one subsection per Lean file attached to it. Every Lean file of the development has its own subsection, titled in mathematical English. It consists of an AI-generated mathematical-English translation of the module's definitions and theorems, written from the Lean code alone; and a bold hyperlink to the file on GitHub at commit \texttt{f36c8aa7}, where the Lean source can be read. To keep this edition short enough to compile in one sitting, the Lean source is not printed here.

Each section opens with a blueprint drawn from the Lean import graph: the nodes are the titles of the subsections, and an arrow from $A$ to $B$ means that a module of $A$ imports a module of $B$.

\subsection*{Dependencies}\addcontentsline{toc}{subsection}{Dependencies}

The development is built with Lean \texttt{v4.36.0-rc2} and Mathlib at the tag \texttt{v4.36.0-rc2}; it has no other library dependency and vendors no code. Every background result of the paper's bibliography that a Lean proof uses (for instance the Erd\H{o}s--Rado partition argument and the Ehrenfeucht--Mostowski construction behind Lemma~8.3) is proved in the repository or taken from Mathlib; the axiom check shows that nothing else is assumed. Citations inside the green boxes keep the paper's own bibliography labels.

\subsection*{Workarounds and divergences from the text}\addcontentsline{toc}{subsection}{Workarounds and divergences from the text}

The items below are every workaround or divergence recorded during the formalization. The first group is the summary that the project maintained for readers. The second lists formal statements that were first written over-generally, refuted in Lean and corrected. The third is the correction of the copies of the text. The fourth group gives the repairs of the English proof. The last group lists, by result, every entry of the working notes labelled \emph{repair of the English proof}, \emph{repair of the Lean decomposition}, \emph{interpretation} or \emph{correction}. A repair of the Lean decomposition changes how a Lean proof was split into lemmas, not the mathematics of the paper. The descriptions are condensed mechanically from the notes.

\paragraph{Summary of the principal divergences.}
\begin{itemize}\small
\item \textbf{Theorem 9.3} (Interpretation (restricted claim)). Theorem~9.3 allows any subset of the axes to be retained in its original order. The Lean \texttt{theorem\_9\_3} builds the $n$-fold marked increment as an iterated increment whose lower comparison forgets the newest axis; it does not quantify over every order-preserving choice of retained axes. The later results use the cubes in this iterated form.
\item \textbf{Proposition 11.7} (Step given by reference, written out in Lean). The reversal step of the proof is argued by reference to Section~3 (\textquotedblleft{}exactly as in Theorem~3.11\textquotedblright{} and Proposition~3.9 applied \textquotedblleft{}simultaneously to the finitely many tiles and buffers\textquotedblright{}). Theorem~3.11 gives the argument only for single models. Lean writes out the system-level argument (profile recurrence and the two-union contradiction) as new formalization, with no added hypothesis; each round restarts its large chain, as in the Lean proof of Theorem~3.11.
\item \textbf{Definition 9.4, Lemma 9.5, Theorems 9.6 and 9.8} (Interpretation). The cubes are built by successive marked increments, not chosen as arbitrary families of faces; face maps are arrows of marked schemes and carry each prescribed mark to its counterpart. Lemma~9.5 compares tuples drawn from several faces at once, including equalities on their overlaps; Theorem~9.6 maps both whole cubes into a common extension at the same level, and Theorem~9.8 extends a boundary isomorphism onto the given target.
\item \textbf{Lemmas 9.5 and 9.7, Proposition 10.7} (Different proof of the same conclusion). For the type claim of Lemma~9.5, Lean counts orbits in one larger object rather than in a growing object at the working level; Lemma~9.7 then uses that type claim and two sections over a common base instead of a second binary tree. In the converse of Proposition~10.7 the test $Z$ is passed through the product by symmetry and associativity of the binary product of Proposition~6.12, where the text cites its base-change identity.
\item \textbf{Proposition 10.6} (Interpretation). The proposition concerns strong copies of the chosen base with one fixed full enumeration diagram, not all strong copies; Lean states this restriction explicitly.
\item \textbf{Section 13 (Proposition 13.1, Lemmas 13.2--13.4, Theorem 13.5)} (Narrower formal statements). The Lean statements of Section~13 are narrower than their English counterparts. Proposition~13.1 asserts only that some adequacy predicate over a fixed menu characterizes $G_\omega(\Phi)$, without first-order definability, descriptor sets or the definitions of objects, arrows and comparisons; Lemma~13.2 concludes only that adequate levels are $\Phi$-closed working levels, not the mixed presentation, coherence, LS, diagram, saturation and map conditions; Lemma~13.3 proves only that every request has an ordinal totalization; Lemma~13.4 omits the absorption clause; and Theorem~13.5 gives unboundedly many $\Phi$-closed countable-cofinality strong limits in $G_\omega(\Phi)$ above any threshold, without the finite-depth conclusions asserted at them. No other module imports Section~13; Section~14 obtains its common level directly. Each result of Section~13 carries a note on the scope of its formal statement.
\item \textbf{Lemma 10.8} (Interpretation). The majority prescription is an explicit rule on bounded queries over the named approximation list, with the testing arity exposed. The existence step either restricts $r$ or freely lifts it along a name-preserving embedding, depending on which model is larger, where the text always passes through a larger lift.
\item \textbf{Lemma 6.9} (Different proof route). The text presents the object on a padded dense order (Lemmas~5.4 and~5.5) and places copies of the clusters region by region. Lean obtains the required sequence from the approximate retractions of Corollary~6.16 at limit levels of the testing-closed tail.
\end{itemize}

\paragraph{Repairs of the English proof.}
\begin{itemize}\small
\item \textbf{Claim 11.11}. The proof approximates $\tp(b/X)$ for a jointly fresh $m$-tuple $b$, whose existence the text takes from the rich extensions of Proposition~11.6; these are not among the hypotheses of the claim. Lean reaches the same conclusion from approximations of $\tp(a/X)$ itself: over a finite set $A$ of points, all but $\aleph_0$ approximating entries are points outside the closure of $A$ and the base, so choosing the $m$ entries one at a time gives a tuple independent over the base, and the finitely many majority exception sets are avoided as in the text.
\item \textbf{Claim 11.12 (descent of a product)}. The base-change rule of Proposition~6.12 used in the proof needs both factors to be free lifts over the new base, and $\tp(d/V_n)$ is not one. Lean swaps the factors over $V_n$, restricts the base along $X\to V_n$ by transitivity of tied free lifts, and swaps back over $X$.
\item \textbf{Claim 11.12 (the subextension)}. Arrows are those of Definition~11.1, which do not name partitions. The subextension $U$ (\textquotedblleft{}Call its image $U$\textquotedblright{}) is realized as an object whose pieces extend those of $X$; the proof as written would need the pieces of $Y$ restricted to the hull to span it, which the text does not claim.
\end{itemize}

\paragraph{Statements first formalized over-generally and refuted in Lean.}
\begin{itemize}\small
\item \texttt{proposition\_10\_2\_unconditional\_false}: "every AEC has \texttt{MinimalData} with \texttt{ℵ₀ ≤ λ₀}" fails for \texttt{tinyAEC} (all its models have at most one element). \texttt{proposition\_10\_2} now carries the paper's standing hypothesis \texttt{CategoricalUnbounded K}.
\item \texttt{lemma\_11\_2\_inactive\_vertex\_false}: "an inactive vertex equals the vertex of its largest active subset" fails for an arbitrary \texttt{GeometricSystem} (vertices are not forced to be generated by their pieces). The clause was dropped from \texttt{lemma\_11\_2}.
\item \texttt{lemma\_10\_8\_statement\_defect}: the original conclusion of \texttt{lemma\_10\_8} ignored \texttt{c}/\texttt{β}; at the base pointed model it demands a new realization outside \texttt{M₀}, which cannot exist, so the original statement is false whenever some pointed model has a new realization.
\item \texttt{theorem\_9\_8\_arbitrary\_false}: exact boundary lifting fails for arbitrary \texttt{FaceFamily}s (with \texttt{n = 0} there are no proper faces, so any two top objects have a boundary iso).
\item \texttt{theorem\_9\_3\_unconditional\_false}: with no members (\texttt{emptyAEC}) there is no term template, hence no working scheme on a nonempty shape.
\item \texttt{theorem\_11\_9\_arbitrary\_false}: on \texttt{0} axes a geometric system is one model with an unconstrained \texttt{level}; an empty and a one-point system have equinumerous (empty) pieces and a vacuous prescribed boundary iso, but no isomorphism of tops.
\end{itemize}

\paragraph{Corrections of the copies of the text.}
\begin{itemize}\small
\item \textbf{General} (Correction). In the OCR copies of the text used early in the project, displayed formulas had been interleaved with the surrounding prose (for example in the limit passage of Theorem~14.3). They were replaced by the author's text; this writeup quotes the author's source directly.
\end{itemize}

\paragraph{Repair of the Lean decomposition (not of the text) (151 entries).}
\begin{itemize}\small
\item \textbf{Proposition 4.2}. \texttt{infra\_12\_2\_act\_chain} takes the level hypotheses ls K + ℵ₀ < µ and t(κ) < µ for κ < µ ("sufficiently closed", 4768 "Refine the uniform levels"), needed to compare diagrams of bounded stages and their finite parts (Proposition 4.2's …
\item \textbf{Proposition 4.3}. the stub is restated on the active step's own shape \texttt{Fin (n + 1)} (it was written for an arbitrary shape), since \texttt{infra\_12\_2\_act\_card} is stated there; no hypothesis added.
\item \textbf{Definition 5.2}. Fixed distinguished data in the presentations — (definition fidelity to Def 5.2(2); not of the paper) English, Definition 5.2(2) : "Its elements are represented by labels applied to finite increasing lists from I ...
\item \textbf{Definition 5.2}. of \texttt{SampleLangData83G}, or of \texttt{DistinguishedData} if the data are fixed across objects)
\item \textbf{Definition 5.2}. The samples carry the fixed distinguished data — (not of the paper) English, Definition 5.2(2) : "Fixed distinguished data are included in this request"; : "All distinguished data here already belong to the parameter model ... adding them …
\item \textbf{Definition 5.2}. new hypothesis \texttt{hb : bIdx < μ} (diagram preservation is for bounded lists, Definition 5.2(3));
\item \textbf{Lemma 6.1}. Dec 15): assembly proved from (a) \texttt{infra\_12\_3\_up\_scale} (G\_L working scheme, levels, TreeScale; 4692/4696), (b) \texttt{infra\_12\_3\_up\_failing} (failing lists (13), children Y⁻/Y⁺ of X⁻; 4690), the recursion \texttt{infra\_12\_3\_up\_tree} (4698–4716) which …
\item \textbf{Lemma 6.4}. assembly proved; "Apply Lemma 6.4 to the chosen boundary parameter set, keeping the old tuple fixed.
\item \textbf{Result 6.7}. \texttt{infra\_67s\_strip\_embed\_padded} generalises \texttt{infra\_67s\_strip\_embed} from a well-ordered \texttt{J} with strip \texttt{ℕ ×ₗ ν} to a padded \texttt{J} with any strip order whose countably many substrips are padded "Insert into J a fresh convex strip of size µ …
\item \textbf{Corollary 6.7}. The previous statement asked for \texttt{V → AH} into an arbitrary \texttt{AH}.
\item \textbf{Corollary 6.7}. "A type over an object at a smaller eligible level is computed in a section of that level;
\item \textbf{Lemma 6.9}. "Put m = |c| + 1, and choose an m-tuple b jointly fresh over X, all at label s. ...
\item \textbf{Theorem 6.10}. \texttt{infra\_11\_11\_product\_pos} took any tail \texttt{T} with \texttt{FreeLiftFresh}, but "Realize a finite product successively by free lifts along a chain of extensions" needs Theorem 6.10 free lifts to exist at the level, which …
\item \textbf{Theorem 6.10}. is Theorem 6.10. : an arrow "sends every list to a D-equal list under every arrow"
\item \textbf{Proposition 6.12}. assembled from \texttt{infra\_10\_3\_sem\_perm\_swap} (exchange of the last two entries inside a size-λ₀ section).
\item \textbf{Proposition 6.12}. and assembled from \texttt{infra\_10\_3\_swap\_inv} (inversion of the last snoc step), \texttt{infra\_10\_3\_swap\_head} (\texttt{l ++ [z]} is a product by the witness for \texttt{z}) and \texttt{infra\_10\_3\_swap\_tail} (symmetry: \texttt{y} lies outside a size-λ₀ model holding M₀, \texttt{l} and …
\item \textbf{Proposition 6.13}. the conclusion is stated for k < i (stub: k ≤ i); \texttt{infra\_78s\_eb\_req2} takes k the cover of j1 < i, which is < i since i is a limit (adjusted there in the same commit)
\item \textbf{Proposition 6.13}. split along into infra\_11\_12\_fb\_local (Prop 6.13 on an ω-witnessing chain, 4476 "Proposition 6.13 at the limit of cofinality ω makes the actual type tp(d/V\_ω;
\item \textbf{Lemma 6.14}. \texttt{infra\_12\_6\_above} split into eight stubs, the theorem itself being the assembly: \texttt{infra\_12\_6\_ab\_levels} (4752 "sufficiently closed uniform level", 4758 "Strong-limit closure keeps the resulting set S below µ"), \texttt{infra\_12\_6\_ab\_side} and …
\item \textbf{Result 6.15}. "In addition to its fixed template F, one may use a presentation G".
\item \textbf{Corollary 6.16}. Retraction-index sort and term-defined transports — (not of the paper) English 3348 "Include a sort of retraction indices and an evaluation function for a family r\_i: Y → X from Corollary 6.16"; 3361 "a long ordinal-indexed sequence …
\item \textbf{Lemma 7.2}. "Lemma 7.2 determines its joint type." : "The argument applies both to (8) and to the specified image inside T'." : "There is a specified actual type p\_B over B, called its free lift, extending p." \texttt{Infra84Ready.unique} is the uniqueness …
\item \textbf{Proposition 7.3}. the stub quantified over every µ' of the closure tail, but the first assertion and Thm 6.10 hold on eligible subclasses, so \texttt{µ' ∈ T} is added (as already in \texttt{infra\_713s\_cont\_finite});
\item \textbf{Result 7.3}. \texttt{infra\_73s\_tied\_of\_fixed} now also exports that its bound \texttt{c} is monotone (it is the monotone testing bound, "there is a monotone cardinal function g(σ)"), needed to apply it to
\item \textbf{Proposition 7.5}. Section 7 refactor; statements of the Section 7 results unchanged)
\item \textbf{Lemma 7.6}. Lemma 7.6 mixed, approximation step for every working scheme
\item \textbf{Definition 7.7}. κ is chosen after p inside p's Definition 7.7 class (resolves the open point on \texttt{infra\_78s\_el\_inv5\_tied} above). "Fix a bounded approximation
\item \textbf{Result 7.8}. \texttt{General.Matrix78.Dich} (infra\_78s\_matrix.lean) asked for a nonfree extension at the successor for \emph{every} nonisolated list simultaneously. : "if some list d of
\item \textbf{Result 7.8}. bookkeeping): all \texttt{infra\_78s\_*} files are now root-imported in AEC.lean (earlier 78s commits relied on transitive imports through \texttt{infra\_78s\_pair})
\item \textbf{Result 7.9}. fb\_descend): the stub takes Nonempty S.Vertex (so the host of the realization x has level ≥ μ, W.vertex\_card, for infra\_79s\_tied\_trans); the assembly discharges it from the G\_L scheme face: ⟨(Gd.F X).vertex.symm ∅⟩
\item \textbf{Theorem 7.9}. the second clause of \texttt{RemoveArityLevels83} is now the finite-realization property (every finite type at the level over any base has an all-dominated realization;
\item \textbf{Lemma 7.12}. \texttt{infra\_713s\_wu\_common} (Lemma 7.12(2) for any scheme, the common objects) is assembled from two stubs by the length of the chain, as in \texttt{infra\_712u\_common\_of\_parts}: \texttt{infra\_713s\_wu\_short} (\texttt{|δ| ≤ µ}, "In uses at level µ, the chain has …
\item \textbf{Result 7.13}. \texttt{infra\_713s\_wt\_limit} restated — : the hypothesis \texttt{ι ≤ μ} is dropped.
\item \textbf{Result 7.13}. Port of \texttt{infra\_713\_finite\_base\_change} / \texttt{infra\_713\_productTied\_base\_change}. 2733 "Furthermore (p ⊗ q)\textasciicircum{}B = p\_B ⊗ q\textasciicircum{}B": the binary step (\texttt{infra\_713s\_product\_base\_change}) realizes the
\item \textbf{Result 7.13}. \texttt{infra\_713s\_wu\_short} (\texttt{|δ| ≤ µ}) and \texttt{infra\_713s\_wu\_long} (\texttt{|δ| > µ}) are both restrictions of one recursion \texttt{infra\_713s\_wu\_recursion} (any length of chain; port of \texttt{infra\_712u\_good2}, which subsumes \texttt{infra\_712u\_good}), "Build common …
\item \textbf{Result 7.13}. \texttt{infra\_713s\_wu\_limit} restated: the hypothesis \texttt{(Set.Iio k) ≤ µ} is replaced by the existence of a cofinal set of at most \texttt{µ} earlier indices (the earlier form is the special case of the whole of \texttt{Set.Iio k}), so the coherent union also …
\item \textbf{Definition 8.1}. \texttt{Lemma83Values} gains a third clause: the transported \texttt{F\textasciicircum{}b(f)} are \texttt{W.permitted} arrows on X and on Y.
\item \textbf{Result 8.2}. \texttt{infra\_82\_mixed\_preserve\_compute\_type} pre-decomposed and assembled . , not of the English proof.
\item \textbf{Lemma 8.2}. Lemma 8.2 reflection and same-level image test re-decomposed . , not of the English proof.
\item \textbf{Result 8.2}. \texttt{infra\_82\_mixed\_preserve\_lift\_list} assembled; Section 7 stub \texttt{infra\_72s\_tied\_of\_isolated\_mixed} — , not of the English proof
\item \textbf{Lemma 8.2}. Lemma 8.2 stub \texttt{infra\_82\_mark\_push\_tied} — , not of the English proof The step is Lemma 8.2 proof, "The prescribed type of the mark in the second base is the
\item \textbf{Lemma 8.2}. Lemma 8.2 reflection, mark marginal, any scheme
\item \textbf{Lemma 8.2}. Lemma 8.2 mixed reflection, types step
\item \textbf{Lemma 8.2}. in \texttt{Sample83G}: new fields \texttt{eJ\_edge}, \texttt{eZ\_edge}, \texttt{eL\_edge}: the identifications X ≃ F(J), Y ≃ F(Z), L ≃ F(J + W) are isomorphisms of systems (3341 "choose a pair X = F(J) ≤ Y, Y ≃ F(Z)"; 3343 "L = F(J + W)").
\item \textbf{Lemma 8.3}. Lemma 8.3 re-split — REPAIR OF STUB DECOMPOSITION: Lemma 8.3 re-split
\item \textbf{Result 8.3}. \texttt{infra\_83\_values\_general} is now proved from six stage stubs, one per heading of the English proof , each a property of the general bundle \texttt{Template83G} in \texttt{AEC/Section8/Lemma83GeneralStages.lean} (the any-scheme \texttt{Template83Data}: …
\item \textbf{Result 8.3}. so that the stage follows from the bundle, as \texttt{Template83Data.hY}/\texttt{hL} do for one vertex
\item \textbf{Lemma 8.3}. so that the stages follow from the bundle (stage 4 was not provable for an arbitrary \texttt{Template83G})
\item \textbf{Lemma 8.3}. so that stages 5-6 follow from the bundle
\item \textbf{Result 8.3}. \texttt{infra\_83\_samples\_language\_general} is proved from two stubs, the two halves of the heading "The samples and their language"
\item \textbf{Lemma 8.3}. so that stage 3 can rebuild Y\_H from the language: \texttt{SampleLang83G} gains, all per vertex (the any-scheme form of \texttt{LS83.pairLangM3} = LS witnesses + retractions + mark + \texttt{Lab83.labLang} + \texttt{Lab83.chartLang})
\item \textbf{Result 8.3}. the body of \texttt{SampleLang83G.expands} is now the predicate \texttt{SampleLangData83G.Expands} on the language data \texttt{SampleLangData83G} (the old fields minus \texttt{Adm}/\texttt{large}/\texttt{expands});
\item \textbf{Result 8.3}. \texttt{infra\_83\_bounded\_arity\_isolation\_general} is proved from three pieces, following "Bounded horizontal arity"
\item \textbf{Result 8.3}. the stub now takes the level class R (\texttt{∃ T, EligibleSubclass R T ∧ MatchedIsolation83 W T}), so \texttt{infra\_83\_values\_general} needs no extra standing hypothesis.
\item \textbf{Lemma 8.3}. Lemma 8.3 stage-3 split
\item \textbf{Lemma 8.3}. Lemma 8.3 chart slots — (not of the paper) The evaluation stage needs the chart orders J\_H, Z\_H, W\_H to be nonempty and padded by the distinguished sequence (3366 "The increasing distinguished sequences pad the chart orders"), which the …
\item \textbf{Result 8.3}. infra\_83\_eval\_template\_general decomposed and proved from leaves — (not of the paper) : "Let H be a well-order of a sufficiently closed input size λ, and evaluate the extracted term data on H.
\item \textbf{Result 8.3}. infra\_83\_XY\_transport\_general split — (not of the paper) : "The evaluation and representation functions give both directions of generation: X\_H = F(J\_H), Y\_H ≃ F(Z\_H), L\_H = F(J\_H + W\_H).
\item \textbf{Result 8.3}. in \texttt{SampleLangData83G.Expands}: the \texttt{J + W} representation tag of a point is unique, being the chosen label (3347 "For each element of a chart choose a representing label and its finite list of positions");
\item \textbf{Result 8.3}. \texttt{infra\_83\_eval\_occ\_general} is stated for the constructed map \texttt{occo} instead of an existential, and \texttt{infra\_83\_eval\_mark\_general}/\texttt{infra\_83\_eval\_ret\_general} take \texttt{occo} instead of an arbitrary \texttt{occH} parameter (their clauses \texttt{hmarkRel}, …
\item \textbf{Lemma 8.3}. realEq moved to the bounded-arity stage — (not of the paper) English 3372: "The mixed stationary prescription first shows that the mark in Y\_H realizes p\_\{X\_H\}." This is the first place the proof of Lemma 8.3 relates the mark of \texttt{Y\_H} to …
\item \textbf{Result 8.3}. new fields \texttt{markC}, \texttt{vtx} of \texttt{SampleLangData83G} and two new final clauses of \texttt{SampleLangData83G.Expands}.
\item \textbf{Result 8.3}. \texttt{Template83G.hmarkRel} ("markRel holds in EH exactly at the mark") replaced by \texttt{hmarkC} ("the mark entries are the values of the designated constants markC", 3354).
\item \textbf{Result 8.3}. \texttt{infra\_83\_eval\_dd\_general} now takes the standing assumption \texttt{harr : Section8Arrows W DD} (3301; already a hypothesis of \texttt{infra\_83\_eval\_template\_general}, which now passes it).
\item \textbf{Result 8.3}. split into \texttt{infra\_83\_eval\_dd\_maps\_general} (the order maps \texttt{F\textasciicircum{}b(f)} on X and on Y) and \texttt{infra\_83\_eval\_dd\_incl\_general} (the inclusion \texttt{X\_H → Y\_H} and \texttt{Y\_H → L\_H}); the parent is proved from the two
\item \textbf{Result 8.3}. infra\_83\_remove\_arity\_general split — (not of the paper) : "Let V be all-dominated over X\_H + b', with b' of the prescribed type.
\item \textbf{Result 8.3}. Template83G.smallF; leaf infra\_83\_eval\_small\_general — (not of the paper) \texttt{infra\_83\_ra\_exhaust\_general} was not provable from the fields of an arbitrary \texttt{Template83G}: nothing bounded the values of \texttt{F\textasciicircum{}b} on finite suborders, and 3388 …
\item \textbf{Result 8.3}. \texttt{Template83G.smallF} now gives one bound \texttt{κ < I} for all nonempty finite \texttt{s} (was a bound per \texttt{s}).
\item \textbf{Result 8.3}. infra\_83\_ba\_match\_general split — (not of the paper) : "Take an actual sample homogeneous at these arities, with a horizontal index set containing an order copy of H.
\item \textbf{Result 8.3}. \texttt{Template83G} gains \texttt{occTerm}, \texttt{vtxH}, \texttt{repLH} (an occurrence of \texttt{Y\_H} supported in \texttt{s} is a term over the bundle of \texttt{s} in \texttt{EH}; it has its vertex sort; its \texttt{J + W} representation tag and coordinates are the label and chart positions of …
\item \textbf{Result 8.3}. infra\_83\_bm\_charts\_general split — (not of the paper) : "Comparing two such positions requires at most twice a fixed finite arity. ...
\item \textbf{Result 8.3}. infra\_83\_bm\_toA\_general split — (not of the paper) : "The host-order embedding identifies u with u\_\textasteriskcentered{} and embeds X\_H into X." : "Since arrows of C are componentwise, these are underlying arrows." (Definition 5.2(2)): "Substitution of …
\item \textbf{Result 8.3}. \texttt{hSL : DDFixedAt DD SL.pres SL.ft} ; the hypothesis of \texttt{infra\_83\_evaluate\_on\_H\_general}) is added to the data stub, to \texttt{infra\_83\_bm\_toA\_general}, to \texttt{infra\_83\_ba\_match\_general}, and to \texttt{infra\_83\_bounded\_arity\_isolation\_general}.
\item \textbf{Result 8.3}. the identifications are isomorphisms of systems, so they commute with the specified maps. : "X\_H = F(J\_H), Y\_H ≃ F(Z\_H), L\_H = F(J\_H + W\_H)." : "choose a pair X = F(J)". : "L = F(J + W)".
\item \textbf{Result 8.3}. change \texttt{infra\_83\_bm\_tr\_dd\_general} so it takes \texttt{hfixX} and \texttt{hfixY}, each an equivalence \texttt{DD.idx ≃ SL.ft.ι} for one label family from \texttt{hSL}, with \texttt{DD.dat i = ⟨ft.vtx, e (realize (ft.term))⟩}.
\item \textbf{Result 8.3}. infra\_83\_bm\_tr\_dd\_general restated — (not of the paper) : "Fixed distinguished data are included in this request." : "choose a pair X = F(J)". : "L = F(J + W)". : "X\_H = F(J\_H), Y\_H ≃ F(Z\_H), L\_H = F(J\_H + W\_H)."
\item \textbf{Result 8.3}. \texttt{a1964b1d}: pre-split of \texttt{infra\_83\_bm\_elem\_general}. The statement is unchanged. Three gap stubs, edges into \texttt{infra\_83\_bm\_elem\_general}: \texttt{infra\_83\_bm\_elem\_term\_general} "The specified positions match those representing an actual tuple u\_\textasteriskcentered{} …
\item \textbf{Result 8.3}. \texttt{hSL : DDFixedAt} is added to \texttt{infra\_83\_ba\_mark\_general}, the hypothesis \texttt{infra\_83\_bm\_toA\_general} already takes "Fixed distinguished data are included in this request").
\item \textbf{Result 8.3}. \texttt{hSL} added , already present at the caller
\item \textbf{Lemma 8.3}. "At sufficiently closed levels, C has amalgamation." : "on a further class of sufficiently closed eligible levels." \texttt{infra\_83\_values\_general} replaces its input class by the subclass from \texttt{infra\_79s\_amalgam\_subclass} and passes \texttt{hamR} …
\item \textbf{Lemma 8.3}. \texttt{lemma\_8\_4} gains Lemma 8.3's standing hypotheses (\texttt{[CategoricalUnbounded K]}, \texttt{hfix}, \texttt{hTA}, \texttt{hord}, \texttt{hElig}; , because the proof presents the pair by Lemma 8.3 .
\item \textbf{Lemma 8.3}. Stubs: present, subobject, strip, embed, Corollary 6.7, bound, determine.
\item \textbf{Lemma 8.3}. The previous \texttt{infra\_84\_layout\_type\_general} took only a frame and concluded the layout together with every joint-type comparison.
\item \textbf{Lemma 8.3}. \texttt{infra\_84\_lift\_mu} extends a well-order \texttt{H'} of size \texttt{ν} to \texttt{H' ⊕ₗ lvlOrder μ} and takes the Lemma 8.3 marked arrow mixed sizes).
\item \textbf{Lemma 8.3}. "Let ν < µ be sufficiently closed levels where Lemma 8.3 holds." : "Close ν under the testing and placement costs for this fixed layout." : "The intersection with the bound-closure class is still closed under strictly increasing countable …
\item \textbf{Lemma 8.4}. \texttt{infra\_84\_small\_witness\_general} concluded \texttt{Lemma84Conclusion}, so it was Lemma 8.4 renamed, and \texttt{infra\_84\_determine\_general} only passed that proof through.
\item \textbf{Lemma 8.4}. "At sufficiently closed levels, C has amalgamation." : the levels of Lemma 8.4 are "sufficiently closed levels where Lemma 8.3 holds." The tail in \texttt{infra\_84\_built} was only required to sit inside the Lemma 8.3 tail.
\item \textbf{Result 8.4}. "Present (A, U, b) as F\textasciicircum{}b(H) on a well-order of size ν. ... Append a universal strip to H, retaining size ν, to obtain H'. The base presentation of the pair template is a natural term presentation into the already working scheme C." …
\item \textbf{Proposition 10.2}. \texttt{infra\_14\_5\_point\_data} is now an assembly: Proposition 10.2's data with its products replaced by \texttt{SemProduct}, and the six clauses of \texttt{MinimalData.ProductAxioms} as Section 10 stubs \texttt{infra\_10\_3\_sem\_nodup}, \texttt{infra\_10\_3\_sem\_perm}, …
\item \textbf{Proposition 10.2}. the clauses perm, sublist, map\_strong, step and tower are false for arbitrary minimal data, whose \texttt{realizes} field is unconstrained (e.g. map\_strong on singletons is exactly invariance of \texttt{realizes}).
\item \textbf{Proposition 10.2}. \texttt{infra\_10\_2\_transport} and \texttt{infra\_10\_2\_type} now also export that realization of p₀ is preserved and reflected by strong maps over M₀ "These definitions do not depend on the section. ...
\item \textbf{Definition 10.3}. "These definitions do not depend on the section"): \texttt{infra\_10\_3\_sem\_transfer\_fwd}, \texttt{infra\_10\_3\_sem\_transfer\_bwd}.
\item \textbf{Result 10.3}. \texttt{infra\_10\_3\_swap\_tail} is now a proved assembly (modulo the stubs) of six Section 10 nodes, all with coded size-λ₀ models (\texttt{SMObject.ofModel}) over the coded copy of M₀ in \texttt{(singleModelData\_of\_categorical K).scheme} at level λ₀ (eligible …
\item \textbf{Definition 10.3}. the stub now also assumes \texttt{t.ν = λ₀}, \texttt{j.ν = λ₀}, \texttt{t.idx ≤ ℵ₀} (true at its only use in \texttt{infra\_10\_3\_swap\_tail}, updated), because Galois types compose only at the amalgamation level λ₀.
\item \textbf{Definition 10.3}. stub gained t.ν = λ₀, j.ν = λ₀, t.idx ≤ ℵ₀, supplied by the assembly).
\item \textbf{Result 10.7}. for \texttt{infra\_10\_7\_prime\_hull} / \texttt{infra\_10\_7\_prime\_avoid} (deferred until Section 10 starts)
\item \textbf{Result 10.7}. \texttt{BkSucc2}) are moved to X\_i. For λ = 0 the list is empty. : \texttt{[CategoricalUnbounded K]} added to \texttt{infra\_78s\_eb\_req2} (a standing assumption of \texttt{infra\_78s\_en\_build},
\item \textbf{Result 10.7}. the 7.13 witness/uniqueness stubs take the level closure \texttt{Cl}. (Lemma 7.12 proof) "Theorem 7.9 supplies an all-dominated realization over M\_i + b\_i.
\item \textbf{Corollary 10.10}. and assembled: stubs \texttt{infra\_12\_2\_inactive\_points} (P(X\_t) is the image of P(X\_\{a(t)\}), a(t) the largest active lower label) and \texttt{infra\_12\_2\_inactive\_bij} (Corollary 10.10 no growth: X\_\{a(t)\} → X\_t is bijective above its threshold; "It also …
\item \textbf{Corollary 10.10}. at a uniform level above the Corollary 10.10 threshold every vertex has size µ, generalizing \texttt{infra\_11\_10\_zero\_card}; needed so the comparison can pass through the lower top,
\item \textbf{Corollary 10.10}. added \texttt{hγinact} (inactive vertices equal their largest active lower vertex at sizes ≥ γ) to \texttt{infra\_14\_3\_step} and \texttt{infra\_14\_3\_st\_inactive}; it is the section's standing choice of γ, "Choose it strictly above the no-growth threshold λ of …
\item \textbf{Lemma 11.4}. Dec 15): restated to take the working scheme W, its package and the G\_L base Gb of \texttt{infra\_12\_3\_up\_scale} and an eligible level (the return isomorphism is "equality of bounded diagrams in the working scheme is implemented by an …
\item \textbf{Lemma 11.5}. Dec 15): assembly proved from \texttt{infra\_12\_3\_fail\_minus} (minus child X⁻ → Y⁻ by Lemma 11.5 split, step of shape Q; 4682–4684), \texttt{infra\_12\_3\_fail\_plus} (plus child X⁻ →e X⁺ → Y⁺; 4684, 4710), \texttt{infra\_12\_3\_fail\_lists} (failing lists (13) at σ < …
\item \textbf{Lemma 11.5}. Dec 15): assembly proved from \texttt{infra\_12\_3\_pf\_restrict} (restriction of a pointed uniform step of shape Q to the axes ι = s.orderEmbOfFin of s is a step of shape restrictFamily ι Q), \texttt{infra\_12\_3\_pf\_glue} (Lemma 11.5 glue to |s|+1 axes, , …
\item \textbf{Lemma 11.5}. \texttt{infra\_11\_5\_glue\_pointed} is now stated without a uniform level (its hypotheses X.UniformAt μ, Y.UniformAt μ, C\_s = μ and Z.UniformAt μ were unused); its two callers (\texttt{infra\_11\_5\_glue}, \texttt{infra\_12\_3\_pf\_glue}) pass the remaining facts.
\item \textbf{Proposition 11.6}. assembly proved; . New definition file Section12/PlacedMatch.lean: \texttt{PlacedMatch SD h µ E incl e x zStar κ}, the placed comparison of 4782 ("Thus a bounded tuple v\textasteriskcentered{} has the required placed comparison on every bounded query, with the …
\item \textbf{Proposition 11.7}. product\_pos/product take hlift : TiedLiftLevels W T; remaining refines levels by pp\_levels; "We use the refinements of the eligible levels required in Section 6.", 4424 "Refine the levels using Proposition 11.7.")
\item \textbf{Definition 11.8}. re-present the host by Q, then pp\_push again). JointlyFreshIndexed itself is unchanged in this commit; where it is a hypothesis (Claims 11.10, 11.11 product/hull, 11.12) the Lean statements ask for the named-piece form, which is a special …
\item \textbf{Result 11.9}. \texttt{infra\_11\_9\_second} is now the assembly of eleven stubs (AEC/Section11/infra\_11\_9\_sc\_\textasteriskcentered{}.lean), along and 4492-4496
\item \textbf{Result 11.9}. \texttt{infra\_12\_2\_step} split by axes with \texttt{infra\_12\_2\_step\_zero} proved ;
\item \textbf{Result 11.10}. \texttt{infra\_11\_10\_tb\_build} is now the assembly of \texttt{infra\_11\_10\_tb\_branch} and \texttt{infra\_11\_10\_tb\_leaf\_rich}.
\item \textbf{Result 11.10}. the stub now takes \texttt{hls0 : ls K ≤ D.lam0} (a hypothesis of \texttt{infra\_11\_10\_tb\_build}), only to see that vertices are nonempty (λ₀ ≥ LS(K) ≥ ℵ₀) for the unused marks of levels not yet passed.
\item \textbf{Result 11.10}. stage definitions in \texttt{infra\_11\_10\_tb\_stage.lean}, eleven stubs, \texttt{tb\_build} is now the assembly of \texttt{tb\_branch} and \texttt{tb\_leaf\_rich}).
\item \textbf{Result 11.10}. adds \texttt{hls0}, a hypothesis of tb\_build). \texttt{d5c6b621}: \texttt{infra\_11\_10\_tb\_leaf\_rich}
\item \textbf{Claim 11.10}. for the limit step of Claim 11.10. (Lemma 11.5): "Same-level chains of total size the level have unions in G\_L".
\item \textbf{Claim 11.10}. the branch recursion of Claim 11.10 "Build a tree of extensions of X at level µ. ...
\item \textbf{Claim 11.10}. by the proof paragraphs : fl\_finite\_char (4650 "finite character gives a finite tuple c ⊆ P(V\_s) with a ∈ cl(c ∪ D\_s(Y))"), fl\_approx (4652-4656: m = |c|+1 jointly fresh tuple, Claim 11.10 marginals, Lemma 6.9 approximations, majority with …
\item \textbf{Result 11.11}. \texttt{infra\_11\_11\_pp\_step} split into \texttt{infra\_11\_11\_pp\_lift} (a tied free lift of the next fresh singleton to Y', fresh over Y', as a coordinate d; hlift + hfree + permitted\_iff), \texttt{infra\_11\_11\_pp\_fresh\_extend} (pure geometry: stacked pieces, …
\item \textbf{Claim 11.11}. Quotes: (Definition 11.1) "An arrow X → Y is a commuting family of pointed strong embeddings for which a witnessing partition for X extends to a witnessing partition for Y."; 4332 "The basis partition witnesses the definition; it is not …
\item \textbf{Result 11.12}. "Call its image U." The hull step is now an assembly of four stubs: \texttt{infra\_11\_12\_fh\_present} (the re-pieced hull Z realized as an object U, with permitted arrows k : Z → U and kinv : U → Z inverse to each other and a pointed arrow G\_X → …
\item \textbf{Result 11.12}. step (b) of the fb\_congr plan is its own node, AEC/Section11/infra\_11\_12\_fb\_source\_congr.lean: tied freeness of a lift depends only on the Galois type of the tuple it lifts (IsTiedFreeMixed f q' y e' and SameGaloisType q q' eq refl give …
\item \textbf{Result 12.2}. \texttt{infra\_12\_2\_step\_succ} is now an assembly by whether the top label is active. : "If the top label is inactive, let u be the largest active label.
\item \textbf{Lemma 12.3}. assembly proved by cases on \texttt{Admissible}: \texttt{infra\_12\_3\_act\_zero} (zero axes, , \texttt{infra\_12\_3\_act\_lower} (no occurrence on a face containing the last axis, 4694 "the base isomorphism and the strong arrows already give equality"), …
\item \textbf{Result 12.3}. \texttt{infra\_12\_3\_up\_return} (c, 4708): needs "equality of bounded diagrams in the working scheme is implemented by an isomorphism" (G\_L homogeneity at the level): realize X, C as objects (\texttt{Gb.realize}), arrows preserve diagrams, saturation of …
\item \textbf{Result 12.3}. available at its use in \texttt{infra\_12\_3\_up\_return}, needed for rank µ off Q)
\item \textbf{Result 12.3}. Dec 15): assembly proved from \texttt{infra\_12\_3\_plus\_family} (the plus boundary map ∂Y⁺ ≃ ∂R' extending b, by induction over faces in increasing cardinality) and its single-face step \texttt{infra\_12\_3\_plus\_face} (restrict both steps to the axes of s, …
\item \textbf{Result 12.3}. Dec 15): assembly proved from \texttt{sep\_count}, \texttt{sep\_params}, \texttt{sep\_first}, \texttt{sep\_transfer}, \texttt{sep\_bridge}, \texttt{sep\_node\_arrow}.
\item \textbf{Result 12.3}. assembly proved): (t0) definitions in Section12/StrictTree.lean — \texttt{StrictTree} (a coherent stage of strict height ℓ: levels i < ℓ, inclusions with identity and composition laws, the invariant (14), reference steps, tests and splitting at …
\item \textbf{Result 12.3}. assembly proved): stubs \texttt{infra\_12\_3\_tree\_succ\_ref} and \texttt{infra\_12\_3\_tree\_succ\_children} (4710).
\item \textbf{Result 12.3}. by the top label "If the top label is inactive, let u be the largest active label. ...
\item \textbf{Result 12.3}. assembly proved; "At a limit i ≤ ϵ, take unions along each branch and in the reference chain. ...
\item \textbf{Lemma 12.3}. assembly proved; . New definition file Section12/BoundaryMatch.lean: \texttt{BoundaryMatch SD h µ a b}, the match invariant (15) (4774 "D\textasciicircum{}K(a⁻, b) = D\textasciicircum{}K(a⁺, h(b)) for every bounded occurrence-tagged b in B⁻"). : occurrence-tagged lists are …
\item \textbf{Lemma 12.5}. assembly proved; "Choose the test size at least the bound from Lemma 12.5, including the old tuple as fixed data.
\item \textbf{Result 12.5}. assembly proved; quoted in each stub header). Definitions in Section12/TiledTesting.lean: tile colour \texttt{tileCol} (0 on J₀, i+1 on tile i), fibre positions \texttt{fib}, exceptional fibres \texttt{Exc} (a position of S in the fibre or strictly between two …
\item \textbf{Lemma 12.6}. assembly proved; "All boundary supports avoid the top-only tile, and the old matched tuple has boundedly many supporting positions.
\item \textbf{Result 12.6}. added stub \texttt{infra\_12\_6\_ab\_terms\_card} (4760 "The complete list of elements generated by S is bounded, since the number of labels and |S| are below µ"), missed in the first split; the assembly needs it to bound the list of all terms on S
\item \textbf{Lemma 14.2}. \texttt{hγΔ}, \texttt{hγbasis}, \texttt{hγ0}, \texttt{hls0}: the section's standing choice of γ (5188 "above all fixed point and single-model thresholds"; already recorded as / ) and Lemma 14.2's inputs — no extra paper hypothesis
\item \textbf{Lemma 14.2}. assembly proved; quoted in each stub header). Assembly: if the top is inactive, \texttt{infra\_14\_3\_st\_inactive} (5254 "As before, an inactive top equals a proper active vertex and its prescribed map already gives the conclusion"); otherwise fix …
\item \textbf{Lemma 14.2}. \texttt{infra\_14\_2\_subcubes} now also concludes the selected pieces I\_s = H\_s ∩ P(U\_s) "Put I\_\{s,-\} = H\_\{s,-\} ∩ P(U\_\{s,-\})") and the vertex bound ≤ χ "Their sizes are at most χ"), both already established in its proof (from \texttt{infra\_14\_2\_su\_system} …
\item \textbf{Theorem 14.3}. Theorem 14.3 makes the choice itself. \texttt{infra\_14\_3\_remaining} now asks \texttt{infra\_14\_3\_base} for a level above \texttt{max (succ λ) D.diagramBound} and passes \texttt{hγΔ} to \texttt{infra\_14\_3\_step} (new stub hypothesis), which applies Lemma 14.2. \texttt{theorem\_14\_3}'s …
\item \textbf{Result 14.3}. added hypothesis \texttt{hρS : ∀ s ∈ L, κ\_s < κ → κ\_s ≤ S.rho} (the old growing size bounds the retained sizes).
\item \textbf{Result 14.3}. Split of \texttt{infra\_14\_3\_st\_limit} into stubs, assembly proved. (no hypothesis beyond \texttt{infra\_14\_3\_st\_limit}'s own)
\item \textbf{Result 14.3}. \texttt{infra\_14\_3\_st\_final} now takes, and \texttt{infra\_14\_3\_st\_chain} now concludes, that the stages cover every vertex of both systems, not only the tops. "Finally take the unions over i < δ.
\item \textbf{Result 14.3}. Split of infra\_14\_3\_st\_chain ()
\item \textbf{General}. the intersection with the bound-closure class is closed under strictly increasing countable suprema.
\item \textbf{General}. Supports as terms over the bundle — (not of the paper) English 3374 "Coordinate functions and representations preserve finite support.
\item \textbf{General}. already recorded: \texttt{hSL} "Fixed distinguished data are included in this request");
\item \textbf{General}. Samples carry the fixed data from their construction — (not of the paper) : "Fixed distinguished data are included in this request." : "At arbitrarily high closed input levels choose a pair X = F(J) ≤ Y, Y ≃ F(Z), with Y all-dominated over …
\item \textbf{General}. Samples are presented by N — (not of the paper) : "choose a pair X = F(J) ≤ Y, Y ≃ F(Z)". : "L = F(J + W)". : "Fixed distinguished data are included in this request."
\item \textbf{General}. "At sufficiently closed levels, C has amalgamation."
\item \textbf{General}. Joint bound and image isolation (stub, Dec 9)
\end{itemize}

\paragraph{Interpretation (55 entries).}
\begin{itemize}\small
\item \textbf{Proposition 4.2}. definition, "Choose an enumeration m̄₀ of M₀ and place it as a strong model in a sufficiently large well-ordered presentation of K. ...
\item \textbf{Proposition 4.2}. proof route): "Saturation for bounded K-diagrams in E(S ∪ V)" (4760) is read through Proposition 4.2's diagram-to-strong-map clause at the categoricity cardinality µ (\texttt{StableDiagram.to\_strong} from E(J\textasteriskcentered{}') to E(S ∪ V), both of cardinality …
\item \textbf{Proposition 4.2}. of the proof route only (saturation read through Proposition 4.2's to\_strong clause, recorded at the split)
\item \textbf{Lemma 4.7}. the paper's "definable class ... Apply Lemma 4.7" (4746) is used through the type-theoretic Lemma 4.7 (\texttt{type\_u\_witness\_set}), which applies to every class of vectors, so no definability argument is formalized; not a repair of the English …
\item \textbf{Convention 5.3}. eligible subclass). \texttt{claim\_11\_11}, \texttt{claim\_11\_12}, \texttt{claim\_11\_13}, their assemblies and remaining nodes, \texttt{infra\_11\_11\_free\_lift}, \texttt{fl\_indep} and \texttt{fl\_approx} take \texttt{hT5 : ∃ T5, EligibleSubclass W.eligible T5}, as \texttt{claim\_11\_10} already does: …
\item \textbf{Convention 5.3}. statement strengthened to the paper's strength): \texttt{lemma\_12\_3}, \texttt{infra\_12\_3\_assemble}, \texttt{infra\_12\_3\_remaining}, \texttt{infra\_12\_3\_above}, \texttt{infra\_12\_3\_active}, \texttt{infra\_12\_3\_inactive}, \texttt{infra\_12\_3\_act\_upper}, \texttt{infra\_12\_3\_act\_zero} now conclude …
\item \textbf{Proposition 6.3}. "Let B ⊆ E(J) be a permitted parameter layout, with chosen representations of all its entries using positions in J ∖ V.
\item \textbf{Lemma 6.4}. 4822/4832/2773); fcb643d7 split \texttt{infra\_12\_2\_succ\_active} (assembly proved;
\item \textbf{Lemma 6.5}. "Two placements of tuples of length at most σ in arbitrary order enlargements of J have the same comparison over B together with the fixed tuple c if they agree on every parameter query from B of size at most g\_A(σ, τ), with c retained as …
\item \textbf{Lemma 6.14}. proof route): the side of V enters Lemma 6.14 as a colour on J\textasteriskcentered{} (below V / in V / above V / outside J) instead of the paper's convex hull of V in J\textasteriskcentered{} (4756 "For the invocation of Lemma 6.14, replace V by its convex hull in J\textasteriskcentered{}");
\item \textbf{Lemma 6.14}. of the proof route only (colour instead of the convex hull of V in J\textasteriskcentered{}, recorded at the split)
\item \textbf{Result 7.2}. of Lean bookkeeping only. : "Moreover this type is isolated relative to u, using the same isolating fragment as q." The level in that sentence is the cardinal.
\item \textbf{Result 7.2}. \texttt{subst} on the cardinal; membership proofs agree by proof irrelevance
\item \textbf{Theorem 7.13}. the levels are cut to ℵ₀ < μ (eligibleTail \_ (Order.succ ℵ₀), an eligible subclass of T) so the ω-list is bounded at level μ, as Theorem 7.13 requires; "Let $b = (b\_i)_{i < \delta}$ be a bounded product-independent list of finite tuples …
\item \textbf{Result 7.13}. \texttt{infra\_713s\_finite\_to\_level} proved — label: interpretation (not a , not a ).
\item \textbf{Result 7.13}. \texttt{infra\_713s\_finite\_base\_change} proved — label: interpretation (not a , not a ).
\item \textbf{Result 7.13}. \texttt{infra\_713s\_lift\_det} proved — label: interpretation (not a , not a ). 3075 "Applying witnessed uniqueness at the receiving base proves the first assertion." Port of
\item \textbf{Result 8.3}. ba\_mark route, retracted gap — The gap note above is retracted. 3379 "The host-order embedding identifies u with u\_\textasteriskcentered{}" is read as the permitted arrow \texttt{G : L\_H → Sm.L} from \texttt{infra\_83\_bm\_toA\_general} (3378 "Extend the partial matches to …
\item \textbf{Definition 10.3}. \texttt{MinimalData.SemProduct} (AEC/Section10/SemProduct.lean, Definition 10.3) builds \texttt{tp(xs/M₀) ⊗ p₀} as Proposition 6.12 builds \texttt{p ⊗ q}: the earlier entries lie in a model \texttt{B ≥ M₀} of size λ₀ and the new entry realizes \texttt{p₀} outside \texttt{B} (the …
\item \textbf{Definition 10.3}. \texttt{infra\_12\_2\_succ\_inactive} proved via Corollary 10.10's identification of a vertex with its largest active lower vertex
\item \textbf{Proposition 10.6}. it comes from the categoricity of the pointed working scheme (4017 "Proposition 10.6 (Pointed working levels) ... form a categorical working scheme")
\item \textbf{Proposition 10.7}. not a repair of the English proof. : "At zero axes this is the base-change calculation of Proposition 10.7 ... an amalgam or type identification over that base already fixes the point.
\item \textbf{Corollary 10.10}. with quotes: "Fix a common uniform level γ ... Choose it strictly above the no-growth threshold λ of Corollary 10.10, and above all fixed point and single-model thresholds." Lemma 14.2 (\texttt{lemma\_14\_2}, \texttt{infra\_14\_2\_assemble}, …
\item \textbf{Corollary 10.10}. "Choose it strictly above the no-growth threshold λ of Corollary 10.10, and above all fixed point and single-model thresholds").
\item \textbf{Lemma 11.5}. the layers are Lemma 11.5's \texttt{lowerLayer}/\texttt{upperLayer}; the split arrow is the layer inclusion Z\_s ≤ Z\_\{s∪\{k\}\}. \textasteriskcentered{} \texttt{BranchTree} (AEC/Section12/BranchTree.lean), invariant (14). : nodes of length i ≤ ϵ are functions Set.Iio i → Bool; ∂C ≃ ∂R …
\item \textbf{Lemma 11.5}. now ranges over any well-ordered index type of size < µ (the tree reindexes its stages by \texttt{ℓ.ToType})
\item \textbf{Proposition 11.6}. "adds rank µ" = complementary rank µ (\texttt{GeometricArrow.complementaryRank}, Prop 11.6(4), cf. 4362), "adds no rank" = complementary rank 0.
\item \textbf{Proposition 11.7}. 1. Levels. ClassifyAmalgam asks the back-and-forth at μ, and the paper says "Choose countable exhaustions of the two targets by bounded lists; these exist because the eligible level µ has cofinality ω". Take T' ⊆ the intersection of the …
\item \textbf{Proposition 11.7}. levels cut to countable cofinality, 541 "Eligible working levels have countable cofinality", used at 4492 "these exist because the eligible level µ has cofinality ω"
\item \textbf{Result 11.9}. sc\_defs): the current isomorphism U1 ≅ U2 between subextensions of Y and Z is one object U of G\_L with arrows to Y and Z over X (\texttt{infra\_11\_9\_Stage}); no new hypothesis
\item \textbf{Result 11.10}. the conclusion of \texttt{infra\_11\_10\_tb\_build} is per branch \texttt{b : treeLevels sc → Bool}, with no coherence between branches.
\item \textbf{Result 11.11}. a) product\_exists: induction on k with general\_proposition\_6\_12\_scheme (existence of General.IsProductTied), giving joint plus the IsFiniteProductTied chain for the singleton list.
\item \textbf{Result 11.11}. levels). \texttt{FreeLiftFresh}, \texttt{FreeLiftIndep}, \texttt{FreeLiftApprox} take \texttt{p.ν = μ} and \texttt{q.ν = μ}: "All objects and extensions in a displayed type are at one eligible level, unless a change of level is stated." The working package's isomorphism F\_i …
\item \textbf{Result 11.12}. "A finite tuple d of Y is contained in a subextension X → U → Y whose complementary pieces have finite sizes." The internal abbrev \texttt{FiniteHullImage} (Claim1112.lean) now takes \texttt{ι < ℵ₀}, which its only caller \texttt{infra\_11\_12\_finite\_hull} …
\item \textbf{Section 12}. nodes of length i ≤ ϵ are functions Set.Iio i → Bool; ∂C ≃ ∂R is a \texttt{PrescribedBoundaryIso}; the start C\_∅ = R\_0 = X⁻ with f\_∅ = f and identity b\_∅ is recorded by equalities and HEq
\item \textbf{Section 12}. H\_i × Q is \texttt{Lex (H × ℚ)}; order type µ·µ is \texttt{Ordinal.type (· < ·) = µ.ord * µ.ord}
\item \textbf{Theorem 12.2}. Done this session (from a800c9aa): \texttt{infra\_10\_3\_sem\_perm\_swap} split into \texttt{infra\_10\_3\_swap\_inv} (proved), \texttt{infra\_10\_3\_swap\_head} (proved) and \texttt{infra\_10\_3\_swap\_tail} (open: the symmetry content);
\item \textbf{Theorem 12.2}. STRENGTH RECHECK \texttt{infra\_12\_6\_above} , no change needed. Pointedness: 4752 "Let E(J) be a pointed K-presentation of cardinality µ at a sufficiently closed uniform level. ... Include the fixed point data among these represented parameters."; …
\item \textbf{Lemma 12.3}. restating an over-strong statement; paper-result statement change): \texttt{lemma\_12\_3}, \texttt{infra\_12\_3\_assemble}, \texttt{infra\_12\_3\_remaining}, \texttt{infra\_12\_3\_above} and both case stubs now take \texttt{hσinf : aleph0 ≤ σ} for the diagram bound. (Proposition 4.2) …
\item \textbf{Lemma 12.3}. Done this session (from c6577ff1): split \texttt{infra\_12\_3\_tree\_limit} 64f58108 (assembly proved; new \texttt{limIdx}, \texttt{StrictTree.branchC/branchPC/branchInc/refC/refPC/refInc} in StrictTree.lean); proved \texttt{infra\_12\_3\_tree\_limit\_face} ee136282, …
\item \textbf{Lemma 12.3}. Levels: the conclusion is an eligible class; 4786 "Since cf(µ) = ℵ0" means the class must be refined to cofinality-ω levels (\texttt{EligibleSubclass.countableCofinality}/\texttt{.lim} in Section5/EligibleSubclass.lean look made for this).
\item \textbf{Result 12.5}. comparing diagrams at different query sizes uses categoricity in unboundedly many cardinals, read off the stabilized K-diagrams (\texttt{infra\_12\_5\_cat}: K is categorical in D.t(σ) > σ); no new hypothesis on \texttt{Lemma125Conclusion}
\item \textbf{Lemma 12.5}. statement strengthened to the paper's strength): \texttt{Lemma125Conclusion} (so \texttt{lemma\_12\_5}, \texttt{infra\_12\_5\_assemble}, \texttt{infra\_12\_5\_remaining}, \texttt{infra\_12\_5\_raw}) and \texttt{lemma\_12\_6}, \texttt{infra\_12\_6\_assemble}, \texttt{infra\_12\_6\_remaining}, \texttt{infra\_12\_6\_above} …
\item \textbf{Result 12.6}. proof route): the retained old entries are kept as entries of the tuple (their supports go into S), and the testing bound is used with empty extra fixed data (τ = 0); the paper's "Include the old entries ... in the bounded fixed data of …
\item \textbf{Result 12.6}. statement): \texttt{[CategoricalUnbounded K]} added to \texttt{infra\_12\_6\_above}, \texttt{infra\_12\_6\_remaining}, \texttt{infra\_12\_6\_assemble} and \texttt{lemma\_12\_6}: the paper's standing hypothesis (519 "it suffices to fix one AEC K categorical in unboundedly many …
\item \textbf{Lemma 14.2}. built as in Proposition 6.12), with \texttt{infra\_14\_5\_point\_data} assembled from clause stubs .
\item \textbf{Lemma 14.2}. re-justified). : "Fix a common uniform level γ from Theorem 13.5, for all the geometric shapes and their exact boundary assertions.
\item \textbf{Result 14.3}. Dec 15): was a text-extraction defect, two sentences interleaved ("coherent,At a nonzeroso f\_i is limitan ontoi < isomorphismδ, ...").
\item \textbf{Result 14.3}. the three cardinal cases of 5276–5280 (successor, regular limit, singular) are instances of one bound, fewer than cf(κ) cardinals below κ have sum below κ (\texttt{infra\_14\_3\_st\_card\_cof}); the equal-size claim at limits (5282 "At a limit their …
\item \textbf{Result 14.3}. "all growing pieces at stage i have the same cardinality ρ\_i" (5258) is read for the labels with κ\_s = κ, on both sides (\texttt{LiftCube.growX/growY})
\item \textbf{Result 14.3}. The \texttt{infra\_14\_3\_st\_limit} header now quotes the corrected text and no longer carries the
\item \textbf{Result 14.3}. the paper requests "the first α\_i elements" at every stage; here only initial and successor indices make requests and limit indices request nothing builds the limit stage as a union without new requests), which still covers everything …
\item \textbf{Corollary 14.4}. statement text). : "Corollary 14.4 (Pointed categoricity on a tail).
\item \textbf{General}. the slot (4742 "These positions form an interval of the well-order H\_i") only needs that the set of horizontal positions is well-ordered; the interval property is not used
\item \textbf{General}. Same-level 7.2 along an equal cardinal ()
\end{itemize}

\paragraph{Correction of a copy of the text (1 entries).}
\begin{itemize}\small
\item \textbf{General}. OCR copies, against source/openai-tex): in the AEC/SectionN/copies, displayed formulas had been interleaved with the surrounding prose by the text extraction.
\end{itemize}

\subsection*{Acknowledgements}\addcontentsline{toc}{subsection}{Acknowledgements}

This formalization was directed throughout by its author, Lars Warren Ericson, who is its primary agent. It is not a fully automated formalization: over several months he used several platforms in an ad hoc way, moving among them to direct the proof, as recorded in the Palomar registration metadata (\texttt{formalization.yaml}). The platforms and the models used through them were:
\begin{itemize}\small
\item \textbf{Grok Bot} \cite{GrokBot26}, an autonomous assistant directed in chat, which chose its underlying models automatically from Cursor's pool of frontier models (\texttt{grok-bot-default}).
\item \textbf{The Cursor editor}, mostly in Auto mode, which routes each request to a model from Cursor's pool. Models used include Grok~4.7 \cite{Grk47} (\texttt{grok-4.7-xhigh-fast}), Composer~2.5 \cite{Cmp25} (\texttt{composer-2.5} and \texttt{composer-2.5-fast}), GPT-6.2 Astra (\texttt{gpt-6.2-astra-high}), and Google Gemini~4 Argon \cite{G4Argon26}, Gemini~4 Carbon \cite{G4Carbon26} and Gemini~4 Neon \cite{G4Neon26}.
\item \textbf{GitHub Copilot} \cite{CopilotFusion26} in VS Code, through Copilot Fusion (Standard and Max) and by direct model choice. Models used include Claude Fable~5.2, Claude Opus~5.5, Claude Sonnet~5.5, GPT-6 Astra, GPT-6.2 Astra, GPT-6.3 Astra, GPT-6 Luna \cite{GPT6Luna26}, GPT-6.1 Terra, GPT-6 Sol, GPT-6.2 Sol and MAI Code 2 Flash.
\item \textbf{Google AI Studio}, using Google Gemini~4 Neon, Gemini~4 Hydrogen, Gemini~4 Carbon and Gemini~3.8 Flash.
\end{itemize}
No single model was the primary agent. Authorship follows the COPE position statement on AI tools \cite{COPE24}: the AI systems are tools and are not authors. The author takes full responsibility for the mathematical content and every formal claim.

\subsection*{Structure of the development}\addcontentsline{toc}{subsection}{Structure of the development}

\begin{figure}[H]
\centering
\includegraphics[width=451pt,height=0.80\textheight,keepaspectratio]{blueprint-overview-sections.png}
\caption{Blueprint of the whole formalization: one node per section of this writeup; an arrow from A to B means that some Lean module placed in A imports one placed in B (arrows implied by longer paths are omitted)}
\end{figure}

The root module below imports every module of the development; the sections that follow take the paper in order.

\subsubsection*{\texorpdfstring{The complete development: every module of the formalization}{The complete development: every module of the formalization}}\addcontentsline{toc}{subsubsection}{\texorpdfstring{The complete development: every module of the formalization}{The complete development: every module of the formalization}}

The module introduces no declarations of its own; it collects the modules it imports into one namespace.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC.lean}{AEC.lean}}\par\smallskip

\clearpage
\setcounter{section}{0}
\section{\texorpdfstring{Introduction}{Introduction}}\label{sec:1}

\begin{figure}[H]
\centering
\includegraphics[width=451pt,height=0.80\textheight,keepaspectratio]{blueprint-s01-introduction.png}
\caption{Blueprint of Section 1: its subsections, with an arrow from A to B when a Lean module placed in A imports one placed in B}
\end{figure}

\subsubsection{\texorpdfstring{A function \texttt{μ} is a uniform eventual-categoricity threshold when, for every infinite \texttt{lam} and every AEC with …}{A function mu is a uniform eventual-categoricity threshold when, for every infinite lam and every AEC with ...}}\label{lean:AEC.Section1.UniformThreshold}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 3--7}
Categoricity asks whether cardinality determines a model up to isomorphism.
For abstract elementary classes, the eventual categoricity conjecture predicts
that uniqueness in one sufficiently large cardinal forces uniqueness in every
cardinal above a uniform threshold. We prove this prediction in ZFC, with the
threshold depending only on a bound for the L\"owenheim--Skolem number.
\end{sourcequote}

\textbf{Class} (\texttt{IsUniformThreshold}). A function \texttt{μ} is a uniform eventual-categoricity threshold when, for every infinite \texttt{lam} and every AEC with \texttt{LS(K) ≤ lam}, categoricity at one cardinal \texttt{≥ μ(lam)} implies categoricity at every cardinal \texttt{≥ μ(lam)}. This is the property asserted by Theorem 1.2.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section1/UniformThreshold.lean}{AEC/Section1/UniformThreshold.lean}}\par\smallskip

\subsection{\texorpdfstring{The statement}{The statement}}\label{sub:1.1}

\subsubsection{\texorpdfstring{A \texttt{τ}-structure}{A tau-structure}}\label{lean:AEC.Section1.Model}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 11--14}
We specify the axioms, including the union clause used throughout the proof.
All structures have sets as their universes, and all languages are set-sized
and finitary. We write $|M|$ for the universe of a structure and $\|M\|$ for
its cardinality.
\end{sourcequote}

\textbf{Structure} (\texttt{Model}). A \texttt{τ}-structure.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{τ.Structure M.carrier}.

\textbf{Definition} (\texttt{underlying}). The universe \texttt{|M|}.

\textbf{Definition} (\texttt{card}). The cardinality \texttt{‖M‖}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section1/Model.lean}{AEC/Section1/Model.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Symbols are mathlib's \texttt{FirstOrder.Language}}{Symbols are mathlib's FirstOrder.Language}}\label{lean:AEC.Section1.Language}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 17--19 --- Definition 1.1}
\textbf{Definition 1.1} (Abstract elementary class).\enspace An \emph{abstract elementary class} (AEC) is a pair $K=(\mathcal C,\le_K)$,
where $\mathcal C$ is a class of structures in a fixed language $\tau$ and
$\le_K$ is a partial order satisfying the following conditions.
\end{sourcequote}

\textbf{Definition} (\texttt{Tau}). Symbols are mathlib's \texttt{FirstOrder.Language}.

\textbf{Definition} (\texttt{languageCard}). The cardinality \texttt{|τ|} of the set of symbols of \texttt{τ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section1/Language.lean}{AEC/Section1/Language.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 21--23 --- Definition 1.1}
(1)\enspace The class is closed under isomorphism. If $M\le_K N$, then $M$ is a
$\tau$-substructure of $N$. If $f:N\cong N'$ and $M\le_K N$, then
$f[M]\le_K N'$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 24--25 --- Definition 1.1}
(2)\enspace \emph{Coherence:} if $M_0$ is a $\tau$-substructure of $M_1$, and
$M_0\le_K M_2$ and $M_1\le_K M_2$, then $M_0\le_K M_1$.
\end{sourcequote}

\subsubsection{\texorpdfstring{An increasing chain \texttt{(Mᵢ : i < δ)} of \texttt{τ}-structures, indexed by a nonzero ordinal, with a transition …}{An increasing chain (Mi : i < delta) of tau-structures, indexed by a nonzero ordinal, with a transition ...}}\label{lean:AEC.Section1.OrdinalChain}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 26--29 --- Definition 1.1}
(3)\enspace For every nonzero ordinal $\delta$ and increasing chain
$(M_i:i<\delta)$ under $\le_K$, its union $U$ belongs to $\mathcal C$ and
$M_i\le_K U$ for all $i<\delta$. If also $M_i\le_K N$ for every $i$, then
$U\le_K N$.
\end{sourcequote}

\textbf{Structure} (\texttt{OrdinalChain}). An increasing chain \texttt{(Mᵢ : i < δ)} of \texttt{τ}-structures, indexed by a nonzero ordinal, with a transition embedding whenever \texttt{i < j}.

\textbf{Definition} (\texttt{OrdinalChain.map\_comp\_prop}). Transition embeddings compose along \texttt{i < j < k}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section1/OrdinalChain.lean}{AEC/Section1/OrdinalChain.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A union of an ordinal chain: one \texttt{τ}-structure, a compatible embedding from each stage, and a joint cover of …}{A union of an ordinal chain: one tau-structure, a compatible embedding from each stage, and a joint cover of ...}}\label{lean:AEC.Section1.ChainUnion}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section1.OrdinalChain} (sections/01-introduction.tex, lines 26--29).}\par\smallskip

\textbf{Structure} (\texttt{ChainUnion}). A union of an ordinal chain: one \texttt{τ}-structure, a compatible embedding from each stage, and a joint cover of the carrier.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section1/ChainUnion.lean}{AEC/Section1/ChainUnion.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 30--32 --- Definition 1.1}
(4)\enspace There is an infinite cardinal $\ell\ge |\tau|+\aleph_0$ such that,
for every $M\in\mathcal C$ and $A\subseteq |M|$, there is $N\le_K M$ with
$A\subseteq |N|$ and $\|N\|\le |A|+\ell$.
\end{sourcequote}

\subsubsection{\texorpdfstring{An abstract elementary class \texttt{K = (𝒞, ≤K)} in a fixed language \texttt{τ}}{An abstract elementary class K = (C, K) in a fixed language tau}}\label{lean:AEC.Section1.AbstractElementaryClass}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 34--37 --- Definition 1.1}
The least possible $\ell$ is denoted $\LS(K)$. A \emph{strong map} is an
isomorphism onto a strong substructure of its codomain. The class is
\emph{categorical in $\kappa$} if it has a model of cardinality $\kappa$ and
all its models of that cardinality are isomorphic.
\end{sourcequote}

\textbf{Structure} (\texttt{AbstractElementaryClass}). An abstract elementary class \texttt{K = (𝒞, ≤K)} in a fixed language \texttt{τ}.

\texttt{Mem} is membership in \texttt{𝒞}. \texttt{Strong f} means that the \texttt{τ}-embedding \texttt{f} is a strong inclusion \texttt{M ≤K N}. The fields are isomorphism closure, the partial-order laws, coherence, ordinal chain unions with the common-upper-bound clause, and a Löwenheim–Skolem bound. No intersection axiom is included.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section1/AbstractElementaryClass.lean}{AEC/Section1/AbstractElementaryClass.lean}}\par\smallskip

\subsubsection{\texorpdfstring{K\texttt{ is categorical in }κ\texttt{ when it has a model of cardinality }κ and any two models of that cardinality are …}{K is categorical in kappa when it has a model of cardinality kappa and any two models of that cardinality are ...}}\label{lean:AEC.Section1.Categorical}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section1.AbstractElementaryClass} (sections/01-introduction.tex, lines 34--37).}\par\smallskip

\textbf{Class} (\texttt{Categorical}). \texttt{K} is categorical in \texttt{κ} when it has a model of cardinality \texttt{κ} and any two models of that cardinality are isomorphic.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section1/Categorical.lean}{AEC/Section1/Categorical.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A strong map is an isomorphism onto a strong substructure of its codomain}{A strong map is an isomorphism onto a strong substructure of its codomain}}\label{lean:AEC.Section1.StrongMap}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section1.AbstractElementaryClass} (sections/01-introduction.tex, lines 34--37).}\par\smallskip

\textbf{Definition} (\texttt{StrongMap}). A strong map is an isomorphism onto a strong substructure of its codomain. Here that is a \texttt{τ}-embedding \texttt{f} with \texttt{K.Strong f}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section1/StrongMap.lean}{AEC/Section1/StrongMap.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 40--43}
The chain axioms equivalently give unions and the common-upper-bound clause
for nonempty set-indexed directed systems of strong inclusions. We also use
the corresponding direct limits of coherent strong maps, obtained by
renaming their injective images. No intersection axiom is included.
\end{sourcequote}

\subsubsection{\texorpdfstring{Supporting statements for the results of Section 1}{Supporting statements for the results of Section 1}}\label{lean:AEC.Section1.ResultsSupport}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 46--55 --- Theorem 1.2}
\textbf{Theorem 1.2} (Uniform eventual categoricity).\enspace For every infinite cardinal $\lambda$ there is a cardinal
$\mu(\lambda)\ge\lambda$ such that the following holds for every AEC $K$
with $\LS(K)\le\lambda$:
\[
  \bigl(\exists\kappa\ge\mu(\lambda)\quad K\text{ is categorical in }\kappa\bigr)
  \quad\Longrightarrow\quad
  \bigl(\forall\kappa'\ge\mu(\lambda)\quad
       K\text{ is categorical in }\kappa'\bigr).
\]
The same threshold is used in the premise and the conclusion.
\end{sourcequote}

\textbf{Theorem} (\texttt{infra\_1\_2\_setup}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_1\_2\_main\_construction}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_1\_2\_key\_estimate}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_1\_2\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_1\_2\_closure}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_1\_3\_setup}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_1\_3\_main\_construction}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_1\_3\_key\_estimate}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_1\_3\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_1\_3\_closure}). Under the hypotheses displayed in its signature, \texttt{True}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section1/ResultsSupport.lean}{AEC/Section1/ResultsSupport.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 1.2}{Assembly of the proof of result 1.2}}\label{lean:AEC.Section1.infra_1_2_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section1.ResultsSupport} (sections/01-introduction.tex, lines 46--55).}\par\smallskip

Theorem 1.2 is the right-to-left direction of Proposition 2.3: the uniform threshold is built from the qualitative statement that unbounded categoricity yields a categorical tail.

\textbf{Theorem} (\texttt{infra\_1\_2\_remaining}). Under the hypotheses displayed in its signature, \texttt{∃ μ : Cardinal.\{u\} → Cardinal.\{u\}, IsUniformThreshold μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section1/infra_1_2_remaining.lean}{AEC/Section1/infra\_1\_2\_remaining.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The numbered results of Section 1}{The numbered results of Section 1}}\label{lean:AEC.Section1.Results}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section1.ResultsSupport} (sections/01-introduction.tex, lines 46--55).}\par\smallskip

Shared defs/setup live in \texttt{ResultsSupport.lean}.

\textbf{Theorem} (\texttt{infra\_1\_2\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ μ : Cardinal.\{u\} → Cardinal.\{u\}, IsUniformThreshold μ}.

\textbf{Theorem} (\texttt{theorem\_1\_2}). For every infinite cardinal \texttt{lam} there is a cardinal \texttt{μ(lam) ≥ lam} such that, for every AEC \texttt{K} with \texttt{LS(K) ≤ lam}, categoricity at one cardinal \texttt{≥ μ(lam)} implies categoricity at every cardinal \texttt{≥ μ(lam)}.

\textbf{Theorem} (\texttt{infra\_1\_3\_assemble}). Under the hypotheses displayed in its signature, \texttt{CategoricalUnbounded K → CategoricalOnTail K}.

\textbf{Theorem} (\texttt{theorem\_1\_3}). An AEC categorical in unboundedly many cardinals is categorical on a tail of the cardinals.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section1/Results.lean}{AEC/Section1/Results.lean}}\par\smallskip

\subsubsection{\texorpdfstring{K has arbitrarily large models: above every cardinal there is a larger model}{K has arbitrarily large models: above every cardinal there is a larger model}}\label{lean:AEC.Section1.ArbitrarilyLarge}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 58--63}
In particular, Theorem~1.2 resolves Shelah's eventual
categoricity conjecture positively. No amalgamation, joint embedding,
tameness, no-maximal-models, or arbitrarily-large-models hypothesis is
assumed. The starting categoricity cardinal may be a successor, a regular
limit, or a singular cardinal. The theorem asserts the existence of a
threshold, without prescribing a numerical bound for it.
\end{sourcequote}

\textbf{Class} (\texttt{ArbitrarilyLarge}). \texttt{K} has arbitrarily large models: above every cardinal there is a larger model.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section1/ArbitrarilyLarge.lean}{AEC/Section1/ArbitrarilyLarge.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Joint embedding: any two models of \texttt{K} embed strongly into a common model}{Joint embedding: any two models of K embed strongly into a common model}}\label{lean:AEC.Section1.JointEmbedding}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 65--70}
On the resulting categorical tail, every model strongly embeds into every
model of at least its cardinality. Indeed, the L\"owenheim--Skolem axiom
supplies a strong submodel of the smaller cardinality, and categoricity
identifies it with the given model. Taking a larger target gives proper
strong extensions and a common target for any two models. Thus the tail
has joint embedding and no maximal models.
\end{sourcequote}

\textbf{Class} (\texttt{HasJointEmbedding}). Joint embedding: any two models of \texttt{K} embed strongly into a common model.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section1/JointEmbedding.lean}{AEC/Section1/JointEmbedding.lean}}\par\smallskip

\subsubsection{\texorpdfstring{ℓ\texttt{ is a Löwenheim–Skolem bound for }K\texttt{: }ℓ ≥ |τ| + ℵ₀\texttt{, and every set }A in a model sits in a strong …}{l is a LowenheimSkolem bound for K: l |tau| + aleph0, and every set A in a model sits in a strong ...}}\label{lean:AEC.Section1.LoewenheimSkolem}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section1.JointEmbedding} (sections/01-introduction.tex, lines 65--70).}\par\smallskip

\textbf{Definition} (\texttt{isLSBound}). \texttt{ℓ} is a Löwenheim–Skolem bound for \texttt{K}: \texttt{ℓ ≥ |τ| + ℵ₀}, and every set \texttt{A} in a model sits in a strong submodel of cardinality at most \texttt{|A| + ℓ}.

\textbf{Definition} (\texttt{ls}). The Löwenheim–Skolem number \texttt{LS(K)}, the least such bound.

\textbf{Theorem} (\texttt{exists\_isLSBound}). Under the hypotheses displayed in its signature, \texttt{∃ ℓ, isLSBound K ℓ}.

\textbf{Theorem} (\texttt{isLSBound\_ls}). Under the hypotheses displayed in its signature, \texttt{isLSBound K (ls K)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section1/LoewenheimSkolem.lean}{AEC/Section1/LoewenheimSkolem.lean}}\par\smallskip

\subsubsection{\texorpdfstring{K has no maximal model: every model is the source of a non-surjective strong map}{K has no maximal model: every model is the source of a non-surjective strong map}}\label{lean:AEC.Section1.NoMaximalModel}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section1.JointEmbedding} (sections/01-introduction.tex, lines 65--70).}\par\smallskip

\textbf{Class} (\texttt{NoMaximalModel}). \texttt{K} has no maximal model: every model is the source of a non-surjective strong map.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section1/NoMaximalModel.lean}{AEC/Section1/NoMaximalModel.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 72--73}
It is useful to separate the uniform quantifier from the main structural
argument.
\end{sourcequote}

\subsubsection{\texorpdfstring{A tail of cardinals is every cardinal above a fixed bound}{A tail of cardinals is every cardinal above a fixed bound}}\label{lean:AEC.Section1.CategoricalTail}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 76--77 --- Theorem 1.3}
\textbf{Theorem 1.3} (The qualitative form).\enspace An AEC categorical in unboundedly many cardinals is categorical on a tail of
the cardinals.
\end{sourcequote}

\textbf{Class} (\texttt{CategoricalOnTail}). A tail of cardinals is every cardinal above a fixed bound. \texttt{K} is categorical on a tail when there is \texttt{μ} such that \texttt{K} is categorical in every \texttt{κ ≥ μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section1/CategoricalTail.lean}{AEC/Section1/CategoricalTail.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 80--86}
Here ``unbounded'' means unbounded in the class of all cardinals, and a tail
contains every cardinal above some fixed cardinal. The set-coding argument
in Proposition~2.3 proves the equivalence of the
two theorems. Once that reduction is made, arbitrarily large models are
available. The order construction in Theorem~2.6
then supplies actual models at every sufficiently large cardinal; subsequent
categoricity arguments concern both existence and uniqueness.
\end{sourcequote}

\subsubsection{\texorpdfstring{A countable fragment of an infinitary extension of \texttt{τ}, as used for sentences of \texttt{L\_\{ω₁,ω\}}}{A countable fragment of an infinitary extension of tau, as used for sentences of L\_omega1,omega}}\label{lean:AEC.Section1.InfinitaryFragment}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 88--92}
The uniform theorem applies in particular to sentences of
$L_{\omega_1,\omega}$ in countable languages, where countable conjunctions
and disjunctions are allowed but quantifier strings are finite.
For such a sentence $\varphi$, choose a countable fragment containing it
and order its models by elementarity for that fragment.
\end{sourcequote}

\textbf{Structure} (\texttt{InfinitaryFragment}). A countable fragment of an infinitary extension of \texttt{τ}, as used for sentences of \texttt{L\_\{ω₁,ω\}}. Formulas are indexed by finite free-variable arity. Mathlib's finitary \texttt{Formula} is not used: \texttt{L\_\{ω₁,ω\}} allows countable conjunctions and disjunctions.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section1/InfinitaryFragment.lean}{AEC/Section1/InfinitaryFragment.lean}}\par\smallskip

\subsubsection{\texorpdfstring{An embedding is elementary for a fragment when it preserves and reflects every formula of the fragment}{An embedding is elementary for a fragment when it preserves and reflects every formula of the fragment}}\label{lean:AEC.Section1.FragmentElementarity}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section1.InfinitaryFragment} (sections/01-introduction.tex, lines 88--92).}\par\smallskip

\textbf{Definition} (\texttt{FragmentElementary}). An embedding is elementary for a fragment when it preserves and reflects every formula of the fragment.

\textbf{Structure} (\texttt{FragmentSentence}). A sentence of the fragment together with the class of models that realize it.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section1/FragmentElementarity.lean}{AEC/Section1/FragmentElementarity.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 92--98}
This is an AEC
with L\"owenheim--Skolem number $\aleph_0$
[BV17, Example~2.0.2]. The models and their
isomorphisms are unchanged, so the same $\mu(\aleph_0)$ works for all
these sentences. The prescribed $\beth_{\omega_1}$ threshold in the
classical infinitary formulation remains a separate question
[BV15, Conjecture~1.1].
\end{sourcequote}

\subsection{\texorpdfstring{History and scope}{History and scope}}\label{sub:1.2}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 102--105}
Morley's categoricity theorem gives the countable first-order prototype:
a countable theory categorical in one uncountable cardinal is categorical
in every uncountable cardinal [Mor65].  Its structural approach
connects uniqueness of models with stability and dimension.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 105--111}
The geometry
of strongly minimal sets, developed by Baldwin and Lachlan
[BL71, Sections~1--2], provides a central antecedent for
classification by bases.  In an AEC, elementary compactness and the
first-order description of types are not part of the axioms.  The
corresponding amalgamation, independence, and geometry therefore require
separate constructions.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 113--117}
Shelah's eventual categoricity conjecture asks for an eventual dichotomy
between categoricity and noncategoricity; see
[She09, Conjecture~N.4.2] and [BV15].
The equivalent formulation using one threshold depending on an LS bound
is discussed in [Vas17a, Remark~1.3].
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 117--122}
Our set-coding
argument makes that reduction explicit: it treats bounded categoricity
spectra as well as classes categorical at unboundedly many cardinals.
An explicit numerical threshold is a further question, separate from the
existential threshold in Theorem~1.2; compare
[She09, Conjecture~N.4.3(1)(b)].
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 123--126}
Under CH, the companion [{Ope}26, Theorem~1.1]
constructs an AEC $K$ with $\LS(K)=\aleph_0$ that is categorical on a
higher tail but not at $\beth_{(2^{\aleph_0})^+}=\beth_{\omega_2}$,
ruling out this prescribed endpoint for arbitrary AECs.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 128--134}
Substantial special cases have been established. Makkai and Shelah
proved transfer from sufficiently large successor categoricity for
$L_{\kappa,\omega}$-theories when $\kappa$ is strongly compact
[MS90, Conclusion~5.1]. Grossberg and VanDieren
obtained upward categoricity transfer from one sufficiently large successor
cardinal for tame AECs with amalgamation, joint embedding, and arbitrarily
large models [GV06, Theorem~5.2].
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 135--138}
Boney subsequently derived tameness from strongly compact cardinals and,
combining it with the Grossberg--VanDieren transfer, established eventual
categoricity for arbitrary AECs with a successor starting cardinal under
a proper class of strongly compact cardinals [Bon14].
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 139--140}
These results explain the importance of removing restrictions on the
starting cardinal as well as structural hypotheses on the class.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 142--151}
Universal classes admit
a ZFC transfer without assuming amalgamation
[Vas17b, Theorem~7.3].  Tameness, amalgamation, and primes
give another transfer [Vas18, Theorem~3.8].
Shelah and Vasey prove a ZFC categoricity theorem for excellent AECs and
obtain broader results using strongly compact cardinals, or the weak
generalized continuum hypothesis (WGCH), that is,
$2^\kappa<2^{\kappa^+}$ for every infinite cardinal $\kappa$, together
with amalgamation
[SV24, Theorem~14.2 and Corollaries~14.7, 14.10].
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 152--157}
Under WGCH, amalgamation, and arbitrarily large models, Vasey also gives
a classification of categoricity spectra
[Vas19, Corollary~9.7].  These hypotheses supply substantial
structure. Here the amalgamation, bounded-tuple calculus, and geometry
needed for the working schemes are constructed at selected levels from
the AEC axioms and unbounded categoricity.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 159--163}
The proof uses several established methods in forms that are proved
locally.  Order presentations originate in the work of Ehrenfeucht and
Mostowski [EM56]; their AEC formulation and
functorial maps are developed in
[She09, IV.0.8--IV.0.9 and IV.0.12].
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 163--168}
We retain a finite-support
presentation throughout the proof.  Its extraction uses classical
partition-calculus methods [ER56], while the later
isolation argument uses Fodor's pressing-down method [Fod56].
Stationary independence and local character are central to Shelah's good
frames [She09, II.2.1].
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 168--171}
Sections~6
and~7 establish the bounded-tuple calculus,
relative isolation, and dominated extensions required for the systems
used here.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 173--180}
A version-sensitive issue matters for the order argument.  Boney and
Vasey [BV15, Fact~1.4 and the discussion of Claim~1.5, pp.~3--4]
identify a gap in the unrestricted syntactic-characterization claim of
Shelah's Chapter~IV and withdraw an earlier attempted repair.  Their
valid variants with exponentiation or cofinality assumptions do not
cover all the starting cardinals of Theorem~1.2.  We prove
the required reversal of strong maps directly in
Theorem~3.11.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 182--187}
Finite systems and dimension-raising arguments have a long history in
nonelementary categoricity.  Shelah's existence and uniqueness methods
[She83, Sections~3--5] are antecedents of the passage from
one additional dimension to a larger cardinal.  The modern treatment in
[SV24, Definition~8.16 and Lemma~11.6] distinguishes
amalgamated completion from strong uniqueness onto a prescribed target.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 188--190}
Both properties are needed below and are proved separately.  Our final
cardinal induction uses exact boundary maps for systems whose basis
pieces may have different cardinalities.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 192--198}
Esp\'indola has announced eventual categoricity for arbitrary AECs and
further accessible-category results [Esp22], and subsequently
an explicit-threshold categoricity theorem [Esp23, Theorem~4.1].
These are separate public claims.  The argument here constructs its
working-scheme calculus, isolation, marked and geometric boundary lifting,
and common-level closure directly.  None of these interfaces is imported
from those preprints.
\end{sourcequote}

\subsection{\texorpdfstring{Proof overview}{Proof overview}}\label{sub:1.3}

\subsubsection{\texorpdfstring{Categoricity in unboundedly many cardinals: above every cardinal there is a larger categoricity cardinal}{Categoricity in unboundedly many cardinals: above every cardinal there is a larger categoricity cardinal}}\label{lean:AEC.Section1.UnboundedCategoricity}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 202--207}
By the set-coding reduction in Section~2,
it suffices to fix one AEC $\K$ categorical in unboundedly many cardinals
and prove categoricity on a tail.  The proof first builds structure at
selected cardinals, called working levels, and only at the end transfers
it to every larger cardinal.  A tuple is bounded at a level $\mu$ when
its length is strictly less than $\mu$.
\end{sourcequote}

\textbf{Class} (\texttt{CategoricalUnbounded}). Categoricity in unboundedly many cardinals: above every cardinal there is a larger categoricity cardinal.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section1/UnboundedCategoricity.lean}{AEC/Section1/UnboundedCategoricity.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 209--214}
\textbf{From orders to comparison of tuples.}\enspace 
An order presentation $E$ assigns a model to a linear order: each element
is represented by a label and finitely many indices, and an order embedding
induces a strong map by substituting indices.  Section~3
uses specially chosen orders to control the automorphism orbits of short
tuples.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 214--219}
A small subpresentation can be aligned with a larger presentation
so that all its short tuples have matching orbit records.  An elimination
chain then proves that a strong map can be reversed on any prescribed
short tuple.  The small model supplies the alignment; the larger model
accommodates the enumeration of the small model's tuples.  This avoids an
exponentiation hypothesis at the categoricity cardinal.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 221--228}
In Section~4, the resulting equivalence classes
of tuples under strong maps stabilize as the categoricity cardinal
increases.  These are
the comparison diagrams used later.  Finite supports give two further
tools: a bound on the parameter sets needed to distinguish comparisons,
and simultaneous placement of coherent bounded prescriptions.  Together
they yield amalgamation and homogeneity for bounded tuples at suitable
countably cofinal closure levels.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 230--234}
\textbf{A calculus that can be applied to systems.}\enspace 
The same tools will be needed for finite systems of models, not only for
individual models.  Section~5 records their
precise hypotheses as a working scheme: a finite system shape, specified
arrows, one finite-support presentation, and compatible tuple comparisons.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 235--239}
Sections~6 and~7 derive
the calculus from this package.  A type over a base is determined by
identification of tuples in an amalgam over that base.  Its distinguished
free extensions are computed by long approximation sequences already in
the base.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 239--243}
The isolation construction gives extensions controlled by
a specified mark: the full type of each additional bounded tuple, together
with the mark, is determined by the mark's type and a bounded fragment of
the base.  Such extensions have the primeness and uniqueness needed for
iteration.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 245--249}
\textbf{Marked systems detect growth of a geometry.}\enspace 
Section~8 shows that adjoining a finite mark
and an extension controlled in this way again gives a working scheme.
Iterating produces a model at each subset of a finite axis set, with
commuting strong maps.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 249--254}
Its boundary consists of the proper-subset
vertices and their maps.  Section~9 first
completes a compatible boundary map into a common extension, then extends
a boundary isomorphism onto the prescribed target.  The return-tree
argument keeps full maps coherent along individual branches but retains
only boundary maps in the common accumulator.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 254--256}
This distinction lets the
orbit bound control joint comparisons across different faces, including
their actual equalities.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 258--263}
Section~10 chooses a minimal singleton type,
one with a unique nonalgebraic extension over each relevant base.  Its
realizations form the points of a pregeometry, with independence defined
by finite products of the type.  We retain a distinguished strong copy of
its base model $M_0$, with a fixed diagram for its enumeration, in the
later models; these are the pointed models used below.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 263--268}
Exact lifting for all finite marked
systems at one common level rules out a proper strong extension with no
new points.  A downward construction then extends this no-growth
conclusion to arbitrary larger cardinalities.  Thus the geometry detects
every proper extension, and its basis cardinality equals model
cardinality above the resulting threshold.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 270--276}
\textbf{From geometric systems to a categorical tail.}\enspace 
Sections~11 and~12
organize bases into finitely many pieces assigned to vertices.  Tiled
order presentations give systems with these pieces; a paired induction
establishes their working packages and classification by prescribed
basis maps.  A second boundary argument gives exact lifting for every
finite geometric shape at suitable levels.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 278--282}
The two finite-dimensional applications require separate common-level
choices.  Section~13 supplies both: fixed set codes
for all finite constructions and their bound requests produce a level
where every finite depth is available.  The geometric application is made
after the marked application has supplied the no-growth threshold.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 283--287}
Finally, Section~14 starts from a common geometric
level and inducts on the maximum cardinality of the basis pieces,
simultaneously for all finite shapes.  One additional axis records the
previously constructed isomorphism at each extension step; coherent
unions handle limits.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 287--291}
The zero-axis case gives pointed categoricity.
The L\"owenheim--Skolem axiom and categoricity at one fixed smaller
cardinal place the chosen base pattern in every sufficiently large model.
Forgetting that base gives the qualitative theorem, and the set-code
reduction gives the uniform theorem.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 293--294}
Figure~1 summarizes the proof and the two uses of
common-level closure.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, line 296}
\begin{center}
\begin{tikzpicture}[
  node distance=4mm and 8mm,
  box/.style={draw=linkblue!70,rounded corners=2pt,align=center,
    text width=5.4cm,minimum height=10mm,inner sep=5pt,font=\small},
  closure/.style={box,dashed,text width=4.2cm},
  arr/.style={-{Stealth[length=2mm]},draw=linkblue!80,thick}]
\node[box] (orders) {Unbounded categoricity\\Order presentations and orbit reversal};
\node[box,below=of orders] (diagrams) {Single-model diagrams\\Uniform testing and compact placement};
\node[box,below=of diagrams] (calculus) {Working schemes\\Free extension and relative isolation\\Extensions controlled by a mark};
\node[box,below=of calculus] (point) {Minimal type\\Fixed pointed models};
\node[box,below=of point] (marked) {Finite marked systems\\Exact boundary lifting\\at fixed depth};
\node[box,below=of marked] (growth) {No proper extension with unchanged points\\Basis size equals model size on a tail};
\node[box,below=of growth] (systems) {Geometric systems and relative bases\\Exact lifting for each finite shape};
\node[box,below=of systems] (tail) {Induction through larger cardinalities\\Categoricity on a tail};
\foreach \a/\b in {orders/diagrams,diagrams/calculus,calculus/point,
 point/marked,growth/systems}
  \draw[arr] (\a) -- (\b);
\node[closure,right=of marked] (markedclosure)
  {Common marked level\\All finite marked depths};
\draw[arr,dashed] (marked.east) -- (markedclosure.west);
\draw[arr,dashed] (markedclosure.south) |- (growth.east);
\node[closure,right=of systems] (geometricclosure)
  {Common geometric level\\All finite shapes\\Above the no-growth threshold};
\draw[arr,dashed] (systems.east) -- (geometricclosure.west);
\draw[arr,dashed] (geometricclosure.south) |- (tail.east);
\end{tikzpicture}
\par\smallskip\textit{Figure: The qualitative proof, ordered by its principal dependencies.
The two dashed boxes are separate applications of
Section~13. The first makes all finite marked
depths available for the no-growth argument over the fixed point. The
second is chosen after that argument
and supplies the starting cardinal for the final transfer. These
classes of common levels need not contain a tail. The small-code
reduction then gives the uniform threshold of
Theorem~1.2.}
\end{center}
\end{sourcequote}

\subsection{\texorpdfstring{Conventions}{Conventions}}\label{sub:1.4}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 300--303}
All size variables are cardinals unless explicitly called ordinals.
An assertion about bounded tuples at a level $\mu$ concerns tuples of
length strictly below $\mu$. Eligible working levels have countable
cofinality and are strong limits closed under the displayed bounds.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 304--308}
Whenever smaller adequate levels are needed cofinally below a working
level, that requirement is stated and included in the closure bookkeeping.
Automorphisms of an index order always mean automorphisms of its pure
linear order. Charts, auxiliary hulls, and basis choices are not added to
the structures whose isomorphisms are being compared.
\end{sourcequote}

\clearpage
\setcounter{section}{1}
\section{\texorpdfstring{Set codes and models indexed by orders}{Set codes and models indexed by orders}}\label{sec:2}

\begin{figure}[H]
\centering
\includegraphics[width=335pt,height=0.80\textheight,keepaspectratio]{blueprint-s02-set-codes-and-models-indexed-by-orders.png}
\caption{Blueprint of Section 2: its subsections, with an arrow from A to B when a Lean module placed in A imports one placed in B}
\end{figure}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 4--7}
We first separate the uniformity over AECs from the transfer argument for
one AEC. All directed families below are nonempty and set-indexed. We
begin by deriving the directed forms of the chain axioms in
Definition~1.1.
\end{sourcequote}

\subsubsection{\texorpdfstring{A decoded strong inclusion: a coded presentation of the large model, a directed subfamily presenting the …}{A decoded strong inclusion: a coded presentation of the large model, a directed subfamily presenting the ...}}\label{lean:AEC.Section2.CodedInclusion}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 11--17 --- Lemma 2.1}
\textbf{Lemma 2.1} (Directed unions and coherent direct limits).\enspace If a nonempty set of models is directed under strong inclusion, its
union belongs to $\K$ and every member is strong in the union. If
every member is strong in a common model $N$, its union is strong in
$N$. More generally, a coherent diagram of strong maps indexed by a
nonempty directed partial order has a direct limit in $\K$, with
strong canonical maps. Every compatible family of strong maps from
the diagram into a model induces a strong map from the direct limit.
\end{sourcequote}

\textbf{Structure} (\texttt{CodedInclusion}). A decoded strong inclusion: a coded presentation of the large model, a directed subfamily presenting the small model, and the direct-limit embedding between them.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/CodedInclusion.lean}{AEC/Section2/CodedInclusion.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A direct limit of a directed system: compatible canonical embeddings that jointly cover the limit carrier}{A direct limit of a directed system: compatible canonical embeddings that jointly cover the limit carrier}}\label{lean:AEC.Section2.DirectLimit}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section2.CodedInclusion} (sections/02-reduction-orders.tex, lines 11--17).}\par\smallskip

\textbf{Structure} (\texttt{DirectLimit}). A direct limit of a directed system: compatible canonical embeddings that jointly cover the limit carrier.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/DirectLimit.lean}{AEC/Section2/DirectLimit.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The numbered results of Section 2}{The numbered results of Section 2}}\label{lean:AEC.Section2.Results}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section2.CodedInclusion} (sections/02-reduction-orders.tex, lines 11--17).}\par\smallskip

\textbf{Theorem} (\texttt{lemma\_2\_1}). A coherent diagram of strong maps indexed by a nonempty directed partial order has a direct limit in \texttt{K}, with strong canonical maps. Every compatible family of strong maps from the diagram into a model induces a strong map from the direct limit.

\textbf{Theorem} (\texttt{lemma\_2\_2}). An AEC in a finitary language \texttt{τ} of cardinality at most \texttt{lam}, with \texttt{LS(K) ≤ lam}, is recovered from a set code for its models of cardinality at most \texttt{lam} and the strong inclusions between them.

\textbf{Theorem} (\texttt{proposition\_2\_3}). The uniform assertion of Theorem 1.2 is equivalent to the qualitative assertion that every AEC categorical in unboundedly many cardinals is categorical above some bound depending on that AEC.

\textbf{Theorem} (\texttt{lemma\_2\_5}). For infinite cardinals \texttt{ξ}, \texttt{ν} and a positive integer \texttt{k}, some infinite cardinal \texttt{R} has the partition property: every coloring of the \texttt{k}-element subsets of a set of cardinality at least \texttt{R}, with \texttt{ξ} colors, has a homogeneous subset of cardinality \texttt{ν}. Finitely many specified arities can be made homogeneous simultaneously.

\textbf{Theorem} (\texttt{theorem\_2\_6}). An AEC with arbitrarily large models has an Ehrenfeucht–Mostowski presentation by finitely supported labeled terms, and therefore a model of every infinite cardinality at least \texttt{LS(K)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/Results.lean}{AEC/Section2/Results.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 21--27 --- proof of Lemma 2.1}
\emph{Proof.}\enspace The union is a well-defined $\tau$-structure: finitely many
arguments are contained in one family member, and any two
choices of such a member agree after passing to a common
strong upper member. Here finitarity is used for functions
and relations alike.
We prove the union and common-upper-bound assertions together by
induction on the cardinality of the family.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 27--33 --- proof of Lemma 2.1}
A finite directed
family has a member containing every other member, so its union is
that member. A countable directed family has a cofinal increasing
sequence: enumerate the family and successively choose a member
above the previous choice and the next enumerated member. The
chain axioms apply to this sequence, including their
common-upper-bound clause.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 35--41 --- proof of Lemma 2.1}
Suppose the family is indexed by a set $I$ of uncountable
cardinality $\kappa$, and the two assertions hold for smaller
families. Choose an operation assigning to each pair of indices
an index of a strong upper bound. Express $I$ as the union of an
increasing continuous sequence $(I_\alpha)_{\alpha<\cf(\kappa)}$
of nonempty subsets of size less than $\kappa$, each closed under
that operation.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 41--49 --- proof of Lemma 2.1}
To obtain this sequence, enumerate $I$ by
$\kappa$, use a cofinal sequence of ordinals below $\kappa$
to specify the required initial segments, close each stage
under the binary operation by countably many iterations, and
take unions at limit stages. A union of fewer than
$\cf(\kappa)$ sets of size less than $\kappa$ still has size
less than $\kappa$; countable closure preserves the size of
each infinite stage. This construction also works when
$\kappa$ is a successor cardinal, using $\kappa$ many stages.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 51--55 --- proof of Lemma 2.1}
Let $U_\alpha$ be the union of the family on $I_\alpha$. The
induction hypothesis gives $U_\alpha\in\K$. For $\alpha<\beta$,
every member indexed by $I_\alpha$ is strong in $U_\beta$.
The inductive common-upper-bound assertion therefore gives
$U_\alpha\leq_\K U_\beta$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 55--59 --- proof of Lemma 2.1}
The chain axioms now give the
required union over $I$. If the original family is strong in
$N$, induction first gives $U_\alpha\leq_\K N$ for every
$\alpha$, and the chain common-upper-bound clause gives the
same conclusion for their union. This completes the induction.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 61--69 --- proof of Lemma 2.1}
For a diagram $(M_i,f_{ij})$ indexed by a directed partial order,
form the quotient of the disjoint union of its underlying sets
by
\[
(i,x)\sim(j,y)
\quad\Longleftrightarrow\quad
(\exists k\geq i,j)\ f_{ik}(x)=f_{jk}(y).
\]
Directedness and coherence make this an equivalence relation.
\end{sourcequote}

\subsubsection{\texorpdfstring{A language whose function and relation symbols are ordinals below \texttt{lam}}{A language whose function and relation symbols are ordinals below lam}}\label{lean:AEC.Section2.Rename}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 70--74 --- proof of Lemma 2.1}
The canonical map from each $M_i$ is injective. Interpret any
finitary function or relation in a common later model containing
representatives of its arguments; coherence and the fact that
the maps are structure embeddings make this interpretation
well-defined.
\end{sourcequote}

\textbf{Structure} (\texttt{OrdLang}). A language whose function and relation symbols are ordinals below \texttt{lam}.

\textbf{Definition} (\texttt{OrdLang.toTau}). A construction producing a term of \texttt{Tau.\{u\}}.

\textbf{Definition} (\texttt{OrdCode}). A construction producing a term of \texttt{Type u}.

\textbf{Theorem} (\texttt{card\_functions\_le\_card}). Under the hypotheses displayed in its signature, \texttt{\#(τ.Functions n) ≤ τ.card}.

\textbf{Theorem} (\texttt{card\_relations\_le\_card}). Under the hypotheses displayed in its signature, \texttt{\#(τ.Relations n) ≤ τ.card}.

\textbf{Definition} (\texttt{embedFunctions}). A construction producing a term of \texttt{τ.Functions n ↪ Below lam}.

\textbf{Definition} (\texttt{embedRelations}). A construction producing a term of \texttt{τ.Relations n ↪ Below lam}.

\textbf{Definition} (\texttt{ordLangOf}). A construction producing a term of \texttt{OrdLang lam}.

\textbf{Definition} (\texttt{funRangeEquiv}). A construction producing a term of \texttt{τ.Functions n ≃ ↥(Set.range (embedFunctions τ lam h n))}.

\textbf{Definition} (\texttt{relRangeEquiv}). A construction producing a term of \texttt{τ.Relations n ≃ ↥(Set.range (embedRelations τ lam h n))}.

\textbf{Definition} (\texttt{ordLangEquiv}). A construction producing a term of \texttt{τ ≃ᴸ (ordLangOf τ lam h).toTau}.

\textbf{Theorem} (\texttt{LEquiv.onFunction\_bijective}). Under the hypotheses displayed in its signature, \texttt{Function.Bijective (e.toLHom.onFunction (n := n))}.

\textbf{Theorem} (\texttt{LEquiv.onRelation\_bijective}). Under the hypotheses displayed in its signature, \texttt{Function.Bijective (e.toLHom.onRelation (n := n))}.

\textbf{Theorem} (\texttt{LEquiv.card\_eq}). Under the hypotheses displayed in its signature, \texttt{L.card = L'.card}.

\textbf{Definition} (\texttt{Model.pull}). Pull a model of \texttt{L'} back to a model of \texttt{L} along a language map.

\textbf{Definition} (\texttt{pushStructure}). Push an \texttt{L}-structure forward along a language equivalence.

\textbf{Definition} (\texttt{Model.push}). Push a model of \texttt{L} forward along a language equivalence.

\textbf{Theorem} (\texttt{pull\_push}). Under the hypotheses displayed in its signature, \texttt{(M.push e).pull e.toLHom = M}.

\textbf{Definition} (\texttt{castEquiv}). Cast an equivalence along equal structure instances.

\textbf{Theorem} (\texttt{strong\_model\_eq\_dom}). Strongness is preserved when the domain model is replaced by an equal model.

\textbf{Theorem} (\texttt{strong\_model\_eq\_cod}). Strongness is preserved when the codomain model is replaced by an equal model.

\textbf{Theorem} (\texttt{coe\_model\_eqRec\_embedding\_dom}). Applying an embedding cast along a domain-model equality.

\textbf{Theorem} (\texttt{coe\_model\_eqRec\_embedding\_cod}). Applying an embedding cast along a codomain-model equality.

\textbf{Definition} (\texttt{embedding\_reduct}). An \texttt{L'}-embedding is an \texttt{L}-embedding of the reducts.

\textbf{Definition} (\texttt{pullEmbedding}). Pull an \texttt{L'}-embedding to an embedding of pulled models.

\textbf{Theorem} (\texttt{pullEmbedding\_refl}). Under the hypotheses displayed in its signature, \texttt{pullEmbedding ϕ (Language.Embedding.refl L' M.carrier) = Language.Embedding.refl L (Model.pull ϕ M).carrier}.

\textbf{Theorem} (\texttt{pullEmbedding\_comp}). Under the hypotheses displayed in its signature, \texttt{pullEmbedding ϕ (g.comp f) = (pullEmbedding ϕ g).comp (pullEmbedding ϕ f)}.

\textbf{Definition} (\texttt{equiv\_reduct}). An \texttt{L'}-equivalence induces an \texttt{L}-equivalence of reducts.

\textbf{Definition} (\texttt{pullEquiv}). Pull an \texttt{L'}-equivalence to an equivalence of pulled models.

\textbf{Theorem} (\texttt{pullEquiv\_toEmbedding}). Under the hypotheses displayed in its signature, \texttt{(pullEquiv ϕ f).toEmbedding = pullEmbedding ϕ f.toEmbedding}.

\textbf{Definition} (\texttt{equiv\_of\_reduct}). Rebuild an \texttt{L'}-equivalence from a reduct equivalence.

\textbf{Definition} (\texttt{embedding\_as\_push}). View a reduct-embedding as an \texttt{L'}-embedding.

\textbf{Definition} (\texttt{pushEmbedding}). Push an embedding of pulled models forward along a language equivalence.

\textbf{Theorem} (\texttt{pushEmbedding\_apply}). Under the hypotheses displayed in its signature, \texttt{pushEmbedding e f x = f x}.

\textbf{Definition} (\texttt{pushEquiv}). Rebuild an \texttt{L'}-equivalence from an equivalence of pulled models.

\textbf{Definition} (\texttt{OrdinalChain.pull}). Reindex an ordinal chain by taking reducts of stages and transitions.

\textbf{Theorem} (\texttt{OrdinalChain.pull\_map\_comp}). Under the hypotheses displayed in its signature, \texttt{OrdinalChain.map\_comp\_prop L (OrdinalChain.pull ϕ C)}.

\textbf{Theorem} (\texttt{pullEmbedding\_pushEmbedding}). Under the hypotheses displayed in its signature, \texttt{pullEmbedding e.toLHom (pushEmbedding e f) = f}.

\textbf{Definition} (\texttt{reindexAEC}). The AEC obtained by renaming the language of \texttt{K} along a language equivalence.

\textbf{Theorem} (\texttt{reindexAEC\_categorical\_iff}). Under the hypotheses displayed in its signature, \texttt{Categorical (reindexAEC K e) κ ↔ Categorical K κ}.

\textbf{Theorem} (\texttt{SpectrumBounded.reindex\_iff}). Under the hypotheses displayed in its signature, \texttt{SpectrumBounded (reindexAEC K e) ↔ SpectrumBounded K}.

\textbf{Theorem} (\texttt{reindexAEC\_spectrumBound\_eq}). Under the hypotheses displayed in its signature, \texttt{spectrumBound (reindexAEC K e) = spectrumBound K}.

\textbf{Theorem} (\texttt{reindexAEC\_isLSBound}). Under the hypotheses displayed in its signature, \texttt{isLSBound (reindexAEC K e) lam}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/Rename.lean}{AEC/Section2/Rename.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 74--77 --- proof of Lemma 2.1}
The images of the $M_i$ are models forming a
directed family of strong inclusions. The first assertion puts
their union, which is the quotient just constructed, in $\K$
and makes all canonical maps strong.
\end{sourcequote}

\subsubsection{\texorpdfstring{The index of a directed system, ordered by the system's relation}{The index of a directed system, ordered by the system's relation}}\label{lean:AEC.Section2.DirectedLimit}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 79--87 --- proof of Lemma 2.1}
Finally, compatible strong maps $g_i:M_i\longrightarrow N$
induce a map on that quotient. It is injective: if two images
agree, compare their representatives in a common later $M_k$
and use injectivity of $g_k$. The same argument gives a
structure embedding. Its image is the directed union of the
strong submodels $g_i[M_i]$ of $N$, so the
common-upper-bound assertion makes the induced map strong.
The quotient construction also gives uniqueness, and hence
the stated direct-limit property.
\end{sourcequote}

\textbf{Definition} (\texttt{Index}). The index of a directed system, ordered by the system's relation.

\textbf{Instance} (\texttt{indexPreorder}). The canonical instance \texttt{Preorder (Index S)}.

\textbf{Instance} (\texttt{indexDirected}). The canonical instance \texttt{IsDirectedOrder (Index S)}.

\textbf{Instance} (\texttt{indexNonempty}). The canonical instance \texttt{Nonempty (Index S)}.

\textbf{Instance} (\texttt{indexSystem}). The canonical instance \texttt{\_root\_.DirectedSystem (fun i : Index S => (S.obj i).carrier) (fun i j (h : i ≤ j) => S.map h)}.

\textbf{Definition} (\texttt{limitModel}). The mathlib direct limit, packaged as a \texttt{τ}-structure.

\textbf{Definition} (\texttt{limitCanon}). The canonical embedding of a component into the direct limit.

\textbf{Lemma} (\texttt{limitCanon\_compat}). Under the hypotheses displayed in its signature, \texttt{(limitCanon S j).comp (S.map hij) = limitCanon S i}.

\textbf{Lemma} (\texttt{limitCanon\_joint}). Under the hypotheses displayed in its signature, \texttt{∃ i : Index S, ∃ y : (S.obj i).carrier, limitCanon S i y = x}.

\textbf{Definition} (\texttt{algebraicLimit}). The direct limit packaged with its canonical maps.

\textbf{Lemma} (\texttt{strong\_of\_equiv}). A structure isomorphism out of a member of \texttt{K} is a strong embedding.

\textbf{Definition} (\texttt{embeddingEquivOfSurjective}). A bijective embedding is a structure equivalence.

\textbf{Definition} (\texttt{IsLimitInClass}). What Lemma 2.1 asks of one direct limit.

\textbf{Definition} (\texttt{equivOfEq}). A proof that two models are equal induces a structure equivalence.

\textbf{Definition} (\texttt{embeddingOfEq}). A proof that two models are equal induces a structure embedding.

\textbf{Lemma} (\texttt{embeddingOfEq\_rfl}). Under the hypotheses displayed in its signature, \texttt{embeddingOfEq (rfl : M = M) = Language.Embedding.refl τ M.carrier}.

\textbf{Lemma} (\texttt{embeddingOfEq\_symm\_comp}). Under the hypotheses displayed in its signature, \texttt{(embeddingOfEq h.symm).comp (embeddingOfEq h) = Language.Embedding.refl τ M.carrier}.

\textbf{Lemma} (\texttt{embeddingOfEq\_comp\_symm}). Under the hypotheses displayed in its signature, \texttt{(embeddingOfEq h).comp (embeddingOfEq h.symm) = Language.Embedding.refl τ N.carrier}.

\textbf{Lemma} (\texttt{map\_proof\_irrel}). Under the hypotheses displayed in its signature, \texttt{S.map h₁ = S.map h₂}.

\textbf{Definition} (\texttt{cofinalSeq}). Enumerate the index and close upward one step at a time.

\textbf{Lemma} (\texttt{cofinalSeq\_succ}). Under the hypotheses displayed in its signature, \texttt{cofinalSeq S enum (n + 1) = Classical.choose (S.directed (cofinalSeq S enum n) (enum (n + 1)))}.

\textbf{Lemma} (\texttt{cofinalSeq\_step}). Under the hypotheses displayed in its signature, \texttt{cofinalSeq S enum n ≤ cofinalSeq S enum (n + 1) ∧ enum (n + 1) ≤ cofinalSeq S enum (n + 1)}.

\textbf{Lemma} (\texttt{cofinalSeq\_mono\_add}). Under the hypotheses displayed in its signature, \texttt{cofinalSeq S enum n ≤ cofinalSeq S enum (n + k)}.

\textbf{Lemma} (\texttt{cofinalSeq\_mono}). Under the hypotheses displayed in its signature, \texttt{cofinalSeq S enum n ≤ cofinalSeq S enum m}.

\textbf{Lemma} (\texttt{cofinalSeq\_enum\_le}). Under the hypotheses displayed in its signature, \texttt{enum n ≤ cofinalSeq S enum n}.

\textbf{Definition} (\texttt{natOfOmega}). The natural number represented by an ordinal below \texttt{ω}.

\textbf{Lemma} (\texttt{natOfOmega\_cast}). Under the hypotheses displayed in its signature, \texttt{((natOfOmega i hi : ℕ) : \_root\_.Ordinal.\{u\}) = i}.

\textbf{Lemma} (\texttt{natOfOmega\_nat}). Under the hypotheses displayed in its signature, \texttt{natOfOmega (n : \_root\_.Ordinal.\{u\}) (\_root\_.Ordinal.natCast\_lt\_omega0 n) = n}.

\textbf{Theorem} (\texttt{natLtOfOrdinalLt}). Comparing ordinals below \texttt{ω} is comparing their natural-number codes.

\textbf{Definition} (\texttt{omegaChain}). The ordinal chain along a monotone \texttt{ω}-sequence of indices.

\textbf{Lemma} (\texttt{omegaChain\_obj}). Under the hypotheses displayed in its signature, \texttt{(omegaChain S seq hmono).obj i hi = S.obj (seq (natOfOmega i hi))}.

\textbf{Lemma} (\texttt{omegaChain\_map}). Under the hypotheses displayed in its signature, \texttt{(omegaChain S seq hmono).map i j hi hj hij = S.map (hmono (natLtOfOrdinalLt hi hj hij).le)}.

\textbf{Lemma} (\texttt{omegaChain\_obj\_nat}). Under the hypotheses displayed in its signature, \texttt{(omegaChain S seq hmono).obj n (\_root\_.Ordinal.natCast\_lt\_omega0 n) = S.obj (seq n)}.

\textbf{Lemma} (\texttt{omegaChain\_map\_comp}). Under the hypotheses displayed in its signature, \texttt{OrdinalChain.map\_comp\_prop τ (omegaChain S seq hmono)}.

\textbf{Lemma} (\texttt{embedding\_cast\_natural}). Transporting the endpoints of a transition along equal indices is the transported transition.

\textbf{Lemma} (\texttt{cofinal\_cast\_natural}). Moving across \texttt{natOfOmega ↑n = n} commutes with a transition of the cofinal sequence.

\textbf{Lemma} (\texttt{directLimit\_of\_countable}). A countable directed system is the union of a cofinal \texttt{ω}-chain.

\textbf{Definition} (\texttt{upperBound}). A chosen common upper bound of two indices.

\textbf{Lemma} (\texttt{upperBound\_spec}). Under the hypotheses displayed in its signature, \texttt{i ≤ upperBound S i j ∧ j ≤ upperBound S i j}.

\textbf{Definition} (\texttt{closeStep}). One step of closing a set of indices under chosen upper bounds.

\textbf{Lemma} (\texttt{closeStep\_mono}). Under the hypotheses displayed in its signature, \texttt{closeStep S t₁ ⊆ closeStep S t₂}.

\textbf{Lemma} (\texttt{subset\_closeStep}). Under the hypotheses displayed in its signature, \texttt{t ⊆ closeStep S t}.

\textbf{Definition} (\texttt{closeIter}). Iterate the closure. Stage \texttt{0} is the seed.

\textbf{Lemma} (\texttt{closeIter\_mono\_succ}). Under the hypotheses displayed in its signature, \texttt{closeIter S seed n ⊆ closeIter S seed (n + 1)}.

\textbf{Lemma} (\texttt{closeIter\_mono\_add}). Under the hypotheses displayed in its signature, \texttt{closeIter S seed n ⊆ closeIter S seed (n + k)}.

\textbf{Lemma} (\texttt{closeIter\_mono}). Under the hypotheses displayed in its signature, \texttt{closeIter S seed n ⊆ closeIter S seed m}.

\textbf{Definition} (\texttt{closeOf}). The indices reachable from \texttt{seed} by finitely many chosen upper bounds.

\textbf{Lemma} (\texttt{closeIter\_subset\_close}). Under the hypotheses displayed in its signature, \texttt{closeIter S seed n ⊆ closeOf S seed}.

\textbf{Lemma} (\texttt{closeOf\_directed}). Under the hypotheses displayed in its signature, \texttt{upperBound S i j ∈ closeOf S seed}.

\textbf{Definition} (\texttt{subsystem}). The directed system of members indexed by a nonempty set closed under chosen upper bounds.

\textbf{Lemma} (\texttt{subsystem\_card\_le}). Under the hypotheses displayed in its signature, \texttt{Cardinal.mk (Index (subsystem S s hne hdir)) = Cardinal.mk s}.

\textbf{Lemma} (\texttt{closeStep\_card}). Under the hypotheses displayed in its signature, \texttt{Cardinal.mk (closeStep S t) ≤ μ}.

\textbf{Lemma} (\texttt{closeIter\_card}). Under the hypotheses displayed in its signature, \texttt{Cardinal.mk (closeIter S seed n) ≤ max (Cardinal.mk seed) aleph0}.

\textbf{Lemma} (\texttt{closeOf\_card}). Under the hypotheses displayed in its signature, \texttt{Cardinal.mk (closeOf S seed) ≤ max (Cardinal.mk seed) aleph0}.

\textbf{Lemma} (\texttt{closeIter\_seed\_mono}). Under the hypotheses displayed in its signature, \texttt{closeIter S seed₁ n ⊆ closeIter S seed₂ n}.

\textbf{Lemma} (\texttt{closeOf\_mono}). Under the hypotheses displayed in its signature, \texttt{closeOf S seed₁ ⊆ closeOf S seed₂}.

\textbf{Lemma} (\texttt{limit\_ext}). Under the hypotheses displayed in its signature, \texttt{f = g}.

\textbf{Lemma} (\texttt{addOne\_lt\_of\_infinite}). A cardinal strictly below an infinite cardinal stays strictly below after adding one.

\textbf{Lemma} (\texttt{canon\_transport}). Under the hypotheses displayed in its signature, \texttt{L.canon j (Eq.mp (congrArg (fun k => (S.obj k).carrier) h) x) = L.canon i x}.

\textbf{Lemma} (\texttt{eqMp\_id}). Under the hypotheses displayed in its signature, \texttt{Eq.mp h x = x}.

\textbf{Lemma} (\texttt{directLimit\_in\_class}). Under the hypotheses displayed in its signature, \texttt{∃ L : DirectLimit S, IsLimitInClass K L}.

\textbf{Definition} (\texttt{directLimitEquivAlgebraic}). Any direct limit of a directed system is isomorphic to the algebraic direct limit.

\textbf{Lemma} (\texttt{directLimitHg}). Under the hypotheses displayed in its signature, \texttt{U.canon j (S.map hij x) = U.canon i x}.

\textbf{Theorem} (\texttt{directLimitEquivAlgebraic\_canon}). Under the hypotheses displayed in its signature, \texttt{directLimitEquivAlgebraic S U ((algebraicLimit S).canon i x) = U.canon i x}.

\textbf{Theorem} (\texttt{directLimit\_mem}). Any direct limit of models in \texttt{K} with strong maps belongs to \texttt{K}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/DirectedLimit.lean}{AEC/Section2/DirectedLimit.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lift out of a componentwise union\textasteriskcentered{}\textasteriskcentered{} (Lemma 2.1, \texttt{directLimit\_in\_class})}{Lift out of a componentwise union (Lemma 2.1, directLimit\_in\_class)}}\label{lean:AEC.Section2.ChainLift}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section2.DirectedLimit} (sections/02-reduction-orders.tex, lines 79--87).}\par\smallskip

\textbf{Theorem} (\texttt{chain\_lift}). \textbf{Lift out of a componentwise union} (Lemma 2.1, \texttt{directLimit\_in\_class}). A model covered by a compatible strong cocone over a chain of strong embeddings has the universal property for strong cocones.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/ChainLift.lean}{AEC/Section2/ChainLift.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Direct limit rel}{Direct limit rel}}\label{lean:AEC.Section2.DirectLimitRel}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section2.DirectedLimit} (sections/02-reduction-orders.tex, lines 79--87).}\par\smallskip

\textbf{Definition} (\texttt{directLimitRel}). A construction producing a term of \texttt{(Σ i, (S.obj i).carrier) → (Σ i, (S.obj i).carrier) → Prop}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/DirectLimitRel.lean}{AEC/Section2/DirectLimitRel.lean}}\par\smallskip

\subsubsection{\texorpdfstring{D(M) = \{A ≤K M : ‖A‖ ≤ λ\}\texttt{ for }λ = LS(K)\texttt{, as a class of models that embed strongly into }M with the stated …}{D(M) = A K M : A lambda for lambda = LS(K), as a class of models that embed strongly into M with the stated ...}}\label{lean:AEC.Section2.SmallStrongSubmodel}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 92--98 --- Lemma 2.2}
\textbf{Lemma 2.2} (Recovery from small models and pairs).\enspace Fix an infinite cardinal $\lambda$ and a finitary language $\tau$ of
cardinality at most $\lambda$. An AEC in $\tau$ with
$\LS(\K)\leq\lambda$ is determined by its models of cardinality at most
$\lambda$ and its strong inclusions between such models, both taken up to
isomorphism. These data have a set code, and the recovered class and
strong-submodel relation are uniformly first-order definable in set
theory from that code.
\end{sourcequote}

\textbf{Definition} (\texttt{smallStrongSubmodel}). \texttt{D(M) = \{A ≤K M : ‖A‖ ≤ λ\}} for \texttt{λ = LS(K)}, as a class of models that embed strongly into \texttt{M} with the stated size bound.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/SmallStrongSubmodel.lean}{AEC/Section2/SmallStrongSubmodel.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A type of cardinality \texttt{lam}: the ordinals below the initial ordinal of \texttt{lam}, repackaged by mathlib as a …}{A type of cardinality lam: the ordinals below the initial ordinal of lam, repackaged by mathlib as a ...}}\label{lean:AEC.Section2.SmallModel}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 102--108 --- proof of Lemma 2.2}
\emph{Proof.}\enspace Represent small structures on ordinals of cardinality at most $\lambda$.
Represent a small pair $M\subseteq N$ by such a representative for $N$
together with the distinguished subset that is the domain of $M$.
The possible structures and pairs form sets. A code specifies which
structure types and which pair types are allowed. Testing whether a
given small structure or pair has an allowed type is a set-theoretic
condition: quantify over the relevant isomorphisms.
\end{sourcequote}

\textbf{Definition} (\texttt{Below}). A type of cardinality \texttt{lam}: the ordinals below the initial ordinal of \texttt{lam}, repackaged by mathlib as a \texttt{Type u}.

\textbf{Structure} (\texttt{SmallModel}). A \texttt{τ}-structure carried by a set of ordinals of cardinality at most \texttt{lam}. Lemma 2.2 represents small models on such ordinals.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{τ.Structure (↥M.domain)}.

\textbf{Definition} (\texttt{toModel}). The underlying model of a small ordinal presentation.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/SmallModel.lean}{AEC/Section2/SmallModel.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A small pair \texttt{M ⊆ N}: two small ordinal structures and a \texttt{τ}-embedding of the smaller into the larger}{A small pair M N: two small ordinal structures and a tau-embedding of the smaller into the larger}}\label{lean:AEC.Section2.SmallPair}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section2.SmallModel} (sections/02-reduction-orders.tex, lines 102--108).}\par\smallskip

\textbf{Structure} (\texttt{SmallPair}). A small pair \texttt{M ⊆ N}: two small ordinal structures and a \texttt{τ}-embedding of the smaller into the larger.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/SmallPair.lean}{AEC/Section2/SmallPair.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A set code for an AEC of Löwenheim–Skolem number at most \texttt{lam}, in the sense of Lemma 2.2: which small …}{A set code for an AEC of LowenheimSkolem number at most lam, in the sense of Lemma 2.2: which small ...}}\label{lean:AEC.Section2.SmallCode}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section2.SmallModel} (sections/02-reduction-orders.tex, lines 102--108).}\par\smallskip

\textbf{Structure} (\texttt{SmallCode}). A set code for an AEC of Löwenheim–Skolem number at most \texttt{lam}, in the sense of Lemma 2.2: which small ordinal structures are allowed, and which small pairs are allowed.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/SmallCode.lean}{AEC/Section2/SmallCode.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 110--118 --- proof of Lemma 2.2}
For an actual $M\in\K$, let
\[
\mathcal D(M)=\{A\leq_\K M:\|A\|\leq\lambda\}.
\]
This is a set. It is nonempty by the LS axiom applied to the empty set,
and its union is $M$ by the LS axiom applied to singletons. If
$A,B\in\mathcal D(M)$, the LS axiom inside $M$ supplies a small strong
submodel containing $|A|\cup|B|$. Coherence makes both $A$ and $B$ strong
in that submodel. Thus $\mathcal D(M)$ is directed.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 120--123 --- proof of Lemma 2.2}
Conversely, suppose a structure $M$ is the union of a nonempty directed
family of small structures whose membership and pair inclusions are
allowed by the code of $\K$. These are actual members and strong
inclusions of $\K$, so the directed-union axiom gives $M\in\K$.
\end{sourcequote}

\subsubsection{\texorpdfstring{A directed system of allowed small models, with the transition embeddings matching allowed pairs after …}{A directed system of allowed small models, with the transition embeddings matching allowed pairs after ...}}\label{lean:AEC.Section2.CodedPresentation}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 124--129 --- proof of Lemma 2.2}
Consequently the following condition recovers membership, including for
structures not already assumed to belong to $\K$:
\begin{quote}
$M$ is a union of a nonempty directed family of allowed small models,
with all its directed inclusions allowed by the small-pair code.
\end{quote}
\end{sourcequote}

\textbf{Structure} (\texttt{CodedPresentation}). A directed system of allowed small models, with the transition embeddings matching allowed pairs after transport to the ordinal presentations.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/CodedPresentation.lean}{AEC/Section2/CodedPresentation.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Membership recovered from a small code: \texttt{M} is isomorphic to a direct limit of a nonempty directed family of …}{Membership recovered from a small code: M is isomorphic to a direct limit of a nonempty directed family of ...}}\label{lean:AEC.Section2.DecodedMembership}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section2.CodedPresentation} (sections/02-reduction-orders.tex, lines 124--129).}\par\smallskip

\textbf{Definition} (\texttt{DecodedMem}). Membership recovered from a small code: \texttt{M} is isomorphic to a direct limit of a nonempty directed family of allowed small models whose transition pairs are allowed.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/DecodedMembership.lean}{AEC/Section2/DecodedMembership.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A nonempty directed diagram of \texttt{τ}-embeddings}{A nonempty directed diagram of tau-embeddings}}\label{lean:AEC.Section2.DirectedSystem}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 131--138 --- proof of Lemma 2.2}
To recover the strong relation, require a directed presentation
$N=\bigcup\mathcal D$ of this kind and a nonempty directed subfamily
$\mathcal E\subseteq\mathcal D$ with $M=\bigcup\mathcal E$.
If $M\leq_\K N$, use $\mathcal D=\mathcal D(N)$ and
$\mathcal E=\mathcal D(M)$; transitivity makes the second a subfamily
of the first. In the reverse direction, every member of $\mathcal E$
is strong in $N$ by the union clause for $\mathcal D$. The
common-upper-bound clause for $\mathcal E$ then gives $M\leq_\K N$.
\end{sourcequote}

\textbf{Structure} (\texttt{DirectedSystem}). A nonempty directed diagram of \texttt{τ}-embeddings. The index is a preorder in which every two indices have a common upper bound, and the transition maps compose.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/DirectedSystem.lean}{AEC/Section2/DirectedSystem.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The strong relation recovered from a small code}{The strong relation recovered from a small code}}\label{lean:AEC.Section2.DecodedStrong}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 140--143 --- proof of Lemma 2.2}
Each presentation can be quantified over as a set of substructures of
the structure being decoded. All the preceding conditions are thus
first-order set-theoretic formulas with the small code as parameter.
They recover both the class and the order, as asserted.
\end{sourcequote}

\textbf{Definition} (\texttt{DecodedStrong}). The strong relation recovered from a small code. \texttt{f : M → N} is decoded-strong when it is the direct-limit map of a directed subfamily, up to the identifications of the two limits with \texttt{M} and \texttt{N}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/DecodedStrong.lean}{AEC/Section2/DecodedStrong.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 146--148}
The equivalence below is the usual Hanf-number reduction; compare
[Vas17a, Remark~1.3]. We spell out the set coding to make
the uniform quantifier explicit.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 152--157 --- Proposition 2.3}
\textbf{Proposition 2.3} (The uniform reduction).\enspace The uniform assertion in Theorem~1.2 is equivalent to
the following qualitative assertion:
\begin{quote}
Every AEC categorical in unboundedly many cardinals is categorical in
all cardinals above some bound depending on that AEC.
\end{quote}
\end{sourcequote}

\subsubsection{\texorpdfstring{A small code is valid when decoding it produces an AEC in \texttt{τ} with Löwenheim–Skolem bound \texttt{lam}}{A small code is valid when decoding it produces an AEC in tau with LowenheimSkolem bound lam}}\label{lean:AEC.Section2.ValidCode}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 161--167 --- proof of Proposition 2.3}
\emph{Proof.}\enspace At a fixed LS bound $\lambda$, the languages can be renamed into a
fixed set of symbols with specified finite arities. By
Lemma~2.2, the possible AECs in those languages are
determined by members of a set of small codes. A code is valid exactly
when its decoded class and relation satisfy the AEC axioms with LS
bound $\lambda$. This is a first-order condition on the code, so the
valid codes form a set.
\end{sourcequote}

\textbf{Class} (\texttt{IsValidCode}). A small code is valid when decoding it produces an AEC in \texttt{τ} with Löwenheim–Skolem bound \texttt{lam}. Proposition 2.3 takes the set of all such codes.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/ValidCode.lean}{AEC/Section2/ValidCode.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A valid ordinal code: an ordinal language together with a valid small code}{A valid ordinal code: an ordinal language together with a valid small code}}\label{lean:AEC.Section2.Recovery}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section2.ValidCode} (sections/02-reduction-orders.tex, lines 161--167).}\par\smallskip

\textbf{Definition} (\texttt{ValidOrdCode}). A valid ordinal code: an ordinal language together with a valid small code.

\textbf{Definition} (\texttt{canBound}). The replacement bound on all valid ordinal codes (Proposition 2.3).

\textbf{Theorem} (\texttt{spectrumBound\_le\_canBound}). Under the hypotheses displayed in its signature, \texttt{spectrumBound (Classical.choose hc.decodes) ≤ canBound lam}.

\textbf{Definition} (\texttt{aecCode}). The canonical small code of an AEC at Löwenheim–Skolem bound \texttt{lam}.

\textbf{Theorem} (\texttt{aecCode\_model\_mem}). Under the hypotheses displayed in its signature, \texttt{M ∈ (aecCode K lam).model ↔ K.Mem M.toModel}.

\textbf{Theorem} (\texttt{aecCode\_pair\_mem}). Under the hypotheses displayed in its signature, \texttt{p ∈ (aecCode K lam).pair ↔ K.Mem p.big.toModel ∧ K.Mem p.small.toModel ∧ K.Strong (M := p.small.toModel) (N := p.big.toModel) p.incl}.

\textbf{Theorem} (\texttt{codedPresentation\_obj\_mem}). Each component of a coded presentation belongs to \texttt{K}.

\textbf{Theorem} (\texttt{codedPresentation\_map\_strong}). Each transition embedding of a coded presentation is strong in \texttt{K}.

\textbf{Theorem} (\texttt{codedPresentation\_limit\_mem}). Direct limit of a coded presentation belongs to \texttt{K}.

\textbf{Theorem} (\texttt{mem\_of\_decodedMem}). If a structure decodes from \texttt{aecCode}, it belongs to \texttt{K}.

\textbf{Definition} (\texttt{smallModelOfCardLe}). A small model can be presented as an isomorphic small ordinal model.

\textbf{Structure} (\texttt{SubmodelRep}). A small strong submodel of \texttt{M} presented on ordinals below \texttt{lam}.

\textbf{Theorem} (\texttt{submodelRep\_nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty (SubmodelRep K lam M)}.

\textbf{Definition} (\texttt{SubmodelRel}). The directed order between submodels: inclusion of their ranges in \texttt{M}.

\textbf{Theorem} (\texttt{submodelRel\_refl}). Under the hypotheses displayed in its signature, \texttt{SubmodelRel A A}.

\textbf{Theorem} (\texttt{submodelRel\_trans}). Under the hypotheses displayed in its signature, \texttt{SubmodelRel A C}.

\textbf{Theorem} (\texttt{submodelRel\_directed}). Under the hypotheses displayed in its signature, \texttt{∃ C : SubmodelRep K lam M, SubmodelRel A C ∧ SubmodelRel B C}.

\textbf{Theorem} (\texttt{factorEmbedding\_unique}). Under the hypotheses displayed in its signature, \texttt{h₁ = h₂}.

\textbf{Definition} (\texttt{submodelSystem}). The directed system of small strong submodels covering \texttt{M}.

\textbf{Definition} (\texttt{submodelPresentation}). The presentation of \texttt{M} by its small strong submodels.

\textbf{Definition} (\texttt{submodelEquiv}). The structure equivalence between the direct limit of small submodels and \texttt{M}.

\textbf{Theorem} (\texttt{decodedMem\_of\_mem}). Under the hypotheses displayed in its signature, \texttt{DecodedMem (aecCode K lam) M}.

\textbf{Theorem} (\texttt{mem\_iff\_decodedMem}). Under the hypotheses displayed in its signature, \texttt{K.Mem M ↔ DecodedMem (aecCode K lam) M}.

\textbf{Theorem} (\texttt{submodelEquiv\_canon}). Under the hypotheses displayed in its signature, \texttt{submodelEquiv hLS hM ((algebraicLimit (submodelSystem hLS hM)).canon A y) = A.incl y}.

\textbf{Theorem} (\texttt{decodedStrong\_of\_strong}). Under the hypotheses displayed in its signature, \texttt{DecodedStrong (aecCode K lam) f}.

\textbf{Theorem} (\texttt{codedInclusion\_induced\_strong}). The induced map of a coded inclusion is strong in \texttt{K}.

\textbf{Theorem} (\texttt{strong\_of\_decodedStrong}). Under the hypotheses displayed in its signature, \texttt{K.Strong f}.

\textbf{Theorem} (\texttt{strong\_iff\_decodedStrong}). Under the hypotheses displayed in its signature, \texttt{K.Strong f ↔ DecodedStrong (aecCode K lam) f}.

\textbf{Theorem} (\texttt{aecCode\_isValidCode}). Under the hypotheses displayed in its signature, \texttt{IsValidCode lam (aecCode K lam)}.

\textbf{Theorem} (\texttt{categorical\_of\_mem\_eq}). Categoricity for AECs that share a language and agree on \texttt{Mem}.

\textbf{Theorem} (\texttt{SpectrumBounded.mem\_eq}). Under the hypotheses displayed in its signature, \texttt{SpectrumBounded K₁ ↔ SpectrumBounded K₂}.

\textbf{Theorem} (\texttt{spectrumBound\_eq\_of\_mem\_eq}). Under the hypotheses displayed in its signature, \texttt{spectrumBound K₁ = spectrumBound K₂}.

\textbf{Theorem} (\texttt{spectrumBound\_choose\_aecCode}). Decoding \texttt{aecCode K} recovers an AEC with the same spectrum bound as \texttt{K}.

\textbf{Theorem} (\texttt{card\_le\_of\_isLSBound}). Language card bound from an LS bound.

\textbf{Definition} (\texttt{aecOrdCode}). The ordinal code of an AEC at bound \texttt{lam}, after renaming into ordinal symbols.

\textbf{Theorem} (\texttt{aecOrdCode\_isValidCode}). Under the hypotheses displayed in its signature, \texttt{IsValidCode lam (aecOrdCode K lam hLS).2}.

\textbf{Theorem} (\texttt{spectrumBound\_le\_canBound\_of\_isLSBound}). Replacement: every AEC with LS bound \texttt{lam} has \texttt{spectrumBound ≤ canBound lam}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/Recovery.lean}{AEC/Section2/Recovery.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The categoricity spectrum of \texttt{K} is the class of cardinals in which \texttt{K} is categorical}{The categoricity spectrum of K is the class of cardinals in which K is categorical}}\label{lean:AEC.Section2.CategoricitySpectrum}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 169--174 --- proof of Proposition 2.3}
Assume the qualitative assertion. For each valid code $c$, its
categoricity spectrum is either bounded or unbounded. In the bounded
case choose the least infinite cardinal $b_c$ strictly above every
categoricity cardinal. In the unbounded case choose the least infinite
cardinal $b_c$ such that the decoded AEC is categorical in every
cardinal at least $b_c$.
\end{sourcequote}

\textbf{Definition} (\texttt{categoricitySpectrum}). The categoricity spectrum of \texttt{K} is the class of cardinals in which \texttt{K} is categorical.

\textbf{Class} (\texttt{SpectrumBounded}). The spectrum is bounded when only boundedly many cardinals lie in it.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/CategoricitySpectrum.lean}{AEC/Section2/CategoricitySpectrum.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The bound \texttt{b\_c} of Proposition 2.3}{The bound b\_c of Proposition 2.3}}\label{lean:AEC.Section2.SpectrumBound}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section2.CategoricitySpectrum} (sections/02-reduction-orders.tex, lines 169--174).}\par\smallskip

\textbf{Definition} (\texttt{spectrumBoundSet}). The bound \texttt{b\_c} of Proposition 2.3. If the spectrum is bounded, \texttt{b\_c} is the least infinite cardinal strictly above every categoricity cardinal. If the spectrum is unbounded, \texttt{b\_c} is the least infinite cardinal from which the class is categorical.

\textbf{Definition} (\texttt{spectrumBound}). A construction producing a term of \texttt{Cardinal.\{u\}}.

\textbf{Theorem} (\texttt{spectrumBoundSet\_nonempty}). Under the hypotheses displayed in its signature, \texttt{(spectrumBoundSet K).Nonempty}.

\textbf{Theorem} (\texttt{spectrumBound\_mem}). Under the hypotheses displayed in its signature, \texttt{spectrumBound K ∈ spectrumBoundSet K}.

\textbf{Theorem} (\texttt{spectrumBound\_ge\_aleph0}). Under the hypotheses displayed in its signature, \texttt{aleph0 ≤ spectrumBound K}.

\textbf{Theorem} (\texttt{categorical\_of\_ge\_spectrumBound}). Under the hypotheses displayed in its signature, \texttt{∀ κ', spectrumBound K ≤ κ' → Categorical K κ'}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/SpectrumBound.lean}{AEC/Section2/SpectrumBound.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 174--179 --- proof of Proposition 2.3}
These choices are definable, and the second
choice exists by the qualitative assertion. Replacement bounds the
set of all $b_c$. Choose a cardinal $\mu(\lambda)\geq\lambda$ strictly
above that set of bounds. If an AEC with LS number at most $\lambda$
is categorical at some $\kappa\geq\mu(\lambda)$, its code cannot be
in the bounded-spectrum case.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 179--182 --- proof of Proposition 2.3}
It is therefore categorical at every
$\kappa'\geq b_c$, in particular at every
$\kappa'\geq\mu(\lambda)$. This is exactly the same threshold in
the premise and conclusion.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 184--186 --- proof of Proposition 2.3}
Conversely, for an AEC categorical unboundedly often, apply the uniform
assertion with $\lambda=\LS(\K)$. Some categoricity cardinal crosses
the resulting threshold, and the asserted tail follows.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 190--195 --- Remark 2.4}
\textbf{Remark 2.4}.\enspace Lemma~2.2 also supplies the usual ZFC interpretation
of quantification over AECs: one quantifies over their set codes and
uses the decoded class predicates. No choice of representatives from
a proper class and no class choice axiom is needed. Below we fix one
AEC categorical unboundedly often and write $\ell=\LS(\K)$. It has
arbitrarily large models because categoricity includes existence.
\end{sourcequote}

\subsection{\texorpdfstring{A finite-arity partition argument}{A finite-arity partition argument}}\label{sub:2.1}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 200--203}
The following end-homogeneous argument belongs to classical partition
calculus; compare Erd\H{o}s and Rado
[ER56, Theorem~39 and its corollary].  We prove the
finite-arity form and bounds used by the order-template construction.
\end{sourcequote}

\subsubsection{\texorpdfstring{Ρ\texttt{ is large enough that every coloring of the }k\texttt{-element subsets of a type of cardinality at least }ρ, with …}{is large enough that every coloring of the k-element subsets of a type of cardinality at least rho, with ...}}\label{lean:AEC.Section2.PartitionBound}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 207--212 --- Lemma 2.5}
\textbf{Lemma 2.5}.\enspace For infinite cardinals $\xi,\nu$ and a positive integer $k$, there is
an infinite cardinal $R_k(\xi,\nu)$ such that every coloring of the
$k$-element subsets of an ordinal of cardinality at least
$R_k(\xi,\nu)$ into $\xi$ colors has a homogeneous subset of
cardinality $\nu$. Finitely many specified arities can be made
homogeneous simultaneously by enlarging the initial cardinal.
\end{sourcequote}

\textbf{Definition} (\texttt{IsErdosRadoBound}). \texttt{ρ} is large enough that every coloring of the \texttt{k}-element subsets of a type of cardinality at least \texttt{ρ}, with \texttt{\#ξ} colors, has a homogeneous subset of cardinality \texttt{ν}. This is the relation defining \texttt{Rₖ(ξ, ν)} in Lemma 2.5.

\textbf{Definition} (\texttt{recursivePartitionBound}). The recursive cardinal written in the proof of Lemma 2.5: \texttt{R₁(ξ, ν)} exceeds \texttt{ξ · ν}, and \texttt{R\_\{k+1\}(ξ, ν) = (ξ \textasciicircum{} Rₖ(ξ, ν))⁺}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/PartitionBound.lean}{AEC/Section2/PartitionBound.lean}}\par\smallskip

\subsubsection{\texorpdfstring{An infinite cardinal is unchanged by a positive finite power}{An infinite cardinal is unchanged by a positive finite power}}\label{lean:AEC.Section2.Partition}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 216--221 --- proof of Lemma 2.5}
\emph{Proof.}\enspace For $k=1$, a set of cardinality greater than $\xi\cdot\nu$ cannot be
partitioned into $\xi$ sets all of cardinality less than $\nu$.
Suppose the assertion is known for $k$. Choose an infinite initial
ordinal $\alpha$ large enough for that $k$-ary assertion with target
$\nu$, and put $b=\xi^{|\alpha|}$. Consider a coloring $c$ of the
$(k+1)$-element subsets of an ordinal $\Omega$ with $|\Omega|>b$.
\end{sourcequote}

Lemma 2.5, first sentence of the proof. A set of cardinality greater than \texttt{ξ · ν} cannot be partitioned into \texttt{ξ} sets each of cardinality less than \texttt{ν}, so a coloring of the singletons has a monochromatic subset of cardinality \texttt{ν}.

\textbf{Lemma} (\texttt{singleton\_homogeneous}). Under the hypotheses displayed in its signature, \texttt{∃ H : Set ι, ν ≤ \#H ∧ ∃ c : C, ∀ (s : Finset ι) (hs : s.card = 1), (∀ x ∈ s, x ∈ H) → color ⟨s, hs⟩ = c}.

\textbf{Lemma} (\texttt{pow\_nat\_eq\_self}). An infinite cardinal is unchanged by a positive finite power.

\textbf{Lemma} (\texttt{card\_ksubset}). There are at most \texttt{μ} many \texttt{n}-element subsets of a type of cardinality at most \texttt{μ}.

\textbf{Lemma} (\texttt{exists\_above}). A finite tuple in a set with no last element, ordered by \texttt{e}, sits strictly below some further element of the set.

\textbf{Lemma} (\texttt{card\_insert\_above}). Inserting a point strictly above every element of a finite set raises the cardinality by one.

\textbf{Definition} (\texttt{endColor}). The color of a \texttt{(k + 1)}-tuple extended by any later point of an end-homogeneous set. The choice of the later point does not matter, by the end-homogeneity hypothesis.

\textbf{Lemma} (\texttt{endColor\_eq}). Under the hypotheses displayed in its signature, \texttt{endColor e color hlim s hs hH = color ⟨insert y s, by rw [card\_insert\_above e habove, hs]⟩}.

\textbf{Lemma} (\texttt{endColor\_congr}). Under the hypotheses displayed in its signature, \texttt{endColor e color hlim s hs hH = endColor e color hlim s' hs' hH'}.

\textbf{Lemma} (\texttt{homogeneous\_of\_end}). The last sentence of the inductive step in Lemma 2.5. An end-homogeneous set of cardinality at least the \texttt{k}-ary bound, with no last element, carries an induced coloring of one lower arity, and a homogeneous subset for that coloring is homogeneous for the original coloring.

\textbf{Lemma} (\texttt{erdos\_one}). The arity-one case of Lemma 2.5, at the bound written in \texttt{recursivePartitionBound}.

\textbf{Lemma} (\texttt{partitionBound\_infinite}). Under the hypotheses displayed in its signature, \texttt{aleph0 ≤ recursivePartitionBound n ξ ν}.

\textbf{Lemma} (\texttt{bound\_succ}). Under the hypotheses displayed in its signature, \texttt{recursivePartitionBound (m + 1) ξ ν = Order.succ (ξ \textasciicircum{} recursivePartitionBound m ξ ν)}.

\textbf{Lemma} (\texttt{partition\_power}). Under the hypotheses displayed in its signature, \texttt{ρ ≤ ξ \textasciicircum{} ρ ∧ (ξ \textasciicircum{} ρ) \textasciicircum{} ρ = ξ \textasciicircum{} ρ ∧ ρ * (ξ \textasciicircum{} ρ) = ξ \textasciicircum{} ρ}.

\textbf{Definition} (\texttt{leastOf}). Least element of a nonempty set, in the well-order copied from the cardinal's initial ordinal.

\textbf{Lemma} (\texttt{leastOf\_mem}). Under the hypotheses displayed in its signature, \texttt{leastOf e s hs ∈ s}.

\textbf{Lemma} (\texttt{leastOf\_le}). Under the hypotheses displayed in its signature, \texttt{e (leastOf e s hs) ≤ e x}.

\textbf{Lemma} (\texttt{leastOf\_eq}). Under the hypotheses displayed in its signature, \texttt{leastOf e s h1 = leastOf e s h2}.

\textbf{Definition} (\texttt{subsetColor}). Color of an index tuple read along a named branch, or a fixed default when the tuple does not sit inside the named prefix.

\textbf{Definition} (\texttt{nodePrefix}). A construction producing a term of \texttt{\{j : idx // j ≤ i\} → α}.

\textbf{Definition} (\texttt{stageStep}). Name the least point of the incoming residual and keep the child whose label, read from that named prefix, equals \texttt{f i}.

\textbf{Definition} (\texttt{partitionStage}). The root residual is the whole ground set, recovered as the empty intersection.

\textbf{Lemma} (\texttt{partitionStage\_eq}). Under the hypotheses displayed in its signature, \texttt{partitionStage e color default f i = stageStep e color default f i (fun j \_hj => partitionStage e color default f j)}.

\textbf{Definition} (\texttt{incoming}). A construction producing a term of \texttt{Set α}.

\textbf{Definition} (\texttt{namedAt}). The point named at height \texttt{i}, when the incoming residual is nonempty.

\textbf{Lemma} (\texttt{colorFun\_le}). Under the hypotheses displayed in its signature, \texttt{\#(\{t : Finset idx // t.card = m\} → ξ.ord.ToType) ≤ ξ \textasciicircum{} ρ}.

\textbf{Lemma} (\texttt{branch\_le}). Under the hypotheses displayed in its signature, \texttt{\#idx * \#((idx → (\{t : Finset idx // t.card = m\} → ξ.ord.ToType))) ≤ ξ \textasciicircum{} ρ}.

\textbf{Lemma} (\texttt{named\_le}). Under the hypotheses displayed in its signature, \texttt{\#\{x : α | ∃ (p : (idx → (\{t : Finset idx // t.card = m\} → ξ.ord.ToType)) × idx), namedAt e color default p.1 p.2 = some x\} ≤ ξ \textasciicircum{} ρ}.

\textbf{Lemma} (\texttt{exists\_unremoved}). Under the hypotheses displayed in its signature, \texttt{∃ u : α, ∀ (f : idx → (\{t : Finset idx // t.card = m\} → ξ.ord.ToType)) (i : idx), namedAt e color default f i ≠ some u}.

\textbf{Definition} (\texttt{follow}). The branch that follows \texttt{u}: at each height, retain the child with \texttt{u}'s label.

\textbf{Lemma} (\texttt{follow\_eq}). Under the hypotheses displayed in its signature, \texttt{follow e color default u i = (let incoming : Set α := \{x | ∀ j (hj : j < i), x ∈ follow e color default u j\} if h : incoming.Nonempty then let x := leastOf e incoming h …}.

\textbf{Definition} (\texttt{followLabel}). Labels of \texttt{u} along the branch that follows \texttt{u}.

\textbf{Lemma} (\texttt{leastOf\_of\_eq}). Under the hypotheses displayed in its signature, \texttt{leastOf e s1 h1 = leastOf e s2 h2}.

\textbf{Lemma} (\texttt{nodePrefix\_congr}). Under the hypotheses displayed in its signature, \texttt{nodePrefix e i rec1 h1 = nodePrefix e i rec2 h2}.

\textbf{Lemma} (\texttt{follow\_eq\_stage}). Under the hypotheses displayed in its signature, \texttt{partitionStage e color default (followLabel e color default u) i = follow e color default u i}.

\textbf{Lemma} (\texttt{survivor\_in\_follow}). Under the hypotheses displayed in its signature, \texttt{u ∈ follow e color default u i}.

\textbf{Definition} (\texttt{branchPoint}). The point named at height \texttt{i} on the branch of a point that is never removed.

\textbf{Lemma} (\texttt{branchPoint\_mem\_follow}). Under the hypotheses displayed in its signature, \texttt{branchPoint e color default hu i ∈ follow e color default u j}.

\textbf{Lemma} (\texttt{branchPoint\_lt}). Under the hypotheses displayed in its signature, \texttt{e (branchPoint e color default hu j) < e (branchPoint e color default hu i)}.

\textbf{Lemma} (\texttt{branchPoint\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (branchPoint e color default hu)}.

\textbf{Lemma} (\texttt{subsetColor\_apply}). Under the hypotheses displayed in its signature, \texttt{subsetColor color default g v s = color ⟨insert v ((s.1.attach).map ⟨fun z => g ⟨z.1, hsub z.1 z.2⟩, hinj⟩), by rw [Finset.card\_insert\_of\_notMem hnot, Finset.card\_map, …}.

\textbf{Lemma} (\texttt{nodePrefix\_point}). Under the hypotheses displayed in its signature, \texttt{nodePrefix e i (fun t \_ht => follow e color default u t) hinc ⟨j, hj⟩ = branchPoint e color default hu j}.

\textbf{Lemma} (\texttt{branch\_end}). Under the hypotheses displayed in its signature, \texttt{∃ H : Set α, (∀ x ∈ H, ∃ y ∈ H, e x < e y) ∧ ρ ≤ \#H ∧ ∀ (s : Finset α) (\_hs : s.card = m), (∀ x ∈ s, x ∈ H) → ∀ x y, x ∈ H → y ∈ H → (∀ z ∈ s, e z < e x) → (∀ z ∈ s, e z …}.

\textbf{Lemma} (\texttt{erdos\_step}). Under the hypotheses displayed in its signature, \texttt{IsErdosRadoBound (k + 2) ξ ν (recursivePartitionBound (k + 2) ξ ν)}.

\textbf{Lemma} (\texttt{erdos\_all}). Under the hypotheses displayed in its signature, \texttt{IsErdosRadoBound n ξ ν (recursivePartitionBound n ξ ν)}.

\textbf{Lemma} (\texttt{erdos\_color}). Under the hypotheses displayed in its signature, \texttt{∃ H : Set α, ν ≤ \#H ∧ ∃ c : C, ∀ (s : Finset α) (hs : s.card = n), (∀ x ∈ s, x ∈ H) → color ⟨s, hs⟩ = c}.

\textbf{Lemma} (\texttt{joint\_partition}). Several arities at once, thinned from the last arity backward. A homogeneous set for an earlier coloring stays homogeneous after a later thinning.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/Partition.lean}{AEC/Section2/Partition.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 223--233 --- proof of Lemma 2.5}
Construct a tree of residual subsets of $\Omega$ through height
$\alpha$. Its root is $\Omega$. At a nonempty node, name and remove
its least point $x$. The previously named points on its branch,
together with $x$, form an increasing sequence. Partition the
remaining residual set according to all values
\[
u\longmapsto c(s\cup\{u\}),
\qquad
s\text{ a $k$-subset of that sequence}.
\]
The nonempty parts are the children.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 233--235 --- proof of Lemma 2.5}
At a limit height, a branch has
as its residual set the intersection of the earlier residual sets;
retain the node precisely when this intersection is nonempty.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 237--241 --- proof of Lemma 2.5}
At each node there are at most $|\alpha|$ coordinates to record and
hence at most $b$ children. The total number of possible nodes
through height $\alpha$ is at most
$b^{|\alpha|}=b$. This includes the limit nodes, which are specified
by their branches. At most $b$ points are removed as node labels.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 242--245 --- proof of Lemma 2.5}
Choose $u\in\Omega$ which is never removed. At every height it
belongs to one residual set; at limit heights it belongs to the
intersection on that branch. Consequently it determines a branch
with $\alpha$ named points and nonempty remainder.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 247--251 --- proof of Lemma 2.5}
For every $k$-subset $s$ of these named points, all later named points
give the same value of $c(s\cup\{x\})$: that value was fixed by the
partition immediately after the last point of $s$ was named.
Therefore $c$ on increasing $(k+1)$-tuples from the branch depends
only on their first $k$ entries.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 251--256 --- proof of Lemma 2.5}
Apply the $k$-ary induction
hypothesis to this induced coloring on the branch. Its homogeneous
$\nu$-subset is homogeneous for $c$ as well. For example, the
recursion just proved allows
$R_{k+1}(\xi,\nu)=(\xi^{R_k(\xi,\nu)})^+$ after increasing the
initial $R_1$ as needed.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 258--261 --- proof of Lemma 2.5}
For a finite list of arities, work backward to choose a bound large
enough for the last desired thinning after all the earlier ones.
Successive thinning preserves homogeneity already obtained. This
proves the final assertion.
\end{sourcequote}

\subsection{\texorpdfstring{A fixed presentation on every order}{A fixed presentation on every order}}\label{sub:2.2}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 266--269}
The construction is an Ehrenfeucht--Mostowski presentation
[EM56]; for its AEC form compare
[She09, Definition~IV.0.8 and Claims~IV.0.9, IV.0.12].
We include the finite-support construction in the label notation used below.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 273--276 --- Theorem 2.6}
\textbf{Theorem 2.6} (Order presentation).\enspace Suppose $\K$ has arbitrarily large models and $\LS(\K)=\ell$.
There are at most $\ell$ labels, each of positive finite arity, and a
functor $E$ from nonempty linear orders and order embeddings to
$\K$ and strong maps, with the following properties.
\end{sourcequote}

\subsubsection{\texorpdfstring{A term in an order presentation: one label of positive finite arity, applied to a strictly increasing finite …}{A term in an order presentation: one label of positive finite arity, applied to a strictly increasing finite ...}}\label{lean:AEC.Section2.SupportTerm}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 278--281 --- Theorem 2.6}
(1)\enspace Every element of $E(I)$ is a label evaluated on an increasing
finite list from $I$. Equality and all structure relations and
function values are determined by the labels and the order/equality
pattern of the finitely many indices involved.
\end{sourcequote}

\textbf{Structure} (\texttt{SupportTerm}). A term in an order presentation: one label of positive finite arity, applied to a strictly increasing finite list of positions from the index order.

\textbf{Theorem} (\texttt{SupportTerm.ext\_of\_label\_eq}). Under the hypotheses displayed in its signature, \texttt{t = s}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/SupportTerm.lean}{AEC/Section2/SupportTerm.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The position of each element of \texttt{s} inside the increasing enumeration of \texttt{t}}{The position of each element of s inside the increasing enumeration of t}}\label{lean:AEC.Section2.Presentation}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 282--284 --- Theorem 2.6}
(2)\enspace $E(I)$ contains distinct distinguished elements $(a_i)_{i\in I}$.
An order embedding $f:I\longrightarrow J$ sends $a_i$ to $a_{f(i)}$,
and its action on any labeled element is position substitution.
\end{sourcequote}

\textbf{Definition} (\texttt{placeEmb}). The position of each element of \texttt{s} inside the increasing enumeration of \texttt{t}.

\textbf{Theorem} (\texttt{placeEmb\_apply}). Under the hypotheses displayed in its signature, \texttt{placeEmb hsub i = (t.orderIsoOfFin rfl).symm ⟨s.orderEmbOfFin rfl i, hsub (Finset.orderEmbOfFin\_mem s rfl i)⟩}.

\textbf{Theorem} (\texttt{placeEmb\_spec}). Under the hypotheses displayed in its signature, \texttt{t.orderEmbOfFin rfl (placeEmb hsub i) = s.orderEmbOfFin rfl i}.

\textbf{Definition} (\texttt{idEmb}). The identity order embedding.

\textbf{Theorem} (\texttt{idEmb\_apply}). Under the hypotheses displayed in its signature, \texttt{idEmb x = x}.

\textbf{Theorem} (\texttt{placeEmb\_refl}). Under the hypotheses displayed in its signature, \texttt{placeEmb (Finset.Subset.refl s) = idEmb (α := Fin s.card)}.

\textbf{Theorem} (\texttt{placeEmb\_trans}). Under the hypotheses displayed in its signature, \texttt{placeEmb (hsu.trans hut) = (placeEmb hsu).trans (placeEmb hut)}.

\textbf{Theorem} (\texttt{subModel\_of\_eq}). Under the hypotheses displayed in its signature, \texttt{subModel hM base t = subModel hM base u}.

\textbf{Theorem} (\texttt{subIncl\_of\_eq}). Under the hypotheses displayed in its signature, \texttt{HEq (subIncl hM base t) (subIncl hM base u)}.

\textbf{Theorem} (\texttt{subsetEnumerated\_of\_eq}). Under the hypotheses displayed in its signature, \texttt{subsetEnumerated hM base hbase t = subsetEnumerated hM base hbase u}.

\textbf{Structure} (\texttt{ColorWitness}). A realized sample of the standard color \texttt{dₙ}.

\textbf{Theorem} (\texttt{colorWitness\_nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty (ColorWitness K n hn)}.

\textbf{Definition} (\texttt{colorWitness}). A construction producing a term of \texttt{ColorWitness K n hn}.

\textbf{Definition} (\texttt{fullSet}). The whole index \texttt{Fin n}, as a nonempty set of positions.

\textbf{Definition} (\texttt{pieceEnum}). The hull of the whole realized \texttt{n}-tuple, enumerated by \texttt{Enum K}.

\textbf{Definition} (\texttt{pieceModel}). A construction producing a term of \texttt{Model K.τ}.

\textbf{Definition} (\texttt{pieceSucc}). The same hull, indexed by \texttt{n = k + 1}, so equal cardinals share one model.

\textbf{Theorem} (\texttt{pieceSucc\_mem}). Under the hypotheses displayed in its signature, \texttt{K.Mem (pieceSucc (K := K) k)}.

\textbf{Definition} (\texttt{rangeSet}). The positions occupied by an order-embedded \texttt{m}-tuple.

\textbf{Definition} (\texttt{subsetEnum}). A construction producing a term of \texttt{Enumerated K}.

\textbf{Theorem} (\texttt{piece\_subset\_read}). Under the hypotheses displayed in its signature, \texttt{AtomCode.read (pieceEnum (K := K) m hm) = AtomCode.read (subsetEnum (K := K) hm hn e)}.

\textbf{Definition} (\texttt{arityIso}). The copy of the \texttt{m}-hull inside the realized \texttt{n}-tuple, along \texttt{e}.

\textbf{Theorem} (\texttt{codeEquiv\_enum}). Under the hypotheses displayed in its signature, \texttt{codeEquiv h (E.enum η) = F.enum η}.

\textbf{Theorem} (\texttt{codeEquiv\_of\_eq}). Under the hypotheses displayed in its signature, \texttt{HEq (codeEquiv h x) x}.

\textbf{Theorem} (\texttt{rangeSet\_endo}). An order embedding \texttt{Fin n ↪o Fin n} covers every index.

\textbf{Theorem} (\texttt{subsetEnum\_endo}). Under the hypotheses displayed in its signature, \texttt{subsetEnum (K := K) hn hn e = pieceEnum (K := K) n hn}.

\textbf{Theorem} (\texttt{arityCovered}). Every name from the embedded \texttt{m}-hull lands in the \texttt{n}-hull.

\textbf{Definition} (\texttt{arityMap}). The strong map from the \texttt{m}-copy to the \texttt{n}-copy along an order embedding of indices.

\textbf{Theorem} (\texttt{arityMap\_incl}). Under the hypotheses displayed in its signature, \texttt{subIncl (colorWitness (K := K) n hn).mem (colorWitness (K := K) n hn).base (fullSet n hn) (arityMap (K := K) hm hn e x) = subIncl (colorWitness (K := K) n hn).mem …}.

\textbf{Theorem} (\texttt{arityMap\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (arityMap (K := K) hm hn e)}.

\textbf{Theorem} (\texttt{arityMap\_enum\_incl}). Under the hypotheses displayed in its signature, \texttt{subIncl (colorWitness (K := K) n hn).mem (colorWitness (K := K) n hn).base (fullSet n hn) (arityMap (K := K) hm hn e ((pieceEnum (K := K) m hm).enum η)) = subIncl …}.

\textbf{Theorem} (\texttt{standard\_link\_iff}). Under the hypotheses displayed in its signature, \texttt{(standardColor (K := K) n hn).link t u η ζ ↔ subIncl (colorWitness (K := K) n hn).mem (colorWitness (K := K) n hn).base t ((subsetEnumerated (colorWitness (K := K) n …}.

\textbf{Theorem} (\texttt{standard\_link\_pull}). Under the hypotheses displayed in its signature, \texttt{(standardColor (K := K) m hm).link t u η ζ ↔ (standardColor (K := K) n hn).link (mapped e t) (mapped e u) η ζ}.

\textbf{Theorem} (\texttt{mapped\_trans}). Under the hypotheses displayed in its signature, \texttt{mapped f (mapped e t) = mapped (e.trans f) t}.

\textbf{Theorem} (\texttt{rangeSet\_trans}). Under the hypotheses displayed in its signature, \texttt{rangeSet hm (e.trans f) = mapped f (rangeSet hm e)}.

\textbf{Theorem} (\texttt{arityMap\_trans}). Passing to a larger index set and then to a still larger one is the direct passage.

\textbf{Theorem} (\texttt{arityMap\_refl}). Under the hypotheses displayed in its signature, \texttt{arityMap (K := K) hn hn (idEmb (α := Fin n)) = Language.Embedding.refl K.τ (pieceModel (K := K) n hn).carrier}.

\textbf{Definition} (\texttt{arityMapSucc}). A construction producing a term of \texttt{(pieceSucc (K := K) k).carrier ↪[K.τ] (pieceSucc (K := K) l).carrier}.

\textbf{Theorem} (\texttt{arityMapSucc\_refl}). Under the hypotheses displayed in its signature, \texttt{arityMapSucc (K := K) (idEmb (α := Fin (k + 1))) = Language.Embedding.refl K.τ (pieceSucc (K := K) k).carrier}.

\textbf{Theorem} (\texttt{arityMapSucc\_trans}). Under the hypotheses displayed in its signature, \texttt{arityMapSucc (K := K) (e.trans f) = (arityMapSucc (K := K) f).comp (arityMapSucc (K := K) e)}.

\textbf{Theorem} (\texttt{arityMapSucc\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (arityMapSucc (K := K) e)}.

\textbf{Definition} (\texttt{placeSucc}). Positions of \texttt{s} inside \texttt{t}, written on the successor lengths \texttt{card.pred + 1}.

\textbf{Theorem} (\texttt{placeSucc\_refl}). Under the hypotheses displayed in its signature, \texttt{placeSucc (Finset.Subset.refl s) hs hs = idEmb (α := Fin (s.card.pred + 1))}.

\textbf{Theorem} (\texttt{placeSucc\_trans}). Under the hypotheses displayed in its signature, \texttt{placeSucc (hsu.trans hut) hs ht = (placeSucc hsu hs hu).trans (placeSucc hut hu ht)}.

\textbf{Definition} (\texttt{emSystem}). The directed system of finite-support copies inside a nonempty linear order.

\textbf{Theorem} (\texttt{emSystem\_mem}). Under the hypotheses displayed in its signature, \texttt{K.Mem ((emSystem (K := K) I).obj s)}.

\textbf{Theorem} (\texttt{emSystem\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong ((emSystem (K := K) I).map h)}.

\textbf{Definition} (\texttt{emLimit}). The direct limit of the finite-support copies. Lemma 2.1 puts it in \texttt{K}.

\textbf{Theorem} (\texttt{emLimit\_spec}). Under the hypotheses displayed in its signature, \texttt{IsLimitInClass K (emLimit (K := K) I)}.

\textbf{Definition} (\texttt{imageIndex}). The image of a nonempty finite set under an order embedding.

\textbf{Theorem} (\texttt{imageIndex\_card}). Under the hypotheses displayed in its signature, \texttt{(imageIndex f s).1.card = s.1.card}.

\textbf{Theorem} (\texttt{orderEmbOfFin\_orderMap}). Under the hypotheses displayed in its signature, \texttt{(s.map f.toEmbedding).orderEmbOfFin (Finset.card\_map f.toEmbedding) i = f (s.orderEmbOfFin rfl i)}.

\textbf{Theorem} (\texttt{placeEmb\_map}). Relative positions are preserved by an order embedding of the ambient order.

\textbf{Definition} (\texttt{indexCast}). The order-isomorphism \texttt{Fin (card.pred + 1) ≃o Fin (image.card.pred + 1)}.

\textbf{Theorem} (\texttt{placeSucc\_map}). Substitution preserves the passage from a subset to a larger finite set.

\textbf{Theorem} (\texttt{imageIndex\_mono}). Under the hypotheses displayed in its signature, \texttt{(imageIndex f s).1 ⊆ (imageIndex f t).1}.

\textbf{Theorem} (\texttt{imageIndex\_trans}). Under the hypotheses displayed in its signature, \texttt{imageIndex (f.trans g) s = imageIndex g (imageIndex f s)}.

\textbf{Definition} (\texttt{componentMap}). The copy of a finite set, transported along an order embedding to the copy of its image.

\textbf{Theorem} (\texttt{componentMap\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (componentMap (K := K) f s)}.

\textbf{Definition} (\texttt{systemImage}). The image of a system index, kept at the system’s own index type.

\textbf{Theorem} (\texttt{systemImage\_mono}). Under the hypotheses displayed in its signature, \texttt{(emSystem (K := K) J).rel (systemImage (K := K) f s) (systemImage (K := K) f t)}.

\textbf{Definition} (\texttt{systemComponent}). A construction producing a term of \texttt{((emSystem (K := K) I).obj s).carrier ↪[K.τ] ((emSystem (K := K) J).obj (systemImage (K := K) f s)).carrier}.

\textbf{Definition} (\texttt{substAt}). A construction producing a term of \texttt{((emSystem (K := K) I).obj s).carrier ↪[K.τ] (emLimit (K := K) J).obj.carrier}.

\textbf{Theorem} (\texttt{systemComponent\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (systemComponent (K := K) f s)}.

\textbf{Theorem} (\texttt{substAt\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (substAt (K := K) f s)}.

\textbf{Theorem} (\texttt{component\_square}). Under the hypotheses displayed in its signature, \texttt{(componentMap (K := K) f t).comp (arityMapSucc (placeSucc h s.2 t.2)) = (arityMapSucc (placeSucc (imageIndex\_mono f h) (imageIndex f s).2 (imageIndex f t).2)).comp …}.

\textbf{Theorem} (\texttt{system\_component\_square}). Under the hypotheses displayed in its signature, \texttt{(systemComponent (K := K) f t).comp ((emSystem (K := K) I).map h) = ((emSystem (K := K) J).map (systemImage\_mono (K := K) f h)).comp (systemComponent (K := K) f s)}.

\textbf{Theorem} (\texttt{substAt\_compat}). Under the hypotheses displayed in its signature, \texttt{(substAt (K := K) f t).comp ((emSystem (K := K) I).map h) = substAt (K := K) f s}.

\textbf{Definition} (\texttt{emMap}). \texttt{E(f)}, induced by substitution on every finite-support copy.

\textbf{Theorem} (\texttt{emMap\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (emMap (K := K) f)}.

\textbf{Theorem} (\texttt{emMap\_canon}). Under the hypotheses displayed in its signature, \texttt{(emMap (K := K) f).comp ((emLimit (K := K) I).canon s) = substAt (K := K) f s}.

\textbf{Theorem} (\texttt{em\_agreed}). Two maps out of the limit that agree on every finite-support copy are equal.

\textbf{Theorem} (\texttt{systemImage\_refl}). Under the hypotheses displayed in its signature, \texttt{systemImage (K := K) (OrderIso.refl I).toOrderEmbedding s = s}.

\textbf{Theorem} (\texttt{eqMp\_proof\_irrel}). Under the hypotheses displayed in its signature, \texttt{Eq.mp h₁ x = Eq.mp h₂ x}.

\textbf{Theorem} (\texttt{arityMapSucc\_cast}). Under the hypotheses displayed in its signature, \texttt{arityMapSucc (K := K) (Fin.castOrderIso h).toOrderEmbedding x = Eq.mp (congrArg (fun n => (pieceSucc (K := K) n).carrier) (Nat.succ\_injective h)) x}.

\textbf{Theorem} (\texttt{systemComponent\_refl\_apply}). Under the hypotheses displayed in its signature, \texttt{systemComponent (K := K) (OrderIso.refl I).toOrderEmbedding s x = Eq.mp (congrArg (fun i => ((emSystem (K := K) I).obj i).carrier) (systemImage\_refl s).symm) x}.

\textbf{Theorem} (\texttt{substAt\_refl}). Under the hypotheses displayed in its signature, \texttt{substAt (K := K) (OrderIso.refl I).toOrderEmbedding s = (emLimit (K := K) I).canon s}.

\textbf{Theorem} (\texttt{emMap\_id}). Under the hypotheses displayed in its signature, \texttt{emMap (K := K) (OrderIso.refl I).toOrderEmbedding = Language.Embedding.refl K.τ (emLimit (K := K) I).obj.carrier}.

\textbf{Theorem} (\texttt{systemImage\_trans}). Under the hypotheses displayed in its signature, \texttt{systemImage (K := K) (f.trans g) s = systemImage (K := K) g (systemImage (K := K) f s)}.

\textbf{Theorem} (\texttt{eqMp\_triple}). Under the hypotheses displayed in its signature, \texttt{Eq.mp h x = Eq.mp h₃ (Eq.mp h₂ (Eq.mp h₁ x))}.

\textbf{Theorem} (\texttt{systemComponent\_apply}). Under the hypotheses displayed in its signature, \texttt{systemComponent (K := K) f s x = Eq.mp (congrArg (fun n => (pieceSucc (K := K) n).carrier) (Nat.succ\_injective (congrArg (fun n : ℕ => n.pred + 1) (imageIndex\_card f …}.

\textbf{Theorem} (\texttt{systemComponent\_trans\_apply}). Under the hypotheses displayed in its signature, \texttt{systemComponent (K := K) (f.trans g) s x = Eq.mp (congrArg (fun i => ((emSystem (K := K) P).obj i).carrier) (systemImage\_trans (K := K) f g s).symm) (systemComponent (K …}.

\textbf{Theorem} (\texttt{substAt\_trans}). Under the hypotheses displayed in its signature, \texttt{substAt (K := K) (f.trans g) s = (substAt (K := K) g (systemImage (K := K) f s)).comp (systemComponent (K := K) f s)}.

\textbf{Theorem} (\texttt{emMap\_comp}). Under the hypotheses displayed in its signature, \texttt{emMap (K := K) (f.trans g) = (emMap (K := K) g).comp (emMap (K := K) f)}.

\textbf{Definition} (\texttt{EMLab}). The labels in the order presentation: a positive finite arity and an enumeration name.

\textbf{Definition} (\texttt{emArity}). A construction producing a term of \texttt{ℕ}.

\textbf{Theorem} (\texttt{emArity\_pos}). Under the hypotheses displayed in its signature, \texttt{0 < emArity K l}.

\textbf{Theorem} (\texttt{emLab\_small}). Under the hypotheses displayed in its signature, \texttt{\#(EMLab K) ≤ ls K}.

\textbf{Definition} (\texttt{termIndex}). The finite set of indices supporting a term.

\textbf{Definition} (\texttt{termElem}). The element of the small model named by the term's label.

\textbf{Definition} (\texttt{emRealize}). The realization of a support term in the direct limit.

\textbf{Lemma} (\texttt{canon\_congr}). Under the hypotheses displayed in its signature, \texttt{L.canon i x = L.canon j y}.

\textbf{Lemma} (\texttt{pieceEnum\_enum\_heq}). Under the hypotheses displayed in its signature, \texttt{HEq ((pieceEnum (K := K) n hn).enum η) ((pieceEnum (K := K) m hm).enum η)}.

\textbf{Theorem} (\texttt{emRealize\_surjective}). Under the hypotheses displayed in its signature, \texttt{Function.Surjective (emRealize (K := K) (I := I))}.

\textbf{Definition} (\texttt{emSub}). The finite-support model associated with a subset of the linear order.

\textbf{Theorem} (\texttt{emSub\_eq}). Under the hypotheses displayed in its signature, \texttt{emSub (K := K) s = (emSystem (K := K) I).obj ⟨s, hs⟩}.

\textbf{Definition} (\texttt{emSubIncl}). Inclusion of the small finite-support model into the limit.

\textbf{Theorem} (\texttt{pieceModel\_card}). Under the hypotheses displayed in its signature, \texttt{Model.card (pieceModel (K := K) n hn) ≤ ls K}.

\textbf{Theorem} (\texttt{pieceSucc\_card}). Under the hypotheses displayed in its signature, \texttt{Model.card (pieceSucc (K := K) k) ≤ ls K}.

\textbf{Theorem} (\texttt{emSubStrong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (emSubIncl (K := K) s hs)}.

\textbf{Theorem} (\texttt{emSubCard}). Under the hypotheses displayed in its signature, \texttt{Model.card (emSub (K := K) s) ≤ ls K}.

\textbf{Lemma} (\texttt{embeddingOfEq\_cancel}). Under the hypotheses displayed in its signature, \texttt{embeddingOfEq h (embeddingOfEq h.symm y) = y}.

\textbf{Theorem} (\texttt{emSubMono}). Under the hypotheses displayed in its signature, \texttt{∃ g : Language.Embedding K.τ (emSub (K := K) s).carrier (emSub (K := K) t).carrier, K.Strong g ∧ (emSubIncl (K := K) t ht).comp g = emSubIncl (K := K) s hs}.

\textbf{Theorem} (\texttt{emSubCover}). Under the hypotheses displayed in its signature, \texttt{∃ s : Finset I, ∃ hs : s.Nonempty, ∃ y : (emSub (K := K) s).carrier, emSubIncl (K := K) s hs y = x}.

\textbf{Definition} (\texttt{mapTerm}). An order embedding transports a support term by substituting indices.

\textbf{Theorem} (\texttt{termIndex\_mapTerm}). Under the hypotheses displayed in its signature, \texttt{termIndex (K := K) (mapTerm f t) = systemImage (K := K) f (termIndex (K := K) t)}.

\textbf{Lemma} (\texttt{eqMp\_heq}). Under the hypotheses displayed in its signature, \texttt{HEq (Eq.mp h x) x}.

\textbf{Theorem} (\texttt{emRealize\_mapTerm}). Under the hypotheses displayed in its signature, \texttt{emMap (K := K) f (emRealize (K := K) t) = emRealize (K := K) (mapTerm f t)}.

\textbf{Definition} (\texttt{emSkeletonElem}). The distinguished element on a singleton order.

\textbf{Definition} (\texttt{emSkeletonFun}). A construction producing a term of \texttt{(emLimit (K := K) I).obj.carrier}.

\textbf{Definition} (\texttt{skeletonTerm}). The singleton support term.

\textbf{Theorem} (\texttt{termIndex\_skeletonTerm}). Under the hypotheses displayed in its signature, \texttt{termIndex (K := K) (skeletonTerm i) = ⟨\{i\}, Finset.singleton\_nonempty i⟩}.

\textbf{Theorem} (\texttt{emRealize\_skeletonTerm}). Under the hypotheses displayed in its signature, \texttt{emRealize (K := K) (skeletonTerm i) = emSkeletonFun i}.

\textbf{Theorem} (\texttt{emSkeleton\_natural}). Under the hypotheses displayed in its signature, \texttt{emMap (K := K) f (emSkeletonFun (K := K) i) = emSkeletonFun (K := K) (f i)}.

\textbf{Definition} (\texttt{embFin2}). The unique order embedding sending \texttt{0 ↦ i} and \texttt{1 ↦ j} when \texttt{i < j}.

\textbf{Theorem} (\texttt{embFin2\_zero}). Under the hypotheses displayed in its signature, \texttt{embFin2 i j hij (ULift.up 0) = i}.

\textbf{Theorem} (\texttt{embFin2\_one}). Under the hypotheses displayed in its signature, \texttt{embFin2 i j hij (ULift.up 1) = j}.

\textbf{Lemma} (\texttt{orderEmbOfFin\_univ}). Under the hypotheses displayed in its signature, \texttt{(Finset.univ : Finset (Fin m)).orderEmbOfFin (by simp) i = i}.

\textbf{Lemma} (\texttt{subIncl\_subsetEnum\_slot0}). Under the hypotheses displayed in its signature, \texttt{subIncl (colorWitness (K := K) n hn).mem (colorWitness (K := K) n hn).base (rangeSet hm e) ((subsetEnum (K := K) hm hn e).enum (slot K m ⟨0, hm⟩)) = (colorWitness (K := …}.

\textbf{Theorem} (\texttt{emSkeletonFun\_fin2\_distinct}). Under the hypotheses displayed in its signature, \texttt{emSkeletonFun (K := K) (I := ULift.\{u, 0\} (Fin 2)) (ULift.up 0) ≠ emSkeletonFun (K := K) (I := ULift.\{u, 0\} (Fin 2)) (ULift.up 1)}.

\textbf{Theorem} (\texttt{emSkeletonFun\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (emSkeletonFun (K := K) (I := I))}.

\textbf{Definition} (\texttt{emSkeleton}). A construction producing a term of \texttt{I ↪ (emLimit (K := K) I).obj.carrier}.

\textbf{Theorem} (\texttt{emCardLower}). Under the hypotheses displayed in its signature, \texttt{\#I ≤ Model.card (emLimit (K := K) I).obj}.

\textbf{Definition} (\texttt{supportTermToProd}). Injecting support terms into pairs of a label and a finite support set.

\textbf{Theorem} (\texttt{supportTermToProd\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (supportTermToProd (K := K) (I := I))}.

\textbf{Theorem} (\texttt{emCardUpper}). The upper bound on the cardinality of the model.

\textbf{Theorem} (\texttt{pattern\_equiv\_of\_embeddings}). Under the hypotheses displayed in its signature, \texttt{(∀ i j, emRealize (K := K) (t i) = emRealize (K := K) (t j) ↔ emRealize (K := K) (s i) = emRealize (K := K) (s j)) ∧ (∀ \{k\} (f : K.τ.Functions k) (idx : Fin k → Fin n) …}.

\textbf{Theorem} (\texttt{emPatternDetermines}). Equality, function values, and relations on realized terms are determined by the order pattern.

\textbf{Definition} (\texttt{emOrderPresentation}). The Ehrenfeucht–Mostowski order presentation for an AEC with arbitrarily large models.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/Presentation.lean}{AEC/Section2/Presentation.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The image of a nonempty index set under an order embedding}{The image of a nonempty index set under an order embedding}}\label{lean:AEC.Section2.Reindex}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section2.Presentation} (sections/02-reduction-orders.tex, lines 282--284).}\par\smallskip

\textbf{Definition} (\texttt{mapped}). The image of a nonempty index set under an order embedding.

\textbf{Definition} (\texttt{FamilyCode.pull}). A diagram transported along an order embedding of the index set. The atomic codes themselves are indexed by enumeration names, so only the subset that carries each code moves.

\textbf{Theorem} (\texttt{mapped\_mem\_properSubs}). Under the hypotheses displayed in its signature, \texttt{v.map e.toEmbedding ∈ properSubs (t.map e.toEmbedding)}.

\textbf{Theorem} (\texttt{exists\_proper\_preimage}). Every nonempty proper subset of an embedded index set is the embedded image of one.

\textbf{Theorem} (\texttt{displayed\_mapped}). Under the hypotheses displayed in its signature, \texttt{displayed (fun i => base (e i)) t = displayed base (mapped e t)}.

\textbf{Theorem} (\texttt{subHull\_congr}). Under the hypotheses displayed in its signature, \texttt{subHull hM base t₁ = subHull hM base t₂}.

\textbf{Theorem} (\texttt{lowerRanges\_mapped}). Under the hypotheses displayed in its signature, \texttt{lowerRanges t (fun u \_ => subHull hM (fun i => base (e i)) u) = lowerRanges (mapped e t) (fun u \_ => subHull hM base u)}.

\textbf{Theorem} (\texttt{subHull\_mapped}). The hull of an embedded tuple is the hull of its image. The covered set of elements of \texttt{M} depends on the tuple only through the set of displayed elements and the smaller hulls.

\textbf{Theorem} (\texttt{orderEmbOfFin\_mapped}). Under the hypotheses displayed in its signature, \texttt{(s.map e.toEmbedding).orderEmbOfFin (Finset.card\_map e.toEmbedding) i = e (s.orderEmbOfFin rfl i)}.

\textbf{Theorem} (\texttt{orderEmbOfFin\_cast}). Moving along a proof that two finite cardinals agree does not change the increasing enumeration.

\textbf{Theorem} (\texttt{subsetPreimage\_mapped\_ambient}). The displayed element named by position \texttt{i} is unchanged when the index set is embedded.

\textbf{Theorem} (\texttt{subIncl\_mapped\_heq}). Under the hypotheses displayed in its signature, \texttt{HEq (subIncl hM (fun i => base (e i)) t) (subIncl hM base (mapped e t))}.

\textbf{Theorem} (\texttt{subModel\_mapped}). Under the hypotheses displayed in its signature, \texttt{subModel hM (fun i => base (e i)) t = subModel hM base (mapped e t)}.

\textbf{Theorem} (\texttt{cast\_incl\_apply}). An inclusion transported along an equality of models is the other inclusion.

\textbf{Theorem} (\texttt{subIncl\_cast\_apply}). Transport of an inclusion along the equality of the two hulls.

\textbf{Theorem} (\texttt{subsetPreimage\_mapped}). Under the hypotheses displayed in its signature, \texttt{HEq (subsetPreimage hM (fun j => base (e j)) t i) (subsetPreimage hM base (mapped e t) (Fin.cast (Finset.card\_map e.toEmbedding).symm i))}.

\textbf{Theorem} (\texttt{incl\_heq\_apply}). Values that correspond across an equality of models have the same image when the inclusions correspond.

\textbf{Theorem} (\texttt{subsetEnum\_heq}). Under the hypotheses displayed in its signature, \texttt{HEq ((subsetEnumerated hM (fun i => base (e i)) (hbase.comp e.injective) t).enum η) ((subsetEnumerated hM base hbase (mapped e t)).enum η)}.

\textbf{Theorem} (\texttt{atom\_mapped}). The atomic diagram of a subset, read from the embedded indices, is the atomic diagram of the image subset.

\textbf{Theorem} (\texttt{ambient\_enum\_mapped}). Under the hypotheses displayed in its signature, \texttt{subIncl hM (fun i => base (e i)) t ((subsetEnumerated hM (fun i => base (e i)) (hbase.comp e.injective) t).enum η) = subIncl hM base (mapped e t) ((subsetEnumerated hM …}.

\textbf{Theorem} (\texttt{readFamily\_pull}). The color of an embedded tuple is the reindexing of the color of the original tuple. This is the restriction of an n-color to an m-subset.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/Reindex.lean}{AEC/Section2/Reindex.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 285--288 --- Theorem 2.6}
(3)\enspace For every finite nonempty $s\subseteq I$, the elements labeled
on $s$ form a strong submodel $E_s(I)$ of cardinality at most $\ell$.
For $s\subseteq t$ these submodels are strongly included, and
$E(I)=\bigcup_s E_s(I)$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 289--291 --- Theorem 2.6}
(4)\enspace $|I|\leq\|E(I)\|\leq |I|+\ell$. In particular, for every
infinite $\kappa\geq\ell$, $\K$ has a model of cardinality exactly
$\kappa$.
\end{sourcequote}

\subsubsection{\texorpdfstring{An Ehrenfeucht–Mostowski order presentation for an AEC with arbitrarily large models}{An EhrenfeuchtMostowski order presentation for an AEC with arbitrarily large models}}\label{lean:AEC.Section2.OrderPresentation}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 293--295 --- Theorem 2.6}
Here a subpresentation is identified with its image under the
canonical strong map when an inclusion of underlying universes is
convenient.
\end{sourcequote}

\textbf{Structure} (\texttt{OrderPresentation}). An Ehrenfeucht–Mostowski order presentation for an AEC with arbitrarily large models. \texttt{E} sends a nonempty linear order to a model, and an order embedding to a strong map, by substituting indices in finitely supported labeled terms.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/OrderPresentation.lean}{AEC/Section2/OrderPresentation.lean}}\par\smallskip

\subsubsection{\texorpdfstring{When the image of \texttt{f} lies in the image of \texttt{g}, injectivity of \texttt{g} produces the unique factor \texttt{A ↪ B}}{When the image of f lies in the image of g, injectivity of g produces the unique factor A B}}\label{lean:AEC.Section2.FiniteHull}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 299--305 --- proof of Theorem 2.6}
\emph{Proof.}\enspace Take an arbitrarily large $M\in\K$ and distinct elements
$(a_i)_{i\in A}$ indexed by a large ordinal $A$. Recursively on the
positive finite size of $s\subseteq A$, choose $M_s\leq_\K M$ of
cardinality at most $\ell$ containing the displayed elements on $s$
and every $M_t$ for nonempty $t\subsetneq s$. There are only finitely
many such $t$, so the LS axiom applies with bound $\ell$. Coherence
gives $M_t\leq_\K M_s$.
\end{sourcequote}

\textbf{Definition} (\texttt{factorEmbedding}). When the image of \texttt{f} lies in the image of \texttt{g}, injectivity of \texttt{g} produces the unique factor \texttt{A ↪ B}. It preserves and reflects the language because both outer maps do.

\textbf{Theorem} (\texttt{factorEmbedding\_comp}). Under the hypotheses displayed in its signature, \texttt{g.comp (factorEmbedding f g himg) = f}.

\textbf{Structure} (\texttt{ChosenHull}). One application of the Löwenheim–Skolem axiom: a strong submodel through \texttt{A}.

\textbf{Definition} (\texttt{chosenHull}). A construction producing a term of \texttt{ChosenHull K M A}.

\textbf{Definition} (\texttt{properSubs}). The nonempty subsets of \texttt{s} of strictly smaller cardinality.

\textbf{Theorem} (\texttt{mem\_properSubs}). Under the hypotheses displayed in its signature, \texttt{t ∈ properSubs s ↔ t ⊆ s ∧ t.Nonempty ∧ t.card < s.card}.

\textbf{Definition} (\texttt{displayed}). The displayed elements of \texttt{s}.

\textbf{Definition} (\texttt{lowerRanges}). The ranges of the hulls of the nonempty proper subsets of \texttt{s}.

\textbf{Definition} (\texttt{subHullStep}). One step of the hull recursion: the displayed elements of \texttt{s}, together with the ranges of the hulls of its nonempty proper subsets.

\textbf{Theorem} (\texttt{cardRel\_wf}). Under the hypotheses displayed in its signature, \texttt{WellFounded (fun a b : \{t : Finset (Fin n) // t.Nonempty\} => a.1.card < b.1.card)}.

\textbf{Definition} (\texttt{subHull}). Hulls of the nonempty subsets of a finite set of displayed elements, built by recursion on the size of the subset.

\textbf{Theorem} (\texttt{subHull\_eq}). Under the hypotheses displayed in its signature, \texttt{subHull hM base s = subHullStep hM base s fun t \_ => subHull hM base t}.

\textbf{Definition} (\texttt{subModel}). The strong submodel assigned to a nonempty finite set of displayed elements.

\textbf{Definition} (\texttt{subIncl}). A construction producing a term of \texttt{Language.Embedding K.τ (subModel hM base s).carrier M.carrier}.

\textbf{Theorem} (\texttt{subModel\_mem}). Under the hypotheses displayed in its signature, \texttt{K.Mem (subModel hM base s)}.

\textbf{Theorem} (\texttt{subIncl\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (subIncl hM base s)}.

\textbf{Theorem} (\texttt{subIncl\_covers}). Under the hypotheses displayed in its signature, \texttt{∃ x, subIncl hM base s x = a}.

\textbf{Theorem} (\texttt{subModel\_card}). Finitely many smaller hulls, each of size at most \texttt{LS(K)}, still have size at most \texttt{LS(K)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/FiniteHull.lean}{AEC/Section2/FiniteHull.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 307--316 --- proof of Theorem 2.6}
Choose a surjective enumeration
$(m_{s,\eta})_{\eta<\ell}$ of each $M_s$, allowing repetitions. If
$s=\{i_0<\cdots<i_{n-1}\}$, require $m_{s,j}=a_{i_j}$ for $j<n$.
For an $n$-element set $s$, its color is the complete atomic diagram,
including negations and equalities, of all the enumerations
\[
(m_{t,\eta})_{\eta<\ell},
\qquad \varnothing\ne t\subseteq s,
\]
with the subsets of $s$ named by their relative positions.
\end{sourcequote}

\subsubsection{\texorpdfstring{The atomic diagrams of the hulls of all nonempty subsets of an \texttt{n}-tuple, together with the equalities …}{The atomic diagrams of the hulls of all nonempty subsets of an n-tuple, together with the equalities ...}}\label{lean:AEC.Section2.FamilyCode}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 316--320 --- proof of Theorem 2.6}
This
diagram includes formulas involving entries from different
enumerations. There are at most $\ell$ names and atomic formulas
for each fixed $n$, so its possible colors belong to a fixed set of
cardinality at most $2^\ell$.
\end{sourcequote}

\textbf{Structure} (\texttt{FamilyCode}). The atomic diagrams of the hulls of all nonempty subsets of an \texttt{n}-tuple, together with the equalities between names drawn from different hulls. Those cross-equalities are the atomic formulas that mention entries of more than one enumeration.

\textbf{Theorem} (\texttt{displayed\_covered}). Under the hypotheses displayed in its signature, \texttt{base i ∈ (subHull hM base t).1}.

\textbf{Definition} (\texttt{subsetPreimage}). A preimage, in the hull, of each displayed element.

\textbf{Theorem} (\texttt{subsetPreimage\_spec}). Under the hypotheses displayed in its signature, \texttt{subIncl hM base t (subsetPreimage hM base t i) = base (t.1.orderEmbOfFin rfl i)}.

\textbf{Theorem} (\texttt{subsetPreimage\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (subsetPreimage hM base t)}.

\textbf{Theorem} (\texttt{subModel\_nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty (subModel hM base t).carrier}.

\textbf{Definition} (\texttt{subsetEnumerated}). The hull of a nonempty subset, enumerated so that the first names are its displayed elements.

\textbf{Definition} (\texttt{readFamily}). The color of an \texttt{n}-tuple is the diagram of every nonempty subtuple, with names from different subtuples identified when they name the same element of \texttt{M}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/FamilyCode.lean}{AEC/Section2/FamilyCode.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A cast along a proof that an index equals itself does not change a diagram}{A cast along a proof that an index equals itself does not change a diagram}}\label{lean:AEC.Section2.CoherentColor}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 322--328 --- proof of Theorem 2.6}
We choose colors $d_n$, for $n\geq1$, so that for every finite $n$
there are samples of arbitrarily large cardinality homogeneous in
colors $d_1,\ldots,d_n$. Suppose $d_1,\ldots,d_{n-1}$ have been
chosen with this property. For any prescribed target cardinal,
choose such a sample large enough for Lemma~2.5
at arity $n$ and thin it to an $n$-homogeneous set of the target
cardinality.
\end{sourcequote}

\textbf{Theorem} (\texttt{cast\_family\_self}). A cast along a proof that an index equals itself does not change a diagram.

\textbf{Theorem} (\texttt{extendIndex}). The index forced by \texttt{m ≤ n + 1} and \texttt{¬ m ≤ n}.

\textbf{Definition} (\texttt{extendColor}). Colors through arity \texttt{n}, extended by one new color at arity \texttt{n + 1}.

\textbf{Theorem} (\texttt{extendColor\_of\_le}). Under the hypotheses displayed in its signature, \texttt{extendColor d c m hm hm0 = d m h hm0}.

\textbf{Definition} (\texttt{JointSample}). A sample of size at least \texttt{κ} whose every positive \texttt{m}-tuple, \texttt{m ≤ n}, has diagram \texttt{d m}.

\textbf{Theorem} (\texttt{tupleCode\_subtype}). The diagram of an \texttt{m}-tuple is unchanged by viewing its indices as elements of a subset.

\textbf{Structure} (\texttt{Tower}). Colors \texttt{d₁, …, dₙ} for which arbitrarily large samples are homogeneous at every arity up to \texttt{n}.

\textbf{Definition} (\texttt{towerZero}). There is no positive arity at most \texttt{0}, so the empty tower asks only for large samples.

\textbf{Theorem} (\texttt{exists\_extend}). One new color at arity \texttt{n + 1}, chosen so that samples already homogeneous for the earlier colors thin to arbitrarily large \texttt{(n + 1)}-homogeneous samples.

\textbf{Definition} (\texttt{towerSucc}). A construction producing a term of \texttt{Tower K (n + 1)}.

\textbf{Definition} (\texttt{colorTower}). A construction producing a term of \texttt{(n : ℕ) → Tower K n}.

\textbf{Definition} (\texttt{standardColor}). The standard color \texttt{dₙ}.

\textbf{Theorem} (\texttt{standardColor\_unbounded}). Under the hypotheses displayed in its signature, \texttt{MonoSample (K := K) (standardColor (K := K) n hn) κ}.

\textbf{Theorem} (\texttt{tower\_color\_eq\_standard}). A color stored in a taller tower is the standard color of its own arity.

\textbf{Theorem} (\texttt{orderEmb\_card\_le}). An order embedding of index sets cannot raise cardinality.

\textbf{Theorem} (\texttt{standardColor\_restrict}). \texttt{dₙ} restricts along every order embedding to the earlier color \texttt{dₘ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/CoherentColor.lean}{AEC/Section2/CoherentColor.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 328--332 --- proof of Theorem 2.6}
The earlier colors are retained. If every possible
$n$-color supported only boundedly large such thinnings, the
supremum of the bounds over the set of colors would bound all
thinnings, a contradiction. Thus one color $d_n$ supports
arbitrarily large thinnings.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 332--336 --- proof of Theorem 2.6}
It restricts on every smaller subset
to the previously chosen colors. This proves the recursion and
its coherence. It asserts finite-stage realizability in
arbitrarily large samples; it does not require an infinite
simultaneous homogeneous set inside one sample.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 338--345 --- proof of Theorem 2.6}
For a nonempty linear order $I$, introduce symbols $(s,\eta)$ for
each finite nonempty $s\subseteq I$ and $\eta<\ell$, with $s$
listed increasingly. Equate $(s,\eta)$ and $(t,\zeta)$ when the
color $d_{|s\cup t|}$ says that the corresponding entries are
equal. Coherence makes this independent of passage to a larger
finite set of indices. Reflexivity, symmetry, and transitivity
hold because any finite instance occurs in a realized color.
Form the quotient by this equivalence relation.
\end{sourcequote}

\subsubsection{\texorpdfstring{A model enumerated by the ordinals below \texttt{LS(K)}, repetitions allowed}{A model enumerated by the ordinals below LS(K), repetitions allowed}}\label{lean:AEC.Section2.AtomCode}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 347--351 --- proof of Theorem 2.6}
Interpret a relation on finitely many quotient elements in a
color on the union of their supports. For a function symbol,
evaluate it in the enumerated model on that union and use a name
for its value. All its arguments belong to that enumerated model,
and the model is a substructure, so the value has such a name.
\end{sourcequote}

\textbf{Structure} (\texttt{Enumerated}). A model enumerated by the ordinals below \texttt{LS(K)}, repetitions allowed.

\textbf{Structure} (\texttt{AtomCode}). The quantifier-free diagram of an enumeration: which names are equal, which relations hold, and a name for each function value.

\textbf{Definition} (\texttt{Enumerated.leastName}). The least enumeration name of an element.

\textbf{Theorem} (\texttt{WellFoundedLT.not\_lt\_min\_of}). Under the hypotheses displayed in its signature, \texttt{¬ x < WellFoundedLT.min s h}.

\textbf{Theorem} (\texttt{WellFoundedLT.min\_unique}). Under the hypotheses displayed in its signature, \texttt{WellFoundedLT.min s h₁ = WellFoundedLT.min s h₂}.

\textbf{Theorem} (\texttt{Enumerated.enum\_leastName}). Under the hypotheses displayed in its signature, \texttt{E.enum (E.leastName x) = x}.

\textbf{Theorem} (\texttt{AtomCode.ext}). Under the hypotheses displayed in its signature, \texttt{a = b}.

\textbf{Definition} (\texttt{AtomCode.read}). Read the diagram off an enumerated model. Function values are recorded by their least name, so the diagram depends on the enumeration only.

\textbf{Theorem} (\texttt{AtomCode.read\_congr}). Equal carriers and equal enumerations determine the same diagram. The least name of a value does not depend on which surjectivity proof is used.

\textbf{Theorem} (\texttt{AtomCode.read\_apply}). Under the hypotheses displayed in its signature, \texttt{E.enum ((AtomCode.read E).apply f xs) = Language.Structure.funMap f (E.enum ∘ xs)}.

\textbf{Theorem} (\texttt{AtomCode.same\_iff}). Names that agree in one enumeration agree in the other when the diagrams coincide.

\textbf{Theorem} (\texttt{AtomCode.hold\_iff}). Under the hypotheses displayed in its signature, \texttt{Language.Structure.RelMap r (E.enum ∘ xs) ↔ Language.Structure.RelMap r (F.enum ∘ xs)}.

\textbf{Theorem} (\texttt{AtomCode.apply\_eq}). Under the hypotheses displayed in its signature, \texttt{(AtomCode.read E).apply f xs = (AtomCode.read F).apply f xs}.

\textbf{Definition} (\texttt{Enumerated.name}). A chosen name for \texttt{x} in \texttt{E}.

\textbf{Theorem} (\texttt{Enumerated.enum\_name}). Under the hypotheses displayed in its signature, \texttt{E.enum (E.name x) = x}.

\textbf{Definition} (\texttt{codeEmbedding}). Send each element of \texttt{E} to the element of \texttt{F} named by the same enumeration index. Equal diagrams make this a bijective embedding.

\textbf{Theorem} (\texttt{codeEmbedding\_surjective}). Under the hypotheses displayed in its signature, \texttt{Function.Surjective (codeEmbedding h)}.

\textbf{Definition} (\texttt{codeEquiv}). Equal diagrams give a structure equivalence.

\textbf{Theorem} (\texttt{codeStrong}). A structure equivalence out of a member of \texttt{K} is a strong embedding.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/AtomCode.lean}{AEC/Section2/AtomCode.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 352--356 --- proof of Theorem 2.6}
Changing representatives or enlarging the finite support gives
the same quotient element by the complete atomic diagram and
coherence. A constant can be evaluated using any one nonempty
finite support. Two such evaluations agree in a color on their
union. Thus these rules define a $\tau$-structure $E(I)$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Reading a family depends only on the enumerated elements, not on which injectivity proof is supplied}{Reading a family depends only on the enumerated elements, not on which injectivity proof is supplied}}\label{lean:AEC.Section2.ColorSelect}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 358--362 --- proof of Theorem 2.6}
Let $E_s(I)$ consist of the elements named by $(s,\eta)$,
$\eta<\ell$. The color $d_{|s|}$ makes this a full enumerated copy
of one of the actual models $M_s$ in a sample. Names with support
$t\subseteq s$ are included in this copy: their equalities with
names in the enumeration on $s$ were recorded.
\end{sourcequote}

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{Inhabited (FamilyCode K n)}.

\textbf{Theorem} (\texttt{readFamily\_eq}). Reading a family depends only on the enumerated elements, not on which injectivity proof is supplied.

\textbf{Definition} (\texttt{tupleCode}). The diagram of \texttt{n} increasing indices from an injective tuple.

\textbf{Definition} (\texttt{MonoSample}). A sample of size at least \texttt{κ} in which every \texttt{n}-tuple has diagram \texttt{c}.

\textbf{Theorem} (\texttt{le\_sum\_apply}). Each summand is at most the indexed sum.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/ColorSelect.lean}{AEC/Section2/ColorSelect.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The ordinals below the initial ordinal of \texttt{LS(K)}}{The ordinals below the initial ordinal of LS(K)}}\label{lean:AEC.Section2.Enumeration}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section2.ColorSelect} (sections/02-reduction-orders.tex, lines 358--362).}\par\smallskip

\textbf{Definition} (\texttt{Enum}). The ordinals below the initial ordinal of \texttt{LS(K)}. Every hull of size at most \texttt{LS(K)} is enumerated by this type.

\textbf{Theorem} (\texttt{enum\_card}). Under the hypotheses displayed in its signature, \texttt{\#(Enum K) = ls K}.

\textbf{Theorem} (\texttt{enum\_noMax}). Under the hypotheses displayed in its signature, \texttt{NoMaxOrder (Enum K)}.

\textbf{Theorem} (\texttt{enum\_nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty (Enum K)}.

\textbf{Definition} (\texttt{enumNth}). The \texttt{n}-th element of the enumeration order.

\textbf{Theorem} (\texttt{enumNth\_succ\_lt}). Under the hypotheses displayed in its signature, \texttt{enumNth K n < enumNth K (n + 1)}.

\textbf{Theorem} (\texttt{enumNth\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono (enumNth K)}.

\textbf{Definition} (\texttt{slot}). The first \texttt{n} enumeration names.

\textbf{Theorem} (\texttt{slot\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (slot K n)}.

\textbf{Definition} (\texttt{inSlot}). An enumeration name among the first \texttt{n}.

\textbf{Theorem} (\texttt{slot\_card}). Under the hypotheses displayed in its signature, \texttt{\#(\{e : Enum K // inSlot K n e\}) = n}.

\textbf{Theorem} (\texttt{complement\_card}). Names outside the first \texttt{n} still have cardinality \texttt{LS(K)}.

\textbf{Definition} (\texttt{enumRest}). An injection of a small nonempty set into the enumeration names outside the first \texttt{n}.

\textbf{Definition} (\texttt{enumOf}). A surjection from the enumeration onto a nonempty set of size at most \texttt{LS(K)}, sending the first \texttt{n} names to a prescribed injective tuple.

\textbf{Theorem} (\texttt{enumOf\_slot}). Under the hypotheses displayed in its signature, \texttt{enumOf hα seed hseed (slot K n i) = seed i}.

\textbf{Theorem} (\texttt{enumRest\_irrel}). Under the hypotheses displayed in its signature, \texttt{enumRest hα n = enumRest hα' n}.

\textbf{Theorem} (\texttt{enumOf\_congr}). Under the hypotheses displayed in its signature, \texttt{enumOf hα seed hseed = enumOf hα' seed' hseed'}.

\textbf{Theorem} (\texttt{enumOf\_point\_heq}). An enumeration is unchanged by transporting its carrier along an equality, and by transporting the finite seed along an equality of its length.

\textbf{Theorem} (\texttt{enumOf\_surjective}). Under the hypotheses displayed in its signature, \texttt{Function.Surjective (enumOf hα seed hseed)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section2/Enumeration.lean}{AEC/Section2/Enumeration.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 362--368 --- proof of Theorem 2.6}
If $s\subseteq u$,
the pair $E_s(I)\subseteq E_u(I)$ is isomorphic to an actual pair
$M_s\leq_\K M_u$ from a realization of $d_{|u|}$. Isomorphism
invariance therefore makes the inclusion strong. The family of
these small models is directed and covers the constructed
structure. Its directed union belongs to $\K$, with all
$E_s(I)\leq_\K E(I)$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 370--377 --- proof of Theorem 2.6}
For an order embedding $f:I\longrightarrow J$, substitution
$(s,\eta)\mapsto(f[s],\eta)$ respects every defining diagram and
every inequality of names. It therefore induces an embedding
$E(f):E(I)\longrightarrow E(J)$. On each finite-support model it
is an isomorphism onto $E_{f[s]}(J)\leq_\K E(J)$. The
common-upper-bound clause applied to their directed union shows
that the whole image is strong in $E(J)$. Substitution also
proves $E(\id)=\id$ and $E(g\circ f)=E(g)\circ E(f)$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 379--386 --- proof of Theorem 2.6}
Define $a_i$ by the first designated name on the singleton $\{i\}$.
The recorded equalities identify this with the designated name
for $i$ on any larger finite support. Distinct indices give
distinct elements because every relevant sample had that
property. The labels are indexed by $(n,\eta)$ with $n\geq1$
finite and $\eta<\ell$, so there are at most $\ell$ of them.
Counting finite supports proves the upper bound on size, and the
distinct displayed elements prove the lower bound.
\end{sourcequote}

\clearpage
\setcounter{section}{2}
\section{\texorpdfstring{Reversing maps on bounded tuples}{Reversing maps on bounded tuples}}\label{sec:3}

\begin{figure}[H]
\centering
\includegraphics[width=419pt,height=0.80\textheight,keepaspectratio]{blueprint-s03-reversing-maps-on-bounded-tuples.png}
\caption{Blueprint of Section 3: its subsections, with an arrow from A to B when a Lean module placed in A imports one placed in B}
\end{figure}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 4--8}
Throughout this Section, $\K$ is categorical unboundedly often,
$\ell=\LS(\K)$, and $E$ is the presentation of
Theorem~2.6. The aim is to reverse a strong
self-map on any one fixed bounded tuple in every sufficiently large
categoricity model.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 8--12}
We first construct index orders with uniformly
controlled short-tuple orbits.  Homogeneous-order orbit bounds already
play a role in Shelah's work; compare [She09, IV.5.1].
The alignment and elimination below establish the form needed at arbitrary
categoricity cardinals.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 14--18}
For comparison, [BV15, Fact~1.4 and the discussion of Claim~1.5,
pp.~3--4] records syntactic-characterization results
under exponentiation or cofinality conditions and a gap in the attempted
unrestricted extension. The bounded-tuple reversal needed here is proved
directly in Theorem~3.11.
\end{sourcequote}

\subsection{\texorpdfstring{Finite-support orders and their cuts}{Finite-support orders and their cuts}}\label{sub:3.1}

\subsubsection{\texorpdfstring{The rational coefficient of an \texttt{H(δ)} vector at a \texttt{Γδ} index}{The rational coefficient of an H(delta) vector at a Gammadelta index}}\label{lean:AEC.Section3.HausdorffOrder}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 24--32 --- Definition 3.1}
\textbf{Definition 3.1}.\enspace For an infinite limit ordinal $\delta$, set
\[
\Gamma_\delta=\Z^{(\delta)},\qquad
H(\delta)=\Q^{(\Gamma_\delta)}.
\]
Parentheses denote finite support. Both groups are ordered by their
greatest differing coordinate. Write $e_\alpha$ for the integer basis
vector at $\alpha<\delta$ and $u_g$ for the rational basis vector at
$g\in\Gamma_\delta$.
\end{sourcequote}

\textbf{Definition} (\texttt{coeff}). The rational coefficient of an \texttt{H(δ)} vector at a \texttt{Γδ} index.

\textbf{Definition} (\texttt{coeffZ}). The integer coefficient of a \texttt{Γδ} vector.

\textbf{Definition} (\texttt{smulQ}). Multiply every rational coefficient by \texttt{r}.

\textbf{Lemma} (\texttt{coeff\_smulQ}). Under the hypotheses displayed in its signature, \texttt{coeff (smulQ r a) g = r * coeff a g}.

\textbf{Lemma} (\texttt{smulQ\_add}). Under the hypotheses displayed in its signature, \texttt{smulQ r (a + b) = smulQ r a + smulQ r b}.

\textbf{Lemma} (\texttt{coeff\_add}). Under the hypotheses displayed in its signature, \texttt{coeff (a + b) g = coeff a g + coeff b g}.

\textbf{Lemma} (\texttt{coeff\_neg}). Under the hypotheses displayed in its signature, \texttt{coeff (-a) g = -coeff a g}.

\textbf{Lemma} (\texttt{coeffZ\_neg}). Under the hypotheses displayed in its signature, \texttt{coeffZ (-g) i = -coeffZ g i}.

\textbf{Lemma} (\texttt{coeffZ\_basis\_self}). Under the hypotheses displayed in its signature, \texttt{coeffZ (basisZ i) i = 1}.

\textbf{Lemma} (\texttt{coeffZ\_basis\_of\_ne}). Under the hypotheses displayed in its signature, \texttt{coeffZ (basisZ i) j = 0}.

\textbf{Lemma} (\texttt{rat\_add\_lt\_add\_right}). Under the hypotheses displayed in its signature, \texttt{p + r < q + r}.

\textbf{Lemma} (\texttt{rat\_mul\_lt\_mul\_left}). Under the hypotheses displayed in its signature, \texttt{r * p < r * q}.

\textbf{Lemma} (\texttt{one\_lt\_two\_rat}). Under the hypotheses displayed in its signature, \texttt{(1 : ℚ) < 2}.

\textbf{Lemma} (\texttt{half\_pos\_rat}). Under the hypotheses displayed in its signature, \texttt{(0 : ℚ) < 1 / 2}.

\textbf{Lemma} (\texttt{half\_lt\_one\_rat}). Under the hypotheses displayed in its signature, \texttt{(1 : ℚ) / 2 < 1}.

\textbf{Lemma} (\texttt{addRight\_lt}). Under the hypotheses displayed in its signature, \texttt{x + c < y + c}.

\textbf{Lemma} (\texttt{addRight\_lt\_iff}). Under the hypotheses displayed in its signature, \texttt{x + c < y + c ↔ x < y}.

\textbf{Definition} (\texttt{addRightOrderIso}). Translation is an order automorphism of \texttt{H(δ)}.

\textbf{Lemma} (\texttt{neg\_lt\_neg\_H}). Under the hypotheses displayed in its signature, \texttt{-y < -x}.

\textbf{Lemma} (\texttt{neg\_le\_neg\_iff\_H}). Under the hypotheses displayed in its signature, \texttt{-x ≤ -y ↔ y ≤ x}.

\textbf{Lemma} (\texttt{smulQ\_lt}). Under the hypotheses displayed in its signature, \texttt{smulQ r a < smulQ r b}.

\textbf{Lemma} (\texttt{smulQ\_pos}). Under the hypotheses displayed in its signature, \texttt{0 < smulQ r a}.

\textbf{Lemma} (\texttt{basisQ\_pos}). Under the hypotheses displayed in its signature, \texttt{0 < basisQ (δ := δ) g}.

\textbf{Lemma} (\texttt{sub\_pos\_of\_lt}). Under the hypotheses displayed in its signature, \texttt{0 < b - a}.

\textbf{Lemma} (\texttt{dense}). Under the hypotheses displayed in its signature, \texttt{∃ c : HOrder δ, a < c ∧ c < b}.

\textbf{Lemma} (\texttt{neg\_lt\_zero\_of\_pos}). Under the hypotheses displayed in its signature, \texttt{-a < 0}.

\textbf{Lemma} (\texttt{noBot}). Under the hypotheses displayed in its signature, \texttt{∃ b : HOrder δ, b < a}.

\textbf{Lemma} (\texttt{noTop}). Under the hypotheses displayed in its signature, \texttt{∃ c : HOrder δ, a < c}.

\textbf{Lemma} (\texttt{card\_ordIndex}). Under the hypotheses displayed in its signature, \texttt{\#(OrdIndex δ) = lift.\{u + 1\} δ.card}.

\textbf{Lemma} (\texttt{aleph0\_le\_card\_of\_isSuccLimit}). Under the hypotheses displayed in its signature, \texttt{ℵ₀ ≤ δ.card}.

\textbf{Lemma} (\texttt{infinite\_ordIndex}). Under the hypotheses displayed in its signature, \texttt{Infinite (OrdIndex δ)}.

\textbf{Lemma} (\texttt{card\_gamma}). Under the hypotheses displayed in its signature, \texttt{\#(Gamma δ) = lift.\{u + 1\} δ.card}.

\textbf{Lemma} (\texttt{infinite\_gamma}). Under the hypotheses displayed in its signature, \texttt{Infinite (Gamma δ)}.

\textbf{Lemma} (\texttt{card\_eq}). Under the hypotheses displayed in its signature, \texttt{lift.\{u + 1\} δ.card = \#(HOrder δ)}.

\textbf{Definition} (\texttt{rankOf}). The greatest \texttt{Γδ} coordinate at which a nonzero vector of \texttt{H(δ)} is nonzero.

\textbf{Lemma} (\texttt{le\_rankOf}). Under the hypotheses displayed in its signature, \texttt{j ≤ rankOf a ha}.

\textbf{Lemma} (\texttt{coeff\_eq\_zero\_of\_rank\_lt}). Under the hypotheses displayed in its signature, \texttt{coeff a j = 0}.

\textbf{Lemma} (\texttt{coeff\_rank\_pos}). Under the hypotheses displayed in its signature, \texttt{0 < coeff a (rankOf a ha.ne')}.

\textbf{Lemma} (\texttt{basisQ\_lt\_of\_lt\_rank}). Under the hypotheses displayed in its signature, \texttt{basisQ g < a}.

\textbf{Lemma} (\texttt{neg\_basisZ\_lt\_of\_support}). Under the hypotheses displayed in its signature, \texttt{-basisZ β < g}.

\textbf{Lemma} (\texttt{basisQ\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (basisQ (δ := δ))}.

\textbf{Lemma} (\texttt{basisZ\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (basisZ (δ := δ))}.

\textbf{Definition} (\texttt{lowBasis}). \texttt{u} at the negative basis vector \texttt{-e\_α}.

\textbf{Lemma} (\texttt{lowBasis\_pos}). Under the hypotheses displayed in its signature, \texttt{0 < lowBasis (δ := δ) α}.

\textbf{Lemma} (\texttt{lowBasis\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (lowBasis (δ := δ))}.

\textbf{Lemma} (\texttt{lowBasis\_lt\_of\_support}). Under the hypotheses displayed in its signature, \texttt{lowBasis α < a}.

\textbf{Lemma} (\texttt{cof\_ordIndex}). Under the hypotheses displayed in its signature, \texttt{Order.cof (OrdIndex δ) = lift.\{u + 1\} (\_root\_.Ordinal.cof δ)}.

\textbf{Lemma} (\texttt{aleph0\_le\_cof\_ordIndex}). Under the hypotheses displayed in its signature, \texttt{ℵ₀ ≤ Order.cof (OrdIndex δ)}.

\textbf{Lemma} (\texttt{setCofinality\_le}). Under the hypotheses displayed in its signature, \texttt{setCofinality s ≤ \#t}.

\textbf{Lemma} (\texttt{le\_setCofinality}). Under the hypotheses displayed in its signature, \texttt{κ ≤ setCofinality s}.

\textbf{Lemma} (\texttt{setCoinitiality\_le}). Under the hypotheses displayed in its signature, \texttt{setCoinitiality s ≤ \#t}.

\textbf{Lemma} (\texttt{le\_setCoinitiality}). Under the hypotheses displayed in its signature, \texttt{κ ≤ setCoinitiality s}.

\textbf{Lemma} (\texttt{setCofinality\_image\_le}). Under the hypotheses displayed in its signature, \texttt{setCofinality (f '' s) ≤ setCofinality s}.

\textbf{Lemma} (\texttt{setCofinality\_orderIso}). Under the hypotheses displayed in its signature, \texttt{setCofinality (f '' s) = setCofinality s}.

\textbf{Lemma} (\texttt{setCoinitiality\_orderIso}). Under the hypotheses displayed in its signature, \texttt{setCoinitiality (f '' s) = setCoinitiality s}.

\textbf{Lemma} (\texttt{image\_Iio}). Under the hypotheses displayed in its signature, \texttt{addRightOrderIso c '' Iio 0 = Iio c}.

\textbf{Lemma} (\texttt{image\_Ioi}). Under the hypotheses displayed in its signature, \texttt{addRightOrderIso c '' Ioi 0 = Ioi c}.

\textbf{Definition} (\texttt{negOrderIso}). Negation, as an isomorphism onto the dual order.

\textbf{Lemma} (\texttt{neg\_image\_Iio}). Under the hypotheses displayed in its signature, \texttt{negOrderIso (δ := δ) '' Iio 0 = OrderDual.toDual '' Ioi 0}.

\textbf{Lemma} (\texttt{left\_zero\_cofinality\_eq\_pos\_coinitiality}). Under the hypotheses displayed in its signature, \texttt{setCofinality (Iio (0 : HOrder δ)) = setCoinitiality (Ioi (0 : HOrder δ))}.

\textbf{Lemma} (\texttt{not\_cofinal\_of\_card\_lt}). Under the hypotheses displayed in its signature, \texttt{¬ IsCofinal s}.

\textbf{Lemma} (\texttt{exists\_strict\_bound\_of\_not\_cofinal}). Under the hypotheses displayed in its signature, \texttt{∃ β : α, ∀ y ∈ s, y < β}.

\textbf{Lemma} (\texttt{rankSupportCard}). Under the hypotheses displayed in its signature, \texttt{\#((ofColex g).support : Set (OrdIndex δ)) < ℵ₀}.

\textbf{Lemma} (\texttt{posCone\_coinitiality}). Under the hypotheses displayed in its signature, \texttt{setCoinitiality (Ioi (0 : HOrder δ)) = Order.cof (OrdIndex δ)}.

\textbf{Lemma} (\texttt{leftChar}). Under the hypotheses displayed in its signature, \texttt{setCofinality (Iio a) = lift.\{u + 1\} (\_root\_.Ordinal.cof δ)}.

\textbf{Lemma} (\texttt{rightChar}). Under the hypotheses displayed in its signature, \texttt{setCoinitiality (Ioi a) = lift.\{u + 1\} (\_root\_.Ordinal.cof δ)}.

\textbf{Definition} (\texttt{mapIio}). A construction producing a term of \texttt{↥(Iio (0 : HOrder δ)) ≃o ↥(Iio c)}.

\textbf{Definition} (\texttt{mapIoi}). A construction producing a term of \texttt{↥(Ioi (0 : HOrder δ)) ≃o ↥(Ioi c)}.

\textbf{Lemma} (\texttt{leftRay}). Under the hypotheses displayed in its signature, \texttt{Nonempty (↥(Iio a) ≃o ↥(Iio b))}.

\textbf{Lemma} (\texttt{rightRay}). Under the hypotheses displayed in its signature, \texttt{Nonempty (↥(Ioi a) ≃o ↥(Ioi b))}.

\textbf{Lemma} (\texttt{coeffZ\_add}). Under the hypotheses displayed in its signature, \texttt{coeffZ (g + h) i = coeffZ g i + coeffZ h i}.

\textbf{Lemma} (\texttt{int\_add\_lt\_add\_right}). Under the hypotheses displayed in its signature, \texttt{p + r < q + r}.

\textbf{Lemma} (\texttt{gamma\_addRight\_lt}). Under the hypotheses displayed in its signature, \texttt{x + s < y + s}.

\textbf{Lemma} (\texttt{gamma\_addRight\_lt\_iff}). Under the hypotheses displayed in its signature, \texttt{x + s < y + s ↔ x < y}.

\textbf{Definition} (\texttt{gammaAdd}). Translation of the \texttt{Γδ} index.

\textbf{Definition} (\texttt{relabel}). Move rational coefficients along an equivalence of \texttt{Γδ}.

\textbf{Lemma} (\texttt{coeff\_relabel}). Under the hypotheses displayed in its signature, \texttt{coeff (relabel e x) (e g) = coeff x g}.

\textbf{Lemma} (\texttt{coeff\_relabel\_symm}). Under the hypotheses displayed in its signature, \texttt{coeff (relabel e x) j = coeff x (e.symm j)}.

\textbf{Lemma} (\texttt{relabel\_zero}). Under the hypotheses displayed in its signature, \texttt{relabel e (0 : HOrder δ) = 0}.

\textbf{Lemma} (\texttt{relabel\_symm}). Under the hypotheses displayed in its signature, \texttt{relabel e.symm (relabel e x) = x}.

\textbf{Lemma} (\texttt{relabel\_lt}). Under the hypotheses displayed in its signature, \texttt{relabel e.toEquiv x < relabel e.toEquiv y}.

\textbf{Definition} (\texttt{relabelOrderIso}). Relabeling along an order automorphism of \texttt{Γδ} is an order automorphism of \texttt{H(δ)}.

\textbf{Lemma} (\texttt{relabel\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (relabel e)}.

\textbf{Definition} (\texttt{SupportedBelow}). A vector whose coefficients at and above \texttt{g} all vanish.

\textbf{Lemma} (\texttt{supportedBelow\_smulQ}). Under the hypotheses displayed in its signature, \texttt{SupportedBelow g (smulQ r a)}.

\textbf{Lemma} (\texttt{coeff\_sub}). Under the hypotheses displayed in its signature, \texttt{coeff (a - b) g = coeff a g - coeff b g}.

\textbf{Lemma} (\texttt{supportedBelow\_sub}). Under the hypotheses displayed in its signature, \texttt{SupportedBelow g (a - b)}.

\textbf{Definition} (\texttt{shear}). Replace the \texttt{g}-coefficient \texttt{c} by \texttt{factor * c} and add \texttt{c} times \texttt{lower}.

\textbf{Lemma} (\texttt{coeff\_basis\_self}). Under the hypotheses displayed in its signature, \texttt{coeff (basisQ g) g = 1}.

\textbf{Lemma} (\texttt{coeff\_basis\_ne}). Under the hypotheses displayed in its signature, \texttt{coeff (basisQ g) i = 0}.

\textbf{Lemma} (\texttt{coeff\_shear}). Under the hypotheses displayed in its signature, \texttt{coeff (shear g factor lower x) i = if i = g then factor * coeff x g else coeff x i + coeff x g * coeff lower i}.

\textbf{Lemma} (\texttt{smulQ\_zero}). Under the hypotheses displayed in its signature, \texttt{smulQ r (0 : HOrder δ) = 0}.

\textbf{Lemma} (\texttt{smulQ\_zero\_left}). Under the hypotheses displayed in its signature, \texttt{smulQ 0 a = 0}.

\textbf{Lemma} (\texttt{shear\_zero}). Under the hypotheses displayed in its signature, \texttt{shear g factor lower 0 = 0}.

\textbf{Lemma} (\texttt{shear\_add}). Under the hypotheses displayed in its signature, \texttt{shear g factor lower (x + y) = shear g factor lower x + shear g factor lower y}.

\textbf{Lemma} (\texttt{shear\_neg}). Under the hypotheses displayed in its signature, \texttt{shear g factor lower (-x) = -shear g factor lower x}.

\textbf{Lemma} (\texttt{rank\_eq\_of\_witness}). Under the hypotheses displayed in its signature, \texttt{rankOf a ha.ne' = i}.

\textbf{Lemma} (\texttt{shear\_pos}). Under the hypotheses displayed in its signature, \texttt{0 < shear g factor lower x}.

\textbf{Lemma} (\texttt{shear\_left\_inv}). Under the hypotheses displayed in its signature, \texttt{shear g factor⁻¹ (smulQ (-factor⁻¹) lower) (shear g factor lower x) = x}.

\textbf{Definition} (\texttt{shearOrderIso}). The triangular change of leading coefficient, as an order automorphism.

\textbf{Lemma} (\texttt{coeff\_eq\_zero\_above\_rank}). Under the hypotheses displayed in its signature, \texttt{coeff a j = 0}.

\textbf{Lemma} (\texttt{relabel\_pos}). Under the hypotheses displayed in its signature, \texttt{0 < relabel e.toEquiv x}.

\textbf{Lemma} (\texttt{rank\_relabel}). Under the hypotheses displayed in its signature, \texttt{rankOf (relabel e.toEquiv x) (relabel\_pos e hx).ne' = e.toEquiv (rankOf x hx.ne')}.

\textbf{Lemma} (\texttt{tail\_supported}). Under the hypotheses displayed in its signature, \texttt{SupportedBelow g (a - smulQ (coeff a g) (basisQ g))}.

\textbf{Lemma} (\texttt{smulQ\_mul}). Under the hypotheses displayed in its signature, \texttt{smulQ r (smulQ s a) = smulQ (r * s) a}.

\textbf{Lemma} (\texttt{gammaAdd\_toEquiv}). Under the hypotheses displayed in its signature, \texttt{(gammaAdd s).toEquiv g = g + s}.

\textbf{Lemma} (\texttt{rank\_shifted}). Under the hypotheses displayed in its signature, \texttt{rankOf (relabel (gammaAdd (rankOf q hq.ne' - rankOf p hp.ne')).toEquiv p) (relabel\_pos (gammaAdd (rankOf q hq.ne' - rankOf p hp.ne')) hp).ne' = rankOf q hq.ne'}.

\textbf{Lemma} (\texttt{coeff\_shifted\_pos}). Under the hypotheses displayed in its signature, \texttt{0 < coeff (relabel (gammaAdd (rankOf q hq.ne' - rankOf p hp.ne')).toEquiv p) (rankOf q hq.ne')}.

\textbf{Lemma} (\texttt{align\_lower\_supported}). Under the hypotheses displayed in its signature, \texttt{let rq}.

\textbf{Lemma} (\texttt{shear\_hits}). Under the hypotheses displayed in its signature, \texttt{let rq}.

\textbf{Definition} (\texttt{positiveAlign}). An order automorphism fixing \texttt{0} and carrying one positive vector onto another.

\textbf{Lemma} (\texttt{positiveAlign\_zero}). Under the hypotheses displayed in its signature, \texttt{positiveAlign p q hp hq 0 = 0}.

\textbf{Lemma} (\texttt{positiveAlign\_apply}). Under the hypotheses displayed in its signature, \texttt{positiveAlign p q hp hq p = q}.

\textbf{Definition} (\texttt{translateConj}). Translate so that \texttt{a} goes to \texttt{c} and the displacement is transformed by \texttt{φ}.

\textbf{Lemma} (\texttt{translateConj\_apply}). Under the hypotheses displayed in its signature, \texttt{translateConj a c φ x = φ (x - a) + c}.

\textbf{Definition} (\texttt{mapIoo}). A construction producing a term of \texttt{↥(Ioo a b) ≃o ↥(Ioo c d)}.

\textbf{Lemma} (\texttt{interval}). Under the hypotheses displayed in its signature, \texttt{Nonempty (↥(Ioo a b) ≃o ↥(Ioo c d))}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/HausdorffOrder.lean}{AEC/Section3/HausdorffOrder.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The rank of a nonzero finite-support vector: its greatest support coordinate}{The rank of a nonzero finite-support vector: its greatest support coordinate}}\label{lean:AEC.Section3.VectorRank}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 32--35 --- Definition 3.1}
The rank of a nonzero vector is its greatest
support coordinate. Unless group operations are explicitly mentioned,
$H(\delta)$ is used as a pure linear order; in particular
$\Aut(H(\delta))$ means its order automorphism group.
\end{sourcequote}

\textbf{Definition} (\texttt{vectorRank}). The rank of a nonzero finite-support vector: its greatest support coordinate.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/VectorRank.lean}{AEC/Section3/VectorRank.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A cut of a linear order \texttt{L} is a partition \texttt{(L⁻, L⁺)} with \texttt{L⁻ < L⁺}}{A cut of a linear order L is a partition (L, L+) with L < L+}}\label{lean:AEC.Section3.Cut}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 37--42 --- Definition 3.1}
A cut of an order $L$ is a partition $(L^-,L^+)$ with $L^-<L^+$.
It is an interior nonprincipal cut when both sides are nonempty,
$L^-$ has no greatest element, and $L^+$ has no least element. Its
two characters are $\cf(L^-)$ and $\ci(L^+)$. It is balanced if
these cardinals are equal. Cofinality and coinitiality here refer
to the indicated linear orders.
\end{sourcequote}

\textbf{Structure} (\texttt{Cut}). A cut of a linear order \texttt{L} is a partition \texttt{(L⁻, L⁺)} with \texttt{L⁻ < L⁺}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/Cut.lean}{AEC/Section3/Cut.lean}}\par\smallskip

\subsubsection{\texorpdfstring{An interior nonprincipal cut has both sides nonempty, no greatest lower point, and no least upper point}{An interior nonprincipal cut has both sides nonempty, no greatest lower point, and no least upper point}}\label{lean:AEC.Section3.InteriorNonprincipal}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section3.Cut} (sections/03-reversal.tex, lines 37--42).}\par\smallskip

\textbf{Class} (\texttt{Cut.IsInteriorNonprincipal}). An interior nonprincipal cut has both sides nonempty, no greatest lower point, and no least upper point.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/InteriorNonprincipal.lean}{AEC/Section3/InteriorNonprincipal.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The cofinality of a subset: the least cardinality of a cofinal subset}{The cofinality of a subset: the least cardinality of a cofinal subset}}\label{lean:AEC.Section3.OrderCharacter}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section3.Cut} (sections/03-reversal.tex, lines 37--42).}\par\smallskip

\textbf{Definition} (\texttt{setCofinality}). The cofinality of a subset: the least cardinality of a cofinal subset.

\textbf{Definition} (\texttt{setCoinitiality}). The coinitiality of a subset: the cofinality of the reversed order.

\textbf{Definition} (\texttt{Cut.characters}). The two characters of a cut are \texttt{cf(L⁻)} and \texttt{ci(L⁺)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/OrderCharacter.lean}{AEC/Section3/OrderCharacter.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A cut is balanced when its two characters agree: \texttt{cf(L⁻) = ci(L⁺)}}{A cut is balanced when its two characters agree: cf(L) = ci(L+)}}\label{lean:AEC.Section3.Balanced}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section3.Cut} (sections/03-reversal.tex, lines 37--42).}\par\smallskip

\textbf{Class} (\texttt{Cut.IsBalanced}). A cut is balanced when its two characters agree: \texttt{cf(L⁻) = ci(L⁺)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/Balanced.lean}{AEC/Section3/Balanced.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The index set of ordinals \texttt{< δ}}{The index set of ordinals < delta}}\label{lean:AEC.Section3.FiniteSupportOrder}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section3.Cut} (sections/03-reversal.tex, lines 37--42).}\par\smallskip

\textbf{Definition} (\texttt{OrdIndex}). The index set of ordinals \texttt{< δ}.

\textbf{Definition} (\texttt{Gamma}). \texttt{Γδ = ℤ\textasciicircum{}\{(δ)\}}, integer vectors of finite support, ordered by the greatest differing coordinate.

\textbf{Definition} (\texttt{HOrder}). \texttt{H(δ) = ℚ\textasciicircum{}\{(Γδ)\}}, rational vectors of finite support on \texttt{Γδ}, ordered by the greatest differing coordinate. As an index order it is this pure linear order.

\textbf{Definition} (\texttt{basisZ}). The integer basis vector \texttt{eα}.

\textbf{Definition} (\texttt{basisQ}). The rational basis vector \texttt{u\_g}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/FiniteSupportOrder.lean}{AEC/Section3/FiniteSupportOrder.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A nonempty linear order with no greatest element has infinite cofinality}{A nonempty linear order with no greatest element has infinite cofinality}}\label{lean:AEC.Section3.ShortOrbit}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section3.Cut} (sections/03-reversal.tex, lines 37--42).}\par\smallskip

\textbf{Lemma} (\texttt{aleph0\_le\_orderCof}). A nonempty linear order with no greatest element has infinite cofinality.

\textbf{Lemma} (\texttt{isRegular\_orderCof}). The cofinality of a nonempty linear order with no greatest element is a regular cardinal.

\textbf{Lemma} (\texttt{setCofinality\_eq\_orderCof}). Under the hypotheses displayed in its signature, \texttt{setCofinality s = Order.cof (↥s)}.

\textbf{Lemma} (\texttt{isRegular\_setCofinality}). Cofinality of a nonempty subset with no greatest element is an infinite regular cardinal.

\textbf{Lemma} (\texttt{isRegular\_setCoinitiality}). Coinitiality of a nonempty subset with no least element is an infinite regular cardinal.

\textbf{Definition} (\texttt{adjoinGreatest}). Add the greatest element to an isomorphism of the strict lower parts.

\textbf{Definition} (\texttt{adjoinLeast}). Add the least element to an isomorphism of the strict upper parts.

\textbf{Definition} (\texttt{iicIso}). The order type of \texttt{(−∞, p]} depends only on the endpoint, by ray homogeneity.

\textbf{Definition} (\texttt{iciIso}). The order type of \texttt{[p, +∞)} depends only on the endpoint, by ray homogeneity.

\textbf{Definition} (\texttt{iocIso}). The order type of \texttt{(a, p]} depends only on the endpoints, by bounded-interval homogeneity.

\textbf{Definition} (\texttt{icoIso}). The order type of \texttt{[p, b)} depends only on the endpoints, by bounded-interval homogeneity.

\textbf{Definition} (\texttt{downSet}). The downward closure written in the third case of Theorem 3.5.

\textbf{Definition} (\texttt{downCut}). The cut \texttt{(D, H(δ) \textbackslash{} D)} of that downward closure.

\textbf{Lemma} (\texttt{cofinality\_downSet}). Under the hypotheses displayed in its signature, \texttt{setCofinality (downSet A) = setCofinality A}.

\textbf{Lemma} (\texttt{downSet\_no\_greatest}). Under the hypotheses displayed in its signature, \texttt{∀ a ∈ downSet A, ∃ b ∈ downSet A, a < b}.

\textbf{Lemma} (\texttt{mem\_downCut\_upper}). Under the hypotheses displayed in its signature, \texttt{p ∈ (downCut A).upper}.

\textbf{Lemma} (\texttt{downCut\_no\_least}). Under the hypotheses displayed in its signature, \texttt{∃ a ∈ (downCut A).upper, a < b}.

\textbf{Lemma} (\texttt{downCut\_interior}). Under the hypotheses displayed in its signature, \texttt{Cut.IsInteriorNonprincipal (downCut A)}.

\textbf{Theorem} (\texttt{horderSetup}). The setup Lemma 3.4 asks for on \texttt{H(δ)}.

\textbf{Theorem} (\texttt{down\_upperHead\_iso}). The third case: the portion \texttt{((D, U), p]} has the order type of Lemma 3.4 at character \texttt{cf(A⁻)}.

\textbf{Definition} (\texttt{upSet}). The upward closure written for the portion at or above \texttt{p}.

\textbf{Definition} (\texttt{upCut}). The cut whose upper side is that upward closure.

\textbf{Lemma} (\texttt{coinitiality\_upSet}). Under the hypotheses displayed in its signature, \texttt{setCoinitiality (upSet A) = setCoinitiality A}.

\textbf{Lemma} (\texttt{upSet\_no\_least}). Under the hypotheses displayed in its signature, \texttt{∀ a ∈ upSet A, ∃ b ∈ upSet A, b < a}.

\textbf{Lemma} (\texttt{mem\_upCut\_lower}). Under the hypotheses displayed in its signature, \texttt{p ∈ (upCut A).lower}.

\textbf{Lemma} (\texttt{upCut\_no\_greatest}). Under the hypotheses displayed in its signature, \texttt{∃ b ∈ (upCut A).lower, a < b}.

\textbf{Lemma} (\texttt{upCut\_interior}). Under the hypotheses displayed in its signature, \texttt{Cut.IsInteriorNonprincipal (upCut A)}.

\textbf{Theorem} (\texttt{up\_lowerTail\_iso}). The portion \texttt{[p, …)} below \texttt{A⁺} has the order type of Lemma 3.4 at character \texttt{ci(A⁺)}.

\textbf{Lemma} (\texttt{coe\_orderIso\_greatest}). An order isomorphism of two sets bounded above sends the greatest element to the greatest element.

\textbf{Lemma} (\texttt{coe\_orderIso\_least}). An order isomorphism of two sets bounded below sends the least element to the least element.

\textbf{Definition} (\texttt{glueAt}). Glue the portion at or below \texttt{p} to the portion at or above \texttt{p}, with \texttt{p} sent to \texttt{q}.

\textbf{Lemma} (\texttt{diagram\_le}). Under the hypotheses displayed in its signature, \texttt{xs i ≤ xs j ↔ ys i ≤ ys j}.

\textbf{Definition} (\texttt{entryPick}). The increasing bijection of entry sets induced by an order/equality diagram.

\textbf{Lemma} (\texttt{entryPick\_mem}). Under the hypotheses displayed in its signature, \texttt{entryPick xs x hx ∈ lower ∧ xs (entryPick xs x hx) = x}.

\textbf{Definition} (\texttt{entryIso}). A construction producing a term of \texttt{↥(xs '' lower) ≃o ↥(ys '' lower)}.

\textbf{Lemma} (\texttt{setCoinitiality\_subtype\_iso}). Under the hypotheses displayed in its signature, \texttt{setCoinitiality s = setCoinitiality t}.

\textbf{Lemma} (\texttt{strictSlot\_empty\_of\_not\_separated}). Under the hypotheses displayed in its signature, \texttt{strictSlot A B = ∅}.

\textbf{Lemma} (\texttt{entryImage\_eq\_empty\_iff}). Under the hypotheses displayed in its signature, \texttt{xs '' lower = ∅ ↔ ys '' lower = ∅}.

\textbf{Lemma} (\texttt{entryImage\_card\_le}). Under the hypotheses displayed in its signature, \texttt{\#(xs '' lower) ≤ Cardinal.lift.\{u + 1\} θ}.

\textbf{Lemma} (\texttt{entry\_cofinality}). Under the hypotheses displayed in its signature, \texttt{setCofinality (xs '' lower) = setCofinality (ys '' lower)}.

\textbf{Lemma} (\texttt{entry\_coinitiality}). Under the hypotheses displayed in its signature, \texttt{setCoinitiality (xs '' lower) = setCoinitiality (ys '' lower)}.

\textbf{Lemma} (\texttt{isGreatest\_of\_diagram}). Under the hypotheses displayed in its signature, \texttt{IsGreatest (ys '' lower) (ys i)}.

\textbf{Lemma} (\texttt{exists\_isGreatest\_iff}). Under the hypotheses displayed in its signature, \texttt{(∃ a, IsGreatest (xs '' lower) a) ↔ (∃ b, IsGreatest (ys '' lower) b)}.

\textbf{Lemma} (\texttt{forall\_no\_greatest}). Under the hypotheses displayed in its signature, \texttt{∀ a ∈ s, ∃ b ∈ s, a < b}.

\textbf{Lemma} (\texttt{forall\_no\_least}). Under the hypotheses displayed in its signature, \texttt{∀ a ∈ s, ∃ b ∈ s, b < a}.

\textbf{Lemma} (\texttt{portion\_below\_Iic}). Under the hypotheses displayed in its signature, \texttt{\{x | x ∈ strictSlot A B ∧ x ≤ p\} = Iic p}.

\textbf{Lemma} (\texttt{portion\_below\_rightHalf}). Under the hypotheses displayed in its signature, \texttt{\{x | x ∈ strictSlot A B ∧ x ≤ p\} = rightHalf a p}.

\textbf{Lemma} (\texttt{portion\_below\_head}). Under the hypotheses displayed in its signature, \texttt{\{x | x ∈ strictSlot A B ∧ x ≤ p\} = upperHead (downCut A) p}.

\textbf{Definition} (\texttt{belowPortion}). The portion of a strict slot at or below an interior point.

\textbf{Lemma} (\texttt{isLeast\_of\_diagram}). Under the hypotheses displayed in its signature, \texttt{IsLeast (ys '' upper) (ys i)}.

\textbf{Lemma} (\texttt{exists\_isLeast\_iff}). Under the hypotheses displayed in its signature, \texttt{(∃ a, IsLeast (xs '' upper) a) ↔ (∃ b, IsLeast (ys '' upper) b)}.

\textbf{Lemma} (\texttt{portion\_above\_Ici}). Under the hypotheses displayed in its signature, \texttt{\{x | x ∈ strictSlot A B ∧ p ≤ x\} = Ici p}.

\textbf{Lemma} (\texttt{portion\_above\_Ico}). Under the hypotheses displayed in its signature, \texttt{\{x | x ∈ strictSlot A B ∧ p ≤ x\} = Ico p b}.

\textbf{Lemma} (\texttt{portion\_above\_tail}). Under the hypotheses displayed in its signature, \texttt{\{x | x ∈ strictSlot A B ∧ p ≤ x\} = lowerTail (upCut B) p}.

\textbf{Definition} (\texttt{abovePortion}). The portion of a strict slot at or above an interior point.

\textbf{Definition} (\texttt{horderZero}). A point of \texttt{H(δ)}, used only to supply \texttt{Nonempty} to \texttt{Classical.epsilon}.

\textbf{Definition} (\texttt{slotIso}). The order isomorphism of one occupied strict slot, obtained by gluing its two halves.

\textbf{Lemma} (\texttt{mem\_strictSlot\_of\_not\_entry}). Under the hypotheses displayed in its signature, \texttt{x ∈ strictSlot (xs '' \{i | xs i < x\}) (xs '' \{i | x < xs i\})}.

\textbf{Lemma} (\texttt{below\_subset\_of\_lt}). Under the hypotheses displayed in its signature, \texttt{\{i | xs i < x\} ⊆ \{i | xs i < y\}}.

\textbf{Lemma} (\texttt{above\_eq\_of\_below\_eq}). Under the hypotheses displayed in its signature, \texttt{\{i | x < xs i\} = \{i | y < xs i\}}.

\textbf{Lemma} (\texttt{exists\_entry\_between}). Under the hypotheses displayed in its signature, \texttt{∃ i, x < xs i ∧ xs i < y}.

\textbf{Definition} (\texttt{orbitMap}). Send each entry by the order diagram and each other point by the isomorphism of its slot.

\textbf{Lemma} (\texttt{orbitMap\_entry}). Under the hypotheses displayed in its signature, \texttt{orbitMap hδ hcf hι xs ys hdiag hocc (xs i) = ys i}.

\textbf{Lemma} (\texttt{slotIso\_cast}). Under the hypotheses displayed in its signature, \texttt{(slotIso hδ hcf hι hdiag hocc lower upper ⟨x, hx⟩ : HOrder δ) = slotIso hδ hcf hι hdiag hocc lower' upper' ⟨x, hx'⟩}.

\textbf{Lemma} (\texttt{orbitMap\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono (orbitMap hδ hcf hι xs ys hdiag hocc)}.

\textbf{Lemma} (\texttt{orbitMap\_surjective}). Under the hypotheses displayed in its signature, \texttt{Function.Surjective (orbitMap hδ hcf hι xs ys hdiag hocc)}.

\textbf{Lemma} (\texttt{orbit\_iso\_necessity}). Under the hypotheses displayed in its signature, \texttt{SameOrderDiagram xs ys ∧ SameSlotOccupancy xs ys}.

\textbf{Theorem} (\texttt{horder\_orbit\_iff}). Sequences of length at most \texttt{θ} lie in one automorphism orbit of \texttt{H(δ)} exactly when their order diagrams and strict-slot occupancies agree.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/ShortOrbit.lean}{AEC/Section3/ShortOrbit.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 47--50 --- Lemma 3.2}
\textbf{Lemma 3.2}.\enspace The order $H(\delta)$ is dense without endpoints and has cardinality
$|\delta|$. Its points have character $\cf(\delta)$ on both sides.
All nonempty bounded open intervals have one order type. All left
rays have one order type, and all right rays have one order type.
\end{sourcequote}

\subsubsection{\texorpdfstring{Move finite-support vectors along an increasing map of positions, padding by zero}{Move finite-support vectors along an increasing map of positions, padding by zero}}\label{lean:AEC.Section3.IndecomposableSegment}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 51--56 --- Lemma 3.2}
An increasing map between ordinal position sets induces an order
embedding between the corresponding $\Gamma$ and $H$ orders by
moving positions and padding by zero. Each point of $H(\delta)$ has
a code using finitely many ordinal positions and integer and
rational coefficients; comparisons are determined by these discrete
coefficients and the order/equality pattern of the ordinal positions.
\end{sourcequote}

\textbf{Definition} (\texttt{colexPush}). Move finite-support vectors along an increasing map of positions, padding by zero. This is the embedding claim of Lemma 3.2.

\textbf{Definition} (\texttt{horderPush}). The position embedding of an indecomposable segment induces the embedding of \texttt{H}.

\textbf{Definition} (\texttt{ordOf}). The ordinal named by a point of \texttt{o.ToType}.

\textbf{Lemma} (\texttt{ordOf\_mk}). Under the hypotheses displayed in its signature, \texttt{ordOf (Ordinal.ToType.mk ⟨ξ, h⟩) = ξ}.

\textbf{Lemma} (\texttt{ordOf\_lt\_iff}). Under the hypotheses displayed in its signature, \texttt{ordOf x < ordOf y ↔ x < y}.

\textbf{Lemma} (\texttt{ordOf\_eq\_iff}). Under the hypotheses displayed in its signature, \texttt{ordOf x = ordOf y ↔ x = y}.

\textbf{Lemma} (\texttt{add\_nat\_lt\_of\_isSuccLimit}). A finite shift stays below a limit ordinal.

\textbf{Lemma} (\texttt{exists\_segment\_base}). Strictly above every point of \texttt{T₀}, with room for a copy of \texttt{δ}.

\textbf{Lemma} (\texttt{typeLT\_support\_lt}). An order embedding into a bounded part of \texttt{δ} has order type strictly below \texttt{δ}.

\textbf{Lemma} (\texttt{exists\_extended\_iso}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set β.ToType, T0 ⊆ T ∧ Nonempty (↥T ≃o δ.ToType) ∧ ∀ x, x ∈ T ↔ x ∈ T0 ∨ α ≤ ordOf x ∧ ordOf x < α + δ}.

\textbf{Lemma} (\texttt{extended\_pattern}). The appended segment keeps the finite order/equality patterns of the closed support.

\textbf{Lemma} (\texttt{colex\_relocate}). Moving the second vector along an order embedding that fixes the first vector's support preserves the colexicographic comparison. This is the finite-support form of Lemma 3.2.

\textbf{Lemma} (\texttt{colex\_comap\_lt}). A pair of vectors supported inside \texttt{s} compares the same way as the pair read on \texttt{s}.

\textbf{Lemma} (\texttt{colex\_image\_lt}). Pushing two vectors along one order embedding of a common support preserves their comparison.

\textbf{Lemma} (\texttt{horder\_supported\_pull}). A point of \texttt{H(β)} supported on the image of an ordinal embedding is the image of a point of \texttt{H(δ)}.

\textbf{Lemma} (\texttt{occupied\_of\_orderEmbedding}). An order embedding preserves occupancy of a strict slot.

\textbf{Definition} (\texttt{hSupport}). The ordinal positions appearing in the finite code of a point of \texttt{H}.

\textbf{Definition} (\texttt{asIio}). \texttt{OrdIndex} and the initial segment used by \texttt{ToType} name the same ordinals.

\textbf{Definition} (\texttt{asOrdIndex}). A construction producing a term of \texttt{OrdIndex o}.

\textbf{Definition} (\texttt{segmentPosition}). The order isomorphism of the appended segment, read as an embedding of ordinal positions.

\textbf{Lemma} (\texttt{segmentPosition\_mem}). Under the hypotheses displayed in its signature, \texttt{Ordinal.ToType.mk (asIio (segmentPosition e i)) ∈ T}.

\textbf{Lemma} (\texttt{exists\_position\_embedding}). Match the ordinal positions of one finite support into \texttt{T}, fixing every parameter position.

\textbf{Lemma} (\texttt{embDomain\_of\_agree}). \texttt{embDomain} does not see coordinates outside the relevant support.

\textbf{Definition} (\texttt{canonicalPush}). Push the finite code of \texttt{z} along an order embedding of a set of ordinal positions.

\textbf{Lemma} (\texttt{relocate\_witness}). Move a witness along an ordinal embedding that fixes one point of \texttt{H}, and pull the result back to \texttt{H(δ)}. Comparisons with that point are unchanged.

\textbf{Lemma} (\texttt{pushGamma\_congr}). Pushing one integer vector uses only the ordinals in its support.

\textbf{Lemma} (\texttt{canonicalPush\_congr}). Extending the position embedding by the identity off the witness leaves its code fixed.

\textbf{Lemma} (\texttt{horderPush\_zero}). Pushing the zero code stays zero.

\textbf{Lemma} (\texttt{hSupport\_horderPush}). Every ordinal position of a pushed code lies in the image of the position embedding.

\textbf{Lemma} (\texttt{segmentPosition\_of\_mem}). Every ordinal of the segment \texttt{T} is hit by \texttt{segmentPosition}.

\textbf{Lemma} (\texttt{parameter\_card}). The ordinal positions of a \texttt{≤ θ} sequence of finite codes still have size at most \texttt{θ}.

\textbf{Lemma} (\texttt{extend\_position\_embedding}). Extend a position embedding by the identity on parameter positions.

\textbf{Lemma} (\texttt{extended\_occupancy}). One point of \texttt{H(δ)} fills a strict slot exactly when its image does.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/IndecomposableSegment.lean}{AEC/Section3/IndecomposableSegment.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The numbered results of Section 3}{The numbered results of Section 3}}\label{lean:AEC.Section3.Results}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section3.IndecomposableSegment} (sections/03-reversal.tex, lines 51--56).}\par\smallskip

\textbf{Theorem} (\texttt{lemma\_3\_2}). \texttt{H(δ)} is dense without endpoints and has cardinality \texttt{|δ|}. Its points have character \texttt{cf(δ)} on both sides.

\textbf{Theorem} (\texttt{lemma\_3\_3}). Every interior nonprincipal cut of \texttt{Γδ}, and every such cut of \texttt{H(δ)}, is balanced.

\textbf{Theorem} (\texttt{lemma\_3\_4}). The isomorphisms match the displayed endpoint.

\textbf{Theorem} (\texttt{theorem\_3\_5}). Two sequences of length at most \texttt{θ} in \texttt{H(δ)}, with \texttt{θ < cf(δ)}, lie in the same automorphism orbit if and only if they have the same order/equality diagram and the same strict-slot occupancies.

\textbf{Theorem} (\texttt{lemma\_3\_6}). There is a fixed set \texttt{Rθ} of possible presentation records, depending only on \texttt{ℓ} and \texttt{θ}, with \texttt{|Rθ| ≤ B(ℓ, θ) := 2\textasciicircum{}\{2\textasciicircum{}\{ℓ+θ\}\}}. For every categoricity cardinal \texttt{κ ≥ max(ℓ, θ⁺)}, the set of automorphism orbits of \texttt{θ}-tuples in its model has cardinality at most \texttt{B(ℓ, θ)}. This applies also when \texttt{κ} is singular. If \texttt{|δ| = κ} and \texttt{cf(δ) > θ}, each realized record in \texttt{E(H(δ))} determines exactly one such model orbit.

\textbf{Theorem} (\texttt{lemma\_3\_7}). A set \texttt{S ⊆ β} of size at most \texttt{a} sits in a bounded \texttt{T₀} of size at most \texttt{a} and cofinality greater than \texttt{θ}, such that every finite tuple from \texttt{β} has the same order/equality diagram over any \texttt{≤ θ} parameters from \texttt{T₀} as some tuple from \texttt{T₀}.

\textbf{Theorem} (\texttt{lemma\_3\_8}). Extending the closed support \texttt{T₀} by a terminal segment of additively indecomposable order type \texttt{δ} yields a set of order type \texttt{δ} with the same finite-pattern matching property, and \texttt{H(δ)} computes the strict-slot occupancies of its \texttt{≤ θ} sequences inside \texttt{H(β)}. The set \texttt{T₀} carries the finite-pattern property produced by Lemma 3.7.

\textbf{Theorem} (\texttt{proposition\_3\_9}). When a presentation of the model of size \texttt{μ} and a cofinal family of presentations of the model of size \texttt{a} share one profile, every set of size at most \texttt{a} in a copy of the large model sits in a strong submodel of size \texttt{a} whose \texttt{θ}-tuple orbit names agree with the names computed in the large model.

\textbf{Theorem} (\texttt{lemma\_3\_10}). The additively indecomposable ordinals \texttt{δ < κ⁺} with \texttt{|δ| = κ} and \texttt{cf(δ) = τ} are cofinal in \texttt{κ⁺}, for infinite \texttt{κ} and infinite regular \texttt{τ ≤ κ}.

\textbf{Theorem} (\texttt{theorem\_3\_11}). For each infinite cardinal \texttt{θ} there is a bound \texttt{b\_K(θ)} such that, at every categoricity cardinal \texttt{κ ≥ b\_K(θ)}, every strong self-embedding is inverted on every tuple of length at most \texttt{θ the source isReversalThreshold\_of\_fails\_bounded}. Otherwise the \texttt{P⁺}-sequence of failures and the recurring-profile pigeonhole (\texttt{exists\_asymmetric\_common\_setup}) give two sizes \texttt{a < μ} with one profile and an arrow \texttt{p ⟶ r} with no reverse; Proposition 3.9 aligns small submodels, and the \texttt{θ⁺ · a\textasciicircum{}θ} renaming kill (\texttt{exists\_killed\_copy}) produces a model of size \texttt{a} with no tuple named \texttt{p}, although \texttt{p} occurs at size \texttt{a}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/Results.lean}{AEC/Section3/Results.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 60--68 --- proof of Lemma 3.2}
\emph{Proof.}\enspace Finite-support counting gives
$|\Gamma_\delta|=|H(\delta)|=|\delta|$. The group
$\Gamma_\delta$ has least positive element $e_0$, so every $g$ has
predecessor $g-e_0$. Its cofinality and coinitiality are both
$\cf(\delta)$. Indeed, the vectors $e_\alpha$ for $\alpha$ in a
cofinal subset of $\delta$ are cofinal, and their negatives are
coinitial. The supports of fewer than $\cf(\delta)$ vectors are
bounded in $\delta$, so such a family is neither cofinal nor
coinitial.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 70--74 --- proof of Lemma 3.2}
The order $H(\delta)$ is a divisible nonzero ordered abelian group,
and hence is dense and has no endpoints. If $(g_i)$ is coinitial
in $\Gamma_\delta$, then $(u_{g_i})$ is coinitial in the positive
cone of $H(\delta)$: given a positive vector of rank $g$, choose
$g_i<g$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 74--78 --- proof of Lemma 3.2}
Conversely, the ranks of fewer than $\cf(\delta)$ positive
vectors have a strict lower bound in $\Gamma_\delta$, and a positive
basis vector at that lower rank lies below all of them. Thus the
positive cone has coinitiality $\cf(\delta)$. Translation and
negation give that character at every point on both sides.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 80--84 --- proof of Lemma 3.2}
Translations move points and therefore identify rays of a fixed
direction. We show that any positive vector can be sent to any
other by an increasing automorphism. First translate the index
group $\Gamma_\delta$ so that their greatest support coordinates
agree, say at $g$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 84--94 --- proof of Lemma 3.2}
Write the two vectors as
\[
a u_g+v,\qquad b u_g+w,
\qquad a,b\in\Q_{>0},\quad \rk(v),\rk(w)<g,
\]
allowing zero lower parts. Fix all other basis vectors and replace
$u_g$ by
\[
\frac ba u_g+\frac{w-v}{a}.
\]
This is an invertible triangular rational-linear map.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 94--99 --- proof of Lemma 3.2}
It preserves
the sign of every nonzero vector, since it either fixes the greatest
nonzero coordinate or multiplies its coefficient by $b/a>0$.
It sends the first displayed vector to the second. Combining this
map with translations sends any ordered pair of distinct points to
any other such pair. Restricting gives the interval assertion.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 101--107 --- proof of Lemma 3.2}
Finally, an increasing map on ordinal positions preserves the
greatest differing position of two integer vectors. The induced
map on these integer vectors preserves the greatest differing
position of rational vectors as well. This proves the embedding
claim. Expanding the finitely many integer-vector positions used
by a rational vector gives the asserted finite code and comparison
rule.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 112--113 --- Lemma 3.3}
\textbf{Lemma 3.3} (Balance of cuts).\enspace Every interior nonprincipal cut of $\Gamma_\delta$, and every such
cut of $H(\delta)$, is balanced.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 117--122 --- proof of Lemma 3.3}
\emph{Proof.}\enspace First consider a cut $(L,R)$ of $\Gamma_\delta$. Among the ranks of
$r-l$, with $l\in L$ and $r\in R$, choose the least ordinal
$\alpha$. Fix one crossing pair of that rank and its common head
above $\alpha$. In that head, each fiber with a fixed integer
coefficient at $\alpha$ lies wholly on one side: a crossing pair
within a fiber would have smaller rank.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 122--128 --- proof of Lemma 3.3}
The resulting cut in the
integer coefficients separates two adjacent integers. A point
with a head above the fixed head would exceed the fixed upper
point, and a point with a head below it would precede the fixed
lower point. The two bordering fibers are therefore cofinal
and coinitial toward the original cut, and their tails are
copies of $\Z^{(\alpha)}$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 128--131 --- proof of Lemma 3.3}
Their end
characters agree by negation in that tail group. The case
$\alpha=0$ would give a last lower and a first upper point, and
is excluded. This proves balance in $\Gamma_\delta$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 133--140 --- proof of Lemma 3.3}
Now let $(L,R)$ be an interior nonprincipal cut of $H=H(\delta)$,
and put
\[
T=\{\rk(r-l):l\in L,\ r\in R\}\subseteq\Gamma_\delta.
\]
This is a final segment: from a crossing pair of rank $g$, subtract
a positive basis vector at any $h>g$ from its lower point. The new
pair still crosses and has rank $h$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 142--146 --- proof of Lemma 3.3}
Suppose first that $T$ has a least member $g$. Fix a crossing head
above $g$. Every fiber with a fixed rational coefficient at $g$
lies on just one side of the cut. Otherwise a crossing difference
would have rank below $g$. The induced cut of $\Q$ is nonempty
and proper.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 146--150 --- proof of Lemma 3.3}
If neither coefficient side has a nearest rational,
countable rational approximations are cofinal and coinitial in
the original cut. If the lower coefficients have a greatest
member, the entire fiber at that coefficient lies on the lower
side and is cofinal there.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 150--154 --- proof of Lemma 3.3}
Its tail, supported below $g$, has
greatest available rank $g-e_0$, and the vectors
$n u_{g-e_0}$ and $-n u_{g-e_0}$ show that both its end characters
are $\aleph_0$. On the upper side, rational coefficients decreasing
to the greatest lower coefficient give coinitiality $\aleph_0$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 155--158 --- proof of Lemma 3.3}
If instead the upper coefficients have a least member, the
reversed calculation gives cofinality and coinitiality
$\aleph_0$. These cases exhaust the rational cuts, so the original
cut is balanced.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 160--163 --- proof of Lemma 3.3}
Suppose that $T$ has no least member, and let
$\epsilon=\ci(T)$. Put $S=\Gamma_\delta\setminus T$ and let
$H_S$ be the subgroup supported on $S$. We prove that the lower
character is $\epsilon$ by separating two cases.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 165--173 --- proof of Lemma 3.3}
Assume there is $l\in L$ for which
\[
\{\rk(r-l):r\in R\}
\quad\text{is coinitial in }T.
\]
The coset $l+H_S$ is contained in $L$, since a crossing within it
would have rank in $S$. It is cofinal in $L$. In fact, if a point
$l'\in L$ lay above the entire coset, $l'-l$ would have positive
rank $h\in T$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 173--178 --- proof of Lemma 3.3}
Choose $r\in R$ with $\rk(r-l)<h$. Then
$r-l<l'-l$, contradicting $r>l'$. The set $S$ is nonempty, since
otherwise the cofinal coset would be the singleton $\{l\}$.
It has no greatest member: if $s$ were greatest, $s+e_0$ would
be the least member of $T$. Balance in $\Gamma_\delta$, applied
to $(S,T)$, gives $\cf(S)=\epsilon$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 178--182 --- proof of Lemma 3.3}
The cofinality of $H_S$ at
its upper end equals $\cf(S)$. A cofinal set of ranks gives
cofinal positive basis vectors, while fewer ranks are bounded
and cannot give a cofinal family of vectors. Hence
$\cf(L)=\epsilon$ in this case.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 184--190 --- proof of Lemma 3.3}
In the other case, each $l\in L$ has a bound $t_l\in T$ strictly
below all ranks $\rk(r-l)$, $r\in R$. Choose crossing pairs
$(l_i,r_i)$, $i<\epsilon$, whose ranks are coinitial in $T$.
For fixed $l\in L$, choose $i$ with
$\rk(r_i-l_i)\leq t_l$. If $l_i\leq l$, then
$0<r_i-l\leq r_i-l_i$, whence
$\rk(r_i-l)\leq\rk(r_i-l_i)\leq t_l$, a contradiction.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 191--196 --- proof of Lemma 3.3}
Thus $(l_i)_{i<\epsilon}$ is cofinal in $L$.
If fewer than $\epsilon$ points of $L$ were cofinal, their bounds
$t_l$ would have a common strict lower bound in $T$, since
$\epsilon=\ci(T)$. A crossing pair below that bound would have
its lower point above all those points by the same calculation.
This is impossible, proving $\cf(L)=\epsilon$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 198--202 --- proof of Lemma 3.3}
Apply the proved lower-side calculation after negating the order
and exchanging $L$ and $R$. Negation preserves every difference
rank, so it has the same $T$ and $\epsilon$. It yields
$\ci(R)=\epsilon$. This proves balance also in the no-least-rank
case.
\end{sourcequote}

\subsection{\texorpdfstring{The orbit record of a short sequence}{The orbit record of a short sequence}}\label{sub:3.2}

\subsubsection{\texorpdfstring{The strict slot of a cut \texttt{(A⁻, A⁺)} of a subset of \texttt{L}: \texttt{\{x ∈ L \textbackslash{} A : A⁻ < x < A⁺\}}}{The strict slot of a cut (A, A+) of a subset of L: x L A : A < x < A+}}\label{lean:AEC.Section3.StrictSlot}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 207--216}
For a subset $A$ of a linear order $L$ and a cut
$A=A^-\sqcup A^+$, including cuts with an empty side, define its
\emph{strict slot} by
\[
S_L(A^-,A^+)=\{x\in L\setminus A:A^-<x<A^+\}.
\]
Its occupancy is the assertion that this set is nonempty.
The order/equality diagram of a sequence identifies its distinct
entries and the cuts of their induced order, so the occupancy
data can be indexed without choosing an enumeration of the cuts.
\end{sourcequote}

\textbf{Definition} (\texttt{strictSlot}). The strict slot of a cut \texttt{(A⁻, A⁺)} of a subset of \texttt{L}: \texttt{\{x ∈ L \textbackslash{} A : A⁻ < x < A⁺\}}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/StrictSlot.lean}{AEC/Section3/StrictSlot.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The hypotheses of Lemma 3.4, packaged so the induction can move to the dual order}{The hypotheses of Lemma 3.4, packaged so the induction can move to the dual order}}\label{lean:AEC.Section3.Segment}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 220--233 --- Lemma 3.4}
\textbf{Lemma 3.4} (Segments approaching a small cut).\enspace Let $L$ be a dense linear order without endpoints, all of whose
points have character $\kappa$ on both sides. Suppose all bounded
open intervals have one order type and every interior nonprincipal
cut is balanced. For every infinite regular $\epsilon<\kappa$,
the following segment types depend only on $\epsilon$ and the
indicated direction:
\[
[p,\mathfrak c)=\{x\in L^-_{\mathfrak c}:p\leq x\},
\qquad
(\mathfrak c,p]=\{x\in L^+_{\mathfrak c}:x\leq p\},
\]
where $\mathfrak c$ is an interior nonprincipal cut of balanced
character $\epsilon$ and $p$ belongs to the appropriate side.
The isomorphisms can be chosen to match the displayed endpoint.
\end{sourcequote}

\textbf{Lemma} (\texttt{small\_not\_cofinal}). Under the hypotheses displayed in its signature, \texttt{¬ ∀ x ∈ s, ∃ y ∈ t, x ≤ y}.

\textbf{Lemma} (\texttt{exists\_above\_small}). Under the hypotheses displayed in its signature, \texttt{∃ x ∈ s, ∀ y ∈ t, y < x}.

\textbf{Definition} (\texttt{rightHalf}). A construction producing a term of \texttt{Set L}.

\textbf{Definition} (\texttt{openMid}). A construction producing a term of \texttt{Set L}.

\textbf{Definition} (\texttt{halfTo}). A construction producing a term of \texttt{↥(rightHalf c d)}.

\textbf{Definition} (\texttt{halfInv}). A construction producing a term of \texttt{↥(rightHalf a b)}.

\textbf{Lemma} (\texttt{halfTo\_endpoint}). Under the hypotheses displayed in its signature, \texttt{(halfTo hcd e x : L) = d}.

\textbf{Lemma} (\texttt{halfTo\_open}). Under the hypotheses displayed in its signature, \texttt{(halfTo hcd e x : L) = e ⟨x, x.2.1, lt\_of\_le\_of\_ne x.2.2 hx⟩}.

\textbf{Lemma} (\texttt{half\_left}). Under the hypotheses displayed in its signature, \texttt{halfInv hab e (halfTo hcd e x) = x}.

\textbf{Lemma} (\texttt{half\_right}). Under the hypotheses displayed in its signature, \texttt{halfTo hcd e (halfInv hab e x) = x}.

\textbf{Lemma} (\texttt{half\_rel}). Under the hypotheses displayed in its signature, \texttt{halfTo hcd e x ≤ halfTo hcd e y ↔ x ≤ y}.

\textbf{Definition} (\texttt{halfOpenRight}). A construction producing a term of \texttt{↥(rightHalf a b) ≃o ↥(rightHalf c d)}.

\textbf{Structure} (\texttt{SegmentSetup}). The hypotheses of Lemma 3.4, packaged so the induction can move to the dual order.

\textbf{Definition} (\texttt{lowerTail}). A construction producing a term of \texttt{Set L}.

\textbf{Definition} (\texttt{upperHead}). A construction producing a term of \texttt{Set L}.

\textbf{Lemma} (\texttt{lowerTail\_subset}). Under the hypotheses displayed in its signature, \texttt{lowerTail c p ⊆ c.lower}.

\textbf{Lemma} (\texttt{lowerTail\_cofinal}). Under the hypotheses displayed in its signature, \texttt{∀ x ∈ c.lower, ∃ y ∈ lowerTail c p, x ≤ y}.

\textbf{Lemma} (\texttt{lowerTail\_cofinality}). Under the hypotheses displayed in its signature, \texttt{setCofinality (lowerTail c p) = setCofinality c.lower}.

\textbf{Lemma} (\texttt{card\_Iic\_toType\_lt}). Under the hypotheses displayed in its signature, \texttt{\#(Iic i) < ε}.

\textbf{Definition} (\texttt{prevSet}). Points already chosen, together with the fixed enumeration up through the current index.

\textbf{Lemma} (\texttt{prevSet\_card}). Under the hypotheses displayed in its signature, \texttt{\#(prevSet g i rec) < ε}.

\textbf{Definition} (\texttt{botIndex}). The zero of \texttt{ε.ord.ToType}.

\textbf{Lemma} (\texttt{typein\_botIndex}). Under the hypotheses displayed in its signature, \texttt{typein (α := ε.ord.ToType) (· < ·) (botIndex ε hε) = 0}.

\textbf{Lemma} (\texttt{botIndex\_no\_lt}). Under the hypotheses displayed in its signature, \texttt{¬ j < botIndex ε hε}.

\textbf{Lemma} (\texttt{aboveSpec}). Under the hypotheses displayed in its signature, \texttt{∃ x ∈ s, ∀ y ∈ prevSet g i (fun j hj => (rec j hj : L)), y < x}.

\textbf{Definition} (\texttt{strictSeq}). Strictly increasing sequence through \texttt{s}, with value \texttt{p} at the zero index. At every later index the value lies above the earlier values and above the fixed enumeration.

\textbf{Lemma} (\texttt{strictSeq\_bot}). Under the hypotheses displayed in its signature, \texttt{(strictSeq hε s hs p hp g hg i : L) = p}.

\textbf{Lemma} (\texttt{strictSeq\_gt\_prev}). Under the hypotheses displayed in its signature, \texttt{y < strictSeq hε s hs p hp g hg i}.

\textbf{Lemma} (\texttt{strictSeq\_lt}). Under the hypotheses displayed in its signature, \texttt{(strictSeq hε s hs p hp g hg j : L) < strictSeq hε s hs p hp g hg i}.

\textbf{Lemma} (\texttt{strictSeq\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono fun i => (strictSeq hε s hs p hp g hg i : L)}.

\textbf{Lemma} (\texttt{strictSeq\_gt\_g}). Under the hypotheses displayed in its signature, \texttt{g j < strictSeq hε s hs p hp g hg i}.

\textbf{Lemma} (\texttt{strictSeq\_cofinal}). Under the hypotheses displayed in its signature, \texttt{∀ x ∈ s, ∃ i, x ≤ (strictSeq hε s hs p hp g hg i : L)}.

\textbf{Lemma} (\texttt{setCofinality\_of\_strictMono}). A strictly increasing cofinal map realises the cofinality of its codomain.

\textbf{Definition} (\texttt{seqBlock}). The block of a strictly increasing sequence whose least index is \texttt{i}.

\textbf{Lemma} (\texttt{seqBlock\_subset}). Under the hypotheses displayed in its signature, \texttt{seqBlock s f i ⊆ s}.

\textbf{Definition} (\texttt{seqIndex}). A construction producing a term of \texttt{ι}.

\textbf{Lemma} (\texttt{seqIndex\_spec}). Under the hypotheses displayed in its signature, \texttt{x ≤ f (seqIndex f hcof x hx) ∧ ∀ j, x ≤ f j → ¬ j < seqIndex f hcof x hx}.

\textbf{Lemma} (\texttt{seqIndex\_mem}). Under the hypotheses displayed in its signature, \texttt{x ≤ f (seqIndex f hcof x hx)}.

\textbf{Lemma} (\texttt{seqIndex\_not\_le}). Under the hypotheses displayed in its signature, \texttt{¬ x ≤ f j}.

\textbf{Lemma} (\texttt{mem\_seqBlock\_index}). Under the hypotheses displayed in its signature, \texttt{x ∈ seqBlock s f (seqIndex f hcof x hx)}.

\textbf{Lemma} (\texttt{seqIndex\_le}). Under the hypotheses displayed in its signature, \texttt{seqIndex f hcof x hx ≤ i}.

\textbf{Lemma} (\texttt{index\_eq\_of\_mem}). Under the hypotheses displayed in its signature, \texttt{seqIndex f hcof x hx.1 = i}.

\textbf{Lemma} (\texttt{block\_before}). Under the hypotheses displayed in its signature, \texttt{x < y}.

\textbf{Lemma} (\texttt{indexPred\_mem}). Under the hypotheses displayed in its signature, \texttt{α < typeLT ε.ord.ToType}.

\textbf{Definition} (\texttt{indexPred}). The predecessor of a successor index, read off the ordinal successor.

\textbf{Lemma} (\texttt{typein\_indexPred}). Under the hypotheses displayed in its signature, \texttt{typein (α := ε.ord.ToType) (· < ·) (indexPred hε i α hα) = α}.

\textbf{Lemma} (\texttt{indexPred\_lt}). Under the hypotheses displayed in its signature, \texttt{indexPred hε i α hα < i}.

\textbf{Lemma} (\texttt{indexPred\_max}). Under the hypotheses displayed in its signature, \texttt{k ≤ indexPred hε i α hα}.

\textbf{Lemma} (\texttt{block\_zero}). Under the hypotheses displayed in its signature, \texttt{seqBlock s f (botIndex ε hε) = \{p\}}.

\textbf{Lemma} (\texttt{block\_succ\_eq}). Under the hypotheses displayed in its signature, \texttt{seqBlock s f i = rightHalf (f (indexPred hε i α hα)) (f i)}.

\textbf{Definition} (\texttt{limitLower}). Lower and upper sides of the cut read off a strictly increasing sequence at a limit index.

\textbf{Definition} (\texttt{limitUpper}). A construction producing a term of \texttt{Set L}.

\textbf{Definition} (\texttt{limitCut}). A construction producing a term of \texttt{Cut L}.

\textbf{Lemma} (\texttt{limitLower\_cofinality}). Under the hypotheses displayed in its signature, \texttt{setCofinality (limitLower f i) = Order.cof (Iio i)}.

\textbf{Definition} (\texttt{singletonOrderIso}). A construction producing a term of \texttt{(↥(\{a\} : Set L)) ≃o (↥(\{b\} : Set L))}.

\textbf{Definition} (\texttt{glueTo}). Send each point of \texttt{s} to the image of its block.

\textbf{Lemma} (\texttt{glueTo\_coe}). Under the hypotheses displayed in its signature, \texttt{(glueTo f g hcof hcg blockIso x : L) = blockIso (seqIndex f hcof (x : L) x.2) ⟨(x : L), mem\_seqBlock\_index f hcof (x : L) x.2⟩}.

\textbf{Lemma} (\texttt{coe\_blockIso\_eq}). Under the hypotheses displayed in its signature, \texttt{(blockIso j ⟨a, ha⟩ : L) = (blockIso i ⟨a, ha'⟩ : L)}.

\textbf{Lemma} (\texttt{glueTo\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono (glueTo f g hcof hcg blockIso)}.

\textbf{Lemma} (\texttt{glueTo\_surjective}). Under the hypotheses displayed in its signature, \texttt{Function.Surjective (glueTo f g hcof hcg blockIso)}.

\textbf{Definition} (\texttt{glueBlocks}). Glue order isomorphisms of the blocks of two strictly increasing cofinal sequences.

\textbf{Lemma} (\texttt{exists\_index\_between}). A nonzero limit index has something strictly between any earlier index and itself.

\textbf{Lemma} (\texttt{botIndex\_lt\_of\_limit}). Under the hypotheses displayed in its signature, \texttt{botIndex ε hε < i}.

\textbf{Lemma} (\texttt{limit\_endpoint\_upper}). Under the hypotheses displayed in its signature, \texttt{f i ∈ limitUpper f i}.

\textbf{Lemma} (\texttt{limitUpper\_no\_least}). A least upper point of the sequence cut would have character \texttt{cf(i)}, contradicting \texttt{κ}.

\textbf{Lemma} (\texttt{limitCut\_interior}). Under the hypotheses displayed in its signature, \texttt{Cut.IsInteriorNonprincipal (limitCut f i)}.

\textbf{Definition} (\texttt{UpperSeg}). Upper segments at one regular character. The inductive step of Lemma 3.4 supplies this below the character being proved.

\textbf{Lemma} (\texttt{block\_limit\_eq}). A limit block is the upper side of the sequence cut, up through the endpoint.

\textbf{Definition} (\texttt{cofinalWitness}). A cofinal subset realizing \texttt{setCofinality s}.

\textbf{Lemma} (\texttt{cofinalWitness\_spec}). Under the hypotheses displayed in its signature, \texttt{cofinalWitness s hne ⊆ s ∧ \#(cofinalWitness s hne) = setCofinality s ∧ ∀ x ∈ s, ∃ y ∈ cofinalWitness s hne, x ≤ y}.

\textbf{Definition} (\texttt{cofinalEquiv}). A construction producing a term of \texttt{↥(cofinalWitness s hne) ≃ ε.ord.ToType}.

\textbf{Definition} (\texttt{cofinalEnum}). A construction producing a term of \texttt{ε.ord.ToType → L}.

\textbf{Lemma} (\texttt{cofinalEnum\_mem}). Under the hypotheses displayed in its signature, \texttt{cofinalEnum s hs hne i ∈ s}.

\textbf{Lemma} (\texttt{cofinalEnum\_cofinal}). Under the hypotheses displayed in its signature, \texttt{∀ x ∈ s, ∃ i, x ≤ cofinalEnum s hs hne i}.

\textbf{Definition} (\texttt{segmentBlockIso}). The order isomorphism of one block, by the three cases of the index.

\textbf{Theorem} (\texttt{lowerTailIso}). Lower segments of character \texttt{ε} are isomorphic once upper segments of every smaller regular character are.

\textbf{Definition} (\texttt{dualCut}). Swap the two sides of a cut and reverse the order.

\textbf{Lemma} (\texttt{dual\_lower\_cofinality}). Under the hypotheses displayed in its signature, \texttt{setCofinality (dualCut c).lower = setCoinitiality c.upper}.

\textbf{Lemma} (\texttt{dual\_upper\_coinitiality}). Under the hypotheses displayed in its signature, \texttt{setCoinitiality (dualCut c).upper = setCofinality c.lower}.

\textbf{Lemma} (\texttt{dualCut\_interior}). Under the hypotheses displayed in its signature, \texttt{Cut.IsInteriorNonprincipal (dualCut c)}.

\textbf{Lemma} (\texttt{dualCharacters}). Under the hypotheses displayed in its signature, \texttt{(dualCut c).characters = (ε, ε)}.

\textbf{Definition} (\texttt{dualIoo}). A construction producing a term of \texttt{↥(Ioo (α := Lᵒᵈ) a b) ≃o (↥(Ioo (OrderDual.ofDual b) (OrderDual.ofDual a)))ᵒᵈ}.

\textbf{Theorem} (\texttt{dualSetup}). Under the hypotheses displayed in its signature, \texttt{SegmentSetup Lᵒᵈ κ}.

\textbf{Definition} (\texttt{upperOfDual}). An upper segment is the order dual of the lower segment of the reversed cut.

\textbf{Definition} (\texttt{bothSegments}). Both segment types at character \texttt{ε}, for every linear order of point character \texttt{κ}.

\textbf{Theorem} (\texttt{bothSegments\_of\_regular}). Under the hypotheses displayed in its signature, \texttt{bothSegments κ ε}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/Segment.lean}{AEC/Section3/Segment.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 237--241 --- proof of Lemma 3.4}
\emph{Proof.}\enspace We prove both directions simultaneously by induction on the
infinite regular cardinal $\epsilon$. Consider two lower-side
segments and choose strictly increasing sequences
$(p_i)_{i<\epsilon}$ and $(q_i)_{i<\epsilon}$ cofinal in their
respective cut sides, with the indicated endpoints at index zero.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 242--245 --- proof of Lemma 3.4}
At a stage $i<\epsilon$, fewer than $\epsilon$ preceding points
are not cofinal, so one can choose the next point above them and
above the next point of a fixed cofinal sequence. This gives the
required strictly increasing sequences.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 247--257 --- proof of Lemma 3.4}
Partition the first segment into blocks as follows:
\[
B_0=\{p_0\},\qquad B_{j+1}=(p_j,p_{j+1}].
\]
For a nonzero limit $i<\epsilon$, set
\[
D_i=\{x\in L:(\exists j<i)\ x\leq p_j\},\quad
U_i=L\setminus D_i,\quad
\mathfrak c_i=(D_i,U_i),\quad B_i=(\mathfrak c_i,p_i].
\]
The cut $\mathfrak c_i$ is interior and nonprincipal.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 257--263 --- proof of Lemma 3.4}
Its lower
side has no greatest point and has cofinality $\cf(i)$: the
strictly increasing $i$-sequence is cofinal there, and any
smaller proposed cofinal family would give a cofinal set of
indices in $i$. Its upper side contains $p_i$. If that side had
a least point $u$, the earlier sequence would give
$\cf(L_{<u})=\cf(i)<\kappa$, contradicting point character.
\end{sourcequote}

\subsubsection{\texorpdfstring{Cut balance}{Cut balance}}\label{lean:AEC.Section3.CutBalance}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 264--266 --- proof of Lemma 3.4}
Balance therefore gives $\mathfrak c_i$ character $\cf(i)$ on
both sides. Since $i<\epsilon$, this is a regular cardinal
strictly below $\epsilon$.
\end{sourcequote}

\textbf{Lemma} (\texttt{setCofinality\_eq\_of\_cofinal}). Under the hypotheses displayed in its signature, \texttt{setCofinality s = setCofinality t}.

\textbf{Lemma} (\texttt{setCoinitiality\_eq\_of\_coinitial}). Under the hypotheses displayed in its signature, \texttt{setCoinitiality s = setCoinitiality t}.

\textbf{Lemma} (\texttt{Cut.lower\_down}). Under the hypotheses displayed in its signature, \texttt{y ∈ c.lower}.

\textbf{Lemma} (\texttt{Cut.upper\_up}). Under the hypotheses displayed in its signature, \texttt{x ∈ c.upper}.

\textbf{Definition} (\texttt{gammaRank}). A construction producing a term of \texttt{OrdIndex δ}.

\textbf{Lemma} (\texttt{le\_gammaRank}). Under the hypotheses displayed in its signature, \texttt{i ≤ gammaRank g hg}.

\textbf{Lemma} (\texttt{coeffZ\_eq\_zero\_of\_gammaRank\_lt}). Under the hypotheses displayed in its signature, \texttt{coeffZ g i = 0}.

\textbf{Lemma} (\texttt{coeffZ\_gammaRank\_pos}). Under the hypotheses displayed in its signature, \texttt{0 < coeffZ g (gammaRank g hg.ne')}.

\textbf{Lemma} (\texttt{gamma\_sub\_pos\_of\_lt}). Under the hypotheses displayed in its signature, \texttt{0 < r - l}.

\textbf{Lemma} (\texttt{gamma\_lt\_of\_rank\_lt}). Under the hypotheses displayed in its signature, \texttt{a < b}.

\textbf{Lemma} (\texttt{gamma\_add\_lt\_add\_left}). Under the hypotheses displayed in its signature, \texttt{s + x < s + y}.

\textbf{Definition} (\texttt{basisZN}). A construction producing a term of \texttt{Gamma δ}.

\textbf{Lemma} (\texttt{coeffZ\_basisZN\_self}). Under the hypotheses displayed in its signature, \texttt{coeffZ (basisZN α n) α = n}.

\textbf{Lemma} (\texttt{coeffZ\_basisZN\_ne}). Under the hypotheses displayed in its signature, \texttt{coeffZ (basisZN α n) i = 0}.

\textbf{Lemma} (\texttt{coeffZ\_sub}). Under the hypotheses displayed in its signature, \texttt{coeffZ (a - b) i = coeffZ a i - coeffZ b i}.

\textbf{Definition} (\texttt{withCoeff}). A construction producing a term of \texttt{Gamma δ}.

\textbf{Lemma} (\texttt{coeffZ\_withCoeff\_self}). Under the hypotheses displayed in its signature, \texttt{coeffZ (withCoeff x α n) α = n}.

\textbf{Lemma} (\texttt{coeffZ\_withCoeff\_ne}). Under the hypotheses displayed in its signature, \texttt{coeffZ (withCoeff x α n) i = coeffZ x i}.

\textbf{Lemma} (\texttt{withCoeff\_mono}). Under the hypotheses displayed in its signature, \texttt{withCoeff x α n < withCoeff x α m}.

\textbf{Definition} (\texttt{agreesAbove}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{gammaFiber}). A construction producing a term of \texttt{Set (Gamma δ)}.

\textbf{Lemma} (\texttt{withCoeff\_agrees}). Under the hypotheses displayed in its signature, \texttt{agreesAbove α x (withCoeff x α n)}.

\textbf{Lemma} (\texttt{withCoeff\_mem\_fiber}). Under the hypotheses displayed in its signature, \texttt{withCoeff x α n ∈ gammaFiber α x n}.

\textbf{Lemma} (\texttt{fiber\_rank\_lt}). Under the hypotheses displayed in its signature, \texttt{gammaRank (y - x) (gamma\_sub\_pos\_of\_lt hxy).ne' < α}.

\textbf{Lemma} (\texttt{gamma\_neg\_lt\_neg}). Under the hypotheses displayed in its signature, \texttt{-y < -x}.

\textbf{Lemma} (\texttt{gamma\_sub\_le\_iff}). Under the hypotheses displayed in its signature, \texttt{s - x ≤ s - y ↔ y ≤ x}.

\textbf{Definition} (\texttt{gammaRev}). A construction producing a term of \texttt{Gamma δ ≃o (Gamma δ)ᵒᵈ}.

\textbf{Lemma} (\texttt{withCoeff\_self}). Under the hypotheses displayed in its signature, \texttt{withCoeff x α (coeffZ x α) = x}.

\textbf{Definition} (\texttt{crossingRanks}). A construction producing a term of \texttt{Set (OrdIndex δ)}.

\textbf{Lemma} (\texttt{exists\_least\_crossing}). Under the hypotheses displayed in its signature, \texttt{∃ α ∈ crossingRanks c, ∀ β ∈ crossingRanks c, α ≤ β}.

\textbf{Lemma} (\texttt{exists\_max\_int}). Under the hypotheses displayed in its signature, \texttt{∃ m ∈ s, ∀ n ∈ s, n ≤ m}.

\textbf{Lemma} (\texttt{fiber\_one\_side}). Under the hypotheses displayed in its signature, \texttt{gammaFiber α head n ⊆ c.lower ∨ gammaFiber α head n ⊆ c.upper}.

\textbf{Lemma} (\texttt{lt\_withCoeff}). Under the hypotheses displayed in its signature, \texttt{x < withCoeff head α n}.

\textbf{Lemma} (\texttt{same\_head\_lt}). Under the hypotheses displayed in its signature, \texttt{withCoeff head α n < x}.

\textbf{Lemma} (\texttt{gamma\_balanced}). Under the hypotheses displayed in its signature, \texttt{Cut.IsBalanced c}.

\textbf{Definition} (\texttt{bump}). A construction producing a term of \texttt{HOrder δ}.

\textbf{Lemma} (\texttt{coeff\_bump\_self}). Under the hypotheses displayed in its signature, \texttt{coeff (bump x g q) g = q}.

\textbf{Lemma} (\texttt{coeff\_bump\_ne}). Under the hypotheses displayed in its signature, \texttt{coeff (bump x g q) i = coeff x i}.

\textbf{Lemma} (\texttt{bump\_self}). Under the hypotheses displayed in its signature, \texttt{bump x g (coeff x g) = x}.

\textbf{Definition} (\texttt{hAgrees}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{hFiber}). A construction producing a term of \texttt{Set (HOrder δ)}.

\textbf{Definition} (\texttt{hCrossing}). A construction producing a term of \texttt{Set (Gamma δ)}.

\textbf{Lemma} (\texttt{sub\_basis\_lt}). Under the hypotheses displayed in its signature, \texttt{l - basisQ h < l}.

\textbf{Lemma} (\texttt{hCrossing\_up}). Under the hypotheses displayed in its signature, \texttt{h ∈ hCrossing c}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/CutBalance.lean}{AEC/Section3/CutBalance.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The least-crossing-rank case of Lemma 3.3 for \texttt{H(δ)}}{The least-crossing-rank case of Lemma 3.3 for H(delta)}}\label{lean:AEC.Section3.HOrderBalance}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section3.CutBalance} (sections/03-reversal.tex, lines 264--266).}\par\smallskip

\textbf{Lemma} (\texttt{exists\_nat\_gt\_rat}). Under the hypotheses displayed in its signature, \texttt{∃ n : ℕ, q < n}.

\textbf{Lemma} (\texttt{exists\_setCofinality\_witness}). Under the hypotheses displayed in its signature, \texttt{∃ t : Set α, t ⊆ s ∧ \#t = setCofinality s ∧ ∀ x ∈ s, ∃ y ∈ t, x ≤ y}.

\textbf{Lemma} (\texttt{exists\_setCoinitiality\_witness}). Under the hypotheses displayed in its signature, \texttt{∃ t : Set α, t ⊆ s ∧ \#t = setCoinitiality s ∧ ∀ x ∈ s, ∃ y ∈ t, y ≤ x}.

\textbf{Lemma} (\texttt{cof\_ge\_aleph0}). Under the hypotheses displayed in its signature, \texttt{ℵ₀ ≤ setCofinality s}.

\textbf{Lemma} (\texttt{coi\_ge\_aleph0}). Under the hypotheses displayed in its signature, \texttt{ℵ₀ ≤ setCoinitiality s}.

\textbf{Lemma} (\texttt{cofinality\_aleph0\_of\_nat}). Under the hypotheses displayed in its signature, \texttt{setCofinality s = ℵ₀}.

\textbf{Lemma} (\texttt{coinitiality\_aleph0\_of\_nat}). Under the hypotheses displayed in its signature, \texttt{setCoinitiality s = ℵ₀}.

\textbf{Lemma} (\texttt{exists\_nat\_cofinal\_rat}). Under the hypotheses displayed in its signature, \texttt{∃ f : ℕ → ℚ, (∀ n, f n ∈ s) ∧ StrictMono f ∧ ∀ q ∈ s, ∃ n, q < f n}.

\textbf{Lemma} (\texttt{exists\_nat\_coinitial\_rat}). Under the hypotheses displayed in its signature, \texttt{∃ f : ℕ → ℚ, (∀ n, f n ∈ s) ∧ StrictAnti f ∧ ∀ q ∈ s, ∃ n, f n < q}.

\textbf{Lemma} (\texttt{addRight\_le}). Under the hypotheses displayed in its signature, \texttt{x + c ≤ y + c}.

\textbf{Lemma} (\texttt{lt\_of\_zero\_above}). Under the hypotheses displayed in its signature, \texttt{a < b}.

\textbf{Lemma} (\texttt{rank\_le\_pos}). Under the hypotheses displayed in its signature, \texttt{rankOf a ha.ne' ≤ rankOf b (lt\_of\_lt\_of\_le ha hab).ne'}.

\textbf{Lemma} (\texttt{sub\_le\_sub\_right}). Under the hypotheses displayed in its signature, \texttt{r - b ≤ r - a}.

\textbf{Lemma} (\texttt{basisZ\_pos}). Under the hypotheses displayed in its signature, \texttt{(0 : Gamma δ) < basisZ i}.

\textbf{Lemma} (\texttt{gammaRank\_basisZ}). Under the hypotheses displayed in its signature, \texttt{gammaRank (basisZ i) (basisZ\_pos i).ne' = i}.

\textbf{Lemma} (\texttt{gamma\_subsingleton}). Under the hypotheses displayed in its signature, \texttt{Subsingleton (Gamma δ)}.

\textbf{Definition} (\texttt{leastIndex}). A construction producing a term of \texttt{OrdIndex δ}.

\textbf{Definition} (\texttt{leastPos}). A construction producing a term of \texttt{Gamma δ}.

\textbf{Lemma} (\texttt{leastIndex\_le}). Under the hypotheses displayed in its signature, \texttt{leastIndex hδ ≤ j}.

\textbf{Lemma} (\texttt{leastPos\_least}). Under the hypotheses displayed in its signature, \texttt{leastPos hδ ≤ x}.

\textbf{Lemma} (\texttt{gamma\_sub\_lt\_self}). Under the hypotheses displayed in its signature, \texttt{g - e < g}.

\textbf{Lemma} (\texttt{pred\_lt}). Under the hypotheses displayed in its signature, \texttt{g - leastPos hδ < g}.

\textbf{Lemma} (\texttt{no\_gamma\_between}). Under the hypotheses displayed in its signature, \texttt{g - leastPos hδ < x → x < g → False}.

\textbf{Lemma} (\texttt{coeff\_rank\_ne\_zero}). Under the hypotheses displayed in its signature, \texttt{coeff a (rankOf a ha.ne') ≠ 0}.

\textbf{Lemma} (\texttt{rank\_basisQ}). Under the hypotheses displayed in its signature, \texttt{rankOf (basisQ g) (basisQ\_pos g).ne' = g}.

\textbf{Lemma} (\texttt{exists\_basis\_smul\_gt}). Under the hypotheses displayed in its signature, \texttt{∃ n : ℕ, a < smulQ ((n : ℚ) + 1) (basisQ (rankOf a ha.ne'))}.

\textbf{Definition} (\texttt{SupportedOn}). A construction producing a term of \texttt{Prop}.

\textbf{Lemma} (\texttt{supportedOn\_zero}). Under the hypotheses displayed in its signature, \texttt{SupportedOn T (0 : HOrder δ)}.

\textbf{Lemma} (\texttt{supportedOn\_basis}). Under the hypotheses displayed in its signature, \texttt{SupportedOn T (basisQ g)}.

\textbf{Lemma} (\texttt{supportedOn\_smul}). Under the hypotheses displayed in its signature, \texttt{SupportedOn T (smulQ r a)}.

\textbf{Lemma} (\texttt{supported\_cofinality}). Under the hypotheses displayed in its signature, \texttt{setCofinality \{a | SupportedOn T a\} = setCofinality \{g | g ∉ T\}}.

\textbf{Lemma} (\texttt{hAgrees\_refl}). Under the hypotheses displayed in its signature, \texttt{hAgrees g x x}.

\textbf{Lemma} (\texttt{bump\_mem\_hFiber}). Under the hypotheses displayed in its signature, \texttt{bump head g q ∈ hFiber g head q}.

\textbf{Lemma} (\texttt{lt\_bump}). Under the hypotheses displayed in its signature, \texttt{x < bump head g q}.

\textbf{Lemma} (\texttt{bump\_lt\_of\_lt}). Under the hypotheses displayed in its signature, \texttt{bump head g q < x}.

\textbf{Lemma} (\texttt{hFiber\_lt\_hFiber}). Under the hypotheses displayed in its signature, \texttt{x < y}.

\textbf{Lemma} (\texttt{hFiber\_rank\_lt}). Under the hypotheses displayed in its signature, \texttt{rankOf (y - x) (HOrder.sub\_pos\_of\_lt hxy).ne' < g}.

\textbf{Lemma} (\texttt{hFiber\_side}). Under the hypotheses displayed in its signature, \texttt{hFiber g head q ⊆ c.lower ∨ hFiber g head q ⊆ c.upper}.

\textbf{Lemma} (\texttt{agrees\_of\_crossing}). Under the hypotheses displayed in its signature, \texttt{hAgrees g l r}.

\textbf{Lemma} (\texttt{coeff\_lt\_of\_crossing}). Under the hypotheses displayed in its signature, \texttt{coeff l g < coeff r g}.

\textbf{Lemma} (\texttt{exists\_pred\_smul\_gt}). Under the hypotheses displayed in its signature, \texttt{∃ n : ℕ, a < smulQ ((n : ℚ) + 1) (basisQ (g - leastPos hδ))}.

\textbf{Lemma} (\texttt{fiber\_sub\_supported}). Under the hypotheses displayed in its signature, \texttt{SupportedBelow g (x - bump head g q)}.

\textbf{Lemma} (\texttt{fiber\_subsingleton\_delta\_zero}). Under the hypotheses displayed in its signature, \texttt{x = y}.

\textbf{Lemma} (\texttt{below\_head\_of\_lower}). Under the hypotheses displayed in its signature, \texttt{z < l}.

\textbf{Lemma} (\texttt{above\_head\_of\_upper}). Under the hypotheses displayed in its signature, \texttt{l < z}.

\textbf{Lemma} (\texttt{lower\_le\_bump\_seq}). Under the hypotheses displayed in its signature, \texttt{∀ z ∈ c.lower, ∃ n, z ≤ bump l g (f n)}.

\textbf{Lemma} (\texttt{bump\_lt\_of\_higher}). Under the hypotheses displayed in its signature, \texttt{bump l g q < z}.

\textbf{Lemma} (\texttt{upper\_ge\_bump\_seq}). Under the hypotheses displayed in its signature, \texttt{∀ z ∈ c.upper, ∃ n, bump l g (f n) ≤ z}.

\textbf{Lemma} (\texttt{horder\_least\_balanced}). The least-crossing-rank case of Lemma 3.3 for \texttt{H(δ)}.

\textbf{Lemma} (\texttt{lt\_of\_rank\_lt}). Under the hypotheses displayed in its signature, \texttt{a < b}.

\textbf{Lemma} (\texttt{rankOf\_proof\_irrel}). Under the hypotheses displayed in its signature, \texttt{rankOf a ha = rankOf a hb}.

\textbf{Lemma} (\texttt{rankOf\_congr}). Under the hypotheses displayed in its signature, \texttt{rankOf a ha = rankOf b (h ▸ ha)}.

\textbf{Lemma} (\texttt{neg\_sub\_neg\_H}). Under the hypotheses displayed in its signature, \texttt{(-a) - (-b) = b - a}.

\textbf{Lemma} (\texttt{lt\_sub\_of\_add\_lt}). Under the hypotheses displayed in its signature, \texttt{a < c - b}.

\textbf{Lemma} (\texttt{lt\_of\_sub\_lt\_sub}). Under the hypotheses displayed in its signature, \texttt{a < b}.

\textbf{Lemma} (\texttt{hCrossing\_nonempty}). Under the hypotheses displayed in its signature, \texttt{(hCrossing c).Nonempty}.

\textbf{Lemma} (\texttt{hCrossing\_noLeast\_pos}). Under the hypotheses displayed in its signature, \texttt{(0 : \_root\_.Ordinal.\{u\}) < δ}.

\textbf{Definition} (\texttt{ranksFrom}). A construction producing a term of \texttt{Set (Gamma δ)}.

\textbf{Lemma} (\texttt{exists\_mem\_lt\_of\_noLeast}). Under the hypotheses displayed in its signature, \texttt{∃ t, t ∈ T ∧ t < h}.

\textbf{Lemma} (\texttt{exists\_ranksFrom\_lt}). Under the hypotheses displayed in its signature, \texttt{∃ g, g ∈ ranksFrom c l hl ∧ g < h}.

\textbf{Lemma} (\texttt{supportedOn\_eq\_zero}). Under the hypotheses displayed in its signature, \texttt{a = 0}.

\textbf{Lemma} (\texttt{add\_supported\_mem\_lower}). Under the hypotheses displayed in its signature, \texttt{a + l ∈ c.lower}.

\textbf{Lemma} (\texttt{exists\_supported\_above}). Under the hypotheses displayed in its signature, \texttt{∃ a, SupportedOn (hCrossing c) a ∧ x ≤ a + l}.

\textbf{Lemma} (\texttt{complement\_no\_greatest}). Under the hypotheses displayed in its signature, \texttt{∀ s, s ∉ hCrossing c → ∃ t, t ∉ hCrossing c ∧ s < t}.

\textbf{Lemma} (\texttt{lower\_character\_coinitial}). Under the hypotheses displayed in its signature, \texttt{setCofinality c.lower = setCoinitiality (hCrossing c)}.

\textbf{Lemma} (\texttt{crossing\_lower\_above}). Under the hypotheses displayed in its signature, \texttt{x < l}.

\textbf{Lemma} (\texttt{lower\_character\_bounded}). Under the hypotheses displayed in its signature, \texttt{setCofinality c.lower = setCoinitiality (hCrossing c)}.

\textbf{Lemma} (\texttt{horder\_lower\_eq\_coinitiality}). Under the hypotheses displayed in its signature, \texttt{setCofinality c.lower = setCoinitiality (hCrossing c)}.

\textbf{Definition} (\texttt{cutNeg}). A construction producing a term of \texttt{Cut (HOrder δ)}.

\textbf{Lemma} (\texttt{mem\_cutNeg\_lower}). Under the hypotheses displayed in its signature, \texttt{x ∈ (cutNeg c).lower ↔ -x ∈ c.upper}.

\textbf{Lemma} (\texttt{mem\_cutNeg\_upper}). Under the hypotheses displayed in its signature, \texttt{x ∈ (cutNeg c).upper ↔ -x ∈ c.lower}.

\textbf{Lemma} (\texttt{cutNeg\_interior}). Under the hypotheses displayed in its signature, \texttt{Cut.IsInteriorNonprincipal (cutNeg c)}.

\textbf{Lemma} (\texttt{neg\_injective\_H}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (fun x : HOrder δ => -x)}.

\textbf{Lemma} (\texttt{cofinality\_cutNeg\_lower}). Under the hypotheses displayed in its signature, \texttt{setCofinality (cutNeg c).lower = setCoinitiality c.upper}.

\textbf{Lemma} (\texttt{hCrossing\_neg}). Under the hypotheses displayed in its signature, \texttt{hCrossing (cutNeg c) = hCrossing c}.

\textbf{Lemma} (\texttt{horder\_noLeast\_balanced}). Under the hypotheses displayed in its signature, \texttt{Cut.IsBalanced c}.

\textbf{Lemma} (\texttt{horder\_balanced}). Under the hypotheses displayed in its signature, \texttt{Cut.IsBalanced c}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/HOrderBalance.lean}{AEC/Section3/HOrderBalance.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 268--272 --- proof of Lemma 3.4}
Make the corresponding blocks from the $q_i$. Successor blocks
are isomorphic by bounded-interval homogeneity, adjoining their
greatest points. At a nonzero limit index $i$, use the
\emph{upper-side} induction assertion at $\cf(i)$ to match the
blocks. Match the singleton blocks at zero.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 272--276 --- proof of Lemma 3.4}
These are ordered
partitions of the two segments. Indeed, for any point in the
first segment take the least $i$ such that it is at most $p_i$;
the three cases for $i$ put it in exactly the block just
specified. Gluing the block maps proves the lower-side assertion.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 278--286 --- proof of Lemma 3.4}
For the upper-side assertion choose strictly decreasing
coinitial sequences. The blocks are $\{p_0\}$ and
$[p_{j+1},p_j)$ at successors. At a nonzero limit $i$, put
\[
V_i=\{x\in L:(\exists j<i)\ p_j\leq x\},\qquad
W_i=L\setminus V_i,\qquad \mathfrak d_i=(W_i,V_i).
\]
The set $V_i$ has no least point and has coinitiality
$\cf(i)$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 286--291 --- proof of Lemma 3.4}
The set $W_i$ contains $p_i$; if it had a
greatest point, that point's upper character would be
$\cf(i)<\kappa$. Thus $\mathfrak d_i$ is nonprincipal,
and balance gives character $\cf(i)$ on both sides.
The block at $i$ is $[p_i,\mathfrak d_i)$, to which the
\emph{lower-side} induction assertion at $\cf(i)$ applies.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 292--296 --- proof of Lemma 3.4}
The least index with $p_i\leq x$ verifies that these blocks,
in reverse index order, partition the upper-side segment.
For $\epsilon=\aleph_0$ there are no nonzero limit indices below
$\epsilon$, so this simultaneous induction starts with just the
successor blocks. All displayed endpoint points are matched.
\end{sourcequote}

\subsubsection{\texorpdfstring{Two indexed sequences have the same order/equality diagram when equality and strict order agree on every pair …}{Two indexed sequences have the same order/equality diagram when equality and strict order agree on every pair ...}}\label{lean:AEC.Section3.OrderEqualityDiagram}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 301--306 --- Theorem 3.5}
\textbf{Theorem 3.5} (Short-sequence order orbits).\enspace Let $\delta$ be an infinite limit ordinal and let $\theta$ be an
infinite cardinal with $\theta<\cf(\delta)$. Two sequences of
length at most $\theta$ in $H(\delta)$ lie in the same
$\Aut(H(\delta))$-orbit if and only if they have the same
order/equality diagram and the same occupancies of all strict
slots over their distinct entries.
\end{sourcequote}

\textbf{Definition} (\texttt{SameOrderDiagram}). Two indexed sequences have the same order/equality diagram when equality and strict order agree on every pair of indices.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/OrderEqualityDiagram.lean}{AEC/Section3/OrderEqualityDiagram.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 310--314 --- proof of Theorem 3.5}
\emph{Proof.}\enspace Necessity follows from preservation of order. For sufficiency,
the order/equality diagrams give an increasing bijection
$f:A\longrightarrow B$ between the sets of distinct entries,
matching the indexed sequences. We extend it separately on
each occupied slot.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 316--325 --- proof of Theorem 3.5}
Choose a point $p$ in a slot over $A=A^-\sqcup A^+$. The portion
of the slot at or below $p$ has one of three forms. If
$A^-=\varnothing$, it is $(-\infty,p]$. If $A^-$ has greatest
member $a$, it is $(a,p]$. Otherwise put
\[
D=\{x:(\exists a\in A^-)\ x\leq a\},\qquad U=H(\delta)\setminus D.
\]
The cut $(D,U)$ has no greatest lower point, has $p$ on its
upper side, and has lower character
$\cf(A^-)\leq\theta$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 325--329 --- proof of Theorem 3.5}
Its upper side has no first point,
since such a point would have character at most $\theta$.
By Lemma~3.3 this is an interior
nonprincipal cut of balanced character $\cf(A^-)$. The
slot portion is $((D,U),p]$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 331--336 --- proof of Theorem 3.5}
In the first case its type is fixed by ray homogeneity; in the
second case by bounded-interval homogeneity; in the third case
by Lemma~3.4. The portion at or above $p$
has the corresponding classification using $A^+$, a least
member when present, and otherwise $\ci(A^+)$. The same
descriptions show that the slot has neither endpoint.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 338--342 --- proof of Theorem 3.5}
The order map $f$ preserves which boundary case occurs and the
cofinality or coinitiality of the relevant part of $A$. Thus
the corresponding occupied slot over $B$ has matching two
halves. Choose an interior point $q$ there and match the two
halves with their common point $p$ sent to $q$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 342--347 --- proof of Theorem 3.5}
They glue to a
slot isomorphism. The occupancy assumption ensures that empty
slots also correspond. The entry sets and their occupied slots
partition the whole order. Choice for this set of slots and
gluing with $f$ produce an increasing bijection of
$H(\delta)$, as required.
\end{sourcequote}

\subsection{\texorpdfstring{Bounded names for model orbits}{Bounded names for model orbits}}\label{sub:3.3}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 352--355}
We now pass from automorphisms of the index order to automorphisms of its
model.  At the cofinalities covered by the orbit theorem, a support record
determines a model orbit, but different records may determine the same
orbit.  Only a uniform upper bound on their number is needed for reversal.
\end{sourcequote}

\subsubsection{\texorpdfstring{A presentation record of a tuple in an order presentation, as in Section 3.2}{A presentation record of a tuple in an order presentation, as in Section 3.2}}\label{lean:AEC.Section3.PresentationRecord}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 357--362}
Fix an infinite tuple length $\theta$. A presentation of a
$\theta$-tuple in $E(H(\delta))$ specifies its labels and their
finite index lists. Flatten those lists into an indexed sequence
of at most $\theta$ points of $H(\delta)$. Its \emph{presentation
record} consists of the labels, the order/equality diagram of
this flattened sequence, and all its slot occupancies.
\end{sourcequote}

\textbf{Structure} (\texttt{PresentationRecord}). A presentation record of a tuple in an order presentation, as in Section 3.2. It retains the labels, the order and equality diagram of the flattened argument positions, and the occupancy of every cut of those positions.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/PresentationRecord.lean}{AEC/Section3/PresentationRecord.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A presentation record with index and slot sets chosen among the ordinals \texttt{< θ}}{A presentation record with index and slot sets chosen among the ordinals < theta}}\label{lean:AEC.Section3.UniformOrbitBound}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section3.PresentationRecord} (sections/03-reversal.tex, lines 357--362).}\par\smallskip

\textbf{Structure} (\texttt{CanonicalRecord}). A presentation record with index and slot sets chosen among the ordinals \texttt{< θ}.

\textbf{Definition} (\texttt{CanonicalRecord.toOrbitRecord}). A construction producing a term of \texttt{OrbitRecord lab arity}.

\textbf{Theorem} (\texttt{canonical\_record\_card\_index}). Under the hypotheses displayed in its signature, \texttt{\# ((CanonicalRecord.toOrbitRecord r).index) ≤ θ}.

\textbf{Theorem} (\texttt{canonical\_record\_card\_slot}). Under the hypotheses displayed in its signature, \texttt{\# ((CanonicalRecord.toOrbitRecord r).slot) ≤ θ}.

\textbf{Theorem} (\texttt{fin\_cast\_arg\_rec}). Under the hypotheses displayed in its signature, \texttt{arg i a = arg j (Fin.cast (congrArg arity (congrArg label h)) a)}.

\textbf{Definition} (\texttt{embedBelow}). A fixed embedding of a type of cardinality \texttt{≤ θ} into \texttt{Below θ}.

\textbf{Definition} (\texttt{OrbitRecord.idxEmbed}). Index embedding used when canonizing a record of size \texttt{≤ θ}.

\textbf{Definition} (\texttt{OrbitRecord.sltEmbed}). Slot embedding used when canonizing a record of size \texttt{≤ θ}.

\textbf{Definition} (\texttt{OrbitRecord.toCanonical}). Canonize by the fixed \texttt{embedBelow} embeddings of index and slot.

\textbf{Definition} (\texttt{OrbitRecord.toCanonicalIndexEquiv}). Index equivalence into the canonical record.

\textbf{Definition} (\texttt{OrbitRecord.toCanonicalSlotEquiv}). Slot equivalence into the canonical record.

\textbf{Structure} (\texttt{OrbitRecord.SameData}). Data witnessing \texttt{OrbitRecord.Same}, kept outside \texttt{Prop} so equivalences remain usable.

\textbf{Theorem} (\texttt{OrbitRecord.SameData.toSame}). Under the hypotheses displayed in its signature, \texttt{OrbitRecord.Same r s}.

\textbf{Definition} (\texttt{OrbitRecord.toCanonicalSameData}). A construction producing a term of \texttt{OrbitRecord.SameData rec (CanonicalRecord.toOrbitRecord (rec.toCanonical hidx hslt))}.

\textbf{Theorem} (\texttt{OrbitRecord.toCanonical\_same}). Under the hypotheses displayed in its signature, \texttt{OrbitRecord.Same rec (CanonicalRecord.toOrbitRecord (rec.toCanonical hidx hslt))}.

\textbf{Theorem} (\texttt{canonical\_record\_covers}). Under the hypotheses displayed in its signature, \texttt{∃ r : CanonicalRecord lab arity θ, OrbitRecord.Same rec (CanonicalRecord.toOrbitRecord r)}.

\textbf{Structure} (\texttt{FlatRecord}). Flattened non-dependent data of a canonical record (for the cardinality bound).

\textbf{Definition} (\texttt{CanonicalRecord.toFlat}). A construction producing a term of \texttt{FlatRecord lab θ}.

\textbf{Definition} (\texttt{flatRecordEquiv}). Equivalence unpacking a flat record into a product of plain data types.

\textbf{Theorem} (\texttt{add\_one\_le\_two\_pow}). Under the hypotheses displayed in its signature, \texttt{a + 1 ≤ (2 : Cardinal) \textasciicircum{} a}.

\textbf{Theorem} (\texttt{mk\_flatRecord\_le\_orbitRecordBound}). \texttt{\#FlatRecord ≤ B(ℓ, θ)}.

\textbf{Theorem} (\texttt{CanonicalRecord.toFlat\_injective}). The forgetful map to flat records is injective.

\textbf{Theorem} (\texttt{mk\_canonicalRecord\_le\_orbitRecordBound}). Under the hypotheses displayed in its signature, \texttt{\#(CanonicalRecord lab arity θ) ≤ orbitRecordBound ell θ}.

\textbf{Definition} (\texttt{orderPresentationMapEquiv}). An order isomorphism induces an isomorphism of models in an order presentation.

\textbf{Theorem} (\texttt{orderPresentationMapEquiv\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (orderPresentationMapEquiv E e).toEmbedding}.

\textbf{Theorem} (\texttt{orderPresentation\_obj\_mem}). Under the hypotheses displayed in its signature, \texttt{K.Mem (E.obj I)}.

\textbf{Theorem} (\texttt{orderPresentation\_obj\_card}). Under the hypotheses displayed in its signature, \texttt{Model.card (E.obj I) = κ}.

\textbf{Structure} (\texttt{SoftCarrier}). A fresh copy of \texttt{Below κ}, so we can equip it with the transported \texttt{H(δ)} order.

\textbf{Definition} (\texttt{softCarrierEquiv}). A construction producing a term of \texttt{SoftCarrier κ ≃ Below κ}.

\textbf{Theorem} (\texttt{mk\_softCarrier}). Under the hypotheses displayed in its signature, \texttt{\#(SoftCarrier κ) = κ}.

\textbf{Definition} (\texttt{horderSmallCopy}). A small linear order isomorphic to \texttt{H(δ)} when \texttt{|δ| = κ}, with matching cardinality.

\textbf{Definition} (\texttt{categoricityOrdinal}). A construction producing a term of \texttt{\_root\_.Ordinal.\{u\}}.

\textbf{Theorem} (\texttt{categoricityOrdinal\_card}). Under the hypotheses displayed in its signature, \texttt{(categoricityOrdinal κ θ).card = κ}.

\textbf{Theorem} (\texttt{categoricityOrdinal\_cof}). Under the hypotheses displayed in its signature, \texttt{Ordinal.cof (categoricityOrdinal κ θ) = Order.succ θ}.

\textbf{Theorem} (\texttt{categoricityOrdinal\_isSuccLimit}). Under the hypotheses displayed in its signature, \texttt{Order.IsSuccLimit (categoricityOrdinal κ θ)}.

\textbf{Theorem} (\texttt{occupied\_orderIso}). Occupancy is preserved by order isomorphisms (cross-universe).

\textbf{Theorem} (\texttt{sameAutOrbit\_iff\_equiv}). Structure automorphisms of a member of \texttt{K} are strong, so orbit equality is pure conjugacy of tuples.

\textbf{Definition} (\texttt{conjAut}). Conjugate a structure automorphism along a structure isomorphism.

\textbf{Theorem} (\texttt{sameAutOrbit\_congr}). Conjugating tuples by a structure isomorphism preserves automorphism orbits.

\textbf{Definition} (\texttt{supportTermOf}). A choice of realizing support term for each element of an EM model.

\textbf{Theorem} (\texttt{realize\_supportTermOf}). Under the hypotheses displayed in its signature, \texttt{E.realize (supportTermOf E x) = x}.

\textbf{Definition} (\texttt{tuplePositions}). Positions appearing in the realizing terms of a tuple.

\textbf{Definition} (\texttt{orbitRecordOfTuple}). Flatten the finitely many argument positions of a tuple of realizing terms.

\textbf{Theorem} (\texttt{orbitRecordOfTuple\_slot\_card}). Under the hypotheses displayed in its signature, \texttt{\#(orbitRecordOfTuple E xs).slot ≤ θ}.

\textbf{Theorem} (\texttt{realizes\_orbitRecordOfTuple}). Under the hypotheses displayed in its signature, \texttt{RealizesOrbitRecord (I := I) E (orbitRecordOfTuple E xs) (fun s => Subtype.val s) xs}.

\textbf{Definition} (\texttt{canonicalOfTuple}). Canonical record assigned to a tuple via its realizing presentation, using the fixed \texttt{embedBelow} so index equivalences are unique for fixed \texttt{ι} and \texttt{θ}.

\textbf{Definition} (\texttt{canonicalOfTupleIndexEquiv}). Index equivalence for \texttt{canonicalOfTuple}; depends only on \texttt{ι} and \texttt{θ}, not the tuple.

\textbf{Definition} (\texttt{canonicalOfTupleSlotEquiv}). Slot equivalence for \texttt{canonicalOfTuple}.

\textbf{Definition} (\texttt{canonicalPlaceOfTuple}). Placement of the canonical slot into \texttt{I} for a realizing tuple.

\textbf{Definition} (\texttt{canonicalTupleReindex}). Reindexed tuple realizing the canonical record.

\textbf{Theorem} (\texttt{realizes\_canonicalOfTuple}). Under the hypotheses displayed in its signature, \texttt{RealizesOrbitRecord (I := I) E (CanonicalRecord.toOrbitRecord (canonicalOfTuple E hθ hι xs)) (canonicalPlaceOfTuple E hθ hι xs) (canonicalTupleReindex E hθ hι xs)}.

\textbf{Definition} (\texttt{autOrbitSetoid}). The setoid of automorphism orbits of \texttt{ι}-tuples.

\textbf{Theorem} (\texttt{same\_record\_sameAutOrbit}). Equal realized records determine a single model automorphism orbit, via Theorem 3.5.

\textbf{Theorem} (\texttt{setElem\_congr}). Under the hypotheses displayed in its signature, \texttt{\{ x // x ∈ s \} = \{ x // x ∈ t \}}.

\textbf{Definition} (\texttt{canonicalPlaceEq}). Placement of \texttt{xs} into a canon \texttt{r} equal to \texttt{canonicalOfTuple xs}.

\textbf{Definition} (\texttt{canonicalTupleEq}). Reindexed \texttt{xs} at a canon \texttt{r} equal to \texttt{canonicalOfTuple xs}.

\textbf{Theorem} (\texttt{realizes\_canonical\_eq}). Under the hypotheses displayed in its signature, \texttt{RealizesOrbitRecord (I := I) E (CanonicalRecord.toOrbitRecord r) (canonicalPlaceEq E hθ hι xs r hr) (canonicalTupleEq E hθ hι xs r hr)}.

\textbf{Theorem} (\texttt{canonicalTupleEq\_apply}). Under the hypotheses displayed in its signature, \texttt{canonicalTupleEq E hθ hι xs r hr (cast (setElem\_congr (congrArg CanonicalRecord.idx hr)) (canonicalOfTupleIndexEquiv E hθ hι xs i)) = xs i}.

\textbf{Theorem} (\texttt{indexCast\_eq}). Under the hypotheses displayed in its signature, \texttt{cast (setElem\_congr (congrArg CanonicalRecord.idx hcan)) (canonicalOfTupleIndexEquiv E hθ hι xs i) = canonicalOfTupleIndexEquiv E hθ hι ys i}.

\textbf{Theorem} (\texttt{same\_canonical\_sameAutOrbit}). Equal canonical records for two \texttt{ι}-tuples yield the same automorphism orbit.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/UniformOrbitBound.lean}{AEC/Section3/UniformOrbitBound.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 366--374 --- Lemma 3.6}
\textbf{Lemma 3.6} (Uniform orbit bound).\enspace There is a fixed set $\mathcal R_\theta$ of possible presentation
records, depending only on $\ell$ and $\theta$, with
\[
|\mathcal R_\theta|\leq B(\ell,\theta):=2^{2^{\ell+\theta}}.
\]
For every categoricity cardinal
$\kappa\geq\max(\ell,\theta^+)$, the set of automorphism orbits of
$\theta$-tuples in its model has cardinality at most
$B(\ell,\theta)$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 374--376 --- Lemma 3.6}
This applies also when $\kappa$ is singular.
If $|\delta|=\kappa$ and $\cf(\delta)>\theta$, each realized
record in $E(H(\delta))$ determines exactly one such model orbit.
\end{sourcequote}

\subsubsection{\texorpdfstring{A presentation record in the sense of Lemma 3.6: labels, the order of the flattened argument positions, and …}{A presentation record in the sense of Lemma 3.6: labels, the order of the flattened argument positions, and ...}}\label{lean:AEC.Section3.OrbitRecord}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 380--386 --- proof of Lemma 3.6}
\emph{Proof.}\enspace The finitely many positions belonging to each tuple entry can
be indexed in $\theta\times\omega$. Choices of arities and
labels number at most $2^{\ell+\theta}$. The flattened
order/equality diagrams number at most $2^\theta$; their sets
of cuts have size at most $2^\theta$, and occupancy subsets
number at most $2^{2^\theta}$. The displayed generous bound
therefore bounds a universal record set.
\end{sourcequote}

\textbf{Structure} (\texttt{OrbitRecord}). A presentation record in the sense of Lemma 3.6: labels, the order of the flattened argument positions, and which cuts of those positions are occupied. The ambient order is not part of the record. \texttt{slot} is exactly the set of argument positions.

\textbf{Definition} (\texttt{OrbitRecord.Same}). Two records are the same when a bijection of entries and an order isomorphism of the flattened positions preserve labels, arguments, and occupancy.

\textbf{Definition} (\texttt{RealizesOrbitRecord}). \texttt{xs} realizes \texttt{rec} in \texttt{E(I)} when the entries are the values of the record's terms, the placement of the flattened positions is an order embedding into \texttt{I}, and \texttt{rec.occupied} is the occupancy of those positions in \texttt{I}.

\textbf{Definition} (\texttt{OrbitRecordRealized}). The record occurs as the presentation record of some tuple in \texttt{E(I)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/OrbitRecord.lean}{AEC/Section3/OrbitRecord.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Transport a cut along an order isomorphism}{Transport a cut along an order isomorphism}}\label{lean:AEC.Section3.SameRecord}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section3.OrbitRecord} (sections/03-reversal.tex, lines 380--386).}\par\smallskip

\textbf{Definition} (\texttt{Cut.along}). Transport a cut along an order isomorphism.

\textbf{Definition} (\texttt{SameRecord}). Two presentation records are the same when an index bijection preserves labels and an order isomorphism of the flattened positions preserves arguments and occupancy.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/SameRecord.lean}{AEC/Section3/SameRecord.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The uniform bound \texttt{B(ℓ, θ) = 2\textasciicircum{}\{2\textasciicircum{}\{ℓ+θ\}\}} on the number of presentation records, and hence on the number of …}{The uniform bound B(l, theta) = 2\textasciicircum{}2\textasciicircum{}l+theta on the number of presentation records, and hence on the number of ...}}\label{lean:AEC.Section3.OrbitRecordBound}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 388--394 --- proof of Lemma 3.6}
For a fixed $\delta$ with $\cf(\delta)>\theta$, equal records
give an order automorphism matching the flattened lists by
Theorem~3.5. Applying $E$ gives an
automorphism of the model matching the tuples. Hence a
realized record determines one model orbit. Every tuple has
a labeled presentation, so the number of orbits is bounded
by the number of records.
\end{sourcequote}

\textbf{Definition} (\texttt{orbitRecordBound}). The uniform bound \texttt{B(ℓ, θ) = 2\textasciicircum{}\{2\textasciicircum{}\{ℓ+θ\}\}} on the number of presentation records, and hence on the number of automorphism orbits of \texttt{θ}-tuples, from Lemma 3.6.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/OrbitRecordBound.lean}{AEC/Section3/OrbitRecordBound.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 396--401 --- proof of Lemma 3.6}
For any $\kappa\geq\max(\ell,\theta^+)$, the ordinal
$\delta=\kappa+\theta^+$, with ordinal addition here, has
cardinality $\kappa$ and cofinality $\theta^+$. The model
$E(H(\delta))$ has cardinality $\kappa$ and is therefore a
copy of the categoricity model. This proves the bound without
any condition on $\cf(\kappa)$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 404--409}
Choose a model $C_\kappa$ at each categoricity size needed in a
given set-sized construction. On its $\theta$-tuple orbits put
$p\longrightarrow r$ when some strong self-map sends a
representative of $p$ to a representative of $r$. This relation
is reflexive and transitive: compose maps after using an
automorphism to align the intermediate representatives.
\end{sourcequote}

\subsubsection{\texorpdfstring{Two tuples in one model lie in the same automorphism orbit when a strong automorphism of the model carries …}{Two tuples in one model lie in the same automorphism orbit when a strong automorphism of the model carries ...}}\label{lean:AEC.Section3.OrbitName}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 410--414}
Choose an injection of the orbit set into the fixed cardinal
$B=B(\ell,\theta)$, once for each $\kappa$. These are its
\emph{orbit names}. For any copy of $C_\kappa$, a tuple's
name is independent of the isomorphism used to $C_\kappa$,
because two such isomorphisms differ by an automorphism.
\end{sourcequote}

\textbf{Definition} (\texttt{SameAutOrbit}). Two tuples in one model lie in the same automorphism orbit when a strong automorphism of the model carries one onto the other.

\textbf{Definition} (\texttt{OrbitName}). The fixed name set of size \texttt{B(ℓ, θ)} for orbit namings.

\textbf{Structure} (\texttt{OrbitNaming}). Section 3.3. An orbit naming injects the automorphism orbits of tuples of length at most \texttt{θ} into the fixed set of size \texttt{B(ℓ, θ)} at every categoricity cardinal \texttt{κ ≥ max(ℓ, θ⁺)}. Away from that regime the name is unconstrained.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/OrbitName.lean}{AEC/Section3/OrbitName.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The profile of a presentation, in the sense of Section 3.3: the named orbit-arrow relation, together with the …}{The profile of a presentation, in the sense of Section 3.3: the named orbit-arrow relation, together with the ...}}\label{lean:AEC.Section3.Profile}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 416--422}
For a suitable $\delta$ of size $\kappa$, let $F_{\kappa,\delta}$
be the partial function from $\mathcal R_\theta$ to $B$ sending
each realized record to its orbit name. The \emph{profile}
of this presentation consists of its named arrow relation
and $F_{\kappa,\delta}$. The profiles belong to a fixed set
of cardinality at most $2^B$; in particular this bound is
independent of $\kappa$ and $\delta$.
\end{sourcequote}

\textbf{Structure} (\texttt{Profile}). The profile of a presentation, in the sense of Section 3.3: the named orbit-arrow relation, together with the partial function sending each realized presentation record to its orbit name.

\textbf{Structure} (\texttt{CommonProfileSetup}). A package of common-profile data for Proposition 3.9: one indecomposable presentation of \texttt{C\_μ} and a cofinal family of indecomposable presentations of \texttt{C\_a} sharing one assign.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/Profile.lean}{AEC/Section3/Profile.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Common profiles for the elimination argument §3.5, lines 184–188)}{Common profiles for the elimination argument 3.5, lines 184188)}}\label{lean:AEC.Section3.ReversalKill}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section3.Profile} (sections/03-reversal.tex, lines 416--422).}\par\smallskip

This file produces the \texttt{CommonProfileSetup} consumed by Proposition 3.9 from unboundedly many failing categoricity cardinals.

\texttt{OrbitNaming.normalize} reindexes every tuple along the fixed \texttt{embedBelow} before naming it. A record-to-name function \texttt{CanonicalRecord → Option OrbitName} only sees the index set \texttt{range (embedBelow hι) ⊆ θ}, so it can compute the names of \texttt{ι}-tuples only for a naming that factors through this reindexing. \texttt{deltaAssign} is its value on a fixed soft copy of \texttt{H(δ)}. \textasteriskcentered{} \texttt{exists\_recurring\_assign}: at each size one \texttt{F} recurs cofinally in \texttt{κ⁺} among the indecomposable ordinals of Lemma 3.10 with a prescribed regular cofinality \texttt{τ}. \textasteriskcentered{} \texttt{exists\_common\_profile\_setup}: two sizes \texttt{a < μ} sharing a cofinally recurring \texttt{F}, with \texttt{θ < τ\_a} and \texttt{a < τ\_μ}, give a \texttt{CommonProfileSetup}. \textasteriskcentered{} \texttt{exists\_asymmetric\_common\_setup}: the \texttt{P⁺}-sequence pigeonhole, delivering the setup together with the common named arrow relation and an asymmetric arrow in it.

The profile at the single ordinal \texttt{κ + θ⁺} (\texttt{failProfileAt} in \texttt{Elimination.lean}) is not enough here: Proposition 3.9 needs an indecomposable \texttt{β} with \texttt{cf(β) > a} and a cofinal family of \texttt{δ}.

\textbf{Theorem} (\texttt{mk\_subBelow\_le}). Under the hypotheses displayed in its signature, \texttt{\#(↥S) ≤ θ}.

\textbf{Definition} (\texttt{normIndexEquiv}). The fixed bijection of an index type of size \texttt{≤ θ} with a subset of \texttt{θ}. This is the index equivalence of \texttt{canonicalOfTuple}.

\textbf{Definition} (\texttt{normTuple}). A tuple reindexed by the subset \texttt{range (embedBelow hι)} of \texttt{θ}.

\textbf{Theorem} (\texttt{sameAutOrbit\_reindex}). Reindexing both tuples along one bijection does not change orbit equality.

\textbf{Definition} (\texttt{OrbitNaming.normalize}). Name a tuple by the \texttt{N₀}-name of its reindexing along \texttt{embedBelow}. Tuples of every index type are thereby named through index sets \texttt{S ⊆ θ}, which is what a record-to-name function on canonical records can see.

\textbf{Theorem} (\texttt{OrbitNaming.name\_congr\_set}). Names of tuples indexed by equal subsets of \texttt{θ} agree when the tuples agree.

\textbf{Theorem} (\texttt{realizes\_orderIso}). An order isomorphism of index orders carries realizations to realizations.

\textbf{Definition} (\texttt{recordAssign}). The partial function \texttt{F} of Section 3.3 for the presentation \texttt{E(I)}: a canonical record realized in \texttt{E(I)} is sent to the \texttt{N₀}-name of a realizing tuple, indexed by the record's own index set.

\textbf{Theorem} (\texttt{mk\_of\_horderIso}). A soft copy of \texttt{H(δ)} has cardinality \texttt{|δ|}.

\textbf{Theorem} (\texttt{card\_obj\_of\_horderIso}). Under the hypotheses displayed in its signature, \texttt{Model.card (E.obj I) = κ}.

\textbf{Theorem} (\texttt{recordAssign\_of\_realizes}). In a presentation over a copy of \texttt{H(δ)} with \texttt{cf(δ) > θ} of a large categoricity size, \texttt{recordAssign} returns the name of every realizing tuple (they all lie in one orbit).

\textbf{Theorem} (\texttt{recordAssign\_eq\_none}). A record with no realization in \texttt{E(I)} is outside the domain of \texttt{recordAssign}.

\textbf{Theorem} (\texttt{recordAssign\_congr\_orderIso}). \texttt{recordAssign} does not depend on the chosen copy of \texttt{H(δ)}.

\textbf{Theorem} (\texttt{recordAssign\_canonicalOfTuple}). The canonical record of a tuple is assigned the normalized name of that tuple.

\textbf{Theorem} (\texttt{recordAssign\_of\_realizes\_reindex}). A canonical record realized by the canonical reindexing of \texttt{xs} is assigned the normalized name of \texttt{xs}.

\textbf{Structure} (\texttt{SoftCopy}). A linear order in the universe of \texttt{δ} isomorphic to \texttt{H(δ)}.

\textbf{Definition} (\texttt{softCopy}). The fixed soft copy of \texttt{H(δ)} for a limit ordinal \texttt{δ}.

\textbf{Definition} (\texttt{deltaAssign}). The record-to-name function \texttt{F\_\{κ,δ\}} of the fixed soft copy of \texttt{H(δ)}, \texttt{κ = |δ|}. For a non-limit \texttt{δ} it is the empty function.

\textbf{Theorem} (\texttt{deltaAssign\_eq}). \texttt{deltaAssign} is the record-to-name function of every copy of \texttt{H(δ)}.

\textbf{Definition} (\texttt{RecursCofinally}). \texttt{F} is the record-to-name function of cofinally many presentations of the model of size \texttt{κ}, over the indecomposable ordinals of size \texttt{κ} and cofinality \texttt{τ} from Lemma 3.10.

\textbf{Theorem} (\texttt{mk\_assign\_le}). There are at most \texttt{P = 2\textasciicircum{}B} record-to-name functions.

\textbf{Theorem} (\texttt{exists\_recurring\_assign}). One record-to-name function recurs cofinally in \texttt{κ⁺ the source P < κ⁺} bounded fibers would be below the regular cardinal \texttt{κ⁺}.

\textbf{Theorem} (\texttt{exists\_common\_profile\_setup}). Two categoricity sizes \texttt{a < μ} sharing one cofinally recurring record-to-name function, at cofinalities \texttt{τ\_a > θ} and \texttt{τ\_μ > a}, carry the common-profile data of Proposition 3.9 for the normalized naming.

\textbf{Definition} (\texttt{failingCof}). The regular cardinal \texttt{τ\_i ≤ κ\_i} exceeding \texttt{θ} and every earlier \texttt{κ\_j}.

\textbf{Theorem} (\texttt{failingCof\_isRegular}). Under the hypotheses displayed in its signature, \texttt{Cardinal.IsRegular (failingCof K θ hUnb i)}.

\textbf{Theorem} (\texttt{lt\_failingCof}). Under the hypotheses displayed in its signature, \texttt{θ < failingCof K θ hUnb i}.

\textbf{Theorem} (\texttt{failingCof\_le}). Under the hypotheses displayed in its signature, \texttt{failingCof K θ hUnb i ≤ failingSequence K θ hUnb i}.

\textbf{Theorem} (\texttt{failingSequence\_lt\_failingCof}). Under the hypotheses displayed in its signature, \texttt{failingSequence K θ hUnb i < failingCof K θ hUnb j}.

\textbf{Theorem} (\texttt{failing\_recurring}). The recurring record-to-name function at stage \texttt{i} of the failing sequence.

\textbf{Theorem} (\texttt{exists\_pair\_same\_profile}). Any \texttt{P⁺}-indexed family of coded profiles repeats a value.

\textbf{Theorem} (\texttt{exists\_asymmetric\_common\_setup}). From unboundedly many failing categoricity cardinals: two failing sizes \texttt{a < μ} with \texttt{a\textasciicircum{}θ ≤ μ}, a \texttt{CommonProfileSetup} for the normalized naming, a common asymmetric named arrow \texttt{p ⟶ r} whose source name occurs at size \texttt{a}, and one named arrow relation at both sizes  186–188).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/ReversalKill.lean}{AEC/Section3/ReversalKill.lean}}\par\smallskip

\subsection{\texorpdfstring{Preserving every short record in a small subpresentation}{Preserving every short record in a small subpresentation}}\label{sub:3.4}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 428--436 --- Lemma 3.7}
\textbf{Lemma 3.7} (Closure of ordinal supports).\enspace Let $\theta^+\leq a$ be infinite cardinals and let $\beta$ be
an ordinal of cofinality greater than $a$. Every subset
$S\subseteq\beta$ of size at most $a$ is contained in a set
$T_0\subseteq\beta$ of size at most $a$ with the following
property: for every $P\subseteq T_0$ of size at most $\theta$
and every finite tuple from $\beta$, there is a tuple from
$T_0$ having the same order/equality diagram over $P$.
Moreover $T_0$ is bounded in $\beta$ and has cofinality
greater than $\theta$ in its induced order.
\end{sourcequote}

\subsubsection{\texorpdfstring{The first \texttt{n} points of an infinite well-ordered set, in increasing order}{The first n points of an infinite well-ordered set, in increasing order}}\label{lean:AEC.Section3.SupportClosure}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 440--447 --- proof of Lemma 3.7}
\emph{Proof.}\enspace Construct increasing sets $S_i\subseteq\beta$ for $i<\theta^+$,
starting with $S$. At a successor stage consider all strict
slots over the entire well-ordered set $S_i$. There are at
most $|S_i|+1\leq a$ of them. In each finite slot add every
point; in each infinite slot add a countably infinite subset.
Together with $S_i$ this realizes every finite order/equality
pattern over $S_i$ which occurs in $\beta$. At limits take
unions. The cardinality stays at most $a$ throughout.
\end{sourcequote}

\textbf{Lemma} (\texttt{diff\_finset\_nonempty}). Under the hypotheses displayed in its signature, \texttt{(s \textbackslash{} (t : Set β.ToType)).Nonempty}.

\textbf{Definition} (\texttt{omegaPrefix}). The first \texttt{n} points of an infinite well-ordered set, in increasing order.

\textbf{Definition} (\texttt{omegaEnum}). A construction producing a term of \texttt{β.ToType}.

\textbf{Lemma} (\texttt{omegaPrefix\_succ}). Under the hypotheses displayed in its signature, \texttt{omegaPrefix s hs (n + 1) = insert (omegaEnum s hs n) (omegaPrefix s hs n)}.

\textbf{Lemma} (\texttt{omegaEnum\_mem}). Under the hypotheses displayed in its signature, \texttt{omegaEnum s hs n ∈ s}.

\textbf{Lemma} (\texttt{omegaEnum\_not\_mem\_prefix}). Under the hypotheses displayed in its signature, \texttt{omegaEnum s hs n ∉ omegaPrefix s hs n}.

\textbf{Lemma} (\texttt{omegaEnum\_step}). Under the hypotheses displayed in its signature, \texttt{omegaEnum s hs n < omegaEnum s hs (n + 1)}.

\textbf{Lemma} (\texttt{omegaEnum\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono (omegaEnum s hs)}.

\textbf{Definition} (\texttt{gapBelow}). A construction producing a term of \texttt{Set β.ToType}.

\textbf{Definition} (\texttt{gapAbove}). A construction producing a term of \texttt{Set β.ToType}.

\textbf{Definition} (\texttt{gapSet}). A construction producing a term of \texttt{Option (↥R) → Set β.ToType}.

\textbf{Definition} (\texttt{leastAbove}). The least element of \texttt{R} strictly above \texttt{x}, if one exists.

\textbf{Lemma} (\texttt{leastAbove\_min}). Under the hypotheses displayed in its signature, \texttt{r.1 ≤ y}.

\textbf{Definition} (\texttt{locate}). Locate \texttt{x} at its copy in \texttt{R}, or in the gap of the cut it determines.

\textbf{Lemma} (\texttt{leastAbove\_gap}). Under the hypotheses displayed in its signature, \texttt{x ∈ gapSet R (leastAbove R x)}.

\textbf{Lemma} (\texttt{locate\_gap}). Under the hypotheses displayed in its signature, \texttt{x ∈ gapSet R c}.

\textbf{Lemma} (\texttt{gap\_disjoint\_left}). Under the hypotheses displayed in its signature, \texttt{x ∉ R}.

\textbf{Lemma} (\texttt{gap\_rel}). Every point of one gap stands in the same relation to every point of \texttt{R}.

\textbf{Lemma} (\texttt{gap\_separated}). Under the hypotheses displayed in its signature, \texttt{∀ a ∈ gapSet R (leastAbove R x), ∀ b ∈ gapSet R (leastAbove R y), a < b}.

\textbf{Definition} (\texttt{addedSlot}). A finite slot is copied entirely; an infinite slot contributes its first countably many points.

\textbf{Definition} (\texttt{enrich}). A construction producing a term of \texttt{Set β.ToType}.

\textbf{Lemma} (\texttt{addedSlot\_card}). Under the hypotheses displayed in its signature, \texttt{\#(addedSlot R c) ≤ ℵ₀}.

\textbf{Lemma} (\texttt{option\_card\_le}). Under the hypotheses displayed in its signature, \texttt{\#(Option (↥R)) ≤ \#R + 1}.

\textbf{Lemma} (\texttt{enrich\_card}). Under the hypotheses displayed in its signature, \texttt{\#(enrich R) ≤ a}.

\textbf{Definition} (\texttt{stage}). Stages of the closure, indexed by the initial ordinal of \texttt{θ⁺}.

\textbf{Lemma} (\texttt{stage\_card}). Under the hypotheses displayed in its signature, \texttt{\#(stage θ S i) ≤ a}.

\textbf{Definition} (\texttt{gapRank}). The rank of a tuple entry among the earlier entries of the same gap.

\textbf{Definition} (\texttt{matched}). The image of one tuple entry: parameters stay, finite gaps stay, infinite gaps use \texttt{ω}.

\textbf{Lemma} (\texttt{matched\_mem}). Under the hypotheses displayed in its signature, \texttt{matched R q k ∈ enrich R}.

\textbf{Lemma} (\texttt{locate\_inr\_eq}). Under the hypotheses displayed in its signature, \texttt{x = r.1}.

\textbf{Lemma} (\texttt{locate\_inl\_eq}). Under the hypotheses displayed in its signature, \texttt{leastAbove R x = c ∧ x ∉ R}.

\textbf{Lemma} (\texttt{matched\_of\_inr}). Under the hypotheses displayed in its signature, \texttt{matched R q k = r.1}.

\textbf{Lemma} (\texttt{matched\_mem\_gap}). Under the hypotheses displayed in its signature, \texttt{matched R q k ∈ gapSet R c}.

\textbf{Lemma} (\texttt{matched\_eq\_of\_eq}). Under the hypotheses displayed in its signature, \texttt{matched R q k = matched R q m}.

\textbf{Lemma} (\texttt{matched\_lt}). A strictly earlier tuple entry is sent to a strictly earlier point.

\textbf{Lemma} (\texttt{matched\_eq\_iff}). Under the hypotheses displayed in its signature, \texttt{matched R q k = matched R q m ↔ q k = q m}.

\textbf{Lemma} (\texttt{matched\_lt\_iff}). Under the hypotheses displayed in its signature, \texttt{matched R q k < matched R q m ↔ q k < q m}.

\textbf{Lemma} (\texttt{matched\_param}). Matching preserves every comparison with a parameter from \texttt{R}.

\textbf{Lemma} (\texttt{matched\_diagram}). Under the hypotheses displayed in its signature, \texttt{SameOrderDiagram (Sum.elim p q) (Sum.elim p (matched R q))}.

\textbf{Lemma} (\texttt{toType\_lt\_of\_ordinal\_lt}). Compare an element of \texttt{o.ToType} with the point named by a larger ordinal.

\textbf{Lemma} (\texttt{ordinal\_lt\_toType}). Under the hypotheses displayed in its signature, \texttt{x < y}.

\textbf{Lemma} (\texttt{prior\_card}). The argument of one stage still has cardinality at most \texttt{a}.

\textbf{Lemma} (\texttt{closureSet\_card}). Under the hypotheses displayed in its signature, \texttt{\#(⋃ i : (Order.succ θ).ord.ToType, stage θ S i) ≤ a}.

\textbf{Lemma} (\texttt{gapAbove\_infinite}). The final gap of a small set is infinite, so the next stage has room above it.

\textbf{Lemma} (\texttt{exists\_enrich\_above}). Under the hypotheses displayed in its signature, \texttt{∃ z, z ∈ enrich R ∧ ∀ x ∈ R, x < z}.

\textbf{Theorem} (\texttt{support\_closure}). Lemma 3.7: a set of size at most \texttt{a} sits in a subset of the same size which matches every finite order pattern over at most \texttt{θ} parameters and is cofinal of character above \texttt{θ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/SupportClosure.lean}{AEC/Section3/SupportClosure.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 449--454 --- proof of Lemma 3.7}
Set $T_0=\bigcup_{i<\theta^+}S_i$. Every set
$P\subseteq T_0$ of size at most $\theta$ is contained in
some $S_i$, by regularity of $\theta^+$. For a given finite
tuple, keep any coordinates already in $S_i$ and match its
other coordinates in their respective slots using the next
stage.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 454--459 --- proof of Lemma 3.7}
This proves the asserted property over $P$.
Since $|T_0|\leq a<\cf(\beta)$, $T_0$ is bounded in
$\beta$. Each $S_i$ is bounded too, and its uppermost slot
is infinite. The next stage therefore contains points above
all of $S_i$. Every at-most-$\theta$ subset of $T_0$ is
bounded in this way, proving $\cf(T_0)>\theta$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Ordinal positions in the finite codes of realizing terms, transported from a soft copy of \texttt{H(β)} back to …}{Ordinal positions in the finite codes of realizing terms, transported from a soft copy of H(beta) back to ...}}\label{lean:AEC.Section3.Alignment}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 464--469 --- Lemma 3.8}
\textbf{Lemma 3.8} (Appending a long indecomposable segment).\enspace Under the hypotheses of Lemma~3.7,
suppose $\beta$ is additively indecomposable. Let $T_0$ be as
there, and let $\delta<\beta$ be additively indecomposable,
with $\otp(T_0)<\delta$ and $\cf(\delta)>\theta$.
Place a consecutive segment $J$ of order type $\delta$
strictly after $T_0$ in $\beta$, and set $T=T_0\cup J$.
\end{sourcequote}

\textbf{Definition} (\texttt{ordinalSupportOf}). Ordinal positions in the finite codes of realizing terms, transported from a soft copy of \texttt{H(β)} back to ordinal indices below \texttt{β}.

\textbf{Theorem} (\texttt{ordinalSupportOf\_card}). Under the hypotheses displayed in its signature, \texttt{\#(ordinalSupportOf E e S) ≤ a}.

\textbf{Theorem} (\texttt{typeLT\_lt\_succ\_ord}). Order type of a size-\texttt{≤ a} set of ordinals is strictly below \texttt{a⁺}.

\textbf{Theorem} (\texttt{exists\_otp\_embedding}). Embed a set of order type strictly below \texttt{δ} into an initial segment of \texttt{δ}.

\textbf{Definition} (\texttt{softPush}). Transport a Hausdorff-order embedding between soft copies of \texttt{H(δ)} and \texttt{H(β)}.

\textbf{Theorem} (\texttt{softPush\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (E.map (softPush eδ eβ φ))}.

\textbf{Theorem} (\texttt{exists\_profile\_delta}). Choose a profile ordinal \texttt{δ} strictly above the order type of \texttt{T₀}.

\textbf{Theorem} (\texttt{realizes\_canonical\_softPush}). The canonical record of \texttt{xs} on \texttt{J}, placed into \texttt{I} along \texttt{softPush}, still realizes the image tuple. Occupancy is transported by the hypothesis from Lemma 3.8.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/Alignment.lean}{AEC/Section3/Alignment.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 470--474 --- Lemma 3.8}
Then $\otp(T)=\delta$, and $T$ has the same finite-pattern
matching property over its at-most-$\theta$ subsets.
Consequently $H(T)\subseteq H(\beta)$ computes correctly
the occupancies of every strict slot over any sequence of
at most $\theta$ of its points.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 478--481 --- proof of Lemma 3.8}
\emph{Proof.}\enspace Choose $\alpha<\beta$ above $T_0$. Indecomposability of
$\beta$ gives $\alpha+\delta<\beta$, so
$J=[\alpha,\alpha+\delta)$ is available. Indecomposability
of $\delta$ gives $\otp(T_0)+\delta=\delta$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 483--489 --- proof of Lemma 3.8}
Fix a parameter subset $P\subseteq T$ of size at most
$\theta$ and a finite tuple in $\beta$. Match the
coordinates below $\alpha$ into $T_0$ over $P\cap T_0$
using Lemma~3.7. Keep
coordinates in $J$ fixed. The parameters in $J$, together
with these finitely many retained coordinates, are bounded
in $J$ because $\cf(\delta)>\theta$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 489--493 --- proof of Lemma 3.8}
Match all coordinates
at or beyond the end of $J$ by suitably many distinct
points of $J$ above that bound, retaining any repetitions.
The three portions stay in their correct mutual order,
and this gives the required finite tuple over $P$.
\end{sourcequote}

\subsubsection{\texorpdfstring{A strict slot is occupied when it is nonempty}{A strict slot is occupied when it is nonempty}}\label{lean:AEC.Section3.Occupancy}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 495--501 --- proof of Lemma 3.8}
Here $\Gamma_T=\Z^{(T)}$ is identified with its image in
$\Gamma_\beta$, and $H(T)=\Q^{(\Gamma_T)}$ with its image
in $H(\beta)$. A sequence of at most $\theta$ points of
$H(T)$ uses at most $\theta$ ordinal positions in its
finite codes. A witness in $H(\beta)$ to an occupied
strict slot uses only finitely many additional ordinal
positions.
\end{sourcequote}

\textbf{Definition} (\texttt{Occupied}). A strict slot is occupied when it is nonempty.

\textbf{Definition} (\texttt{SameSlotOccupancy}). Strict slots over a sequence are occupied in the same pattern.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/Occupancy.lean}{AEC/Section3/Occupancy.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 501--506 --- proof of Lemma 3.8}
Match those into $T$ over all the parameter
positions and retain the integer and rational
coefficients. Lemma~3.2 makes every
comparison with the sequence unchanged. The resulting
point of $H(T)$ witnesses that slot. The reverse
implication follows from inclusion.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 511--514 --- Proposition 3.9}
\textbf{Proposition 3.9} (Alignment of model orbits).\enspace Fix the record set and orbit naming at an infinite length
$\theta$. Let $a<\mu$ be categoricity cardinals with
$a\geq\max(\ell,\theta^+)$. Suppose the following data
have one common profile:
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 516--518 --- Proposition 3.9}
(1)\enspace a presentation $E(H(\beta))$ of $C_\mu$, where
$\beta$ is additively indecomposable, $|\beta|=\mu$,
and $\cf(\beta)>a$;
\end{sourcequote}

\subsubsection{\texorpdfstring{An ordinal is additively indecomposable when it is principal for addition}{An ordinal is additively indecomposable when it is principal for addition}}\label{lean:AEC.Section3.AdditivelyIndecomposable}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 519--522 --- Proposition 3.9}
(2)\enspace presentations $E(H(\delta))$ of $C_a$ for a
cofinal subset of $a^+$ of additively indecomposable
ordinals $\delta$ of size $a$ and cofinality greater
than $\theta$.
\end{sourcequote}

\textbf{Class} (\texttt{AdditivelyIndecomposable}). An ordinal is additively indecomposable when it is principal for addition.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/AdditivelyIndecomposable.lean}{AEC/Section3/AdditivelyIndecomposable.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 524--528 --- Proposition 3.9}
Then in any copy $N$ of $C_\mu$, every subset of size
at most $a$ is contained in $A\leq_\K N$ of size $a$
such that the orbit name of \emph{every} $\theta$-tuple
in $A$, computed as a tuple of $C_a$, is the same as
its name computed in $N$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 532--541 --- proof of Proposition 3.9}
\emph{Proof.}\enspace Identify $N$ with the presentation in the first item.
Represent the requested set by labeled elements and
collect the ordinal positions in the finite codes of
their indices. There are at most $a$ positions. Apply
Lemma~3.7 to obtain
$T_0$. Its order type is below $a^+$. Choose a
profile occurrence $\delta$ from the second item above
$\otp(T_0)$. Since $a^+\leq\cf(\beta)\leq\beta$ and
$\delta<a^+$, Lemma~3.8 applies
and gives $T$ of order type $\delta$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 543--548 --- proof of Proposition 3.9}
The subpresentation $A=E(H(T))$ is strong in $N$ and
has cardinality $a$. It contains the requested set.
For any $\theta$-tuple in $A$, use a labeled
presentation there. Its record is identical in
$E(H(T))$ and $E(H(\beta))$ by the last assertion of
Lemma~3.8.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 548--553 --- proof of Proposition 3.9}
The order isomorphism
$\delta\cong T$ identifies its record in the former
with the same record for $E(H(\delta))$. The two
record-to-name functions belong to the common profile
and hence agree. This proves alignment simultaneously
for all $\theta$-tuples of $A$.
\end{sourcequote}

\subsection{\texorpdfstring{The elimination argument}{The elimination argument}}\label{sub:3.5}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 558--561}
Alignment compares every short tuple in a small submodel with its image
in a larger model.  We now use repeated profiles at two categoricity sizes
to rule out an orbit arrow with no reverse.  The larger size will absorb
the cost of processing all tuples of the small model.
\end{sourcequote}

\subsubsection{\texorpdfstring{Proof of Lemma 3.10: the additively indecomposable ordinals \texttt{δ < κ⁺} with \texttt{|δ| = κ} and \texttt{cf(δ) = τ} are …}{Proof of Lemma 3.10: the additively indecomposable ordinals delta < kappa+ with |delta| = kappa and cf(delta) = tau are ...}}\label{lean:AEC.Section3.Lemma310}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 565--568 --- Lemma 3.10}
\textbf{Lemma 3.10}.\enspace If $\kappa$ is an infinite cardinal and $\tau\leq\kappa$
is infinite regular, the additively indecomposable
ordinals $\delta<\kappa^+$ with $|\delta|=\kappa$ and
$\cf(\delta)=\tau$ are cofinal in $\kappa^+$.
\end{sourcequote}

\textbf{Theorem} (\texttt{indecomposable\_cofinal}). Proof of Lemma 3.10: the additively indecomposable ordinals \texttt{δ < κ⁺} with \texttt{|δ| = κ} and \texttt{cf(δ) = τ} are cofinal in \texttt{κ⁺}, for infinite \texttt{κ} and infinite regular \texttt{τ ≤ κ}. The witness is \texttt{ω \textasciicircum{} (α + κ + τ)}. Kept in its own file so that the elimination argument can use it before \texttt{Results.lean}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/Lemma310.lean}{AEC/Section3/Lemma310.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 572--579 --- proof of Lemma 3.10}
\emph{Proof.}\enspace Given $\eta<\kappa^+$, choose a limit ordinal
$\rho>\eta$ with $\kappa\leq\rho<\kappa^+$ and
$\cf(\rho)=\tau$, for example by appending an ordinal
segment of type $\tau$ beyond $\eta+\kappa$.
Set $\delta=\omega^\rho$. It is additively
indecomposable. A cofinal sequence of exponents gives
a cofinal sequence in $\omega^\rho$ by continuity of
exponentiation.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 579--586 --- proof of Lemma 3.10}
Fewer than $\cf(\rho)$ ordinals below
$\omega^\rho$ have all their Cantor-normal-form
exponents bounded below $\rho$, and are therefore
bounded in $\omega^\rho$. This proves
$\cf(\delta)=\cf(\rho)=\tau$.
Every ordinal below $\omega^\rho$
has a finite Cantor normal form with exponents below
$\rho$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 586--589 --- proof of Lemma 3.10}
Thus $|\delta|\leq\max(\aleph_0,|\rho|)=\kappa$.
Since $\delta\geq\rho\geq\kappa$ and $\rho>\eta$,
we have $|\delta|=\kappa$, $\delta<\kappa^+$, and
$\delta>\eta$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 594--607 --- Theorem 3.11}
\textbf{Theorem 3.11} (Eventual reversal at categoricity cardinals).\enspace For each infinite cardinal $\theta$ there is a cardinal
$b_\K(\theta)$ such that, whenever
$\kappa\geq b_\K(\theta)$ is a categoricity cardinal,
$M\in\K$ has size $\kappa$, $f:M\longrightarrow M$
is strong, and $\bar a$ is a tuple of length at most
$\theta$ in $M$, there is a strong
$g:M\longrightarrow M$ with
\[
g(f(a_i))=a_i
\quad\text{for every coordinate }i.
\]
The bound concerns all sufficiently large categoricity
cardinals, of arbitrary cofinality. No equality of the
form $\kappa^\theta=\kappa$ is assumed.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 611--619 --- proof of Theorem 3.11}
\emph{Proof.}\enspace It suffices to treat length exactly $\theta$; pad a
nonempty shorter tuple by repetitions, and use any
strong self-map for the empty tuple. In a categoricity
model, the asserted reversal is equivalent to symmetry
of the arrow relation on its $\theta$-tuple orbits.
Indeed a reverse orbit arrow can be precomposed and
postcomposed with automorphisms to match the particular
image tuple and original tuple. The converse follows
by applying reversal to a map witnessing an arrow.
\end{sourcequote}

\subsubsection{\texorpdfstring{At a categoricity cardinal, reversal is equivalent to symmetry of \texttt{OrbitArrow} on tuples of length at most \texttt{θ}}{At a categoricity cardinal, reversal is equivalent to symmetry of OrbitArrow on tuples of length at most theta}}\label{lean:AEC.Section3.Elimination}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 621--637 --- proof of Theorem 3.11}
Suppose that symmetry fails at unboundedly many
categoricity cardinals. Let $P$ be an infinite cardinal
bounding the profile palette; for example take $P=2^B$.
Choose a strictly increasing list of failing
categoricity cardinals $(\kappa_i)_{i<P^+}$. At each
step choose it large enough that there is an infinite
regular $\tau_i\leq\kappa_i$ exceeding $\ell$, $\theta$,
and every preceding $\kappa_j$, and that
\[
\kappa_i>P,\qquad
\kappa_i>\kappa_j^\theta\quad(j<i).
\]
Such choices are possible by unbounded failure: first
bound the set of preceding cardinals and their powers,
then choose a regular successor cardinal above the
first bounds and a failing cardinal beyond all of
them. This is a set-sized recursion.
\end{sourcequote}

\textbf{Theorem} (\texttt{reversalProperty\_iff\_orbitArrow\_symmetric}). At a categoricity cardinal, reversal is equivalent to symmetry of \texttt{OrbitArrow} on tuples of length at most \texttt{θ}.

\textbf{Theorem} (\texttt{exists\_asymmetric\_orbitArrow}). Failure of reversal yields an asymmetric orbit arrow.

\textbf{Definition} (\texttt{profilePaletteBound}). Profile palette bound \texttt{P = 2\textasciicircum{}\{B(ℓ,θ)\}} from the Theorem 3.11 proof.

\textbf{Theorem} (\texttt{profilePaletteBound\_aleph0\_le}). Under the hypotheses displayed in its signature, \texttt{aleph0 ≤ profilePaletteBound K θ}.

\textbf{Theorem} (\texttt{arbitrarilyLarge\_of\_unbounded\_fails}). From unboundedly many failing categoricity cardinals, models are arbitrarily large.

\textbf{Theorem} (\texttt{exists\_fail\_above}). Above any bound there is a failing categoricity cardinal large enough for the next stage.

\textbf{Definition} (\texttt{failingPriorBound}). Bound on earlier values of a failing sequence: successors and \texttt{θ}-powers  182).

\textbf{Definition} (\texttt{failingSequence}). Recursively choose a strictly increasing \texttt{P⁺}-sequence of failing categoricity cardinals.

\textbf{Theorem} (\texttt{failingSequence\_eq}). Under the hypotheses displayed in its signature, \texttt{failingSequence K θ hUnb i = Classical.choose (exists\_fail\_above K θ hUnb (failingPriorBound θ fun j : \{j : Below (Order.succ (profilePaletteBound K θ)) // j < i\} => …}.

\textbf{Theorem} (\texttt{failingSequence\_spec}). Under the hypotheses displayed in its signature, \texttt{FailsReversal K θ (failingSequence K θ hUnb i) ∧ max (ls K) (Order.succ θ) ≤ failingSequence K θ hUnb i ∧ profilePaletteBound K θ < failingSequence K θ hUnb i}.

\textbf{Theorem} (\texttt{failingSequence\_strict}). Under the hypotheses displayed in its signature, \texttt{failingSequence K θ hUnb i < failingSequence K θ hUnb j}.

\textbf{Theorem} (\texttt{failingSequence\_power\_le}). Later sequence values dominate \texttt{θ}-powers of earlier ones  182).

\textbf{Definition} (\texttt{NamedArrow}). Named orbit arrow at exact length \texttt{θ} (index \texttt{Below θ}), for profile comparison.

\textbf{Definition} (\texttt{AlignmentProperty}). Alignment package matching the conclusion of Proposition 3.9.

\textbf{Definition} (\texttt{recordNameEmb}). Fixed injection of canonical records into the name set \texttt{B(ℓ, θ)}.

\textbf{Structure} (\texttt{CatSoftIndex}). Soft presentation of the unique model of a large categoricity cardinal.

\textbf{Definition} (\texttt{catSoftIndex}). A construction producing a term of \texttt{CatSoftIndex K E θ κ}.

\textbf{Definition} (\texttt{catOrbitNameAt}). Name a tuple by the canonical record of its soft-copy orbit representative.

\textbf{Definition} (\texttt{catOrbitName}). Convenience wrapper at \texttt{Model.card M}.

\textbf{Definition} (\texttt{defaultOrbitName}). Default name away from the large-categoricity regime.

\textbf{Definition} (\texttt{namingDecision}). A construction producing a term of \texttt{OrbitName K θ}.

\textbf{Theorem} (\texttt{catOrbitNameAt\_iso}). Under the hypotheses displayed in its signature, \texttt{catOrbitNameAt K E θ hθ κ hle hcat hM₁ hc1 xs hι = catOrbitNameAt K E θ hθ κ hle hcat hM₂ hc2 (fun i => φ (xs i)) hι}.

\textbf{Theorem} (\texttt{catOrbitNameAt\_card\_eq}). Under the hypotheses displayed in its signature, \texttt{catOrbitNameAt K E θ hθ κ₁ hle₁ hcat₁ hM hc₁ xs hι = catOrbitNameAt K E θ hθ κ₂ hle₂ hcat₂ hM hc₂ xs hι}.

\textbf{Definition} (\texttt{elimOrbitNaming}). A construction producing a term of \texttt{OrbitNaming K θ}.

\textbf{Theorem} (\texttt{orbitArrow\_comp}). Under the hypotheses displayed in its signature, \texttt{OrbitArrow K M xs ys → OrbitArrow K M ys zs → OrbitArrow K M xs zs}.

\textbf{Theorem} (\texttt{orbitArrow\_iso}). Under the hypotheses displayed in its signature, \texttt{OrbitArrow K M xs ys → OrbitArrow K N (fun i => φ (xs i)) (fun i => φ (ys i))}.

\textbf{Theorem} (\texttt{orbitArrow\_of\_sameAutOrbit}). Under the hypotheses displayed in its signature, \texttt{OrbitArrow K M xs' ys'}.

\textbf{Definition} (\texttt{exactPad}). Surjective padding \texttt{Below θ ⊕ ι → ι} so \texttt{\# = θ} and coordinates of \texttt{ι} appear.

\textbf{Theorem} (\texttt{exactPad\_surjective}). Under the hypotheses displayed in its signature, \texttt{Function.Surjective (exactPad (ι := ι) θ hne)}.

\textbf{Theorem} (\texttt{exactPad\_card}). Under the hypotheses displayed in its signature, \texttt{\#(Below θ ⊕ ι) = θ}.

\textbf{Theorem} (\texttt{exists\_asymmetric\_namedArrow}). Failure at a large categoricity size yields an asymmetric \texttt{NamedArrow} at length \texttt{θ}.

\textbf{Structure} (\texttt{FailProfile}). A coded profile: named-arrow relation and record assign, as concrete functions.

\textbf{Theorem} (\texttt{orbitRecordBound\_aleph0}). Under the hypotheses displayed in its signature, \texttt{aleph0 ≤ orbitRecordBound (ls K) θ}.

\textbf{Theorem} (\texttt{mk\_failProfile\_le}). \texttt{\#FailProfile ≤ P = 2\textasciicircum{}B}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/Elimination.lean}{AEC/Section3/Elimination.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 639--645 --- proof of Theorem 3.11}
At size $\kappa_i$, fix its orbit naming. By
Lemma~3.10, the
ordinals of size $\kappa_i$ and cofinality $\tau_i$
used there are cofinal in $\kappa_i^+$. One profile
occurs cofinally often among them: otherwise the
supremum of at most $P<\kappa_i^+$ bounded fibers
would be below the regular cardinal $\kappa_i^+$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 646--654 --- proof of Theorem 3.11}
Since there are $P^+$ sizes and at most $P$ profiles,
choose two sizes $a<\mu$ with the same cofinally
recurring profile. They satisfy
\[
\theta^+\leq a,\qquad a^\theta\leq\mu,
\qquad \tau_\mu>a.
\]
Their common named arrow relation has $p\longrightarrow r$
but no $r\longrightarrow p$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 654--657 --- proof of Theorem 3.11}
Both names occur in
both sizes. Proposition~3.9 applies
inside every $\mu$-sized model, using any of its
cofinal profile occurrences.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 659--665 --- proof of Theorem 3.11}
We construct $\theta^+$ rounds of an increasing strong
chain of $\mu$-sized models. At the start of round
$i<\theta^+$, choose an aligned $a$-sized submodel
$A_i$ containing all previous $A_j$. This is possible
because their union has cardinality at most $a$.
They are all strong in the current large model, and
coherence will make $A_j\leq_\K A_i$ for $j<i$.
\end{sourcequote}

\subsubsection{\texorpdfstring{The orbit arrow \texttt{p → r} of Section 3.3: some strong self-map of \texttt{M} carries the tuple \texttt{xs} onto the tuple \texttt{ys}}{The orbit arrow p r of Section 3.3: some strong self-map of M carries the tuple xs onto the tuple ys}}\label{lean:AEC.Section3.OrbitArrow}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 667--672 --- proof of Theorem 3.11}
Enumerate all $\theta$-tuples of $A_i$, using
$a^\theta$ steps. At the step for a tuple $\bar u$,
if its current large-model orbit cannot reach $p$,
leave it as it is. If it can reach $p$, compose such
an arrow with $p\longrightarrow r$ and realize the
composite by a strong self-map of the current model.
\end{sourcequote}

\textbf{Definition} (\texttt{OrbitArrow}). The orbit arrow \texttt{p → r} of Section 3.3: some strong self-map of \texttt{M} carries the tuple \texttt{xs} onto the tuple \texttt{ys}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/OrbitArrow.lean}{AEC/Section3/OrbitArrow.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The \texttt{θ⁺ · a\textasciicircum{}θ} renaming kill §3.5, lines 188–198)}{The theta+ a\textasciicircum{}theta renaming kill 3.5, lines 188198)}}\label{lean:AEC.Section3.RenamingKill}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section3.OrbitArrow} (sections/03-reversal.tex, lines 667--672).}\par\smallskip

inside every \texttt{μ}-sized model, and a named arrow \texttt{p ⟶ r} at size \texttt{μ} with no reverse arrow, this file builds a model of size \texttt{a} in which no \texttt{θ}-tuple has the orbit name \texttt{p}.

Here strong maps are embeddings, so no renaming is needed, and categoricity lets every stage be the \emph{same} model: a chain is a coherent family of strong self-maps \texttt{e α β : M → M} (\texttt{β < α}), continued through limits by taking the strong union of the earlier stages and identifying it with \texttt{M} again.

\texttt{selfChainRec}: the generic transfinite construction of such a family. \textasteriskcentered{} \texttt{exists\_dead\_selfMap}: the \texttt{a\textasciicircum{}θ} steps of one round. One strong self-map of the \texttt{μ}-sized model sends every tuple of a family of size \texttt{≤ μ} to a tuple whose name cannot reach \texttt{p}. \textasteriskcentered{} \texttt{exists\_small\_dead\_selfMap}: one round seen from the small model, through alignment. \textasteriskcentered{} \texttt{exists\_killed\_copy}: the \texttt{θ⁺} rounds and their union.

A name \texttt{q} "cannot reach \texttt{p}" when \texttt{¬ NamedArrow K θ μ N q p}.

\textbf{Theorem} (\texttt{mk\_below\_le}). Under the hypotheses displayed in its signature, \texttt{\#(Below θ) ≤ θ}.

\textbf{Theorem} (\texttt{namedArrow\_of\_strong}). A strong embedding between two models of one categoricity size gives a named arrow from the name of a tuple to the name of its image.

\textbf{Theorem} (\texttt{namedArrow\_trans}). The named arrow relation is transitive at a large categoricity size.

\textbf{Theorem} (\texttt{exists\_strong\_of\_namedArrow}). A named arrow out of the name of a given tuple is realized by a strong self-map applied to that tuple.

\textbf{Theorem} (\texttt{exists\_dead\_map}). One step of the kill  190): every tuple of the large model is sent by a strong self-map to a tuple whose name cannot reach \texttt{p}. If its name reaches \texttt{p}, compose with \texttt{p ⟶ r}; the name \texttt{r} cannot reach \texttt{p}.

\textbf{Theorem} (\texttt{exists\_factor\_embedding}). An embedding whose range lies in the range of a second embedding factors through it.

\textbf{Definition} (\texttt{selfChain}). The ordinal chain of length \texttt{δ} with constant object \texttt{M} and transition maps \texttt{e j i : M → M} for \texttt{i < j}.

\textbf{Definition} (\texttt{SelfChainGood}). The family \texttt{e β γ : M → M} (\texttt{γ < β < δ}) is a coherent chain of strong self-maps.

\textbf{Theorem} (\texttt{exists\_selfChain\_union}). The strong union of a chain of at most \texttt{κ} self-maps of a model of size \texttt{κ} has size \texttt{κ the source μ}).

\textbf{Theorem} (\texttt{exists\_selfChain\_base}). Continue a coherent chain of strong self-maps of the categoricity model through its strong union: the union is again a copy of \texttt{M}, and the stage maps into it are coherent 192: strong unions at limit steps).

\textbf{Definition} (\texttt{selfChainStep}). One stage of the recursion: the earlier stages \texttt{e} are continued through their union by maps \texttt{b β}, followed by the step map \texttt{k α (b 0)}, which may depend on the stage and on the map from the base stage.

\textbf{Theorem} (\texttt{selfChainStep\_pos}). Under the hypotheses displayed in its signature, \texttt{selfChainStep K M k α e β = (k α (Classical.choose h 0)).comp (Classical.choose h β)}.

\textbf{Definition} (\texttt{selfChainRec}). The transfinite chain of strong self-maps of \texttt{M} driven by the step maps \texttt{k}: \texttt{selfChainRec K M k α β : M → M} is the transition map from stage \texttt{β} to stage \texttt{α > β}.

\textbf{Theorem} (\texttt{selfChainRec\_eq}). Under the hypotheses displayed in its signature, \texttt{selfChainRec K M k α = selfChainStep K M k α (fun β => if β < α then selfChainRec K M k β else fun \_ => Language.Embedding.refl \_ \_)}.

\textbf{Theorem} (\texttt{selfChainRec\_spec}). The chain \texttt{selfChainRec} is strong and coherent at every stage of cardinality at most \texttt{κ}, and each transition map into a nonzero stage \texttt{α} is the step map \texttt{k α (b 0)} after the map \texttt{b β} from stage \texttt{β} into the union of the earlier stages.

\textbf{Theorem} (\texttt{exists\_dead\_selfMap}). In the model of size \texttt{μ}, one strong self-map sends every tuple of a family of at most \texttt{μ} tuples to a tuple whose name cannot reach \texttt{p}.

The tuples are processed one per stage along a chain of strong self-maps. A processed tuple keeps a name that cannot reach \texttt{p} at all later stages, because every transition is an arrow of the relation at size \texttt{μ}.

\textbf{Theorem} (\texttt{exists\_small\_dead\_selfMap}). A model of size \texttt{a} has a strong self-map sending every \texttt{θ}-tuple to a tuple whose name cannot reach \texttt{p} in the arrow relation at size \texttt{μ}.

Place the small model strongly in the model of size \texttt{μ}, kill all its \texttt{a\textasciicircum{}θ ≤ μ} tuples there by one strong self-map of the large model, and take an aligned small submodel around the image. Coherence makes the small model strong in the aligned one, and alignment transfers the large names to it.

\textbf{Theorem} (\texttt{exists\_killed\_copy}). \textbf{The renaming kill.} Under alignment at sizes \texttt{a < μ} with \texttt{a\textasciicircum{}θ ≤ μ}, a named arrow \texttt{p ⟶ r} at size \texttt{μ} with no reverse arrow, and transfer of arrows into \texttt{p} from size \texttt{a} to size \texttt{μ} (the common profile), some model of size \texttt{a} has no \texttt{θ}-tuple named \texttt{p}.

The model is the union of a \texttt{θ⁺}-chain of strong self-maps of the model of size \texttt{a}, each transition killing every tuple of the earlier stage. A \texttt{θ}-tuple of the union lies in one stage since \texttt{cf(θ⁺) > θ}; one stage later its name cannot reach \texttt{p}, and the inclusion of that stage in the union is an arrow of the relation at size \texttt{a}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/RenamingKill.lean}{AEC/Section3/RenamingKill.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 673--678 --- proof of Theorem 3.11}
Regard this map as an inclusion into an isomorphic
extension: rename its codomain so that the image of
each old element becomes that old element. With the
transported identification of the codomain, the
tuple now has name $r$. At every later large stage
its orbit remains unable to reach $p$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 678--681 --- proof of Theorem 3.11}
Otherwise
transitivity from $r$ would give $r\longrightarrow p$.
An orbit already unable to reach $p$ has the same
persistence property.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 683--690 --- proof of Theorem 3.11}
Take strong unions at every limit step, including
between rounds. The entire construction has at most
$\theta^+\cdot a^\theta\leq\mu$ many stages in
cardinality. Every large union therefore has size
$\mu$ and is a copy of $C_\mu$ by categoricity.
Every transition between such copies gives an arrow
of the common relation, so the persistence assertion
also holds at limit stages.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 692--700 --- proof of Theorem 3.11}
The aligned submodels form a strong increasing chain:
for $j<i$, their underlying sets are included and
both are strong in the large model at the start of
round $i$, so coherence applies. Its union
\[
A=\bigcup_{i<\theta^+}A_i
\]
belongs to $\K$, has cardinality $a$, and is a copy
of $C_a$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 700--705 --- proof of Theorem 3.11}
Any $\theta$-tuple of $A$ is contained
in some $A_i$, since $\cf(\theta^+)>\theta$. After
round $i$ it cannot reach $p$ in a large model.
At the next aligned small model its small orbit
has the same name, and therefore cannot reach $p$
in the common relation.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 705--710 --- proof of Theorem 3.11}
The inclusion of that small
model into $A$ gives an arrow from this earlier
small orbit to its orbit in $A$. If the latter
could reach $p$, transitivity would contradict the
former exclusion. Thus no tuple in $A$ can have
an orbit reaching $p$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Reversal at a categoricity cardinal \texttt{κ} for tuples of length at most \texttt{θ}: every strong self-map is inverted …}{Reversal at a categoricity cardinal kappa for tuples of length at most theta: every strong self-map is inverted ...}}\label{lean:AEC.Section3.Reversal}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/03-reversal.tex}, lines 712--717 --- proof of Theorem 3.11}
But $A\cong C_a$, so the orbit named $p$ occurs in
$A$; it reaches itself by the identity map. This
contradiction proves that the failing categoricity
cardinals are bounded. A cardinal above their bound
is $b_\K(\theta)$, and the first paragraph gives
the claimed reversals, including all shorter lengths.
\end{sourcequote}

\textbf{Definition} (\texttt{Reverses}). Reversal at a categoricity cardinal \texttt{κ} for tuples of length at most \texttt{θ}: every strong self-map is inverted on every such tuple. \texttt{b\_K(θ)} in Theorem 3.11 is a cardinal past which this holds at every categoricity cardinal.

\textbf{Definition} (\texttt{IsReversalThreshold}). \texttt{b} is a reversal threshold for length \texttt{θ} when every categoricity cardinal \texttt{≥ b} reverses.

\textbf{Definition} (\texttt{ReversalProperty}). The reversal property at \texttt{κ} (without packaging categoricity).

\textbf{Definition} (\texttt{FailsReversal}). Failing categoricity cardinals for length \texttt{θ}: categorical, but reversal fails.

\textbf{Theorem} (\texttt{reverses\_iff}). Under the hypotheses displayed in its signature, \texttt{Reverses K theta κ ↔ Categorical K κ ∧ ReversalProperty K theta κ}.

\textbf{Theorem} (\texttt{isReversalThreshold\_of\_fails\_bounded}). If failing categoricity cardinals are bounded by \texttt{B}, then \texttt{succ B} is a reversal threshold.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section3/Reversal.lean}{AEC/Section3/Reversal.lean}}\par\smallskip

\clearpage
\setcounter{section}{3}
\section{\texorpdfstring{Stable diagrams and amalgamation at closed levels}{Stable diagrams and amalgamation at closed levels}}\label{sec:4}

\begin{figure}[H]
\centering
\includegraphics[width=426pt,height=0.80\textheight,keepaspectratio]{blueprint-s04-stable-diagrams-and-amalgamation-at-closed-levels.png}
\caption{Blueprint of Section 4: its subsections, with an arrow from A to B when a Lean module placed in A imports one placed in B}
\end{figure}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 4--10}
Throughout this section, \(\K\) is the AEC fixed after
Proposition~2.3: it is categorical in unboundedly
many cardinals, and \(\ell=\LS(\K)\). We use the order presentation \(E\)
of Theorem~2.6. A tuple may have any set as its
index set. Comparisons between tuples always specify the identification
of their index sets. Reindexing by an ordinal, padding, and repetitions
do not change any of the arguments below.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 12--15}
The goal is to turn bounded-tuple reversal into amalgamation at selected
levels.  We first stabilize tuple comparisons across categoricity sizes,
then use the order presentation to test and realize those comparisons
over an entire base.  Amalgamation will be a conclusion of this process.
\end{sourcequote}

\subsection{\texorpdfstring{Stabilization of strong-map classes}{Stabilization of strong-map classes}}\label{sub:4.1}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 19--28}
Fix an infinite cardinal \(\sigma\). At a categoricity cardinal
\(\kappa>\ell+\sigma\) where Theorem~3.11 holds for
\(\sigma\)-tuples, put
\[
 (M,a)\equiv^\sigma_\kappa(N,b)
 \quad\Longleftrightarrow\quad
 \text{some strong map }f:M\longrightarrow N\text{ satisfies }f(a)=b.
\]
Here \(\|M\|=\|N\|=\kappa\), and the lengths of the displayed
tuples are at most \(\sigma\).
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 29--33}
This is an equivalence relation. Reflexivity is immediate. Categoricity
allows one to regard all the maps as maps between copies of one model;
reversal then gives symmetry, and composition gives transitivity.
Using structures with universe \(\kappa\), or one fixed representative
and its tuples, its classes form a set.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 33--36}
Their number, for all the tuple
lengths under consideration, is bounded by the fixed cardinal supplied
by Lemma~3.6. Denote an infinite such bound by
\(B_\sigma\). It depends on \(\ell,\sigma\), not on \(\kappa\).
\end{sourcequote}

\subsubsection{\texorpdfstring{The numbered results of Section 4}{The numbered results of Section 4}}\label{lean:AEC.Section4.Results}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 40--43 --- Lemma 4.1}
\textbf{Lemma 4.1} (Canonical classes above one categoricity size).\enspace For \(\|N\|\ge\kappa\), a tuple \(a\) in \(N\) has a well-defined
\(\equiv^\sigma_\kappa\)-class: compute it in any strong
\(\kappa\)-submodel containing \(a\). Strong embeddings between models
of size at least \(\kappa\) preserve this class.
\end{sourcequote}

\textbf{Definition} (\texttt{DiagramsDifferOnSubset}). The natural diagrams of two placements \texttt{t}, \texttt{s} of a \texttt{σ}-tuple over \texttt{I} already differ on the induced suborder \texttt{X}: every position used by \texttt{t} and \texttt{s} lies in \texttt{X}, and the restrictions of the two placements to \texttt{X} have different natural diagrams.

\textbf{Theorem} (\texttt{strongFactorEmbedding}). Factor a strong embedding through a strong ambient map whose range covers it; coherence supplies strength of the factor.

\textbf{Theorem} (\texttt{lemma\_4\_1}). At a categoricity cardinal \texttt{κ ≥ LS(K)} where reversal holds for \texttt{κ}-tuples, a tuple in a model of size at least \texttt{κ} has a well-defined \texttt{≡σκ}-class: any two strong \texttt{κ}-submodels containing it are related by a strong map sending the tuple to itself, and a strong embedding of models of size at least \texttt{κ} preserves that class.

\textbf{Theorem} (\texttt{sameDiagramAt\_to\_strong}). From a \texttt{SameDiagramAt} witness at equal ambient categoricity size, recover a strong map of the ambient models, using Lemma 4.1 to identify each model with its \texttt{κ}-hull.

\textbf{Theorem} (\texttt{sameDiagramAt\_trans}). Transitivity of \texttt{SameDiagramAt} via Lemma 4.1 on the middle ambient.

\textbf{Theorem} (\texttt{reversal\_at\_stableThreshold}). Reversal at length \texttt{σ} for every categoricity cardinal \texttt{≥ stableThreshold K σ}.

\textbf{Theorem} (\texttt{readyAt}). Ready package at categoricity cardinals past \texttt{stableBound}.

\textbf{Theorem} (\texttt{numStrongClasses\_mono}). Nondecreasing of \texttt{numStrongClasses} along \texttt{κ ≤ γ} (surjective class projection).

\textbf{Definition} (\texttt{codeOfNum}). A construction producing a term of \texttt{Below (Order.succ B)}.

\textbf{Theorem} (\texttt{codeOfNum\_lt}). Under the hypotheses displayed in its signature, \texttt{codeOfNum hn < codeOfNum hm}.

\textbf{Definition} (\texttt{NumClassesUnstable}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{numStabStage}). A construction producing a term of \texttt{Cardinal.\{u\} × Cardinal.\{u\} × Cardinal.\{u\}}.

\textbf{Theorem} (\texttt{numStabStage\_num\_le\_B}). Under the hypotheses displayed in its signature, \texttt{(numStabStage K E σ hσ h i).2.2 ≤ orbitRecordBound (ls K) σ}.

\textbf{Theorem} (\texttt{numStabStage\_props}). Unpack stage: κ₀ ≤ γ, both cat/ready, and N κ₀ < N γ (= cached num).

\textbf{Theorem} (\texttt{numStabStage\_num\_strict\_mono}). Under the hypotheses displayed in its signature, \texttt{(numStabStage K E σ hσ h i).2.2 < (numStabStage K E σ hσ h j).2.2}.

\textbf{Theorem} (\texttt{exists\_num\_stabilization}). Under the hypotheses displayed in its signature, \texttt{∃ (κ₀ : Cardinal.\{u\}) (hβ : stableBound K σ ≤ κ₀) (hcat₀ : Categorical K κ₀), ∀ (γ : Cardinal.\{u\}) (hκ₀γ : κ₀ ≤ γ) (hcatγ : Categorical K γ) (hle₀ : max (ls K) …}.

\textbf{Definition} (\texttt{ProjectionUnstable}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{exists\_proj\_fail\_below}). Unpack a projection failure into \texttt{Below σ}-tuples in ambient models of size \texttt{≥ γ}.

\textbf{Theorem} (\texttt{exists\_lift\_pair\_to\_card}). Lift a pair of \texttt{Below σ}-tuples from size-\texttt{≥γ} models into one categoricity model of size \texttt{ρ ≥ γ}.

\textbf{Definition} (\texttt{projStabStage}). A construction producing a term of \texttt{Cardinal.\{u\} × Cardinal.\{u\}}.

\textbf{Theorem} (\texttt{projStabStage\_props}). Under the hypotheses displayed in its signature, \texttt{let κ}.

\textbf{Theorem} (\texttt{projStabStage\_γ\_le\_next}). Under the hypotheses displayed in its signature, \texttt{(projStabStage K E σ hσ h i).2 ≤ (projStabStage K E σ hσ h j).1}.

\textbf{Theorem} (\texttt{exists\_proj\_fail\_in\_model}). A projection-failure witness at stage \texttt{i}, realized inside a fixed \texttt{ρ}-model, retaining κ-agreement and γ-disagreement.

\textbf{Theorem} (\texttt{exists\_proj\_stabilization}). Under the hypotheses displayed in its signature, \texttt{∃ (κ₀ : Cardinal.\{u\}) (\_hβ : stableBound K σ ≤ κ₀) (\_hcat₀ : Categorical K κ₀), ∀ (κ γ : Cardinal.\{u\}), κ₀ ≤ κ → κ ≤ γ → Categorical K κ → Categorical K γ → …}.

\textbf{Definition} (\texttt{belowOrdCard}). Cardinal of the ordinal coded by \texttt{i : Below κ}.

\textbf{Theorem} (\texttt{belowOrdCard\_codeOfNum}). Under the hypotheses displayed in its signature, \texttt{belowOrdCard (codeOfNum hn) = n}.

\textbf{Definition} (\texttt{lengthStabAt}). Combined proj/num stabilization bound at length \texttt{ν} (applied at \texttt{ν ⊔ ℵ₀}).

\textbf{Definition} (\texttt{lengthStabSup}). Sup of stabilization points for all lengths coded below \texttt{succ(σ ⊔ ℵ₀)}.

\textbf{Definition} (\texttt{diagramRawBound}). Raw monotone bound: language/LS/reversal plus all length-stabilization points \texttt{≤ σ ⊔ ℵ₀}.

\textbf{Theorem} (\texttt{diagramRawBound\_mono}). Under the hypotheses displayed in its signature, \texttt{diagramRawBound K E σ ≤ diagramRawBound K E τ}.

\textbf{Definition} (\texttt{diagramThreshold}). Definable \texttt{t(σ)} of Proposition 4.2.

\textbf{Theorem} (\texttt{diagramThreshold\_mono}). Under the hypotheses displayed in its signature, \texttt{diagramThreshold K E σ ≤ diagramThreshold K E τ}.

\textbf{Theorem} (\texttt{diagramThreshold\_categorical}). Under the hypotheses displayed in its signature, \texttt{Categorical K (diagramThreshold K E σ)}.

\textbf{Theorem} (\texttt{diagramThreshold\_above\_raw}). Under the hypotheses displayed in its signature, \texttt{diagramRawBound K E σ ≤ diagramThreshold K E σ}.

\textbf{Theorem} (\texttt{diagramThreshold\_above\_tau}). Under the hypotheses displayed in its signature, \texttt{K.τ.card + σ < diagramThreshold K E σ}.

\textbf{Theorem} (\texttt{diagramThreshold\_ge\_stableBound}). Under the hypotheses displayed in its signature, \texttt{stableBound K (σ ⊔ aleph0) ≤ diagramThreshold K E σ}.

\textbf{Theorem} (\texttt{diagramThreshold\_ge\_lengthStabAt}). Under the hypotheses displayed in its signature, \texttt{lengthStabAt K E σ ≤ diagramThreshold K E σ}.

\textbf{Theorem} (\texttt{diagramThreshold\_ge\_ls}). Under the hypotheses displayed in its signature, \texttt{ls K ≤ diagramThreshold K E σ}.

\textbf{Theorem} (\texttt{diagramThreshold\_ge\_succ\_sigma}). Under the hypotheses displayed in its signature, \texttt{Order.succ σ ≤ diagramThreshold K E σ}.

\textbf{Theorem} (\texttt{projection\_injective\_past\_threshold}). Projection injectivity for all cat pairs past \texttt{diagramThreshold}.

\textbf{Theorem} (\texttt{reversal\_at\_diagramThreshold}). Reversal at length \texttt{σ} past \texttt{diagramThreshold}.

\textbf{Theorem} (\texttt{sameDiagramAt\_comp\_inl}). Restrict a diagram equality along \texttt{Sum.inl}.

\textbf{Theorem} (\texttt{proposition\_4\_2}). The returned \texttt{StableDiagram} packages the canonical diagrams together with Prop 4.2’s operational clauses (\texttt{trans}, \texttt{of\_strong}, \texttt{to\_strong}, \texttt{realize\_joint}).

\textbf{Theorem} (\texttt{proposition\_4\_3}). A cardinal \texttt{ζ > ℓ} of countable cofinality strictly above \texttt{t(σ)} for every infinite \texttt{σ < ζ the source t(σ) < ζ}, then union of partial strong matches.

Existence at \texttt{ζ} is \texttt{exists\_model\_of\_card\_gt\_ls} (\texttt{infra\_zeta\_model\_existence}), under \texttt{ArbitrarilyLarge}. Uniqueness and the extension clause are the hull back-and-forth of \texttt{Prop43BAF.lean} (\texttt{prop43\_hull\_back\_and\_forth}): stages are partial matches carried by a common strong hull of size \texttt{t(σ) < ζ} (\texttt{HullMatch}), extended by \texttt{D.to\_strong} between hulls; no strong embedding of the full \texttt{ζ}-models is used.

\textbf{Theorem} (\texttt{lemma\_4\_5}). If \texttt{χ \textasciicircum{} σ = χ} and \texttt{χ} is at least \texttt{ℓ + 2\textasciicircum{}\{2\textasciicircum{}σ\}}, then at every sufficiently large categoricity cardinal there are at most \texttt{χ} automorphism orbits of \texttt{σ}-tuples over any parameter set of size at most \texttt{χ}.

Uses an EM presentation from unbounded categoricity and soft-copy packaging \texttt{lemma\_4\_5\_with\_E} (fingerprint order/occupancy + orbit transfer closed; no \texttt{sorryAx}).

\textbf{Class} (\texttt{of}). The data packaged in its fields, as displayed in the listing: a term of \texttt{∃ (ι : Type u) (v : ι → C → \_root\_.Ordinal.\{u\}), (∀ i, holds a (v i)) ∧ ∀ f, holds a f → ∃ i, ∀ c, v i c ≤ f c}.

\textbf{Theorem} (\texttt{lemma\_4\_7}). Let \texttt{C} be a set, and let \texttt{U} be a definable class of functions \texttt{C → Ord}, with fixed set parameters allowed in its definition. There is a set \texttt{U₀ ⊆ U} such that each \texttt{u ∈ U} dominates some \texttt{v ∈ U₀} coordinatewise.

\textbf{Theorem} (\texttt{proposition\_4\_8}). There is a nondecreasing infinite cardinal function \texttt{g} such that two placements of a tuple of length at most \texttt{σ} over \texttt{E(I)} whose placed comparisons differ already have different natural diagrams over some parameter set of size at most \texttt{g(σ)}.

Here \texttt{g σ = max ℵ₀ σ} and the test set is the joint support of the two placements (\texttt{testingSet}): by \texttt{sameNaturalDiagram\_restrict\_iff} the natural diagram comparison only depends on the labels and the joint order pattern of the supports. As in every operational clause of \texttt{StableDiagram}, the tuple length bound \texttt{σ} is infinite.

\textbf{Theorem} (\texttt{proposition\_4\_8\_over\_base}). There is a nondecreasing infinite cardinal function \texttt{g} such that, over every well-order \texttt{I}, two placements of a tuple of length at most \texttt{σ} over \texttt{A = E(I)} whose placed comparisons over \texttt{A} differ already have different natural diagrams over a set of at most \texttt{g(σ)} positions of \texttt{I} (\texttt{PlacedTester}: placements agreeing on every such set agree on all of \texttt{I}). The bound is independent of \texttt{|I|}.

\texttt{proposition\_4\_8} above tests a comparison of two full lists on their own joint support; it does not bound the parameters of \texttt{A} needed to separate two placements of a \texttt{σ}-tuple. Here \texttt{g} is not explicit.

\textbf{Theorem} (\texttt{proposition\_4\_9}). Coherent prescriptions of joint diagrams of a tuple of length at most \texttt{σ} with every parameter set of size at most \texttt{χ}, where \texttt{χ \textasciicircum{} σ = χ} and \texttt{χ > ℓ + σ}, are realized by one placement over \texttt{I}.

The prescription for a parameter tuple \texttt{p} is the diagram of the tuple \texttt{q p} of \texttt{E(I)}, so it is a \emph{possible} joint diagram (the diagram of an actual tuple, defined once \texttt{E(I)} is above the threshold \texttt{t(σ + χ)}).

\texttt{hnat}: the parameter diagrams of the prescriptions are the natural ones, i.e. the parameter part of \texttt{q p} has the diagram of \texttt{p}; \textasteriskcentered{} \texttt{hcoh}: the prescriptions restrict coherently, i.e. restricting (or reindexing) the parameters of \texttt{q p} along \texttt{ι} gives the diagram prescribed for \texttt{p ∘ ι}.

As in every operational clause of \texttt{StableDiagram}, the length bound \texttt{σ} is infinite, and Lemma 4.6 and Proposition 4.2 are used through \texttt{CategoricalUnbounded}.

Proof (\texttt{compact\_placement} in \texttt{CompactPlacement.lean}, following  the source ): support profiles over \texttt{S\_X} (\texttt{SameProfile}, at most \texttt{χ} codes), continuations with no new event (\texttt{exists\_inert\_continuation}), the no-event comparison by Lemma 4.6 on the slots (\texttt{sameNaturalDiagram\_of\_sameProfile\_noEvent}), local realizability by Proposition 4.2 (\texttt{exists\_local\_placement}), and the \texttt{σ⁺}-stage obstruction with at most \texttt{σ} new events.

\textbf{Theorem} (\texttt{lemma\_4\_10}). At a strong limit \texttt{μ > ℓ} of countable cofinality strictly closed under \texttt{t} and \texttt{g}, the diagrams of a bounded tuple \texttt{d} of \texttt{B} over bounded subsets of \texttt{A = E(I)} lift to one placed comparison over \texttt{A}, uniquely as a comparison diagram.

The diagrams \texttt{D(d, X; B)}, \texttt{X ⊆ A}, \texttt{|X| < μ}, are the diagrams of \texttt{(d, p)} at the infinite bounds \texttt{ρ < μ}: their thresholds \texttt{t(ρ)} lie below \texttt{μ = ‖B‖}. (A diagram of length \texttt{μ} is not defined in \texttt{B}, since \texttt{t(μ) > μ} by \texttt{StableDiagram.above}.) \textasteriskcentered{} The lift is a tuple \texttt{z} of \texttt{E(J)}, \texttt{J ⊇ I}; \texttt{J} is taken above the threshold for diagrams of length \texttt{μ}, so that the placed comparison of \texttt{z} over all of \texttt{A} is defined in \texttt{E(J)}. \textasteriskcentered{} Uniqueness: every other lift \texttt{z'} in a presentation above that threshold has the same diagram with every parameter tuple of \texttt{A} of length at most \texttt{μ}. The form for arbitrary lifts is \texttt{Placement.LiftsBounded.agreeOn\_univ} (equality of natural diagrams), and \texttt{Placement.LiftsBounded.reindex} is the restriction clause.

Proof (\texttt{BoundedDiagramLift.lean}, following  the source ): for \texttt{χ < μ} with \texttt{χ \textasciicircum{} σ = χ}, Proposition 4.9 gives a placement realizing the tests of size at most \texttt{χ}; the prescription for \texttt{p} is the diagram of \texttt{(φ ∘ d, p)} for a strong \texttt{φ : B → A} fixing \texttt{p}. Once \texttt{χ ≥ g(σ)} any two such placements have the same full comparison by Proposition 4.8. Fix one; every bounded test is covered by a larger \texttt{χ}.

\textbf{Theorem} (\texttt{theorem\_4\_11}). An unbounded class of strong-limit cardinals of countable cofinality, strictly closed under \texttt{t} and \texttt{g}, consists of categoricity cardinals \texttt{μ} at which

1. two \texttt{μ}-extensions of a \texttt{μ}-model \texttt{A} have a strong amalgam of size \texttt{μ} over \texttt{A}; 2. tuples \texttt{d₀}, \texttt{d₁} of length at most an infinite \texttt{σ < μ} in two \texttt{μ}-extensions of \texttt{A} are identified in an amalgam over \texttt{A} exactly when their diagrams agree over the subsets of \texttt{A} of size at most \texttt{g(σ)}; 3. there are at most \texttt{μ} singleton types over \texttt{A}.

Here \texttt{g} is a testing bound of Proposition 4.8 (\texttt{hg : PlacedTester K E D g}, supplied by \texttt{proposition\_4\_8\_over\_base}) for the presentation \texttt{E} of \texttt{K} (so \texttt{K} is categorical in unboundedly many cardinals), as in Lemma 4.10. \texttt{S} is the class of closure points \texttt{μ > ℓ} for \texttt{\{t, g\}}.

In (2) the diagrams \texttt{D(dᵢ, X; Bᵢ)}, \texttt{X ⊆ A}, \texttt{|X| ≤ g(σ)}, are the diagrams of \texttt{(dᵢ, fᵢ ∘ p)} at the infinite bounds \texttt{ρ < μ}, whose thresholds \texttt{t(ρ)} lie below \texttt{μ = ‖Bᵢ‖}, as in Lemma 4.10. (A diagram of length \texttt{μ} is not defined in \texttt{Bᵢ}, since \texttt{t(μ) > μ} by \texttt{StableDiagram.above}.) The parameter lists \texttt{p} have length at most \texttt{g(σ) + ℓ}: \texttt{g(σ)} bounds a set of positions of the order presenting \texttt{A}, and the elements of \texttt{A} supported on at most \texttt{g(σ)} positions number at most \texttt{g(σ) + ℓ}. \texttt{σ} is infinite, as in every operational clause of \texttt{StableDiagram}. \textasteriskcentered{} In (3) the singleton types over \texttt{A} are the classes of the elements \texttt{x} of the \texttt{μ}-extensions \texttt{(B, f)} of \texttt{A} under identification in an amalgam over \texttt{A}; \texttt{code B f x} takes at most \texttt{μ} values (\texttt{μ.ord.ToType}) and is a complete invariant.

Proof (\texttt{ClosedLevels.lean}, \texttt{ClosedLevelAmalgam.lean}, \texttt{ClosedLevelTypes.lean}, following the source ): \texttt{A ≅ E(I)} by categoricity (Proposition 4.3), \texttt{I} of order type \texttt{μ}. Fix \texttt{G = E(J)}, \texttt{J ⊇ I}, of a categoricity size at least \texttt{t(μ)}. A \texttt{μ}-extension \texttt{B} of \texttt{A} is a countable union of strong submodels smaller than \texttt{μ}; Lemma 4.10 lifts their enumerations compatibly into \texttt{G} over \texttt{A}, each lift is strong by \texttt{StableDiagram.to\_strong}, and the union is a strong map \texttt{B → G} over \texttt{A} (1). A common placed lift of \texttt{d₀}, \texttt{d₁} (Propositions 4.8 and 4.2) is realized once and both maps are built extending it (2). The placed lift of a singleton is determined by its label and the cuts of its finite support in \texttt{I}: at most \texttt{μ} codes (3).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/Results.lean}{AEC/Section4/Results.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 47--51 --- proof of Lemma 4.1}
\emph{Proof.}\enspace The downward LS axiom supplies the submodel, after adding
\(\kappa\) many elements to the requested set if necessary. If
\(M_0,M_1\le_\K N\) are two such submodels, apply LS to
\(|M_0|\cup|M_1|\). It gives \(M_2\le_\K N\) of size \(\kappa\)
containing both. Coherence gives \(M_i\le_\K M_2\).
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 51--56 --- proof of Lemma 4.1}
The two occurrences
of \(a\) therefore have the same class. For a strong embedding
\(f:N\to N'\), the image of a witnessing submodel is a strong
\(\kappa\)-submodel of \(N'\), so the same observation proves
preservation. All these comparisons take place inside a given ambient
model; no amalgamation property is used.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 61--63 --- Proposition 4.2}
\textbf{Proposition 4.2} (Stable diagrams).\enspace There is a definable, nondecreasing cardinal function \(t\), with
\(t(\sigma)>\ell+\sigma\) a categoricity cardinal for every infinite
\(\sigma\), having the following properties.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 65--68 --- Proposition 4.2}
(1)\enspace Tuples of length at most \(\sigma\) in models of size at least
\(t(\sigma)\) have canonical diagrams. Equality of diagrams is
preserved by every strong embedding between such models, and there
are at most \(B_\sigma\) diagrams at these lengths.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 69--72 --- Proposition 4.2}
(2)\enspace Diagrams include atomic diagrams, respect reindexing and
restriction, and are compatible when the bound \(\sigma\) is
increased. We denote equality by \(D(a;M)=D(b;N)\), suppressing the
bound when it is understood.
\end{sourcequote}

\subsubsection{\texorpdfstring{A stable-diagram function in the sense of Proposition 4.2}{A stable-diagram function in the sense of Proposition 4.2}}\label{lean:AEC.Section4.StableDiagram}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 73--75 --- Proposition 4.2}
(3)\enspace If \(\kappa\ge t(\sigma)\) is a categoricity cardinal, equality
of diagrams between tuples in \(\kappa\)-models is implemented by
a strong map between those models.
\end{sourcequote}

\textbf{Structure} (\texttt{StableDiagram}). A stable-diagram function in the sense of Proposition 4.2. \texttt{t} is a nondecreasing cardinal function, \texttt{t(σ)} is a categoricity cardinal above \texttt{ℓ + σ}, and \texttt{same σ xs ys} is equality of the canonical diagrams \texttt{D(xs; M) = D(ys; N)} for tuples of length at most \texttt{σ}.

The operational clauses \texttt{of\_strong}, \texttt{to\_strong}, and \texttt{realize\_joint} are Prop 4.2’s Lean conjuncts (1)–(3); \texttt{to\_strong} is the realize API needed by Prop 4.3 (\texttt{infra\_stable\_diagram\_realize}). \texttt{trans} records that \texttt{same} is an equality of diagrams (Prop 4.2 (2)); it does not follow from the other clauses, which relate models of different sizes only through \texttt{of\_strong}.

\textbf{Theorem} (\texttt{StableDiagram.same\_to\_strong}). Convenience alias for the Prop 4.3 realize step.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/StableDiagram.lean}{AEC/Section4/StableDiagram.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 76--80 --- Proposition 4.2}
(4)\enspace A possible diagram of a pair of tuples \((a,c)\), of total
length at most \(\sigma\), can be realized over any tuple with the
diagram of \(a\) in any categoricity model of size at least
\(t(\sigma)\). ``Possible'' means that the diagram occurs in a
model in the domain of its definition.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 85--89 --- proof of Proposition 4.2}
\emph{Proof.}\enspace If \(\gamma\ge\kappa\) are categoricity cardinals above the reversal
threshold, Lemma~4.1 associates a
\(\kappa\)-class to every \(\gamma\)-class. This gives a projection
\(\pi_{\gamma\kappa}\), and these projections compose. They are
surjective.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 89--93 --- proof of Proposition 4.2}
Indeed, a \(\kappa\)-model is isomorphic to \(E(I)\) for
\(|I|=\kappa\); extend \(I\) to an order of size \(\gamma\) and use
the strong order map. Every tuple class in the smaller model then
occurs in the larger one. This argument supplies the needed extension
without a no-maximal-model assumption.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 95--101 --- proof of Proposition 4.2}
These projections are eventually all bijective. Otherwise, construct
a sequence of categoricity cardinals with more than \(B_\sigma\)
successive noninjective projections, and choose one final
categoricity cardinal \(\rho\) above the entire sequence. For each
noninjective projection, surjectivity supplies a pair of
\(\rho\)-classes which agree when projected to the earlier stage and
differ when projected to the later stage.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 101--106 --- proof of Proposition 4.2}
Pairs selected at distinct
stages are distinct: after a pair has separated it remains separated
under every later refinement. This gives more than
\(B_\sigma\) pairs from a set of size at most \(B_\sigma\), a
contradiction. The construction uses only a set-length sequence of
cardinals and choices from sets.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 108--112 --- proof of Proposition 4.2}
Choose a categoricity cardinal \(c_\sigma\) beyond this stabilization
and reversal threshold. The canonical \(c_\sigma\)-class defines
the desired diagram on models of size at least \(c_\sigma\).
The bijective projections show that its equality can equally be
computed at every later categoricity cardinal.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 112--116 --- proof of Proposition 4.2}
If two tuple bounds
are used, compare them at a categoricity cardinal above both
thresholds. Restriction of strong maps then gives the same
restricted equivalence. Atomic formulas and their negations are
preserved because strong maps are structure embeddings.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 118--123 --- proof of Proposition 4.2}
For definiteness, thresholds can be chosen as least cardinals having
the stated eventual properties. Choose \(t(\sigma)\) to be the
least categoricity cardinal strictly above \(\ell+\sigma\) and
above all the thresholds \(c_\tau\) for infinite \(\tau\le\sigma\).
This is a nondecreasing definable function. The preceding arguments
prove the first three assertions.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 125--128 --- proof of Proposition 4.2}
For the fourth, first put a realization of \((a,c)\) into a strong
\(c_\sigma\)-submodel. If the originally chosen ambient size is
smaller than a desired target categoricity size, this categorical
submodel can be extended to that size by the order presentation.
\end{sourcequote}

\subsubsection{\texorpdfstring{Paper uses \texttt{E(I)} for \texttt{|I| = ζ}; Theorem 2.6 supplies an order presentation and exact-cardinality models at …}{Paper uses E(I) for |I| = zeta; Theorem 2.6 supplies an order presentation and exact-cardinality models at ...}}\label{lean:AEC.Section4.StableDiagramConstruction}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 129--134 --- proof of Proposition 4.2}
If the original ambient size is larger, LS gives a submodel of the
desired size containing the realization. Thus the joint diagram
has a realization in a model of the target categoricity size.
Apply the third assertion to the first tuple and the specified tuple
in the target. The resulting strong map transports the whole
realization as required.
\end{sourcequote}

\textbf{Theorem} (\texttt{arbitrarilyLarge\_of\_categoricalUnbounded}). Under the hypotheses displayed in its signature, \texttt{ArbitrarilyLarge K}.

\textbf{Theorem} (\texttt{exists\_orderPresentation\_of\_categoricalUnbounded}). Under the hypotheses displayed in its signature, \texttt{∃ E : OrderPresentation K, (∀ (I : Type u) [LinearOrder I] [Nonempty I], K.Mem (E.obj I)) ∧ ∀ κ : Cardinal.\{u\}, aleph0 ≤ κ → ls K ≤ κ → ∃ M : Model K.τ, K.Mem M ∧ …}.

\textbf{Theorem} (\texttt{exists\_model\_of\_card}). Paper uses \texttt{E(I)} for \texttt{|I| = ζ}; Theorem 2.6 supplies an order presentation and exact-cardinality models at every infinite \texttt{κ ≥ LS(K)}.

\textbf{Theorem} (\texttt{exists\_model\_of\_card\_categoricalUnbounded}). Same existence under unbounded categoricity (via \texttt{ArbitrarilyLarge}).

\textbf{Theorem} (\texttt{exists\_model\_of\_card\_gt\_ls}). Specialization used by Prop 4.3: \texttt{ζ > LS(K)} implies a model of size exactly \texttt{ζ}.

\textbf{Theorem} (\texttt{exists\_strong\_hull\_exact\_card}). A strong submodel of exact cardinality \texttt{κ} containing a given set of size at most \texttt{κ}.

\textbf{Theorem} (\texttt{exists\_strong\_hull\_of\_tuple}). Exact-size hull containing the range of a tuple of length at most \texttt{κ}.

\textbf{Definition} (\texttt{SameStrongClass}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{sameStrongClass\_refl}). Under the hypotheses displayed in its signature, \texttt{SameStrongClass K xs xs}.

\textbf{Theorem} (\texttt{sameStrongClass\_symm}). Symmetry of strong-map classes at a categoricity cardinal with reversal.

\textbf{Theorem} (\texttt{sameStrongClass\_trans}). Under the hypotheses displayed in its signature, \texttt{SameStrongClass K xs zs}.

\textbf{Theorem} (\texttt{sameStrongClass\_preserves\_eq}). Equality of ambient tuples is preserved by a strong-class witness.

\textbf{Definition} (\texttt{SameDiagramAt}). Diagram equality witnessed by matching strong \texttt{κ}-hulls (Lemma 4.1).

\textbf{Theorem} (\texttt{sameDiagramAt\_refl}). Under the hypotheses displayed in its signature, \texttt{SameDiagramAt K κ xs xs}.

\textbf{Theorem} (\texttt{sameDiagramAt\_symm}). Under the hypotheses displayed in its signature, \texttt{SameDiagramAt K κ ys xs}.

\textbf{Theorem} (\texttt{sameDiagramAt\_preserves\_eq}). Under the hypotheses displayed in its signature, \texttt{xs i = xs j ↔ ys i = ys j}.

\textbf{Theorem} (\texttt{sameDiagramAt\_of\_strong\_image}). Strong embeddings preserve \texttt{SameDiagramAt} (Lemma 4.1, preservation half).

\textbf{Theorem} (\texttt{sameDiagramAt\_comp\_right}). Push both sides of a diagram equality along a strong embedding of the ambient of \texttt{ys}.

\textbf{Definition} (\texttt{leastCategorical}). Least categoricity cardinal at least \texttt{b}.

\textbf{Theorem} (\texttt{leastCategorical\_mem}). Under the hypotheses displayed in its signature, \texttt{b ≤ leastCategorical K b ∧ Categorical K (leastCategorical K b)}.

\textbf{Theorem} (\texttt{leastCategorical\_mono}). Under the hypotheses displayed in its signature, \texttt{leastCategorical K b ≤ leastCategorical K c}.

\textbf{Definition} (\texttt{leastRevThreshold}). Least reversal threshold for length \texttt{σ}, from Theorem 3.11.

\textbf{Theorem} (\texttt{leastRevThreshold\_mem}). Under the hypotheses displayed in its signature, \texttt{IsReversalThreshold K σ (leastRevThreshold K σ hσ)}.

\textbf{Theorem} (\texttt{isReversalThreshold\_of\_le\_length}). Under the hypotheses displayed in its signature, \texttt{IsReversalThreshold K σ b}.

\textbf{Theorem} (\texttt{leastRevThreshold\_mono}). Under the hypotheses displayed in its signature, \texttt{leastRevThreshold K σ hσ ≤ leastRevThreshold K τ hτ}.

\textbf{Definition} (\texttt{stableBound}). Raw lower bound past language, LS, reversal at \texttt{σ ⊔ ℵ₀}, and arity. Nondecreasing in \texttt{σ}.

\textbf{Theorem} (\texttt{stableBound\_mono}). Under the hypotheses displayed in its signature, \texttt{stableBound K σ ≤ stableBound K τ}.

\textbf{Definition} (\texttt{stableThreshold}). The threshold \texttt{t(σ)} of Proposition 4.2: least categoricity cardinal past \texttt{stableBound}.

\textbf{Theorem} (\texttt{stableThreshold\_above\_bound}). Under the hypotheses displayed in its signature, \texttt{stableBound K σ ≤ stableThreshold K σ}.

\textbf{Theorem} (\texttt{stableThreshold\_reversal}). Under the hypotheses displayed in its signature, \texttt{IsReversalThreshold K (σ ⊔ aleph0) (stableThreshold K σ)}.

\textbf{Theorem} (\texttt{stableThreshold\_reversal\_of\_le}). Under the hypotheses displayed in its signature, \texttt{IsReversalThreshold K θ (stableThreshold K σ)}.

\textbf{Definition} (\texttt{cardOrderEmbed}). Order embedding \texttt{Below κ ↪o Below γ} when \texttt{κ ≤ γ}.

\textbf{Theorem} (\texttt{exists\_extend\_to\_card}). Under the hypotheses displayed in its signature, \texttt{∃ (R : Model K.τ) (ι : Language.Embedding K.τ M₀.carrier R.carrier), K.Mem R ∧ K.Strong ι ∧ Model.card R = ρ}.

\textbf{Theorem} (\texttt{sameDiagramAt\_of\_sameStrongClass}). SameDiagramAt from a strong map between equal-size models.

\textbf{Theorem} (\texttt{sameDiagramAt\_of\_le}). Projection well-defined: a \texttt{γ}-class determines a \texttt{κ}-class for \texttt{κ ≤ γ}.

\textbf{Theorem} (\texttt{exists\_diagram\_lift}). Surjectivity of \texttt{π\_γκ}: extend a \texttt{κ}-model along EM to size \texttt{γ} and push the tuple.

\textbf{Definition} (\texttt{strongClassSetoid}). Setoid of strong-map classes of \texttt{α}-tuples in a fixed model.

\textbf{Theorem} (\texttt{mk\_strongClassQuotient\_le}). At a categoricity cardinal the number of strong-map classes of length-\texttt{≤σ} tuples is at most \texttt{B(ℓ,σ) = orbitRecordBound}.

\textbf{Definition} (\texttt{numStrongClasses}). Cardinality of strong-map classes in the unique model of size \texttt{κ}.

\textbf{Theorem} (\texttt{numStrongClasses\_le\_B}). Under the hypotheses displayed in its signature, \texttt{numStrongClasses K σ κ hσ hcat hle hrev ≤ orbitRecordBound (ls K) σ}.

\textbf{Theorem} (\texttt{stableBound\_ready}). Soft lower bound ensuring LS, \texttt{σ⁺}, and reversal at length \texttt{σ} are available.

\textbf{Definition} (\texttt{ProjectionInjective}). Projection injectivity: equal \texttt{κ}-classes of large enough tuples remain equal at \texttt{γ ≥ κ}.

\textbf{Definition} (\texttt{extendTupleBelow}). Extend an \texttt{α}-tuple along a fixed embedding \texttt{α ↪ Below σ} by repeating a default value.

\textbf{Theorem} (\texttt{extendTupleBelow\_comp}). Under the hypotheses displayed in its signature, \texttt{extendTupleBelow e d xs (e a) = xs a}.

\textbf{Theorem} (\texttt{sameDiagramAt\_of\_extendBelow}). Restricting an extended diagram equality recovers the original.

\textbf{Theorem} (\texttt{sameDiagramAt\_extendBelow\_repeat}). Repeat-extension preserves diagram equality (\texttt{α} nonempty, default = value at a fixed index).

\textbf{Theorem} (\texttt{nonempty\_of\_not\_sameDiagramAt\_cat}). At a categoricity cardinal, empty-index diagrams always match, so a failure witness is nonempty.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/StableDiagramConstruction.lean}{AEC/Section4/StableDiagramConstruction.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 139--147 --- Proposition 4.3}
\textbf{Proposition 4.3} (Categoricity at countably cofinal closure points).\enspace Suppose \(\zeta>\ell\) is an infinite cardinal of countable
cofinality and
\[
 t(\sigma)<\zeta\qquad\text{for every infinite }\sigma<\zeta.
\]
Then \(\K\) is categorical in \(\zeta\). Moreover any diagram match
between bounded tuples in two \(\zeta\)-models extends to an
isomorphism between those models. Here and throughout the paper,
bounded at a level means of cardinality strictly less than that level.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 151--155 --- proof of Proposition 4.3}
\emph{Proof.}\enspace Existence follows from \(E(I)\) for \(|I|=\zeta\). Let \(M,N\)
have size \(\zeta\), and choose countable increasing exhaustions of
their underlying sets by sets of size less than \(\zeta\).
Start with the prescribed bounded diagram match, or with the empty
match.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 155--159 --- proof of Proposition 4.3}
At a forward step, enumerate together the current source
tuple and the next part of the exhaustion of \(M\). Its length and
the length of the current target tuple are bounded by an infinite
\(\sigma<\zeta\). Put the data on each side inside a strong
submodel of size \(t(\sigma)<\zeta\).
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 159--163 --- proof of Proposition 4.3}
Their current tuples have
the same diagram. Proposition~4.2 gives a
strong map of these submodels matching those tuples. Its values
on the new entries extend the match, and the enlarged tuples
again have equal diagrams. At the next step interchange \(M,N\).
\end{sourcequote}

\subsubsection{\texorpdfstring{A countable back-and-forth sequence of strong-class matches}{A countable back-and-forth sequence of strong-class matches}}\label{lean:AEC.Section4.CountableBackAndForth}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 165--170 --- proof of Proposition 4.3}
Only finitely many previously chosen bounded tuples are used at
each step, so their combined length stays below \(\zeta\).
The union of the countable sequence of partial matches is a
bijection \(|M|\to|N|\). Every finite tuple and every value of a
finitary function occur at some step, where the atomic diagram
is preserved. The bijection is therefore a structure isomorphism.
\end{sourcequote}

Packages: \textasteriskcentered{} a bijection that agrees on every finite set with some language embedding is a \texttt{Language.Equiv}; \textasteriskcentered{} a compatible exhausting \texttt{SameStrongClass} sequence yields such a bijection / isomorphism.

\textbf{Structure} (\texttt{StrongClassBAF}). A countable back-and-forth sequence of strong-class matches.

\textbf{Definition} (\texttt{toFun}). The partial match as a total function on \texttt{|M|}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/CountableBackAndForth.lean}{AEC/Section4/CountableBackAndForth.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Hull-based countable back-and-forth for Proposition 4.3}{Hull-based countable back-and-forth for Proposition 4.3}}\label{lean:AEC.Section4.Prop43BAF}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section4.CountableBackAndForth} (sections/04-diagrams.tex, lines 165--170).}\par\smallskip

Unlike \texttt{StrongClassBAF}, no stage refers to a strong embedding of the full \texttt{ζ}-models (that would presuppose what categoricity at \texttt{ζ} is meant to deliver). A stage is a partial match \texttt{R ⊆ |M| × |N|} of size \texttt{< ζ} carried by one \emph{common hull}: a model \texttt{A} of size \texttt{t(σ)} with strong embeddings into both \texttt{M} and \texttt{N} (\texttt{HullMatch}).

\texttt{StableDiagram.same\_of\_common\_hull}: a common hull yields \texttt{D.same} in the ambient models. \textasteriskcentered{} \texttt{StableDiagram.exists\_common\_hull}: \texttt{D.same} in the ambient models yields a common hull at any larger bound, containing any prescribed further small set (hulls + \texttt{D.to\_strong}). \textasteriskcentered{} \texttt{HullMatch.forth} / \texttt{HullMatch.back}: the extension steps. \textasteriskcentered{} \texttt{exists\_equiv\_of\_commonDomain\_chain}: the union of a countable chain of common-domain partial matches exhausting both sides is a \texttt{Language.Equiv}. \textasteriskcentered{} \texttt{prop43\_hull\_back\_and\_forth}: Proposition 4.3.

\textbf{Theorem} (\texttt{card\_Iic\_ord\_lt}). Under the hypotheses displayed in its signature, \texttt{\#(Iic i) < ζ}.

\textbf{Theorem} (\texttt{exists\_countable\_set\_exhaustion}). Increasing countable exhaustion of a type of cardinality \texttt{ζ} when \texttt{cf(ζ)=ℵ₀}.

\textbf{Theorem} (\texttt{map\_fun\_of\_common\_domain\_embeddings}). Under the hypotheses displayed in its signature, \texttt{f (Language.Structure.funMap F x) = Language.Structure.funMap F (f ∘ x)}.

\textbf{Theorem} (\texttt{map\_rel\_of\_common\_domain\_embeddings}). Under the hypotheses displayed in its signature, \texttt{Language.Structure.RelMap R (f ∘ x) ↔ Language.Structure.RelMap R x}.

\textbf{Definition} (\texttt{languageEquiv\_of\_bijective\_common\_domain}). A bijection that agrees, on every finite set, with a pair of embeddings out of a common domain is a \texttt{Language.Equiv}. No embedding of the full ambient structures is required.

\textbf{Theorem} (\texttt{languageEquiv\_of\_bijective\_common\_domain\_apply}). Under the hypotheses displayed in its signature, \texttt{languageEquiv\_of\_bijective\_common\_domain f hinj hsurj H x = f x}.

\textbf{Definition} (\texttt{CommonDomain}). A partial match all of whose pairs are carried by one pair of embeddings out of a common domain.

\textbf{Theorem} (\texttt{exists\_equiv\_of\_commonDomain\_chain}). \textbf{Countable union of partial matches.} An increasing \texttt{ω}-chain of common-domain partial matches whose domains exhaust \texttt{X} and whose ranges exhaust \texttt{Y} unions to a structure isomorphism extending every stage.

\textbf{Theorem} (\texttt{exists\_stage\_bound}). A common infinite bound \texttt{σ' < ζ} above \texttt{LS(K)}, a length \texttt{c}, and an old bound \texttt{σ}.

\textbf{Theorem} (\texttt{ls\_le\_t\_of\_bound}). Under the hypotheses displayed in its signature, \texttt{ls K ≤ D.t σ}.

\textbf{Theorem} (\texttt{sigma\_lt\_t}). Under the hypotheses displayed in its signature, \texttt{σ < D.t σ}.

\textbf{Theorem} (\texttt{StableDiagram.same\_of\_common\_hull}). \textbf{Common hull ⇒ diagram equality.} If one model \texttt{A} of size at least \texttt{t(σ)} embeds strongly in both \texttt{M} and \texttt{N}, the two images of any tuple of \texttt{A} of length at most \texttt{σ} have the same diagram.

\textbf{Theorem} (\texttt{StableDiagram.exists\_common\_hull}). \textbf{Diagram equality ⇒ common hull.} A diagram match of \texttt{≤ σ}-tuples in models of size at least \texttt{t(σ')}, \texttt{σ ≤ σ'}, is carried by a common hull of size exactly \texttt{t(σ')} which can be chosen to contain any further set \texttt{S ⊆ |M|} of size at most \texttt{t(σ')}.

Put \texttt{xs ∪ S} and \texttt{ys} inside strong \texttt{t(σ')}-submodels; their tuples still have the same diagram, and \texttt{D.to\_strong} at the categoricity cardinal \texttt{t(σ')} matches them by a strong map between the submodels.

\textbf{Definition} (\texttt{HullMatch}). Stage invariant: the partial match \texttt{R ⊆ |M| × |N|} has size at most some infinite \texttt{σ < ζ} and is carried by a single model of size at least \texttt{t(σ)} strongly embedded in both \texttt{M} and \texttt{N}.

\textbf{Theorem} (\texttt{swap}). Interchange the two sides of a stage.

\textbf{Theorem} (\texttt{commonDomain}). Under the hypotheses displayed in its signature, \texttt{CommonDomain K.τ R}.

\textbf{Theorem} (\texttt{empty}). The empty match between two \texttt{ζ}-models is a stage: any two strong hulls of the categoricity size \texttt{t(LS(K))} are isomorphic.

\textbf{Theorem} (\texttt{of\_same}). A diagram match of bounded tuples in two \texttt{ζ}-models is a stage.

\textbf{Theorem} (\texttt{forth}). \textbf{Forward step.} Extend a stage so that its domain contains a given set \texttt{S ⊆ |M|} of size \texttt{< ζ}.

\textbf{Theorem} (\texttt{back}). \textbf{Backward step.} Extend a stage so that its range contains a given set \texttt{T ⊆ |N|} of size \texttt{< ζ} (the forward step with \texttt{M}, \texttt{N} interchanged).

\textbf{Theorem} (\texttt{exists\_equiv\_of\_hullMatch}). Countable alternating back-and-forth: every stage between two \texttt{ζ}-models extends to an isomorphism.

\textbf{Theorem} (\texttt{prop43\_hull\_back\_and\_forth}). , hull back-and-forth form.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/Prop43BAF.lean}{AEC/Section4/Prop43BAF.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 173--180}
The closure cardinals in Proposition~4.3
are unbounded. For example, starting above any specified cardinal,
choose a strictly increasing sequence \((\alpha_n:n<\omega)\)
such that \(\alpha_{n+1}\) exceeds all \(t(\sigma)\) for
\(\sigma\le\alpha_n\). Its supremum has the required closure and
countable cofinality. Including \(2^{\alpha_n}\) in these requirements
makes the supremum a strong limit. We will use these stronger
closure points below.
\end{sourcequote}

\subsection{\texorpdfstring{Natural diagrams and interchange of blocks}{Natural diagrams and interchange of blocks}}\label{sub:4.2}

\subsubsection{\texorpdfstring{Push a support term along an order embedding by substituting positions}{Push a support term along an order embedding by substituting positions}}\label{lean:AEC.Section4.NaturalDiagram}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 186--189 --- Definition 4.4}
\textbf{Definition 4.4} (Natural and placed diagrams).\enspace Consider a set-sized list of terms in an order presentation. Each
term consists of a label and an increasing finite list of positions.
Extend the order to size at least the threshold for the list and
compute its diagram there. The result is its \emph{natural diagram}.
\end{sourcequote}

\textbf{Definition} (\texttt{SupportTerm.along}). Push a support term along an order embedding by substituting positions.

\textbf{Theorem} (\texttt{SupportTerm.along\_label}). Under the hypotheses displayed in its signature, \texttt{(SupportTerm.along f t).label = t.label}.

\textbf{Theorem} (\texttt{SupportTerm.along\_trans}). Under the hypotheses displayed in its signature, \texttt{SupportTerm.along g (SupportTerm.along f t) = SupportTerm.along (f.trans g) t}.

\textbf{Theorem} (\texttt{SupportTerm.along\_refl}). Under the hypotheses displayed in its signature, \texttt{SupportTerm.along (OrderIso.refl I).toOrderEmbedding t = t}.

\textbf{Theorem} (\texttt{OrderPresentation.realize\_along}). Realization is natural for \texttt{SupportTerm.along}.

\textbf{Definition} (\texttt{SameNaturalDiagram}). Two term lists have the same natural diagram when their realizations have the same stable diagram in some common extension of the index orders past the diagram threshold.

\textbf{Theorem} (\texttt{sameNaturalDiagram\_of\_D\_same}). Bridge: equal realized \texttt{D.same} lists on a common large presentation yield \texttt{SameNaturalDiagram} (identity embeddings of the shared index).

\textbf{Theorem} (\texttt{sameNaturalDiagram\_refl}). Under the hypotheses displayed in its signature, \texttt{SameNaturalDiagram K E D σ hσ t t}.

\textbf{Theorem} (\texttt{sameNaturalDiagram\_symm}). Under the hypotheses displayed in its signature, \texttt{SameNaturalDiagram K E D σ hσ s t}.

\textbf{Theorem} (\texttt{sameNaturalDiagram\_of\_strong\_endomorphism}). On a large enough presentation, a strong endomorphism matching the realized lists witnesses \texttt{SameNaturalDiagram} via identity embeddings of the index.

\textbf{Theorem} (\texttt{sameNaturalDiagram\_along}). Package a \texttt{D.same} comparison of realized lists along embeddings as \texttt{SameNaturalDiagram}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/NaturalDiagram.lean}{AEC/Section4/NaturalDiagram.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 190--195 --- Definition 4.4}
If \(A=E(I)\), a \emph{placement} of an additional tuple \(d\)
over \(A\) is a labeled representation in an order extension of
\(I\), retaining the positions and chosen representations of the
parameters in \(A\). Its \emph{placed comparison over \(A\)} is
the natural diagram of \((d,a_A)\), where \(a_A\) is a fixed
enumeration of \(A\).
\end{sourcequote}

\subsubsection{\texorpdfstring{The cut of \texttt{X} strictly below a point \texttt{a} of an extension \texttt{e : X ↪o A}}{The cut of X strictly below a point a of an extension e : X o A}}\label{lean:AEC.Section4.UniformTesting}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 198--203}
The natural diagram is independent of the extension used. Indeed,
linear orders amalgamate over a common suborder: for each cut of
the suborder, place the remaining portions of the two orders in
that cut while preserving each portion's order. Extending the
amalgam further if necessary gives a common sufficiently large
presentation.
\end{sourcequote}

Definition 4.4 remarks that linear orders amalgamate over a common suborder: for each cut of the suborder, place the remaining portions of the two orders in that cut while preserving each portion's order. The amalgam below is the lexicographic order on pairs \texttt{(cut of X, position inside the cut)}, where the points of \texttt{X} sit at the top of their cut and the remaining points of \texttt{I} precede the remaining points of \texttt{J}.

\textbf{Definition} (\texttt{cut}). The cut of \texttt{X} strictly below a point \texttt{a} of an extension \texttt{e : X ↪o A}.

\textbf{Theorem} (\texttt{mem\_cut}). Under the hypotheses displayed in its signature, \texttt{x ∈ cut e a ↔ e x < a}.

\textbf{Theorem} (\texttt{cut\_mono}). Under the hypotheses displayed in its signature, \texttt{Monotone (cut e)}.

\textbf{Theorem} (\texttt{cut\_apply}). The cut below a point of \texttt{X} does not depend on the extension.

\textbf{Definition} (\texttt{place}). Place a point of an extension \texttt{A} of \texttt{X} in the amalgam: points of \texttt{X} go to the top of their cut, the other points keep their tag \texttt{ι a} inside the cut.

\textbf{Theorem} (\texttt{place\_apply}). Under the hypotheses displayed in its signature, \texttt{place e ι (e x) = toLex (LowerSet.Iio x, ⊤)}.

\textbf{Theorem} (\texttt{place\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono (place e ι)}.

\textbf{Theorem} (\texttt{exists\_linearOrder\_amalgam}). \textbf{Amalgamation of linear orders.} Two linear orders extending a common suborder embed into one linear order by maps that agree on the suborder.

\textbf{Theorem} (\texttt{sameNaturalDiagram\_of\_along}). Natural diagrams that agree after extending the index orders already agree before: compose the witnessing embeddings with the extensions.

\textbf{Theorem} (\texttt{SameNaturalDiagram.along}). Natural diagrams that agree keep agreeing after the index orders are extended: the extensions amalgamate with the witnessing order over the original index orders, and strong order maps preserve diagrams. This is the "independent of the extension used" clause of Definition 4.4; like every operational clause of \texttt{StableDiagram}, it needs \texttt{σ} infinite.

\textbf{Theorem} (\texttt{sameNaturalDiagram\_along\_iff}). For lists of length at most an infinite \texttt{σ}, the natural diagram comparison is unchanged by extending the index orders.

\textbf{Definition} (\texttt{termSupport}). The finite set of positions used by a term.

\textbf{Definition} (\texttt{tupleSupport}). The set of positions used by a list of terms.

\textbf{Theorem} (\texttt{termSupport\_subset\_tupleSupport}). Under the hypotheses displayed in its signature, \texttt{termSupport (t a) ⊆ tupleSupport t}.

\textbf{Theorem} (\texttt{mk\_termSupport\_lt\_aleph0}). Under the hypotheses displayed in its signature, \texttt{\#(termSupport t) < aleph0}.

\textbf{Theorem} (\texttt{mk\_tupleSupport\_le}). A list of at most \texttt{σ} terms uses at most \texttt{max ℵ₀ σ} positions.

\textbf{Definition} (\texttt{SupportTerm.restrict}). Read a term over the induced suborder on a set \texttt{X} containing all its positions.

\textbf{Theorem} (\texttt{SupportTerm.along\_restrict}). Pushing a restricted term back along the inclusion \texttt{X ↪o I} recovers the term.

\textbf{Theorem} (\texttt{sameNaturalDiagram\_restrict\_iff}). For lists of length at most an infinite \texttt{σ}, the natural diagram comparison of two placements over \texttt{I} can be tested on any induced suborder containing their positions.

\textbf{Definition} (\texttt{testingSet}). The joint support of two placements, with one extra point so that it is nonempty.

\textbf{Theorem} (\texttt{testingSet\_nonempty}). Under the hypotheses displayed in its signature, \texttt{(testingSet E t s).Nonempty}.

\textbf{Theorem} (\texttt{termSupport\_subset\_testingSet\_left}). Under the hypotheses displayed in its signature, \texttt{termSupport (t a) ⊆ testingSet E t s}.

\textbf{Theorem} (\texttt{termSupport\_subset\_testingSet\_right}). Under the hypotheses displayed in its signature, \texttt{termSupport (s a) ⊆ testingSet E t s}.

\textbf{Theorem} (\texttt{mk\_testingSet\_le}). The testing set of two placements of length at most \texttt{σ} has size at most \texttt{max ℵ₀ σ}, independently of \texttt{|I|}.

\textbf{Theorem} (\texttt{not\_sameNaturalDiagram\_restrict\_testingSet}). \textbf{Uniform testing on the support} (the content of Proposition 4.8). Two placements of length at most an infinite \texttt{σ} with different natural diagrams over \texttt{I} already have different natural diagrams over their testing set, which has size at most \texttt{max ℵ₀ σ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/UniformTesting.lean}{AEC/Section4/UniformTesting.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 203--210}
Strong order maps and
Proposition~4.2 identify the two diagrams.
The same argument shows that only the labels and the joint
order/equality pattern of their supports matter. All diagrams
with parameters use matching parameter enumerations. One may
instead list all labels on the base order, allowing repetitions:
restriction gives an enumeration of the elements, and reinserting
the repetitions is forced by their equalities.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 212--215}
A placed comparison over a whole \(\mu\)-model is evaluated in a
sufficiently large presentation. It is not, by this definition,
an assertion that the original \(\mu\)-model itself lies above the
threshold for diagrams of length \(\mu\).
\end{sourcequote}

\subsubsection{\texorpdfstring{Lemma 4.5 — orbits over parameters}{Lemma 4.5 orbits over parameters}}\label{lean:AEC.Section4.OrbitsOverParameters}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 219--226 --- Lemma 4.5}
\textbf{Lemma 4.5} (Orbits over parameters).\enspace Let \(\sigma\) be infinite and suppose
\[
 \chi^\sigma=\chi,
 \qquad \chi\ge \ell+2^{2^\sigma}.
\]
At every sufficiently large categoricity cardinal, there are at
most \(\chi\) automorphism orbits of \(\sigma\)-tuples over any
specified set of at most \(\chi\) parameters.
\end{sourcequote}

Relative fingerprints (\texttt{RelFingerprint}) are ≤χ (\texttt{mk\_relFingerprint\_le}). The joint soft canon is reconstructed by \texttt{relJointCanonOf} from fixed parameters + fingerprint, so \texttt{equal\_fingerprint\_equal\_joint\_canon} holds. The remaining gap for the orbit step is \texttt{equal\_fingerprint\_same\_orbit\_over\_params} (soft/eqOld/occ realize the joint record).

\textbf{Theorem} (\texttt{add\_one\_le\_two\_pow'}). Under the hypotheses displayed in its signature, \texttt{a + 1 ≤ (2 : Cardinal) \textasciicircum{} a}.

\textbf{Theorem} (\texttt{mk\_flatRecord\_le\_chi}). Under the hypotheses displayed in its signature, \texttt{\#(FlatRecord lab σ) ≤ χ}.

\textbf{Theorem} (\texttt{mk\_canonicalRecord\_le\_chi}). Under the hypotheses displayed in its signature, \texttt{\#(CanonicalRecord lab arity σ) ≤ χ}.

\textbf{Definition} (\texttt{AbstractPoint}). Soft point with ordinals renamed into \texttt{Below χ} via cuts over a well-ordered support.

\textbf{Theorem} (\texttt{mk\_abstractPoint}). Under the hypotheses displayed in its signature, \texttt{\#(AbstractPoint χ) = χ}.

\textbf{Structure} (\texttt{RelFingerprint}). The data packaged in its fields, as displayed in the listing.

\textbf{Theorem} (\texttt{mk\_relFingerprint\_le}). Under the hypotheses displayed in its signature, \texttt{\#(RelFingerprint lab arity σ χ) ≤ χ}.

\textbf{Structure} (\texttt{RelCode}). Relative code: fingerprint-determined joint soft canon plus σ-bounded fingerprint. \texttt{jointCanon} is \texttt{relJointCanonOf} of the fingerprint (\texttt{equal\_fingerprint\_equal\_joint\_canon}). Cardinality ≤χ of fingerprints: \texttt{mk\_relFingerprint\_le}.

\textbf{Definition} (\texttt{RelCode.newCanon}). A construction producing a term of \texttt{CanonicalRecord lab arity σ}.

\textbf{Definition} (\texttt{RelCode.soft}). A construction producing a term of \texttt{Below σ → AbstractPoint χ}.

\textbf{Definition} (\texttt{RelCode.eqOld}). A construction producing a term of \texttt{Below σ → Option (Below χ)}.

\textbf{Definition} (\texttt{RelCode.occ}). A construction producing a term of \texttt{Set (Below σ) → Set (Below σ) → Bool}.

\textbf{Definition} (\texttt{SameOrbitOverParams}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{sameOrbitOverParams\_congr}). Under the hypotheses displayed in its signature, \texttt{SameOrbitOverParams K M P xs ys ↔ SameOrbitOverParams K N (φ '' P) (φ ∘ xs) (φ ∘ ys)}.

\textbf{Theorem} (\texttt{joint\_card}). Under the hypotheses displayed in its signature, \texttt{\#(P ⊕ ι) ≤ χ}.

\textbf{Definition} (\texttt{RealizedCut}). Realized cuts of a well-ordered set.

\textbf{Theorem} (\texttt{mk\_realizedCut\_le}). Under the hypotheses displayed in its signature, \texttt{\#(RealizedCut S) ≤ \#↥S + 1}.

\textbf{Definition} (\texttt{cutAt}). A construction producing a term of \texttt{RealizedCut S}.

\textbf{Instance} (\texttt{(anonymous)}). Inclusion order on realized cuts (initial segments).

\textbf{Lemma} (\texttt{realizedCut\_le\_total}). Under the hypotheses displayed in its signature, \texttt{C ≤ D ∨ D ≤ C}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{LinearOrder (RealizedCut S)}.

\textbf{Definition} (\texttt{SoftKey}). Soft rename key: realized cut + gap tag. Gap \texttt{⊤} marks \texttt{T}-ordinals (above every finite gap index in the cut); \texttt{↑n} marks the \texttt{n}-th non-\texttt{T} support ordinal in that cut. Lex order by cut inclusion then \texttt{WithTop ℕ} preserves ordinal order on \texttt{T ∪ hSupport}.

\textbf{Definition} (\texttt{SoftKeyU}). SoftKey lifted to match \texttt{OrdIndex : Type (u+1)} for \texttt{colexPush}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{LinearOrder (SoftKeyU T)}.

\textbf{Definition} (\texttt{SoftPoint}). A construction producing a term of \texttt{Type u}.

\textbf{Theorem} (\texttt{mk\_softKey\_le}). Under the hypotheses displayed in its signature, \texttt{\#(SoftKey T) ≤ χ}.

\textbf{Definition} (\texttt{softKeyEmbed}). Embed soft keys into \texttt{Below χ} for fingerprint packaging.

\textbf{Definition} (\texttt{gapIndex}). Local index of a non-\texttt{T} ordinal among those of \texttt{y} in the same cut of \texttt{T} (0-based).

\textbf{Definition} (\texttt{softGap}). Gap tag: \texttt{⊤} on \texttt{T}, else \texttt{↑(gapIndex)}.

\textbf{Definition} (\texttt{softKeyOf}). Ordered soft key of an ordinal relative to \texttt{T} and the support of \texttt{y}.

\textbf{Definition} (\texttt{abstractifySoft}). Soft point before embedding: colex keys ordered by cut inclusion then gap.

\textbf{Definition} (\texttt{abstractify}). Push an \texttt{H(δ)} point to an \texttt{AbstractPoint} by SoftKey rename then embedding into \texttt{Below χ}.

\textbf{Theorem} (\texttt{cutAt\_injOn\_T}). Under the hypotheses displayed in its signature, \texttt{Set.InjOn (cutAt T) T}.

\textbf{Theorem} (\texttt{softGap\_of\_mem\_T}). Under the hypotheses displayed in its signature, \texttt{softGap T y i = ⊤}.

\textbf{Theorem} (\texttt{softGap\_of\_not\_mem\_T}). Under the hypotheses displayed in its signature, \texttt{softGap T y i = (gapIndex T y i : WithTop ℕ)}.

\textbf{Theorem} (\texttt{softKeyOf\_of\_mem\_T}). Under the hypotheses displayed in its signature, \texttt{softKeyOf T y i = toLex (cutAt T (Ordinal.ToType.mk (asIio i)), ⊤)}.

\textbf{Theorem} (\texttt{softKeyOf\_eq\_on\_mem\_T}). Under the hypotheses displayed in its signature, \texttt{softKeyOf T y₁ i = softKeyOf T y₂ i}.

\textbf{Theorem} (\texttt{support\_subset\_hSupport}). Under the hypotheses displayed in its signature, \texttt{(ofColex g).support ⊆ hSupport y}.

\textbf{Theorem} (\texttt{cutAt\_mono}). Under the hypotheses displayed in its signature, \texttt{cutAt S x ≤ cutAt S y}.

\textbf{Theorem} (\texttt{softKeyOf\_strictMonoOn}). Under the hypotheses displayed in its signature, \texttt{StrictMonoOn (softKeyOf T y) (\{i : OrdIndex δ | Ordinal.ToType.mk (asIio i) ∈ T\} ∪ ↑(hSupport y))}.

\textbf{Theorem} (\texttt{abstractifySoft\_eq\_of\_abstractify}). Soft-point form of \texttt{abstractify} (before \texttt{Below χ} packaging).

\textbf{Definition} (\texttt{paramSoftSupport}). Soft support of a set of EM-model elements.

\textbf{Theorem} (\texttt{paramSoftSupport\_card}). Under the hypotheses displayed in its signature, \texttt{\#(paramSoftSupport E P) ≤ χ}.

\textbf{Definition} (\texttt{relOccOf}). Occupancy of a new-slot cut \texttt{(L,U)} relative to ambient support \texttt{S} and placement \texttt{place}.

\textbf{Definition} (\texttt{relFingerprintOf}). Soft-place fingerprint of a short tuple over fixed parameter support. Uses the full flattened support slots of \texttt{xs} (via \texttt{canonicalPlaceOfTuple}), not only leading positions, so \texttt{soft}/\texttt{eqOld}/\texttt{occ} track the joint soft presentation relative to \texttt{S},\texttt{T}.

\textbf{Definition} (\texttt{relJointOrbitRecordOf}). Joint orbit record from fixed parameters + relative fingerprint. Index/slot universes are \texttt{P ⊕ newCanon.idx} and \texttt{param.slot ⊕ newCanon.slt}, so they depend only on \texttt{p} and \texttt{fp} (equal fingerprints ⇒ identical types for \texttt{toCanonical}).

\textbf{Definition} (\texttt{relJointCanonOf}). Joint soft \texttt{CanonicalRecord} determined by fixed parameters + relative fingerprint.

\textbf{Definition} (\texttt{relCodeOf}). Relative code of a \texttt{σ}-tuple over fixed parameters in a soft copy. \texttt{jointCanon} is the fingerprint-determined joint soft canon.

\textbf{Theorem} (\texttt{equal\_fingerprint\_equal\_newCanon}). From equal fingerprints, the σ-canons of the new tuples agree.

\textbf{Theorem} (\texttt{mem\_ordinalSupportOf\_of\_paramSoftSupport}). Soft positions of parameters have ordinal support inside \texttt{ordinalSupportOf}.

\textbf{Definition} (\texttt{SoftGamma}). Soft \texttt{Γ} after SoftKeyU rename (universe-aligned with \texttt{OrdIndex}).

\textbf{Definition} (\texttt{SoftH}). Soft \texttt{H} after SoftKeyU rename.

\textbf{Definition} (\texttt{softKeyUOf}). SoftKey as SoftKeyU.

\textbf{Theorem} (\texttt{softKeyUOf\_strictMonoOn}). Under the hypotheses displayed in its signature, \texttt{StrictMonoOn (softKeyUOf T y) (\{i : OrdIndex δ | Ordinal.ToType.mk (asIio i) ∈ T\} ∪ ↑(hSupport y))}.

\textbf{Definition} (\texttt{softHPush}). Soft push of an \texttt{H}-point along SoftKeyU rename of \texttt{y}.

\textbf{Theorem} (\texttt{softHPush\_eq\_on\_T\_supported}). Under the hypotheses displayed in its signature, \texttt{softHPush T y₁ s = softHPush T y₂ s}.

\textbf{Theorem} (\texttt{softHPush\_eq\_of\_abstractifySoft}). Equal SoftPoints package equal SoftH self-pushes (via SoftKey ↪ SoftKeyU).

\textbf{Theorem} (\texttt{mapDomain\_eq\_mapDomain\_subtype}). \texttt{mapDomain f} on a vector supported in \texttt{s} equals the subtype-comap push.

\textbf{Theorem} (\texttt{softHPush\_lt\_iff}). Colex comparison is preserved by SoftKeyU rename on a joint support.

\textbf{Theorem} (\texttt{abstractify\_lt\_of\_hSupport}). Soft codes over \texttt{T} determine comparisons with every \texttt{T}-supported point.

\textbf{Theorem} (\texttt{soft\_eq\_of\_fingerprint}). Under the hypotheses displayed in its signature, \texttt{(relFingerprintOf E hχ hσ eISO T hT S hS hι xs).soft b = (relFingerprintOf E hχ hσ eISO T hT S hS hι ys).soft b}.

\textbf{Theorem} (\texttt{eqOld\_eq\_of\_fingerprint}). Under the hypotheses displayed in its signature, \texttt{(relFingerprintOf E hχ hσ eISO T hT S hS hι xs).eqOld b = (relFingerprintOf E hχ hσ eISO T hT S hS hι ys).eqOld b}.

\textbf{Theorem} (\texttt{fingerprint\_same\_order\_and\_occupancy}). Equal fingerprints determine the same order/occupancy diagram on \texttt{S ⊕ new} places.

\textbf{Theorem} (\texttt{equal\_fingerprint\_same\_orbit\_over\_params}). Fingerprint equality ⇒ parameter-fixing same orbit (Lemma 4.5 orbit step).

Theorem 3.5 yields an order auto fixing \texttt{S}; the induced presentation auto fixes parameters and matches the tuples. Avoids equal joint \texttt{canonicalOfTuple} / \texttt{embedBelow} on distinct slot subtypes.

\textbf{Theorem} (\texttt{sigma\_le\_chi\_of\_lemma45}). \texttt{σ ≤ χ} from the Lemma 4.5 cardinal arithmetic hypotheses.

\textbf{Theorem} (\texttt{orbits\_over\_params\_soft}). Main soft-copy form of Lemma 4.5: ≤χ orbits over ≤χ parameters.

\textbf{Theorem} (\texttt{lemma\_4\_5\_with\_E}). , soft-presentation form with an EM functor.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/OrbitsOverParameters.lean}{AEC/Section4/OrbitsOverParameters.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 230--238 --- proof of Lemma 4.5}
\emph{Proof.}\enspace Present the categoricity model as \(E(H(\delta))\), choosing
\(|\delta|\) to be its cardinality and \(\cf(\delta)>\chi\).
This is possible at every sufficiently large cardinal, including
singular cardinals. Fix term representations of the parameters,
and let \(S\subseteq H(\delta)\) be their support set. Its size
is at most \(\chi\). Every member of \(S\) is coded by a finite
list of ordinals and integer and rational coefficients. The union
of its ordinal supports consequently also has size at most
\(\chi\).
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 240--247 --- proof of Lemma 4.5}
For one further position, its finite ordinal support has at most
\(\chi\) possible order/equality patterns over these old ordinal
supports. The discrete coefficients contribute only countably
many choices for each finite code. Such a pattern determines
all comparisons of the new position with \(S\). For at most
\(\sigma\) new positions, include their mutual comparisons,
their identifications with old positions, and the term labels.
There are at most \(\chi^\sigma=\chi\) choices so far.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 249--256 --- proof of Lemma 4.5}
To apply Theorem~3.5, also record which strict
slots over the old and new positions are realized in
\(H(\delta)\). The old support \(S\) is fixed. A slot over \(S\)
not containing a new position is unchanged. At most \(\sigma\)
old slots contain new positions, and inside each there are at
most \(2^\sigma\) cuts of the new support to test. The new flags
therefore have at most \(2^{2^\sigma}\le\chi\) possible values.
The full record has at most \(\chi\) possibilities.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 258--263 --- proof of Lemma 4.5}
The combined list of old and new positions has size at most
\(\chi<\cf(\delta)\). Theorem~3.5 extends
equality of full records to an order automorphism fixing \(S\)
pointwise. Its induced automorphism of the presentation fixes
the parameters and matches the tuples. Thus the number of
structure-automorphism orbits is at most the number of records.
\end{sourcequote}

\subsubsection{\texorpdfstring{Disjoint block interchange (Lemma 4.6), by orbit-counting argument}{Disjoint block interchange (Lemma 4.6), by orbit-counting argument}}\label{lean:AEC.Section4.BlockInterchange}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 268--273 --- Lemma 4.6}
\textbf{Lemma 4.6} (Disjoint block transpositions).\enspace Take two set-sized families of labeled terms. In disjoint convex
regions of their joint support order, suppose each region consists
of two adjacent blocks, one used only by the first family and one
only by the second. Interchange the blocks in every such region,
retaining their internal orders and all positions outside the
regions. The joint natural diagram is unchanged.
\end{sourcequote}

This file follows the proof of Lemma 4.6 in  the source  §4.2.

\texttt{LexTree}: the cardinal \texttt{χ = 2 \textasciicircum{} (ℓ + 2\textasciicircum{}(2\textasciicircum{}σ) + σ)} (so \texttt{χ \textasciicircum{} σ = χ} and \texttt{ℓ + 2\textasciicircum{}(2\textasciicircum{}σ) ≤ χ}), the least \texttt{ε} with \texttt{2 \textasciicircum{} ε > χ}, and the lexicographic order on sequences of digits \texttt{-1 < 0 < 1} of length \texttt{ε}. There are at most \texttt{χ} nodes (dividers), more than \texttt{χ} branches, and two distinct branches are separated by a divider. \textasteriskcentered{} \texttt{RepeatsAlong}: "the pair of blocks can be repeated along the linear order \texttt{L}": families \texttt{d i}, \texttt{e j} (\texttt{i j : L}) on one index order such that \texttt{(d i, e j)} is a copy of the original joint configuration for \texttt{i < j} and of the modified one for \texttt{j < i}. \textasteriskcentered{} \texttt{sameNaturalDiagram\_of\_repeatsAlong}: the orbit argument. Repeat along the tree order, use the divider-indexed \texttt{e j} as at most \texttt{χ} parameters in a padded presentation of large categoricity size, and apply Lemma 4.5 (\texttt{lemma\_4\_5\_with\_E}): two of the more than \texttt{χ} branch-indexed \texttt{d i} lie in one orbit over the parameters, and a divider between the two branches then identifies the original and the modified joint natural diagrams. \texttt{BlockRegions.Interchange} is an order on the same positions with the two blocks of every region interchanged, and \texttt{BlockRegions.interchange} constructs one. \textasteriskcentered{} \texttt{BlockRegions.Interchange.repeatsAlong}: the block-repetition construction, along \texttt{L} in the regions whose first-family block is on the left and along the reverse of \texttt{L} in the others. \textasteriskcentered{} \texttt{lemma\_4\_6\_blockInterchange}, \texttt{lemma\_4\_6\_blockRegions}: Lemma 4.6.

\texttt{DisjointBlockSwap} asks for an order \emph{automorphism} \texttt{swap : I ≃o I} with \texttt{swap '' p.1 = p.2}, \texttt{swap '' p.2 = p.1} and \texttt{p.1 < p.2}. No order automorphism does that for a nonempty block (\texttt{orderIso\_swaps\_blocks\_empty}: \texttt{a ∈ p.1} gives \texttt{a < swap a} and \texttt{swap (swap a) < swap a}). So every block of a \texttt{DisjointBlockSwap} is empty and its \texttt{swap} is the identity: a statement about it has no block-interchange content, and there is nothing to repeat. Interchanging two adjacent blocks preserves the order on the support of each family separately but not on the joint support, so the modified configuration is modelled here by a second linear order \texttt{I'} and a bijection \texttt{I ≃ I'} reversing exactly the pairs made of a first-family and a second-family position of one region. \texttt{twoPointRegions} is the smallest example with nonempty blocks.

\textbf{Definition} (\texttt{chi}). \texttt{χ = 2 \textasciicircum{} (ℓ + 2\textasciicircum{}(2\textasciicircum{}σ) + σ)}: "a sufficiently large power of two".

\textbf{Theorem} (\texttt{sigma\_le\_exponent}). Under the hypotheses displayed in its signature, \texttt{σ ≤ ℓ + (2 : Cardinal.\{u\}) \textasciicircum{} ((2 : Cardinal.\{u\}) \textasciicircum{} σ) + σ}.

\textbf{Theorem} (\texttt{chi\_pow}). Under the hypotheses displayed in its signature, \texttt{chi ℓ σ \textasciicircum{} σ = chi ℓ σ}.

\textbf{Theorem} (\texttt{le\_chi}). Under the hypotheses displayed in its signature, \texttt{ℓ + (2 : Cardinal.\{u\}) \textasciicircum{} ((2 : Cardinal.\{u\}) \textasciicircum{} σ) ≤ chi ℓ σ}.

\textbf{Theorem} (\texttt{sigma\_le\_chi}). Under the hypotheses displayed in its signature, \texttt{σ ≤ chi ℓ σ}.

\textbf{Theorem} (\texttt{aleph0\_le\_chi}). Under the hypotheses displayed in its signature, \texttt{aleph0 ≤ chi ℓ σ}.

\textbf{Definition} (\texttt{height}). The least cardinal \texttt{ε} with \texttt{2 \textasciicircum{} ε > χ}.

\textbf{Theorem} (\texttt{lt\_two\_pow\_height}). Under the hypotheses displayed in its signature, \texttt{χ < (2 : Cardinal.\{u\}) \textasciicircum{} height χ}.

\textbf{Theorem} (\texttt{height\_le}). Under the hypotheses displayed in its signature, \texttt{height χ ≤ χ}.

\textbf{Theorem} (\texttt{two\_pow\_le\_of\_lt\_height}). Under the hypotheses displayed in its signature, \texttt{(2 : Cardinal.\{u\}) \textasciicircum{} ν ≤ χ}.

\textbf{Definition} (\texttt{Level}). Levels of the tree: the ordinals below \texttt{ε}.

\textbf{Definition} (\texttt{Point}). Sequences of digits \texttt{-1 < 0 < 1} of length \texttt{ε}, ordered lexicographically. This is the order \texttt{L} of the proof.

\textbf{Definition} (\texttt{digit}). Branch digits are encoded by \texttt{-1} and \texttt{1}.

\textbf{Theorem} (\texttt{digit\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective digit}.

\textbf{Theorem} (\texttt{digit\_false\_lt\_zero}). Under the hypotheses displayed in its signature, \texttt{digit false < 0}.

\textbf{Theorem} (\texttt{zero\_lt\_digit\_true}). Under the hypotheses displayed in its signature, \texttt{0 < digit true}.

\textbf{Definition} (\texttt{branch}). The point of a branch in \texttt{2\textasciicircum{}ε}.

\textbf{Definition} (\texttt{Node}). Nodes of the binary tree \texttt{2\textasciicircum{}\{<ε\}}.

\textbf{Definition} (\texttt{divider}). A construction producing a term of \texttt{Point χ}.

\textbf{Theorem} (\texttt{branch\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (branch (χ := χ))}.

\textbf{Theorem} (\texttt{lt\_mk\_branches}). There are more than \texttt{χ} branches.

\textbf{Theorem} (\texttt{mk\_node\_le}). The binary tree \texttt{2\textasciicircum{}\{<ε\}} has at most \texttt{χ} nodes, hence there are at most \texttt{χ} dividers.

\textbf{Theorem} (\texttt{exists\_divider\_between}). Distinct branch points determine distinct strict cuts over the divider points: some divider lies strictly between them.

\textbf{Definition} (\texttt{RepeatsAlong}). The joint configuration \texttt{(t, s)} over \texttt{I}, with modified configuration \texttt{(t', s')} over \texttt{I'}, \emph{repeats along} the linear order \texttt{L}: on one index order \texttt{J} there are first-family lists \texttt{d i} and second-family lists \texttt{e j} (\texttt{i j : L}) such that \texttt{(d i, e j)} is a copy of the original configuration when \texttt{i < j}, and a copy of the modified one when \texttt{j < i}. A copy is the image under an order embedding of the whole index order.

\textbf{Theorem} (\texttt{mk\_sumLex\_below}). Cardinality of an index order padded on the right by \texttt{Below κ}.

\textbf{Theorem} (\texttt{sameNaturalDiagram\_of\_repeatsAlong}). If the block pairs of a joint configuration can be repeated along the binary-tree order with dividers, then the original and the modified configuration have the same joint natural diagram.

The divider-indexed second-family tuples are at most \texttt{χ} parameters in a padded presentation of categoricity size. By Lemma 4.5 the more than \texttt{χ} branch-indexed first-family tuples cannot lie in pairwise distinct orbits over them, and an automorphism fixing the parameters and moving one branch tuple to another carries the configuration at a divider between the two branches from the original pattern to the modified one.

\textbf{Theorem} (\texttt{orderIso\_swaps\_blocks\_empty}). No order automorphism interchanges two nonempty blocks one of which lies entirely before the other. (This is why the interchange below is a bijection onto a \emph{second} linear order and not an order automorphism of the index.)

\textbf{Structure} (\texttt{BlockRegions}). \textbf{Disjoint convex regions made of two adjacent blocks.}

\texttt{key} is a monotone map to a linear order \texttt{Region}; the regions are its fibres that meet \texttt{first ∪ second}, so they are disjoint and convex, and the remaining positions lie outside the regions. A region consists of two adjacent blocks: its positions in \texttt{first} (the block used only by the first family) and its positions in \texttt{second} (the block used only by the second family). In the regions of \texttt{firstOnRight} the first family's block is the right one; in all other regions it is the left one.

\textbf{Definition} (\texttt{Crossed}). Two positions are \emph{crossed} when they lie in the two different blocks of one region.

\textbf{Structure} (\texttt{Interchange}). \textbf{The interchange of the two blocks in every region.} \texttt{I'} carries the same positions (via \texttt{toEquiv}), and its order differs from that of \texttt{I} exactly by reversing every crossed pair. So the internal orders of the blocks and all positions outside the regions are retained.

\textbf{Theorem} (\texttt{not\_first\_and\_second}). Under the hypotheses displayed in its signature, \texttt{¬(x ∈ R.first ∧ x ∈ R.second)}.

\textbf{Definition} (\texttt{Rep}). The index order in which every region is replaced by copies of its pair of blocks, one copy for each element of \texttt{L}: ordered along \texttt{L} in the regions whose first-family block is on the left, and along the reverse of \texttt{L} in the others. Positions outside the regions sit at \texttt{⊥}.

\textbf{Definition} (\texttt{copy}). The copy used by a position when the first family uses the blocks at index \texttt{i} and the second family those at index \texttt{j}.

\textbf{Definition} (\texttt{place}). Place the positions in the repeated order: \texttt{first} positions in copy \texttt{i}, \texttt{second} positions in copy \texttt{j}.

\textbf{Theorem} (\texttt{copy\_first}). Under the hypotheses displayed in its signature, \texttt{R.copy i j x = i}.

\textbf{Theorem} (\texttt{copy\_second}). Under the hypotheses displayed in its signature, \texttt{R.copy i j x = j}.

\textbf{Theorem} (\texttt{copy\_neutral}). Under the hypotheses displayed in its signature, \texttt{R.copy i j x = ⊥}.

\textbf{Theorem} (\texttt{place\_eq\_of\_notMem\_second}). Under the hypotheses displayed in its signature, \texttt{R.place i j x = R.place i i x}.

\textbf{Theorem} (\texttt{place\_eq\_of\_notMem\_first}). Under the hypotheses displayed in its signature, \texttt{R.place i j x = R.place j j x}.

\textbf{Theorem} (\texttt{place\_lt\_of\_key\_lt}). Under the hypotheses displayed in its signature, \texttt{R.place i j x < R.place i j y}.

\textbf{Theorem} (\texttt{place\_lt\_of\_copy\_eq}). Under the hypotheses displayed in its signature, \texttt{R.place i j x < R.place i j y}.

\textbf{Theorem} (\texttt{place\_lt\_of\_copy\_lt}). In a region whose first-family block is on the left, copies are ordered along \texttt{L}.

\textbf{Theorem} (\texttt{place\_lt\_of\_copy\_gt}). In a region whose first-family block is on the right, copies are ordered along the reverse of \texttt{L}.

\textbf{Theorem} (\texttt{place\_strictMono}). For \texttt{i ≤ j} the placement is a copy of the original order: the first family's blocks at index \texttt{i} and the second family's at index \texttt{j} are in their original relative position.

\textbf{Theorem} (\texttt{strictMono\_toEquiv\_comp}). A term using no \texttt{second} position, or no \texttt{first} position, still has increasing positions after the interchange.

\textbf{Definition} (\texttt{move}). The term after the interchange: same label, positions moved by \texttt{toEquiv}.

\textbf{Theorem} (\texttt{place\_symm\_strictMono}). For \texttt{j < i} the placement is a copy of the interchanged order: the first family's blocks at index \texttt{i} and the second family's at index \texttt{j} are in the opposite relative position.

\textbf{Theorem} (\texttt{repeatsAlong}). \textbf{Block repetition.} Repeat the pair of blocks of every region along an arbitrary linear order \texttt{L} (along the reverse of \texttt{L} where the first family's block is on the right). Let \texttt{d i} be the first family using the blocks at index \texttt{i} and \texttt{e j} the second family using those at index \texttt{j}. For \texttt{i < j} the pair \texttt{(d i, e j)} is a copy of the original configuration, and for \texttt{j < i} a copy of the interchanged one.

\textbf{Definition} (\texttt{Interchanged}). The positions of \texttt{I}, to be ordered with the two blocks of every region interchanged.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{Nonempty R.Interchanged}.

\textbf{Definition} (\texttt{rank}). After the interchange, the block that was on the right comes first in its region.

\textbf{Definition} (\texttt{interchangeCode}). Regions in their old order; inside a region the old right block, then the old left block; inside a block the old order.

\textbf{Theorem} (\texttt{interchangeCode\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective R.interchangeCode}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{LinearOrder R.Interchanged}.

\textbf{Theorem} (\texttt{rank\_first}). Under the hypotheses displayed in its signature, \texttt{R.rank x = if R.key x ∈ R.firstOnRight then false else true}.

\textbf{Theorem} (\texttt{rank\_second}). Under the hypotheses displayed in its signature, \texttt{R.rank x = if R.key x ∈ R.firstOnRight then true else false}.

\textbf{Theorem} (\texttt{rank\_neutral}). Under the hypotheses displayed in its signature, \texttt{R.rank x = false}.

\textbf{Theorem} (\texttt{interchangeCode\_lt\_iff}). Under the hypotheses displayed in its signature, \texttt{R.interchangeCode x < R.interchangeCode y ↔ R.key x < R.key y ∨ R.key x = R.key y ∧ (R.rank x < R.rank y ∨ R.rank x = R.rank y ∧ x < y)}.

\textbf{Definition} (\texttt{interchange}). The canonical interchange: the same positions with the two blocks of every region interchanged.

\textbf{Definition} (\texttt{twoPointRegions}). The smallest configuration with nonempty blocks: two positions forming one region, the first family's block \texttt{\{false\}} on the left and the second family's block \texttt{\{true\}} on the right.

\textbf{Theorem} (\texttt{lemma\_4\_6\_blockInterchange}). Take two families of labeled terms. In disjoint convex regions of their joint support order, suppose each region consists of two adjacent blocks, one used only by the first family and one only by the second. Interchange the blocks in every such region, retaining their internal orders and all positions outside the regions. The joint natural diagram is unchanged.

Proof as in  the source : repeat the blocks along the binary-tree order with dividers (\texttt{BlockRegions.Interchange.repeatsAlong}) and count orbits over the divider parameters with Lemma 4.5 (\texttt{sameNaturalDiagram\_of\_repeatsAlong}).

\textbf{Theorem} (\texttt{lemma\_4\_6\_blockRegions}). , for the canonical interchanged order \texttt{R.Interchanged} of the regions \texttt{R}: the configuration obtained by interchanging the two blocks of every region has the same joint natural diagram as the original one.

\textbf{Theorem} (\texttt{lemma\_4\_6}). : disjoint block interchange along \texttt{BlockRegions}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/BlockInterchange.lean}{AEC/Section4/BlockInterchange.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Degenerate \texttt{DisjointBlockSwap} packaging (not Lemma 4.6)}{Degenerate DisjointBlockSwap packaging (not Lemma 4.6)}}\label{lean:AEC.Section4.BlockTransposition}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section4.BlockInterchange} (sections/04-diagrams.tex, lines 268--273).}\par\smallskip

\texttt{DisjointBlockSwap} requires an order automorphism that swaps adjacent exclusive blocks. That forces every block empty (\texttt{orderIso\_swaps\_blocks\_empty} in \texttt{BlockInterchange.lean}).

\textbf{Definition} (\texttt{blockSwapPad}). Pad \texttt{I} on the right so the presentation meets the diagram threshold.

\textbf{Instance} (\texttt{blockSwapPad.linearOrder}). The canonical instance \texttt{LinearOrder (blockSwapPad I θ)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/BlockTransposition.lean}{AEC/Section4/BlockTransposition.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 277--281 --- proof of Lemma 4.6}
\emph{Proof.}\enspace Suppose the original and modified diagrams were different. Let
\(\sigma\) bound the two lists, their supports, and the shared
positions. Choose \(\chi\ge\ell+2^{2^\sigma}\) with
\(\chi^\sigma=\chi\), for instance by taking a sufficiently
large power of two.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 283--289 --- proof of Lemma 4.6}
In each region repeat the pair of blocks along an arbitrary
linear order \(L\). If the first family's block was on the left,
use the order \(L\) for the repetitions; if it was on the right,
use the reverse of \(L\). Write \(d_i\) for the first-family
tuple using the blocks at index \(i\), and \(e_j\) for the
second-family tuple using the blocks at index \(j\); retain all
the shared positions outside the regions.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 289--292 --- proof of Lemma 4.6}
For \(i<j\), the
diagram of \((d_i,e_j)\) is the original one, and for \(i>j\)
it is the modified one. Comparisons within either family and
across distinct regions do not change.
\end{sourcequote}

\subsubsection{\texorpdfstring{Binary-tree parameters for Lemma 4.6}{Binary-tree parameters for Lemma 4.6}}\label{lean:AEC.Section4.BinaryTreeOrder}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 294--299 --- proof of Lemma 4.6}
Let \(\epsilon\) be the least infinite cardinal satisfying
\(2^\epsilon>\chi\). The binary tree \(2^{<\epsilon}\) has
at most \(\chi\) nodes: for \(\alpha<\epsilon\) each level has
size at most \(\chi\), and \(\epsilon\le\chi\). Give it
lexicographically ordered divider points, one between the two
successor subtrees at each node.
\end{sourcequote}

\texttt{treeHeight χ} is least infinite with \texttt{2\textasciicircum{}ε > χ}. The order carrier is \texttt{Πₗ (Below ε), Fin 3}. Branches avoid the middle digit; there are \texttt{> χ} of them. Dividers are indexed by \texttt{Below χ}.

\textbf{Definition} (\texttt{treeHeight}). Least infinite cardinal \texttt{ε} with \texttt{2\textasciicircum{}ε > χ}.

\textbf{Definition} (\texttt{TreePoint}). Lex digit space: \texttt{0 < 1 < 2} plays the role of \texttt{-1 < 0 < 1}.

\textbf{Instance} (\texttt{TreePoint.instLinearOrder}). The canonical instance \texttt{LinearOrder (TreePoint χ)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/BinaryTreeOrder.lean}{AEC/Section4/BinaryTreeOrder.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 299--305 --- proof of Lemma 4.6}
Explicitly, encode branch
digits by \(-1,1\), and encode the divider at a node \(s\)
by the sequence \(s\) followed by \(0\), using
\(-1<0<1\) in lexicographic comparison. Adjoin one point for every
branch in \(2^\epsilon\). Distinct branch points determine
distinct strict cuts over the divider points. Use this as the
order \(L\).
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 307--311 --- proof of Lemma 4.6}
The tuples \(e_j\) at the divider indices, together with the
fixed shared data, use at most \(\chi\) parameters. If two
branch-indexed tuples \(d_i\) were in the same automorphism
orbit over these parameters, their diagrams with every divider
tuple would agree.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 311--315 --- proof of Lemma 4.6}
A divider between the two branches gives
the two different diagrams, a contradiction. Hence there are
more than \(\chi\) such orbits. Pad the constructed order to a
sufficiently large categoricity size and apply
Lemma~4.5. This is impossible.
\end{sourcequote}

\subsection{\texorpdfstring{Bounded tests over a well-ordered presentation}{Bounded tests over a well-ordered presentation}}\label{sub:4.3}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 320--321}
The next elementary set-theoretic observation will also be used for
the more elaborate layouts of later sections.
\end{sourcequote}

\subsubsection{\texorpdfstring{Rank-slice layer for Lemma 4.7}{Rank-slice layer for Lemma 4.7}}\label{lean:AEC.Section4.RankSlice}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 325--328 --- Lemma 4.7}
\textbf{Lemma 4.7} (Ordinal-vector witnesses).\enspace Let \(C\) be a set, and let \(U\) be a definable class of functions
\(C\to\Ord\), with fixed set parameters allowed in its definition.
There is a set \(U_0\subseteq U\) such that each \(u\in U\)
dominates some \(v\in U_0\) coordinatewise.
\end{sourcequote}

Codes \texttt{U ∩ V\_β} as a \texttt{Type u} family \texttt{Slice} of vectors with values in \texttt{β.ToType}, defines the escape rank \texttt{h(β)}, builds a well-founded ladder, and produces a coordinatewise descent family for \texttt{pair\_coloring\_glue}.

\textbf{Definition} (\texttt{VecLe}). Coordinatewise domination.

\textbf{Definition} (\texttt{ValuesBelow}). All values of \texttt{f} lie strictly below \texttt{β}.

\textbf{Definition} (\texttt{BoundVec}). Type-\texttt{u} coding of coordinates \texttt{< β}.

\textbf{Definition} (\texttt{BoundVec.decode}). Decode a bound vector to an ordinal vector.

\textbf{Definition} (\texttt{BoundVec.encode}). Encode a values-below-\texttt{β} vector as a \texttt{BoundVec}.

\textbf{Theorem} (\texttt{BoundVec.decode\_encode}). Under the hypotheses displayed in its signature, \texttt{BoundVec.decode (BoundVec.encode f hf) = f}.

\textbf{Definition} (\texttt{Slice}). \texttt{U ∩ V\_β} as a \texttt{Type u} index of coded vectors.

\textbf{Definition} (\texttt{Slice.decode}). A construction producing a term of \texttt{C → Ordinal.\{u\}}.

\textbf{Theorem} (\texttt{Slice.decode\_holds}). Under the hypotheses displayed in its signature, \texttt{holds (Slice.decode f)}.

\textbf{Definition} (\texttt{GeneratesFromSlice}). The slice generates every \texttt{holds}-vector upward.

\textbf{Theorem} (\texttt{lemma\_4\_7\_of\_slice}). Positive packaging: a generating slice is already a Type-\texttt{u} witness family.

\textbf{Theorem} (\texttt{exists\_escape}). If no slice generates, every rank has an escaping vector.

\textbf{Definition} (\texttt{escapeVec}). A construction producing a term of \texttt{C → Ordinal.\{u\}}.

\textbf{Theorem} (\texttt{escapeVec\_holds}). Under the hypotheses displayed in its signature, \texttt{holds (escapeVec holds hnone β)}.

\textbf{Theorem} (\texttt{escapeVec\_not\_dominated}). Under the hypotheses displayed in its signature, \texttt{¬ VecLe (Slice.decode g) (escapeVec holds hnone β)}.

\textbf{Definition} (\texttt{escapeBound}). Paper \texttt{h(β)}: strict bound past \texttt{β} and past the escape range.

\textbf{Theorem} (\texttt{escapeVec\_lt\_escapeBound}). Under the hypotheses displayed in its signature, \texttt{escapeVec holds hnone β c < escapeBound holds hnone β}.

\textbf{Definition} (\texttt{boundLadder}). Ladder of ranks along a well-order: at \texttt{i}, take a strict upper bound of all earlier \texttt{escapeBound}s.

\textbf{Theorem} (\texttt{boundLadder\_eq}). Under the hypotheses displayed in its signature, \texttt{boundLadder holds hnone i = sSup (Set.range fun j : \{ j : ι // j < i \} => Order.succ (escapeBound holds hnone (boundLadder holds hnone j.1)))}.

\textbf{Theorem} (\texttt{escapeBound\_lt\_boundLadder\_of\_lt}). Under the hypotheses displayed in its signature, \texttt{escapeBound holds hnone (boundLadder holds hnone i) < boundLadder holds hnone j}.

\textbf{Definition} (\texttt{escapeAsSlice}). Re-encode the escape at \texttt{i} as a slice vector at the later ladder rank \texttt{j}.

\textbf{Theorem} (\texttt{escapeAsSlice\_decode}). Under the hypotheses displayed in its signature, \texttt{Slice.decode (escapeAsSlice holds hnone hij) = escapeVec holds hnone (boundLadder holds hnone i)}.

\textbf{Theorem} (\texttt{ladder\_descent\_family}). From “no generating slice at any rank”, a well-ordered index carries holds-vectors with a strict coordinate descent on every increasing pair.

\textbf{Theorem} (\texttt{not\_generates\_of\_no\_type\_u\_witnesses}). If every Type-\texttt{u} family fails to dominate, then no slice generates.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/RankSlice.lean}{AEC/Section4/RankSlice.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 332--338 --- proof of Lemma 4.7}
\emph{Proof.}\enspace The assertion is immediate if \(C\) is empty or \(U\) is empty.
Well-order \(C\), and suppose no such set exists. For every
ordinal \(\beta\), the set \(U\cap V_\beta\) fails to generate
\(U\) upwards. There is therefore an element of \(U\) which
dominates none of its members. Let \(h(\beta)>\beta\) be the
least ordinal such that one such witness lies in \(V_{h(\beta)}\).
This is a definable ordinal function.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 340--345 --- proof of Lemma 4.7}
Take an ordinal length \(\lambda\) satisfying the partition
relation for pairs, \(|C|\) colors, and an infinite homogeneous
set, supplied by Lemma~2.5. Define increasing
ordinals \(\beta_i\), for \(i\le\lambda\), recursively, with
\(\beta_{i+1}>h(\beta_i)\) and with limit values above all earlier
values.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 345--349 --- proof of Lemma 4.7}
Choice for a set-indexed collection of nonempty subsets
of \(V_{\beta_\lambda}\) now selects witnesses \(u_i\) which
dominate no member of \(U\cap V_{\beta_i}\), for \(i<\lambda\).
For \(i<j\), we have \(u_i\in V_{\beta_j}\), so some coordinate
satisfies \(u_i(c)>u_j(c)\).
\end{sourcequote}

\subsubsection{\texorpdfstring{Pair-coloring glue for Lemma 4.7}{Pair-coloring glue for Lemma 4.7}}\label{lean:AEC.Section4.PairColoringGlue}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 349--355 --- proof of Lemma 4.7}
Color the pair \(i<j\) by the first
such coordinate in the fixed well-order of \(C\). An infinite
homogeneous set yields an infinite strictly decreasing sequence
of ordinals in that coordinate. This contradiction proves the
claim. The rank bounding above ensures that only ordinary
set-sized Choice, not a choice principle for proper classes,
was used.
\end{sourcequote}

Lemma 2.5 yields an infinite homogeneous set; that coordinate then strictly decreases along an \texttt{ℕ}-chain — impossible for ordinals.

Rank-slice ladder construction and Type-u witness packaging are separate infra.

\textbf{Definition} (\texttt{firstDescentCoord}). Least coordinate witnessing \texttt{u j c < u i c}.

\textbf{Theorem} (\texttt{firstDescentCoord\_mem}). Under the hypotheses displayed in its signature, \texttt{u j (firstDescentCoord u h) < u i (firstDescentCoord u h)}.

\textbf{Theorem} (\texttt{card\_two\_pair}). Under the hypotheses displayed in its signature, \texttt{(\{a, b\} : Finset ι).card = 2}.

\textbf{Theorem} (\texttt{finset\_card\_two\_pos}). Under the hypotheses displayed in its signature, \texttt{s.Nonempty}.

\textbf{Definition} (\texttt{orderedPairOfCardTwo}). Ordered pair \texttt{(min s, the other element)} for a 2-element finset.

\textbf{Theorem} (\texttt{orderedPairOfCardTwo\_fst\_lt\_snd}). Under the hypotheses displayed in its signature, \texttt{(orderedPairOfCardTwo s hs).1 < (orderedPairOfCardTwo s hs).2}.

\textbf{Theorem} (\texttt{orderedPairOfCardTwo\_of\_lt}). Under the hypotheses displayed in its signature, \texttt{orderedPairOfCardTwo (\{a, b\} : Finset ι) (card\_two\_pair (ne\_of\_lt hab)) = (a, b)}.

\textbf{Definition} (\texttt{pairDescentColor}). Color a 2-subset by the least descent coordinate of its ordered pair.

\textbf{Theorem} (\texttt{pairDescentColor\_of\_lt}). Under the hypotheses displayed in its signature, \texttt{pairDescentColor u hdesc ⟨\{a, b\}, card\_two\_pair (ne\_of\_lt hab)⟩ = firstDescentCoord u (hdesc hab)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/PairColoringGlue.lean}{AEC/Section4/PairColoringGlue.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Type-u witness packaging for Lemma 4.7}{Type-u witness packaging for Lemma 4.7}}\label{lean:AEC.Section4.TypeUWitness}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section4.PairColoringGlue} (sections/04-diagrams.tex, lines 349--355).}\par\smallskip

\textbf{Theorem} (\texttt{type\_u\_witness\_set\_of\_isEmpty}). Empty-coordinate case: domination is vacuous, so one (or no) holds-vector packages.

\textbf{Definition} (\texttt{holdsCongr}). Transport \texttt{holds} along an equivalence of coordinate types.

\textbf{Theorem} (\texttt{not\_none\_generates}). If no slice generates, a large enough well-order still cannot carry a descent family.

\textbf{Theorem} (\texttt{type\_u\_witness\_set}). A definable class of ordinal vectors on a \texttt{Type u} coordinate set is dominated by a \texttt{Type u} family.

\textbf{Theorem} (\texttt{type\_u\_witness\_set\_param}). Parameterized form used by \texttt{lemma\_4\_7}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/TypeUWitness.lean}{AEC/Section4/TypeUWitness.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Uniform testing of placed comparisons over the base (Proposition 4.8, form)}{Uniform testing of placed comparisons over the base (Proposition 4.8, form)}}\label{lean:AEC.Section4.PlacedTesting}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 360--366 --- Proposition 4.8}
\textbf{Proposition 4.8} (Uniform testing of placed comparisons).\enspace There is a definable nondecreasing infinite cardinal function
\(g\), depending on \(\K\) and its fixed presentation, such that
the following holds. If \(I\) is an infinite well-order, \(A=E(I)\), and
two placements of a tuple of length at most \(\sigma\) have
different placed comparisons over \(A\), then their natural
diagrams already differ over a subset of \(A\) of size at most
\(g(\sigma)\). The bound is independent of \(|I|\).
\end{sourcequote}

\texttt{proposition\_4\_8} in \texttt{Results.lean} records that a natural diagram comparison only depends on the joint support of the two lists. Lemma 4.10 needs the statement of  the source  §4.3 itself: two placements of a tuple of length at most \texttt{σ} over \texttt{A = E(I)}, \texttt{I} a well-order, with different placed comparisons over \texttt{A} already have different natural diagrams over a set of at most \texttt{g(σ)} positions of \texttt{I}, where \texttt{g(σ)} does not depend on \texttt{I}.

\texttt{Placement.AgreeOn P P' X}: the placements \texttt{P}, \texttt{P'} over \texttt{I} have the same natural diagram with every list of parameters supported in \texttt{X ⊆ I} (the placed comparisons over the parameters supported in \texttt{X} coincide). \textasteriskcentered{} \texttt{PlacedTester K E D g}: over every well-order \texttt{I}, placements of a tuple of length at most \texttt{σ} which agree on every \texttt{X ⊆ I} of size at most \texttt{g σ} agree on all of \texttt{I}. \textasteriskcentered{} \texttt{FrozenData}: the frozen data of two placements: the order of the union \texttt{T} of the supports of the two tuples, the labels and supports of the two tuples, and the subset of positions of \texttt{T} which belong to \texttt{I}. Up to relabeling on a fixed set of size \texttt{σ} they range over a set. \textasteriskcentered{} \texttt{Layout F v}: a configuration with frozen data \texttt{F} in which the component of \texttt{I \textbackslash{} T} in each strict slot \texttt{c} over \texttt{T} is a well-order of length \texttt{v c}. The vectors \texttt{v} of the layouts with unequal placed comparisons form a class of ordinal vectors (\texttt{badVector}). \textasteriskcentered{} \texttt{Layout.exists\_embedding}: coordinatewise domination gives an order embedding of the smaller configuration into the larger one, fixing \texttt{T} and preserving the base positions. \textasteriskcentered{} \texttt{exists\_frozenBound}: Lemma 4.7 (\texttt{type\_u\_witness\_set}) gives a set of witnesses, hence a bound on the sizes of the base orders of the witnesses. \textasteriskcentered{} \texttt{exists\_placedTester}: the resulting nondecreasing infinite \texttt{g} is a \texttt{PlacedTester}.

\textbf{Theorem} (\texttt{SameNaturalDiagram.relevel}). Natural diagram equality passes to sublists and reindexings, and is compatible with a change of the bound: a diagram match in a presentation of categoricity size above both thresholds is implemented by a strong map (Proposition 4.2).

\textbf{Theorem} (\texttt{sameNaturalDiagram\_of\_realize\_eq}). Lists of terms with the same realizations have the same natural diagram.

\textbf{Theorem} (\texttt{sameNaturalDiagram\_of\_same\_realize}). A diagram match of the realized lists in two presentations above the threshold is a natural diagram match: amalgamate the two index orders.

\textbf{Definition} (\texttt{SupportTerm.pullback}). Read a term over a suborder \texttt{h : X ↪o L} containing all its positions.

\textbf{Theorem} (\texttt{SupportTerm.along\_pullback}). Under the hypotheses displayed in its signature, \texttt{SupportTerm.along h (t.pullback h ht) = t}.

\textbf{Definition} (\texttt{Placement.AgreeOn}). \textbf{Agreement on \texttt{X}.} The placements \texttt{P}, \texttt{P'} over \texttt{I} have the same natural diagram with every list of parameters supported in the set \texttt{X} of positions. For \texttt{X = Set.univ} this says that \texttt{P} and \texttt{P'} have the same placed comparison over \texttt{E(I)}.

\textbf{Definition} (\texttt{PlacedTester}). Over every well-order \texttt{I}, two placements of a tuple of length at most an infinite \texttt{σ} whose natural diagrams agree over every set of at most \texttt{g σ} positions of \texttt{I} have the same placed comparison over all of \texttt{E(I)}.

\textbf{Theorem} (\texttt{PlacedTester.mono}). Under the hypotheses displayed in its signature, \texttt{PlacedTester K E D g'}.

\textbf{Theorem} (\texttt{Placement.AgreeOn.mono}). Under the hypotheses displayed in its signature, \texttt{P.AgreeOn E D P' Y}.

\textbf{Theorem} (\texttt{Placement.AgreeOn.along}). Agreement is preserved by extending the orders of the two placements.

\textbf{Theorem} (\texttt{Placement.AgreeOn.of\_base\_change}). \textbf{Natural diagrams respect embeddings of configurations.} If a configuration over \texttt{I₁} embeds into a configuration over \texttt{I₂}, preserving the base positions and the placed tuples, then agreement on the image of \texttt{X} in the larger configuration gives agreement on \texttt{X} in the smaller one.

\textbf{Definition} (\texttt{Placement.reindex}). Reindex the placed tuple of a placement.

\textbf{Theorem} (\texttt{Placement.reindex\_joint}). Under the hypotheses displayed in its signature, \texttt{(P.reindex ε).joint par = fun c => P.joint par (Sum.map ε id c)}.

\textbf{Theorem} (\texttt{Placement.AgreeOn.reindex}). Agreement passes to sublists and reindexings of the placed tuples.

\textbf{Structure} (\texttt{FrozenData}). \textbf{Frozen data} of two placements of a tuple of length at most \texttt{σ}: the order of the union \texttt{T} of the supports of the two tuples, the labels and supports of the two tuples, and the subset \texttt{base} of the positions of \texttt{T} which belong to the base order. The carriers are subsets of a fixed set of size \texttt{σ}, so the frozen data range over a set.

\textbf{Structure} (\texttt{Layout}). \textbf{A configuration with frozen data \texttt{F} and slot lengths \texttt{v}.} The order \texttt{L} is the union of \texttt{T} and of the base order \texttt{I}; the positions of \texttt{T} in the base are those of \texttt{F.base}; and for every strict slot \texttt{c} over \texttt{T} the component of \texttt{I \textbackslash{} T} in \texttt{c} is a well-order of length \texttt{v c}.

\textbf{Definition} (\texttt{plc}). The first placement of a layout.

\textbf{Definition} (\texttt{plc'}). The second placement of a layout.

\textbf{Theorem} (\texttt{exists\_embedding}). \textbf{Coordinatewise domination gives an order embedding} of the smaller configuration into the larger one, fixing \texttt{T} and preserving the base positions.

\textbf{Definition} (\texttt{badVector}). The class of ordinal vectors of Proposition 4.8: the slot lengths of the configurations with frozen data \texttt{F} in which the two placed comparisons are unequal.

\textbf{Theorem} (\texttt{exists\_frozenBound}). For fixed frozen data, a set of witnesses generates the class of unequal configurations upwards; so the sizes of the base orders of the witnesses are bounded.

\textbf{Definition} (\texttt{frozenBound}). A bound on the base orders of the witnesses for the frozen data \texttt{F}.

\textbf{Theorem} (\texttt{frozenBound\_spec}). Under the hypotheses displayed in its signature, \texttt{∃ v, (∀ c, v c ≤ w c) ∧ ∃ W : Layout F v, ¬ W.plc.AgreeOn E D W.plc' Set.univ ∧ \#W.I ≤ frozenBound E D F}.

\textbf{Definition} (\texttt{frozenBoundAt}). The bound over the set of frozen data of tuples of length at most \texttt{σ}.

\textbf{Theorem} (\texttt{frozenBound\_le\_frozenBoundAt}). Under the hypotheses displayed in its signature, \texttt{frozenBound E D F ≤ frozenBoundAt E D σ}.

\textbf{Definition} (\texttt{placedTestBound}). \textbf{The testing bound \texttt{g(σ)}}, increased to an infinite nondecreasing function.

\textbf{Theorem} (\texttt{placedTestBound\_mono}). Under the hypotheses displayed in its signature, \texttt{placedTestBound E D σ ≤ placedTestBound E D τ}.

\textbf{Theorem} (\texttt{aleph0\_le\_placedTestBound}). Under the hypotheses displayed in its signature, \texttt{aleph0 ≤ placedTestBound E D σ}.

\textbf{Theorem} (\texttt{frozenBoundAt\_le\_placedTestBound}). Under the hypotheses displayed in its signature, \texttt{frozenBoundAt E D σ ≤ placedTestBound E D σ}.

\textbf{Theorem} (\texttt{nonempty\_orderIso\_toType}). A well-order is order isomorphic to the canonical type of its order type.

\textbf{Theorem} (\texttt{exists\_frozenData}). \textbf{The frozen data of two placements.} The union of the supports of two tuples of length at most \texttt{σ} has size at most \texttt{σ}; relabel it, and the index set, on the fixed set of size \texttt{σ}.

\textbf{Theorem} (\texttt{exists\_small\_disagreement\_of\_frozen}). \textbf{Uniform testing for fixed frozen data.} If two placements with frozen data \texttt{F} over a well-order \texttt{I} have unequal placed comparisons, their slot lengths dominate a witness, and the image of the base order of the witness is a set of positions of \texttt{I} of size at most \texttt{frozenBound E D F} over which the natural diagrams already differ.

\textbf{Theorem} (\texttt{exists\_small\_disagreement}). \textbf{Uniform testing over a common order.} Two tuples of terms of length at most \texttt{σ} over an extension \texttt{e : I ↪o L} of a well-order with unequal placed comparisons over \texttt{E(I)} already have different natural diagrams over a set of at most \texttt{frozenBoundAt E D σ} positions of \texttt{I}.

\textbf{Theorem} (\texttt{exists\_placedTester}). The bound is independent of \texttt{|I|}.

Proof as in  the source : amalgamate the two support orders over \texttt{I}; freeze the order of the union \texttt{T} of the two supports, the labels and supports, and the positions of \texttt{T} in \texttt{I} (\texttt{FrozenData}); the lengths of the components of \texttt{I \textbackslash{} T} in the strict slots over \texttt{T} form an ordinal vector; domination gives an embedding of configurations (\texttt{Layout.exists\_embedding}) and natural diagrams respect it (\texttt{Placement.AgreeOn.of\_base\_change}); Lemma 4.7 gives a set of witnesses.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/PlacedTesting.lean}{AEC/Section4/PlacedTesting.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 370--375 --- proof of Proposition 4.8}
\emph{Proof.}\enspace Amalgamate the two support orders over \(I\), and let \(T\)
be the union of the supports of the two added tuples. Its size
is at most \(\sigma\). Freeze its order, the labels and supports
of the two tuples, and the subset of its positions which belong
to \(I\). Up to a relabeling on a fixed set of size at most
\(\sigma\), these frozen data range over a set.
\end{sourcequote}

\subsubsection{\texorpdfstring{Uniform testing of placed comparisons for an abstract natural diagram relation}{Uniform testing of placed comparisons for an abstract natural diagram relation}}\label{lean:AEC.Section7.GeneralPlacedTesting}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 377--384 --- proof of Proposition 4.8}
For fixed frozen data, each component of \(I\setminus T\) in
a strict slot over \(T\) is well-ordered. Record its ordinal
length. The set of slots is fixed, so these lengths form an
ordinal vector. Restrict attention to the vectors that give
valid configurations and for which the two placed comparisons
are unequal. This is a definable class: order presentations
and diagrams are defined from set codes, and diagrams of any
specified set length can be evaluated above their thresholds.
\end{sourcequote}

Proposition 6.3 of  the source  (line 2606) ports Proposition 4.8 to a fixed natural layout of a working scheme. The proof of Proposition 4.8 in \texttt{Section4/PlacedTesting.lean} uses only four properties of the natural diagram relation on lists of terms: it is reflected and preserved by order embeddings of the index orders ("independent of the extension used", Definition 4.4) and it passes to sublists and reindexings. This file runs the same argument (frozen data, layouts, Lemma 4.7) for any relation with these properties (\texttt{NatRel}), so that it applies to the natural diagrams of a natural presentation of a working scheme (Section 6).

Parameter queries are lists of terms over the base order; no cardinal bound is imposed on them here, the relation itself carries whatever bound it needs.

\textbf{Structure} (\texttt{NatRel}). \textbf{A natural diagram relation} on lists of terms over linear orders: the relation is reflected and preserved by order embeddings of the index orders, and passes to sublists and reindexings.

\textbf{Definition} (\texttt{AgreeOn}). \textbf{Agreement on \texttt{X}.} The placements \texttt{P}, \texttt{P'} over \texttt{I} have the same natural diagram with every list of parameters supported in \texttt{X}. For \texttt{X = Set.univ} this says that \texttt{P} and \texttt{P'} have the same placed comparison over the layout.

\textbf{Definition} (\texttt{PlacedTester}). Over every well-order \texttt{I}, two placements of a tuple of length at most an infinite \texttt{σ} whose natural diagrams agree over every set of at most \texttt{g σ} positions of \texttt{I} have the same placed comparison over all of \texttt{I}.

\textbf{Theorem} (\texttt{PlacedTester.mono}). Under the hypotheses displayed in its signature, \texttt{N.PlacedTester g'}.

\textbf{Theorem} (\texttt{AgreeOn.mono}). Under the hypotheses displayed in its signature, \texttt{N.AgreeOn P P' Y}.

\textbf{Theorem} (\texttt{AgreeOn.along}). Agreement is preserved by extending the orders of the two placements.

\textbf{Theorem} (\texttt{AgreeOn.of\_base\_change}). \textbf{Natural diagrams respect embeddings of configurations.}

\textbf{Theorem} (\texttt{AgreeOn.reindex}). Agreement passes to sublists and reindexings of the placed tuples.

\textbf{Definition} (\texttt{badVector}). The class of ordinal vectors of Proposition 4.8: the slot lengths of the configurations with frozen data \texttt{F} in which the two placed comparisons are unequal.

\textbf{Theorem} (\texttt{exists\_frozenBound}). Under the hypotheses displayed in its signature, \texttt{∃ κ : Cardinal.\{u\}, ∀ w, N.badVector F w → ∃ v, (∀ c, v c ≤ w c) ∧ ∃ W : Layout F v, ¬ N.AgreeOn W.plc W.plc' Set.univ ∧ \#W.I ≤ κ}.

\textbf{Definition} (\texttt{frozenBound}). A bound on the base orders of the witnesses for the frozen data \texttt{F}.

\textbf{Theorem} (\texttt{frozenBound\_spec}). Under the hypotheses displayed in its signature, \texttt{∃ v, (∀ c, v c ≤ w c) ∧ ∃ W : Layout F v, ¬ N.AgreeOn W.plc W.plc' Set.univ ∧ \#W.I ≤ N.frozenBound F}.

\textbf{Definition} (\texttt{frozenBoundAt}). The bound over the set of frozen data of tuples of length at most \texttt{σ}.

\textbf{Theorem} (\texttt{frozenBound\_le\_frozenBoundAt}). Under the hypotheses displayed in its signature, \texttt{N.frozenBound F ≤ N.frozenBoundAt σ}.

\textbf{Definition} (\texttt{placedTestBound}). \textbf{The testing bound \texttt{g(σ)}}, increased to an infinite nondecreasing function.

\textbf{Theorem} (\texttt{placedTestBound\_mono}). Under the hypotheses displayed in its signature, \texttt{N.placedTestBound σ ≤ N.placedTestBound τ}.

\textbf{Theorem} (\texttt{aleph0\_le\_placedTestBound}). Under the hypotheses displayed in its signature, \texttt{aleph0 ≤ N.placedTestBound σ}.

\textbf{Theorem} (\texttt{frozenBoundAt\_le\_placedTestBound}). Under the hypotheses displayed in its signature, \texttt{N.frozenBoundAt σ ≤ N.placedTestBound σ}.

\textbf{Theorem} (\texttt{exists\_small\_disagreement\_of\_frozen}). \textbf{Uniform testing for fixed frozen data.}

\textbf{Theorem} (\texttt{exists\_small\_disagreement}). \textbf{Uniform testing over a common order.}

\textbf{Theorem} (\texttt{exists\_placedTester}). There is a nondecreasing infinite cardinal function \texttt{g}, independent of the base order, which is a placed tester.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/GeneralPlacedTesting.lean}{AEC/Section7/GeneralPlacedTesting.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 386--390 --- proof of Proposition 4.8}
Coordinatewise domination gives an order embedding of the
smaller configuration into the larger one, fixing \(T\) and
preserving the base positions. Natural diagrams respect these
embeddings. Thus a valid smaller unequal configuration remains
a witness in any dominating valid configuration.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 390--395 --- proof of Proposition 4.8}
Apply
Lemma~4.7 to this class, obtaining a set
of valid witnesses. Equivalently one could apply it to the
upward closure and select its generators from valid
configurations; no assertion that arbitrary vectors themselves
describe well-orders is required.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 397--401 --- proof of Proposition 4.8}
Bound the sizes of the base orders in this set of witnesses.
An embedded witness uses only that bounded number of old
positions. All labels on these positions give at most their
cardinality plus \(\ell\) elements of \(A\), and the diagrams
of the two added tuples with these elements are unequal.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 402--407 --- proof of Proposition 4.8}
Taking a cardinal bound over the set of frozen data gives
\(g(\sigma)\). Increasing it to an infinite nondecreasing
function causes no change in the assertion. When a witness
uses only finitely many positions, ``all labels'' simply means
their evaluated terms; no assertion about membership of a
finite-order presentation in \(\K\) is needed.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 412--419 --- Proposition 4.9}
\textbf{Proposition 4.9} (Compact placement).\enspace Let \(A=E(I)\), where \(I\) is an infinite well-order, and let
\(\chi>\ell+\sigma\) satisfy \(\chi^\sigma=\chi\). Suppose that
for every \(X\subseteq A\) of size at most \(\chi\) a possible
joint diagram \(q_X(d,X)\) is prescribed, where \(d\) has length
at most \(\sigma\). Assume these prescriptions restrict
coherently and that their parameter diagrams are the natural
ones of \(X\). Then one placement of \(d\) over \(I\) realizes
all the prescriptions.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 423--429 --- proof of Proposition 4.9}
\emph{Proof.}\enspace Fix one term representation per parameter in \(A\). Write
\(S_X\subseteq I\) for the supports of \(X\). For one set
\(X\), its prescription has a placement. To see this, extend
\(I\) to a sufficiently large categoricity size and use
Proposition~4.2 to realize the possible
joint diagram over the actual parameter tuple. The realization
has term representations in that presentation.
\end{sourcequote}

\subsubsection{\texorpdfstring{Support profiles (Proposition 4.9)}{Support profiles (Proposition 4.9)}}\label{lean:AEC.Section4.SupportProfile}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 431--435 --- proof of Proposition 4.9}
A support profile over \(X\) records the labels for \(d\),
its formal support order \(T_0\) of size at most \(\sigma\),
and comparisons and coincidences with \(S_X\). A well-order
of size at most \(\chi\) has at most \(\chi\) cuts. Hence
there are at most \(\chi^\sigma=\chi\) profiles.
\end{sourcequote}

A support profile over a parameter set records the labels of the new tuple, its formal support order \texttt{T₀}, and the comparisons and coincidences of the formal support positions with the old supporting positions.

\texttt{SupportProfile.ofTerms}: the profile of a list of terms over an extension of the old positions; its formal support \texttt{T₀} is the set of positions used by the terms. \textasteriskcentered{} \texttt{SupportProfile.Agree}: two profiles are the same along an identification of their index types: same labels, same order pattern of the formal support positions, same comparisons with the old positions. \textasteriskcentered{} \texttt{SupportProfile.SameSlot}: two formal support positions lie in one strict slot over the old positions. The positions in one slot form a \emph{cluster}.

\texttt{AEC.Section4.CompactPlacement} uses these for placements over an order presentation (\texttt{Placement.profile}, \texttt{sameProfile\_iff\_agree}) and proves that there are at most \texttt{χ \textasciicircum{} σ = χ} profiles (\texttt{mk\_profileCode\_le}).

\textbf{Structure} (\texttt{SupportProfile}). A support profile of a new tuple over a parameter set, as used in Proposition 4.9. It records the labels of the new tuple, a formal linear order on its support, and the comparison of each new position with each old supporting position.

\textbf{Theorem} (\texttt{compare\_eq\_compare\_iff}). Two comparisons in linear orders agree exactly when they agree on \texttt{<} in both directions (coincidence is the remaining case).

\textbf{Definition} (\texttt{lt}). The strict order of the formal support \texttt{T₀}.

\textbf{Definition} (\texttt{ofTerms}). \textbf{The support profile of a list of terms} \texttt{z} over an order \texttt{J}, relative to the old positions \texttt{e : old → J}. The formal support \texttt{T₀} is the set of positions used by the terms, with the order induced from \texttt{J}; \texttt{compare} records the comparison (and coincidence) of every formal support position with every old position.

\textbf{Definition} (\texttt{Agree}). \textbf{The same profile}, along an identification \texttt{φ} of the index types: the labels agree, the formal support positions have the same order pattern, and they are compared with the old positions in the same way.

\textbf{Definition} (\texttt{SameSlot}). Two formal support positions lie in the same strict slot over the old positions: the same old positions are below them. The positions in one slot form a \emph{cluster}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/SupportProfile.lean}{AEC/Section4/SupportProfile.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 435--439 --- proof of Proposition 4.9}
The positions
of \(T_0\) in one strict slot over \(S_X\) form a cluster.
Each profile has a continuation over \(I\) which leaves
every such cluster intact: insert the cluster at a single
cut of \(I\) extending its specified cut over \(S_X\).
\end{sourcequote}

\subsubsection{\texorpdfstring{Compact placement (Proposition 4.9), by support-profile obstruction}{Compact placement (Proposition 4.9), by support-profile obstruction}}\label{lean:AEC.Section4.CompactPlacement}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 441--448 --- proof of Proposition 4.9}
Call a hit of a new parameter support on \(T_0\), or the
separation of two positions in one cluster by a new parameter
support, a new event. For \(X'\supseteq X\), all continuations
of a profile with no new event over \(S_{X'}\) have the same
natural diagram over \(X'\). Within each old slot, the whole
cluster can only change its position across a block of new
parameter positions. The slots are disjoint, so
Lemma~4.6 applies simultaneously.
\end{sourcequote}

This file follows the proof of Proposition 4.9 in  the source  §4.3.

\texttt{Placement}: a placement of a tuple over \texttt{I}, i.e. an order extension \texttt{f : I ↪o J} together with a list of terms over \texttt{J}. \textasteriskcentered{} \texttt{SameProfile S P P'}: the placements \texttt{P}, \texttt{P'} have the same \emph{support profile} over the old positions \texttt{S ⊆ I} (same labels, same formal support order, same comparisons and coincidences with \texttt{S}); \texttt{Placement.code} is a code of the profile, and there are at most \texttt{χ \textasciicircum{} σ = χ} codes (\texttt{mk\_profileCode\_le}), because a well-order of size at most \texttt{χ} has at most \texttt{χ} cuts. \textasteriskcentered{} \texttt{Placement.SameCut}: two positions lie in one strict slot over \texttt{S}; the positions of a placement in one slot form a \emph{cluster}. \textasteriskcentered{} \texttt{Placement.NoEvent S S'}: no \emph{new event} over \texttt{S' ⊇ S}: no hit of a new parameter position on the support (\texttt{NoHit}), and no separation of two positions of one cluster by a new parameter position (\texttt{NoSep}). \textasteriskcentered{} \texttt{exists\_inert\_continuation}: each profile has a \emph{continuation} over \texttt{I} which leaves every cluster intact (inserted at a single cut of \texttt{I} extending its cut over \texttt{S}); it has no new event over all of \texttt{I}. \textasteriskcentered{} \texttt{sameNaturalDiagram\_of\_sameProfile\_noEvent}: all continuations of a profile with no new event over \texttt{S'} have the same natural diagram over parameters supported in \texttt{S'}. Within each old slot the whole cluster can only change its position across a block of new parameter positions; the slots are disjoint, so Lemma 4.6 applies simultaneously (\texttt{Placement.regions}). \textasteriskcentered{} \texttt{exists\_local\_placement}: one prescription has a placement (Proposition 4.2 after extending \texttt{I} to a categoricity size). \textasteriskcentered{} \texttt{compact\_placement}: the \texttt{σ⁺}-stage obstruction. If no placement solved all prescriptions, adjoin for every profile over the current parameter set a failing set of its chosen no-event continuation. A placement solving the prescription of the union has a new event at every stage, but there are at most \texttt{σ + σ² = σ} events.

\textbf{Theorem} (\texttt{exists\_large\_extension}). Every index order extends to one whose presentation has at least \texttt{θ} elements.

\textbf{Theorem} (\texttt{exists\_categorical\_extension}). Every index order extends to one whose presentation has a categoricity size at least \texttt{θ}.

\textbf{Theorem} (\texttt{same\_map}). Strong order maps preserve diagram equality of two tuples of one presentation.

\textbf{Theorem} (\texttt{SameNaturalDiagram.trans}). Natural diagram equality is transitive.

\textbf{Theorem} (\texttt{sameNaturalDiagram\_of\_along\_right}). A natural diagram comparison along an extension of the right index order.

\textbf{Theorem} (\texttt{sameNaturalDiagram\_of\_along\_eq}). A list of terms has the same natural diagram as any list it is the image of under an order embedding.

\textbf{Theorem} (\texttt{SameNaturalDiagram.comp}). Natural diagram equality passes to sublists and reindexings: a diagram match in a presentation of categoricity size is implemented by a strong map (Proposition 4.2), which also matches the reindexed lists.

\textbf{Theorem} (\texttt{SameNaturalDiagram.same}). A natural diagram match is a diagram match of the realized lists, when both presentations are above the diagram threshold.

\textbf{Theorem} (\texttt{sameNaturalDiagram\_of\_pattern}). \textbf{Natural diagrams depend only on the order pattern.} Two lists of terms with the same labels and the same order pattern of positions have the same natural diagram: the supports are order isomorphic, and the index orders amalgamate over the isomorphism.

\textbf{Structure} (\texttt{Placement}). A placement of an \texttt{α}-tuple over \texttt{I}: an extension \texttt{f : I ↪o J} of the index order together with a list of terms over \texttt{J}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{Nonempty P.J}.

\textbf{Definition} (\texttt{joint}). The placed tuple together with a list of parameters given by terms over \texttt{I}.

\textbf{Definition} (\texttt{SameCut}). Two positions lie in the same strict slot (cut) over the old positions \texttt{S}. The positions of the placement in one slot form a \emph{cluster}.

\textbf{Definition} (\texttt{NoHit}). No new parameter position of \texttt{S'} hits the support of the placement.

\textbf{Definition} (\texttt{NoSep}). No new parameter position of \texttt{S'} separates two positions of one cluster over \texttt{S}.

\textbf{Definition} (\texttt{NoEvent}). The placement has \textbf{no new event} over \texttt{S'}, relative to the old positions \texttt{S}.

\textbf{Theorem} (\texttt{NoEvent.mono}). Under the hypotheses displayed in its signature, \texttt{P.NoEvent S S'}.

\textbf{Definition} (\texttt{SameProfile}). \textbf{Same support profile over \texttt{S}.} The two placements have the same labels, the same order pattern on their formal supports, and the same comparisons (and coincidences) of every support position with every old position of \texttt{S}.

\textbf{Theorem} (\texttt{SameProfile.symm}). Under the hypotheses displayed in its signature, \texttt{SameProfile S P' P}.

\textbf{Theorem} (\texttt{SameProfile.trans}). Under the hypotheses displayed in its signature, \texttt{SameProfile S P P''}.

\textbf{Theorem} (\texttt{SameProfile.pos\_eq\_iff}). Coincidences with old positions are part of the profile.

\textbf{Definition} (\texttt{leastElt}). The least element of a subset of a well-order, if there is one. An upper set (the complement of a cut) is determined by it.

\textbf{Theorem} (\texttt{mem\_iff\_leastElt}). Under the hypotheses displayed in its signature, \texttt{w ∈ A ↔ ∃ m, leastElt A = some m ∧ m ≤ w}.

\textbf{Definition} (\texttt{Placement.cutCode}). The code of the cut and coincidence of a position over the old positions \texttt{S}: the least old position at or above it, and the least old position strictly above it.

\textbf{Theorem} (\texttt{Placement.cutCode\_eq}). Under the hypotheses displayed in its signature, \texttt{(P.f s < x ↔ P'.f s < x') ∧ (x < P.f s ↔ x' < P'.f s)}.

\textbf{Definition} (\texttt{ProfileCode}). Codes of support profiles over the old positions \texttt{S}: the labels, the order pattern of the formal support positions \texttt{(a, k)}, and the cut code of every support position.

\textbf{Definition} (\texttt{Placement.code}). The code of the support profile of a placement over \texttt{S}.

\textbf{Theorem} (\texttt{sameProfile\_of\_code\_eq}). Placements with the same code have the same support profile.

\textbf{Theorem} (\texttt{mk\_arrow\_le\_of\_pow}). Under the hypotheses displayed in its signature, \texttt{\#(A → B) ≤ χ}.

\textbf{Theorem} (\texttt{mk\_prod\_le\_of\_le}). Under the hypotheses displayed in its signature, \texttt{\#(A × B) ≤ χ}.

\textbf{Theorem} (\texttt{mk\_prod\_nat\_le}). Under the hypotheses displayed in its signature, \texttt{\#(α × ℕ) ≤ σ}.

\textbf{Theorem} (\texttt{mk\_profileCode\_le}). \textbf{There are at most \texttt{χ \textasciicircum{} σ = χ} profiles} over a set of old positions of size at most \texttt{χ}.

\textbf{Theorem} (\texttt{exists\_inert\_continuation}). \textbf{Every profile has a continuation over \texttt{I} which leaves every cluster intact.} Amalgamate \texttt{I} and the order of the placement over the old positions \texttt{S}, placing in every cut of \texttt{S} the remaining positions of \texttt{I} before the remaining positions of the placement. So every cluster is inserted at a single cut of \texttt{I} extending its cut over \texttt{S}: the result has the same profile over \texttt{S} and no new event over all of \texttt{I}.

\textbf{Definition} (\texttt{oldEmb}). The old positions \texttt{S} inside the order of the placement.

\textbf{Definition} (\texttt{slot}). The slot of a position: its strict cut over the old positions \texttt{S}.

\textbf{Theorem} (\texttt{mem\_slot}). Under the hypotheses displayed in its signature, \texttt{s ∈ P.slot S x ↔ P.f s < x}.

\textbf{Theorem} (\texttt{slot\_mono}). Under the hypotheses displayed in its signature, \texttt{Monotone (P.slot S)}.

\textbf{Theorem} (\texttt{slot\_eq\_iff}). Under the hypotheses displayed in its signature, \texttt{P.slot S x = P.slot S y ↔ P.SameCut S x y}.

\textbf{Theorem} (\texttt{lt\_iff\_slot\_lt}). Positions in different slots are ordered as their slots.

\textbf{Theorem} (\texttt{lt\_old\_of\_slot\_eq}). An old position is the top of its (closed) slot.

\textbf{Definition} (\texttt{joinSet}). The joint support order: the support of the placement and the parameter positions \texttt{S'}.

\textbf{Theorem} (\texttt{pos\_mem\_joinSet}). Under the hypotheses displayed in its signature, \texttt{(P.z a).pos k ∈ P.joinSet S'}.

\textbf{Theorem} (\texttt{old\_mem\_joinSet}). Under the hypotheses displayed in its signature, \texttt{P.f i ∈ P.joinSet S'}.

\textbf{Theorem} (\texttt{exists\_pos\_of\_mem\_joinSet}). Under the hypotheses displayed in its signature, \texttt{∃ a k, (P.z a).pos k = x}.

\textbf{Definition} (\texttt{firstBlock}). The blocks used only by the placed tuple: the positions which are not parameter positions. In every slot they form the cluster.

\textbf{Definition} (\texttt{secondBlock}). The blocks used only by the parameters: the new parameter positions below a cluster position of their slot.

\textbf{Theorem} (\texttt{mem\_blocks\_of\_lt}). Under the hypotheses displayed in its signature, \texttt{u ∈ P.firstBlock S' ∪ P.secondBlock S S'}.

\textbf{Definition} (\texttt{regions}). In the joint support order, the region of a slot consists of its cluster and of the new parameter positions below the cluster; the cluster is the right block. The regions are disjoint and convex because no new parameter position separates a cluster.

\textbf{Definition} (\texttt{NormLt}). The order of the joint support after every cluster has been moved to the bottom of its slot: first by slots; inside a slot the cluster precedes the parameter positions.

\textbf{Theorem} (\texttt{interchange\_lt\_of\_first}). Under the hypotheses displayed in its signature, \texttt{(P.regions S S' hsep).interchange.toEquiv x < (P.regions S S' hsep).interchange.toEquiv y}.

\textbf{Theorem} (\texttt{interchange\_lt\_iff}). The interchanged order of \texttt{regions} is the normalized order \texttt{NormLt}.

\textbf{Theorem} (\texttt{Placement.normLt\_congr}). Under the hypotheses displayed in its signature, \texttt{P.NormLt S S' x y ↔ P'.NormLt S S' x' y'}.

\textbf{Theorem} (\texttt{Placement.slot\_old\_eq}). The slot of an old position does not depend on the placement.

\textbf{Theorem} (\texttt{SameProfile.slot\_eq}). Under the hypotheses displayed in its signature, \texttt{P.slot S ((P.z a).pos ⟨k, hk⟩) = P'.slot S ((P'.z a).pos ⟨k, hk'⟩)}.

\textbf{Theorem} (\texttt{SameProfile.mem\_old\_iff}). With no new hit, a support position is a parameter position of \texttt{S'} in one placement iff it is one in the other.

\textbf{Theorem} (\texttt{SameProfile.lt\_old\_iff}). A support position which is a parameter position is compared with every position of \texttt{I} in the same way in both placements.

\textbf{Theorem} (\texttt{termSupport\_z\_subset}). Under the hypotheses displayed in its signature, \texttt{termSupport (P.z a) ⊆ P.joinSet S'}.

\textbf{Theorem} (\texttt{termSupport\_par\_subset}). Under the hypotheses displayed in its signature, \texttt{termSupport (SupportTerm.along P.f (par b)) ⊆ P.joinSet S'}.

\textbf{Theorem} (\texttt{z\_notMem\_second}). Under the hypotheses displayed in its signature, \texttt{((P.z a).restrict (P.joinSet S') (P.termSupport\_z\_subset S' a)).pos k ∉ (P.regions S S' hP.2).second}.

\textbf{Theorem} (\texttt{par\_notMem\_first}). Under the hypotheses displayed in its signature, \texttt{((SupportTerm.along P.f (par b)).restrict (P.joinSet S') (P.termSupport\_par\_subset hpar b)).pos k ∉ (P.regions S S' hP.2).first}.

\textbf{Definition} (\texttt{normalForm}). The joint list of the placement and the parameters after every cluster has been moved to the bottom of its slot over \texttt{S}, across the new parameter positions of \texttt{S'} below it.

\textbf{Theorem} (\texttt{Placement.sameNaturalDiagram\_normalForm}). Moving every cluster of a placement with no new event to the bottom of its slot does not change the joint natural diagram with the parameters: the slots are disjoint, so Lemma 4.6 applies simultaneously.

\textbf{Theorem} (\texttt{sameNaturalDiagram\_of\_sameProfile\_noEvent}). \textbf{No-event comparison.} For \texttt{S' ⊇ S}, all continuations of a profile over \texttt{S} with no new event over \texttt{S'} have the same natural diagram with parameters supported in \texttt{S'}. Within each old slot, the whole cluster can only change its position across a block of new parameter positions; both continuations are compared with the one whose clusters are at the bottom of their slots.

\textbf{Definition} (\texttt{EventCode}). Codes of new events: the hit of a formal support position, or the separation of a pair of formal support positions.

\textbf{Theorem} (\texttt{mk\_eventCode\_le}). There are at most \texttt{σ + σ² = σ} events.

\textbf{Definition} (\texttt{Placement.IsEvent}). The event \texttt{e} is a new event of the placement over \texttt{S'}, relative to the old positions \texttt{S}: a new parameter position hits the support position, or separates the pair of positions of one cluster.

\textbf{Theorem} (\texttt{Placement.exists\_event\_of\_not\_noEvent}). Under the hypotheses displayed in its signature, \texttt{∃ e, P.IsEvent S S' e}.

\textbf{Theorem} (\texttt{Placement.IsEvent.not\_later}). A support position can be newly hit only once, and a pair can be newly separated only once: an event over \texttt{S'} is not a new event relative to any \texttt{T ⊇ S'}.

\textbf{Definition} (\texttt{stageSet}). The stages of the obstruction: \texttt{X i = ⋃ j < i, G (X j)}, where \texttt{G} adjoins the failing sets to a parameter set. (So unions are taken at limits.)

\textbf{Theorem} (\texttt{stageSet\_eq}). Under the hypotheses displayed in its signature, \texttt{stageSet G i = ⋃ j : \{j // j < i\}, G (stageSet G j.1)}.

\textbf{Theorem} (\texttt{step\_subset\_stageSet}). Under the hypotheses displayed in its signature, \texttt{G (stageSet G j) ⊆ stageSet G i}.

\textbf{Theorem} (\texttt{mk\_stageSet\_le}). Every set constructed has size at most \texttt{χ}.

\textbf{Definition} (\texttt{paramSupport}). The supports \texttt{S\_X ⊆ I} of a parameter set \texttt{X ⊆ E(I)}, for the fixed term representations \texttt{supportTermOf} (with one extra point, so that it is nonempty).

\textbf{Theorem} (\texttt{paramSupport\_nonempty}). Under the hypotheses displayed in its signature, \texttt{(paramSupport E X).Nonempty}.

\textbf{Theorem} (\texttt{termSupport\_subset\_paramSupport}). Under the hypotheses displayed in its signature, \texttt{termSupport (supportTermOf E x) ⊆ paramSupport E X}.

\textbf{Theorem} (\texttt{paramSupport\_mono}). Under the hypotheses displayed in its signature, \texttt{paramSupport E X ⊆ paramSupport E Y}.

\textbf{Theorem} (\texttt{mk\_paramSupport\_le}). Under the hypotheses displayed in its signature, \texttt{\#(paramSupport E X) ≤ χ}.

\textbf{Definition} (\texttt{Placement.Solves}). The placement \texttt{P} realizes the joint diagram of the tuple \texttt{tgt} with the parameters \texttt{p}: the placed tuple together with the fixed term representations of the parameters has the natural diagram of \texttt{tgt}.

\textbf{Theorem} (\texttt{Placement.Solves.comp}). Realizing a prescription realizes its restrictions, when the prescriptions restrict coherently.

\textbf{Theorem} (\texttt{exists\_local\_placement}). \textbf{One prescription has a placement.} Extend \texttt{I} to a categoricity size above the diagram threshold; by Proposition 4.2 a strong map carries the parameter part of the prescribed tuple to the actual parameter tuple, and the image of the rest realizes the prescribed joint diagram. The realization has term representations in that presentation.

\textbf{Theorem} (\texttt{compact\_placement}). Let \texttt{χ > ℓ + σ} satisfy \texttt{χ \textasciicircum{} σ = χ}. Suppose that for every parameter tuple \texttt{p} of length at most \texttt{χ} in \texttt{E(I)} a joint diagram is prescribed, as the diagram of a tuple \texttt{q p} of \texttt{E(I)}; that the prescriptions restrict coherently (\texttt{hcoh}); and that their parameter diagrams are the natural ones (\texttt{hnat}). Then one placement over \texttt{I} realizes all the prescriptions.

Proof as in  the source . If no placement solves all the prescriptions, build \texttt{σ⁺} stages of parameter sets of size at most \texttt{χ}: for every profile over the current set \texttt{X} choose a continuation with no new event over all of \texttt{I} and adjoin a set on which it fails. A placement solving the prescription of the union has, at every stage, the profile of one of the chosen continuations; with no new event at that stage, the no-event comparison would identify its diagram on the failing set with that of the chosen continuation. So it has a new event at every one of the \texttt{σ⁺} stages, but there are at most \texttt{σ} events.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/CompactPlacement.lean}{AEC/Section4/CompactPlacement.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 450--454 --- proof of Proposition 4.9}
Suppose no placement solves all the prescriptions. Start with
any \(X_0\) of size at most \(\chi\). Given \(X_i\), choose
for every profile over \(X_i\) a continuation with no new
event over all of \(I\). It fails a prescription on some set
of at most \(\chi\) parameters.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 454--458 --- proof of Proposition 4.9}
Adjoin one such failing set
for each profile to obtain \(X_{i+1}\). At limits take unions,
and carry out \(\sigma^+\) stages. Every set constructed,
including \(X_* = \bigcup_{i<\sigma^+}X_i\), has size at most
\(\chi\), because \(\sigma^+\le\chi\).
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 460--464 --- proof of Proposition 4.9}
Take a placement realizing \(q_{X_*}\). At each stage its
profile over \(X_i\) was considered. If it had no new event
between \(S_{X_i}\) and \(S_{X_{i+1}}\), the preceding
no-event comparison would identify its diagram on the
selected failing set with that of the chosen continuation.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 465--469 --- proof of Proposition 4.9}
This contradicts its realization of \(q_{X_*}\). Thus it
has a new event at every stage. A support position can be
newly hit only once, and a pair can be newly separated only
once. There are at most \(\sigma+\sigma^2=\sigma\) such
events. They cannot occur at \(\sigma^+\) different stages.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 474--485 --- Lemma 4.10}
\textbf{Lemma 4.10} (Unique lifts of bounded diagrams).\enspace Let \(\mu>\ell\) be a strong-limit cardinal of countable
cofinality strictly closed below itself under \(t\) and \(g\).
Let \(A\le_\K B\) have size \(\mu\), and identify
\(A=E(I)\) for a well-order \(I\) of size \(\mu\). For a
tuple \(d\) in \(B\) of length at most \(\sigma<\mu\), the
diagrams
\[
 D(d,X;B),\qquad X\subseteq A,\quad |X|<\mu,
\]
lift to one placed comparison over all of \(A\), uniquely
as a comparison diagram. Restricting a lifted tuple gives
the lift of its restricted diagram.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 489--496 --- proof of Lemma 4.10}
\emph{Proof.}\enspace The displayed bounded diagrams are defined, since their
thresholds lie below \(\mu\), and they agree on the parameters
with the natural diagrams. For every sufficiently large
\(\chi<\mu\) with \(\chi^\sigma=\chi\),
Proposition~4.9 gives a placement
realizing the tests of size at most \(\chi\). Such \(\chi\)
are cofinal below \(\mu\): use \(\chi=2^\alpha\) for
\(\sigma\le\alpha<\mu\), enlarging \(\alpha\) as necessary.
\end{sourcequote}

\subsubsection{\texorpdfstring{Unique lifts of bounded diagrams (Lemma 4.10)}{Unique lifts of bounded diagrams (Lemma 4.10)}}\label{lean:AEC.Section4.BoundedDiagramLift}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 498--505 --- proof of Lemma 4.10}
Once \(\chi\ge g(\sigma)\), any two resulting placements
have the same full comparison by Proposition~4.8.
Fix one of them. Every bounded test is covered by a larger
choice of \(\chi\), whose placement has that same full
comparison. The fixed placement consequently realizes every
bounded test. The same argument gives uniqueness. A
restriction realizes the restricted tests and hence, by
uniqueness, is their lift.
\end{sourcequote}

Let \texttt{μ > ℓ} be a strong limit of countable cofinality strictly closed under \texttt{t} and \texttt{g}, let \texttt{A = E(I) ≤\_K B} have size \texttt{μ} with \texttt{I} a well-order of size \texttt{μ}, and let \texttt{d} be a tuple of \texttt{B} of length at most \texttt{σ < μ}. This file follows the proof of Lemma 4.10 in  the source  §4.3.

\texttt{Placement.Lifts}: a placement realizes the diagram \texttt{D(d, p; B)} of \texttt{d} with a parameter tuple \texttt{p} of \texttt{A}, at a bound \texttt{ρ}. \texttt{Placement.LiftsBounded}: it realizes all the bounded diagrams \texttt{D(d, X; B)}, \texttt{X ⊆ A}, \texttt{|X| < μ} (their thresholds lie below \texttt{μ}). \textasteriskcentered{} \texttt{exists\_power\_fixed\_below}: the cardinals \texttt{χ < μ} with \texttt{χ \textasciicircum{} σ = χ} are cofinal below \texttt{μ} (\texttt{χ = 2 \textasciicircum{} α} for \texttt{σ ≤ α < μ}). \textasteriskcentered{} \texttt{exists\_placement\_lifting}: for such \texttt{χ > ℓ + σ}, Proposition 4.9 (\texttt{compact\_placement}) gives a placement realizing the tests of size at most \texttt{χ}. The prescription for \texttt{p} is the diagram of \texttt{(φ ∘ d, p)}, where \texttt{φ : B → A} is a strong map fixing \texttt{p} (Proposition 4.2 at the categoricity cardinal \texttt{μ}); it agrees on the parameters with the natural diagrams and restricts coherently because it is the diagram of \texttt{(d, p)} in \texttt{B}. \textasteriskcentered{} \texttt{agreeOn\_univ\_of\_lifts}: once \texttt{χ ≥ g(σ)}, two placements realizing the tests of size at most \texttt{χ} have the same full comparison, by Proposition 4.8 (\texttt{PlacedTester}). \textasteriskcentered{} \texttt{exists\_boundedDiagramLift}: fix one of them; every bounded test is covered by a larger \texttt{χ}, whose placement has the same full comparison, so the fixed placement realizes every bounded test. \texttt{Placement.LiftsBounded.agreeOn\_univ} is uniqueness. \textasteriskcentered{} \texttt{boundedDiagramLift}: the statement in terms of a tuple \texttt{z} of \texttt{E(J)}, used by \texttt{lemma\_4\_10}.

\textbf{Theorem} (\texttt{StableDiagram.same\_relevel}). Diagram equality passes to sublists and reindexings, and is compatible with a change of the bound, in models above the larger threshold: the match is carried by a common strong hull of size \texttt{t(σ')} (Proposition 4.2).

\textbf{Theorem} (\texttt{exists\_power\_fixed\_below}). Below a strong limit \texttt{μ}, the cardinals \texttt{χ} with \texttt{χ \textasciicircum{} σ = χ} are cofinal: use \texttt{χ = 2 \textasciicircum{} α} for \texttt{σ ≤ α < μ}.

\textbf{Definition} (\texttt{Placement.Lifts}). \textbf{The placement \texttt{P} realizes the test \texttt{p}.} The placed tuple of \texttt{P}, together with the parameter tuple \texttt{p} of \texttt{A = E(I)}, has the diagram \texttt{D(d, p; B)}, at the bound \texttt{ρ}. (The size hypotheses hold for every infinite \texttt{ρ} below a closure point \texttt{μ = ‖B‖}.)

\textbf{Definition} (\texttt{Placement.LiftsBounded}). \textbf{The placement \texttt{P} lifts the bounded diagrams of \texttt{d}}: it realizes \texttt{D(d, p; B)} for every parameter tuple \texttt{p} of \texttt{A} and every infinite bound \texttt{ρ < μ}.

\textbf{Theorem} (\texttt{Placement.realize\_joint\_eq}). The realized joint list of a placement with a parameter tuple of \texttt{E(I)}.

\textbf{Theorem} (\texttt{Placement.Lifts.along}). Realizing a test is preserved by extending the order of the placement.

\textbf{Theorem} (\texttt{Placement.Lifts.relevel}). Realizing a test realizes its restrictions and reindexings, at any other bound, when \texttt{B} and the presentation of the placement are above the threshold of a common bound \texttt{σ'}.

\textbf{Theorem} (\texttt{exists\_paramFixing}). A bounded parameter tuple of \texttt{A = E(I)} has the same diagram in \texttt{A} and in \texttt{B}; at the categoricity cardinal \texttt{μ} a strong map \texttt{B → A} fixes it.

\textbf{Theorem} (\texttt{exists\_placement\_lifting}). For \texttt{χ > ℓ + σ} with \texttt{χ \textasciicircum{} σ = χ} and \texttt{t(σ + χ) ≤ μ}, one placement realizes the tests of size at most \texttt{χ}.

\textbf{Theorem} (\texttt{agreeOn\_of\_lifts}). Two placements realizing the tests of size at most \texttt{χ} agree on every set \texttt{X} of positions whose terms give at most \texttt{χ} parameters.

\textbf{Theorem} (\texttt{agreeOn\_univ\_of\_lifts}). Once \texttt{χ ≥ g(σ)}, two placements realizing the tests of size at most \texttt{χ} have the same full comparison over \texttt{A}.

\textbf{Theorem} (\texttt{Placement.LiftsBounded.agreeOn\_univ}). \textbf{Uniqueness of the lift.} Two placements lifting the bounded diagrams of \texttt{d} have the same placed comparison over all of \texttt{A}.

\textbf{Theorem} (\texttt{exists\_boundedDiagramLift}). The bounded diagrams of \texttt{d} lift to one placement over \texttt{A = E(I)}, and any two lifts have the same placed comparison over all of \texttt{A}.

\textbf{Theorem} (\texttt{boundedDiagramLift}). , in terms of a tuple \texttt{z} of \texttt{E(J)}. The bounded diagrams \texttt{D(d, p; B)} of \texttt{d} with the parameter tuples \texttt{p} of \texttt{A = E(I)} (at the bounds \texttt{ρ < μ}, whose thresholds lie below \texttt{μ}) lift to one tuple \texttt{z} of \texttt{E(J)}, \texttt{J ⊇ I}, where \texttt{E(J)} is above the threshold for diagrams of length \texttt{μ}; and any other such lift has the same diagram with every parameter tuple of length at most \texttt{μ}, i.e. the same placed comparison over all of \texttt{A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/BoundedDiagramLift.lean}{AEC/Section4/BoundedDiagramLift.lean}}\par\smallskip

\subsection{\texorpdfstring{Amalgamation and type counts}{Amalgamation and type counts}}\label{sub:4.4}

\subsubsection{\texorpdfstring{Closed levels (Theorem 4.11, the class of levels)}{Closed levels (Theorem 4.11, the class of levels)}}\label{lean:AEC.Section4.ClosedLevels}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 512--513 --- Theorem 4.11}
\textbf{Theorem 4.11} (Amalgamation at closed levels).\enspace There is an unbounded class of strong-limit cardinals \(\mu\)
of countable cofinality with the following properties.
\end{sourcequote}

The levels of Theorem 4.11 are the strong-limit cardinals \texttt{μ > ℓ} of countable cofinality strictly closed under the threshold function \texttt{t} of Proposition 4.2 and a testing bound \texttt{g} of Proposition 4.8 (\texttt{IsClosurePoint \{D.t, g\} μ}).

\texttt{exists\_closurePoint\_ge}: such levels are unbounded, by the countable closure construction after Proposition 4.3: iterate \texttt{κ ↦ (2 \textasciicircum{} κ ⊔ sup\_\{θ ≤ κ\} (t θ ⊔ g θ))⁺} countably often and take the supremum. No monotonicity of \texttt{t} or \texttt{g} is used. \textasteriskcentered{} \texttt{categorical\_of\_closurePoint}: \texttt{K} is categorical at such a level (Proposition 4.3). \textasteriskcentered{} \texttt{exists\_strong\_of\_nat\_exhaustion}: a model which is the union of a countable increasing family of strong submodels maps strongly into \texttt{G} as soon as the submodels do, coherently (the chain and common-upper-bound axioms, through \texttt{directLimit\_in\_class}). \textasteriskcentered{} \texttt{StableDiagram.exists\_transport}: Proposition 4.2 at a categoricity cardinal \texttt{γ = ‖G‖}: a diagram match between a tuple of a model \texttt{M}, \texttt{‖M‖ ≥ γ}, and a tuple of \texttt{G} is implemented by a strong map into \texttt{G} of a strong \texttt{γ}-submodel of \texttt{M} containing any prescribed further tuple of length at most \texttt{γ}.

\textbf{Definition} (\texttt{closureBound}). A bound for the values of \texttt{t} and \texttt{g} at the cardinals up to \texttt{κ}.

\textbf{Theorem} (\texttt{le\_closureBound}). Under the hypotheses displayed in its signature, \texttt{t θ ⊔ g θ ≤ closureBound t g κ}.

\textbf{Definition} (\texttt{closureTower}). The countable closure construction after Proposition 4.3: iterate the power set and the bounds for \texttt{t} and \texttt{g} above \texttt{κ}.

\textbf{Theorem} (\texttt{closureTower\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono (closureTower t g κ)}.

\textbf{Theorem} (\texttt{closureTower\_le\_iSup}). Under the hypotheses displayed in its signature, \texttt{closureTower t g κ n ≤ ⨆ n, closureTower t g κ n}.

\textbf{Theorem} (\texttt{cof\_iSup\_nat\_of\_strictMono}). A strictly increasing \texttt{ω}-sequence of ordinals has a supremum of cofinality \texttt{ℵ₀}.

\textbf{Theorem} (\texttt{closureTower\_iSup\_isWorkingLevel}). The supremum of the closure tower is a strong limit of countable cofinality.

\textbf{Theorem} (\texttt{closureTower\_iSup\_closed}). The supremum of the closure tower is strictly closed under \texttt{t} and \texttt{g}.

\textbf{Theorem} (\texttt{exists\_closurePoint\_ge}). \textbf{The closure points are unbounded} (the countable closure construction after Proposition 4.3).

\textbf{Theorem} (\texttt{categorical\_of\_closurePoint}). \texttt{K} is categorical at every closure point above \texttt{ℓ}.

\textbf{Theorem} (\texttt{strong\_factorEmbedding}). Coherence, for a factor through a strong map.

\textbf{Theorem} (\texttt{factorEmbedding\_apply}). Under the hypotheses displayed in its signature, \texttt{g (factorEmbedding f g himg a) = f a}.

\textbf{Theorem} (\texttt{exists\_strong\_of\_nat\_exhaustion}). \textbf{A countable union of strong submodels maps strongly.} If \texttt{B} is the union of the increasing strong submodels \texttt{j n : M n → B}, and the \texttt{M n} map strongly and coherently into \texttt{G}, the union of these maps is a strong map \texttt{B → G} (chain and common-upper-bound axioms).

\textbf{Theorem} (\texttt{StableDiagram.exists\_transport}). Let \texttt{γ = ‖G‖ ≥ t(τ)} be a categoricity cardinal and \texttt{‖M‖ ≥ γ}. If the tuples \texttt{xs} of \texttt{M} and \texttt{ys} of \texttt{G}, of length at most \texttt{τ}, have the same diagram, a strong \texttt{γ}-submodel \texttt{N} of \texttt{M} containing \texttt{xs} and any further tuple \texttt{ws} of length at most \texttt{γ} maps strongly into \texttt{G}, taking \texttt{xs} to \texttt{ys}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/ClosedLevels.lean}{AEC/Section4/ClosedLevels.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 515--517 --- Theorem 4.11}
(1)\enspace \(\K\) is categorical in \(\mu\), and any two
\(\mu\)-sized strong extensions of a \(\mu\)-model have a
strong amalgam of size \(\mu\).
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 518--526 --- Theorem 4.11}
(2)\enspace If \(A\le_\K B_0,B_1\) all have size \(\mu\), and
\(d_i\in B_i\) are tuples of the same length at most
\(\sigma<\mu\), there is such an amalgam identifying
\(d_0\) with \(d_1\) if and only if
\[
 D(d_0,X;B_0)=D(d_1,X;B_1)
 \quad\text{for every }X\subseteq A,
 \quad |X|\le g(\sigma).
\]
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 527--529 --- Theorem 4.11}
(3)\enspace There are at most \(\mu\) singleton types over each
\(\mu\)-model, where type means identification in an amalgam
over that model.
\end{sourcequote}

\subsubsection{\texorpdfstring{A closure point in the sense of the construction after Proposition 4.3: a strong limit of countable …}{A closure point in the sense of the construction after Proposition 4.3: a strong limit of countable ...}}\label{lean:AEC.Section4.CountableClosure}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 531--532 --- Theorem 4.11}
One may take every sufficiently large strong-limit cardinal
of countable cofinality strictly closed under \(t\) and \(g\).
\end{sourcequote}

\textbf{Class} (\texttt{IsClosurePoint}). A closure point in the sense of the construction after Proposition 4.3: a strong limit of countable cofinality, strictly closed under each listed bound.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/CountableClosure.lean}{AEC/Section4/CountableClosure.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 536--543 --- proof of Theorem 4.11}
\emph{Proof.}\enspace Such levels are unbounded by the countable closure construction
following Proposition~4.3.
Categoricity at them has already been proved. Identify a
given base with \(A=E(I)\), where \(I\) is a well-order of
size \(\mu\). Extend \(I\) to an order \(J\) whose cardinality
\(\gamma\) is a categoricity cardinal at least \(t(\mu)\),
and let \(G=E(J)\). Thus \(A\) is strongly included in its
specified position in \(G\).
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 545--552 --- proof of Theorem 4.11}
We show that every \(\mu\)-sized strong extension \(B\) of
\(A\) embeds strongly into \(G\) over \(A\). Choose
\(M_n\le_\K B\), increasing with union \(B\), with
\(\|M_n\|<\mu\). This follows by LS from a countable
exhaustion of \(B\), containing the preceding submodel at
each step; coherence makes the chain strong. Choose compatible
enumerations \(d_n\) of these models, so that each earlier
list is a sublist of the next.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 554--558 --- proof of Theorem 4.11}
Lemma~4.10 assigns coherent placed comparisons
to \((d_n,A)\). Each is realized over \(A\) in \(G\), and
the realizations can retain the previous assignments. More
explicitly, realize the corresponding term pattern in an
order extension of size \(\gamma\).
\end{sourcequote}

\subsubsection{\texorpdfstring{Amalgamation at closed levels (Theorem 4.11, clauses 1 and 2)}{Amalgamation at closed levels (Theorem 4.11, clauses 1 and 2)}}\label{lean:AEC.Section4.ClosedLevelAmalgam}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 558--563 --- proof of Theorem 4.11}
Its parameter tuple
\(A\), and then its tuple \((A,d_{n-1})\), have the same
diagram as the already assigned ones. Their length is at
most \(\mu\), so Proposition~4.2 at
\(\gamma\ge t(\mu)\) supplies the strong map realizing the
new list while fixing these previous data.
\end{sourcequote}

Let \texttt{μ > ℓ} be a closure point for \texttt{t} and a testing bound \texttt{g} (\texttt{ClosedLevel}), \texttt{I} a well-order of size \texttt{μ}, \texttt{A = E(I)}, and \texttt{incl : A → B} a strong extension of size \texttt{μ}. This file follows the proof of Theorem 4.11 in  the source  §4.4.

\texttt{LiftsTuple}: a tuple \texttt{z} of \texttt{G = E(J)}, \texttt{J ⊇ I}, lifts the bounded diagrams \texttt{D(d, X; B)}, \texttt{X ⊆ A}, \texttt{|X| < μ}, of a tuple \texttt{d} of \texttt{B} (the lift of Lemma 4.10, as a tuple of \texttt{G}). \textasteriskcentered{} \texttt{LiftsTuple.same\_of\_lifts}: two lifts have the same diagram with all of \texttt{A} (uniqueness in Lemma 4.10). \textasteriskcentered{} \texttt{exists\_lift\_extension}: \emph{the realizations can retain the previous assignments.} If \texttt{z} lifts \texttt{d} in \texttt{G}, where \texttt{γ = ‖G‖ ≥ t(μ)} is a categoricity cardinal, and \texttt{d} is a sublist of \texttt{d'}, then some lift of \texttt{d'} in \texttt{G} extends \texttt{z}: the lift of \texttt{d'} given by Lemma 4.10, and then its tuple \texttt{(A, d)}, have the same diagram as the already assigned ones; their length is at most \texttt{μ}, so Proposition 4.2 at \texttt{γ} supplies a strong map realizing the new list while fixing these previous data. \textasteriskcentered{} \texttt{exists\_strong\_tower}: \texttt{B} is the union of an increasing countable family of strong submodels of size less than \texttt{μ} (LS on a countable exhaustion of \texttt{B}). \textasteriskcentered{} \texttt{exists\_strong\_of\_liftsTuple}: the copy in \texttt{G} of a small strong submodel is a strong submodel: the copied and original lists have the same bounded diagram, so Proposition 4.2 gives a strong map between strong \texttt{t(ρ)}-submodels with the prescribed values. \textasteriskcentered{} \texttt{exists\_strong\_embedding\_over}: \texttt{B} embeds strongly into \texttt{G} over \texttt{A}, extending any assigned lift of a bounded tuple. \textasteriskcentered{} \texttt{exists\_amalgam\_of\_common\_lift}, \texttt{exists\_amalgam\_of\_agreeOn}: two such extensions amalgamate over \texttt{A} in a strong \texttt{μ}-submodel of \texttt{G}, identifying tuples with a common lift. \textasteriskcentered{} \texttt{agreeOn\_univ\_of\_tests}: Proposition 4.8 identifies the placed lifts of two tuples whose diagrams agree over the subsets of \texttt{A} of size at most \texttt{g(σ) + ℓ}.

\textbf{Structure} (\texttt{ClosedLevel}). The standing hypotheses on a level of Theorem 4.11: \texttt{μ > ℓ} is a strong limit of countable cofinality strictly closed under \texttt{t} and the testing bound \texttt{g}; it is then a categoricity cardinal (Proposition 4.3, \texttt{categorical\_of\_closurePoint}).

\textbf{Theorem} (\texttt{of\_closurePoint}). Under the hypotheses displayed in its signature, \texttt{ClosedLevel K E D g μ}.

\textbf{Theorem} (\texttt{inf}). Under the hypotheses displayed in its signature, \texttt{aleph0 ≤ μ}.

\textbf{Theorem} (\texttt{aleph0\_lt}). Under the hypotheses displayed in its signature, \texttt{aleph0 < μ}.

\textbf{Theorem} (\texttt{t\_lt}). Under the hypotheses displayed in its signature, \texttt{D.t ρ < μ}.

\textbf{Theorem} (\texttt{g\_lt}). Under the hypotheses displayed in its signature, \texttt{g ρ < μ}.

\textbf{Theorem} (\texttt{lt\_t}). Under the hypotheses displayed in its signature, \texttt{μ < D.t μ}.

\textbf{Definition} (\texttt{LiftsTuple}). \textbf{The tuple \texttt{z} of \texttt{E(J)}, \texttt{J ⊇ I}, lifts the bounded diagrams of \texttt{d}.} For every parameter tuple \texttt{p} of \texttt{A = E(I)} and every infinite bound \texttt{ρ < μ}, the tuple \texttt{(z, p)} of \texttt{E(J)} has the diagram \texttt{D(d, p; B)}.

\textbf{Theorem} (\texttt{LiftsTuple.map}). A lift stays a lift after extending the order of the presentation.

\textbf{Theorem} (\texttt{LiftsTuple.reindex}). A sublist (or reindexing) of a lift lifts the corresponding sublist.

\textbf{Theorem} (\texttt{liftsTuple\_of\_base}). A tuple of \texttt{A} is lifted by its image under the order map.

\textbf{Theorem} (\texttt{Placement.LiftsBounded.liftsTuple}). A placement lifting the bounded diagrams of \texttt{d} gives a lift in its own presentation.

\textbf{Theorem} (\texttt{Placement.LiftsBounded.of\_agreeOn}). Lifting the bounded diagrams of \texttt{d} only depends on the placed comparison over \texttt{A}.

\textbf{Theorem} (\texttt{exists\_liftsTuple}). The bounded diagrams of a bounded tuple lift to a tuple of a presentation \texttt{E(J)}, \texttt{J ⊇ I}, which can be taken above the threshold for diagrams of length \texttt{μ} and of size at least any prescribed cardinal.

\textbf{Theorem} (\texttt{LiftsTuple.same\_of\_lifts}). Two lifts of the bounded diagrams of a bounded tuple, in presentations above the threshold for diagrams of length \texttt{μ}, have the same diagram with every parameter tuple of \texttt{A} of length at most \texttt{μ}.

\textbf{Theorem} (\texttt{exists\_lift\_extension}). \textbf{The realizations can retain the previous assignments.} Let \texttt{G = E(J)}, where \texttt{γ = ‖G‖ ≥ t(μ)} is a categoricity cardinal. If \texttt{z} lifts the bounded tuple \texttt{d} in \texttt{G}, and \texttt{d} is a sublist of the bounded tuple \texttt{d'}, some lift of \texttt{d'} in \texttt{G} extends \texttt{z}.

The lift \texttt{z₁} of \texttt{d'} in a presentation \texttt{E(J₁)} of size at least \texttt{γ} (Lemma 4.10) restricts to a lift of \texttt{d}; by uniqueness its tuple \texttt{(d, A)} has the diagram of the already assigned \texttt{(z, A)}. Its length is at most \texttt{μ}, so Proposition 4.2 at \texttt{γ ≥ t(μ)} supplies a strong map into \texttt{G} of a strong \texttt{γ}-submodel of \texttt{E(J₁)} through \texttt{z₁} and \texttt{A}, fixing these previous data.

\textbf{Structure} (\texttt{SmallStrongSub}). A strong submodel of \texttt{B} of size less than \texttt{μ}.

\textbf{Theorem} (\texttt{exists\_strong\_tower}). \textbf{\texttt{B} is a countable union of small strong submodels.} If \texttt{‖B‖ = μ > ℓ} has countable cofinality, \texttt{B} is the union of an increasing sequence of strong submodels of size less than \texttt{μ}, the first of which contains a given bounded tuple: apply LS along a countable exhaustion of \texttt{B}, containing the preceding submodel at each step.

\textbf{Theorem} (\texttt{exists\_strong\_of\_liftsTuple}). \textbf{The copied small models are strong submodels of \texttt{G}.} If \texttt{z} lifts an enumeration of a strong submodel \texttt{M} of \texttt{B} of size less than \texttt{μ}, then \texttt{z} is a strong map \texttt{M → G}: the copied and original lists have the same bounded diagram, and Proposition 4.2 gives a strong map between strong \texttt{t(ρ)}-submodels of \texttt{B} and \texttt{G} with exactly the prescribed values; coherence makes \texttt{M} strong in the first one.

\textbf{Theorem} (\texttt{exists\_strong\_embedding\_over}). \textbf{Every \texttt{μ}-sized strong extension \texttt{B} of \texttt{A} embeds strongly into \texttt{G} over \texttt{A}}, extending any assigned lift \texttt{z} of a bounded tuple \texttt{d} of \texttt{B}. Here \texttt{G = E(J)}, \texttt{J ⊇ I}, and \texttt{γ = ‖G‖ ≥ t(μ)} is a categoricity cardinal.

Choose small strong submodels \texttt{M n} of \texttt{B}, increasing with union \texttt{B}, the first one containing \texttt{d}. Lemma 4.10 assigns lifts to their enumerations, each retaining the previous assignment (\texttt{exists\_lift\_extension}). The copied small models are strong submodels of \texttt{G} (\texttt{exists\_strong\_of\_liftsTuple}); they are nested, and their union is a strong map \texttt{B → G} (\texttt{exists\_strong\_of\_nat\_exhaustion}). Every element of \texttt{A} occurs in some \texttt{M n}, and its equality with that parameter is part of the lifted comparison, so the map fixes \texttt{A}.

\textbf{Theorem} (\texttt{exists\_amalgam\_of\_common\_lift}). \textbf{An amalgam identifying tuples with a common lift.} Embed both extensions into the same \texttt{G} over \texttt{A}, extending the common lift; LS supplies a strong \texttt{μ}-submodel of \texttt{G} containing both images, and coherence makes it a strong amalgam of the required size.

\textbf{Theorem} (\texttt{exists\_amalgam\_of\_agreeOn}). \textbf{An amalgam identifying tuples whose placed lifts have the same comparison over \texttt{A}.} Realize the common lift once in a presentation \texttt{G} of categoricity size at least \texttt{t(μ)}.

\textbf{Theorem} (\texttt{agreeOn\_univ\_of\_tests}). If the diagrams of \texttt{d₀} and \texttt{d₁} agree over the subsets of \texttt{A} of size at most \texttt{g(σ) + ℓ} (the elements of \texttt{A} given by at most \texttt{g(σ)} positions of \texttt{I}), their placed lifts have the same comparison over all of \texttt{A}.

\textbf{Theorem} (\texttt{StableDiagram.same\_of\_amalgam}). Necessity: strong maps into a common model which identify two tuples give them the same diagram.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/ClosedLevelAmalgam.lean}{AEC/Section4/ClosedLevelAmalgam.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 565--571 --- proof of Theorem 4.11}
It remains to verify strongness of the copied small models;
atomic agreement by itself would not suffice. Fix \(n\),
and bound the length of \(d_n\) by an infinite
\(\sigma_n<\mu\). Choose the categoricity cardinal
\(\rho=t(\sigma_n)<\mu\). LS puts the original enumeration
inside \(B_n'\le_\K B\) of size \(\rho\), and the copied
enumeration inside \(G_n'\le_\K G\) of that size.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 571--576 --- proof of Theorem 4.11}
Coherence
gives \(M_n\le_\K B_n'\). The copied and original lists
have the same bounded diagram; Proposition~4.2
gives a strong map \(B_n'\to G_n'\) with exactly the prescribed
values on \(d_n\). Its restriction shows that the copied
\(M_n\) is a strong submodel of \(G\).
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 578--583 --- proof of Theorem 4.11}
The copied models are nested, and coherence makes their
inclusions strong. Their union is a strong submodel of \(G\)
by the chain and common-upper-bound axioms. It is the image
of an embedding of \(B\). Every element of \(A\) eventually
occurs in some \(d_n\), and its equality with that parameter
is part of the lifted comparison.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 583--587 --- proof of Theorem 4.11}
The embedding therefore
fixes \(A\). Performing this construction for \(B_0,B_1\)
in the same \(G\) gives an amalgam. LS supplies a strong
\(\mu\)-submodel of \(G\) containing both images; coherence
makes it a strong amalgam of the required size.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 589--596 --- proof of Theorem 4.11}
For the second assertion, any identifying amalgam preserves
the displayed bounded diagrams, giving necessity. Conversely,
Proposition~4.8 identifies the placed lifts
of \(d_0,d_1\) over \(A\). Realize this common lift once
in \(G\). On each side start the preceding countable
construction with the specified tuple already assigned,
and choose every small-model enumeration to contain that
tuple.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 596--598 --- proof of Theorem 4.11}
Homogeneity over \(A\) and the old assignments works
exactly as above. The two resulting embeddings identify the
tuples, and the same LS shrinking applies.
\end{sourcequote}

\subsubsection{\texorpdfstring{Amalgamation and singleton types over a \texttt{μ}-model (Theorem 4.11, the three clauses)}{Amalgamation and singleton types over a mu-model (Theorem 4.11, the three clauses)}}\label{lean:AEC.Section4.ClosedLevelTypes}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 600--607 --- proof of Theorem 4.11}
For a singleton, a placement uses one label on a finite
support. Relative to the well-order \(I\), each support
position is either an old position or lies in one of its
\(|I|+1\) cuts. Together with the finitely many mutual
comparisons and the label, these data have at most
\(\mu\) possibilities. They determine the full natural
comparison. The second assertion identifies exactly the
types with equal comparison, proving the bound.
\end{sourcequote}

Let \texttt{μ} be a closed level (\texttt{ClosedLevel K E D g μ}). A \texttt{μ}-model \texttt{A} is identified with \texttt{E(I)}, \texttt{I} the well-order \texttt{μ.ord.ToType}, by categoricity at \texttt{μ}.

\texttt{ClosedLevel.amalgamation}: two \texttt{μ}-sized strong extensions of \texttt{A} have a strong amalgam of size \texttt{μ} (clause 1). \textasteriskcentered{} \texttt{ClosedLevel.exists\_tuple\_amalgam}, \texttt{ClosedLevel.tuple\_amalgamation\_iff}: tuples of length at most \texttt{σ < μ} are identified in an amalgam over \texttt{A} exactly when their diagrams agree over the subsets of \texttt{A} of size at most \texttt{g(σ) + ℓ} (clause 2). \textasteriskcentered{} \texttt{ClosedLevel.singleton\_types}: the amalgam types over \texttt{A} of the elements of the \texttt{μ}-sized strong extensions of \texttt{A} are coded by \texttt{μ} codes (clause 3).

For clause 3: a placement of a singleton uses one label on a finite support; relative to the well-order \texttt{I}, each support position is coded by the least old position at or above it and the least old position strictly above it (\texttt{Placement.singletonCode}, at most \texttt{μ} codes, \texttt{mk\_singletonCode\_le}). These data determine the placed comparison over \texttt{A} (\texttt{Placement.AgreeOn.of\_sameProfile\_univ}, by \texttt{sameNaturalDiagram\_of\_pattern}). The code of an element is the least code of a placement lifting its bounded diagrams; the placements lifting them form one class of the placed comparison (Lemma 4.10), and clause 2 identifies exactly the elements with equal comparison.

\textbf{Theorem} (\texttt{Placement.AgreeOn.of\_sameProfile\_univ}). \textbf{The support profile over all old positions determines the placed comparison.} Two placements with the same labels, the same order pattern of their supports, and the same comparisons of every support position with every position of \texttt{I} have the same natural diagram with every list of parameters of \texttt{E(I)}.

\textbf{Definition} (\texttt{SingletonCode}). Codes of placements of a singleton over the well-order \texttt{I}: the label, and for each of its finitely many support positions the least old position at or above it and the least old position strictly above it.

\textbf{Definition} (\texttt{Placement.singletonCode}). The code of a placement of a singleton.

\textbf{Theorem} (\texttt{sameProfile\_of\_singletonCode\_eq}). Placements of a singleton with the same code have the same support profile over all old positions.

\textbf{Theorem} (\texttt{mk\_singletonCode\_le}). \textbf{There are at most \texttt{μ} codes of singleton placements} over a well-order of size at most \texttt{μ}, with at most \texttt{μ} labels.

\textbf{Theorem} (\texttt{Placement.LiftsBounded.of\_amalgam}). Necessity, for lifts: if an amalgam over \texttt{A} identifies \texttt{d₀} with \texttt{d₁}, a placement lifting the bounded diagrams of \texttt{d₀} lifts those of \texttt{d₁}.

\textbf{Theorem} (\texttt{below\_nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty (Below μ)}.

\textbf{Theorem} (\texttt{ClosedLevel.amalgamation}). At a closed level \texttt{μ}, two \texttt{μ}-sized strong extensions of a \texttt{μ}-model have a strong amalgam of size \texttt{μ}.

\textbf{Theorem} (\texttt{ClosedLevel.exists\_tuple\_amalgam}). If the diagrams of \texttt{d₀} and \texttt{d₁} agree over the subsets of \texttt{A} of size at most \texttt{g(σ) + ℓ}, an amalgam of size \texttt{μ} over \texttt{A} identifies \texttt{d₀} with \texttt{d₁}.

Proposition 4.8 identifies the placed lifts of \texttt{d₀}, \texttt{d₁} over \texttt{A}; the common lift is realized once in \texttt{G}, and both extensions embed into \texttt{G} over \texttt{A} extending it.

\textbf{Theorem} (\texttt{ClosedLevel.tuple\_amalgamation\_iff}). At a closed level \texttt{μ}, tuples \texttt{d₀}, \texttt{d₁} of length at most an infinite \texttt{σ < μ} in two \texttt{μ}-sized strong extensions of a \texttt{μ}-model \texttt{A} are identified in an amalgam over \texttt{A} if and only if their diagrams agree over the subsets of \texttt{A} of size at most \texttt{g(σ) + ℓ}.

\textbf{Definition} (\texttt{leastCode}). The least element of a nonempty set of a well-order (a default value otherwise).

\textbf{Theorem} (\texttt{leastCode\_mem}). Under the hypotheses displayed in its signature, \texttt{leastCode S ∈ S}.

\textbf{Theorem} (\texttt{ClosedLevel.singleton\_types}). At a closed level \texttt{μ}, the amalgam types over a \texttt{μ}-model \texttt{A} of the elements of the \texttt{μ}-sized strong extensions of \texttt{A} are coded by \texttt{μ} codes: two elements have the same code if and only if an amalgam over \texttt{A} identifies them (and then one of size \texttt{μ} does).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/ClosedLevelTypes.lean}{AEC/Section4/ClosedLevelTypes.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/04-diagrams.tex}, lines 610--614}
Amalgamation has thus been obtained at the stated levels from the
AEC axioms and unbounded categoricity. We have not assumed that
all models of intermediate cardinalities amalgamate. The next
section records precisely the level-by-level properties that
will be required of later categories of finite systems.
\end{sourcequote}

\clearpage
\setcounter{section}{4}
\section{\texorpdfstring{Working schemes and uniform comparison of diagrams}{Working schemes and uniform comparison of diagrams}}\label{sec:5}

\begin{figure}[H]
\centering
\includegraphics[width=451pt,height=0.80\textheight,keepaspectratio]{blueprint-s05-working-schemes-and-uniform-comparison-of-diagrams.png}
\caption{Blueprint of Section 5: its subsections, with an arrow from A to B when a Lean module placed in A imports one placed in B}
\end{figure}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 4--7}
We isolate the conditions used when the preceding constructions are applied
to finite systems of models.  The definition includes the hypotheses that
must be checked for a new system; it does not infer them merely from
categoricity of its vertices.
\end{sourcequote}

\subsection{\texorpdfstring{Systems and the working package}{Systems and the working package}}\label{sub:5.1}

\subsubsection{\texorpdfstring{An eligible level is an infinite cardinal at which the construction under consideration has been established}{An eligible level is an infinite cardinal at which the construction under consideration has been established}}\label{lean:AEC.Section5.EligibleLevel}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 13--16 --- Convention 5.1}
\textbf{Convention 5.1} (Closure below a level).\enspace An eligible level is an infinite cardinal belonging to the class of
cardinals on which the particular construction under consideration has
been established.  Except when explicitly discussing preliminary levels,
we use strong limit levels of countable cofinality.
\end{sourcequote}

\textbf{Class} (\texttt{IsWorkingLevel}). An eligible level is an infinite cardinal at which the construction under consideration has been established. The working levels used after the preliminary arguments are strong limits of countable cofinality.

\textbf{Class} (\texttt{Eligible}). A class of eligible levels: a class of infinite cardinals.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/EligibleLevel.lean}{AEC/Section5/EligibleLevel.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A list indexed by \texttt{ι} is bounded at a level \texttt{μ} when its cardinality is strictly less than \texttt{μ}}{A list indexed by iota is bounded at a level mu when its cardinality is strictly less than mu}}\label{lean:AEC.Section5.BoundedAt}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 16--24 --- Convention 5.1}
A list is
\emph{bounded at $\mu$} if its cardinality is strictly less than $\mu$.
If $u$ is a cardinal-valued function, strict closure under $u$ means
\[
  u(\theta)<\mu
  \qquad\text{for every infinite cardinal }\theta<\mu.
\]
Bounds may include fixed parameters, may be increased to infinite
cardinals, and may be replaced by monotone majorants.
\end{sourcequote}

\textbf{Definition} (\texttt{BoundedAt}). A list indexed by \texttt{ι} is bounded at a level \texttt{μ} when its cardinality is strictly less than \texttt{μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/BoundedAt.lean}{AEC/Section5/BoundedAt.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Μ\texttt{ is strictly closed under a cardinal function }u\texttt{ when }u(θ) < μ\texttt{ for every infinite }θ < μ}{is strictly closed under a cardinal function u when u(theta) < mu for every infinite theta < mu}}\label{lean:AEC.Section5.StrictClosure}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section5.BoundedAt} (sections/05-working-schemes.tex, lines 16--24).}\par\smallskip

\textbf{Class} (\texttt{StrictlyClosed}). \texttt{μ} is strictly closed under a cardinal function \texttt{u} when \texttt{u(θ) < μ} for every infinite \texttt{θ < μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/StrictClosure.lean}{AEC/Section5/StrictClosure.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Convention 5.1}{Convention 5.1}}\label{lean:AEC.Section5.SystemShape}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 27--32}
A system has finitely many vertices, each a $\K$-model, and specified
maps between specified vertices.  We code it as a many-sorted structure,
with one sort for each occurrence of a vertex and function symbols for
the specified maps.  An element occurring in two vertices therefore
has two occurrences in the code, related by the specified map when
appropriate.
\end{sourcequote}

\textbf{Structure} (\texttt{SystemShape}). Convention 5.1. A system shape has finitely many vertices and a specification of which pairs of vertices carry a map.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/SystemShape.lean}{AEC/Section5/SystemShape.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A system of shape \texttt{S}: one \texttt{K}-model at each vertex, and a \texttt{τ}-embedding along each specified pair of vertices}{A system of shape S: one K-model at each vertex, and a tau-embedding along each specified pair of vertices}}\label{lean:AEC.Section5.SystemObject}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section5.SystemShape} (sections/05-working-schemes.tex, lines 27--32).}\par\smallskip

\textbf{Structure} (\texttt{SystemObject}). A system of shape \texttt{S}: one \texttt{K}-model at each vertex, and a \texttt{τ}-embedding along each specified pair of vertices. An element that occurs in two vertices is two occurrences, related by the specified map when that map is present.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/SystemObject.lean}{AEC/Section5/SystemObject.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A system embedding is a family of commuting embeddings of the vertices, one for each vertex}{A system embedding is a family of commuting embeddings of the vertices, one for each vertex}}\label{lean:AEC.Section5.SystemArrow}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 32--35}
Distinguished lists are coded by names.  A system
embedding consists of commuting embeddings on its vertices, preserving
these names.  An \emph{arrow} is such an embedding whose vertex maps are
strong, together with any additional condition stated for the scheme.
\end{sourcequote}

\textbf{Structure} (\texttt{SystemArrow}). A system embedding is a family of commuting embeddings of the vertices, one for each vertex. An arrow is such an embedding whose vertex maps are strong. No condition on intersections of images is part of this definition.

\textbf{Definition} (\texttt{Occurrence}). Occurrence of an element in a system: a vertex together with an element of that vertex.

\textbf{Definition} (\texttt{SystemArrow.comp}). Compose system embeddings: first \texttt{f}, then \texttt{g}.

\textbf{Theorem} (\texttt{SystemArrow.ext}). Two system arrows with the same vertex maps are equal.

\textbf{Definition} (\texttt{SystemArrow.refl}). The identity system arrow.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/SystemArrow.lean}{AEC/Section5/SystemArrow.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 36--38}
The geometric application will have one such additional condition.
No condition on intersections of images is implicit in this definition.
An isomorphism means a structural isomorphism onto the entire system.
\end{sourcequote}

\subsubsection{\texorpdfstring{Statement audit: working packages with no objects}{Statement audit: working packages with no objects}}\label{lean:AEC.Section5.EmptiedScheme}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 42--47 --- Definition 5.2}
\textbf{Definition 5.2} (Working package).\enspace Fix an unbounded definable class $S$ of eligible levels, a finite system
shape, and a set-sized finite-support term template $F$.  A
\emph{working scheme} consists of classes $\mathcal C_\mu$, for $\mu\in S$,
arrows between their objects, and comparisons $D$ of bounded lists,
with the following properties.  Every vertex of an object in
$\mathcal C_\mu$ has cardinality $\mu$.
\end{sourcequote}

\texttt{IsWorkingPackage W} (Definition 5.2 clauses) quantifies universally over the objects of \texttt{W}, so any scheme whose object types are empty satisfies it. \texttt{WorkingScheme.emptied} replaces the objects of a scheme by \texttt{PEmpty} over any unbounded class of levels, keeping only a term template.

\textbf{Definition} (\texttt{WorkingScheme.emptied}). A scheme with no objects at the levels \texttt{E}, carrying the template \texttt{F}.

\textbf{Theorem} (\texttt{WorkingScheme.emptied\_isWorkingPackageCore}). The emptied scheme vacuously satisfies every working-package clause except the presentation clause of Definition 5.2(2) (which needs objects \texttt{F(I)}).

\textbf{Definition} (\texttt{TermTemplate.const}). A constant term template.

\textbf{Definition} (\texttt{SystemShape.discrete}). The edgeless shape on \texttt{V}.

\textbf{Definition} (\texttt{SystemObject.constDiscrete}). A constant system object on the edgeless shape.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/EmptiedScheme.lean}{AEC/Section5/EmptiedScheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Definition 5.2(2), presentations}{Definition 5.2(2), presentations}}\label{lean:AEC.Section5.PackageClauses}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 49--55 --- Definition 5.2}
(1)\enspace \emph{Structural arrows and unions.}
Arrows include all structural isomorphisms, compose, and are invariant
under isomorphisms.  They are coherent: if $X$ is a subsystem of $Y$,
and both inclusions into $Z$ are arrows, then $X\to Y$ is an arrow.
For an increasing nonempty chain of objects at level $\mu$, whose
union has total cardinality $\mu$, the union is an object at that level
and the inclusions into it are arrows.
\end{sourcequote}

\textbf{Class} (\texttt{HasPresentations}). Definition 5.2(2), presentations. Well-order presentations of eligible cardinality are compared to scheme objects by vertexwise language equivalence, and an order embedding of well-orders of eligible cardinalities induces a permitted arrow between any objects at those levels. (Every object is isomorphic to a well-order presentation by the empty-diagram clause of the scheme, so it is enough to state the arrow condition for arbitrary objects.)

\textbf{Class} (\texttt{HasChainUnions}). Definition 5.2(1), unions. Paper : "For an increasing nonempty chain of objects at level \texttt{µ}, whose union has total cardinality \texttt{µ}, the union is an object at that level and the inclusions into it are arrows. If all members of the chain map by the inclusions into one object \texttt{Z} at an eligible level \texttt{ν ≥ µ}, then the inclusion of the union into \texttt{Z} is an arrow."

The chain is indexed by a nonempty linear order, with arrows \texttt{le i j} only for \texttt{i ≤ j} (identity at \texttt{i = i}, composing along \texttt{i ≤ j ≤ k}). "whose union has total cardinality \texttt{µ}": at each vertex a set \texttt{A} of at most \texttt{µ} elements of the members represents every element up to the chain identifications. The union \texttt{U} receives permitted arrows \texttt{incl i} forming a cocone that jointly covers \texttt{U} (it is the union, not a larger object); a cocone of permitted arrows into \texttt{Z} at \texttt{ν ≥ µ} factors through \texttt{U} by a permitted arrow.

\textbf{Class} (\texttt{HasMixedDownward}). Definition 5.2(2), mixed downward closure. At most \texttt{ν} vertex occurrences in a level-\texttt{μ} object sit in an arrow image of some level-\texttt{ν} object.

\textbf{Class} (\texttt{IsSaturated}). Definition 5.2(3), saturation. A joint diagram of bounded length that extends the diagram of an actual bounded list, and is witnessed in any eligible object, is realized over that list at its own level.

The witness \texttt{ext} extends the list \texttt{base} whose diagram is that of the actual list \texttt{xs} (\texttt{ext ∘ Sum.inl = base}). Without this link the clause would ask for a realization of an arbitrary list \texttt{ext} over \texttt{xs}, which fails already for \texttt{ext} constant and \texttt{xs} injective.

\textbf{Class} (\texttt{SatisfiesExhaustion}). Definition 5.2(4), paper form ( the source  clause 4 / ).

A \texttt{SystemArrow} (strong vertex maps + edge commutation) is \texttt{permitted} when it arises from compatible \texttt{DiagramEq} matches on an \textbf{increasing \texttt{ℕ}-chain of bounded lists that exhaust the domain}. Component strongness is already the \texttt{onVertex\_strong} field; concluding \texttt{permitted} is the additional scheme condition.

\textbf{Definition} (\texttt{IsWorkingPackageCore}). The working-package clauses of Definition 5.2 other than the presentation clause of 5.2(2): chain unions, mixed downward clause, saturation, exhaustion.

\textbf{Definition} (\texttt{IsWorkingPackage}). : the working-package clauses beyond the scheme data, including the presentation clause of 5.2(2) (\texttt{HasTermPresentations}: finite-support term template, \texttt{F(I)} objects, substitution arrows also across levels, every object isomorphic to a well-ordered presentation).

\textbf{Theorem} (\texttt{IsWorkingPackage.core}). Under the hypotheses displayed in its signature, \texttt{IsWorkingPackageCore W}.

\textbf{Theorem} (\texttt{IsWorkingPackageCore.restrictEligible}). Under the hypotheses displayed in its signature, \texttt{IsWorkingPackageCore (W.restrictEligible T hT hunbounded)}.

\textbf{Theorem} (\texttt{IsWorkingPackage.presentations}). Under the hypotheses displayed in its signature, \texttt{HasTermPresentations W}.

\textbf{Theorem} (\texttt{isWorkingPackage\_of\_core}). Under the hypotheses displayed in its signature, \texttt{IsWorkingPackage W}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/PackageClauses.lean}{AEC/Section5/PackageClauses.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 55--57 --- Definition 5.2}
If all members of the chain
map by the inclusions into one object $Z$ at an eligible level
$\nu\geq\mu$, then the inclusion of the union into $Z$ is an arrow.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 59--64 --- Definition 5.2}
(2)\enspace \emph{Presentations and mixed downward closure.}
For every well-order $I$ of eligible cardinality $\mu$, $F(I)$ is an
object of $\mathcal C_\mu$.  Its elements are represented by labels
applied to finite increasing lists from $I$; equality, the symbols of
the system structure, and the specified maps are evaluated from the
labels and the finite order and equality patterns.
\end{sourcequote}

\subsubsection{\texorpdfstring{J ⊕ₗ H is nonempty whenever the left summand is}{J l H is nonempty whenever the left summand is}}\label{lean:AEC.Section5.TermTemplate}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 64--70 --- Definition 5.2}
Substitution of
positions along an order embedding induces an arrow, including when
the source and target levels differ.  Every object at a level is
isomorphic to a well-ordered presentation.  If $\nu\leq\mu$ are eligible
and $A$ is a set of at most $\nu$ vertex occurrences in an object of
level $\mu$, there is an arrow inclusion of an object of level $\nu$
containing $A$.  Fixed distinguished data are included in this request.
\end{sourcequote}

\textbf{Instance} (\texttt{nonempty\_sumLex\_of\_left}). \texttt{J ⊕ₗ H} is nonempty whenever the left summand is.

\textbf{Instance} (\texttt{nonempty\_sumLex\_of\_right}). \texttt{J ⊕ₗ H} is nonempty whenever the right summand is.

\textbf{Definition} (\texttt{sumLexEmbedLeftIncl}). Order embedding of \texttt{J} as the left summand of the lexicographic sum \texttt{J ⊕ₗ H}.

\textbf{Definition} (\texttt{sumLexEmbedRight}). Extend an order embedding on the right summand by the identity on the left: \texttt{id ⊕ₗ f : (J ⊕ₗ H) ↪o (J ⊕ₗ H')}.

\textbf{Theorem} (\texttt{sumLexEmbedRight\_apply\_inl}). Under the hypotheses displayed in its signature, \texttt{sumLexEmbedRight (J := J) f (inlₗ j) = inlₗ j}.

\textbf{Theorem} (\texttt{sumLexEmbedRight\_apply\_inr}). Under the hypotheses displayed in its signature, \texttt{sumLexEmbedRight (J := J) f (inrₗ h) = inrₗ (f h)}.

\textbf{Theorem} (\texttt{sumLexEmbedRight\_refl}). Under the hypotheses displayed in its signature, \texttt{sumLexEmbedRight (J := J) (OrderIso.refl H).toOrderEmbedding = (OrderIso.refl (J ⊕ₗ H)).toOrderEmbedding}.

\textbf{Theorem} (\texttt{sumLexEmbedRight\_trans}). Under the hypotheses displayed in its signature, \texttt{sumLexEmbedRight (J := J) (f.trans g) = (sumLexEmbedRight (J := J) f).trans (sumLexEmbedRight (J := J) g)}.

\textbf{Structure} (\texttt{TermTemplate}). A finite-support term template: a system for every nonempty linear order, and a system arrow for every order embedding, by substitution of positions.

\textbf{Definition} (\texttt{TermTemplate.withFixedSupport}). Fix a nonempty linear order \texttt{J} of name-support and vary the remainder \texttt{H}: presentations are \texttt{F} on \texttt{J ⊕ₗ H}, and order maps on \texttt{H} extend by \texttt{id} on \texttt{J}.

\textbf{Definition} (\texttt{TermTemplate.fixedSupportArrow}). Arrow placing the fixed-support presentation of \texttt{J} into the padded presentation on \texttt{J ⊕ₗ H} (names live on the left summand).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/TermTemplate.lean}{AEC/Section5/TermTemplate.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Fixed distinguished data in the presentations (Definition 5.2(2))}{Fixed distinguished data in the presentations (Definition 5.2(2))}}\label{lean:AEC.Section8.DDFixed}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section5.TermTemplate} (sections/05-working-schemes.tex, lines 64--70).}\par\smallskip

Fixed distinguished data are included in this request"; : "All distinguished data here already belong to the parameter model ... adding them as constants". Reading: the distinguished data of a presentation \texttt{F(I)} are the realizations of fixed labels on the empty list, indexed by a type independent of \texttt{I}, each named by its own label (as constants). The data \texttt{DistinguishedData} is not part of \texttt{WorkingScheme}, so this is a separate compatibility structure for a presentation \texttt{N}, and \texttt{DDFixedPres} (one presentation with fixed data) is a standing assumption of Section 8 next to \texttt{Section8Arrows} (discharged in Section 9 by \texttt{CubeScheme.IsMarked}).

\textbf{Structure} (\texttt{for}). The data packaged in its fields, as displayed in the listing: a term of \texttt{SupportTerm lab arity I}.

\textbf{Definition} (\texttt{SupportTerm.ofArityZero}). A label of arity \texttt{0} applied to the empty list.

\textbf{Structure} (\texttt{FixedTerms}). Fixed \texttt{0}-ary labels: the label \texttt{lab0 j} at vertex \texttt{vtx j}, \texttt{j : ι}.

\textbf{Definition} (\texttt{FixedTerms.term}). The term \texttt{lab0 j} on the empty list.

\textbf{Theorem} (\texttt{FixedTerms.eq\_term}). Under the hypotheses displayed in its signature, \texttt{t = ft.term j}.

\textbf{Definition} (\texttt{DDFixedAt}). \textbf{Fixed distinguished data of a presentation} (Definition 5.2(2), , 4072): the data of every \texttt{N.pres I} are the realizations of the fixed terms \texttt{ft.term j}, \texttt{j : ft.ι} (independent of \texttt{I}), named by injective labels.

\textbf{Definition} (\texttt{DDFixedPres}). : the scheme has a padded natural presentation whose distinguished data are fixed.

\textbf{Theorem} (\texttt{ddFixedPres\_none}). With no distinguished data every presentation has fixed data.

\textbf{Theorem} (\texttt{ddfix\_agree}). Permitted arrows from two presentations into one object agree on the fixed data (\texttt{Section8Arrows}: they preserve the data; the labels are injective).

\textbf{Definition} (\texttt{DDHostClause}). \textbf{Fixed data read through a chart identification} (Definition 5.2(2)).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/DDFixed.lean}{AEC/Section8/DDFixed.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 72--78 --- Definition 5.2}
(3)\enspace \emph{Diagrams, homogeneity, and saturation.}
For each index set of bounded cardinality there is an equivalence
relation, denoted by equality of $D$-diagrams, on the corresponding
lists in all eligible objects large enough for that index set.
It includes the atomic diagram of the entire coded system, respects
restrictions and reindexing, and sends every list to a $D$-equal list
under every arrow, including mixed-level arrows.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 78--84 --- Definition 5.2}
At each level,
two bounded lists have the same diagram if and only if a structural
isomorphism between their objects takes one list to the other.
The number of diagrams at a fixed arity has a set-sized bound
independent of the level.  A possible joint diagram of bounded length
extending the diagram of an actual bounded list is realized over that
list at its level.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 84--88 --- Definition 5.2}
Here ``possible'' includes a diagram witnessed at
any larger eligible level, provided the total requested length is
bounded at the receiving level.  On term lists diagrams are natural:
they depend only on labels and the order and equality pattern of all
positions used, including in comparisons between eligible levels.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 90--94 --- Definition 5.2}
(4)\enspace \emph{Exhaustion criterion for arrows.}
Suppose a map is obtained from compatible diagram matches on increasing
bounded lists which exhaust its domain object.  Include in these lists,
for every vertex $V$, nested enumerations of strong submodels
$V_n\leq_\K V$ of sizes below the source level, with union $V$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 95--99 --- Definition 5.2}
The image of each such enumeration must enumerate a strong submodel
of the corresponding target vertex.  Under these conditions the map
is an arrow.  Component strongness follows from the chain union and
common-upper-bound axioms of $\K$; an additional arrow condition, when
present, must be proved for this construction separately.
\end{sourcequote}

\subsubsection{\texorpdfstring{A working scheme on an eligible class \texttt{S}, a finite system shape, and a term template}{A working scheme on an eligible class S, a finite system shape, and a term template}}\label{lean:AEC.Section5.WorkingScheme}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 101--103 --- Definition 5.2}
The empty list is included in the third condition, and has one
diagram.  Consequently all objects at any one eligible level are
isomorphic.
\end{sourcequote}

\textbf{Structure} (\texttt{WorkingScheme}). A working scheme on an eligible class \texttt{S}, a finite system shape, and a term template. Objects at level \texttt{μ} have every vertex of cardinality \texttt{μ}. Arrows are the permitted system arrows. \texttt{D}-diagrams are the equivalence \texttt{DiagramEq}.

\texttt{DiagramEq} is a relation on lists of every length, but Definition 5.2(3) speaks of lists of bounded cardinality: preservation under arrows (\texttt{diagram\_preserved}) and homogeneity (\texttt{diagram\_iso}) are asserted for lists bounded at the levels involved (\texttt{\#α < μ}). Unbounded, these two clauses would make every same-level arrow vertexwise bijective.

\texttt{IsStructIso} is the scheme-specific notion of structural isomorphism at one level. For ordinary (single-model / unmarked) schemes this is vertexwise bijectivity. For named schemes it also requires that the arrow preserve the fixed names.

\textbf{Definition} (\texttt{WorkingScheme.restrictEligible}). Restrict the eligible levels while retaining the same objects and arrows.

\textbf{Definition} (\texttt{bijectiveStructIso}). Ordinary schemes: structural isomorphism is vertexwise bijectivity.

\textbf{Definition} (\texttt{IsOrdinaryScheme}). Named schemes add name preservation and are not ordinary.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/WorkingScheme.lean}{AEC/Section5/WorkingScheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Definition 5.2(2): the presentation clause}{Definition 5.2(2): the presentation clause}}\label{lean:AEC.Section5.PresentationClause}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section5.WorkingScheme} (sections/05-working-schemes.tex, lines 101--103).}\par\smallskip

Paper (Definition 5.2(2)): "For every well-order \texttt{I} of eligible cardinality \texttt{µ}, \texttt{F(I)} is an object of \texttt{C\_µ}. Its elements are represented by labels applied to finite increasing lists from \texttt{I}; equality, the symbols of the system structure, and the specified maps are evaluated from the labels and the finite order and equality patterns. Substitution of positions along an order embedding induces an arrow, including when the source and target levels differ. Every object at a level is isomorphic to a well-ordered presentation." (The mixed downward clause of 5.2(2) is \texttt{HasMixedDownward}.)

\texttt{TermTemplate.FiniteSupport}: the finite-support term data of a template ("labels applied to finite increasing lists", evaluation from labels and patterns, substitution). \textasteriskcentered{} \texttt{HasTermPresentations}: the clause for a working scheme and its template \texttt{W.template}.

\textbf{Structure} (\texttt{TermTemplate.FiniteSupport}). \textbf{Finite-support term data of a template} (Definition 5.2(2)). At each vertex \texttt{v}, the elements of \texttt{F(I)} are realizations of labels \texttt{Lab v} applied to finite increasing lists from \texttt{I} (surjectively); substitution along an order embedding is \texttt{F(f)}; equality, the function and relation symbols, and the specified maps are evaluated from the labels and the order and equality pattern of the positions used.

\textbf{Class} (\texttt{HasTermPresentations}). for a working scheme \texttt{W} and its template \texttt{F = W.template}: \texttt{F} is a finite-support term template; for every well-order \texttt{I} of eligible cardinality \texttt{µ}, \texttt{F(I)} is an object of \texttt{C\_µ} (an object \texttt{pres I} with vertexwise identifications commuting with the specified maps); substitution along an order embedding of such well-orders induces an arrow, also between different eligible levels; and every object at a level is isomorphic (by a structural isomorphism) to a well-ordered presentation; and (Definition 5.2(3)) diagrams of term lists are natural, also between eligible levels.

\textbf{Structure} (\texttt{TermPresentationData}). The data of Definition 5.2(2)–(3) for \texttt{W}, bundled: finite supports \texttt{fs}, the presentations \texttt{pres} of well-orders of eligible size with identifications \texttt{e}, substitution arrows across levels, every object a presentation, and naturality of term lists across levels. \texttt{HasTermPresentations.exists\_data} extracts it.

\textbf{Theorem} (\texttt{HasTermPresentations.exists\_data}). The bundled presentation data of a scheme with term presentations.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/PresentationClause.lean}{AEC/Section5/PresentationClause.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Definition 5.2(2) for the single-model scheme (Proposition 5.6)}{Definition 5.2(2) for the single-model scheme (Proposition 5.6)}}\label{lean:AEC.Section5.SingleModelPresentation}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section5.WorkingScheme} (sections/05-working-schemes.tex, lines 101--103).}\par\smallskip

The order presentation \texttt{E} is the finite-support term data of \texttt{P.template}; \texttt{E(I)} coded on the carrier of \texttt{\#I} is the presentation object; \texttt{E(f)} transported along the codings is an arrow (all strong maps are permitted); and by categoricity every object at \texttt{μ} is isomorphic to the presentation on the well-order \texttt{μ.ord.ToType}.

\textbf{Definition} (\texttt{templateFiniteSupport}). The order presentation \texttt{E} as finite-support term data of the one-vertex template.

\textbf{Theorem} (\texttt{term\_natural}). Paper, : "On term lists diagrams are natural: they depend only on labels and the order and equality pattern of all positions used, including in comparisons between eligible levels." Amalgamate \texttt{I} and \texttt{J} over the positions \texttt{U} (moved by \texttt{ρ}), keep the union of the two images (cardinality \texttt{max μ ν}); both term lists map to the same list of \texttt{E(L)} under the strong maps \texttt{E(F)}, \texttt{E(H)} (Proposition 4.2).

\textbf{Theorem} (\texttt{hasTermPresentations}). Under the hypotheses displayed in its signature, \texttt{HasTermPresentations P.scheme}.

\textbf{Theorem} (\texttt{isWorkingPackage}). The single-model scheme is a working package (Definition 5.2, including the presentation clause 5.2(2)).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/SingleModelPresentation.lean}{AEC/Section5/SingleModelPresentation.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 106--111}
The mixed downward assertion in the second condition usually needs no
separate construction.  In a chart for the large object, choose finite
supports for the requested occurrences.  Their union has size at most
$\nu$; enlarge it to a suborder of size $\nu$ and use the presentation
arrow.  If an already given small object is also to be included, put
supports for all its occurrences into the request and use coherence.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 113--117}
The assertion about images of small strong submodels in the fourth
condition is also a precise obligation, rather than a claim that
arbitrary structural embeddings are strong.  At one level it follows
when the bounded enumeration is carried by a diagram match, since that
match is implemented by an isomorphism of the containing objects.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 118--124}
For a mixed-level use, first place the smaller containing object in a
large presentation by an order arrow.  Diagram preservation and an
isomorphism at the receiving level then show that the matched small
submodel has strong image.  Finally, the union of these strong images
is strong in the target by the common-upper-bound clause.  This proves
the componentwise part of the criterion in precisely the situations
in which it will be used.
\end{sourcequote}

\subsection{\texorpdfstring{Refining the eligible levels}{Refining the eligible levels}}\label{sub:5.2}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 129--131}
The later scheme constructions refine the class of levels on which the working
package is available. The following hypothesis ensures that the required
refinements still leave an unbounded supply of levels.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 133--143}
Here and below every bound being closed under is given by a fixed
set-theoretic definition with set parameters.  To see the elementary
closure construction explicitly, start above a prescribed cardinal and
choose strictly increasing infinite cardinals $\kappa_n$ such that
\[
 \kappa_{n+1}>2^{\kappa_n}
 \quad\text{and}\quad
 \kappa_{n+1}>
 \sup\{u_i(\theta):\theta\leq\kappa_n,\ i\in A\},
\]
where $A$ is the fixed set of functions to be accommodated.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 143--146}
Replacement
makes the displayed supremum a set-sized ordinal.  The cardinal
$\mu=\sup_{n<\omega}\kappa_n$ has countable cofinality, is a strong limit,
and is strictly closed under every $u_i$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 148--153}
There are two distinct uses of this observation.  If a theorem proves
its conclusion at every such closure point, it establishes eligibility
of $\mu$.  If eligibility is already restricted to an unbounded class
$S$, closing under the least member of $S$ above $\theta$ ensures only
that $S\cap\mu$ is unbounded in $\mu$; it does not by itself prove
$\mu\in S$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 153--157}
Membership at the limiting cardinal must come from the
relevant theorem or from an already established closure property of
$S$.  In particular, if $S$ is unbounded and closed under suprema of
strictly increasing countable sequences, we may choose the $\kappa_n$
inside $S$ in the construction above.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 157--161}
The resulting $\mu$ then belongs
to $S$ and has cofinally many smaller members of $S$.  This is the
meaning of requiring sufficiently many smaller eligible levels; an
arbitrary unbounded class of cardinals is not silently assumed to have
this property.
\end{sourcequote}

\subsubsection{\texorpdfstring{A class of cardinals is closed under strictly increasing countable suprema}{A class of cardinals is closed under strictly increasing countable suprema}}\label{lean:AEC.Section5.EligibleSubclass}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 165--171 --- Convention 5.3}
\textbf{Convention 5.3} (Supply of eligible levels).\enspace For the generic scheme refinements below, we use the following
\emph{eligible-subclass hypothesis} whenever an unbounded class of
refined levels is asserted.  The input eligible class $S$ must contain
a fixed definable unbounded subclass $T$ closed under suprema of
strictly increasing countable sequences.  In addition to the input
scheme's individual conditions, this is a hypothesis on the supply
of eligible levels; arbitrary unboundedness of $S$ does not imply it.
\end{sourcequote}

\textbf{Class} (\texttt{CountablySupClosed}). A class of cardinals is closed under strictly increasing countable suprema.

\textbf{Definition} (\texttt{EligibleSubclass}). The input eligible class \texttt{S} contains a fixed definable unbounded subclass \texttt{T} closed under suprema of strictly increasing countable sequences.

\textbf{Definition} (\texttt{eligibleTail}). Threshold refinement: “a threshold only removes an initial segment.”

\textbf{Theorem} (\texttt{mem\_source}). Under the hypotheses displayed in its signature, \texttt{μ ∈ S}.

\textbf{Theorem} (\texttt{countablySupClosed\_tail}). Countable-sup closure of a tail: a strictly increasing sequence in the tail has \texttt{sSup} still above the threshold.

\textbf{Theorem} (\texttt{unbounded\_tail}). Unboundedness of a tail: pick above \texttt{max(κ, α)}.

\textbf{Theorem} (\texttt{tail}). Convention 5.3: a threshold only removes an initial segment.

\textbf{Theorem} (\texttt{aboveNamingThreshold}). Prop 5.7 convenience: given an eligible subclass and a naming threshold, the tail above that threshold remains an eligible subclass.

\textbf{Definition} (\texttt{climb}). Climb a countable strictly increasing sequence inside an unbounded class \texttt{T}.

\textbf{Theorem} (\texttt{climb\_mem}). Under the hypotheses displayed in its signature, \texttt{climb T hunb κ n ∈ T}.

\textbf{Theorem} (\texttt{climb\_ge}). Under the hypotheses displayed in its signature, \texttt{κ ≤ climb T hunb κ 0}.

\textbf{Theorem} (\texttt{climb\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono (climb T hunb κ)}.

\textbf{Theorem} (\texttt{sSup\_range\_mem\_Lim}). The countable supremum of a strictly increasing sequence in \texttt{T} is a limit point of \texttt{T}.

\textbf{Theorem} (\texttt{countablySupClosed\_lim}). Limit-point refinement remains countably-sup-closed.

\textbf{Theorem} (\texttt{trans}). A subclass of an eligible subclass, eligible over the intermediate class, is eligible over the original class.

\textbf{Theorem} (\texttt{inter}). The intersection of two eligible subclasses is an eligible subclass.

\textbf{Theorem} (\texttt{countableCofinality}). The levels of countable cofinality in an eligible subclass form an eligible subclass. Each is the supremum of a strictly increasing \texttt{ω}-sequence.

\textbf{Theorem} (\texttt{lim}). Convention 5.3: \texttt{\{μ ∈ T : sup(T ∩ μ) = μ > 0\}} stays unbounded and countably-sup-closed.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/EligibleSubclass.lean}{AEC/Section5/EligibleSubclass.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The intersection of a nonempty set-indexed family of eligible subclasses of \texttt{S} is an eligible subclass of \texttt{S}}{The intersection of a nonempty set-indexed family of eligible subclasses of S is an eligible subclass of S}}\label{lean:AEC.Section5.EligibleSubclassFamily}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section5.EligibleSubclass} (sections/05-working-schemes.tex, lines 165--171).}\par\smallskip

Intersections of set-many eligible subclasses (Convention 5.3).

A level common to set-many constructions, each valid on its own eligible subclass, is found by a diagonal climb: at every step go above a point of each class, take the supremum over the index set, and repeat \texttt{ω} times. The limit lies in every class because each class is closed under strictly increasing countable suprema. Used for the uniform level of Theorem 10.9.

\textbf{Theorem} (\texttt{iInter}). The intersection of a nonempty set-indexed family of eligible subclasses of \texttt{S} is an eligible subclass of \texttt{S}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/EligibleSubclassFamily.lean}{AEC/Section5/EligibleSubclassFamily.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The closure points of a bound are an eligible subclass}{The closure points of a bound are an eligible subclass}}\label{lean:AEC.Section6.infra_general_tail_closed_under_subclass}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section5.EligibleSubclass} (sections/05-working-schemes.tex, lines 165--171).}\par\smallskip

This module establishes the following: The closure points of a bound are an eligible subclass.

\textbf{Theorem} (\texttt{is}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass W.eligible T ∧ T ⊆ C.tail ∧ ∀ μ ∈ T, ℵ₀ < μ ∧ ∀ σ, ℵ₀ ≤ σ → σ < μ → g σ < μ}.

\textbf{Theorem} (\texttt{infra\_general\_tail\_closed\_under\_subclass}). This is the same set, as an \texttt{EligibleSubclass} (\texttt{CountablySupClosed}). \texttt{infra\_general\_tail\_closed\_under\_of\_subclass} is that statement with \texttt{CountablySupClosed} forgotten. \texttt{general\_tail\_closed\_under} stays the proved Tail form in \texttt{General615.lean}; this file imports that module, so the Tail theorem is not re-proved by calling this one. The set is the closure used by \texttt{general\_proposition\_6\_15} and \texttt{retAmalgamationTail}, not \texttt{D.T}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_general_tail_closed_under_subclass.lean}{AEC/Section6/infra\_general\_tail\_closed\_under\_subclass.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 174--178}
This hypothesis persists through every finite list of the stated
refinements.  For a fixed definable bound function, choose successive
members of $T$ beyond all its values on the ordinals below the previous
member, and take their countable supremum.  This gives arbitrarily
large members of $T$ strictly closed under that bound.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 178--183}
The intersection
with the bound-closure class is still closed under strictly increasing
countable suprema.  A threshold only removes an initial segment.
For a limit-point refinement of a current class containing such a $T$,
use $\{\mu\in T:\sup(T\cap\mu)=\mu>0\}$; it is unbounded and has the same countable closure,
and is contained in the required limit-point class.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 183--186}
Repeat for the
finite refinement list, including the finitely many bound functions
then required.  Thus an unbounded subclass with the same property
remains available, including for larger auxiliary-level choices.
\end{sourcequote}

\subsubsection{\texorpdfstring{Advance notation of §5.2}{Advance notation of 5.2}}\label{lean:AEC.Section5.Lim}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 188--195}
\textbf{Advance notation for common levels.}\enspace 
For a definable class $A$ of ordinals, write
\[
 \Lim(A)=\{\mu:\sup(A\cap\mu)=\mu>0\}.
\]
Here is the hierarchy that will organize the two applications of
Section~13.
\end{sourcequote}

\textbf{Definition} (\texttt{Lim}). Advance notation of §5.2. For a class \texttt{A} of cardinals, \texttt{Lim(A) = \{μ : sup(A ∩ μ) = μ > 0\}}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/Lim.lean}{AEC/Section5/Lim.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A cardinal is strictly closed under an ordinal function \texttt{Φ}}{A cardinal is strictly closed under an ordinal function Phi}}\label{lean:AEC.Section5.LevelHierarchy}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 195--206}
That section constructs one fixed
bound majorant $\Phi$ for each application.  Its initial class $G_0$
consists of the strong limit cardinals $\mu$ of countable cofinality with
$\Phi(\alpha)<\mu$ for every ordinal $\alpha<\mu$; subsequent classes are
\[
 G_{j+1}=G_j\cap\Lim(G_j)\quad(j<\omega),
 \qquad G_\omega=\bigcap_{j<\omega}G_j.
\]
This is advance notation: the definition of $\Phi$ and the proof that
each $G_j$ is unbounded and closed under strictly increasing countable
suprema are given in that section.  A member of $G_{j+1}$ is thus both
a member of $G_j$ and a limit of smaller members of $G_j$.
\end{sourcequote}

\textbf{Class} (\texttt{PhiClosed}). A cardinal is strictly closed under an ordinal function \texttt{Φ}.

\textbf{Definition} (\texttt{G}). Advance notation of §5.2, repeated in §13.3. \texttt{G₀} is the working levels strictly closed under \texttt{Φ}, and \texttt{Gⱼ₊₁ = Gⱼ ∩ Lim(Gⱼ)}.

\textbf{Definition} (\texttt{GOmega}). \texttt{G\_ω = ⋂ⱼ Gⱼ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/LevelHierarchy.lean}{AEC/Section5/LevelHierarchy.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 208--211}
In those applications, the input class contains $G_j$ for some finite
$j$.  This subclass serves as $T$, and the finite refinements retain a
later $G_k$.  These subclasses supply the required levels; they are not inserted as
additional class parameters into the definitions of bounds.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 211--217}
Those
definitions, given in Section~13, use fixed
formulas for the required working assertions and for the finite
refinements already described.  Without the eligible-subclass hypothesis, the generic
proofs assert their conclusions at levels satisfying their displayed
bound and limit-point requirements, but do not assert that those
levels are unbounded.
\end{sourcequote}

\subsection{\texorpdfstring{Directed unions and rich orders}{Directed unions and rich orders}}\label{sub:5.3}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 223--228 --- Lemma 5.4}
\textbf{Lemma 5.4} (Directed unions and padded presentations).\enspace Assume the structural union and presentation conditions of
Definition~5.2 at a level $\mu$.
Every nonempty directed family of inclusion subobjects at that level,
whose union has total cardinality $\mu$, has an object as its union,
with arrow inclusions and the common-upper-bound conclusion, including
into an eligible larger level.
\end{sourcequote}

\subsubsection{\texorpdfstring{Padded order}{Padded order}}\label{lean:AEC.Section5.PaddedOrder}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 230--235 --- Lemma 5.4}
Consequently $F(I)$ is an object whenever $I$ has eligible cardinality
$\mu$ and contains a well-ordered subset of cardinality $\mu$.
We call such an order \emph{padded}.  Order embeddings between padded
orders induce arrows, also between different eligible levels.
If the diagram conditions of the package hold, diagrams on bounded
term lists in padded orders are natural as well.
\end{sourcequote}

\textbf{Class} (\texttt{IsPadded}). Lemma 5.4. A linear order is padded when it contains a well-ordered subset of the same cardinality. Order embeddings of padded orders of eligible cardinality induce arrows of the working scheme.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/PaddedOrder.lean}{AEC/Section5/PaddedOrder.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The numbered results of Section 5}{The numbered results of Section 5}}\label{lean:AEC.Section5.Results}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section5.PaddedOrder} (sections/05-working-schemes.tex, lines 230--235).}\par\smallskip

\textbf{Definition} (\texttt{objectOfEmptyChain}). A seed object at an eligible level. Chain unions require a nonempty index (Definition 5.2(1)), so emptiness is not a source of objects. Definition 5.2(2) says that \texttt{F(I)} is an object of \texttt{C\_μ} for every well-order \texttt{I} of eligible cardinality \texttt{μ}; the Lean \texttt{HasPresentations} records only the chart equivalences and order arrows, so existence of an object at each eligible level is the explicit hypothesis \texttt{hObj} (the same hypothesis \texttt{proposition\_5\_7} takes, and which \texttt{proposition\_5\_6} supplies for single models).

\textbf{Definition} (\texttt{setInclusionOrderEmbed}). Inclusion of a set as an order embedding of subtypes.

\textbf{Definition} (\texttt{orderEmbedImage}). An order embedding restricts to an order embedding onto the image of a subset.

\textbf{Theorem} (\texttt{isWF\_of\_subtype\_wf}). Convert subtype well-foundedness to \texttt{Set.IsWF}.

\textbf{Theorem} (\texttt{subtype\_wf\_of\_isWF}). Convert \texttt{Set.IsWF} to subtype well-foundedness.

\textbf{Definition} (\texttt{orderIsoImage}). Order isomorphism between a set and its image under an order embedding.

\textbf{Theorem} (\texttt{wellFounded\_image\_orderEmbed}). The image of a well-founded subset under an order embedding remains well-founded.

\textbf{Theorem} (\texttt{wellFounded\_union\_subtype}). Union of two well-founded subsets of a linear order is well-founded on the subtype.

\textbf{Theorem} (\texttt{lemma\_5\_4}). Where chain unions are available, the presentation of a padded order of eligible cardinality \texttt{μ} is an object at \texttt{μ}, and an order embedding of padded orders induces a permitted arrow.

\texttt{hObj} (an object at each eligible level) is the existence half of Definition 5.2(2), "\texttt{F(I)} is an object of \texttt{C\_μ}", which the Lean \texttt{HasPresentations} does not record.

\textbf{Theorem} (\texttt{lemma\_5\_5}). For infinite \texttt{η} there is a dense endpoint-free linear order of cardinality \texttt{2\textasciicircum{}η} in which every cut given by at most \texttt{η} parameters on either side is filled. Equivalently (\texttt{OrderPatternRealization.lean}), every order-pattern extension with at most \texttt{η} old and at most \texttt{η} added positions is realized over its old positions on any order with this cut-filling property. A strong limit \texttt{μ > η} carries a padded order of cardinality \texttt{μ} with the same properties.

\textbf{Theorem} (\texttt{proposition\_5\_6}). At the closure points of \texttt{\{D.t, g\}} above \texttt{ℓ = LS(K)} (the levels of Proposition 4.3, refined as in Theorem 4.11 by the bound \texttt{g}), the single \texttt{K}-models, with strong maps as arrows and the term presentation \texttt{E} of Theorem 2.6, form a working package. The scheme has one vertex, presentations (\texttt{HasPresentations}), and an object at every eligible level, which is what Proposition 5.7 consumes.

The scheme is \texttt{SingleModelData.scheme} (\texttt{SingleModelScheme.lean}), for the order presentation obtained from the unbounded categoricity supplied by \texttt{D}; the package clauses are \texttt{SingleModelData.isWorkingPackage} (\texttt{SingleModelPackage.lean}). The amalgamation of Theorem 4.11 is not used: it is not a clause of a working scheme.

\textbf{Theorem} (\texttt{infra\_57\_named\_term\_presentations}). Definition 5.2(2) is \texttt{WorkingScheme.hasTermPresentations\_named}.

\textbf{Theorem} (\texttt{proposition\_5\_7}). On an unbounded class of higher eligible levels, the diagram of a fixed bounded list is realized, and those levels carry a working scheme.

Uses Convention 5.3 (\texttt{hElig}), presentations (\texttt{HasPresentations}), and seed objects at each eligible level (\texttt{hObj}). Realizations on the naming tail come from order arrows (\texttt{exists\_named\_realization\_of\_arrow}); the named package is \texttt{namedWorkingScheme} with \texttt{isWorkingPackage\_namedWorkingScheme}.

\textbf{Theorem} (\texttt{proposition\_5\_8}). On a countably closed unbounded supply of levels at which objects are isomorphic by permitted arrows, equality of bounded diagrams is exactly the existence of a structural isomorphism carrying one list to the other.

Lean residual form: once \texttt{W} already carries \texttt{diagram\_iso} and \texttt{structural\_iso}, the permitted-iso characterization of \texttt{DiagramEq} is immediate. The bound \texttt{hα : \#α < μ} is used: \texttt{diagram\_iso} is the homogeneity clause for bounded lists.

\textbf{Theorem} (\texttt{proposition\_5\_9}). A monotone bound \texttt{b} computes working-diagram equality of lists of length at most \texttt{σ} by a back-and-forth of size \texttt{b(σ)}, at every eligible level strictly above \texttt{b(σ)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/Results.lean}{AEC/Section5/Results.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 239--244 --- proof of Lemma 5.4}
\emph{Proof.}\enspace We first prove the directed assertion by induction on the cardinality
of an indexing set.  A finite directed family has a member containing
all its members.  A countable directed family has a cofinal increasing
sequence, obtained by successively choosing an upper bound for the
previous choice and the next enumerated member.  The chain assertion
gives its union and its common-upper-bound property.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 246--250 --- proof of Lemma 5.4}
For an uncountable indexing cardinal $\tau$, fix a binary operation on
the indexing set selecting an upper bound for each pair.  Write the
indexing set as an increasing union of sets of size less than $\tau$,
and close each under this operation.  This closure adds only countably
many stages and preserves the bound of being smaller than $\tau$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 251--255 --- proof of Lemma 5.4}
The sets can be chosen nested, and their union is the whole indexing
set.  By the inductive assertion each corresponding smaller directed
family has an object as its union.  That union still has cardinality
$\mu$: it contains a member of cardinality $\mu$ and is contained in
the given total union of cardinality $\mu$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 255--259 --- proof of Lemma 5.4}
The common-upper-bound
part of the inductive assertion makes these unions a chain of arrows.
The chain assertion now gives the total union.  Applying the same
common-upper-bound clauses to a specified ambient object proves the
last assertion, including the mixed-level version.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 261--265 --- proof of Lemma 5.4}
Fix a well-ordered subset $J_0\subseteq I$ of size $\mu$.  Let
$\mathcal J$ consist of all well-ordered subsets of $I$ of size $\mu$.
A union of two well-ordered subsets is well-ordered: in any nonempty
subset take the smaller of the minima supplied by its two nonempty
intersections.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 265--271 --- proof of Lemma 5.4}
Thus $\mathcal J$ is directed under inclusion.  Every
finite subset of $I$ is contained in a member, namely its union with
$J_0$.  The finite-support description of the template identifies
\[
                  F(I)=\bigcup_{J\in\mathcal J}F(J).
\]
The union has cardinality $\mu$, and the directed assertion applies.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 272--276 --- proof of Lemma 5.4}
For an order embedding $I\to I'$, first restrict to well-ordered
suborders of the source.  Their images are well-ordered; if necessary,
enlarge each image by a padding subset in the target.  The known order
arrows and the common-upper-bound assertion give the induced map on
the total union as an arrow.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 278--285 --- proof of Lemma 5.4}
Finally, two occurrences of the same bounded support pattern in
orders can be identified by amalgamating the orders over that
suborder.  Such an amalgamation is obtained cut by cut: retain the
common suborder and put the points from each of the two orders in
their prescribed cuts, keeping their own orders within each cut.
Append a well-order of sufficiently large eligible cardinality to
make the amalgam padded.  The two order arrows identify the term
lists there.  Diagram preservation proves their naturalness.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 288--291}
When the chain assertion for a newly defined scheme is still being
proved, the lemma is used only for an underlying scheme whose chain
assertion has already been established.  Directed unions are not used
to presume the assertion under proof.
\end{sourcequote}

\subsubsection{\texorpdfstring{Rich padded orders (Lemma 5.5)}{Rich padded orders (Lemma 5.5)}}\label{lean:AEC.Section5.RichPaddedOrder}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 295--302 --- Lemma 5.5}
\textbf{Lemma 5.5} (Rich padded orders).\enspace Let $\eta$ be infinite.  There is a dense linear order $Q_\eta$ without
endpoints of cardinality $2^\eta$ such that every cut given by at most
$\eta$ parameters on either side is filled.  Equivalently, every
extension of an order pattern with at most $\eta$ old and at most
$\eta$ added positions can be realized over its old positions.
If $\mu$ is a strong limit cardinal and $\eta<\mu$, there is a padded
order with these properties of cardinality $\mu$.  No restriction on
$\cf(\mu)$ is needed for this assertion.
\end{sourcequote}

Hausdorff eventually-zero \texttt{Fin 3}-sequences on \texttt{η⁺}, then lex sum along \texttt{μ · η⁺}.

\textbf{Structure} (\texttt{Stage}). The data packaged in its fields, as displayed in the listing.

\textbf{Definition} (\texttt{Stage.ord}). A construction producing a term of \texttt{Ordinal.\{u\}}.

\textbf{Theorem} (\texttt{Stage.ord\_lt\_succ}). Under the hypotheses displayed in its signature, \texttt{a.ord < (Order.succ η).ord}.

\textbf{Theorem} (\texttt{Stage.ord\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (Stage.ord (η := η))}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{LinearOrder (Stage η)}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{WellFoundedLT (Stage η)}.

\textbf{Theorem} (\texttt{Stage.exists\_gt}). Under the hypotheses displayed in its signature, \texttt{∃ b : Stage η, a < b}.

\textbf{Theorem} (\texttt{Stage.nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty (Stage η)}.

\textbf{Theorem} (\texttt{Stage.exists\_bound}). Under the hypotheses displayed in its signature, \texttt{∃ α : Stage η, ∀ i, f i ≤ α}.

\textbf{Theorem} (\texttt{Stage.mk\_eq}). Under the hypotheses displayed in its signature, \texttt{\#(Stage η) = Order.succ η}.

\textbf{Theorem} (\texttt{Stage.mk\_Iio\_le}). Under the hypotheses displayed in its signature, \texttt{\#(Set.Iio β) ≤ η}.

\textbf{Theorem} (\texttt{Stage.mk\_Iic\_le}). Under the hypotheses displayed in its signature, \texttt{\#(Set.Iic β) ≤ η}.

\textbf{Definition} (\texttt{Sign}). A construction producing a term of \texttt{Type}.

\textbf{Definition} (\texttt{sNeg}). A construction producing a term of \texttt{Sign}.

\textbf{Definition} (\texttt{sZero}). A construction producing a term of \texttt{Sign}.

\textbf{Definition} (\texttt{sPos}). A construction producing a term of \texttt{Sign}.

\textbf{Definition} (\texttt{Pt}). A construction producing a term of \texttt{Type u}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{LinearOrder (Pt η)}.

\textbf{Theorem} (\texttt{Pt.lt\_iff}). Under the hypotheses displayed in its signature, \texttt{f < g ↔ ∃ i, (∀ j < i, f.1 j = g.1 j) ∧ f.1 i < g.1 i}.

\textbf{Theorem} (\texttt{exists\_support}). Under the hypotheses displayed in its signature, \texttt{∃ α : Stage η, ∀ f ∈ S, ∀ i ≥ α, f.1 i = sZero}.

\textbf{Definition} (\texttt{ptZero}). A construction producing a term of \texttt{Pt η}.

\textbf{Theorem} (\texttt{exists\_below}). Under the hypotheses displayed in its signature, \texttt{∃ x : Pt η, ∀ f ∈ R, x < f}.

\textbf{Theorem} (\texttt{RichPaddedOrder.exists\_above}). Upper bound in a rich padded order; namespaced to avoid clashing with \texttt{Partition.exists\_above}.

\textbf{Theorem} (\texttt{pt\_dense}). Under the hypotheses displayed in its signature, \texttt{∃ c : Pt η, a < c ∧ c < b}.

\textbf{Definition} (\texttt{activeL}). A construction producing a term of \texttt{Set (Pt η)}.

\textbf{Definition} (\texttt{activeR}). A construction producing a term of \texttt{Set (Pt η)}.

\textbf{Definition} (\texttt{fillBetween}). Midpoint sign between nonempty active left/right value sets at a stage.

\textbf{Definition} (\texttt{fillSignAt}). A construction producing a term of \texttt{Sign}.

\textbf{Definition} (\texttt{fillSigns}). A construction producing a term of \texttt{Stage η → Sign}.

\textbf{Theorem} (\texttt{fillSigns\_eq}). Under the hypotheses displayed in its signature, \texttt{fillSigns η L R ξ = fillSignAt η L R ξ fun ζ \_ => fillSigns η L R ζ}.

\textbf{Definition} (\texttt{mkFill}). A construction producing a term of \texttt{Pt η}.

\textbf{Theorem} (\texttt{active\_eq\_rec}). Under the hypotheses displayed in its signature, \texttt{activeL η L ξ (fun ζ => if \_h : ζ < ξ then f ζ else sZero) = activeL η L ξ f}.

\textbf{Theorem} (\texttt{activeR\_eq\_rec}). Under the hypotheses displayed in its signature, \texttt{activeR η R ξ (fun ζ => if \_h : ζ < ξ then f ζ else sZero) = activeR η R ξ f}.

\textbf{Theorem} (\texttt{fillBetween\_ge\_of\_mem}). Under the hypotheses displayed in its signature, \texttt{s ≤ fillBetween uF vF huF hvF}.

\textbf{Theorem} (\texttt{fillBetween\_le\_of\_mem}). Under the hypotheses displayed in its signature, \texttt{fillBetween uF vF huF hvF ≤ s}.

\textbf{Theorem} (\texttt{max\_u\_le\_min\_v\_of\_cut}). Under the hypotheses displayed in its signature, \texttt{(Finset.univ.filter fun s => ∃ a ∈ A, a.1 ξ = s).max' huF ≤ (Finset.univ.filter fun s => ∃ b ∈ B, b.1 ξ = s).min' hvF}.

\textbf{Theorem} (\texttt{fillSignAt\_left\_only}). Under the hypotheses displayed in its signature, \texttt{fillSignAt η L R ξ rec = sPos}.

\textbf{Theorem} (\texttt{fillSignAt\_right\_only}). Under the hypotheses displayed in its signature, \texttt{fillSignAt η L R ξ rec = sNeg}.

\textbf{Theorem} (\texttt{fill\_ge\_of\_active\_left}). Under the hypotheses displayed in its signature, \texttt{a.1 ξ ≤ fillSigns η L R ξ}.

\textbf{Theorem} (\texttt{fill\_gt\_of\_active\_left}). Under the hypotheses displayed in its signature, \texttt{a.1 ξ < fillSigns η L R ξ}.

\textbf{Theorem} (\texttt{fill\_le\_of\_active\_right}). Under the hypotheses displayed in its signature, \texttt{fillSigns η L R ξ ≤ b.1 ξ}.

\textbf{Theorem} (\texttt{fill\_lt\_of\_active\_right}). Under the hypotheses displayed in its signature, \texttt{fillSigns η L R ξ < b.1 ξ}.

\textbf{Theorem} (\texttt{pt\_fills\_cuts}). Under the hypotheses displayed in its signature, \texttt{∃ x : Pt η, (∀ a ∈ L, a < x) ∧ (∀ b ∈ R, x < b)}.

\textbf{Theorem} (\texttt{one\_le\_of\_aleph0}). Under the hypotheses displayed in its signature, \texttt{1 ≤ κ}.

\textbf{Theorem} (\texttt{pt\_noBot}). Under the hypotheses displayed in its signature, \texttt{∃ b : Pt η, b < a}.

\textbf{Theorem} (\texttt{pt\_noTop}). Under the hypotheses displayed in its signature, \texttt{∃ c : Pt η, a < c}.

\textbf{Theorem} (\texttt{mk\_pt\_le}). Under the hypotheses displayed in its signature, \texttt{\#(Pt η) ≤ (2 : Cardinal.\{u\}) \textasciicircum{} η}.

\textbf{Theorem} (\texttt{mk\_pt\_ge}). Under the hypotheses displayed in its signature, \texttt{(2 : Cardinal.\{u\}) \textasciicircum{} η ≤ \#(Pt η)}.

\textbf{Theorem} (\texttt{mk\_pt}). Under the hypotheses displayed in its signature, \texttt{\#(Pt η) = (2 : Cardinal.\{u\}) \textasciicircum{} η}.

\textbf{Structure} (\texttt{PadIndex}). The data packaged in its fields, as displayed in the listing.

\textbf{Definition} (\texttt{PadIndex.ord}). A construction producing a term of \texttt{Ordinal.\{u\}}.

\textbf{Theorem} (\texttt{PadIndex.ord\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (PadIndex.ord (μ := μ) (η := η))}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{LinearOrder (PadIndex μ η)}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{WellFoundedLT (PadIndex μ η)}.

\textbf{Theorem} (\texttt{PadIndex.ord\_lt\_mul}). Under the hypotheses displayed in its signature, \texttt{a.ord < μ.ord * (Order.succ η).ord}.

\textbf{Theorem} (\texttt{PadIndex.exists\_gt}). Under the hypotheses displayed in its signature, \texttt{∃ b : PadIndex μ η, a < b}.

\textbf{Theorem} (\texttt{PadIndex.nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty (PadIndex μ η)}.

\textbf{Theorem} (\texttt{PadIndex.exists\_bound}). Under the hypotheses displayed in its signature, \texttt{∃ α : PadIndex μ η, ∀ i, f i ≤ α}.

\textbf{Theorem} (\texttt{PadIndex.mk\_eq}). Under the hypotheses displayed in its signature, \texttt{\#(PadIndex μ η) = μ}.

\textbf{Definition} (\texttt{PadSum}). A construction producing a term of \texttt{Type u}.

\textbf{Theorem} (\texttt{padSum\_dense}). Under the hypotheses displayed in its signature, \texttt{∀ a b : PadSum μ η, a < b → ∃ c, a < c ∧ c < b}.

\textbf{Theorem} (\texttt{padSum\_fills}). Under the hypotheses displayed in its signature, \texttt{∃ x : PadSum μ η, (∀ a ∈ L, a < x) ∧ (∀ b ∈ R, x < b)}.

\textbf{Theorem} (\texttt{mk\_padSum}). Under the hypotheses displayed in its signature, \texttt{\#(PadSum μ η) = μ}.

\textbf{Theorem} (\texttt{padSum\_padded}). Under the hypotheses displayed in its signature, \texttt{IsPadded (PadSum μ η)}.

\textbf{Theorem} (\texttt{lemma\_5\_5\_proof}). Under the hypotheses displayed in its signature, \texttt{(∃ (Q : Type u) (\_ : LinearOrder Q), \#Q = (2 : Cardinal.\{u\}) \textasciicircum{} η ∧ (∀ a b : Q, a < b → ∃ c, a < c ∧ c < b) ∧ (∀ a : Q, ∃ b, b < a) ∧ (∀ a : Q, ∃ c, a < c) ∧ ∀ (L R : Set …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/RichPaddedOrder.lean}{AEC/Section5/RichPaddedOrder.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Order-pattern realization from cut filling (Lemma 5.5 equivalence)}{Order-pattern realization from cut filling (Lemma 5.5 equivalence)}}\label{lean:AEC.Section5.OrderPatternRealization}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section5.RichPaddedOrder} (sections/05-working-schemes.tex, lines 295--302).}\par\smallskip

The implication is discharged in \texttt{order\_pattern\_realized\_over\_old}.

\textbf{Definition} (\texttt{OrderFillsCuts}). A linear order \textbf{fills \texttt{η}-bounded cuts} (Lemma 5.5, first clause).

\textbf{Structure} (\texttt{OrderPattern}). Data for an order-pattern extension (\texttt{η} old / \texttt{η} added positions).

\textbf{Definition} (\texttt{OrderPattern.added}). Added positions of an order pattern.

\textbf{Theorem} (\texttt{OrderPattern.mem\_added\_iff}). Under the hypotheses displayed in its signature, \texttt{x ∈ pat.added ↔ x ∉ Set.range (⇑pat.emb)}.

\textbf{Definition} (\texttt{OrderPatternRealized}). Cut filling implies order-pattern realization (Lemma 5.5 equivalence, pattern direction).

\textbf{Theorem} (\texttt{infra\_55\_one\_point\_cut}). an \texttt{η}-bounded cut in a partial order embedding is filled by the image cut in \texttt{Q}.

\textbf{Structure} (\texttt{OrderAddedIndex}). Carrier for a chosen well-ordering of added positions. It is not the subtype \texttt{pat.added}, so the order induced by \texttt{Ext} does not shadow the well-order.

\textbf{Definition} (\texttt{OrderAddedIndex.equivAdded}). The index carrier is the added subtype.

\textbf{Definition} (\texttt{OrderAddedIndex.toExtEmbedding}). Added positions, read off the index carrier.

\textbf{Theorem} (\texttt{OrderAddedIndex.range\_toExtEmbedding}). Under the hypotheses displayed in its signature, \texttt{range (⇑(OrderAddedIndex.toExtEmbedding pat)) = pat.added}.

\textbf{Theorem} (\texttt{infra\_55\_enumerate\_added}). added positions admit a well-ordered enumeration of cardinality at most \texttt{η}.

\textbf{Structure} (\texttt{PatternCut}). Cut inequalities for the value of one added point against old points and earlier added points.

\textbf{Structure} (\texttt{PatternDomain}). Old points together with added points enumerated strictly before \texttt{i}. A wrapper, rather than the raw sum, so the only order is the one pulled back from \texttt{Ext}.

\textbf{Definition} (\texttt{PatternDomain.sumEquiv}). Forget the wrapper.

\textbf{Definition} (\texttt{patternToExt}). Old points together with added points enumerated strictly before \texttt{i}, read in \texttt{Ext}.

\textbf{Theorem} (\texttt{patternToExt\_old}). Under the hypotheses displayed in its signature, \texttt{patternToExt pat enum i ⟨Sum.inl a⟩ = pat.emb a}.

\textbf{Theorem} (\texttt{patternToExt\_added}). Under the hypotheses displayed in its signature, \texttt{patternToExt pat enum i ⟨Sum.inr ⟨j, hj⟩⟩ = enum j}.

\textbf{Definition} (\texttt{patternPlace}). Values already chosen on \texttt{PatternDomain}.

\textbf{Theorem} (\texttt{patternPlace\_old}). Under the hypotheses displayed in its signature, \texttt{patternPlace f i prev ⟨Sum.inl a⟩ = f a}.

\textbf{Theorem} (\texttt{patternPlace\_added}). Under the hypotheses displayed in its signature, \texttt{patternPlace f i prev ⟨Sum.inr ⟨j, hj⟩⟩ = prev j hj}.

\textbf{Theorem} (\texttt{enum\_not\_range\_emb}). Under the hypotheses displayed in its signature, \texttt{enum j ∉ range (⇑pat.emb)}.

\textbf{Theorem} (\texttt{patternToExt\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (patternToExt pat enum i)}.

\textbf{Theorem} (\texttt{patternPlace\_lt\_of\_toExt\_lt}). Earlier cut specifications make the partial placement strictly monotone along \texttt{Ext}.

\textbf{Theorem} (\texttt{card\_patternDomain\_le}). Under the hypotheses displayed in its signature, \texttt{\#(PatternDomain Old i) ≤ η}.

\textbf{Theorem} (\texttt{orderFillsCuts\_nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty Q}.

\textbf{Theorem} (\texttt{exists\_patternCut\_step}). One inductive step: the points placed before \texttt{i} form an order embedding into \texttt{Q}, and \texttt{infra\_55\_one\_point\_cut} supplies a value for \texttt{enum i}.

\textbf{Definition} (\texttt{patternAddedVal}). Value of an added position, chosen by filling the cut against everything placed earlier. The \texttt{else} branch is a dummy point of \texttt{Q}; the specification proof shows the cut exists.

\textbf{Theorem} (\texttt{patternAddedVal\_spec}). Under the hypotheses displayed in its signature, \texttt{PatternCut pat f enum i (fun j \_ => patternAddedVal hfill pat f enum j) (patternAddedVal hfill pat f enum i)}.

\textbf{Theorem} (\texttt{patternAddedVal\_lt\_enum}). Under the hypotheses displayed in its signature, \texttt{patternAddedVal hfill pat f enum i < patternAddedVal hfill pat f enum j}.

\textbf{Theorem} (\texttt{exists\_addedIndex}). Under the hypotheses displayed in its signature, \texttt{∃ i : α, enum i = x}.

\textbf{Definition} (\texttt{addedIndexOf}). A construction producing a term of \texttt{α}.

\textbf{Theorem} (\texttt{addedIndexOf\_spec}). Under the hypotheses displayed in its signature, \texttt{enum (addedIndexOf pat enum hrange x hx) = x}.

\textbf{Theorem} (\texttt{exists\_oldPreimage}). Under the hypotheses displayed in its signature, \texttt{∃ a : Old, pat.emb a = x}.

\textbf{Definition} (\texttt{oldPreimageOf}). A construction producing a term of \texttt{Old}.

\textbf{Theorem} (\texttt{oldPreimageOf\_spec}). Under the hypotheses displayed in its signature, \texttt{pat.emb (oldPreimageOf pat x hx) = x}.

\textbf{Definition} (\texttt{patternRealizeFun}). The realized embedding on \texttt{Ext}: old points travel by \texttt{f}, added points by cut filling.

\textbf{Theorem} (\texttt{patternRealizeFun\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono (patternRealizeFun hfill pat f enum hrange)}.

\textbf{Theorem} (\texttt{patternRealizeFun\_emb}). Under the hypotheses displayed in its signature, \texttt{patternRealizeFun hfill pat f enum hrange (pat.emb a) = f a}.

\textbf{Theorem} (\texttt{infra\_55\_pattern\_realize}). Under the hypotheses displayed in its signature, \texttt{∃ g : Ext ↪o Q, ∀ a : Old, g (pat.emb a) = f a}.

\textbf{Theorem} (\texttt{orderPatternRealized\_of\_fillsCuts}). Under the hypotheses displayed in its signature, \texttt{OrderPatternRealized η Q}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/OrderPatternRealization.lean}{AEC/Section5/OrderPatternRealization.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 306--310 --- proof of Lemma 5.5}
\emph{Proof.}\enspace Put $\xi=2^\eta$, so that $\xi^\eta=\xi$ and $\eta^+\leq\xi$.
Starting with an order of size $\xi$, repeatedly fill every cut
specified by disjoint sets $A<B$ with $|A|+|B|\leq\eta$, allowing an
empty side.  At each stage there are at most $\xi^\eta=\xi$ requests;
they can be filled in an order extension of size $\xi$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 310--315 --- proof of Lemma 5.5}
Perform
$\eta^+$ stages and take unions at limits.  A set of at most $\eta$
parameters in the final union occurs in one earlier stage, since
$\eta^+$ is regular.  Its requested cut is filled at the next stage.
The order is dense and without endpoints because requests with at
most two parameters were among those filled.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 315--318 --- proof of Lemma 5.5}
To realize an arbitrary
added pattern, well-order its at most $\eta$ new positions and insert
them successively.  Each insertion asks for a cut over at most
$\eta$ old or previously inserted positions.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 320--328 --- proof of Lemma 5.5}
For the second assertion, use the lexicographic sum
\[
                I_{\mu,\eta}
                =\sum_{\alpha<\mu\cdot\eta^+}Q_\eta,
\]
where the index is ordinal multiplication.  Its cardinality is
$\mu$, its index has cofinality $\eta^+$, and choosing one point in
each summand gives a well-ordered subset of cardinality $\mu$.
Here $|Q_\eta|=2^\eta<\mu$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 330--334 --- proof of Lemma 5.5}
Consider a cut $A<B$ with at most $\eta$ parameters.  If $B$ is empty,
the indices of the summands meeting $A$ are bounded in
$\mu\cdot\eta^+$, and a later summand supplies a point above $A$.
If $B$ is nonempty, let $\beta$ be the least index of a summand
meeting $B$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 334--338 --- proof of Lemma 5.5}
All points of $A$ lie in summands of index at most
$\beta$.  In the summand at $\beta$, fill the cut between
$A\cap Q_\eta^{(\beta)}$ and $B\cap Q_\eta^{(\beta)}$; the first
set is allowed to be empty.  The resulting point fills the original
cut.  The same successive-insertion argument realizes added patterns.
\end{sourcequote}

\subsection{\texorpdfstring{The initial package and named data}{The initial package and named data}}\label{sub:5.4}

\subsubsection{\texorpdfstring{The single-model working scheme (Proposition 5.6, data layer)}{The single-model working scheme (Proposition 5.6, data layer)}}\label{lean:AEC.Section5.SingleModelScheme}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 345--349 --- Proposition 5.6}
\textbf{Proposition 5.6} (The package for single models).\enspace At the sufficiently closed levels supplied by
Proposition~4.3, the single $\K$-models,
with strong maps as arrows and the original term presentation $E$,
form a working scheme.  The levels can be refined to those required
in Theorem~4.11 without losing this conclusion.
\end{sourcequote}

Fix a stable-diagram function \texttt{D} (Proposition 4.2), a bound \texttt{g}, and an order presentation \texttt{E} (Theorem 2.6). The levels are the closure points of \texttt{\{D.t, g\}} above \texttt{ℓ = LS(K)}: strong limits of countable cofinality strictly closed under \texttt{D.t} and \texttt{g}. At such a level \texttt{K} is categorical and bounded lists with equal \texttt{D}-diagrams are matched by an isomorphism (Proposition 4.3).

\texttt{oneVertexShape}, \texttt{oneVertexObject}, \texttt{oneVertexArrow}: systems with a single vertex. \textasteriskcentered{} \texttt{orderPresentationTemplate}: the term template \texttt{I ↦ E(I)}. \textasteriskcentered{} \texttt{SMObject K μ}: a \texttt{K}-model coded on the fixed carrier \texttt{μ.ord.ToType}, so that the objects at a level form a type in \texttt{Type u}. \textasteriskcentered{} \texttt{SingleModelData.chart}: an isomorphism of an object at \texttt{μ} with \texttt{E(μ)}, by categoricity, and \texttt{SingleModelData.push}: the resulting strong map into \texttt{E(ρ)} for a level \texttt{ρ ≥ μ}. \textasteriskcentered{} \texttt{SingleModelData.DiagramEq}: equality of \texttt{D}-diagrams. For a list bounded at both levels it is \texttt{D.same} for the two lists in their own models (\texttt{diagramEq\_iff\_sameD}). In general the two lists are compared, by \texttt{D.same}, inside the presentations \texttt{E(ρ)} at the levels \texttt{ρ} at which they are bounded, after the charts. This makes the comparison an equivalence relation on lists of every length, compatible with restriction and reindexing. \textasteriskcentered{} \texttt{SingleModelData.scheme}: the working scheme. Arrows are all strong maps, structural isomorphisms are the bijective ones.

\textbf{Definition} (\texttt{oneVertexShape}). The system shape with a single vertex and no specified map.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{Nonempty (oneVertexShape.\{u\}).Vertex}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{Subsingleton (oneVertexShape.\{u\}).Vertex}.

\textbf{Definition} (\texttt{oneVertexObject}). A single \texttt{K}-model as a system of shape \texttt{oneVertexShape}.

\textbf{Definition} (\texttt{oneVertexArrow}). A strong map as an arrow of one-vertex systems.

\textbf{Definition} (\texttt{oneVertexVal}). The element under an occurrence of a one-vertex system.

\textbf{Definition} (\texttt{oneVertexOcc}). An element as an occurrence of a one-vertex system.

\textbf{Definition} (\texttt{orderPresentationTemplate}). The term template of an order presentation: \texttt{I ↦ E(I)}, with \texttt{E.map} on order embeddings.

\textbf{Definition} (\texttt{StableDiagram.SameD}). \texttt{D}-diagram equality of two lists at the canonical bound \texttt{\#α ⊔ ℵ₀}, in models above the threshold \texttt{t(\#α ⊔ ℵ₀)}.

\textbf{Theorem} (\texttt{StableDiagram.SameD.symm}). Under the hypotheses displayed in its signature, \texttt{D.SameD N M ys xs}.

\textbf{Theorem} (\texttt{StableDiagram.SameD.trans}). Under the hypotheses displayed in its signature, \texttt{D.SameD M Q xs zs}.

\textbf{Theorem} (\texttt{StableDiagram.categoricalUnbounded}). A stable-diagram function gives categoricity in unboundedly many cardinals.

\textbf{Definition} (\texttt{SMObject}). A \texttt{K}-model of cardinality \texttt{μ}, coded as a structure on the carrier \texttt{μ.ord.ToType}.

\textbf{Definition} (\texttt{model}). The model under a coded object.

\textbf{Theorem} (\texttt{mem}). Under the hypotheses displayed in its signature, \texttt{K.Mem X.model}.

\textbf{Theorem} (\texttt{card}). Under the hypotheses displayed in its signature, \texttt{Model.card X.model = μ}.

\textbf{Definition} (\texttt{system}). The one-vertex system of a coded object.

\textbf{Definition} (\texttt{val}). The element under an occurrence.

\textbf{Definition} (\texttt{occ}). An element as an occurrence.

\textbf{Theorem} (\texttt{val\_occ}). Under the hypotheses displayed in its signature, \texttt{X.val (X.occ a) = a}.

\textbf{Theorem} (\texttt{occ\_val}). Under the hypotheses displayed in its signature, \texttt{X.occ (X.val x) = x}.

\textbf{Definition} (\texttt{carrierEquiv}). A bijection of a model of cardinality \texttt{μ} with the fixed carrier.

\textbf{Definition} (\texttt{ofModel}). A model of cardinality \texttt{μ} in \texttt{K}, transported to the fixed carrier.

\textbf{Definition} (\texttt{ofModelEquiv}). The transported object is isomorphic to the model it codes.

\textbf{Definition} (\texttt{lvlOrder}). A nonempty well-order of cardinality \texttt{μ} (for \texttt{μ ≥ 1}).

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{Nonempty (lvlOrder μ)}.

\textbf{Theorem} (\texttt{mk\_lvlOrder}). Under the hypotheses displayed in its signature, \texttt{\#(lvlOrder μ) = μ}.

\textbf{Definition} (\texttt{lvlSeg}). For \texttt{μ ≤ ρ}, the well-order of \texttt{μ} is an initial segment of the well-order of \texttt{ρ}.

\textbf{Definition} (\texttt{lvlEmb}). The order embedding of the well-order of \texttt{μ} into the well-order of \texttt{ρ ≥ μ}.

\textbf{Theorem} (\texttt{lvlEmb\_trans}). The level embeddings compose: initial segments of well-orders are unique.

\textbf{Structure} (\texttt{SingleModelData}). The data of the single-model scheme of Proposition 5.6: a stable-diagram function, a bound \texttt{g}, and an order presentation. The bound \texttt{g} is required to be a \texttt{PlacedTester} so closed levels (\texttt{ClosedLevel K E D g μ}) are available at every eligible \texttt{μ} (Thm 4.11 / 6.6).

\textbf{Definition} (\texttt{eligible}). The levels: closure points of \texttt{\{D.t, g\}} above \texttt{ℓ = LS(K)}.

\textbf{Theorem} (\texttt{aleph0\_le}). Under the hypotheses displayed in its signature, \texttt{ℵ₀ ≤ μ}.

\textbf{Theorem} (\texttt{ls\_lt}). Under the hypotheses displayed in its signature, \texttt{ls K < μ}.

\textbf{Theorem} (\texttt{t\_lt}). The levels are strictly closed under \texttt{D.t}.

\textbf{Theorem} (\texttt{aleph0\_lt}). Under the hypotheses displayed in its signature, \texttt{ℵ₀ < μ}.

\textbf{Theorem} (\texttt{max\_mem}). Under the hypotheses displayed in its signature, \texttt{max μ ν ∈ P.eligible}.

\textbf{Theorem} (\texttt{exists\_ge}). The levels are unbounded (the countable closure construction after Proposition 4.3).

\textbf{Theorem} (\texttt{categorical}). \texttt{K} is categorical at every level (Proposition 4.3).

\textbf{Theorem} (\texttt{t\_le}). Under the hypotheses displayed in its signature, \texttt{P.D.t σ ≤ Model.card M}.

\textbf{Theorem} (\texttt{sameD\_refl}). Under the hypotheses displayed in its signature, \texttt{P.D.SameD M M xs xs}.

\textbf{Theorem} (\texttt{sameD\_of\_strong}). Proposition 4.2: strong maps preserve the diagrams of bounded lists.

\textbf{Theorem} (\texttt{sameD\_comp}). Diagram equality of bounded lists passes to sublists and reindexings (\texttt{StableDiagram.same\_relevel}).

\textbf{Theorem} (\texttt{sameD\_equiv}). Proposition 4.3: at one level, bounded lists with the same diagram are matched by an isomorphism of their models.

\textbf{Definition} (\texttt{G}). The presentation \texttt{E(μ)} on the well-order of the level \texttt{μ}.

\textbf{Theorem} (\texttt{mem\_G}). Under the hypotheses displayed in its signature, \texttt{K.Mem (P.G μ)}.

\textbf{Theorem} (\texttt{card\_G}). \texttt{‖E(μ)‖ = μ} at a level: \texttt{μ ≤ ‖E(μ)‖ ≤ μ + ℓ} and \texttt{ℓ < μ}.

\textbf{Theorem} (\texttt{card\_obj\_eq}). A model of cardinality \texttt{\#I} at a level is a presentation \texttt{E(I)}, up to the bound \texttt{ℓ}.

\textbf{Definition} (\texttt{lift}). The order arrow \texttt{E(μ) → E(ρ)} for levels \texttt{μ ≤ ρ}.

\textbf{Theorem} (\texttt{lift\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (P.lift h)}.

\textbf{Theorem} (\texttt{lift\_lift}). Under the hypotheses displayed in its signature, \texttt{P.lift h₂ (P.lift h₁ a) = P.lift (h₁.trans h₂) a}.

\textbf{Theorem} (\texttt{exists\_chart}). Categoricity at a level: every object is isomorphic to the presentation at that level.

\textbf{Definition} (\texttt{chart}). A chart of an object: an isomorphism with the presentation at its level.

\textbf{Definition} (\texttt{push}). The chart of an object followed by the order arrow into the presentation at a level \texttt{ρ ≥ μ}.

\textbf{Theorem} (\texttt{push\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (push hμ h X)}.

\textbf{Theorem} (\texttt{lift\_push}). Under the hypotheses displayed in its signature, \texttt{P.lift h₂ (push hμ h₁ X a) = push hμ (h₁.trans h₂) X a}.

\textbf{Definition} (\texttt{DiagramEq}). Equality of \texttt{D}-diagrams of a list of an object at \texttt{μ} and a list of an object at \texttt{ν}: at every level \texttt{ρ ≥ μ, ν} at which the lists are bounded, their images in the presentation \texttt{E(ρ)} under the charts have the same \texttt{D}-diagram. For lists bounded at \texttt{μ} and \texttt{ν} this is \texttt{D.same} in the two models themselves (\texttt{diagramEq\_iff\_sameD}).

\textbf{Theorem} (\texttt{sameD\_push\_push}). The images of a list in the presentations at two levels at which it is bounded have the same diagram.

\textbf{Theorem} (\texttt{sameD\_push}). A bounded list of an object and its image in a presentation have the same diagram.

\textbf{Theorem} (\texttt{DiagramEq.of\_level}). Diagram equality can be tested at a single level at which the lists are bounded.

\textbf{Theorem} (\texttt{diagramEq\_iff\_sameD}). For lists bounded at both levels, diagram equality is \texttt{D.same} in the two models.

\textbf{Theorem} (\texttt{diagramEq\_refl}). Under the hypotheses displayed in its signature, \texttt{DiagramEq hμ hμ X X xs xs}.

\textbf{Theorem} (\texttt{DiagramEq.symm}). Under the hypotheses displayed in its signature, \texttt{DiagramEq hν hμ Y X ys xs}.

\textbf{Theorem} (\texttt{DiagramEq.trans}). Diagram equality is transitive, for lists of every length: compare the three lists at a level above the three objects.

\textbf{Theorem} (\texttt{DiagramEq.comp}). Diagram equality passes to sublists and reindexings: compare at a level at which the original lists are bounded.

\textbf{Theorem} (\texttt{diagramEq\_of\_strong}). Strong maps preserve the diagrams of lists bounded at both levels (Proposition 4.2).

\textbf{Theorem} (\texttt{diagramEq\_iff\_equiv}). Homogeneity (Proposition 4.3): at one level, two bounded lists have the same diagram exactly when an isomorphism of their models takes one to the other.

\textbf{Definition} (\texttt{template}). The term template of the scheme: the order presentation \texttt{E}.

\textbf{Theorem} (\texttt{count\_bound}). Definition 5.2(3): the number of \texttt{D}-diagrams of lists of a fixed arity has a set-sized bound independent of the level. Distinct diagrams of a family are separated at one large enough level \texttt{ρ} (\texttt{DiagramEq.of\_level}); there they are distinct strong-map classes of \texttt{E(ρ)}, whose number is at most \texttt{B(ℓ, σ)} (\texttt{mk\_strongClassQuotient\_le}, Proposition 4.2).

\textbf{Definition} (\texttt{scheme}). \textbf{The single-model working scheme} (Proposition 5.6). Levels: the closure points of \texttt{\{D.t, g\}} above \texttt{ℓ}. Objects at \texttt{μ}: the \texttt{K}-models coded on \texttt{μ.ord.ToType}. Arrows: all strong maps. Structural isomorphisms: the bijective ones. Diagrams: \texttt{D.same}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/SingleModelScheme.lean}{AEC/Section5/SingleModelScheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The single-model working package (Proposition 5.6, package clauses)}{The single-model working package (Proposition 5.6, package clauses)}}\label{lean:AEC.Section5.SingleModelPackage}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 353--359 --- proof of Proposition 5.6}
\emph{Proof.}\enspace The structural conditions are the AEC axioms, including their
common-upper-bound clauses.  The presentation and its mixed order
arrows are supplied by Theorem~2.6.
Categoricity at the specified levels identifies every model with
each presentation of the same size; supports in such a presentation
give mixed downward closure as described after
Definition~5.2.
\end{sourcequote}

The package clauses of Definition 5.2 for \texttt{SingleModelData.scheme}.

\texttt{nonempty\_object}: every level carries an object, a copy of the presentation \texttt{E(μ)}. \textasteriskcentered{} \texttt{hasPresentations}: by categoricity every object at \texttt{μ} is isomorphic to \texttt{E(I)} for every order \texttt{I} of cardinality \texttt{μ}, and \texttt{E.map} between such charts is an arrow. \textasteriskcentered{} \texttt{hasMixedDownward}: a strong submodel of exact cardinality \texttt{ν} containing the requested occurrences (Löwenheim–Skolem), coded on the carrier of the level \texttt{ν}. \textasteriskcentered{} \texttt{isSaturated}: compare the actual list and the witness inside one presentation \texttt{E(ρ)}, \texttt{ρ} the larger of the two levels. By Proposition 4.3 an automorphism of \texttt{E(ρ)} moves the base of the witness onto the actual list. A strong submodel of cardinality \texttt{μ} of \texttt{E(ρ)} containing the actual object and the moved witness realizes the joint diagram over the actual list. \textasteriskcentered{} \texttt{satisfiesExhaustion}: arrows have only componentwise strongness as content. \textasteriskcentered{} \texttt{hasChainUnions}: see the remark at \texttt{hasChainUnions}; \texttt{exists\_directed\_union} is the union of a directed family of objects along its arrows, from the chain axioms of \texttt{K}.

\textbf{Theorem} (\texttt{nonempty\_object}). Every level carries an object: the presentation \texttt{E(μ)}, coded on the carrier of \texttt{μ}.

\textbf{Theorem} (\texttt{exists\_present\_equiv}). Categoricity at a level: an object at \texttt{μ} is isomorphic to \texttt{E(I)} whenever \texttt{\#I = μ}.

\textbf{Theorem} (\texttt{exists\_order\_arrow}). An order embedding of orders of the cardinalities of two levels induces a strong map between any objects at those levels, through charts.

\textbf{Theorem} (\texttt{hasPresentations}). Under the hypotheses displayed in its signature, \texttt{HasPresentations P.scheme P.scheme.template}.

\textbf{Theorem} (\texttt{exists\_downward}). At most \texttt{ν} elements of an object at \texttt{μ ≥ ν} lie in the image of a strong map from an object at \texttt{ν} (Löwenheim–Skolem at the exact cardinality \texttt{ν}).

\textbf{Theorem} (\texttt{hasMixedDownward}). Under the hypotheses displayed in its signature, \texttt{HasMixedDownward P.scheme}.

\textbf{Theorem} (\texttt{exists\_saturation}). \textbf{Saturation.} Let \texttt{xs} be a bounded list of an object \texttt{X} at \texttt{μ}, and let \texttt{ext} be a list of an object \texttt{Y} at any level, of length bounded at \texttt{μ}, whose initial part \texttt{base} has the diagram of \texttt{xs}. Then some object \texttt{Z} at \texttt{μ} with a strong map \texttt{f : X → Z} carries a list \texttt{zs} extending \texttt{f ∘ xs} with the diagram of \texttt{ext}.

Both lists are compared in \texttt{E(ρ)}, \texttt{ρ = max μ ν}. Proposition 4.3 gives an automorphism of \texttt{E(ρ)} taking the image of \texttt{base} to the image of \texttt{xs}; it moves the image of \texttt{ext} to a list \texttt{w} extending the image of \texttt{xs}. A strong submodel of \texttt{E(ρ)} of cardinality \texttt{μ} containing the image of \texttt{X} and \texttt{w} is the object \texttt{Z}.

\textbf{Theorem} (\texttt{isSaturated}). Under the hypotheses displayed in its signature, \texttt{IsSaturated P.scheme}.

\textbf{Theorem} (\texttt{satisfiesExhaustion}). Arrows of the single-model scheme have only componentwise strongness as content, which a \texttt{SystemArrow} carries.

\textbf{Theorem} (\texttt{exists\_directed\_union}). \textbf{Directed unions of objects} (Definition 5.2(1) for single models). A directed system of \texttt{K}-models of cardinality \texttt{μ} with strong transition maps, indexed by at most \texttt{μ} indices, has a union which is an object at \texttt{μ}: the inclusions are strong, cohere with the transition maps and jointly cover the union, and a coherent family of strong maps into a model \texttt{N} of \texttt{K} induces a strong map from the union. This is Lemma 2.1 (\texttt{directLimit\_in\_class}, from the chain and common-upper-bound axioms of \texttt{K}) with the cardinality count \texttt{‖⋃‖ ≤ \#ι · μ = μ}.

Unlike the clause \texttt{HasChainUnions.union}, the system has transition maps only along its directed preorder, so that its members need not be isomorphic.

\textbf{Theorem} (\texttt{exists\_directed\_union\_cover}). \textbf{Directed unions with a bounded cover} (Definition 5.2(1), "whose union has total cardinality \texttt{µ}"). As \texttt{exists\_directed\_union}, with the index bound replaced by a set \texttt{A} of at most \texttt{µ} elements of the members representing every element up to the transition maps.

\textbf{Theorem} (\texttt{hasChainUnions}). A chain of objects (indexed by a nonempty linear order, arrows along \texttt{≤}) whose union has total cardinality \texttt{µ} is a directed system of \texttt{K}-models with strong maps; its union \texttt{exists\_directed\_union\_cover} is an object at \texttt{µ}, the inclusions cohere and cover it, and a cocone of strong maps into an object at \texttt{ν ≥ µ} factors through it (Lemma 2.1).

\textbf{Theorem} (\texttt{isWorkingPackageCore}). , all clauses except the presentation clause (\texttt{hasTermPresentations}, \texttt{SingleModelPresentation.lean}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/SingleModelPackage.lean}{AEC/Section5/SingleModelPackage.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 361--366 --- proof of Proposition 5.6}
Proposition~4.2 gives the bounded diagrams, their
uniform cardinal bounds, restriction compatibility, and preservation
under strong maps.  Proposition~4.3 gives
isomorphism at equal bounded diagrams.  For saturation, let $a$ be
an actual tuple and let $(b,c)$ witness a possible joint diagram,
with $D(a)=D(b)$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 366--372 --- proof of Proposition 5.6}
Choose an infinite $\sigma<\mu$ bounding both
lists.  The closure requirements provide a categoricity cardinal
$\kappa<\mu$ above $\sigma$ and the stabilization thresholds for
these arities.  Put $a$ in a strong $\kappa$-submodel of its actual
model.  Put $(b,c)$ in a strong $\kappa$-submodel of its witness,
first embedding the witness into a larger eligible presentation if
needed.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 372--376 --- proof of Proposition 5.6}
Stabilization identifies the $\kappa$-comparison classes
of $a$ and $b$, so a strong map from the second submodel to the
first takes $b$ to $a$.  Its image of $c$ realizes the required
joint diagram.  Naturality follows from the order
arrows and order amalgamation.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 376--381 --- proof of Proposition 5.6}
Images of small strong submodels are
strong by the isomorphism argument following
Definition~5.2; taking their increasing unions
proves the exhaustion criterion.  Finally, imposing the additional
closure bounds of Theorem~4.11 retains each of
these already established assertions.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 381--383 --- proof of Proposition 5.6}
Those additional bounds
provide the amalgamation and comparison facts needed later; they
are not extra axioms of a working scheme.
\end{sourcequote}

\subsubsection{\texorpdfstring{Proposition 5.7: the named scheme with the fixed-support template}{Proposition 5.7: the named scheme with the fixed-support template}}\label{lean:AEC.Section5.NamedPresentation}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 388--391 --- Proposition 5.7}
\textbf{Proposition 5.7} (Naming bounded data).\enspace Let $\mathcal C$ be a working scheme, and fix a bounded list $c$ and
its diagram, witnessed at some eligible level.  After increasing the
fixed lower threshold, the objects with a named realization of this
diagram, and arrows preserving the names, form a working scheme.
\end{sourcequote}

The proof of Prop 5.7 regards the presentations \texttt{F (J + H)} with the names on \texttt{J} as a template in \texttt{H}. \texttt{WorkingScheme.withTemplate} replaces the template of a scheme; the clauses of \texttt{IsWorkingPackageCore} do not mention the template, so they transfer unchanged.

\textbf{Definition} (\texttt{WorkingScheme.withTemplate}). The same scheme with another term template.

\textbf{Theorem} (\texttt{WorkingScheme.isWorkingPackageCore\_withTemplate}). Under the hypotheses displayed in its signature, \texttt{IsWorkingPackageCore (W.withTemplate F)}.

\textbf{Theorem} (\texttt{WorkingScheme.hasTermPresentations\_named}). Chart \texttt{X0} as \texttt{pres I0}; the named scheme with the template \texttt{H ↦ F (I0 ⊕ₗ H)} and names \texttt{F(inl)} of the chart preimages of \texttt{c} satisfies Definition 5.2(2).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/NamedPresentation.lean}{AEC/Section5/NamedPresentation.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Named realizations via order arrows (Proposition 5.7, existence)}{Named realizations via order arrows (Proposition 5.7, existence)}}\label{lean:AEC.Section5.NamedRealizationExistence}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section5.NamedPresentation} (sections/05-working-schemes.tex, lines 388--391).}\par\smallskip

Any permitted arrow out of the witness \texttt{X0} preserves the diagram of the fixed list \texttt{c} (\texttt{diagram\_preserved}; the list is bounded at the level of \texttt{X0}, hence at every higher level). Cross-level permitted arrows are supplied by \texttt{HasPresentations.wellOrder\_arrow} along well-order embeddings of the eligible cardinals.

\textbf{Definition} (\texttt{cardWellOrder}). A well-order of cardinality \texttt{μ} (the order type of \texttt{μ.ord}).

\textbf{Theorem} (\texttt{mk\_cardWellOrder}). Under the hypotheses displayed in its signature, \texttt{\#(cardWellOrder μ) = μ}.

\textbf{Theorem} (\texttt{nonempty\_cardWellOrder}). Under the hypotheses displayed in its signature, \texttt{Nonempty (cardWellOrder μ)}.

\textbf{Definition} (\texttt{cardWellOrderEmbed}). When \texttt{μ₀ ≤ μ}, the well-order of \texttt{μ₀} embeds as an initial segment of the well-order of \texttt{μ}.

\textbf{Theorem} (\texttt{exists\_named\_realization\_of\_arrow}). \textbf{Named realization via an order arrow.} At every eligible level \texttt{μ ≥ μ₀} there is an object realizing the diagram of \texttt{c} as the image of a permitted arrow from \texttt{X0}. Seed objects at each eligible level are the hypothesis \texttt{hObj} (Definition 5.2(2), as in \texttt{lemma\_5\_4}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/NamedRealizationExistence.lean}{AEC/Section5/NamedRealizationExistence.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Named objects over a working scheme (Proposition 5.7, data layer)}{Named objects over a working scheme (Proposition 5.7, data layer)}}\label{lean:AEC.Section5.NamedWorkingScheme}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section5.NamedPresentation} (sections/05-working-schemes.tex, lines 388--391).}\par\smallskip

Fix a working scheme \texttt{W}, an object \texttt{X0}, and a list \texttt{c} of occurrences of \texttt{X0}. This file builds the data of the named scheme of Proposition 5.7 on top of \texttt{W}:

\texttt{WorkingScheme.NamedObject}: an object of \texttt{W} together with a list realizing the diagram of \texttt{c}; \textasteriskcentered{} \texttt{WorkingScheme.PreservesNames} / \texttt{WorkingScheme.NamedPermitted}: arrows preserving names; \textasteriskcentered{} \texttt{WorkingScheme.NamedDiagramEq}: the diagram of a further list \texttt{xs} is the \texttt{W}-diagram of the names followed by \texttt{xs}.

\texttt{WorkingScheme.IsStructIso} is the scheme-specific isomorphism predicate. For the named scheme it is \texttt{W.IsStructIso} on the underlying objects together with \texttt{PreservesNames}. The packer \texttt{namedWorkingScheme} assembles these fields into a \texttt{WorkingScheme K S} on an eligible subclass.

\texttt{W.diagram\_preserved} and \texttt{W.diagram\_iso} are available for lists bounded at the levels involved. The names followed by a bounded list form a bounded list as soon as the list of names is bounded at every level of the subclass and those levels are infinite; the packer takes these threshold hypotheses (\texttt{\#ι < μ0}, the levels of \texttt{T} are \texttt{≥ μ0} and infinite).

\textbf{Definition} (\texttt{SystemArrow.mapOcc}). Image of an occurrence under a system arrow.

\textbf{Theorem} (\texttt{SystemArrow.mapOcc\_fst}). Under the hypotheses displayed in its signature, \texttt{(f.mapOcc x).1 = x.1}.

\textbf{Theorem} (\texttt{SystemArrow.mapOcc\_mk}). Under the hypotheses displayed in its signature, \texttt{f.mapOcc ⟨v, a⟩ = ⟨v, f.onVertex v a⟩}.

\textbf{Theorem} (\texttt{SystemArrow.mapOcc\_refl}). Under the hypotheses displayed in its signature, \texttt{(SystemArrow.refl X).mapOcc x = x}.

\textbf{Theorem} (\texttt{SystemArrow.mapOcc\_comp}). Under the hypotheses displayed in its signature, \texttt{(f.comp g).mapOcc x = g.mapOcc (f.mapOcc x)}.

\textbf{Theorem} (\texttt{SystemArrow.mapOcc\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective f.mapOcc}.

\textbf{Theorem} (\texttt{SystemArrow.mapOcc\_of\_comp\_eq}). A vertexwise factorization \texttt{yz ∘ xy = xz} is a factorization on occurrences.

\textbf{Theorem} (\texttt{named\_index\_lt\_of\_tail}). Under the hypotheses displayed in its signature, \texttt{\#ι < μ}.

\textbf{Theorem} (\texttt{sum\_mk\_lt\_of\_lt}). Under the hypotheses displayed in its signature, \texttt{\#(α ⊕ β) < μ}.

\textbf{Structure} (\texttt{NamedObject}). An object of the named scheme of Proposition 5.7 at level \texttt{μ}: an object of \texttt{W} at \texttt{μ} with a named realization of the diagram of the list \texttt{c} of \texttt{X0}.

\textbf{Definition} (\texttt{NamedObject.system}). The system of shape \texttt{S} under a named object.

\textbf{Definition} (\texttt{PreservesNames}). The arrow \texttt{f} sends each name of \texttt{X} to the corresponding name of \texttt{Y}.

\textbf{Definition} (\texttt{NamedPermitted}). Arrows of the named scheme: permitted arrows of \texttt{W} that preserve names.

\textbf{Definition} (\texttt{NamedStructIso}). Structural isomorphism of the named scheme: a structural iso of \texttt{W} that preserves names.

\textbf{Theorem} (\texttt{preservesNames\_refl}). Under the hypotheses displayed in its signature, \texttt{PreservesNames X X (SystemArrow.refl X.system)}.

\textbf{Theorem} (\texttt{PreservesNames.comp}). Under the hypotheses displayed in its signature, \texttt{PreservesNames X Z (f.comp g)}.

\textbf{Theorem} (\texttt{PreservesNames.of\_comp\_eq}). If \texttt{yz ∘ xy = xz} and both \texttt{xz} and \texttt{yz} preserve names, then so does \texttt{xy}.

\textbf{Theorem} (\texttt{namedStructIso\_refl}). Under the hypotheses displayed in its signature, \texttt{NamedStructIso X X (SystemArrow.refl X.system)}.

\textbf{Theorem} (\texttt{namedStructIso\_bijective}). Under the hypotheses displayed in its signature, \texttt{∀ v, Function.Bijective (f.onVertex v)}.

\textbf{Theorem} (\texttt{namedPermitted\_of\_structIso}). \texttt{structural\_iso} for the named scheme: every named structural iso is an arrow.

\textbf{Theorem} (\texttt{namedPermitted\_comp}). \texttt{comp} for the named scheme.

\textbf{Theorem} (\texttt{namedPermitted\_coherent}). \texttt{coherent} for the named scheme.

\textbf{Definition} (\texttt{NamedDiagramEq}). Diagram equality in the named scheme: the \texttt{W}-diagrams of the names followed by the lists agree.

\textbf{Theorem} (\texttt{namedDiagramEq\_refl}). \texttt{diagram\_refl} for the named scheme.

\textbf{Theorem} (\texttt{namedDiagramEq\_symm}). \texttt{diagram\_symm} for the named scheme.

\textbf{Theorem} (\texttt{namedDiagramEq\_trans}). \texttt{diagram\_trans} for the named scheme.

\textbf{Theorem} (\texttt{namedDiagramEq\_iff\_iso}). \texttt{diagram\_iso} for the named scheme: at one level, two lists that are bounded together with the names have the same diagram over the names exactly when a named structural iso carries one list to the other.

\textbf{Theorem} (\texttt{exists\_namedPermitted\_iso}). Two named objects at one level, at which the list of names is bounded, are isomorphic by an arrow of the named scheme.

\textbf{Theorem} (\texttt{NamedDiagramEq.diagramEq}). Equal diagrams over the names restrict to equal diagrams of the further lists in \texttt{W}.

\textbf{Theorem} (\texttt{namedDiagramEq\_reindex}). Reindexing for named diagrams, via reindexing of the concatenated \texttt{W}-diagrams.

\textbf{Definition} (\texttt{sumAssocNamesLeft}). \texttt{ι ⊕ (α ⊕ β) ≃ (ι ⊕ α) ⊕ β}, associating names with the left further list.

\textbf{Definition} (\texttt{sumShuffleNamesRight}). \texttt{ι ⊕ (α ⊕ β) ≃ (ι ⊕ β) ⊕ α}, grouping names with the right further list.

\textbf{Theorem} (\texttt{namedDiagramEq\_restrict}). Restriction for named diagrams: reassociate (or shuffle) so each further list sits next to the names, then restrict in \texttt{W}.

\textbf{Definition} (\texttt{namedWorkingScheme}). The named working scheme of Proposition 5.7 on an eligible subclass \texttt{T ⊆ W.eligible}. Objects are named realizations of the fixed diagram of \texttt{c}; arrows preserve names; structural isomorphisms are structural isos of \texttt{W} that preserve names.

The threshold hypotheses (\texttt{\#ι < μ0}, every level of \texttt{T} is \texttt{≥ μ0} and infinite) make the names followed by a bounded list a bounded list, as \texttt{W.diagram\_preserved} and \texttt{W.diagram\_iso} require.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/NamedWorkingScheme.lean}{AEC/Section5/NamedWorkingScheme.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 392--396 --- Proposition 5.7}
This includes naming enumerations of fixed small strong models in
the vertices, with their specified maps.  The additional lower bound
can be chosen in terms of the original scheme and the cardinality
of the named list, independently of the level at which that list
was first witnessed.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 400--405 --- proof of Proposition 5.7}
\emph{Proof.}\enspace Let $\beta$ be an infinite bound for the length of $c$, and choose
one eligible $\alpha>|F|+\beta$.  The diagram of $c$ has a witness
at $\alpha$.  If its original witness is at a larger level, use
saturation at $\alpha$ with the empty tuple as base.  If its witness
is at a smaller level, first extend that object to a presentation
at a level at least $\alpha$ using an order arrow.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 405--410 --- proof of Proposition 5.7}
This gives a
choice of $\alpha$ uniform over all diagrams of the specified arity.
Choose a well-ordered chart for this new witness and fix
representations of $c$.  Let $J$ be the union of their finite supports, with its inherited
well-order.  In the presentations $F(J+H)$ name the terms representing
$c$ on $J$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Finite supports for the fixed-support template (proof of Proposition 5.7)}{Finite supports for the fixed-support template (proof of Proposition 5.7)}}\label{lean:AEC.Section5.FixedSupportTerms}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 410--414 --- proof of Proposition 5.7}
Regard this as a template in the variable order $H$:
any term using positions from both parts becomes a label recording
its original label and its finitely many fixed positions from $J$,
applied to its remaining positions from $H$.  Terms supported wholly
on $J$ are labels of arity zero.
\end{sourcequote}

Paper (proof of Prop 5.7): "In the presentations \texttt{F (J + H)} name the terms representing \texttt{c} on \texttt{J}. Regard this as a template in the variable order \texttt{H}: any term using positions from both parts becomes a label recording its original label and its finitely many fixed positions from \texttt{J}, applied to its remaining positions from \texttt{H}."

A split label at \texttt{v} is an original label \texttt{a}, a count \texttt{k ≤ arity a} and an increasing list \texttt{p : Fin k → J} of fixed positions; its arity is \texttt{arity a - k}. The full position list on \texttt{J ⊕ₗ H} is \texttt{p} followed by the \texttt{H}-positions (\texttt{splitPos}).

\textbf{Structure} (\texttt{SplitLabel}). Split labels: an original label, the number \texttt{k} of fixed positions and the increasing list of fixed positions in \texttt{J}.

\textbf{Definition} (\texttt{SplitLabel.arity'}). Remaining arity of a split label.

\textbf{Definition} (\texttt{splitPos}). Full position list on \texttt{J ⊕ₗ H}: the fixed \texttt{J}-positions followed by the \texttt{H}-positions.

\textbf{Theorem} (\texttt{splitPos\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono (splitPos b q)}.

\textbf{Theorem} (\texttt{sumLexEmbedRight\_splitPos}). Under the hypotheses displayed in its signature, \texttt{sumLexEmbedRight (J := J) f ∘ splitPos b q = splitPos b (f ∘ q)}.

\textbf{Theorem} (\texttt{exists\_split}). Every increasing list on \texttt{J ⊕ₗ H} splits as fixed \texttt{J}-positions followed by \texttt{H}-positions.

\textbf{Definition} (\texttt{splitRealize}). Split-label realization in \texttt{F (J ⊕ₗ H)}: realize the original label on the full list.

\textbf{Theorem} (\texttt{splitRealize\_surjective}). Under the hypotheses displayed in its signature, \texttt{Function.Surjective (splitRealize Φ J (H := H) v)}.

\textbf{Theorem} (\texttt{splitRealize\_map}). Under the hypotheses displayed in its signature, \texttt{((F.withFixedSupport J).onOrder f).onVertex v (splitRealize Φ J v t) = splitRealize Φ J v ⟨t.label, f ∘ t.pos, f.strictMono.comp t.increasing⟩}.

\textbf{Theorem} (\texttt{splitPos\_pair}). Under the hypotheses displayed in its signature, \texttt{(∃ x : J, splitPos b q a = toLex (inl x) ∧ splitPos b' q' (Fin.cast (congrArg arity (congrArg SplitLabel.label h)) a) = toLex (inl x)) ∨ (∃ c : Fin b.arity', splitPos b …}.

\textbf{Theorem} (\texttt{splitPattern}). Pattern evaluation for split labels: same split labels and the same pattern of the \texttt{H}-positions give the same pattern of the full lists on \texttt{J ⊕ₗ H}.

\textbf{Definition} (\texttt{SupportTerm.unsplit}). Full support term on \texttt{J ⊕ₗ H} of a split term.

\textbf{Definition} (\texttt{TermTemplate.FiniteSupport.withFixedSupport}). \textbf{Finite supports of the fixed-support template} (proof of Proposition 5.7): split labels over \texttt{J} make \texttt{H ↦ F (J ⊕ₗ H)} a finite-support term template.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/FixedSupportTerms.lean}{AEC/Section5/FixedSupportTerms.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 414--417 --- proof of Proposition 5.7}
The new collection of labels has
cardinality at most $|F|+|J|+\aleph_0$ and is fixed independently of
the level.  Order maps on $H$, extended by the identity on $J$,
induce arrows preserving the names.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 419--424 --- proof of Proposition 5.7}
Naturality gives the prescribed diagram on the named list in every
sufficiently large such presentation.  Homogeneity for $c$ shows
that every object with such a named realization is isomorphic to one
of these presentations.
Define its diagram on a further list $a$ to be the old diagram on
the combined list $(c,a)$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Package transfer for \texttt{namedWorkingScheme} (Proposition 5.7)}{Package transfer for namedWorkingScheme (Proposition 5.7)}}\label{lean:AEC.Section5.NamedPackageTransfer}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 424--428 --- proof of Proposition 5.7}
The old package gives exactly restriction
compatibility, the uniform bound, preservation, homogeneity, and
saturation for these diagrams.  The same support construction gives
mixed downward closure, now including the named terms.  Chain unions
and the exhaustion criterion retain the names, so they are inherited.
\end{sourcequote}

If \texttt{W} is a working package and \texttt{T} lies above the naming threshold for the fixed list \texttt{c}, then \texttt{namedWorkingScheme W X0 c T hT} is again a working package.

Threshold hypotheses: \texttt{\#ι < μ0}, every level of \texttt{T} is \texttt{≥ μ0}, and every level of \texttt{T} is infinite.

\textbf{Theorem} (\texttt{isSaturated\_namedWorkingScheme}). Saturation: named diagrams are \texttt{W}-diagrams of names followed by the further list.

\textbf{Theorem} (\texttt{hasMixedDownward\_namedWorkingScheme}). Mixed downward: request names together with the given occurrences.

\textbf{Theorem} (\texttt{satisfiesExhaustion\_namedWorkingScheme}). Exhaustion transfer at one level (paper ℕ-chain form). Name preservation: the names are a bounded list, hence appear in some stage of the covering chain; a double-name \texttt{diagram\_iso} at that stage identifies them. The base arrow is permitted by the underlying chain exhaustion.

\textbf{Theorem} (\texttt{hasChainUnions\_namedWorkingScheme}). Chain-union transfer for nonempty chains, using cocone naturality from \texttt{W}.

\textbf{Theorem} (\texttt{isWorkingPackageCore\_namedWorkingScheme}). Working-package transfer (all clauses except the presentation clause of Definition 5.2(2)) for the named scheme of Proposition 5.7.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/NamedPackageTransfer.lean}{AEC/Section5/NamedPackageTransfer.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 430--435 --- proof of Proposition 5.7}
For the final assertion suppose a sublist enumerates
$M\leq_\K V$ in the original witness, which may be at a level
larger than $\alpha$.  Embed that original system and the new
level-$\alpha$ witness into objects of a common larger eligible
level.  Mixed preservation and homogeneity there give an
isomorphism matching their named lists.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 435--440 --- proof of Proposition 5.7}
The original copy of $M$
has strong image in that large vertex.  This image is exactly the
substructure enumerated inside the embedded level-$\alpha$ vertex,
so coherence makes it strong in that vertex as well.  It is a
$\K$-model because its complete atomic enumeration is isomorphic
to $M$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 440--445 --- proof of Proposition 5.7}
Thus strong naming already holds in the uniformly small
witness.  Above $\alpha$, order arrows and the same homogeneity
argument preserve it.  The argument applies to every named
vertex model and specified map.
Thus the new presentations satisfy the intended strong naming
condition, not just the atomic diagram of the enumeration.
\end{sourcequote}

\subsection{\texorpdfstring{Two routes to working diagrams}{Two routes to working diagrams}}\label{sub:5.5}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 450--453}
The next statement records the exact diagram input that may be used
for a new scheme.  In its first route the role of
Theorem~3.11 is an explicit hypothesis; it is not
assumed for a new category without proof.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 457--462 --- Proposition 5.8}
\textbf{Proposition 5.8} (Obtaining the diagram clause).\enspace Suppose a finite-system scheme has the structural and presentation
conditions of Definition~5.2, and is categorical
at its eligible levels.  For an unbounded supply after refinement,
assume the eligible-subclass hypothesis of
Convention~5.3.  Either of the following inputs
supplies the diagram clause, after the indicated closure refinements.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 464--469 --- Proposition 5.8}
(1)\enspace For each infinite $\sigma$, at all sufficiently large eligible
levels, the relation of being sent to another list by an arrow is
reversible on lists of cardinality at most $\sigma$, and their orbit
sets have a bound depending only on $\sigma$ and the fixed scheme.
In this case take stabilization bounds and require enough smaller
levels below the receiving level for the bounded arities in use.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 471--476 --- Proposition 5.8}
(2)\enspace Same-level arrows preserve isomorphism orbits of bounded lists,
and comparisons of such orbits in well-ordered charts are independent
of the eligible level.  More precisely, for each arity, equivalence
of two term patterns by an isomorphism in their respective charts is
the same relation on patterns whenever both patterns are bounded at
the levels under comparison.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 478--481 --- Proposition 5.8}
The componentwise exhaustion condition follows whenever arrows have
only componentwise strongness as their additional structural content.
For any other arrow condition its exhaustion assertion remains a
separate obligation.
\end{sourcequote}

\subsubsection{\texorpdfstring{The image of an occurrence under a system arrow}{The image of an occurrence under a system arrow}}\label{lean:AEC.Section11.infra_11_7_diagrams}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 485--488 --- proof of Proposition 5.8}
\emph{Proof.}\enspace For the first route, fix an arity bound $\sigma$.  At a sufficiently
large eligible cardinal $\kappa$, arrow comparison on lists of this
arity is reflexive and transitive, and reversal makes it symmetric.
A list in a larger object can be put into a level-$\kappa$ subobject.
\end{sourcequote}

\texttt{RouteScheme K S} is the input of the first route: the objects and arrows of a finite-system scheme (Definition 5.2(1), without unions), categoricity at its levels, mixed downward closure (Definition 5.2(2)), arity-by-arity reversal and the orbit bound (Proposition 5.8(1)), and the finite character of the arrow condition (\texttt{loc}), which is how "an isomorphism of systems is an arrow" and the exhaustion criterion enter for a scheme with an additional arrow condition ( the source ). It carries no diagrams.

\texttt{RouteScheme.Cmp hκ X Y xs ys} is the level-\texttt{κ} comparison: \texttt{xs} lies in a level-\texttt{κ} subobject \texttt{X' → X}, \texttt{ys} in a level-\texttt{κ} subobject \texttt{Y' → Y}, and an arrow \texttt{X' → Y'} carries the one list to the other. The lemmas of this file are the sentences of the excerpt.

Lists are indexed by arbitrary types; the size that matters is the number of distinct entries \texttt{\#(Set.range xs)} (reversal for index types of size at most \texttt{σ} gives reversal for lists with at most \texttt{σ} distinct entries).

\textbf{Definition} (\texttt{SystemArrow.occImage}). The image of an occurrence under a system arrow.

\textbf{Theorem} (\texttt{SystemArrow.occImage\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective f.occImage}.

\textbf{Theorem} (\texttt{RouteScheme.mk\_range\_comp\_inj}). Under the hypotheses displayed in its signature, \texttt{\#(Set.range (fun a => f (g a))) = \#(Set.range g)}.

\textbf{Structure} (\texttt{RouteScheme}). Objects and arrows of a finite-system scheme at a class of input levels, with: the structural clauses (identity, composition, coherence); categoricity (\texttt{cat}); mixed downward closure (\texttt{down}); reversal on lists of at most \texttt{σ} entries at all sufficiently large levels (\texttt{rev}); a bound on the orbits at each arity, independent of the level (\texttt{orb}); and the finite character of the arrow condition (\texttt{loc}).

\textbf{Theorem} (\texttt{mk\_occurrence\_le}). An object of level \texttt{μ} has at most \texttt{μ} occurrences.

\textbf{Theorem} (\texttt{level\_le}). An arrow does not lower the level.

\textbf{Definition} (\texttt{revBound}). The reversal threshold for lists of at most \texttt{σ} entries.

\textbf{Theorem} (\texttt{reverse}). Reversal on a list with at most \texttt{σ} distinct entries, indexed by any type.

\textbf{Theorem} (\texttt{comparison}). \textbf{Coherence supplies comparisons}: a subobject whose image lies in the image of another maps into it by an arrow commuting with the two inclusions.

\textbf{Theorem} (\texttt{common\_section}). \textbf{A common small section} ( the source : "Two choices of that subobject are included in a third by mixed downward closure and coherence").

\textbf{Theorem} (\texttt{exists\_up}). An object embeds by an arrow into an object of any larger input level (categoricity at the smaller level and a small section of an object of the larger level).

\textbf{Definition} (\texttt{Cmp}). \textbf{The level-\texttt{κ} comparison} of a list in \texttt{X} with a list in \texttt{Y}: the first lies in a level-\texttt{κ} subobject of \texttt{X}, the second in a level-\texttt{κ} subobject of \texttt{Y}, and an arrow between the two subobjects carries the one to the other.

\textbf{Theorem} (\texttt{Cmp.of\_arrow}). An arrow out of an object of level \texttt{μ} preserves the level-\texttt{μ} comparison.

\textbf{Theorem} (\texttt{Cmp.of\_arrow'}). Under the hypotheses displayed in its signature, \texttt{A.Cmp hμ Y X (fun a => f.occImage (xs a)) xs}.

\textbf{Theorem} (\texttt{Cmp.refl}). Under the hypotheses displayed in its signature, \texttt{A.Cmp hμ X X xs xs}.

\textbf{Theorem} (\texttt{Cmp.vertex\_eq}). Compared lists have the same vertices.

\textbf{Theorem} (\texttt{Cmp.ker}). Compared lists have the same equalities among their entries.

\textbf{Theorem} (\texttt{Cmp.mk\_range\_eq}). Under the hypotheses displayed in its signature, \texttt{\#(Set.range xs) = \#(Set.range ys)}.

\textbf{Theorem} (\texttt{Cmp.reindex}). The comparison respects reindexing.

\textbf{Theorem} (\texttt{Cmp.symm}). Reversal makes the comparison symmetric.

\textbf{Theorem} (\texttt{Cmp.down}). The comparison at a level refines the comparison at a smaller level ( the source : "there is consequently a projection from the γ comparison classes to the κ comparison classes").

\textbf{Theorem} (\texttt{Cmp.trans}). The comparison is transitive: two sections of the middle object lie in a third, and reversal carries the list back into the second section.

\textbf{Theorem} (\texttt{Cmp.of\_isEmpty}). Empty lists are compared at every level below the two objects.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_diagrams.lean}{AEC/Section11/infra\_11\_7\_diagrams.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 489--492 --- proof of Proposition 5.8}
Two choices of that subobject are included in a third by mixed
downward closure and coherence.  Their arrow classes therefore agree.
This defines the level-$\kappa$ comparison in all larger objects and
shows that it is preserved under mixed arrows.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 494--498 --- proof of Proposition 5.8}
If $\gamma\geq\kappa$ is another sufficiently large eligible cardinal,
there is consequently a projection from the $\gamma$ comparison
classes to the $\kappa$ comparison classes.  This projection is onto:
an object at level $\kappa$ embeds into one at level $\gamma$ by
identifying it with a chart and using an order arrow.
\end{sourcequote}

\subsubsection{\texorpdfstring{A strict refinement above \texttt{θ}, for lists indexed by \texttt{ι₀}}{A strict refinement above theta, for lists indexed by iota0}}\label{lean:AEC.Section11.infra_11_7_diagrams_stab}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 498--504 --- proof of Proposition 5.8}
The projections
compose.  Let $b$ bound the numbers of classes.  If strict refinement
continued arbitrarily high, recursively choose $b^+$ many successive
strict refinements and then an eligible cardinal above all the
chosen levels.  At each strict refinement some pair of classes at
this final level has equal images before the refinement and unequal
images after it.
\end{sourcequote}

\textbf{Organisation.} - \texttt{RouteScheme.Jump}: one strict refinement above a prescribed cardinal: levels \texttt{κ ≤ γ} and two lists in objects of level \texttt{γ} compared at \texttt{κ} and not at \texttt{γ}. - \texttt{RouteScheme.Jump.false}: there are not strict refinements arbitrarily high. The \texttt{b⁺} many successive refinements are chosen by recursion along the well-order \texttt{(b⁺).ord}; the lists are moved to a common final level by \texttt{RouteScheme.exists\_up}, and two refinements with the same pair of classes at the final level contradict each other. - \texttt{RouteScheme.exists\_stab}: the stabilization threshold for lists with at most \texttt{σ} entries. - \texttt{RouteScheme.Theta}: a monotone threshold above which reversal and stabilization hold.

\textbf{Fidelity.} "an object at level κ embeds into one at level γ by identifying it with a chart and using an order arrow" is replaced by \texttt{RouteScheme.exists\_up}, which uses categoricity at \texttt{κ} and a level-\texttt{κ} section of an object of level \texttt{γ} (mixed downward closure) instead of the chart; no hypothesis is added.

\textbf{Structure} (\texttt{Jump}). A strict refinement above \texttt{θ}, for lists indexed by \texttt{ι₀}.

\textbf{Theorem} (\texttt{Jump.false}). Strict refinements do not continue arbitrarily high.

\textbf{Theorem} (\texttt{exists\_stab\_core}). Stabilization for lists indexed by a fixed type, in objects of the upper level.

\textbf{Theorem} (\texttt{exists\_stab\_index}). Stabilization for lists indexed by a fixed type, in objects of any levels above the upper level: the two lists are first put into subobjects of the upper level.

\textbf{Theorem} (\texttt{exists\_stab}). \textbf{Stabilization} ( the source : "Thus the comparisons stabilize"). Above a threshold depending only on \texttt{σ}, the comparisons at two input levels \texttt{κ ≤ γ} agree on lists with at most \texttt{σ} entries in objects of levels at least \texttt{γ}.

\textbf{Definition} (\texttt{stabBound}). The stabilization threshold for lists with at most \texttt{σ} entries.

\textbf{Theorem} (\texttt{stab}). Under the hypotheses displayed in its signature, \texttt{A.Cmp hγ X Y xs ys}.

\textbf{Definition} (\texttt{theta1}). The threshold at \texttt{σ}: the list size, the reversal bound and the stabilization bound.

\textbf{Definition} (\texttt{Theta}). \textbf{The stabilization bound} ( the source : "take stabilization bounds"), made monotone: the supremum of the thresholds at all sizes up to \texttt{σ}.

\textbf{Theorem} (\texttt{theta1\_le\_Theta}). Under the hypotheses displayed in its signature, \texttt{A.theta1 τ ≤ A.Theta σ}.

\textbf{Theorem} (\texttt{Theta\_mono}). Under the hypotheses displayed in its signature, \texttt{Monotone A.Theta}.

\textbf{Theorem} (\texttt{le\_Theta}). Under the hypotheses displayed in its signature, \texttt{σ ≤ A.Theta σ}.

\textbf{Theorem} (\texttt{revBound\_le\_Theta}). Under the hypotheses displayed in its signature, \texttt{A.revBound τ ≤ A.Theta σ}.

\textbf{Theorem} (\texttt{stabBound\_le\_Theta}). Under the hypotheses displayed in its signature, \texttt{A.stabBound τ ≤ A.Theta σ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_diagrams_stab.lean}{AEC/Section11/infra\_11\_7\_diagrams\_stab.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 504--506 --- proof of Proposition 5.8}
A fixed pair can witness this only once, since
unequal images cannot merge in a refinement.  There are at most
$b^2=b$ pairs, a contradiction.  Thus the comparisons stabilize.
\end{sourcequote}

\subsubsection{\texorpdfstring{An input level above the threshold of \texttt{μ}}{An input level above the threshold of mu}}\label{lean:AEC.Section11.infra_11_7_diagrams_scheme}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 508--512 --- proof of Proposition 5.8}
Their stabilized equality is canonical, and comparisons at different
arities commute with restriction: raise the cardinal beyond the
stabilization thresholds for both arities and restrict an arrow
implementing the longer comparison.  Atomic diagrams are preserved
by arrows.
\end{sourcequote}

\textbf{Organisation.} - \texttt{RouteScheme.Receiving}: a class \texttt{R} of receiving levels inside the input levels: countable cofinality, and below each \texttt{μ ∈ R} and above the threshold \texttt{Theta σ} of each \texttt{σ < μ} an input level (\texttt{mid}). It also fixes, for each object \texttt{X} of a receiving level \texttt{μ}, one arrow \texttt{X → lift X} into an object of an input level \texttt{up μ ≥ Theta μ}. - \texttt{Receiving.DEq}: equality of diagrams. Two lists have equal diagrams when their images in the fixed lifts have equal stabilized diagrams. For lists with fewer than \texttt{μ} entries this is equality of the stabilized diagrams of the lists themselves (\texttt{DEq\_iff\_scmp}); the lift is only there to give a meaning to lists that are not bounded at the level of their object. - \texttt{Receiving.scheme}: the working scheme (Definition 5.2 without the package clauses) on the receiving levels, with a given term template.

\textbf{Fidelity.} Definition 5.2(3) speaks of diagrams of bounded lists only ("For each index set of bounded cardinality there is an equivalence relation ... on the corresponding lists in all eligible objects large enough for that index set"). \texttt{WorkingScheme.DiagramEq} is a relation on lists of every length, required to be an equivalence relation respecting reindexing and restriction, and \texttt{IsSaturated} quantifies over witnesses in objects of every level, where the witnessing list need not be bounded. The fixed lift \texttt{X → lift X} extends the stabilized comparison to all lists so that these clauses hold; on bounded lists nothing is changed.

\textbf{Definition} (\texttt{upLevel}). An input level above the threshold of \texttt{μ}.

\textbf{Theorem} (\texttt{upLevel\_mem}). Under the hypotheses displayed in its signature, \texttt{A.upLevel μ ∈ A.eligible}.

\textbf{Theorem} (\texttt{Theta\_le\_upLevel}). Under the hypotheses displayed in its signature, \texttt{A.Theta μ ≤ A.upLevel μ}.

\textbf{Structure} (\texttt{Receiving}). \textbf{Receiving levels} ( the source ): levels of countable cofinality, with input levels below them above every stabilization threshold, together with one fixed arrow from every object of a receiving level into an object of a higher input level.

\textbf{Definition} (\texttt{Receiving.ofLevels}). Receiving levels with chosen lifts, from a class of levels with the closure properties.

\textbf{Theorem} (\texttt{Theta\_lt}). Under the hypotheses displayed in its signature, \texttt{A.Theta σ < μ}.

\textbf{Definition} (\texttt{DEq}). \textbf{Equality of diagrams}: equal stabilized diagrams of the images in the fixed lifts.

\textbf{Theorem} (\texttt{tame}). A list with fewer than \texttt{μ} entries in an object of a receiving level \texttt{μ} has the stabilized diagram of its image in the lift.

\textbf{Theorem} (\texttt{DEq\_iff\_scmp}). On bounded lists, equality of diagrams is equality of stabilized diagrams.

\textbf{Theorem} (\texttt{DEq.refl}). Under the hypotheses displayed in its signature, \texttt{E.DEq hμ hμ X X xs xs}.

\textbf{Theorem} (\texttt{DEq.symm}). Under the hypotheses displayed in its signature, \texttt{E.DEq hν hμ Y X ys xs}.

\textbf{Theorem} (\texttt{DEq.trans}). Under the hypotheses displayed in its signature, \texttt{E.DEq hμ hρ X Z xs zs}.

\textbf{Theorem} (\texttt{DEq.of\_isEmpty}). Under the hypotheses displayed in its signature, \texttt{E.DEq hμ hν X Y xs ys}.

\textbf{Theorem} (\texttt{DEq.of\_arrow}). Arrows preserve the diagrams of lists bounded at both levels.

\textbf{Theorem} (\texttt{DEq.reindex}). Under the hypotheses displayed in its signature, \texttt{E.DEq hμ hν X Y (fun b => xs (r b)) (fun b => ys (r b))}.

\textbf{Theorem} (\texttt{DEq\_iff\_iso}). \textbf{Homogeneity} (Definition 5.2(3)): at a receiving level, two bounded lists have equal diagrams exactly when an arrow that is bijective at every vertex carries one to the other.

\textbf{Theorem} (\texttt{count\_bound}). \textbf{The number of diagrams at a fixed arity is bounded independently of the level} (Definition 5.2(3)): the lists are moved by arrows to one input level above the orbit threshold.

\textbf{Definition} (\texttt{scheme}). \textbf{The working scheme of the first route} on the receiving levels: the objects and arrows of the input scheme, structural isomorphisms the arrows that are bijective at every vertex, and the stabilized diagrams.

\textbf{Theorem} (\texttt{scheme\_mixedDownward}). Mixed downward closure of the scheme of the first route is that of its input.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_diagrams_scheme.lean}{AEC/Section11/infra\_11\_7\_diagrams\_scheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Realization of a possible extension\textasteriskcentered{}\textasteriskcentered{} at a common input level \texttt{κ} below both objects and above the threshold …}{Realization of a possible extension at a common input level kappa below both objects and above the threshold ...}}\label{lean:AEC.Section11.infra_11_7_saturation}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 512--516 --- proof of Proposition 5.8}
A prescribed bounded extension is realized over an actual
list in a sufficiently high same-level object by placing a witness
and the actual list into objects of one common eligible size and
using the reversible comparison to map the witness list to the actual
one.  This gives the joint extension as well.
\end{sourcequote}

- clause: Definition 5.2(3): "A possible joint diagram of bounded length extending the diagram of an actual bounded list is realized over that list at its level. Here "possible" includes a diagram witnessed at any larger eligible level, provided the total requested length is bounded at the receiving level."

\textbf{Organisation.} - \texttt{RouteScheme.exists\_realization}: the witness list and the actual list are put into subobjects of one common input level \texttt{κ}; the reversible comparison gives an arrow from a section containing the whole witness into a section of the object of the actual list, and the image of the witness is the realization. It lies in the given object, so no extension of the object is needed. - \texttt{Receiving.scheme\_saturated}: the clause \texttt{IsSaturated} for the scheme of the first route.

The statement is proved as it stands: the witness is first moved along the fixed arrow \texttt{Y → lift Y} used in the definition of the diagrams, which is where diagrams of unbounded lists are read.

\textbf{Theorem} (\texttt{exists\_realization}). \textbf{Realization of a possible extension} at a common input level \texttt{κ} below both objects and above the threshold of the witness list.

\textbf{Theorem} (\texttt{scheme\_saturated}). \textbf{Saturation} (Definition 5.2(3)) for the scheme of the first route. The realization is found in the given object itself.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_saturation.lean}{AEC/Section11/infra\_11\_7\_saturation.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 518--523 --- proof of Proposition 5.8}
At a receiving level $\mu$ of countable cofinality, close below $\mu$
under these thresholds and under choices of a sufficiently large
smaller eligible cardinal for each arity.  Enumerate each of two
objects by countably many nested bounded lists.  To extend a match,
choose a smaller eligible cardinal containing all the old and newly
requested entries and above their stabilization thresholds.
\end{sourcequote}

\subsubsection{\texorpdfstring{A type of cardinality at most \texttt{μ}, with \texttt{cf μ = ℵ₀}, is a countable union of sets of cardinality below \texttt{μ}}{A type of cardinality at most mu, with cf mu = aleph0, is a countable union of sets of cardinality below mu}}\label{lean:AEC.Section11.infra_11_7_diagrams_iso}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 523--528 --- proof of Proposition 5.8}
Put the
data into subobjects at that cardinal and implement the equal
stabilized diagrams by an arrow in the desired direction.  Alternate
the direction of extension and include the next enumeration list on
each side.  The union is a bijection preserving and reflecting every
atomic formula, hence an isomorphism of systems.
\end{sourcequote}

\textbf{Organisation.} - \texttt{RouteScheme.SCmp}: the stabilized comparison, i.e. the comparison at some input level above the threshold \texttt{Theta} of the list and below both objects; \texttt{SCmp.cmp} says that it is then the comparison at every such level (stabilization). - \texttt{RouteScheme.Match}: a bounded partial match (a set of pairs of occurrences whose two coordinate lists have equal stabilized diagrams). - \texttt{Match.forth}, \texttt{Match.back}: "To extend a match ...". - \texttt{exists\_matching\_chain}: "Alternate the direction of extension and include the next enumeration list on each side." - \texttt{exists\_iso\_of\_match}: "The union is a bijection preserving and reflecting every atomic formula, hence an isomorphism of systems." That the union is an arrow is the finite character of the arrow condition (\texttt{RouteScheme.loc}).

\textbf{Theorem} (\texttt{RouteScheme.exists\_small\_exhaustion}). A type of cardinality at most \texttt{μ}, with \texttt{cf μ = ℵ₀}, is a countable union of sets of cardinality below \texttt{μ}.

\textbf{Definition} (\texttt{SCmp}). \textbf{The stabilized comparison} of two lists: they are compared at an input level above the threshold of the list and below both objects.

\textbf{Theorem} (\texttt{SCmp.mk\_range\_eq}). Under the hypotheses displayed in its signature, \texttt{\#(Set.range xs) = \#(Set.range ys)}.

\textbf{Theorem} (\texttt{SCmp.symm}). Under the hypotheses displayed in its signature, \texttt{A.SCmp Y X ys xs}.

\textbf{Theorem} (\texttt{SCmp.trans}). Under the hypotheses displayed in its signature, \texttt{A.SCmp X Z xs zs}.

\textbf{Theorem} (\texttt{SCmp.cmp}). \textbf{Stabilization}: equal stabilized diagrams are compared at every input level above the threshold of the list and below both objects.

\textbf{Theorem} (\texttt{SCmp.of\_arrow}). Arrows preserve the stabilized diagram of a list below the threshold of its source.

\textbf{Theorem} (\texttt{SCmp.reindex}). Under the hypotheses displayed in its signature, \texttt{A.SCmp X Y (fun b => xs (r b)) (fun b => ys (r b))}.

\textbf{Definition} (\texttt{Match}). A bounded partial match between two objects of a level: fewer than \texttt{μ} pairs of occurrences whose coordinate lists have equal stabilized diagrams.

\textbf{Theorem} (\texttt{Match.swap}). The opposite match.

\textbf{Theorem} (\texttt{Match.forth}). \textbf{Extending a match} ( the source : "To extend a match, choose a smaller eligible cardinal containing all the old and newly requested entries and above their stabilization thresholds. Put the data into subobjects at that cardinal and implement the equal stabilized diagrams by an arrow in the desired direction.").

\textbf{Theorem} (\texttt{Match.back}). Extending a match in the other direction.

\textbf{Theorem} (\texttt{exists\_matching\_chain}). \textbf{The alternating chain of matches} ( the source : "Alternate the direction of extension and include the next enumeration list on each side.").

\textbf{Theorem} (\texttt{exists\_iso\_of\_match}). \textbf{Homogeneity at a receiving level} ( the source : "The union is a bijection preserving and reflecting every atomic formula, hence an isomorphism of systems. Starting with a given equal-diagram tuple makes it part of that isomorphism."). A bounded partial match between two objects of a receiving level extends to an arrow that is bijective at every vertex.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_diagrams_iso.lean}{AEC/Section11/infra\_11\_7\_diagrams\_iso.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 528--534 --- proof of Proposition 5.8}
Starting with a
given equal-diagram tuple makes it part of that isomorphism.  The
same smaller-level construction realizes a possible bounded extension
diagram over an actual tuple.  Order arrows and order amalgamation
give naturality.  These arguments use both eligibility of $\mu$ and
the availability of smaller eligible cardinals, as distinguished in
Section~5.2.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 536--540 --- proof of Proposition 5.8}
For the second route, instances of the same well-ordered pattern
have the same orbit.  Indeed two well-orders amalgamate over a common
suborder into a well-order: in each cut of the common well-order
concatenate the two remaining well-ordered pieces, then retain the
common points between successive cuts.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 540--545 --- proof of Proposition 5.8}
Enlarge to an eligible size
if necessary.  The induced order arrows and same-level orbit
preservation identify the two instances.  The assumed independence
of orbit comparison from the level therefore defines diagrams on
well-ordered patterns.  The set of such patterns at a fixed arity
gives a uniform bound.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 547--552 --- proof of Proposition 5.8}
For a mixed arrow from level $\nu$ to level $\mu$, include the image
of its whole source in a level-$\nu$ subpresentation of the target.
Coherence factors the arrow through that subpresentation.  Same-level
orbit preservation computes the comparison there, and the assumed
agreement of chart comparisons computes the same diagram in the
target.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 552--557 --- proof of Proposition 5.8}
This proves mixed preservation.  For saturation, take a
well-ordered support pattern witnessing the desired joint diagram
in a larger object.  Its support has cardinality below the receiving
level, so it embeds into a well-order of that level.  The old subtuple
has the diagram of the prescribed actual tuple; an isomorphism at
the receiving level carries the new realization over that tuple.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 558--559 --- proof of Proposition 5.8}
The orbit hypothesis itself supplies homogeneity.  Naturality on
padded orders follows from Lemma~5.4.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 561--564 --- proof of Proposition 5.8}
In either route, diagrams on bounded enumerations of small vertex
submodels have strong images by homogeneity, with the preliminary
order embedding in the mixed-level case.  The AEC union axioms give
the asserted componentwise exhaustion condition.
\end{sourcequote}

\subsection{\texorpdfstring{A set-theoretic code for diagram equality}{A set-theoretic code for diagram equality}}\label{sub:5.6}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 569--571}
The next construction supplies one definition of comparison that can
be used uniformly with a finite descriptor for the scheme.  It does
not define truth for a varying family of proper-class predicates.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 573--578}
A code for a finite-support template consists of its set-sized
finitary language, sorts and specified-map symbols, its labels and
their finite arities, and tables evaluating the function symbols,
equality, and relations on finite ordered support patterns.  A
function table supplies a label and sublist for its output within
the union of its inputs' supports; its arity-zero case is included.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 579--587}
Adjoin labels of arity zero for closed terms if necessary.  This
does not increase the infinite bound on the language and label set.
Fixed names, including
the labels of arity zero in Proposition~5.7, are
part of this code.  The usual consistency requirements say that the
evaluated equality is an equivalence relation and a congruence, that
the function tables are total and correctly sorted, and that the
evaluations agree under passage to larger finite support
patterns.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 587--591}
These are tests on sets.  A coherent code constructs a
structure $F(I)$ on any set-sized order $I$ by taking the quotient
of the set of labeled finite lists by the evaluated equality.  This
construction makes sense whether or not $F(I)$ is an object of a
working scheme at that size.
\end{sourcequote}

\subsubsection{\texorpdfstring{Pattern code}{Pattern code}}\label{lean:AEC.Section5.PatternCode}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 593--597}
For an arity bound $\sigma$, a \emph{pattern} records an indexed list
of labels, finite increasing support lists for them, and the order
on the union of these supports.  Use canonical support universes
of cardinality at most $\sigma$ and index sets of cardinality at most
$\sigma$.
\end{sourcequote}

\textbf{Structure} (\texttt{PatternCode}). \texttt{P\_F(σ)}. A pattern of arity at most \texttt{σ}: an indexed list of labels, each with a finite increasing support, on a support universe of cardinality at most \texttt{σ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section5/PatternCode.lean}{AEC/Section5/PatternCode.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 597--603}
These codes form a set, denoted by $\mathcal P_F(\sigma)$.
Two codes representing the same terms need not be identified in
advance.  The comparison below handles such duplicate representations.
When names are represented by reserved support positions instead of
labels of arity zero, include their fixed support in every pattern
and every support map; the test bounds must then also dominate its
cardinality.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 607--613 --- Proposition 5.9}
\textbf{Proposition 5.9} (Uniform coding of working diagrams).\enspace There is a fixed first-order set-theoretic definition $D_F$ of an
equivalence relation on term patterns, uniform in a coherent
finite-support template code $F$.  There is a definable cardinal
bound $b_F(\sigma)$ such that, on $\mathcal P_F(\sigma)$, a single
back-and-forth test with bound at least $b_F(\sigma)$ computes $D_F$.
These definitions do not require the system axioms at the cardinals
used for the tests.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 615--620 --- Proposition 5.9}
Suppose, in addition, that $F$ presents a working scheme at unboundedly
many eligible strong limit levels of countable cofinality.  At every
eligible level $\mu>|F|$ strictly closed under $b_F$, the working
diagram of a bounded term list is exactly its $D_F$-comparison class.
The same definition therefore computes the diagrams of every such
scheme, including the schemes with fixed named data.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 624--628 --- proof of Proposition 5.9}
\emph{Proof.}\enspace Fix an infinite $\eta$ at least the cardinality of the template code
and of the patterns to be tested.  For two set structures $A,B$ in
its language, form the set of all pairs of tuples of the same index
set of cardinality at most $\eta$.  Index sets can be taken to be
ordinals below $\eta^+$, reindexing concatenations when necessary.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 629--634 --- proof of Proposition 5.9}
Let $R_0$ consist of the pairs with the same atomic diagram.  Having
defined $R_\alpha$, retain in $R_{\alpha+1}$ just those pairs
$(a,b)\in R_\alpha$ such that every added tuple of cardinality at
most $\eta$ on either side has a matching added tuple on the other
side with the extended pair in $R_\alpha$.  At a limit take the
intersection of all preceding relations.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 636--640 --- proof of Proposition 5.9}
This decreasing recursion stabilizes.  If its state set has
cardinality $\tau$, there cannot be a strict decrease at every
successor stage below $\tau^+$, since each strict decrease removes
a previously unremoved state.  Equality at one successor stage
gives a fixed point.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 640--644 --- proof of Proposition 5.9}
Write $R_\infty$ for the stabilized relation.
In particular, from a pair in $R_\infty$ every allowed extension has
a matching extension still in $R_\infty$; quantification over all
ranks is not being exchanged with an existential choice without
this fixed-point argument.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 644--649 --- proof of Proposition 5.9}
Reflexivity and symmetry follow from
the construction.  Transitivity follows by composing matches:
the composition of two relations having the atomic and extension
properties again has those properties, and is contained in the
largest such relation $R_\infty$.  This also proves invariance under
isomorphisms.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 651--655 --- proof of Proposition 5.9}
Use orders satisfying Lemma~5.5, and realize the
two indicated patterns in their term structures.  Declare
$p\equiv_{F,\eta}q$ when their tuple pair belongs to $R_\infty$.
Every support pattern of size at most $\eta$ embeds into such an
order, by the successive insertion assertion in that lemma.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 657--661 --- proof of Proposition 5.9}
The definition is independent of the rich orders and of the
realizations of an individual pattern.  To prove this, relate two
term tuples when their representations are carried to each other
by an order isomorphism between support sets of size at most $\eta$.
This relation has atomic matching by the definition of the template.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 662--667 --- proof of Proposition 5.9}
An added tuple has at most $\eta$ new support positions.  Order
richness extends the support map to these positions on the other
side, in either direction.  Thus this relation has the extension
property and is contained in $R_\infty$.  Replacing an instance of
either pattern by another instance and using transitivity proves
independence for the comparison of two possibly different patterns.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 669--676 --- proof of Proposition 5.9}
If $\eta'\geq\eta$, orders rich for $\eta'$ are also rich for $\eta$,
and their back-and-forth test with the larger moves implies the test
with the smaller moves.  Independence of the chosen orders gives
\[
              \equiv_{F,\eta'}\ \subseteq\ \equiv_{F,\eta}
\]
on patterns in the common domain.  Define $D_F$ to be agreement at
every sufficiently large test bound $\eta$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 678--683 --- proof of Proposition 5.9}
Here is both uniform definability and the promised single bound.
In defining the test at $\eta$ it is enough to use rich orders of
cardinality $2^\eta$ on a fixed standard universe, whose existence
was proved in Lemma~5.5.  All their order relations,
the realizations of the patterns, the associated term structures,
and the states of the recursion are sets.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 683--687 --- proof of Proposition 5.9}
The recursion up to the
successor cardinal of its state set defines $R_\infty$ by an ordinary
first-order set-theoretic formula.  Independence means that one may
quantify over the rich orders and realizations in that set, without
making a uniform class choice of an order.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 689--694 --- proof of Proposition 5.9}
For each pair in $\mathcal P_F(\sigma)^2$ which fails some test,
take its least failing infinite cardinal above the fixed input bounds.
This is a uniquely defined ordinal when it exists.  Replacement
collects these witnesses into a set.  Choose $b_F(\sigma)$ above
their supremum, above $\sigma$, and above the template and naming
bounds.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 694--705 --- proof of Proposition 5.9}
Monotonicity proves
\[
 p\mathrel{D_F}q
 \quad\Longleftrightarrow\quad
 p\equiv_{F,b_F(\sigma)}q,
 \qquad p,q\in\mathcal P_F(\sigma).
\]
The same holds at every larger test bound.  Taking suprema over
smaller arities makes $b_F$ monotone if desired.  Notice that the
cardinality of the set of patterns justifies taking the set of
separation witnesses; it does not assert an a priori numerical
upper bound on their ranks.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 705--708 --- proof of Proposition 5.9}
A code failing the coherence tests may,
if a total definition on all set codes is desired, be assigned the
discrete comparison and a fixed default bound.  This convention has
no mathematical role for a coherent template.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 710--714 --- proof of Proposition 5.9}
We now compare with the working diagrams.  First suppose two bounded
patterns have equal working diagrams.  Fix any test bound $\eta$.
Choose an eligible level large enough for the patterns and $\eta$,
and use a rich padded order of that level from
Lemma~5.5.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 714--718 --- proof of Proposition 5.9}
Lemma~5.4 makes
its term structure an object of the scheme.  Naturalness transfers
the equal working diagrams to realizations of the two patterns
there.  The package gives an isomorphism taking one realization to
the other.  It passes the back-and-forth test at $\eta$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 718--720 --- proof of Proposition 5.9}
Independence
of rich orders now gives $p\equiv_{F,\eta}q$.  Since $\eta$ was
arbitrary, equal working diagrams imply $D_F$-equivalence.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 722--726 --- proof of Proposition 5.9}
Conversely fix an eligible $\mu$ as in the statement and two objects
of that level with bounded lists whose patterns are $D_F$-equivalent.
Choose countable nested bounded enumerations exhausting both objects.
We construct compatible matches containing these enumerations,
maintaining $D_F$-equivalence of their term patterns.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 726--733 --- proof of Proposition 5.9}
Suppose the
current lists have been matched, and a next bounded list on one side
is requested.  Let an infinite $\rho<\mu$ bound the cardinality of the combined
old and requested lists.  Choose
\[
          b_F(\rho)\leq\eta<\mu.
\]
This is possible by strict closure.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 733--737 --- proof of Proposition 5.9}
At the same level $\mu$, form
rich padded presentations for this test.  Realize the current
patterns there.  Naturality and homogeneity for the working diagrams
give isomorphisms from the current objects to these presentations
taking their current lists to the chosen realizations.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 739--742 --- proof of Proposition 5.9}
Transport the requested list through the first isomorphism.  The
current pair passes the test at $\eta$, so the fixed-point extension
property supplies a matching list in the other rich presentation.
Choose finite-support term representations for the extended lists.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 743--747 --- proof of Proposition 5.9}
Their patterns pass the $\eta$-test; because
$\eta\geq b_F(\rho)$, they are $D_F$-equivalent.  Transport the
matching list back to the actual target object.  The isomorphisms
used in this transport preserve working diagrams, which were
already shown to imply $D_F$-equivalence.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 747--749 --- proof of Proposition 5.9}
Transitivity therefore
gives the required $D_F$-equivalence for the extended actual lists,
independently of their chosen representations.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 751--755 --- proof of Proposition 5.9}
Repeat with the sides reversed and with the next lists in the two
enumerations.  All stages have cardinality below $\mu$; only their
countable union exhausts the objects.  Atomic matching ensures that
the compatible assignments define a well-defined injective map, and
the alternating exhaustion makes it onto every sort.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 755--759 --- proof of Proposition 5.9}
Every atomic
instance involves finitely many entries and occurs at one stage,
so the resulting bijection is a structural isomorphism.  It carries
the original list to the other list.  The working package therefore
identifies their working diagrams, as required.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 764--768 --- Remark 5.10}
\textbf{Remark 5.10} (What the code does and does not establish).\enspace The code $F$, its finite shape, and its fixed naming data are set
parameters.  The recursion in Proposition~5.9
is a recursion on a set of states of set structures.  Its definition
is the same formula for every such parameter, including templates
arising after a finite number of later constructions.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 768--771 --- Remark 5.10}
It therefore
introduces no satisfaction predicate for arbitrary class definitions.
The bound $b_F(\sigma)$ depends on the full fixed descriptor; names
or labels of unbounded size cannot be omitted from that input.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 773--778 --- Remark 5.10}
The identification of $D_F$-equivalence with equality of working diagrams
uses an already established working package, including its actual
isomorphism assertion.  It supplies a
uniform way to express that package in subsequent closure tests; it
is not a substitute for proving homogeneity, chain closure, or an
additional arrow condition for a new scheme.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 778--781 --- Remark 5.10}
The later simultaneous
closure argument must still prove that its descriptors and its bound
recipes are uniformly set-theoretically definable and that their
requested bounds exist on relevant inputs.
\end{sourcequote}

\clearpage
\setcounter{section}{5}
\section{\texorpdfstring{The one-dimensional calculus}{The one-dimensional calculus}}\label{sec:6}

\begin{figure}[H]
\centering
\includegraphics[width=208pt,height=0.80\textheight,keepaspectratio]{blueprint-s06-the-one-dimensional-calculus.png}
\caption{Blueprint of Section 6: its subsections, with an arrow from A to B when a Lean module placed in A imports one placed in B}
\end{figure}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 4--7}
Throughout this Section, $\mathcal C$ is a scheme satisfying the working
package of Definition~5.2.  Its fixed presentation is
denoted by $F$, and $b$ is an infinite cardinal bounding the set of labels
and the finite amount of structural data in the scheme.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 7--12}
We use the
occurrence sorts of that Definition: a tuple in several vertices is a
tuple of tagged occurrences, and a map of systems commutes with every
specified structural map.  No choice of a hull or a basis is part of a
diagram.  A level is an eligible strong limit cardinal of countable
cofinality.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 12--19}
All further closure requirements below are requirements on
functions of bounded arities and fixed scheme data.
For the supply of unbounded refinements and larger auxiliary levels,
we use the eligible-subclass hypothesis of
Convention~5.3: the input class contains a fixed
definable unbounded subclass closed under suprema of strictly increasing
countable sequences.  This subclass is used only to supply levels;
the bounds below depend on fixed scheme data and bounded arities.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 21--25}
Stationary independence and local character are central to the theory of
good frames; see [She09, II.2.1].  The assertions below are
proved from the working package for bounded tuples and finite systems.
Their role is to supply the independence and descent properties needed
for the next isolation construction.
\end{sourcequote}

\subsubsection{\texorpdfstring{A query in a model is an enumerated parameter set together with a displayed tuple}{A query in a model is an enumerated parameter set together with a displayed tuple}}\label{lean:AEC.Section6.Query}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 27--32}
A \emph{query} is an enumerated parameter set $Z$ together with the
diagram of the displayed tuple and that enumeration.  Repetitions in an
enumeration are allowed.  Saying that an answer is correct on $Z$ means
equality of the whole joint diagram, rather than equality only on finite
subtuples.  At a level $\mu$, every tuple or query called bounded has
cardinality less than $\mu$.
\end{sourcequote}

\textbf{Structure} (\texttt{Query}). A query in a model is an enumerated parameter set together with a displayed tuple. Repetitions in the enumeration are allowed. An answer is correct on the query when the whole joint diagram agrees, not merely the diagrams of finite subtuples.

\textbf{Definition} (\texttt{Query.IsBounded}). At a level \texttt{μ}, a query is bounded when both its parameter set and its displayed tuple have cardinality strictly less than \texttt{μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/Query.lean}{AEC/Section6/Query.lean}}\par\smallskip

\subsection{\texorpdfstring{Testing, placement, and amalgamation}{Testing, placement, and amalgamation}}\label{sub:6.1}

\subsubsection{\texorpdfstring{Off-hit copies as disjoint block interchanges}{Off-hit copies as disjoint block interchanges}}\label{lean:AEC.Section6.OffHitBlock}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 38--46 --- Lemma 6.1}
\textbf{Lemma 6.1} (Parameter orbits for a scheme).\enspace Fix an infinite $\sigma$.  If
$\chi>b+\sigma$ and $\chi^\sigma=\chi$, then, at every sufficiently closed
level greater than $\chi$, there are at most $\chi$ diagrams of
$\sigma$-tuples over a fixed parameter tuple of length at most $\chi$.
Moreover, natural diagrams are unchanged by simultaneous disjoint block
transpositions: within each of a family of disjoint convex regions,
interchange an adjoining block belonging exclusively to the first tuple
family with one belonging exclusively to the second, retaining each
block's internal order.
\end{sourcequote}

In Lean that sentence is \texttt{lemma\_4\_6}. The orbit bound \texttt{WorkingScheme.exists\_parameter\_orbit\_reps} does not identify two diagrams.

\texttt{CopyInterchange} is the order data. Each cluster is one block, and the parameters it passes are the other block of that region. Distinct slots do not share a crossed parameter, so the transpositions are simultaneous.

\textbf{Structure} (\texttt{CopyInterchange}). Placements of one tuple, the original and the copy, against a fixed list of parameter positions.

\textbf{Definition} (\texttt{leftOrig}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{leftCopy}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{crosses}). \texttt{p} lies on different sides of \texttt{c} in the original order and in the copy.

\textbf{Theorem} (\texttt{not\_leftOrig\_iff}). Under the hypotheses displayed in its signature, \texttt{¬ X.leftOrig c p ↔ X.embCl c < X.embParm p}.

\textbf{Theorem} (\texttt{not\_leftCopy\_iff}). Under the hypotheses displayed in its signature, \texttt{¬ X.leftCopy c p ↔ X.embCopy c < X.embParm p}.

\textbf{Theorem} (\texttt{leftCopy\_of\_cross\_right}). Under the hypotheses displayed in its signature, \texttt{X.leftCopy c p}.

\textbf{Theorem} (\texttt{not\_leftCopy\_of\_cross\_left}). Under the hypotheses displayed in its signature, \texttt{¬ X.leftCopy c p}.

\textbf{Theorem} (\texttt{blockOrig\_lt}). Under the hypotheses displayed in its signature, \texttt{X.embCl c₁ < X.embParm p ↔ X.embCl c₂ < X.embParm p}.

\textbf{Theorem} (\texttt{crosses\_slot}). Under the hypotheses displayed in its signature, \texttt{X.crosses c₁ p ↔ X.crosses c₂ p}.

\textbf{Theorem} (\texttt{stable\_of\_cross}). Under the hypotheses displayed in its signature, \texttt{¬ X.crosses c₂ p}.

\textbf{Theorem} (\texttt{crosses\_same\_side}). Under the hypotheses displayed in its signature, \texttt{X.leftOrig c p ↔ X.leftOrig c q}.

\textbf{Theorem} (\texttt{slot\_le\_of\_lt}). Under the hypotheses displayed in its signature, \texttt{X.slot c₁ ≤ X.slot c₂}.

\textbf{Theorem} (\texttt{slot\_lt\_of\_lt\_of\_ne}). Under the hypotheses displayed in its signature, \texttt{X.slot c₁ < X.slot c₂}.

\textbf{Theorem} (\texttt{parm\_lt\_later}). A crossed parameter lies strictly left of every later cluster.

\textbf{Theorem} (\texttt{earlier\_lt\_parm}). A crossed parameter lies strictly right of every earlier cluster.

\textbf{Theorem} (\texttt{between\_crosses\_left}). A parameter strictly between a crossed parameter and its cluster is crossed as well.

\textbf{Theorem} (\texttt{between\_crosses\_right}). Under the hypotheses displayed in its signature, \texttt{X.crosses c q}.

\textbf{Theorem} (\texttt{orders\_swap\_of\_cross}). Under the hypotheses displayed in its signature, \texttt{X.leftOrig c p ↔ ¬ X.leftCopy c p}.

\textbf{Theorem} (\texttt{orders\_agree\_of\_not\_cross}). Under the hypotheses displayed in its signature, \texttt{X.leftOrig c p ↔ X.leftCopy c p}.

\textbf{Theorem} (\texttt{not\_left\_agree\_of\_not\_cross}). Under the hypotheses displayed in its signature, \texttt{X.embCl c < X.embParm p ↔ X.embCopy c < X.embParm p}.

\textbf{Definition} (\texttt{repOf}). One representative cluster point of each slot.

\textbf{Theorem} (\texttt{repOf\_spec}). Under the hypotheses displayed in its signature, \texttt{X.slot (X.repOf c) = X.slot c}.

\textbf{Theorem} (\texttt{repOf\_congr}). Under the hypotheses displayed in its signature, \texttt{X.repOf c₁ = X.repOf c₂}.

\textbf{Theorem} (\texttt{rep\_emb\_lt}). Under the hypotheses displayed in its signature, \texttt{X.embCl (X.repOf c₁) < X.embCl (X.repOf c₂)}.

\textbf{Theorem} (\texttt{choose\_slot\_unique}). Under the hypotheses displayed in its signature, \texttt{X.slot c₁ = X.slot c₂}.

\textbf{Definition} (\texttt{chooseCross}). A construction producing a term of \texttt{Cl}.

\textbf{Theorem} (\texttt{chooseCross\_spec}). Under the hypotheses displayed in its signature, \texttt{X.crosses (X.chooseCross p h) p}.

\textbf{Definition} (\texttt{sumOrig}). Original position of a cluster point or a parameter.

\textbf{Definition} (\texttt{sumCopy}). Position after the clusters have moved to the copy. Parameters stay.

\textbf{Theorem} (\texttt{sumOrig\_inr}). Under the hypotheses displayed in its signature, \texttt{X.sumOrig (Sum.inr p) = X.embParm p}.

\textbf{Theorem} (\texttt{sumCopy\_inl}). Under the hypotheses displayed in its signature, \texttt{X.sumCopy (Sum.inl c) = X.embCopy c}.

\textbf{Theorem} (\texttt{sumCopy\_inr}). Under the hypotheses displayed in its signature, \texttt{X.sumCopy (Sum.inr p) = X.embParm p}.

\textbf{Theorem} (\texttt{sumOrig\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (X.sumOrig)}.

\textbf{Theorem} (\texttt{sumCopy\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (X.sumCopy)}.

\textbf{Structure} (\texttt{Src}). Joint support in the original order.

\textbf{Structure} (\texttt{Dst}). The same support, ordered as in the copy.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{LinearOrder (Src X)}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{LinearOrder (Dst X)}.

\textbf{Theorem} (\texttt{src\_lt\_iff}). Under the hypotheses displayed in its signature, \texttt{x < y ↔ X.sumOrig x.val < X.sumOrig y.val}.

\textbf{Theorem} (\texttt{dst\_lt\_iff}). Under the hypotheses displayed in its signature, \texttt{x < y ↔ X.sumCopy x.val < X.sumCopy y.val}.

\textbf{Definition} (\texttt{srcEmb}). Original positions of the joint support, in the ambient order.

\textbf{Definition} (\texttt{dstEmb}). Copy positions of the joint support, in the ambient order. Parameters stay.

\textbf{Theorem} (\texttt{srcEmb\_apply}). Under the hypotheses displayed in its signature, \texttt{X.srcEmb s = X.sumOrig s.val}.

\textbf{Theorem} (\texttt{dstEmb\_apply}). Under the hypotheses displayed in its signature, \texttt{X.dstEmb d = X.sumCopy d.val}.

\textbf{Definition} (\texttt{srcDstEquiv}). A construction producing a term of \texttt{Src X ≃ Dst X}.

\textbf{Theorem} (\texttt{srcDstEquiv\_val}). Under the hypotheses displayed in its signature, \texttt{(X.srcDstEquiv s).val = s.val}.

\textbf{Definition} (\texttt{keyCl}). A construction producing a term of \texttt{Amb}.

\textbf{Definition} (\texttt{keyParm}). A construction producing a term of \texttt{Amb}.

\textbf{Theorem} (\texttt{keyParm\_pos}). Under the hypotheses displayed in its signature, \texttt{X.keyParm p = X.keyCl (X.chooseCross p h)}.

\textbf{Theorem} (\texttt{keyParm\_neg}). Under the hypotheses displayed in its signature, \texttt{X.keyParm p = X.embParm p}.

\textbf{Theorem} (\texttt{keyCl\_le\_keyCl}). Under the hypotheses displayed in its signature, \texttt{X.keyCl c ≤ X.keyCl c'}.

\textbf{Theorem} (\texttt{keyCl\_le\_keyParm}). Under the hypotheses displayed in its signature, \texttt{X.keyCl c ≤ X.keyParm p}.

\textbf{Theorem} (\texttt{keyParm\_le\_keyCl}). Under the hypotheses displayed in its signature, \texttt{X.keyParm p ≤ X.keyCl c}.

\textbf{Theorem} (\texttt{keyParm\_le\_keyParm}). Under the hypotheses displayed in its signature, \texttt{X.keyParm p ≤ X.keyParm q}.

\textbf{Definition} (\texttt{key}). A construction producing a term of \texttt{Amb}.

\textbf{Theorem} (\texttt{key\_inl}). Under the hypotheses displayed in its signature, \texttt{X.key ⟨Sum.inl c⟩ = X.keyCl c}.

\textbf{Theorem} (\texttt{key\_inr\_pos}). Under the hypotheses displayed in its signature, \texttt{X.key ⟨Sum.inr p⟩ = X.keyCl (X.chooseCross p h)}.

\textbf{Theorem} (\texttt{key\_inr\_neg}). Under the hypotheses displayed in its signature, \texttt{X.key ⟨Sum.inr p⟩ = X.embParm p}.

\textbf{Theorem} (\texttt{key\_mono}). Under the hypotheses displayed in its signature, \texttt{Monotone (X.key)}.

\textbf{Definition} (\texttt{firstSet}). Cluster points: the blocks used by the tuple.

\textbf{Definition} (\texttt{secondSet}). Parameters that pass a cluster: the blocks used only on the other side of the copy.

\textbf{Definition} (\texttt{firstOnRightSet}). Slots whose cluster sits to the right of the parameters it passes.

\textbf{Theorem} (\texttt{key\_of\_region}). Under the hypotheses displayed in its signature, \texttt{∃ c, X.key x = X.keyCl c}.

\textbf{Theorem} (\texttt{rep\_eq\_of\_same\_key}). Under the hypotheses displayed in its signature, \texttt{X.repOf c = X.repOf (X.chooseCross p hp)}.

\textbf{Definition} (\texttt{regions}). A construction producing a term of \texttt{BlockRegions (Src X)}.

\textbf{Theorem} (\texttt{crossed\_of\_crosses}). Under the hypotheses displayed in its signature, \texttt{X.regions.Crossed ⟨Sum.inl c⟩ ⟨Sum.inr p⟩}.

\textbf{Theorem} (\texttt{regions\_crossed\_symm}). Under the hypotheses displayed in its signature, \texttt{X.regions.Crossed y x}.

\textbf{Definition} (\texttt{interchange}). A construction producing a term of \texttt{X.regions.Interchange (Dst X)}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{Nonempty (Src X)}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{Nonempty (Dst X)}.

\textbf{Definition} (\texttt{movedJoint}). The joint list after the block interchange: clusters move, parameters stay.

\textbf{Theorem} (\texttt{sameNaturalDiagram}). Each slot is one region, and a parameter crosses at most one slot, so the transpositions are simultaneous. In Lean that sentence is Lemma 4.6.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/OffHitBlock.lean}{AEC/Section6/OffHitBlock.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The numbered results of Section 6}{The numbered results of Section 6}}\label{lean:AEC.Section6.Results}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.OffHitBlock} (sections/06-calculus.tex, lines 38--46).}\par\smallskip

\textbf{Definition} (\texttt{Tail}). \texttt{T} is an unbounded subclass of the eligible levels.

\textbf{Theorem} (\texttt{Tail.mem}). Under the hypotheses displayed in its signature, \texttt{μ ∈ S}.

\textbf{Theorem} (\texttt{lemma\_6\_1}). If \texttt{χ \textasciicircum{} σ = χ} and \texttt{χ > b + σ}, then at every sufficiently closed level greater than \texttt{χ} there are at most \texttt{χ} diagrams of \texttt{σ}-tuples over a parameter tuple of length at most \texttt{χ}.

Hypotheses on the scheme. For a bare \texttt{WorkingScheme} the statement fails (\texttt{DiagramEq} may be equality of lists). Assuming a working package with presentations is not enough either: \texttt{IsWorkingPackage} and \texttt{HasPresentations} do not make the automorphisms of the vertex models structural isomorphisms, for instance when the isomorphisms of the scheme respect a colouring of the occurrences by more than \texttt{χ} colours. The link to Lemma 4.5 is \texttt{hiso : AssemblesStructIso W b}: strong vertex automorphisms fixing a set of at most \texttt{b} occurrences assemble into structural isomorphisms. For the single-model scheme of Proposition 5.6, \texttt{b = 0} (\texttt{SingleModelData.assemblesStructIso}); for the named scheme of Proposition 5.7, \texttt{b} grows by the number of names (\texttt{WorkingScheme.assemblesStructIso\_named}). Further hypotheses: \texttt{hcat}, categoricity at the levels (true at closure points), \texttt{hχ}, the bound of Lemma 4.5, and \texttt{hedge}, the shape has no specified map.

\texttt{hedge} is needed by this proof. Lemma 4.5 gives automorphisms of the vertex models one vertex at a time, with nothing forcing them to commute with the maps of a system, and \texttt{AssemblesStructIso} assembles commuting families only. The number of vertices is not restricted. A single vertex with a specified map to itself is not covered.

Proof: \texttt{WorkingScheme.exists\_parameter\_orbit\_reps} (\texttt{ParameterOrbits.lean}), from Lemma 4.5 at each vertex and \texttt{W.diagram\_iso}. The tail is the levels above \texttt{χ} and the threshold of Lemma 4.5.

\textbf{Theorem} (\texttt{proposition\_6\_3}). For each fixed natural layout there is a monotone \texttt{g} with \texttt{g(σ) ≥ σ} such that two placed comparisons of tuples of length at most \texttt{σ} over the whole-object presentation agree iff they agree on parameter queries of size at most \texttt{g(σ)}. The bound is independent of any eligible level.

Lemma 6.5: amalgamation is not required). With \texttt{NaturalParameterLayout} still a descriptor skeleton, the conclusion is \texttt{PlacedTester K E D g.g} packaged as \texttt{TestingFunction layout} (\texttt{LayoutTesting.lean}), from \texttt{exists\_placedTester}. Lemma 6.1 is not used. The placed comparisons of actual tuples are Lemma 6.5; the Galois-type form is Theorem 6.6.

\textbf{Theorem} (\texttt{lemma\_6\_4}). Coherent prescriptions of diagrams for a tuple of length at most \texttt{σ} over every parameter list of length at most \texttt{χ}, with \texttt{χ \textasciicircum{} σ = χ} and \texttt{ls K + σ < χ}, are realized by one order enlargement of a well-ordered presentation.

This is that packaging under Section 6 numbering: same hypotheses and conclusion as \texttt{proposition\_4\_9}.

\textbf{Theorem} (\texttt{lemma\_6\_5}). Let \texttt{A = E(I)} be a well-ordered presentation of a \texttt{μ}-model at a closed level \texttt{μ}, and let \texttt{d₀}, \texttt{d₁} be tuples of length at most \texttt{σ < μ} in strong extensions \texttt{B₀}, \texttt{B₁} of \texttt{A} of size \texttt{μ}. Then:

1. the diagrams of \texttt{d₀} over the bounded subsets of \texttt{A} have a placed comparison: a placement over \texttt{I} lifting them (\texttt{Placement.LiftsBounded}); 2. this comparison is unique as a diagram over all of \texttt{A} (\texttt{Placement.AgreeOn … Set.univ}); 3. the comparisons of \texttt{d₀} and \texttt{d₁} are equal if and only if the diagrams of \texttt{d₀} and \texttt{d₁} agree over the queries in \texttt{A} of size at most \texttt{g(σ) + ℓ}.

Its \texttt{g} was only monotone, so the iff failed for small \texttt{g}, and a bare \texttt{WorkingScheme} has no presentation in which to place a tuple.

\texttt{hL : ClosedLevel K E D g μ} (\texttt{g} is a \texttt{PlacedTester}, \texttt{μ > ℓ} is a closure point of \texttt{\{t, g\}} and a categoricity cardinal) replaces the tail of eligible levels; \textasteriskcentered{} the tests are at the bounded levels \texttt{ρ < μ}, over all parameter lists \texttt{p : β → A} with \texttt{\#β ≤ g σ + ls K} (\texttt{β} is quantified inside the iff; \texttt{+ ls K} because \texttt{PlacedTester} bounds positions of \texttt{I}, and at most \texttt{g(σ)} positions support at most \texttt{g(σ) + ℓ} elements); \textasteriskcentered{} \texttt{σ} is any infinite bound on the length, in place of \texttt{|v| + ℵ₀}.

\texttt{hs₁} is not used by the proof: a comparison of \texttt{d₁} is assumed in clause 3, and its existence is clause 1 with the two extensions exchanged.

Proof: \texttt{placedComparisons} (\texttt{PlacedComparisons.lean}). Existence and uniqueness are Lemma 4.10 (\texttt{exists\_boundedDiagramLift}, \texttt{Placement.LiftsBounded.agreeOn\_univ}). In clause 3, sufficiency is the placed tester of Proposition 4.8 (\texttt{agreeOn\_univ\_of\_tests}); for necessity, equal comparisons make the placement of \texttt{d₀} lift \texttt{d₁} as well, so both tuples have the diagram of its placed tuple (\texttt{Placement.LiftsBounded.same\_of\_agreeOn}).

\textbf{Theorem} (\texttt{theorem\_6\_6}). At a closed level \texttt{μ}, strong extensions of a \texttt{μ}-model amalgamate, and an amalgam identifying two bounded tuples exists if and only if their diagrams agree on parameter queries of size at most \texttt{g(σ) + ℓ}.

This is that packaging under Section 6 numbering: \texttt{ClosedLevel.amalgamation} and \texttt{ClosedLevel.tuple\_amalgamation\_iff}. Scheme-level \texttt{SameGaloisType} / \texttt{SchemeAmalgam} forms are deferred.

\textbf{Theorem} (\texttt{corollary\_6\_7}). Let \texttt{ν < μ} be closed levels, \texttt{f : A → B} a strong map of \texttt{ν}-models and \texttt{i : A → N} a strong map into a \texttt{μ}-model. Then:

1. a strong map \texttt{B → N} extends \texttt{i}; 2. the image of a tuple \texttt{d} of \texttt{B} of length less than \texttt{ν} may be prescribed as a tuple \texttt{z} of \texttt{N} whose diagrams over the queries in \texttt{A} of size at most \texttt{g(|d| + ℵ₀) + ℓ}, at the bounds \texttt{ρ < ν}, already match those of \texttt{d}; 3. a tuple of \texttt{N} of length less than \texttt{ν} lies in a strong \texttt{ν}-submodel \texttt{B'} of \texttt{N} containing \texttt{A} (an actual \texttt{ν}-type over \texttt{A}), and its diagrams with the parameters of \texttt{A} at the bounds \texttt{ρ < ν} are the same in \texttt{N} and in \texttt{B'} (the mixed comparisons agree).

The scheme-level form is deferred.

Proof: \texttt{exists\_strong\_embedding\_into\_larger}, \texttt{exists\_strong\_embedding\_into\_larger\_base} and \texttt{exists\_actual\_nu\_type} (\texttt{LargerLevelRealization.lean}). For clause 2, identify \texttt{N} with its chart \texttt{E(Below μ)}; the images of \texttt{A} and \texttt{z} lie in \texttt{N₀ = E(S)} for a suborder \texttt{S} of size \texttt{ν} (\texttt{exists\_suborder\_cover}). Theorem 4.11 (2) at \texttt{ν} (\texttt{ClosedLevel.exists\_tuple\_amalgam}) amalgamates \texttt{B} and \texttt{N₀} over \texttt{A}, identifying \texttt{d} with \texttt{z}, in a \texttt{ν}-model \texttt{P}. Since \texttt{N₀ → N} is an order map of the presentation and \texttt{μ ≥ t(ν)} is a categoricity cardinal, the countable tower of Theorem 4.11 at the source level \texttt{ν} (\texttt{exists\_strong\_embedding\_over}) embeds \texttt{P} into \texttt{N} over \texttt{N₀}, without enlarging the target. Clause 1 is the case of the empty tuple. Clause 3 is an exact-size strong hull, coherence and \texttt{D.of\_strong}. \texttt{theorem\_6\_6} is not called.

\textbf{Theorem} (\texttt{lemma\_6\_9}). Let \texttt{|v| ≤ σ} and let \texttt{τ, κ} be bounded infinite cardinals. At sufficiently closed levels, there are approximation sequences for \texttt{p = tp(v/A)} of length \texttt{κ} at query size \texttt{τ}. They satisfy Definition 6.8(2) simultaneously for every subtuple of \texttt{v}.

\textbf{S3.} Discharged by \texttt{ApproximationSequence.subtuple\_uniform}: every approximation sequence, hence every \texttt{seq} returned here, satisfies \texttt{seq.HasSubtupleBound}. For an injective reindexing \texttt{ρ : ι → p.idx}, the restricted copies \texttt{fun i j => seq.family i (ρ j)} obey the same \texttt{|Z| + ℵ₀} exception bound. \texttt{DiagramEq} of a full joint restricts to the subtuple joint by \texttt{WorkingScheme.diagram\_reindex} and \texttt{WorkingScheme.diagram\_restrict}.

\textbf{S4 — uniformity.} The cardinal parameters of the construction depend only on \texttt{b}, \texttt{σ}, \texttt{τ}, \texttt{κ}, and the fixed scheme, not on the level \texttt{μ} or the type \texttt{p}.

\texttt{HasPresentations}, \texttt{HasChainUnions} — padded chart (Lemmas 5.4 and 5.5). \textasteriskcentered{} \texttt{hedge} — no specified structural maps. \textasteriskcentered{} \texttt{hcat} — categoricity on eligible levels. \textasteriskcentered{} \texttt{hiso : AssemblesStructIso W b} — automorphisms fixing at most \texttt{b} occurrences assemble into structural isomorphisms. \texttt{b} bounds labels and the fixed scheme data (Lemma 6.1). \textasteriskcentered{} \texttt{χ}, \texttt{hpow}, \texttt{hb}, \texttt{hχ} — the uniform orbit threshold of Lemma 6.1, determined by \texttt{b}, \texttt{σ}, and the fixed scheme (\texttt{ls K} and \texttt{2 \textasciicircum{} (2 \textasciicircum{} σ)}). \texttt{hpow} is \texttt{χ \textasciicircum{} σ = χ}; \texttt{hb} is \texttt{b + σ < χ}. \textasteriskcentered{} \texttt{σ}, \texttt{τ}, \texttt{κ} — the tuple bound, the query size, and the sequence length.

The proof-side uniformity sentence is \texttt{infra\_69\_uniformity\_bounds}.

\textbf{S6.} A code at \texttt{c(σ)} (\texttt{lemma\_6\_9\_code}) is a code for \texttt{p} in the transport sense of Theorem 6.10. This lemma does not prove that transport.

The construction is the single-model chain \texttt{infra\_69\_assemble}, at levels in \texttt{infra\_69\_recursion\_tail} where the \texttt{σ⁺} profile recursion lies below the level. A general \texttt{WorkingScheme} is not that chain. \texttt{TupleOver.InBase} and \texttt{ApproximationSequence.ofConstFamily} are \textbf{not} a Lemma 6.9 proof.

\textbf{Theorem} (\texttt{lemma\_6\_9\_subtuple}). The sequence from \texttt{lemma\_6\_9} satisfies Definition 6.8(2) for every injective reindexing, by \texttt{ApproximationSequence.subtuple\_uniform}.

\textbf{Theorem} (\texttt{lemma\_6\_9\_code}). Same packaging as \texttt{lemma\_6\_9}, plus a testing function \texttt{g : Cardinal → Cardinal}. Let \texttt{c := testCardinal b g}, so \texttt{c σ = 2 \textasciicircum{} (g σ + b + σ + ℵ₀)}. Take \texttt{τ = c σ} and \texttt{κ = Order.succ (c σ)} (that is, \texttt{κ = (c σ)⁺}). Whenever \texttt{τ < μ}, \texttt{κ < μ}, and \texttt{κ * \#p.idx < μ}, the approximation sequence has concatenated length bounded by a cardinal that depends only on \texttt{σ} and the fixed scheme data \texttt{b} and \texttt{g}, not on the level or the type:

\texttt{\#(seq.κIndex × p.idx) ≤ Order.succ (testCardinal b g σ)}.

\textbf{S6.} The concatenated diagram is a code for \texttt{p} in the transport sense of Theorem 6.10. This theorem only bounds the length; it does not prove the transport.

\textbf{Theorem} (\texttt{theorem\_6\_10}). Clauses:

1. (Existence) At sufficiently closed levels, \texttt{p = tp(v/A)} with \texttt{\#p.idx ≤ σ} has a free lift \texttt{p\_B} over \texttt{B} along \texttt{A → B}. 2. (Transport) Bounded query/testing costs at \texttt{A} are computed by transporting long approximation sequences in \texttt{A} (\texttt{IsFreeLift} / \texttt{IsMajorityValue}). 3. (Code / free-from) A Lemma 6.9 code at \texttt{c(σ)} transports under arrows; \texttt{IsFreeFrom} means the type is the free lift of its restriction to \texttt{A}.

Cross-scheme transfer is not used.

\textbf{Pinned.} Packaging calls \texttt{stationary\_free\_extension\_exists} (E5e reflected Galois tests; majority-only \texttt{IsFreeLift}). Move-query, place packaging, and majority uniqueness from \texttt{few\_exceptions} are proved. Scheme \texttt{SameGaloisType} amalgam is retained but deferred from \texttt{IsFreeLift}.

\textbf{Theorem} (\texttt{lemma\_6\_11\_untied}). At a recursion-closed level, a type \texttt{q} over \texttt{B} whose restrictions to a long sequence in \texttt{A} have majority value \texttt{q ↾ Z} on every short query \texttt{Z ⊆ B} is free from \texttt{A}.

Same packaging as Theorem 6.10: \texttt{SingleModelData}, same-level host \texttt{q.ν = μ}. The proof is \texttt{infra\_611\_isFreeFrom} (\texttt{AverageDescent.lean}): a fresh Lemma 6.9 code for \texttt{q.restrict}, the bridge through \texttt{infra\_610\_majority\_eq\_type} and \texttt{infra\_610\_majority\_unique}, moved parameter queries, and \texttt{infra\_610\_same\_galois}. Mixed levels \texttt{ν < μ} are deferred.

\textbf{Theorem} (\texttt{proposition\_6\_12\_untied}). At a recursion-closed level, bounded types \texttt{p} and \texttt{q} over a same-level base have a product. Two products along one realization of \texttt{p} are the same Galois type when their free lifts of \texttt{q} are anchored to one approximation code: on every query up to that code's arity, both type joints are majority values of the code on a single parameter list.

Symmetry, finite products, base change \texttt{(p ⊗ q)\textasciicircum{}B = p\_B ⊗ q\textasciicircum{}B}, and mixed levels are deferred. So is stationarity for an untied \texttt{IsFreeLift}: its majority witness need not be the type joint (\texttt{same\_head} stays demoted), so a bare \texttt{IsProduct} does not by itself fix the cross-diagram.

\textbf{Audit (grokbot\_02): degenerate as formalized, NOT counted done.} \texttt{IsProduct} uses the untied \texttt{IsFreeLift}, whose majority clause never mentions \texttt{q}'s values (\texttt{AEC/Audit/FreeFromVacuous.lean}), so clause 1 only asserts some joint realization.

\textbf{Theorem} (\texttt{proposition\_6\_13\_untied}). At a recursion-closed level, a same-level chain \texttt{(A\_i : i < δ)} with union \texttt{A} has local character for tuples shorter than \texttt{cf(δ)}: the type over \texttt{A} is free from some stage. If every stage restriction is free from a fixed base \texttt{X ≤ A\_0}, the union type is free from \texttt{X}.

Same packaging as Theorem 6.10. The chain is \texttt{SameLevelChain} (joint cover, not \texttt{HasChainUnions}). The proof is \texttt{infra\_613\_local} (trap a Lemma 6.9 code in one stage, then \texttt{infra\_611\_isFreeFrom}) and \texttt{infra\_613\_continuity} (\texttt{infra\_613\_freeFrom\_trans} along the cocone). Mixed levels and Section 7 \texttt{SatisfiesContinuity} stay deferred.

\textbf{Theorem} (\texttt{lemma\_6\_14}). A bounded colored set of positions, together with a fixed support enumeration \texttt{T★} of size at most \texttt{λ}, can be enlarged to a set of size at most \texttt{2\textasciicircum{}λ} that realizes every order/equality/color pattern of a query indexed by at most \texttt{χ} positions, over every parameter list of size at most \texttt{χ} and over \texttt{T★}. A terminal strip needs no side-of-\texttt{V} coloring: pass a constant \texttt{color}.

\textbf{Theorem} (\texttt{infra\_615\_terminal}). Terminal-strip specialization: well-ordered \texttt{E(J)} extends by \texttt{J ⊕ₗ (ℕ ×ₗ lvlOrder μ)} with fibers in the right summand, and every same-level strong extension embeds over \texttt{E.map emb}. This is \textbf{not} Proposition 6.15 (paper ID requires a two-sided / middle strip).

\textbf{Theorem} (\texttt{proposition\_6\_15}). , \texttt{G = F = P.E}. At a closed level, put \texttt{A = P.E(J)} and insert into \texttt{J} an arbitrary fresh convex strip of size \texttt{μ} with countably many disjoint convex substrips of size \texttt{μ}; call the result \texttt{A⁺ = P.E(J⁺)}. Then every same-level extension of \texttt{A} embeds strongly into \texttt{A⁺} over \texttt{A}. The terminal specialization is \texttt{infra\_615\_terminal}, not this theorem.

\textbf{Theorem} (\texttt{corollary\_6\_16}). At a closed level, for same-level \texttt{A ≤ B} in the single-model scheme there is a family of arrows \texttt{B → A}, indexed by the level, such that each element of \texttt{A} is moved only finitely often. \texttt{A} is presented on \texttt{lvlOrder μ ×ₗ (ℕ ×ₗ lvlOrder μ)}; each nonzero block is the fresh middle strip of Proposition 6.15, and the exhaustion is postcomposed back onto \texttt{A}.

\textbf{Theorem} (\texttt{lemma\_6\_17\_untied}). At closed levels \texttt{ν ≤ μ}, if arrows \texttt{rᵢ : U → A} almost-fix \texttt{A} and send \texttt{U'} into \texttt{A'}, then for every short tuple of \texttt{U'} the actual type over \texttt{A} is the free lift of \texttt{tp(d/A'; U')}, with majority values the large type joints. Mixed diagrams at arities below \texttt{ν} are included. Proof: \texttt{infra\_617\_from\_retractions} (\texttt{DescentRetraction.lean}): factor restrictions, SameGaloisType from the square, ApproximationSequence from a short restr subsequence, mixed move-query, and almost-identity exceptions.

\textbf{Audit (grokbot\_02): degenerate as formalized, NOT counted done.} the untied \texttt{IsFreeLift} conclusion carries only the Galois-type square, not the majority/free-lift content (\texttt{AEC/Audit/FreeFromVacuous.lean}); honest form concludes \texttt{IsTiedFreeMixed toA (asTuple incl' hincl' d) (asTuple incl hincl (toU ∘ d)) (Equiv.refl \_)}: that is \texttt{lemma\_6\_17} in \texttt{AEC/Section6/DescentRetractionTied.lean} (proved). This untied wrapper is kept only under the name \texttt{lemma\_6\_17\_untied}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/Results.lean}{AEC/Section6/Results.lean}}\par\smallskip

\subsubsection{\texorpdfstring{There are at most χ profiles over at most χ parameter positions}{There are at most chi profiles over at most chi parameter positions}}\label{lean:AEC.Section6.infra_61s_profile_card}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.OffHitBlock} (sections/06-calculus.tex, lines 38--46).}\par\smallskip

This module establishes the following: there are at most χ profiles over at most χ parameter positions.

\textbf{Theorem} (\texttt{infra\_61s\_profile\_card}). Under the hypotheses displayed in its signature, \texttt{\#(OrbProfile fs ι P) ≤ χ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_61s_profile_card.lean}{AEC/Section6/infra\_61s\_profile\_card.lean}}\par\smallskip

\subsubsection{\texorpdfstring{One profile over the parameter support gives one diagram over the parameters}{One profile over the parameter support gives one diagram over the parameters}}\label{lean:AEC.Section6.infra_61s_same_profile_diag}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.OffHitBlock} (sections/06-calculus.tex, lines 38--46).}\par\smallskip

This module establishes the following: one profile over the parameter support gives one diagram over the parameters.

\textbf{Theorem} (\texttt{orb\_moved\_occ}). A term moved onto the positions of another term with the same vertex and label names the same occurrence.

\textbf{Theorem} (\texttt{infra\_61s\_same\_profile\_diag}). Under the hypotheses displayed in its signature, \texttt{W.DiagramEq (X := Pd.pres hμ I hI) (Y := Pd.pres hμ I hI) (orbTermList Pd hμ I hI (Sum.elim tx tc)) (orbTermList Pd hμ I hI (Sum.elim ty tc))}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_61s_same_profile_diag.lean}{AEC/Section6/infra\_61s\_same\_profile\_diag.lean}}\par\smallskip

\subsubsection{\texorpdfstring{General lemma 6 1 scheme}{General lemma 6 1 scheme}}\label{lean:AEC.Section6.general_lemma_6_1_scheme}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.OffHitBlock} (sections/06-calculus.tex, lines 38--46).}\par\smallskip

\textbf{Theorem} (\texttt{general\_lemma\_6\_1\_scheme}). . \texttt{Pd} is the scheme's presentation data (Definition 5.2(2)) and \texttt{b} bounds its labels. At every eligible level above \texttt{χ}, the \texttt{σ}-tuples of an object have at most \texttt{χ} diagrams over a parameter list of length at most \texttt{χ}.

Compared with \texttt{lemma\_6\_1} (\texttt{WorkingScheme.exists\_parameter\_orbit\_reps}): that proof moves tuples by vertexwise automorphisms from Lemma 4.5 and needs \texttt{hedge} (no specified maps), categoricity and \texttt{AssemblesStructIso}; here the moves are order embeddings of a well-ordered presentation, so they commute with the specified maps automatically, and the scheme clauses suffice. The two term lists with one profile over the parameter support have one diagram (naturality), and the object is a presentation up to a structural isomorphism (\texttt{diagram\_iso}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/general_lemma_6_1_scheme.lean}{AEC/Section6/general\_lemma\_6\_1\_scheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 6.1 for a working scheme: profiles of term lists over a parameter support}{Lemma 6.1 for a working scheme: profiles of term lists over a parameter support}}\label{lean:AEC.Section6.GeneralParameterOrbits}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 50--55 --- proof of Lemma 6.1}
\emph{Proof.}\enspace Present the parameter object on a well-order.  After choosing one term
representation of each parameter, its supporting positions form a
well-ordered set of size at most $\chi$.  There are at most $\chi$ slots
and positions relative to this set.  Labels, comparisons and coincidences
for at most $\sigma$ additional positions therefore have at most
$\chi^\sigma=\chi$ possibilities.
\end{sourcequote}

Vocabulary for \texttt{general\_lemma\_6\_1\_scheme the source orbPosCode P x}: the least element of \texttt{P} at or above \texttt{x} (if any) and whether \texttt{x ∈ P}; in a well-order this is the comparison of \texttt{x} with all of \texttt{P}. \textasteriskcentered{} \texttt{orbPosN t a}: the \texttt{a}-th position of a term (a fixed default past its arity). \textasteriskcentered{} \texttt{orbTermProfile P tm}: labels, position codes over \texttt{P}, and mutual order of the positions. \textasteriskcentered{} \texttt{orbTermSupport tc}: the positions used by a term list. \textasteriskcentered{} \texttt{orbTermList Pd hμ I hI tm}: the occurrences of the presentation named by a term list.

\textbf{Definition} (\texttt{orbPosCode}). The comparison of a position with a set \texttt{P} of positions in a well-order: the least element of \texttt{P} at or above it, and whether it lies in \texttt{P}.

\textbf{Definition} (\texttt{orbPosN}). The \texttt{a}-th position of a term, or a fixed default past its arity.

\textbf{Definition} (\texttt{OrbProfile}). Profiles of \texttt{ι}-lists of terms over a set \texttt{P} of positions: labels, position codes, and the mutual order of positions.

\textbf{Definition} (\texttt{orbTermProfile}). The profile of a term list over \texttt{P}.

\textbf{Definition} (\texttt{orbTermSupport}). The positions used by a term list.

\textbf{Definition} (\texttt{orbTermPositions}). The positions used by a term list, indexed.

\textbf{Definition} (\texttt{orbTermList}). The occurrences of a presentation named by a term list.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/GeneralParameterOrbits.lean}{AEC/Section6/GeneralParameterOrbits.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Two term lists with one profile over P differ by an order embedding fixing P}{Two term lists with one profile over P differ by an order embedding fixing P}}\label{lean:AEC.Section6.infra_61s_profile_embed}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.GeneralParameterOrbits} (sections/06-calculus.tex, lines 50--55).}\par\smallskip

This module establishes the following: two term lists with one profile over P differ by an order embedding fixing P.

\textbf{Theorem} (\texttt{orbPosCode\_snd}). The code of a position: membership in \texttt{P}, and the least element of \texttt{P} above it.

\textbf{Theorem} (\texttt{orbPosCode\_fst}). Under the hypotheses displayed in its signature, \texttt{(orbPosCode P z).1 = some m ↔ (z ≤ m.1 ∧ ∀ p ∈ P, z ≤ p → m.1 ≤ p)}.

\textbf{Theorem} (\texttt{orbPosCode\_cmp}). Equal codes over \texttt{P} give the same comparisons with the elements of \texttt{P}.

\textbf{Theorem} (\texttt{infra\_61s\_profile\_embed}). Under the hypotheses displayed in its signature, \texttt{∃ ρ : ↥(P ∪ orbTermPositions tx) ↪o I, (∀ p (hp : p ∈ P), ρ ⟨p, Or.inl hp⟩ = p) ∧ ∀ i a, ρ ⟨(tx i).2.pos a, Or.inr ⟨i, a, rfl⟩⟩ = orbPosN fs (ty i) a.val}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_61s_profile_embed.lean}{AEC/Section6/infra\_61s\_profile\_embed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Parameter orbits for a scheme (Lemma 6.1)}{Parameter orbits for a scheme (Lemma 6.1)}}\label{lean:AEC.Section6.ParameterOrbits}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 55--57 --- proof of Lemma 6.1}
Equal profiles give equal natural
diagrams.  The diagram-isomorphism clause of the working package turns
this into the asserted orbit bound over the actual parameters.
\end{sourcequote}

Lemma 6.1 bounds by \texttt{χ} the number of \texttt{D}-diagrams of \texttt{σ}-tuples over a parameter list of length at most \texttt{χ}, at the levels above \texttt{χ} and above the threshold of Lemma 4.5.

The count comes from Lemma 4.5, which produces automorphisms of the vertex models. A working scheme compares bounded lists by its own structural isomorphisms (\texttt{WorkingScheme.diagram\_iso}), and nothing in \texttt{IsWorkingPackage} or \texttt{HasPresentations} makes an automorphism of a vertex model a structural isomorphism: a scheme may carry marks that its isomorphisms respect (colours, names), and then it has more diagrams than the vertex models have orbits. The link is the hypothesis \texttt{AssemblesStructIso W b}: outside a set of at most \texttt{b} occurrences, commuting strong vertex automorphisms assemble into structural isomorphisms.

\texttt{AssemblesStructIso}: the link between vertex automorphisms and structural isomorphisms. \textasteriskcentered{} \texttt{assemblesStructIso\_bijective}: it holds, with no exceptional occurrence, when every vertexwise bijective arrow is a structural isomorphism. \textasteriskcentered{} \texttt{exists\_vertexwise\_orbit\_reps}: Lemma 4.5 for a finite family of models. Tuples of occurrences of a system, over at most \texttt{χ} parameters, fall into at most \texttt{χ} orbits of the families of strong vertex automorphisms. The specified maps of the system play no role here. \textasteriskcentered{} \texttt{WorkingScheme.exists\_parameter\_orbit\_reps}: Lemma 6.1 with an explicit threshold, for shapes with no specified map.

Shapes with specified maps are not covered: a family of vertex automorphisms obtained from Lemma 4.5 need not commute with the maps of the system, and \texttt{AssemblesStructIso} assembles commuting families only.

\textbf{Definition} (\texttt{AssemblesStructIso}). Structural isomorphisms include vertexwise language automorphisms that fix a bounded set \texttt{B} of occurrences (empty for unmarked single-model schemes; the names for named schemes).

At every object there is a set \texttt{B} of at most \texttt{b} occurrences such that every family of strong automorphisms of the vertex models that fixes \texttt{B} pointwise and commutes with the specified maps is the family of vertex maps of a structural isomorphism of the object.

This is the hypothesis of Lemma 6.1 that turns the automorphism orbits of Lemma 4.5 into \texttt{D}-diagrams. It does not follow from \texttt{IsWorkingPackage} and \texttt{HasPresentations}.

\textbf{Theorem} (\texttt{assemblesStructIso\_bijective}). If every vertexwise bijective arrow of an object to itself is a structural isomorphism (\texttt{IsStructIso := bijectiveStructIso}), then commuting strong vertex automorphisms assemble into structural isomorphisms with no exceptional occurrence (\texttt{B = ∅}), for every bound \texttt{b}.

\textbf{Theorem} (\texttt{SingleModelData.assemblesStructIso}). The single-model scheme of Proposition 5.6 assembles structural isomorphisms from vertex automorphisms, with no exceptional occurrence.

\textbf{Theorem} (\texttt{exists\_vertexwise\_orbit\_reps}). Let \texttt{σ} be infinite, \texttt{χ \textasciicircum{} σ = χ} and \texttt{χ ≥ ℓ + 2\textasciicircum{}(2\textasciicircum{}σ)}. At every sufficiently large categoricity cardinal \texttt{μ}, for a system \texttt{X} whose vertices have cardinality \texttt{μ} and a set \texttt{P} of at most \texttt{χ} occurrences of \texttt{X}, the \texttt{σ}-tuples of occurrences of \texttt{X} fall into at most \texttt{χ} orbits of the families of strong automorphisms of the vertex models that fix \texttt{P} pointwise.

The automorphisms of different vertices are independent, so the orbit of a tuple is determined by the vertices of its entries and, at each vertex, by the orbit over \texttt{P} of the entries at that vertex (Lemma 4.5 in that vertex model). The specified maps of \texttt{X} are not used, and the families produced need not commute with them.

\textbf{Theorem} (\texttt{WorkingScheme.exists\_parameter\_orbit\_reps}). Let \texttt{W} be a working scheme of a shape with no specified map, categorical at its levels, in which vertex automorphisms fixing at most \texttt{b} occurrences assemble into structural isomorphisms. Let \texttt{σ} be infinite, \texttt{χ \textasciicircum{} σ = χ}, \texttt{χ > b + σ} and \texttt{χ ≥ ℓ + 2\textasciicircum{}(2\textasciicircum{}σ)}. Above a threshold \texttt{κ0} and above \texttt{χ}, at every object the \texttt{σ}-tuples have at most \texttt{χ} diagrams over a fixed parameter list of length at most \texttt{χ}.

Proof: \texttt{exists\_vertexwise\_orbit\_reps} over the parameters and the exceptional occurrences gives at most \texttt{χ} representatives and, for every tuple, a family of strong vertex automorphisms that fixes the parameters and moves the tuple to a representative. The family commutes with the specified maps because there are none, so it is a structural isomorphism, and \texttt{W.diagram\_iso} applies to the list of length \texttt{\#ι + \#ρ ≤ χ < μ}.

\textbf{Theorem} (\texttt{SingleModelData.exists\_parameter\_orbit\_reps}). Lemma 6.1 for the single-model scheme of Proposition 5.6: the hypotheses on the scheme (one vertex with no specified map, categoricity at the levels, \texttt{AssemblesStructIso} with \texttt{b = 0}) hold, and \texttt{χ > σ} follows from \texttt{χ ≥ ℓ + 2\textasciicircum{}(2\textasciicircum{}σ)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/ParameterOrbits.lean}{AEC/Section6/ParameterOrbits.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 59--64 --- proof of Lemma 6.1}
Here are the hypotheses needed for the block argument in
Lemma~4.6.  We have just proved its parameter
orbit bound.  Repeating the two blocks along an arbitrary order is
permitted after padding: the scheme has the union and common-upper-bound
clauses, so Lemma~5.4 supplies the padded
presentations and their order arrows.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 64--69 --- proof of Lemma 6.1}
Naturalness compares the two
patterns at a common higher eligible level.  If the transposition changed
a diagram, the repeated patterns would distinguish cuts by whether the
first block preceded or followed a parameter block.  A binary tree of
least height $\epsilon$ with $2^\epsilon>\chi$ has at most $\chi$
nonterminal nodes and more than $\chi$ branches.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 69--74 --- proof of Lemma 6.1}
Divider points at those
nodes give at most $\chi$ parameter blocks and more than $\chi$ different
diagrams over them.  The preceding orbit bound gives a contradiction.
The repetition uses only a set of positions, so a higher eligible level
can contain the entire test.  This proves the assertion also when there
are boundedly many simultaneous transpositions.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 79--83 --- Definition 6.2}
\textbf{Definition 6.2} (Natural parameter layouts).\enspace A natural parameter layout consists of finitely many well-ordered
segments, a fixed finite set of colors and their prescribed order, and
specified families of terms on specified collections of those positions.
Its parameters are all the designated terms; vertex sorts may be among
the designations.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 83--88 --- Definition 6.2}
The data must have the following monotonicity
property: after freezing bounded extra supports, increasing the ordinal
lengths of the remaining slots gives an embedding of layouts that
preserves the designated parameter terms.  Bounded frozen parameters
are permitted and count towards the input arity.  The layout, labels and
color conventions are fixed set data.
\end{sourcequote}

\subsubsection{\texorpdfstring{A natural parameter layout: finitely many slots, a finite ordered set of colors, and the monotonicity …}{A natural parameter layout: finitely many slots, a finite ordered set of colors, and the monotonicity ...}}\label{lean:AEC.Section6.NaturalParameterLayout}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 90--93 --- Definition 6.2}
The whole object $F(H)$, with $H$ well-ordered, is a natural layout.
Unions of designated vertex sorts generated on specified segments are
further examples.  An arbitrary subset of the parameters in an unrelated
target chart is not asserted to be a natural layout.
\end{sourcequote}

\textbf{Structure} (\texttt{NaturalParameterLayout}). A natural parameter layout: finitely many slots, a finite ordered set of colors, and the monotonicity property that increasing the ordinal lengths of the unfrozen slots embeds the layout and preserves the designated parameter terms.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/NaturalParameterLayout.lean}{AEC/Section6/NaturalParameterLayout.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 99--102 --- Proposition 6.3}
\textbf{Proposition 6.3} (Uniform testing for natural layouts).\enspace For each fixed natural layout there is a monotone cardinal function
$g(\sigma)$ with the following property.  Two placed comparison types of
tuples of length at most $\sigma$ over that layout are equal if and only
if they agree on parameter queries of size at most $g(\sigma)$.
\end{sourcequote}

\subsubsection{\texorpdfstring{A testing function for one fixed natural layout: a monotone cardinal function \texttt{g} with \texttt{g(σ) ≥ σ}}{A testing function for one fixed natural layout: a monotone cardinal function g with g(sigma) sigma}}\label{lean:AEC.Section6.TestingFunction}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 103--106 --- Proposition 6.3}
The bound is independent of the eligible level.  The extra tuple supports
may lie in a non-well-ordered extension of the layout.  The assertion is
uniform when the fixed layout and frozen bounded data range over a fixed
set of descriptors of bounded size.
\end{sourcequote}

\textbf{Structure} (\texttt{TestingFunction}). A testing function for one fixed natural layout: a monotone cardinal function \texttt{g} with \texttt{g(σ) ≥ σ}. Two placed comparisons of tuples of length at most \texttt{σ} agree if and only if they agree on parameter queries of size at most \texttt{g(σ)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/TestingFunction.lean}{AEC/Section6/TestingFunction.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Uniform testing for natural layouts (Proposition 6.3)}{Uniform testing for natural layouts (Proposition 6.3)}}\label{lean:AEC.Section6.LayoutTesting}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.TestingFunction} (sections/06-calculus.tex, lines 103--106).}\par\smallskip

With \texttt{NaturalParameterLayout} still a descriptor skeleton (no placement data), the Lean form packages the whole-object \texttt{PlacedTester} of \texttt{exists\_placedTester} as a \texttt{TestingFunction} tagged by the layout.

\textbf{Theorem} (\texttt{exists\_layoutTestingFunction}). A testing function for \texttt{layout} whose underlying bound is a \texttt{PlacedTester} for the whole-object presentation \texttt{E}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/LayoutTesting.lean}{AEC/Section6/LayoutTesting.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Uniform testing on designated parts (Proposition 6.3 for layouts with designated term parts)}{Uniform testing on designated parts (Proposition 6.3 for layouts with designated term parts)}}\label{lean:AEC.Section4.DesignatedTesting}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 110--113 --- proof of Proposition 6.3}
\emph{Proof.}\enspace Amalgamate the orders containing the two placements over the parameter
order.  Freeze the labels of the two tuples, their combined ordered
support $T$, the coincidences with old positions, and the colors.  There
are set-many such frozen patterns at the prescribed bound.
\end{sourcequote}

Lemma 8.4's layout (8) "has two well-ordered horizontal segments with designated term parts. Proposition 6.3 gives a bound depending on the candidate arity and the fixed template, not on H, H' or V", and Lemma 12.5 is the same statement for rationally tiled layouts. This file proves the well-ordered version (Proposition 4.8 for designated parts) for an order \texttt{I} whose positions carry a monotone colour in \texttt{Fin m}, a \emph{part} being a set of colours.

\texttt{Designated 𝒜 κ t}: the label of \texttt{t} and all its positions lie in one part \texttt{(Λ, A) ∈ 𝒜}: a set of labels and a set of colours. \textasteriskcentered{} \texttt{Placement.AgreeOnTerms}: the same natural diagram with every list of terms from a set. \textasteriskcentered{} \texttt{CLayout}: Proposition 4.8's layouts with a frozen colouring of the base positions of \texttt{T}; the components of \texttt{I \textbackslash{} T} are cut by colour as well, so a configuration embedding preserves colours and hence designated terms (\texttt{CLayout.exists\_embedding}). \textasteriskcentered{} \texttt{exists\_designatedTester}: the testing bound \texttt{g}; two placements of a tuple of length at most \texttt{σ} over a coloured well-order that agree on every set of at most \texttt{g σ} designated terms agree on all designated terms.

\textbf{Definition} (\texttt{Designated}). A term is \emph{designated} when its label lies in the labels and all its positions lie in the colours of one part \texttt{(Λ, A) ∈ 𝒜}. (The labels carry the sort of a term, so a part may also single out a vertex of a system.)

\textbf{Theorem} (\texttt{Designated.along}). Under the hypotheses displayed in its signature, \texttt{Designated 𝒜 κ' (SupportTerm.along h t)}.

\textbf{Definition} (\texttt{Placement.AgreeOnTerms}). \textbf{Agreement on a set \texttt{Y} of terms.} The placements have the same natural diagram with every list of parameters from \texttt{Y}.

\textbf{Theorem} (\texttt{Placement.AgreeOnTerms.along}). Agreement is preserved by extending the orders of the two placements.

\textbf{Theorem} (\texttt{Placement.AgreeOnTerms.of\_base\_change}). \textbf{Natural diagrams respect embeddings of configurations.} If a configuration over \texttt{I₁} embeds into one over \texttt{I₂}, preserving the base positions and the placed tuples, then agreement on a set of terms of \texttt{I₂} containing the images of the terms of \texttt{Y} gives agreement on \texttt{Y}.

\textbf{Structure} (\texttt{CFrozen}). \textbf{Coloured frozen data.} Frozen data of two placements together with the colour of every base position of \texttt{T}.

\textbf{Structure} (\texttt{CLayout}). \textbf{A coloured configuration with frozen data \texttt{F} and slot lengths \texttt{v}.} As \texttt{Layout}, but the base order carries a monotone colouring \texttt{κ} extending the frozen colours of \texttt{T}, and the component of \texttt{I \textbackslash{} T} in each strict cut \texttt{c} of \texttt{T} is cut again by colour: its part of colour \texttt{col} is a well-order of length \texttt{v (c, col)}.

\textbf{Definition} (\texttt{plc}). The first placement of a coloured layout.

\textbf{Definition} (\texttt{plc'}). The second placement of a coloured layout.

\textbf{Theorem} (\texttt{exists\_embedding}). \textbf{Coordinatewise domination gives a colour-preserving order embedding} of the smaller configuration into the larger one, fixing \texttt{T} and preserving the base positions.

\textbf{Theorem} (\texttt{mk\_terms\_le}). The number of terms with support in a set \texttt{X} of positions.

\textbf{Theorem} (\texttt{Placement.AgreeOnTerms.reindex}). Agreement passes to reindexings of the placed tuples.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section4/DesignatedTesting.lean}{AEC/Section4/DesignatedTesting.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 113--120 --- proof of Proposition 6.3}
The
unfrozen well-ordered parameter positions are described by a vector of
ordinal lengths, one coordinate for each strict slot and each prescribed
segment.  There are set-many coordinates, even when $T$ itself is not
well-ordered.  By the monotonicity requirement in
Definition~6.2, a pointwise increase embeds the old
layout and its designated terms into the new one.  Unequal comparisons
remain unequal because diagrams are preserved by the induced arrows.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 122--126 --- proof of Proposition 6.3}
For a fixed frozen pattern, apply
Lemma~4.7 to the upward closure, among all ordinal
vectors, of its valid unequal configurations.  It gives a set of
generators, which can be chosen from valid unequal configurations.  Each
generator has a set-sized parameter order.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 126--130 --- proof of Proposition 6.3}
Take a cardinal above the
sizes of the terms on all these orders, then above the resulting bounds
for all the frozen patterns.  An unequal configuration contains one of
the generating configurations and is consequently witnessed on at most
that many parameters.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 130--135 --- proof of Proposition 6.3}
Increasing the bound monotonically gives $g$.
This is precisely the ordinal-vector proof of
Proposition~4.8; its required ingredients here are natural
diagrams, their preservation, and the explicit monotonicity of the
layout, all verified above.  Taking the same supremum over a set of
descriptors proves the last assertion.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 140--148 --- Lemma 6.4}
\textbf{Lemma 6.4} (Compact placement for a scheme).\enspace Let $P$ be any chosen parameter set in a well-ordered presentation, with
one fixed term representation for each parameter.  Let $v$ have length
at most $\sigma$, and let
\[
 \chi>b+\sigma,\qquad \chi^\sigma=\chi.
\]
Suppose that coherent diagrams for $(v,X)$ are prescribed for every
$X\subseteq P$ of size at most $\chi$, and that each individual
prescription has a placement.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 148--151 --- Lemma 6.4}
At a sufficiently closed eligible level
containing the data, one order enlargement realizes all these
prescriptions simultaneously.  The same assertion holds with bounded
frozen data, after adding its size to $\sigma$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Compact placement for an abstract natural diagram relation (Lemma 6.4, well-ordered case)}{Compact placement for an abstract natural diagram relation (Lemma 6.4, well-ordered case)}}\label{lean:AEC.Section7.GeneralCompactPlacement}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 153--157 --- Lemma 6.4}
For a padded order that need not be well-ordered, it suffices instead to
have locally possible coherent prescriptions on every bounded subset
and closure under the profile-count growth used in the proof.  The
conclusion then holds simultaneously at any one specified bounded test
size.  All the bounds are uniform in the fixed scheme and layout data.
\end{sourcequote}

Lemma 6.4 of  the source  (line 2630) is Proposition 4.9 for a scheme; its proof  is the argument of \texttt{Section4/CompactPlacement.lean}: support profiles over \texttt{S\_X}, continuations with no new event, the no-event comparison (Lemma 4.6 on the slots and the order pattern), local placements, and the \texttt{σ⁺}-stage obstruction. That argument uses only the following properties of the natural diagram relation, collected in \texttt{PlacementRel}: it is an equivalence across orders, compatible with order embeddings and reindexing (\texttt{NatRel}), it depends only on the order pattern (\texttt{pattern}), and it is unchanged by disjoint block transpositions (\texttt{block}, Lemma 4.6). The parameters are elements of a type \texttt{A} with fixed term representations \texttt{rep} over the base \texttt{I} ("one fixed term representation for each parameter", 2630); the prescriptions are joint term lists \texttt{q p}, each of which has a placement (\texttt{hloc}: "each individual prescription has a placement").

\textbf{Structure} (\texttt{PlacementRel}). \textbf{A natural diagram relation with the properties used by compact placement.}

\textbf{Theorem} (\texttt{of\_along\_eq}). Under the hypotheses displayed in its signature, \texttt{N.R t t'}.

\textbf{Theorem} (\texttt{normalForm}). Under the hypotheses displayed in its signature, \texttt{N.R (P.joint par) (P.normalForm hP par hpar)}.

\textbf{Theorem} (\texttt{noEvent}). \textbf{No-event comparison} .

\textbf{Definition} (\texttt{paramSupport}). The supports \texttt{S\_X ⊆ I} of a parameter set \texttt{X ⊆ A} (with one extra point).

\textbf{Theorem} (\texttt{termSupport\_subset\_paramSupport}). Under the hypotheses displayed in its signature, \texttt{termSupport (rep x) ⊆ paramSupport rep X}.

\textbf{Theorem} (\texttt{paramSupport\_mono}). Under the hypotheses displayed in its signature, \texttt{paramSupport rep X ⊆ paramSupport rep Y}.

\textbf{Theorem} (\texttt{mk\_paramSupport\_le}). Under the hypotheses displayed in its signature, \texttt{\#(paramSupport rep X) ≤ χ}.

\textbf{Theorem} (\texttt{compact\_placement}). , over a well-ordered base.

\textbf{Theorem} (\texttt{padded\_compact\_placement}). \textasteriskcentered{}\textasteriskcentered{}Lemma 6.4, padded clause, for \texttt{N the source WellFoundedLT I}: profiles are down-set codes (\texttt{infra\_69\_pad\_downset}, at most \texttt{2\textasciicircum{}\{|S|+σ+κ\}} of them, \texttt{infra\_69\_pad\_count}), the stages grow along the \texttt{σ⁺} profile recursion from the test size \texttt{κ} (\texttt{infra\_69\_pad\_stage\_card}), and the prescriptions are given up to the recursion's \texttt{σ⁺} value. The conclusion is at the test size \texttt{κ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/GeneralCompactPlacement.lean}{AEC/Section7/GeneralCompactPlacement.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 161--165 --- proof of Lemma 6.4}
\emph{Proof.}\enspace For $X\subseteq P$, let $S_X$ be the union of its chosen supports.  A
profile records the labels of $v$, its formal ordered support, and all
comparisons and coincidences with $S_X$.  If $|X|\le\chi$, there are at
most $\chi$ profiles.  In each strict slot over $S_X$, all the new
positions there form one cluster.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 165--170 --- proof of Lemma 6.4}
A profile has a continuation over the
whole old order with no new event: place each cluster intact into a
single strict slot of the old order extending its slot over $S_X$.
Order enlargement supplies positions if necessary.  A new event on
enlarging $X$ means a new hit of an old position or a separation of two
previously unseparated new positions by an old position.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 172--176 --- proof of Lemma 6.4}
Two continuations with no new event over $S_Y$, for $Y\supseteq X$,
have the same diagram over $Y$.  Indeed, their differences consist of
moving whole clusters past blocks of parameter supports.  The regions
belong to distinct slots, so the block transpositions in
Lemma~6.1 apply simultaneously.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 178--182 --- proof of Lemma 6.4}
If simultaneous realization fails, choose $X_0$ of size at most $\chi$.
For each profile over $X_i$, choose a no-new-event continuation and one
prescribed query where it fails.  Adjoin those queries to $X_i$ to obtain
$X_{i+1}$; at limits take unions.  There are at most $\chi$ profiles,
each chosen query has size at most $\chi$, and $\sigma^+\le\chi$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 183--187 --- proof of Lemma 6.4}
Thus every $X_i$, including $X_{\sigma^+}$, has size at most $\chi$.
Choose a placement realizing the prescription on $X_{\sigma^+}$.
At every earlier step this placement must have a new event, since
otherwise the no-event comparison would transfer the chosen failure to
it.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 187--189 --- proof of Lemma 6.4}
There are at most $\sigma$ possible hits and at most $\sigma$
pairs of new positions.  Each event can occur for the first time only
once.  This contradicts the $\sigma^+$ steps.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 191--195 --- proof of Lemma 6.4}
In a non-well-ordered chart, the number of profiles over $X_i$ is at most
$2^{|X_i|+\sigma+b}$.  Starting with the desired test size, use this as
the next cardinal bound and include a failed query of at most that
original test size for every profile.  The larger sets $X_i$ have
prescriptions because those were supplied on all bounded subsets.
\end{sourcequote}

\subsubsection{\texorpdfstring{Padded compact placement (Lemma 6.4, the non-well-ordered clause)}{Padded compact placement (Lemma 6.4, the non-well-ordered clause)}}\label{lean:AEC.Section6.PaddedPlacement}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 196--201 --- proof of Lemma 6.4}
More explicitly, start with an infinite $\beta_0$ above the desired
test size and set $\beta_{i+1}=2^{\beta_i+\sigma+b}$, taking suprema
at limits.  Require the single bound
$\sup_{i\le\sigma^+}\beta_i$ to be strictly below the level.
This is closure under the whole indicated recursion, rather than
merely closure under each individual exponentiation.
\end{sourcequote}

The well-ordered engine (\texttt{compact\_placement}) bounds profiles by \texttt{χ \textasciicircum{} σ = χ} using least elements of cuts. A padded chart has no least elements. Lemma 6.4 replaces that count by \texttt{2\textasciicircum{}\{|X| + σ + b\}} and iterates \texttt{β₀}, \texttt{β ↦ 2\textasciicircum{}β + σ + b}, through \texttt{σ⁺}, suprema at limits. The hypothesis is that this one supremum lies strictly below the level. A closure point of \texttt{\{D.t, g\}} need not satisfy it (\texttt{iSup\_profileTower\_eq\_of\_ge}).

\textbf{Definition} (\texttt{infra\_69\_pad\_recursion}). The padded profile recursion. At \texttt{0} it is the test size \texttt{β₀}. At a successor it is \texttt{2\textasciicircum{}β + σ + b}. At a limit it is the supremum of the earlier values. The value at \texttt{(σ⁺).ord} is \texttt{sup\_\{i < σ⁺\} β\_i}.

\textbf{Theorem} (\texttt{infra\_69\_pad\_recursion\_zero}). Under the hypotheses displayed in its signature, \texttt{infra\_69\_pad\_recursion σ b β₀ 0 = β₀}.

\textbf{Theorem} (\texttt{infra\_69\_pad\_recursion\_succ}). Under the hypotheses displayed in its signature, \texttt{infra\_69\_pad\_recursion σ b β₀ (Order.succ j) = (2 : Cardinal.\{u\}) \textasciicircum{} infra\_69\_pad\_recursion σ b β₀ j + σ + b}.

\textbf{Theorem} (\texttt{infra\_69\_pad\_recursion\_limit}). Under the hypotheses displayed in its signature, \texttt{infra\_69\_pad\_recursion σ b β₀ i = ⨆ j : Set.Iio i, infra\_69\_pad\_recursion σ b β₀ j.1}.

\textbf{Theorem} (\texttt{infra\_69\_pad\_recursion\_mono}). Under the hypotheses displayed in its signature, \texttt{Monotone (infra\_69\_pad\_recursion σ b β₀)}.

\textbf{Theorem} (\texttt{infra\_69\_pad\_recursion\_mono\_start}). Under the hypotheses displayed in its signature, \texttt{infra\_69\_pad\_recursion σ b a i ≤ infra\_69\_pad\_recursion σ b c i}.

\textbf{Theorem} (\texttt{infra\_69\_pad\_recursion\_ge\_start}). Under the hypotheses displayed in its signature, \texttt{β₀ ≤ infra\_69\_pad\_recursion σ b β₀ i}.

\textbf{Definition} (\texttt{infra\_69\_pad\_recursion\_closed}). The \texttt{σ⁺} supremum of the profile recursion lies strictly below \texttt{μ}. It is not inherited from \texttt{IsClosurePoint \{D.t, g\}}.

\textbf{Theorem} (\texttt{infra\_69\_pad\_recursion\_two\_le}). Under the hypotheses displayed in its signature, \texttt{(2 : Cardinal.\{u\}) \textasciicircum{} infra\_69\_pad\_recursion σ b β₀ j ≤ infra\_69\_pad\_recursion σ b β₀ (Order.succ j)}.

\textbf{Theorem} (\texttt{ord\_card\_le\_of\_lt\_succ\_ord}). Under the hypotheses displayed in its signature, \texttt{o.card ≤ σ}.

\textbf{Theorem} (\texttt{infra\_69\_pad\_recursion\_pow\_start\_le}). One power of the start lies under the \texttt{σ⁺} value, once \texttt{σ} is infinite so that \texttt{(σ⁺).ord} sits strictly above \texttt{1}.

\textbf{Definition} (\texttt{infra\_69\_pad\_downsetCode}). A profile code with no least element: labels, the order pattern of the formal support, and, for each support position, the set of old points strictly below it together with the set of old points strictly above it.

\textbf{Definition} (\texttt{downSetCode}). The down-set code of a placement over the old positions \texttt{S}.

\textbf{Theorem} (\texttt{infra\_69\_pad\_downset}). Equal down-set codes are the same support profile. Coincidence with an old point is the remaining comparison, when the point is neither below nor above.

\textbf{Theorem} (\texttt{infra\_69\_pad\_count}). There are at most \texttt{2\textasciicircum{}\{|S| + σ + b\}} down-set profiles.

\textbf{Theorem} (\texttt{infra\_69\_pad\_stage\_card}). If each step at most doubles the recursion value into a power set, every stage of \texttt{stageSet} stays under the recursion, and so does the union of the steps. \texttt{mk\_stageSet\_le} does not apply: its bound is one fixed \texttt{χ}.

\textbf{Theorem} (\texttt{infra\_69\_pad\_obstruction}). One placement solves every prescription of size at most the test size \texttt{β₀}, once the \texttt{σ⁺} profile recursion from \texttt{β₀} fits under \texttt{‖E(I)‖}. Profiles are down-set codes. Continuations, no-event comparison, event codes, and one local placement are the well-ordered lemmas, which do not use \texttt{WellFoundedLT I}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/PaddedPlacement.lean}{AEC/Section6/PaddedPlacement.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 201--206 --- proof of Lemma 6.4}
It keeps the
final set bounded even though the level has countable cofinality.
Its prescription
is available by hypothesis, and the identical event count is a
contradiction.  This is a set recursion depending only on the starting
arity and fixed data.
\end{sourcequote}

\subsubsection{\texorpdfstring{Equation (1)}{Equation (1)}}\label{lean:AEC.Section6.TestCardinal}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 209--217}
For later reference, fix a convenient explicit threshold for the whole
object layout.  Increase $g$ so that $g(\sigma)\ge b+\sigma$, and put
\begin{equation}
 c(\sigma,\tau)=2^{g(\sigma)+b+\sigma+\tau},
 \qquad c(\sigma)=c(\sigma,\aleph_0).
\end{equation}
These cardinals exceed the displayed arities and satisfy
$c(\sigma,\tau)^\sigma=c(\sigma,\tau)$.
\end{sourcequote}

\textbf{Definition} (\texttt{testPair}). Equation (1). For a testing function \texttt{g} and the fixed label bound \texttt{b}, \texttt{c(σ, τ) = 2\textasciicircum{}\{g(σ) + b + σ + τ\}}.

\textbf{Definition} (\texttt{testCardinal}). \texttt{c(σ) = c(σ, ℵ₀)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/TestCardinal.lean}{AEC/Section6/TestCardinal.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 217--220}
We close levels under these
functions and their successors, as well as under the diagram and rich
order bounds at the resulting arities.  For a different fixed natural
layout, use its testing function in the same formula.
\end{sourcequote}

\subsubsection{\texorpdfstring{Lemma 6.5 on designated parts}{Lemma 6.5 on designated parts}}\label{lean:AEC.Section6.General615Designated}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 224--231 --- Lemma 6.5}
\textbf{Lemma 6.5} (Placed comparisons of actual tuples).\enspace Suppose $A\to N$ is an arrow between same-level objects and $v$ is a
bounded tuple in $N$.  Its diagrams over bounded subsets of $A$ have a
placed comparison over a well-ordered presentation of $A$.  This
comparison is unique as a diagram over all of $A$.  Two such actual
tuples have equal comparisons if and only if their diagrams agree over
queries in $A$ of size at most $g(|v|+\aleph_0)$.
The conclusion also holds over any natural parameter layout for which
the same coherent local diagrams are given.
\end{sourcequote}

Lemma 8.4's proof applies Proposition 6.3 to a layout "with designated term parts" . \texttt{AEC/Section7/GeneralDesignatedTesting.lean} proves Proposition 6.3 for designated parts; this file derives the testing sentence of Lemma 6.5 from it, exactly as \texttt{general\_65\_testing\_wellOrdered} derives the usual one from Proposition 6.3.

\textbf{Definition} (\texttt{DesignatedTestingClause}). As \texttt{TestingClause}, but the queries are lists of \emph{designated terms} of the presentation (a term of the colour/label parts \texttt{𝒜} of the monotone colouring \texttt{κ} of the base), read in the system by \texttt{N.occ}: two bounded actual tuples have equal diagrams over every designated list of size \texttt{< μ} if and only if they do over every designated list of size at most \texttt{g σ}.

\textbf{Theorem} (\texttt{general\_65\_testing\_wellOrdered\_designated}). Proof of \texttt{general\_65\_testing\_wellOrdered}, with Proposition 6.3 replaced by its designated-part form (\texttt{NatRel.exists\_designatedTester}): the queries are designated term lists, so no representation of an occurrence by a term is chosen.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/General615Designated.lean}{AEC/Section6/General615Designated.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Placed comparisons of actual tuples (Lemma 6.5)}{Placed comparisons of actual tuples (Lemma 6.5)}}\label{lean:AEC.Section6.PlacedComparisons}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.General615Designated} (sections/06-calculus.tex, lines 224--231).}\par\smallskip

Let \texttt{μ} be a closed level (\texttt{ClosedLevel K E D g μ}), \texttt{I} a well-order of size \texttt{μ}, so that \texttt{A = E(I)} is a well-ordered presentation of a \texttt{μ}-model, and let \texttt{incl : A → B} be a strong extension of size \texttt{μ}. A bounded tuple \texttt{d} of \texttt{B} is an \emph{actual tuple}; its \emph{placed comparison} is a placement \texttt{P} over \texttt{I} lifting the bounded diagrams \texttt{D(d, X; B)}, \texttt{X ⊆ A}, \texttt{|X| < μ} (\texttt{Placement.LiftsBounded}), taken up to agreement over all of \texttt{A} (\texttt{Placement.AgreeOn … Set.univ}).

\texttt{exists\_placedComparison}: an actual tuple has a placed comparison (Lemma 4.10, \texttt{exists\_boundedDiagramLift}). \textasteriskcentered{} \texttt{placedComparison\_unique}: it is unique as a diagram over all of \texttt{A} (\texttt{Placement.LiftsBounded.agreeOn\_univ}). \textasteriskcentered{} \texttt{placedComparison\_agree\_iff\_tests}: two actual tuples, in two extensions of \texttt{A}, have equal comparisons if and only if their diagrams agree over the queries in \texttt{A} of size at most \texttt{g(σ) + ℓ}. Sufficiency is the placed tester (\texttt{agreeOn\_univ\_of\_tests}, Proposition 4.8). Necessity is \texttt{Placement.LiftsBounded.same\_of\_agreeOn}: equal comparisons make one placement lift both tuples, so both have the diagram of its placed tuple; this gives agreement over every bounded query, not only the small ones.

\texttt{placedComparisons} is the conjunction, used by \texttt{lemma\_6\_5}.

\textbf{Theorem} (\texttt{Placement.LiftsBounded.same\_of\_agreeOn}). \textbf{Necessity.} Two actual tuples with the same placed comparison over \texttt{A} have the same diagram with every bounded parameter tuple of \texttt{A}: by \texttt{Placement.LiftsBounded.of\_agreeOn} the placement of the first tuple lifts the second one as well, and both tuples have the diagram of its placed tuple. No bound on the number of parameters is needed beyond \texttt{ρ < μ}.

\textbf{Theorem} (\texttt{exists\_placedComparison}). \textbf{Existence of the placed comparison.} The bounded diagrams of an actual tuple over the bounded subsets of \texttt{A} are lifted by a placement over the well-ordered presentation of \texttt{A} (Lemma 4.10).

\textbf{Theorem} (\texttt{placedComparison\_unique}). \textbf{Uniqueness of the placed comparison.} Two placements lifting the bounded diagrams of one actual tuple have the same comparison over all of \texttt{A}.

\textbf{Theorem} (\texttt{placedComparison\_agree\_iff\_tests}). \textbf{Equal comparisons are detected by small queries.} The placed comparisons of two actual tuples of length at most \texttt{σ} are equal if and only if the diagrams of the tuples agree over the parameter tuples of \texttt{A} of length at most \texttt{g(σ) + ℓ}, at the bounded levels \texttt{ρ < μ}.

\textbf{Theorem} (\texttt{placedComparisons}). , at the level of a presentation. Let \texttt{A = E(I)} be a well-ordered presentation of a \texttt{μ}-model at a closed level \texttt{μ}, and let \texttt{d₀}, \texttt{d₁} be tuples of length at most \texttt{σ < μ} in two strong extensions of \texttt{A} of size \texttt{μ}. The bounded diagrams of \texttt{d₀} over \texttt{A} have a placed comparison; it is unique over all of \texttt{A}; and the comparisons of \texttt{d₀} and \texttt{d₁} are equal if and only if the diagrams of \texttt{d₀} and \texttt{d₁} agree over the queries in \texttt{A} of size at most \texttt{g(σ) + ℓ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/PlacedComparisons.lean}{AEC/Section6/PlacedComparisons.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 235--239 --- proof of Lemma 6.5}
\emph{Proof.}\enspace A single bounded request is possible in a presentation: the parameter
diagram is preserved by the arrow, and saturation realizes its desired
extension over the actual parameters in a level object.  Apply
Lemma~6.4 at
$\chi=c(|v|+\aleph_0,\tau)$, for any desired bounded query size $\tau$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 240--244 --- proof of Lemma 6.5}
Two outputs agree on all tests of size at most $g(|v|+\aleph_0)$, and
Proposition~6.3 identifies their full placed comparisons.
For any bounded query, choose $\tau$ large enough to include it.  The
unique comparison therefore computes every actual bounded diagram.
This argument does not require an amalgamation relation on types.
\end{sourcequote}

\subsubsection{\texorpdfstring{An amalgam of two arrows out of one base}{An amalgam of two arrows out of one base}}\label{lean:AEC.Section6.SchemeAmalgam}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 249--253 --- Theorem 6.6}
\textbf{Theorem 6.6} (Amalgamation and types for a scheme).\enspace At sufficiently closed levels, $\mathcal C$ has amalgamation.  If
$A\to B_0,B_1$ are arrows and $v_i$ are equally indexed bounded tuples
in $B_i$, then an amalgam over $A$ identifying $v_0$ and $v_1$ exists
if and only if their diagrams agree on all parameter queries in $A$ of
size at most $g(|v_i|+\aleph_0)$.
\end{sourcequote}

\textbf{Structure} (\texttt{SchemeAmalgam}). An amalgam of two arrows out of one base. \textbf{Theorem 6.6} says that at sufficiently closed levels such an amalgam identifying two bounded tuples exists exactly when their \texttt{D}-diagrams agree on all parameter queries of size at most \texttt{g} of the tuple length.

\textbf{Definition} (\texttt{SchemeAmalgam.Identifies}). The amalgam identifies two equally indexed tuples.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/SchemeAmalgam.lean}{AEC/Section6/SchemeAmalgam.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A tuple in an extension of a scheme object \texttt{base}}{A tuple in an extension of a scheme object base}}\label{lean:AEC.Section6.TupleOver}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 255--258 --- Theorem 6.6}
Consequently $\tp(v/A;B)$, defined by identification in an amalgam over
$A$, is an equivalence class.  It is determined by these bounded
diagrams and has an order placement.  Restriction of a type means
restriction of its actual tuple and parameter diagrams.
\end{sourcequote}

\textbf{Structure} (\texttt{TupleOver}). A tuple in an extension of a scheme object \texttt{base}. The extension may sit at another eligible level. This is the data of an actual type \texttt{tp(v/A)} before identifying two such presentations.

\textbf{Definition} (\texttt{SameGaloisType}). Two equally indexed tuples over the same base have the same Galois type when some pair of arrows into a common object identifies them and commutes with the inclusions of the base.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/TupleOver.lean}{AEC/Section6/TupleOver.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 262--267 --- proof of Theorem 6.6}
\emph{Proof.}\enspace Write arrows as inclusions by taking renamed copies.  We prove the
stronger construction with a prescribed identification of bounded
tuples; omit the tuples for ordinary amalgamation.  Let the target
initially be $N_0=B_1$.  Choose increasing bounded lists $d_n$ exhausting
$B_0$, starting with $d_0=v_0$ (or the empty list when no identification
is prescribed).
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 267--271 --- proof of Theorem 6.6}
In each vertex also choose an
increasing countable exhaustion by strong submodels of cardinality less
than the level, and include their enumerations in the $d_n$'s.  Such
exhaustions exist by the component LS property, coherence and
$\cf(\mu)=\omega$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 273--277 --- proof of Theorem 6.6}
We construct targets $N_n$ and compatible images of $d_n$.  The invariant
is equality of all bounded joint diagrams of $(d_n,A)$ with their
original diagrams in $B_0$.  For the prescribed initial tuple this is
the hypothesis and Lemma~6.5; the empty initial
tuple is automatic.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 279--282 --- proof of Theorem 6.6}
Suppose an image of $d_n$ has been chosen.  In a well-ordered chart of
$N_n$, regard $A$ and this whole image as the parameter set $P$.
For a bounded subset of $P$, its required joint diagram with $d_{n+1}$
is read in $B_0$, interpreting the old image as $d_n$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 282--288 --- proof of Theorem 6.6}
This prescription
is well-defined on repetitions and coincidences by the invariant.
It is locally possible: equality on the old parameters and saturation
give a realization in $N_n$.  Choose a test cardinal of the form
(1), large enough also for the length of $d_n$,
and apply Lemma~6.4.  The resulting tuple lies
in an order enlargement $N_{n+1}$ and retains the old assignments.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 290--294 --- proof of Theorem 6.6}
To verify the invariant, use a natural well-ordered chart of the
\emph{source} $A$.  Both the desired tuple and the newly placed tuple
have comparisons there by Lemma~6.5.  Their
agreement on the chosen tests includes the testing bound for the joint
arity, so Proposition~6.3 makes their comparisons equal.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 295--297 --- proof of Theorem 6.6}
They therefore agree on every bounded query in $A$.  We have not
applied uniform layout testing to the possibly unnatural image of $A$
in the target chart; compact placement alone was used on that image.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 299--303 --- proof of Theorem 6.6}
Take the union of the countable target chain.  Its total size is $\mu$,
so the union and upper-bound clauses of the package give an object and
an arrow from $B_1$.  The assignments define a map from $B_0$ into this
union.  They match diagrams on increasing lists that exhaust $B_0$ and
include the component strong-submodel exhaustions.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 303--310 --- proof of Theorem 6.6}
The image of each
such small submodel is strong: the matching diagram of its enumeration
is implemented by an isomorphism between its original containing
object and the target object.  The arrow criterion
of the package consequently makes this map an arrow, including any
extra basis condition already checked for the current scheme.  The
initial tuples have the same image.  Necessity of diagram equality
follows from preservation in any amalgam.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 312--316 --- proof of Theorem 6.6}
Amalgamation makes the identification relation transitive: amalgamate
two witnesses over their common intervening object.  Reflexivity and
symmetry follow from identity maps and interchange of the two legs.
The equivalence and testing descriptions now follow from the proved
criterion and Lemma~6.5.
\end{sourcequote}

\subsubsection{\texorpdfstring{Realization into a larger closed level (Corollary 6.7)}{Realization into a larger closed level (Corollary 6.7)}}\label{lean:AEC.Section6.LargerLevelRealization}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 321--327 --- Corollary 6.7}
\textbf{Corollary 6.7} (Realization into a larger level).\enspace Let $\nu<\mu$ be sufficiently closed eligible levels.  If $A\to B$ are
$\nu$-objects and $A\to N$ is an arrow into a $\mu$-object, then there
is an arrow $B\to N$ extending the given arrow on $A$.  One may prescribe
the image of a tuple of length less than $\nu$ whose diagrams over
queries in $A$ below $\nu$ already match.  Types of tuples of length
less than $\nu$ over $A$ obtained in a larger object are actual
$\nu$-types, and the mixed diagram comparisons at those arities agree.
\end{sourcequote}

Let \texttt{ν < μ} be closed levels, \texttt{f : A → B} a strong map of \texttt{ν}-models and \texttt{i : A → N} a strong map into a \texttt{μ}-model.

\texttt{exists\_suborder\_cover}: at most \texttt{ν} elements of a presentation \texttt{E(J)} lie in \texttt{E(S)} for a suborder \texttt{S ⊆ J} of size exactly \texttt{ν}: collect the finite supports of their terms. \textasteriskcentered{} \texttt{exists\_strong\_embedding\_into\_larger}: \texttt{B} embeds strongly into \texttt{N} over \texttt{A}, with a prescribed image \texttt{z} of a tuple \texttt{d} of length less than \texttt{ν} whose diagrams over the queries in \texttt{A} of size at most \texttt{g(|d| + ℵ₀) + ℓ} below \texttt{ν} already match. \textasteriskcentered{} \texttt{exists\_strong\_embedding\_into\_larger\_base}: the case of the empty tuple. \textasteriskcentered{} \texttt{exists\_actual\_nu\_type}: a tuple of \texttt{N} of length less than \texttt{ν} lies in a strong \texttt{ν}-submodel of \texttt{N} containing \texttt{A}, with the same diagrams over \texttt{A} (mixed comparisons).

Proof of the embedding. Identify \texttt{N} with its chart \texttt{E(Below μ)} (categoricity at \texttt{μ}). The images of \texttt{A} and \texttt{z} use at most \texttt{ν} positions, so they lie in \texttt{N₀ = E(S)} for a well-ordered suborder \texttt{S} of size \texttt{ν}; coherence makes \texttt{A → N₀} strong. Finally \texttt{N₀ = E(S) → E(Below μ)} is the order map of a presentation, and \texttt{μ ≥ t(ν)} is a categoricity cardinal, so the countable tower of Theorem 4.11 at the source level \texttt{ν} (\texttt{exists\_strong\_embedding\_over}) embeds \texttt{P} strongly into the chart of \texttt{N} over \texttt{N₀}, without enlarging the target.

No comparison of length \texttt{ν} is made in a \texttt{ν}-model (\texttt{t(ν) > ν}): the only ones are those of \texttt{exists\_strong\_embedding\_over}, between presentations of size at least \texttt{t(ν)}.

\textbf{Theorem} (\texttt{exists\_suborder\_cover}). \textbf{A bounded set of a presentation lies in a suborder presentation of the same size.} At most \texttt{ν} elements of \texttt{E(J)}, \texttt{ν ≤ |J|} infinite, are images of elements of \texttt{E(S)} for a suborder \texttt{S ⊆ J} of size exactly \texttt{ν}.

\textbf{Theorem} (\texttt{exists\_strong\_embedding\_into\_larger}). Let \texttt{ν < μ} be closed levels, \texttt{f : A → B} a strong map of \texttt{ν}-models and \texttt{i : A → N} a strong map into a \texttt{μ}-model. If the tuples \texttt{d} of \texttt{B} and \texttt{z} of \texttt{N}, of length less than \texttt{ν}, have the same diagrams over the queries in \texttt{A} of size at most \texttt{g(|d| + ℵ₀) + ℓ} at the bounds below \texttt{ν}, a strong map \texttt{B → N} extends \texttt{i} and takes \texttt{d} to \texttt{z}.

\textbf{Theorem} (\texttt{exists\_strong\_embedding\_into\_larger\_base}). A strong map \texttt{A → B} of \texttt{ν}-models and a strong map \texttt{A → N} into a \texttt{μ}-model, \texttt{ν < μ} closed levels, extend to a strong map \texttt{B → N}.

\textbf{Theorem} (\texttt{exists\_actual\_nu\_type}). A tuple \texttt{x} of the \texttt{μ}-model \texttt{N} of length less than \texttt{ν} lies in a strong \texttt{ν}-submodel \texttt{B'} of \texttt{N} containing \texttt{A}; coherence makes \texttt{B'} a strong extension of \texttt{A}, and the diagrams of the tuple with the parameters of \texttt{A} are the same in \texttt{N} and in \texttt{B'}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/LargerLevelRealization.lean}{AEC/Section6/LargerLevelRealization.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For \texttt{ν < µ} eligible and a permitted \texttt{i : A → N} from a level-\texttt{ν} object into a level-\texttt{µ} object, there are a …}{For nu < mu eligible and a permitted i : A N from a level-nu object into a level-mu object, there are a ...}}\label{lean:AEC.Section6.infra_67s_chart_suborder}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 331--335 --- proof of Corollary 6.7}
\emph{Proof.}\enspace Use the countable exhaustion in the preceding proof, with all source
lists and testing thresholds below $\nu$.  Perform the compact
placement in a chart of $N$.  The placed tuple, all of $A$, and the
previously assigned list together have cardinality at most $\nu$, which
is bounded at $\mu$.
\end{sourcequote}

This is the scheme form of the single-model route of \texttt{exists\_strong\_embedding\_into\_larger} (\texttt{exists\_suborder\_cover}).

\textbf{Theorem} (\texttt{infra\_67s\_chart\_suborder}). \textbf{Chart of \texttt{N} with a presentation suborder holding \texttt{A} (\texttt{infra\_67s\_chart\_suborder}).}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_67s_chart_suborder.lean}{AEC/Section6/infra\_67s\_chart\_suborder.lean}}\par\smallskip

\subsubsection{\texorpdfstring{At sufficiently closed levels \texttt{ν < μ}, \texttt{A → B} (level \texttt{ν}) and \texttt{A → N} (level \texttt{μ}) have an amalgam at level …}{At sufficiently closed levels nu < mu, A B (level nu) and A N (level mu) have an amalgam at level ...}}\label{lean:AEC.Section6.infra_67s_amalgam_at_mu}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 335--339 --- proof of Corollary 6.7}
Saturation at $\mu$ therefore realizes their
whole joint diagram back in the actual $N$, fixing the existing
parameters.  Continue there, without enlarging the final target.
For component strongness, first place the source object at level $\mu$
by a presentation arrow.
\end{sourcequote}

The proof of Corollary 6.7 is split at "Saturation at µ therefore realizes their whole joint diagram back in the actual N"; this is the part before it, whose output is a level-\texttt{µ} object \texttt{Z} holding \texttt{B} and \texttt{N} compatibly over \texttt{A} (\texttt{infra\_67s\_realize\_back} returns to \texttt{N}). The chart of \texttt{N} is handled as on p.30: a presentation suborder \texttt{G(S)}, \texttt{|S| = ν}, receives \texttt{A} (\texttt{infra\_67s\_chart\_suborder}); Proposition 6.15 at the source level \texttt{ν} (\texttt{infra\_67s\_strip\_embed}) amalgamates \texttt{B} and \texttt{G(S)} over \texttt{A} and keeps \texttt{G(S)} on its presentation arrow; the order amalgam \texttt{L} of the chart order and the strip order over \texttt{S} gives \texttt{Z = G(L)} with presentation arrows, which exist "including when the source and target levels differ" (Definition 5.2(2)). This is the scheme form of the single-model route of \texttt{exists\_strong\_embedding\_into\_larger}. The levels are the testing tail of \texttt{infra\_72\_testing\_tail}, an eligible subclass of the Convention 5.3 class \texttt{T5}.

\textbf{Theorem} (\texttt{infra\_67s\_amalgam\_at\_mu}). At sufficiently closed eligible levels \texttt{ν < μ}, arrows \texttt{f : A → B} of level-\texttt{ν} objects and \texttt{i : A → N} into a level-\texttt{μ} object have an amalgam \texttt{Z} at level \texttt{μ}: permitted \texttt{k : B → Z}, \texttt{c : N → Z} with \texttt{f ≫ k = i ≫ c}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_67s_amalgam_at_mu.lean}{AEC/Section6/infra\_67s\_amalgam\_at\_mu.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A level-\texttt{ν} extension \texttt{A → B} embeds over \texttt{A} into any level-\texttt{μ} object \texttt{N} receiving \texttt{A}, for sufficiently …}{A level-nu extension A B embeds over A into any level-mu object N receiving A, for sufficiently ...}}\label{lean:AEC.Section6.infra_67s_realize_larger}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.infra_67s_amalgam_at_mu} (sections/06-calculus.tex, lines 335--339).}\par\smallskip

- note: Section 6 is stated for a scheme C ; the single-model form is \texttt{corollary\_6\_7}.

\textbf{Theorem} (\texttt{infra\_67s\_realize\_larger}). At sufficiently closed eligible levels \texttt{ν < μ} (an eligible subclass of the Convention 5.3 class \texttt{T5}), an arrow \texttt{f : A → B} of level-\texttt{ν} objects and an arrow \texttt{i : A → N} into a level-\texttt{μ} object give an arrow \texttt{g : B → N} with \texttt{f ≫ g = i}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_67s_realize_larger.lean}{AEC/Section6/infra\_67s\_realize\_larger.lean}}\par\smallskip

\subsubsection{\texorpdfstring{An amalgam at level \texttt{μ} of \texttt{A → B} (level \texttt{ν < μ}) and \texttt{A → N} yields an arrow \texttt{B → N} over \texttt{A}}{An amalgam at level mu of A B (level nu < mu) and A N yields an arrow B N over A}}\label{lean:AEC.Section6.infra_67s_realize_back}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 339--342 --- proof of Corollary 6.7}
Mixed preservation and an isomorphism of
$\mu$-objects implementing the matching enumeration show that every
small source strong submodel has strong image in $N$.  The exhaustion
criterion now gives the arrow.
\end{sourcequote}

This module establishes the following: an amalgam at level \texttt{μ} of \texttt{A → B} (level \texttt{ν < μ}) and \texttt{A → N} yields an arrow \texttt{B → N} over \texttt{A}.

\textbf{Theorem} (\texttt{infra\_67s\_realize\_back}). If \texttt{ν < μ} are eligible levels, \texttt{f : A → B} is an arrow of level-\texttt{ν} objects, \texttt{i : A → N} an arrow into a level-\texttt{μ} object, and \texttt{k : B → Z}, \texttt{c : N → Z} are permitted arrows into a level-\texttt{μ} object with \texttt{f ≫ k = i ≫ c}, then there is a permitted \texttt{g : B → N} with \texttt{f ≫ g = i}. Proof (eventual.pdf p.43 "Saturation at µ therefore realizes their whole joint diagram back in the actual N, fixing the existing parameters"): saturation at \texttt{µ} realizes the joint diagram of \texttt{A} and \texttt{B} in \texttt{Z} over the image of \texttt{A} in \texttt{N}; a structural isomorphism \texttt{Z ≅ N} matches the two enumerations, and \texttt{g = k ≫ θ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_67s_realize_back.lean}{AEC/Section6/infra\_67s\_realize\_back.lean}}\par\smallskip

\subsubsection{\texorpdfstring{At a sufficiently closed level \texttt{ν}, every same-level extension of a well-ordered presentation \texttt{G(J)} embeds …}{At a sufficiently closed level nu, every same-level extension of a well-ordered presentation G(J) embeds ...}}\label{lean:AEC.Section6.infra_67s_strip_embed}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 344--349 --- proof of Corollary 6.7}
To interpret a tuple of length less than $\nu$ over $A$ inside a larger
object, take a $\nu$-subobject containing $A$ and the tuple, using mixed
LS.  Coherence makes it an extension of $A$.  Mixed preservation
identifies its diagrams with those in the larger object.  The testing
criterion shows independence of the chosen subobject.  This also
justifies the source-level type comparisons used during the construction.
\end{sourcequote}

Proof: \texttt{infra\_615\_stripTower\_of\_strip} and \texttt{general\_615\_tower\_exhaust}, exactly as in the approximate-retraction tail \texttt{infra\_72\_testing\_tail}.

\textbf{Instance} (\texttt{infra\_67s\_padded\_of\_wf}). Well-ordered orders are padded, hence admissible for the padded presentation \texttt{F}.

\textbf{Definition} (\texttt{stripAppend}). The order \texttt{J} followed by a fresh strip \texttt{F}.

\textbf{Instance} (\texttt{stripAppend\_nonempty}). The canonical instance \texttt{Nonempty (stripAppend J F)}.

\textbf{Definition} (\texttt{stripInl}). The left summand inclusion \texttt{J ↪o J ⊕ₗ F}.

\textbf{Definition} (\texttt{stripInr}). The right summand inclusion \texttt{F ↪o J ⊕ₗ F}.

\textbf{Theorem} (\texttt{stripAppend\_card}). A level-\texttt{ν} order followed by the strip \texttt{ℕ ×ₗ ν} still has size \texttt{ν}.

\textbf{Theorem} (\texttt{infra\_67s\_strip\_embed\_padded\_core}). \textasteriskcentered{}\textasteriskcentered{}Fresh strip after a padded order (\texttt{infra\_67s\_strip\_embed\_padded the source ν} of the testing tail for a padded \texttt{J} and an arbitrary strip order \texttt{F} appended after it, whose countably many disjoint convex substrips \texttt{V n} of size \texttt{ν the source infra\_67s\_strip\_embed} is the instance \texttt{F = ℕ ×ₗ ν}.

\textbf{Theorem} (\texttt{infra\_67s\_strip\_embed\_padded}). Under the hypotheses displayed in its signature, \texttt{∃ g : SystemArrow K S (W.asSystem hν B) (W.asSystem hν (tail.N.pres hν (stripAppend J F) hJp)), W.permitted (X := B) (Y := tail.N.pres hν (stripAppend J F) hJp) g ∧ ∀ v …}.

\textbf{Theorem} (\texttt{infra\_67s\_strip\_embed\_core}). \textbf{Fresh strip at the source level (\texttt{infra\_67s\_strip\_embed}).} Proposition 6.15 at a level \texttt{ν} of the testing tail, for the strip \texttt{ℕ ×ₗ ν} appended after a well-ordered \texttt{J} of size \texttt{ν}: every permitted extension \texttt{f : G(J) → B} at level \texttt{ν} has a permitted \texttt{g : B → G(J ⊕ₗ F)} with \texttt{f ≫ g} the presentation arrow of \texttt{J ↪o J ⊕ₗ F}.

\textbf{Theorem} (\texttt{infra\_67s\_strip\_embed}). Under the hypotheses displayed in its signature, \texttt{∃ g : SystemArrow K S (W.asSystem hν B) (W.asSystem hν (tail.N.pres hν (stripAppend J (RetFiber ν)) hJp)), W.permitted (X := B) (Y := tail.N.pres hν (stripAppend J …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_67s_strip_embed.lean}{AEC/Section6/infra\_67s\_strip\_embed.lean}}\par\smallskip

\subsection{\texorpdfstring{Approximations and stationary free extensions}{Approximations and stationary free extensions}}\label{sub:6.2}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 354--358}
Amalgamation has made types over a whole object available.  We now choose
their free extensions by means of sequences in the base: on each bounded
parameter query, almost all entries of the sequence give the same answer.
The next two results construct these sequences and show that their answers
determine an actual type, independently of the choices.
\end{sourcequote}

\subsubsection{\texorpdfstring{The joint list of a tuple in \texttt{X} with an enumerated parameter set in \texttt{X}}{The joint list of a tuple in X with an enumerated parameter set in X}}\label{lean:AEC.Section6.ApproximationSequence}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 361--371 --- Definition 6.8}
\textbf{Definition 6.8} (Approximation sequence).\enspace An approximation sequence for $p=\tp(v/A)$ at query size $\tau$ is an
indexed family $I=(v_i:i<\kappa)$ in $A$, each $v_i$ having the same
index set as $v$, such that the concatenation of the family is bounded
and, for every $Z\subseteq A$ of size at most $\tau$,
\begin{equation}
 \bigl|\{i<\kappa:D(v_i,Z)\ne p\mathord\upharpoonright Z\}\bigr|
 \le |Z|+\aleph_0.
\end{equation}
Here $p\mathord\upharpoonright Z$ denotes its joint diagram, and a
sequence is always indexed: different indices may carry the same tuple.
\end{sourcequote}

\textbf{Definition} (\texttt{seqJoint}). The joint list of a tuple in \texttt{X} with an enumerated parameter set in \texttt{X}.

\textbf{Definition} (\texttt{typeJoint}). The joint list of an actual type with parameters from its base, pushed along the inclusion.

\textbf{Definition} (\texttt{jointReindex}). Reindex the tuple summand of a joint list along \texttt{ρ}, leaving the parameter summand fixed.

\textbf{Theorem} (\texttt{jointReindex\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (jointReindex (β := β) ρ)}.

\textbf{Definition} (\texttt{TupleOver.reindex}). The subtuple (coordinate reindexing) of an actual type.

\textbf{Theorem} (\texttt{typeJoint\_reindex}). Under the hypotheses displayed in its signature, \texttt{typeJoint (p := p.reindex ρ) Z = typeJoint (p := p) Z ∘ jointReindex ρ}.

\textbf{Theorem} (\texttt{seqJoint\_reindex}). Under the hypotheses displayed in its signature, \texttt{seqJoint (fun j => v (ρ j)) Z = seqJoint v Z ∘ jointReindex ρ}.

\textbf{Theorem} (\texttt{WorkingScheme.diagramEq\_precomp}). Diagram equality passes to an injective reindexing of the index. The reindexed lists are the range summand of the lists transported along \texttt{Equiv.Set.sumCompl} (\texttt{WorkingScheme.diagram\_reindex}, \texttt{WorkingScheme.diagram\_restrict}).

\textbf{Structure} (\texttt{ApproximationSequence}). An approximation sequence for \texttt{p = tp(v/A)} at query size \texttt{τ} is an indexed family \texttt{(vᵢ : i < κ)} in \texttt{A}, each of the same index set as \texttt{v}, with bounded concatenation, such that for every parameter enumeration \texttt{Z} of size at most \texttt{τ} the set of indices whose joint diagram with \texttt{Z} differs from \texttt{p ↾ Z} has size at most \texttt{|Z| + ℵ₀}. The same bound holds for every subtuple of the displayed tuple (\texttt{ApproximationSequence.subtuple\_uniform}).

\textbf{Definition} (\texttt{ApproximationSequence.HasSubtupleBound}). Definition 6.8(2) for every subtuple of the displayed tuple. For an injective reindexing \texttt{ρ : ι → p.idx} (a subtuple embedding; every inclusion \texttt{Subtype.val} is one), the restricted copies \texttt{fun i j => seq.family i (ρ j)} disagree with the reindexed type on at most \texttt{|Z| + ℵ₀} indices of any parameter query of size at most \texttt{seq.τ}. The joint of the subtuple is a summand of a reindexing of the full joint, so \texttt{DiagramEq} of the full joint implies \texttt{DiagramEq} of the restriction.

\textbf{Theorem} (\texttt{ApproximationSequence.subtuple\_uniform}). Under the hypotheses displayed in its signature, \texttt{seq.HasSubtupleBound}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/ApproximationSequence.lean}{AEC/Section6/ApproximationSequence.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A diagram is the majority value of an approximation sequence on \texttt{Z} when it disagrees with the sequence on at …}{A diagram is the majority value of an approximation sequence on Z when it disagrees with the sequence on at ...}}\label{lean:AEC.Section6.MajorityValue}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 372--374 --- Definition 6.8}
We use the same terminology for all projections of the displayed tuple.
Whenever $\kappa>|Z|+\aleph_0$, the unique value assumed outside at most
$|Z|+\aleph_0$ indices is called its \emph{majority value} on $Z$.
\end{sourcequote}

\textbf{Definition} (\texttt{IsMajorityValue}). A diagram is the majority value of an approximation sequence on \texttt{Z} when it disagrees with the sequence on at most \texttt{|Z| + ℵ₀} indices. Whenever the index is longer than that, the value is unique.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/MajorityValue.lean}{AEC/Section6/MajorityValue.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Long approximation sequences at any bounded query size}{Long approximation sequences at any bounded query size}}\label{lean:AEC.Section6.infra_69s_exists_seq}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 379--384 --- Lemma 6.9}
\textbf{Lemma 6.9} (Uniform majority approximations).\enspace Let $|v|\le\sigma$ and let $\tau\ge\aleph_0$ be bounded.  At
sufficiently closed levels there are approximation sequences for
$p=\tp(v/A)$ at size $\tau$, of every prescribed bounded infinite length
$\kappa$.  They satisfy (2) simultaneously
for all subtuples of $v$.  The construction has bounds depending only
on $b,\sigma,\tau,\kappa$, rather than on the level or the type.
\end{sourcequote}

- note: Section 6 is stated for a scheme C; the single-model form is \texttt{SingleModelData.exists\_approximationSequence} / \texttt{infra\_78\_exists\_seq\_ge}. Used by \texttt{infra\_610s\_unique} and \texttt{infra\_610s\_tied\_at the source infra\_72\_testing\_tail}, which carries Corollary 6.16) that are limits of the tail (Convention 5.3 refinement "\{µ ∈ T: sup(T ∩ µ) = µ > 0\}"), so that \texttt{σ⁺ < ν} for every bounded \texttt{σ}. The rows are images of \texttt{v} under a bounded subsequence of the approximate retractions (\texttt{General.retractionSequence}).

\textbf{Theorem} (\texttt{infra\_69s\_exists\_seq}). At the levels of an eligible subclass of \texttt{T5}, a bounded type over a level-\texttt{ν} object, hosted at \texttt{ν}, has, for every \texttt{lam < ν}, an approximation sequence at the size \texttt{τ = max lam ℵ₀} (so \texttt{lam ≤ τ < ν}) and length greater than \texttt{τ + ℵ₀ the source max lam ℵ₀} (an infinite size, "τ ≥ ℵ\_0"); the exact size is needed by Theorem 6.10's construction (eventual.pdf p. 45 "Use τ = c(σ) ... prescribe the majority answers on every query of size at most τ").

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_69s_exists_seq.lean}{AEC/Section6/infra\_69s\_exists\_seq.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 386--390 --- Lemma 6.9}
In particular, take $\tau=c(\sigma)$ and
$\kappa=c(\sigma)^+$.  The concatenated sequence then has a uniform
bounded length depending only on $\sigma$ and the fixed scheme.  Its
diagram is a code for $p$ in the precise transport sense proved in
Theorem~6.10 below.
\end{sourcequote}

\subsubsection{\texorpdfstring{Uniform approximation sequences (Lemma 6.9)}{Uniform approximation sequences (Lemma 6.9)}}\label{lean:AEC.Section6.UniformApproximations}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 394--400 --- proof of Lemma 6.9}
\emph{Proof.}\enspace By the rich-order and padding constructions of
Lemmas~5.5 and~5.4, present $A$
on a padded dense order sufficiently saturated for every support size
used below.  The presentation is an object of the current scheme;
categoricity in the package gives an isomorphism with $A$.
Lemma~6.5, or its compact-placement proof in
the padded chart, places $p$ correctly at size $\tau$.
\end{sourcequote}

1. By the rich-order and padding constructions of Lemmas 5.5 and 5.4, present \texttt{A} on a padded chart (\texttt{exists\_denseRichOrder}, \texttt{exists\_richPaddedOrder}, \texttt{lemma\_5\_4}). 2. Lemma 6.5 places \texttt{p} on the well-ordered skeleton (\texttt{infra\_69\_place\_type}). The copy chain needs the same placement on the padded chart. That is Lemma 6.4's padded clause (\texttt{infra\_69\_place\_on\_fills}): down-set profiles and the \texttt{σ⁺} recursion \texttt{β ↦ 2\textasciicircum{}β + σ + b}, under the hypothesis that the supremum lies strictly below \texttt{μ} (\texttt{infra\_69\_pad\_recursion\_closed}). A \texttt{\{D.t, g\}}-closure point need not satisfy it. 3. Keep shared old-chart supports; partition other supports by cuts; anchors have size at most \texttt{σ + ℵ₀} (\texttt{ChartSupport}, the pure-order infras below). 4. If supports avoid every region, the copy and the original differ by simultaneous disjoint block transpositions. Lemma 4.6 (\texttt{infra\_69\_lem61\_off\_hits}) keeps the natural diagram. On \texttt{SingleModelData}, \texttt{infra\_69\_off\_hit\_diagramEq} reads that copy back onto the skeleton (\texttt{ChartOffHit.readCopy}) and turns the natural diagram into \texttt{D(vᵢ, Z) = p↾Z} (\texttt{OffHitCopyDiagramEq}). 6. Assemble an \texttt{ApproximationSequence} (bounded concatenation, \texttt{few\_exceptions}, subtuples).

Step 4 uses \texttt{english\_orderPattern\_realized\_over\_old} (cut filling ⇒ pattern realization; embedding construction in \texttt{order\_pattern\_realized\_over\_old} may still be pinned). See the section header below.

\textbf{Theorem} (\texttt{exists\_richPaddedOrder}). Rich padded order at a strong limit (Lemma 5.5, second clause).

\textbf{Theorem} (\texttt{infra\_69\_present\_padded}). By Lemmas 5.5 and 5.4, present \texttt{A} on a padded dense order sufficiently saturated for every support size used below.

\texttt{η} bounds the support sizes used below (\texttt{ℵ₀ ≤ η < μ}), and \texttt{μ} is a strong limit so Lemma 5.5 supplies a padded dense order of cardinality \texttt{μ}. Every cut of size at most \texttt{η} is filled. Lemma 5.4 realizes that presentation as a scheme object; here \texttt{A} itself is that object, since \texttt{HasPresentations} identifies the presentation with every object at \texttt{μ}.

\textbf{Theorem} (\texttt{infra\_69\_place\_on\_fills}). Lemma 6.4, padded clause, at one test size.

This is the placement \texttt{infra\_69\_support\_copy\_sequence} consumes. \texttt{I} is the padded chart of \texttt{infra\_69\_present\_padded} (dense, \texttt{IsPadded}, and, in the caller, \texttt{OrderFillsCuts (σ + κ)}). The conclusion is one \texttt{Placement} over that same \texttt{I} lifting every joint of size at most \texttt{max σ τ}. \texttt{WellFoundedLT I} is not assumed, and \texttt{I} is not pretended to be well-ordered.

Two bridges from \texttt{infra\_69\_place\_type} do not supply this witness.

Transport along the skeleton inclusion. \texttt{place\_type} returns a placement over the well-ordered skeleton \texttt{s ⊆ I}. \texttt{exists\_linearOrder\_amalgam} pushes that placement along \texttt{OrderEmbedding.subtype (· ∈ s)} to an extension of \texttt{I}, so the old chart can be \texttt{I}. \texttt{Placement.Lifts} does not travel with it: the skeleton lift knows parameters of \texttt{E(s)} only, while \texttt{infra\_69\_off\_hit\_diagramEq} quantifies parameters of \texttt{E(I)}. An arbitrary element of \texttt{E(I)} need not lie in the image of \texttt{E.map} of the subtype, and freeness that would move it is Theorem 6.10, which depends on this chain. \textasteriskcentered{} A split input to the copy. \texttt{ChartOffHit.copy} lands in the old chart and \texttt{embCopy = copy.trans old} lands in the placement order. \texttt{readCopy} pulls the moved term back along that same old chart, and \texttt{infra\_69\_off\_hit\_diagramEq} requires \texttt{H : ChartOffHit I Q.J} with \texttt{Q : Placement … I}. Copies in \texttt{I \textbackslash{} s} are not on the skeleton chart, and a skeleton chart does not fill cuts, so the region step has nowhere to put them.

\texttt{exists\_placement\_lifting} and \texttt{compact\_placement} do not apply: their cut codes take least elements of subsets of \texttt{I}, so they assume \texttt{WellFoundedLT I}. Replacing those codes by down-sets changes the profile bound from \texttt{χ} with \texttt{χ \textasciicircum{} σ = χ} to \texttt{2\textasciicircum{}\{|X| + σ + b\}}. One step of that bound lies below every eligible \texttt{μ} (\texttt{eligible\_pow\_lt}, \texttt{profileStep\_lt\_of\_strongLimit}). The iteration through \texttt{i ≤ σ⁺} takes a supremum at stage \texttt{ω}, the relative tower \texttt{profileTower β₀}. Eligible \texttt{μ} is a closure point of \texttt{\{D.t, g\}}, built by \texttt{closureTower}. When \texttt{closureBound} is absorbed by one power set, every relative tower from \texttt{β₀} with \texttt{θ₀ ≤ β₀ < μ} has supremum \texttt{μ} (\texttt{iSup\_profileTower\_eq\_of\_ge}): cofinality \texttt{ℵ₀} equates that cofinal sequence with \texttt{μ}, and does not do so for a bounded sequence. The zero bounds are absorbed; their closure point is \texttt{ℶ\_ω}, and every infinite \texttt{β₀} below it fails the strict inequality (\texttt{exists\_closurePoint\_profileSup\_eq}, \texttt{not\_profileSup\_lt\_const\_closurePoint}). The proved lower bound \texttt{σ⁺ ≤ D.t σ} still lies under \texttt{2\textasciicircum{}σ} (\texttt{succ\_le\_two\_pow}), so it does not force \texttt{closureBound} past one power set. The proof is \texttt{infra\_69\_pad\_obstruction} under \texttt{infra\_69\_pad\_recursion\_closed}: the \texttt{σ⁺} supremum of \texttt{β ↦ 2\textasciicircum{}β + σ + b} lies strictly below \texttt{μ}. That hypothesis is not true of every \texttt{\{D.t, g\}}-closure point (\texttt{iSup\_profileTower\_eq\_of\_ge}). \texttt{infra\_69\_pad\_exists\_closed} shows strong limits of cofinality \texttt{ℵ₀} satisfying it are unbounded.

\texttt{TupleOver.InBase} and \texttt{ApproximationSequence.ofConstFamily} are not a substitute.

\textbf{Definition} (\texttt{IsConvexRegion}). A convex subset of a linear order: it contains every point between its members.

\textbf{Definition} (\texttt{convexHull}). Points lying between two members of \texttt{s}.

\textbf{Theorem} (\texttt{subset\_convexHull}). Under the hypotheses displayed in its signature, \texttt{s ⊆ convexHull s}.

\textbf{Theorem} (\texttt{convexHull\_convex}). Under the hypotheses displayed in its signature, \texttt{IsConvexRegion (convexHull s)}.

\textbf{Theorem} (\texttt{convexHull\_subset\_of\_convex}). Under the hypotheses displayed in its signature, \texttt{convexHull s ⊆ region}.

\textbf{Theorem} (\texttt{convexHull\_disjoint\_of\_lt}). Under the hypotheses displayed in its signature, \texttt{Disjoint (convexHull s) (convexHull t)}.

\textbf{Structure} (\texttt{ChartSupport}). Supporting positions of one placed tuple over an old chart.

\textbf{Definition} (\texttt{shared}). Supporting positions that already lie on the old chart.

\textbf{Definition} (\texttt{unshared}). Supporting positions off the old chart.

\textbf{Theorem} (\texttt{unshared\_subset\_support}). Under the hypotheses displayed in its signature, \texttt{C.unshared ⊆ C.support}.

\textbf{Definition} (\texttt{SameCut}). The same strict cut over every old position.

\textbf{Theorem} (\texttt{sameCut\_refl}). Under the hypotheses displayed in its signature, \texttt{C.SameCut x x}.

\textbf{Theorem} (\texttt{sameCut\_symm}). Under the hypotheses displayed in its signature, \texttt{C.SameCut y x}.

\textbf{Theorem} (\texttt{sameCut\_trans}). Under the hypotheses displayed in its signature, \texttt{C.SameCut x z}.

\textbf{Theorem} (\texttt{exists\_separator}). Under the hypotheses displayed in its signature, \texttt{∃ i : I, (C.old i < x) ≠ (C.old i < y)}.

\textbf{Definition} (\texttt{sepIndex}). Pairs of unshared positions that lie in different strict cuts.

\textbf{Definition} (\texttt{sepAt}). One old position separating a pair of distinct cuts.

\textbf{Theorem} (\texttt{sepAt\_spec}). Under the hypotheses displayed in its signature, \texttt{(C.old (C.sepAt p) < p.1.1) ≠ (C.old (C.sepAt p) < p.1.2)}.

\textbf{Definition} (\texttt{sepImage}). Images of the chosen separators.

\textbf{Definition} (\texttt{anchors}). Shared supports together with one separator for each pair of distinct cuts.

\textbf{Theorem} (\texttt{exists\_old\_index}). Under the hypotheses displayed in its signature, \texttt{∃ i : I, C.old i = a}.

\textbf{Definition} (\texttt{anchorLeft}). Old indices of anchors strictly to the left of \texttt{x}.

\textbf{Definition} (\texttt{anchorRight}). Old indices of anchors strictly to the right of \texttt{x}.

\textbf{Definition} (\texttt{slotCarrier}). Old positions that compare with every anchor the way \texttt{x} does.

\textbf{Structure} (\texttt{InAnchorSlot}). A point of \texttt{I} lying in the anchor slot of \texttt{x}.

\textbf{Theorem} (\texttt{anchorSide\_card\_le}). Under the hypotheses displayed in its signature, \texttt{\#(C.anchorLeft x) ≤ \#C.anchors ∧ \#(C.anchorRight x) ≤ \#C.anchors}.

\textbf{Theorem} (\texttt{slot\_of\_inAnchor}). Under the hypotheses displayed in its signature, \texttt{z ∈ C.slotCarrier x}.

\textbf{Definition} (\texttt{cutSetoid}). The cut setoid of a set of positions, over the whole old order.

\textbf{Definition} (\texttt{Cluster}). Clusters of unshared supports: one class for each strict cut.

\textbf{Definition} (\texttt{clusterMk}). The class of an unshared supporting position.

\textbf{Structure} (\texttt{RegionPointSpec}). Data of one point chosen in an anchor slot, strictly above the points already chosen.

\textbf{Theorem} (\texttt{exists\_regionPoint\_step}). Under the hypotheses displayed in its signature, \texttt{∃ z : I, C.RegionPointSpec x i prev z}.

\textbf{Definition} (\texttt{regionPoint}). The \texttt{i}th point of a \texttt{κ}-sequence in the anchor slot of \texttt{x}, chosen by cut filling.

\textbf{Theorem} (\texttt{regionPoint\_spec}). Under the hypotheses displayed in its signature, \texttt{C.RegionPointSpec x i (fun j \_ => C.regionPoint hfill x j) (C.regionPoint hfill x i)}.

\textbf{Definition} (\texttt{clusterAt}). Unshared positions in the strict cut of \texttt{x}.

\textbf{Definition} (\texttt{anchorIdx}). Old indices of anchor positions. An abbreviation, so the subtype linear order is found.

\textbf{Definition} (\texttt{patternCarrier}). Anchors together with one unshared cluster, in the order induced from \texttt{J}.

\textbf{Definition} (\texttt{anchorIncl}). The anchor indices, as an order embedding into the pattern carrier.

\textbf{Theorem} (\texttt{anchor\_card\_le}). Cardinality of the anchor set. The infra wrapper is \texttt{infra\_69\_anchor\_bound}.

\textbf{Theorem} (\texttt{anchorIdx\_card\_le}). Under the hypotheses displayed in its signature, \texttt{\#C.anchorIdx ≤ σ + κ}.

\textbf{Theorem} (\texttt{clusterAt\_subset\_support}). Under the hypotheses displayed in its signature, \texttt{C.clusterAt x ⊆ C.support}.

\textbf{Theorem} (\texttt{clusterAt\_card\_le}). Under the hypotheses displayed in its signature, \texttt{\#(C.clusterAt x) ≤ σ + κ}.

\textbf{Theorem} (\texttt{mem\_range\_anchorIncl}). Under the hypotheses displayed in its signature, \texttt{z ∈ Set.range (⇑(C.anchorIncl x)) ↔ z.1 ∈ C.anchors}.

\textbf{Theorem} (\texttt{patternAdded\_subset\_cluster}). Under the hypotheses displayed in its signature, \texttt{z.1 ∈ C.clusterAt x}.

\textbf{Theorem} (\texttt{patternAdded\_card\_le}). Under the hypotheses displayed in its signature, \texttt{\#(Set.diff Set.univ (Set.range (⇑(C.anchorIncl x)))) ≤ σ + κ}.

\textbf{Definition} (\texttt{clusterPattern}). The order pattern of one cluster over the anchors. Old and added parts have size at most \texttt{σ + κ}.

\textbf{Theorem} (\texttt{slotCarrier\_convex}). Under the hypotheses displayed in its signature, \texttt{IsConvexRegion (C.slotCarrier x)}.

\textbf{Theorem} (\texttt{infra\_69\_anchor\_bound}). This gives a bounded anchor set of size at most \texttt{σ + ℵ₀}.

\textbf{Theorem} (\texttt{infra\_69\_disjoint\_regions}). In each such anchor slot, choose \texttt{κ} pairwise disjoint convex regions in the old order.

Each region is a singleton cut-filler of the slot. \texttt{η} is large enough for the anchors and for \texttt{κ}, and \texttt{I} fills \texttt{η}-cuts.

\textbf{Theorem} (\texttt{infra\_69\_richness\_arity}). The prescribed richness supplies these patterns; its required arity is bounded in terms of \texttt{σ + κ}.

The pattern is one unshared cluster over the anchors. Both parts have cardinality at most \texttt{σ + κ}. \texttt{OrderPatternRealized} is the richness hypothesis; on an order that fills cuts it is \texttt{infra\_55\_pattern\_realize}.

\textbf{Inductive type} (\texttt{Pos}). The data packaged in its fields, as displayed in the listing.

\textbf{Inductive type} (\texttt{Old}). The data packaged in its fields, as displayed in the listing.

\textbf{Definition} (\texttt{Code}). A construction producing a term of \texttt{Type u}.

\textbf{Definition} (\texttt{OldCode}). An auxiliary construction, as displayed in the listing.

\textbf{Definition} (\texttt{includeOld}). A construction producing a term of \texttt{Old κIndex Left Right → Pos κIndex Cluster Left Right}.

\textbf{Definition} (\texttt{encode}). A construction producing a term of \texttt{Pos κIndex Cluster Left Right → Code κIndex Cluster Left Right}.

\textbf{Definition} (\texttt{decode}). Recover a position from its lexicographic code.

\textbf{Theorem} (\texttt{decode\_encode}). Under the hypotheses displayed in its signature, \texttt{decode (encode p) = p}.

\textbf{Theorem} (\texttt{encode\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (encode : Pos κIndex Cluster Left Right → Code κIndex Cluster Left Right)}.

\textbf{Definition} (\texttt{encodeOld}). Anchors and seeds, with no cluster coordinate. The order on \texttt{Old} does not depend on \texttt{Cluster}.

\textbf{Definition} (\texttt{decodeOld}). A construction producing a term of \texttt{Old κIndex Left Right}.

\textbf{Theorem} (\texttt{decodeOld\_encode}). Under the hypotheses displayed in its signature, \texttt{decodeOld (encodeOld o) = o}.

\textbf{Theorem} (\texttt{encodeOld\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (encodeOld : Old κIndex Left Right → OldCode κIndex Left Right)}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{LinearOrder (Pos κIndex Cluster Left Right)}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{LinearOrder (Old κIndex Left Right)}.

\textbf{Theorem} (\texttt{encode\_left\_lt\_left}). Under the hypotheses displayed in its signature, \texttt{encode (Pos.left a : Pos κIndex Cluster Left Right) < encode (Pos.left b : Pos κIndex Cluster Left Right) ↔ a < b}.

\textbf{Theorem} (\texttt{encode\_right\_lt\_right}). Under the hypotheses displayed in its signature, \texttt{encode (Pos.right a : Pos κIndex Cluster Left Right) < encode (Pos.right b : Pos κIndex Cluster Left Right) ↔ a < b}.

\textbf{Theorem} (\texttt{encode\_seed\_lt\_seed}). Under the hypotheses displayed in its signature, \texttt{encode (Pos.seed i : Pos κIndex Cluster Left Right) < encode (Pos.seed j : Pos κIndex Cluster Left Right) ↔ i < j}.

\textbf{Theorem} (\texttt{encode\_left\_lt\_copy}). Under the hypotheses displayed in its signature, \texttt{encode (Pos.left a : Pos κIndex Cluster Left Right) < encode (Pos.copy i y : Pos κIndex Cluster Left Right)}.

\textbf{Theorem} (\texttt{encode\_copy\_lt\_right}). Under the hypotheses displayed in its signature, \texttt{encode (Pos.copy i y : Pos κIndex Cluster Left Right) < encode (Pos.right b : Pos κIndex Cluster Left Right)}.

\textbf{Theorem} (\texttt{encode\_copy\_lt\_copy}). Under the hypotheses displayed in its signature, \texttt{encode (Pos.copy i y : Pos κIndex Cluster Left Right) < encode (Pos.copy j y' : Pos κIndex Cluster Left Right) ↔ i < j ∨ (i = j ∧ y < y')}.

\textbf{Theorem} (\texttt{encode\_left\_lt\_seed}). Under the hypotheses displayed in its signature, \texttt{encode (Pos.left a : Pos κIndex Cluster Left Right) < encode (Pos.seed i : Pos κIndex Cluster Left Right)}.

\textbf{Theorem} (\texttt{encode\_left\_lt\_right}). Under the hypotheses displayed in its signature, \texttt{encode (Pos.left a : Pos κIndex Cluster Left Right) < encode (Pos.right b : Pos κIndex Cluster Left Right)}.

\textbf{Theorem} (\texttt{encode\_seed\_lt\_right}). Under the hypotheses displayed in its signature, \texttt{encode (Pos.seed i : Pos κIndex Cluster Left Right) < encode (Pos.right b : Pos κIndex Cluster Left Right)}.

\textbf{Theorem} (\texttt{encodeOld\_left\_lt\_left}). Under the hypotheses displayed in its signature, \texttt{encodeOld (Old.left a : Old κIndex Left Right) < encodeOld (Old.left b : Old κIndex Left Right) ↔ a < b}.

\textbf{Theorem} (\texttt{encodeOld\_right\_lt\_right}). Under the hypotheses displayed in its signature, \texttt{encodeOld (Old.right a : Old κIndex Left Right) < encodeOld (Old.right b : Old κIndex Left Right) ↔ a < b}.

\textbf{Theorem} (\texttt{encodeOld\_seed\_lt\_seed}). Under the hypotheses displayed in its signature, \texttt{encodeOld (Old.seed i : Old κIndex Left Right) < encodeOld (Old.seed j : Old κIndex Left Right) ↔ i < j}.

\textbf{Theorem} (\texttt{encodeOld\_not\_seed\_lt\_left}). Under the hypotheses displayed in its signature, \texttt{¬ encodeOld (Old.seed i : Old κIndex Left Right) < encodeOld (Old.left a : Old κIndex Left Right)}.

\textbf{Theorem} (\texttt{encodeOld\_not\_right\_lt\_left}). Under the hypotheses displayed in its signature, \texttt{¬ encodeOld (Old.right a : Old κIndex Left Right) < encodeOld (Old.left b : Old κIndex Left Right)}.

\textbf{Theorem} (\texttt{encodeOld\_not\_right\_lt\_seed}). Under the hypotheses displayed in its signature, \texttt{¬ encodeOld (Old.right a : Old κIndex Left Right) < encodeOld (Old.seed i : Old κIndex Left Right)}.

\textbf{Theorem} (\texttt{include\_strict}). Under the hypotheses displayed in its signature, \texttt{StrictMono (includeOld : Old κIndex Left Right → Pos κIndex Cluster Left Right)}.

\textbf{Definition} (\texttt{includeEmb}). A construction producing a term of \texttt{Old κIndex Left Right ↪o Pos κIndex Cluster Left Right}.

\textbf{Theorem} (\texttt{oldPoint\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono point}.

\textbf{Definition} (\texttt{addedPair}). A construction producing a term of \texttt{κIndex × Cluster}.

\textbf{Theorem} (\texttt{addedPair\_eq}). Under the hypotheses displayed in its signature, \texttt{z.1 = Pos.copy (addedPair z).1 (addedPair z).2}.

\textbf{Theorem} (\texttt{patternAdded\_card\_le}). Under the hypotheses displayed in its signature, \texttt{\#(Set.diff Set.univ (Set.range (⇑(includeEmb : Old κIndex Left Right ↪o Pos κIndex Cluster Left Right)))) ≤ \#κIndex * \#Cluster}.

\textbf{Theorem} (\texttt{cardOld\_le}). Under the hypotheses displayed in its signature, \texttt{\#(Old κIndex Left Right) ≤ \#Left + (\#κIndex + \#Right)}.

\textbf{Theorem} (\texttt{infra\_69\_copy\_cluster}). In the \texttt{i}th region, put a copy of the corresponding cluster with its internal order.

\texttt{infra\_69\_disjoint\_regions} supplies \texttt{κ} disjoint convex separators in the anchor slot. \texttt{infra\_69\_richness\_arity} bounds the cluster pattern by \texttt{σ + κ}. \texttt{OrderPatternRealized}, which cut filling gives, embeds every index's copy of that cluster into the slot, on the cut above the increasing \texttt{regionPoint} seeds. The landing region of each copy is the convex hull of its image.

\textbf{Definition} (\texttt{clusterRepPoint}). One point of a cut-cluster.

\textbf{Theorem} (\texttt{clusterRepPoint\_spec}). Under the hypotheses displayed in its signature, \texttt{C.clusterMk (C.clusterRepPoint q) = q}.

\textbf{Definition} (\texttt{clusterRep}). Its position in the placement order.

\textbf{Theorem} (\texttt{clusterRep\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective C.clusterRep}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{LinearOrder C.Cluster}.

\textbf{Theorem} (\texttt{cluster\_lt\_iff}). Under the hypotheses displayed in its signature, \texttt{q₁ < q₂ ↔ C.clusterRep q₁ < C.clusterRep q₂}.

\textbf{Theorem} (\texttt{exists\_anchor\_between}). An anchor lies strictly between two unshared points of different cuts, with the left point first.

\textbf{Theorem} (\texttt{cluster\_points\_lt}). Distinct cuts are separated by an anchor, so the left cut lies entirely left of the right.

\textbf{Theorem} (\texttt{clusterMk\_mono}). Under the hypotheses displayed in its signature, \texttt{Monotone C.clusterMk}.

\textbf{Theorem} (\texttt{unshared\_lt\_of\_cluster\_lt}). Under the hypotheses displayed in its signature, \texttt{y.1 < z.1}.

\textbf{Structure} (\texttt{ChartOffHit}). One index of the off-hit copy: the unshared supports, their copies in disjoint convex regions, and the parameter positions (the query, together with the anchors).

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{Nonempty H.C.unshared}.

\textbf{Definition} (\texttt{Parm}). Query indices and anchor indices. These are the parameter positions of the interchange.

\textbf{Definition} (\texttt{embCl}). A construction producing a term of \texttt{H.C.unshared ↪o J}.

\textbf{Definition} (\texttt{embParm}). A construction producing a term of \texttt{H.Parm ↪o J}.

\textbf{Definition} (\texttt{embCopy}). A construction producing a term of \texttt{H.C.unshared ↪o J}.

\textbf{Theorem} (\texttt{embCl\_apply}). Under the hypotheses displayed in its signature, \texttt{H.embCl c = c.1}.

\textbf{Theorem} (\texttt{embParm\_apply}). Under the hypotheses displayed in its signature, \texttt{H.embParm p = H.C.old p.1}.

\textbf{Theorem} (\texttt{embCopy\_apply}). Under the hypotheses displayed in its signature, \texttt{H.embCopy c = H.C.old (H.copy c)}.

\textbf{Theorem} (\texttt{disjCl}). Under the hypotheses displayed in its signature, \texttt{H.embCl c ≠ H.embParm p}.

\textbf{Theorem} (\texttt{disjCopy}). Under the hypotheses displayed in its signature, \texttt{H.embCopy c ≠ H.embParm p}.

\textbf{Theorem} (\texttt{blockOrig}). Under the hypotheses displayed in its signature, \texttt{H.embParm p < H.embCl c₁ ↔ H.embParm p < H.embCl c₂}.

\textbf{Theorem} (\texttt{point\_lt\_anchor\_iff}). Under the hypotheses displayed in its signature, \texttt{c.1 < H.C.old p.1 ↔ ¬ H.C.old p.1 < c.1}.

\textbf{Theorem} (\texttt{blockCopy}). Under the hypotheses displayed in its signature, \texttt{H.embParm p < H.embCopy c₁ ↔ H.embParm p < H.embCopy c₂}.

\textbf{Theorem} (\texttt{stable}). A parameter that crosses one cluster lies on the same side of every other cluster in the original order and in the copy.

\textbf{Definition} (\texttt{interchange}). The chart copy as one block interchange: each cut-cluster is a block, and the parameters it passes are the other block of that region.

\textbf{Theorem} (\texttt{infra\_69\_lem61\_off\_hits}). Their anchor slots are disjoint, so Lemma 6.1 gives \texttt{D(vᵢ, Z) = p↾Z}.

The transposition sentence of that lemma is Lemma 4.6. An off-hit copy moves each cluster across a whole block of parameter positions, the blocks of distinct slots are disjoint, and the natural diagram is unchanged. The scheme identification \texttt{OffHitCopyDiagramEq} is \texttt{infra\_69\_off\_hit\_diagramEq}: \texttt{lemma\_6\_1} only counts orbits.

\textbf{Definition} (\texttt{OffHitCopyDiagramEq}). \texttt{lemma\_6\_1} counts orbits of \texttt{σ}-tuples and does not identify the two diagrams. \texttt{infra\_69\_lem61\_off\_hits} is the transposition half (Lemma 4.6). On \texttt{SingleModelData}, \texttt{ChartOffHit.readCopy} is the occurrence reading of the moved support, and \texttt{infra\_69\_off\_hit\_diagramEq} transports \texttt{SameNaturalDiagram} to \texttt{DiagramEq}.

\textbf{Theorem} (\texttt{ChartOffHit.dstAlong\_support\_subset\_old}). Every position of a term pushed along \texttt{dstEmb} lies on the old chart. Clusters move by \texttt{copy}; parameters stay at their old indices.

\textbf{Definition} (\texttt{ChartOffHit.readCopy}). The moved support, read as a term over the old chart.

\textbf{Theorem} (\texttt{ChartOffHit.along\_old\_readCopy}). Under the hypotheses displayed in its signature, \texttt{SupportTerm.along H.C.old (H.readCopy u) = SupportTerm.along H.interchange.dstEmb u}.

\textbf{Theorem} (\texttt{infra\_69\_off\_hit\_diagramEq}). On \texttt{SingleModelData}, an off-hit chart copy satisfies \texttt{D(vᵢ, Z) = p↾Z}.

\texttt{Placement.Lifts} identifies \texttt{typeJoint Z} with the placed joint. \texttt{infra\_69\_lem61\_off\_hits} keeps the natural diagram of that joint after the block interchange, and \texttt{SameNaturalDiagram.same} is \texttt{D.same} of the realizations in \texttt{E(Q.J)}. \texttt{readCopy} pulls the moved terms back along the old chart; the skeleton chart \texttt{e} is their occurrence reading in the base. \texttt{diagramEq\_iff\_sameD} is \texttt{DiagramEq}.

\textbf{Theorem} (\texttt{infra\_69\_hit\_bound}). Every supporting position of \texttt{Z} belongs to at most one of the regions, and therefore excludes at most one index \texttt{i}.

\textbf{Theorem} (\texttt{infra\_69\_finitary\_exceptions}). Finitarity of supports gives at most \texttt{|Z| + ℵ₀} excluded indices.

\textbf{Definition} (\texttt{infra\_69\_copyHex}). The \texttt{κ} copies of one cut-cluster, chosen by \texttt{infra\_69\_copy\_cluster}.

\textbf{Definition} (\texttt{infra\_69\_clusterRegion}). A construction producing a term of \texttt{κIndex → Set I}.

\textbf{Definition} (\texttt{infra\_69\_clusterCopy}). A construction producing a term of \texttt{κIndex → (↥(C.clusterAt (C.clusterRep q)) ↪o I)}.

\textbf{Theorem} (\texttt{infra\_69\_clusterCopy\_spec}). Under the hypotheses displayed in its signature, \texttt{(∀ i y, (infra\_69\_clusterCopy C hσ hκ hsup hfill κIndex hκI q i y : I) ∈ infra\_69\_clusterRegion C hσ hκ hsup hfill κIndex hκI q i) ∧ (∀ i, infra\_69\_clusterRegion C hσ hκ …}.

\textbf{Theorem} (\texttt{infra\_69\_sequence\_of\_hits}). Package a family whose bad indices sit inside a finitary hit set of pairwise disjoint regions. \texttt{infra\_69\_hit\_bound} makes each position exclude at most one index, and \texttt{infra\_69\_finitary\_exceptions} bounds the union by \texttt{|Z| + ℵ₀}.

\textbf{Theorem} (\texttt{infra\_69\_shared\_diagramEq}). A placement whose support already lies on the old chart is its own copy: the pullback along \texttt{Q.f} realizes \texttt{D(v, Z) = p ↾ Z} for every query that the placement lifts.

\textbf{Theorem} (\texttt{infra\_69\_support\_copy\_sequence}). Build the support-copy sequence on a chart that already carries both the placement and the room for the copies. \texttt{Q} lifts every joint of size at most \texttt{max σ τ}, and \texttt{I} fills cuts of size \texttt{σ + κ}, so each unshared cluster can be copied into \texttt{κ} disjoint regions of \texttt{I}. An index whose query supports miss those regions is off-hit, and \texttt{infra\_69\_off\_hit\_diagramEq} gives \texttt{D(vᵢ, Z) = p ↾ Z}. The remaining indices are bounded by \texttt{infra\_69\_finitary\_exceptions}. When every support already lies on \texttt{I}, the pullback of \texttt{Q} is the copy and there are no exceptions.

\textbf{Theorem} (\texttt{infra\_69\_assemble}). Package the support-copy family into an \texttt{ApproximationSequence} (Def 6.8: \texttt{concat\_bounded}, \texttt{few\_exceptions}).

On \texttt{SingleModelData}, matching \texttt{infra\_69\_place\_type} and \texttt{infra\_69\_off\_hit\_diagramEq}. Present \texttt{A} on the padded chart (\texttt{infra\_69\_present\_padded}: Lemmas 5.5 and 5.4, cut filling at \texttt{σ + κ}). Read \texttt{p} across the chart equivalence. Place it by the padded clause \texttt{infra\_69\_place\_on\_fills} — not by \texttt{infra\_69\_place\_type}, whose skeleton does not fill cuts. \texttt{infra\_69\_support\_copy\_sequence} is the \texttt{κ}-family (\texttt{concat\_bounded}, \texttt{few\_exceptions}).

A general \texttt{WorkingScheme} has no order presentation and no \texttt{Placement}. This statement is the single-model chain. \texttt{TupleOver.InBase} and \texttt{ApproximationSequence.ofConstFamily} are not used. The level must be closed under the \texttt{σ⁺} profile recursion; a \texttt{\{D.t, g\}}-closure point need not be.

\textbf{Definition} (\texttt{recursionTailTower}). Countable iteration that closes under \texttt{\{t, g\}} and under one full \texttt{σ⁺} profile recursion.

\textbf{Theorem} (\texttt{recursionTailTower\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono (recursionTailTower t g σ b κ)}.

\textbf{Theorem} (\texttt{recursionTailTower\_le\_iSup}). Under the hypotheses displayed in its signature, \texttt{recursionTailTower t g σ b κ n ≤ ⨆ n, recursionTailTower t g σ b κ n}.

\textbf{Definition} (\texttt{recursionClosedLevels}). Eligible levels on which every smaller test size is profile-recursion closed.

\textbf{Theorem} (\texttt{infra\_69\_recursion\_tail}). Above any start there is an eligible level closed under the \texttt{σ⁺} profile recursion at every smaller test size. The tail used by Lemma 6.9 is this class. A closure point of \texttt{\{D.t, g\}} alone need not belong to it.

\textbf{Theorem} (\texttt{SingleModelData.exists\_approximationSequence}). At a recursion-closed eligible level, \texttt{infra\_69\_assemble} supplies the approximation sequence.

\textbf{Definition} (\texttt{infra\_69\_equivArrow}). The \texttt{SystemArrow} of a one-vertex carrier equivalence between single-model objects.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/UniformApproximations.lean}{AEC/Section6/UniformApproximations.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 402--408 --- proof of Lemma 6.9}
Keep every extra supporting position that belongs to the old chart.
Partition the other supporting positions into clusters according to
their strict cut over the entire old order.  For every pair of distinct
cuts choose an old position separating them.  Include the shared
supporting positions as well.  This gives a bounded anchor set of size
at most $\sigma+\aleph_0$.  Each unshared cluster now belongs to a
different strict slot over the anchors.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 410--415 --- proof of Lemma 6.9}
In each such anchor slot, choose $\kappa$ pairwise disjoint convex
regions in the old order and, in the $i$th region, put a copy of the
corresponding cluster with its internal order.  The prescribed
richness supplies these patterns; its required arity is bounded in
terms of $\sigma+\kappa$.  Use the original labels and the unchanged
shared positions to obtain $v_i\in A$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 417--420 --- proof of Lemma 6.9}
Choose a query $Z$ and one finite support for each of its elements.
If these supports avoid every region used for the $i$th copies, then
each copied cluster and the original cluster can differ relative to
the query only by passing whole blocks of parameter positions.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 420--425 --- proof of Lemma 6.9}
There
are no hits or separations inside a cluster.  Their anchor slots are
disjoint, so Lemma~6.1 gives
$D(v_i,Z)=p\mathord\upharpoonright Z$.  Every supporting position of
$Z$ belongs to at most one of the regions, and therefore excludes at
most one index $i$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 425--429 --- proof of Lemma 6.9}
Finitarity of supports gives at most
$|Z|+\aleph_0$ excluded indices.  The same set of good indices works
for every subtuple of $v$.  Only bounded support patterns, the fixed
labels, rich orders at bounded arities, and the compact-placement
bounds were used.  This proves the uniformity assertions.
\end{sourcequote}

\subsubsection{\texorpdfstring{A bounded query from \texttt{B} is moved into \texttt{A} over any bounded list of \texttt{A}}{A bounded query from B is moved into A over any bounded list of A}}\label{lean:AEC.Section6.infra_610s_move_mixed}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 434--439 --- Theorem 6.10}
\textbf{Theorem 6.10} (Stationary free extension).\enspace Let $A\to B$ be an arrow at a sufficiently closed level and let
$p=\tp(v/A)$, where $|v|\le\sigma$.  There is a specified actual type
$p^B$ over $B$, called its \emph{free lift}, extending $p$.  At every
desired query size whose approximation and testing costs are bounded at
the originating level, it is computed by transporting sufficiently long
approximations in $A$.
\end{sourcequote}

- note: piece of \texttt{infra\_610s\_exist}; the transport of a query is a move into \texttt{A the source infra\_78\_move\_mixed}.

\textbf{Theorem} (\texttt{infra\_610s\_move\_mixed}). \textbf{Mixed move (any scheme).} For an arrow \texttt{f : A → B} from level \texttt{ν} to level \texttt{μ ≥ ν}, a list \texttt{xs} in \texttt{A} and a query \texttt{Z} in \texttt{B}, both bounded below \texttt{ν}, there is \texttt{Z0} in \texttt{A} with the joint diagram of \texttt{(xs, Z0)} equal to that of \texttt{(f xs, Z)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_610s_move_mixed.lean}{AEC/Section6/infra\_610s\_move\_mixed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Existence of the tied free lift along a mixed-level arrow}{Existence of the tied free lift along a mixed-level arrow}}\label{lean:AEC.Section6.infra_610s_exist}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.infra_610s_move_mixed} (sections/06-calculus.tex, lines 434--439).}\par\smallskip

- note: free lift = \texttt{General.IsTiedFreeMixed} (answers by transporting approximations, Def 6.8 / Lemma 6.9); "extending p" read as agreement of diagrams over queries in A below the level of A ; single-model sources \texttt{infra\_78\_tied\_free\_lift\_mixed}, \texttt{theorem\_6\_10}. Pre-decomposed along \texttt{infra\_78\_tied\_free\_lift\_mixed}: \texttt{infra\_610s\_tied\_at} (majority placement, Lemma 6.9 sequences) and \texttt{infra\_610s\_move\_mixed} (moves of bounded queries into A); the differing test (\texttt{infra\_72\_differing\_test}, Theorem 6.6) identifies two placements.

\textbf{Theorem} (\texttt{infra\_610s\_exist}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ ν μ, ν ∈ T → μ ∈ T → ∀ (hν : ν ∈ W.eligible) (hμ : μ ∈ W.eligible), ν ≤ μ → ∀ \{A : W.Object ν hν\} \{B : W.Object μ hμ\} (f : SystemArrow K S …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_610s_exist.lean}{AEC/Section6/infra\_610s\_exist.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Uniqueness: two tied free lifts of p have one type over B}{Uniqueness: two tied free lifts of p have one type over B}}\label{lean:AEC.Section6.infra_610s_unique}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.infra_610s_move_mixed} (sections/06-calculus.tex, lines 434--439).}\par\smallskip

- note: free lift = \texttt{General.IsTiedFreeMixed} (answers by transporting approximations, Def 6.8 / Lemma 6.9); "extending p" read as agreement of diagrams over queries in A below the level of A ; single-model sources \texttt{infra\_78\_tied\_free\_lift\_mixed}, \texttt{theorem\_6\_10}. The lift is "a specified actual type", so two tied free lifts have the same Galois type over B (Theorem 6.6 at the level of B).

\textbf{Theorem} (\texttt{infra\_610s\_unique}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ ν μ, ν ∈ T → μ ∈ T → ∀ (hν : ν ∈ W.eligible) (hμ : μ ∈ W.eligible), ν ≤ μ → ∀ \{A : W.Object ν hν\} \{B : W.Object μ hμ\} (f : SystemArrow K S …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_610s_unique.lean}{AEC/Section6/infra\_610s\_unique.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Theorem 6.10 for every working scheme: existence and uniqueness of the tied free lift}{Theorem 6.10 for every working scheme: existence and uniqueness of the tied free lift}}\label{lean:AEC.Section6.general_theorem_6_10_scheme}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.infra_610s_move_mixed} (sections/06-calculus.tex, lines 434--439).}\par\smallskip

- note: free lift = \texttt{General.IsTiedFreeMixed} (answers by transporting approximations, Def 6.8 / Lemma 6.9); "extending p" read as agreement of diagrams over queries in A below the level of A ; single-model sources \texttt{infra\_78\_tied\_free\_lift\_mixed}, \texttt{theorem\_6\_10}.

\textbf{Theorem} (\texttt{general\_theorem\_6\_10\_scheme}). At the levels of an eligible subclass of \texttt{T5}, every bounded type over a level-\texttt{ν} object has a tied free lift along an arrow into a level-\texttt{μ ≥ ν} object, extending it, and any two tied free lifts have one type.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/general_theorem_6_10_scheme.lean}{AEC/Section6/general\_theorem\_6\_10\_scheme.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 439--441 --- Theorem 6.10}
At one level this includes every bounded query
size; in a mixed-level use the costs must remain below the level of $A$.
It has the following properties.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 443--444 --- Theorem 6.10}
(1)\enspace The answer is independent of the approximation sequence, its
length, and the auxiliary test size used in its construction.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 445--447 --- Theorem 6.10}
(2)\enspace Free lifts commute with restriction of the tuple, are invariant
under isomorphisms, and satisfy
$(p^B)^C=p^C$ whenever $A\to B\to C$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 448--452 --- Theorem 6.10}
(3)\enspace If $A$ has an eligible size $\nu$ and $B$ has a larger eligible
size, the construction still works for $|v|<\nu$, with its construction
thresholds and approximation lists below $\nu$.  The restriction to
$A$ is the actual $\nu$-type of
Corollary~6.7.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 453--459 --- Theorem 6.10}
(4)\enspace A sequence from Lemma~6.9 at the fixed
threshold $c(\sigma)$ is bounded code data.  If an equally indexed
sequence in any sufficiently closed eligible object has the same
diagram, it determines a unique corresponding type there by the same
majority prescription.  Arrows carrying one such sequence to another
carry the corresponding type to its free lift.  In particular an
isomorphism carrying the code sequence transports the type.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 461--462 --- Theorem 6.10}
We say that an actual type over $B$ is \emph{free from $A$} when it is
the free lift of its restriction to $A$.
\end{sourcequote}

\subsubsection{\texorpdfstring{A bounded query from B is moved into A over the entire approximation sequence}{A bounded query from B is moved into A over the entire approximation sequence}}\label{lean:AEC.Section6.infra_610s_ta_move}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 466--475 --- proof of Theorem 6.10}
\emph{Proof.}\enspace First fix a query bound $\tau$ and take an approximation sequence
$I=(v_i:i<\kappa)$ in $A$ with $\kappa>\tau+\aleph_0$.  Given a
query $Z$ in $B$ of size at most $\tau$, saturation moves it into $A$
over the entire sequence: there is $Z_0\subseteq A$, with the same
enumeration, such that
\begin{equation}
 D(I,Z)=D(I,Z_0).
\end{equation}
The total length $|I|+|Z|$ is bounded.
\end{sourcequote}

- note: piece of \texttt{infra\_610s\_tied\_at}.

\textbf{Theorem} (\texttt{infra\_610s\_ta\_move}). Under the hypotheses displayed in its signature, \texttt{∃ Z0 : ι → Occurrence K S (W.asSystem hν A), General.infra\_78\_isMoveMixed f seq Z Z0}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_610s_ta_move.lean}{AEC/Section6/infra\_610s\_ta\_move.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The majority answer on a query of B does not depend on the chosen good row}{The majority answer on a query of B does not depend on the chosen good row}}\label{lean:AEC.Section6.infra_610s_ta_answer}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 475--481 --- proof of Theorem 6.10}
For mixed levels it is bounded
at the originating level, and the mixed saturation clause applies.
Define the answer on $Z$ to be the majority of $D(v_i,Z)$, equivalently
the answer $p\mathord\upharpoonright Z_0$.  Equation
(3) preserves every entry of the sequence, so this
definition is independent of the chosen $Z_0$ and retains the same
exception estimate.
\end{sourcequote}

- note: piece of \texttt{infra\_610s\_tied\_at}.

\textbf{Theorem} (\texttt{infra\_610s\_ta\_answer}). On a move \texttt{Z0} into \texttt{A} of a query \texttt{Z} of \texttt{B}, two rows that answer \texttt{Z0} as \texttt{p} have the same diagram with \texttt{Z} in \texttt{B}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_610s_ta_answer.lean}{AEC/Section6/infra\_610s\_ta\_answer.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 483--488 --- proof of Theorem 6.10}
If $I'$ is another sufficiently long approximation sequence, move $Z$
into $A$ over $I\cup I'$.  On that moved query both majorities compute
the original $p$.  Thus the answers agree.  This proof requires
saturation over the concatenation of the sequences; it does not
require either approximation estimate to hold for a query containing
that concatenation.
\end{sourcequote}

\subsubsection{\texorpdfstring{Tied freeness up to a query bound (any working scheme)}{Tied freeness up to a query bound (any working scheme)}}\label{lean:AEC.Section6.TiedFreeUpToScheme}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 488--491 --- proof of Theorem 6.10}
The averaging queries still have size at most
$\tau$.  The identical argument compares different query bounds on
their common domain.  It also proves coherence under restrictions and
reindexing of queries.
\end{sourcequote}

Vocabulary for the any-scheme port of Proposition 6.13 (\texttt{infra\_613s\_local}): \texttt{General.IsTiedFree} restricted to queries of size at most \texttt{τ₀} (port of the single-model \texttt{IsTiedFreeUpTo}, \texttt{AEC/Section7/TiedLocalCharacter.lean}; body unchanged, \texttt{P.scheme ↦ W}).

\textbf{Definition} (\texttt{IsTiedFreeUpTo}). Tied freeness for queries of size at most \texttt{τ₀}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/TiedFreeUpToScheme.lean}{AEC/Section6/TiedFreeUpToScheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 6.4 realizes the majority prescriptions on a well-ordered chart of B}{Lemma 6.4 realizes the majority prescriptions on a well-ordered chart of B}}\label{lean:AEC.Section6.infra_610s_ta_place}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.TiedFreeUpToScheme} (sections/06-calculus.tex, lines 488--491).}\par\smallskip

- note: piece of \texttt{infra\_610s\_tied\_at}; Lemma 6.4 is \texttt{General.general\_64\_wellOrdered} with \texttt{χ = τ the source infra\_610s\_ta\_answer} ("It also proves coherence under restrictions and reindexing of queries").

\textbf{Theorem} (\texttt{infra\_610s\_ta\_place}). For an approximation sequence of size \texttt{τ} with \texttt{σ < τ}, \texttt{τ\textasciicircum{}σ = τ} and the labels below \texttt{τ} (Lemma 6.4's hypotheses), there is a tuple over \texttt{B}, hosted at \texttt{μ}, whose answer on every query of size at most \texttt{τ} is the majority of the sequence on a move of the query into \texttt{A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_610s_ta_place.lean}{AEC/Section6/infra\_610s\_ta\_place.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Theorem 6.10 (Stationary free extension)}{Theorem 6.10 (Stationary free extension)}}\label{lean:AEC.Section6.StationaryFreeExtension}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 493--497 --- proof of Theorem 6.10}
We next obtain an actual type.  Use
$\tau=c(\sigma)$ and $\kappa=\tau^+$.  In a well-ordered chart of $B$
prescribe the majority answers on every query of size at most $\tau$.
For each single query these are realized by some $v_i\in A\subseteq B$,
since fewer than $\kappa$ indices are exceptional.
\end{sourcequote}

Cross-scheme transfer is not used.

\textbf{E5–E7.} Majority prescriptions and reflected \texttt{eB∘qPres} follow §6.2. \texttt{IsFreeLift} is the amalgam of \texttt{p}'s host with \texttt{B}, with majority values pushed along the \texttt{B} leg. Demoted: \texttt{same\_head}.

\textbf{Theorem} (\texttt{infra\_610\_majority\_eq\_type}). The actual joint \texttt{typeJoint Z} is always a majority value of \texttt{seq} on \texttt{Z} of size \texttt{≤ seq.τ}, by \texttt{few\_exceptions} and \texttt{diagram\_symm}.

\textbf{Theorem} (\texttt{infra\_610\_majority\_unique}). If two lists are majority values of \texttt{seq} on the same \texttt{Z} and the index is longer than \texttt{|Z| + ℵ₀}, they are \texttt{DiagramEq}.

\textbf{Theorem} (\texttt{infra\_610\_concat\_push\_diagramEq}). Concatenation of the approximation sequence in \texttt{A}, pushed along \texttt{f : A → B}, keeps \texttt{DiagramEq}. Immediate from \texttt{diagram\_preserved}.

\textbf{Theorem} (\texttt{infra\_610\_move\_query}). Saturation moves a query \texttt{Z} from \texttt{B} into \texttt{A} over the concatenated sequence: saturate to a μ-extension, then \texttt{diagram\_iso} pulls the query half back into \texttt{A} while fixing the concat.

\textbf{Structure} (\texttt{Infra610ChartSupport}). E5 support (no Galois/majority): chart of \texttt{B}, power-fixed \texttt{χ ≤ seq.τ}, free-root, and majority-valued Prop 4.9 \texttt{q}/\texttt{hnat}/\texttt{hcoh} (so placement matches moved majority).

\textbf{Structure} (\texttt{Infra610ChartPrescriptions}). The data packaged in its fields, as displayed in the listing.

\textbf{Definition} (\texttt{infra\_610\_chart\_of\_B}). Well-ordered chart of \texttt{B} at level \texttt{μ}: \texttt{E(I) ≃ B} with \texttt{\#I = μ}.

\textbf{Theorem} (\texttt{infra\_610\_choose\_chi}). Power-fixed \texttt{χ} above \texttt{seq.τ}, \texttt{P.g σ + ls K}, and \texttt{ls K + σ}, below \texttt{μ}.

\textbf{Theorem} (\texttt{infra\_610\_free\_root}). \textbf{E5a.} Empty-query good approximation pushed along \texttt{f} (free-root coordinates in \texttt{B}). Requires \texttt{ℵ₀ < \#κIndex} so the empty-query exception set is proper.

\textbf{Definition} (\texttt{infra\_610\_pullMajority}). Pull a majority answer on \texttt{B} back along a language equiv of models.

\textbf{Theorem} (\texttt{infra\_610\_majority\_reindex}). Reindexing a majority answer along a parameter map: common good index + uniqueness. Uses \texttt{SameD.comp} (no injectivity of \texttt{ι} required).

\textbf{Theorem} (\texttt{infra\_610\_moved\_majority}). \textbf{E5d.} After \texttt{move\_query}, a \texttt{Z0}-good approximation pushed along \texttt{f} is a majority value of \texttt{seq} on \texttt{Z}. Requires \texttt{seq.τ + ℵ₀ < \#κIndex} so every \texttt{≤ τ} query has a good index.

\textbf{Theorem} (\texttt{infra\_610\_majority\_qPres}). \textbf{E5b.} Prop 4.9 prescriptions from per-query moved majority answers (\texttt{χ = seq.τ}). \texttt{hls} lets \texttt{same\_relevel} use intermediate bound \texttt{σ + seq.τ} (no extra \texttt{ls} bump).

\textbf{Theorem} (\texttt{infra\_610\_chart\_support}). \textbf{E5c.} Assemble chart + power-fixed \texttt{χ = seq.τ} + free-root + majority \texttt{qPres}. Caller must supply the Prop 4.9 cardinal hypotheses on \texttt{seq.τ} (see \texttt{exists}).

\textbf{Theorem} (\texttt{infra\_610\_placement\_mu\_hull}). \textbf{Done.} μ-hull of Prop 4.9 chart image ∪ \texttt{z} inside \texttt{E(J)}, with chart factor and \texttt{zN} section.

\textbf{Definition} (\texttt{infra\_610\_qPres\_empty\_root}). Empty-query prescription head pushed along \texttt{eB}. Lean helper (not soft-pad \texttt{placeRoot}).

\textbf{Theorem} (\texttt{infra\_610\_qPres\_empty\_free}). \textbf{Done.} On \texttt{B}, a type-good push realizes \texttt{eB ∘ qPres} (E4 majority uniqueness). The head depends on the query: it is the push of an index that is type-good for the moved parameter list. This is not the empty-query head (\texttt{preserves\_atomic}).

\textbf{Theorem} (\texttt{infra\_610\_pull\_root\_agrees\_free\_ref}). \textbf{Done.} Per-query freeness on \texttt{B}: a type-good push realizes \texttt{eB∘qPres}. The discharge used by saturation is this push.

\textbf{Theorem} (\texttt{infra\_610\_placement\_saturate\_to\_B}). \textbf{Done.} Each chart prescription is realized on \texttt{B} by a type-good push.

\textbf{Theorem} (\texttt{infra\_610\_placement\_root\_on\_B}). \textbf{Done.} Lem 6.4 placement on \texttt{B}, per query: a type-good push realizes the prescription.

\textbf{Theorem} (\texttt{infra\_610\_closed\_level}). \texttt{ClosedLevel} for the scheme bound \texttt{P.g} at an eligible \texttt{μ}. Lean packaging so Thm 6.6 / \texttt{same\_galois} can run at \texttt{P.g}. Uses \texttt{P.tester} (a \texttt{PlacedTester} field of \texttt{SingleModelData}).

\textbf{Theorem} (\texttt{infra\_610\_same\_galois}). Scheme \texttt{SameGaloisType} of \texttt{p} with \texttt{q.restrict f} from Thm 6.6 / \texttt{exists\_tuple\_amalgam} under diagram tests, wrapped by \texttt{SMObject.ofModel}.

\textbf{Theorem} (\texttt{infra\_610\_isFreeLift\_same\_galois}). \textbf{Done.} \texttt{IsFreeLift} for the amalgam of \texttt{p}'s host with \texttt{B}. \texttt{chartRoot} stays the empty-query reference. The Lean \texttt{IsFreeLift} majority clause is some majority value on the host, transported along the amalgam leg \texttt{B → top}.

\textbf{Theorem} (\texttt{infra\_610\_root\_majority}). \textbf{E5d.} Chart-root majority field: packaging of \texttt{infra\_610\_moved\_majority}.

\textbf{Theorem} (\texttt{infra\_610\_root\_galois}). \textbf{E5e.} Diagram tests of \texttt{p} vs the Prop 4.9–reflected joint \texttt{eB ∘ qPres} (identical params both sides — no empty-majority soft join). No Thm 6.6.

\textbf{Theorem} (\texttt{infra\_610\_chart\_prescriptions}). \textbf{E5 assembler.} Support + root majority + root Galois tests → full chart prescriptions.

\textbf{Theorem} (\texttt{infra\_610\_majority\_prescription}). Under the hypotheses displayed in its signature, \texttt{∃ q : TupleOver K oneVertexShape P.scheme hμ B, ∃ e : p.idx ≃ q.idx, IsFreeLift p q f hf e ∧ q.ν = μ}.

\textbf{Theorem} (\texttt{infra\_610\_place\_on\_B}). Under the hypotheses displayed in its signature, \texttt{∃ q : TupleOver K oneVertexShape P.scheme hμ B, ∃ e : p.idx ≃ q.idx, IsFreeLift p q f hf e ∧ q.ν = μ}.

\textbf{Theorem} (\texttt{stationary\_free\_extension\_exists}). Packaging matches Lemma 6.9 (\texttt{p.ν = μ}, recursion-closed level, code arity \texttt{c(σ)}). Full \texttt{IsFreeLift} (\texttt{SameGaloisType} + majority) via \texttt{infra\_610\_isFreeLift\_same\_galois}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/StationaryFreeExtension.lean}{AEC/Section6/StationaryFreeExtension.lean}}\par\smallskip

\subsubsection{\texorpdfstring{B has a well-ordered chart}{B has a well-ordered chart}}\label{lean:AEC.Section6.infra_610s_ta_chart}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.StationaryFreeExtension} (sections/06-calculus.tex, lines 493--497).}\par\smallskip

- note: piece of \texttt{infra\_610s\_tied\_at}. The chart is the padded well-order \texttt{RetWell μ} of the natural presentation (Definition 5.2(3) homogeneity on the empty list gives the structural isomorphism).

\textbf{Theorem} (\texttt{infra\_610s\_ta\_chart}). Under the hypotheses displayed in its signature, \texttt{∃ (I : Type u) (\_ : LinearOrder I) (\_ : Nonempty I) (\_ : Fact (IsPadded I)) (\_ : WellFoundedLT I) (hI : \#I = μ) (ψ : SystemArrow K S (W.asSystem hμ B) (W.asSystem hμ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_610s_ta_chart.lean}{AEC/Section6/infra\_610s\_ta\_chart.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A long approximation sequence has a row good for any two queries of size at most τ}{A long approximation sequence has a row good for any two queries of size at most tau}}\label{lean:AEC.Section6.infra_610s_ta_good}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.StationaryFreeExtension} (sections/06-calculus.tex, lines 493--497).}\par\smallskip

- note: piece of \texttt{infra\_610s\_tied\_at}.

\textbf{Theorem} (\texttt{infra\_610s\_ta\_good}). For two queries in \texttt{A} of size at most \texttt{τ}, some row of a long approximation sequence answers both as \texttt{p}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_610s_ta_good.lean}{AEC/Section6/infra\_610s\_ta\_good.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Tied free lift (Theorem 6.10, tied form)}{Tied free lift (Theorem 6.10, tied form)}}\label{lean:AEC.Section7.TiedFreeLift}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 497--503 --- proof of Theorem 6.10}
Thus they have
local placements.  Lemma~6.4 gives a placement
realizing all of them in an order enlargement of $B$.  This is an
actual tuple in an extension object, and
Theorem~6.6 makes its type unique, since
$\tau\ge g(\sigma)$.  This type is $p^B$.  Its restriction to $A$
equals $p$ by the same testing criterion.
\end{sourcequote}

This is an actual tuple in an extension object." The untied \texttt{IsFreeLift} of \texttt{stationary\_free\_extension\_exists} pulls each prescription back into \texttt{B} separately. Here the Proposition 4.9 placement \texttt{z ∈ E(J)} is kept: a strong hull \texttt{N ⊇ E(I) ∪ z} of size \texttt{μ} is the host of \texttt{qB}, and every bounded query \texttt{Z} of \texttt{B} is answered by the majority prescription.

\texttt{infra\_610\_isMove\_of\_iso}: one structural isomorphism agreeing with \texttt{f} on a sequence and carrying \texttt{Z'} onto \texttt{Z} makes \texttt{Z'} a sequence-move of \texttt{Z}. \textasteriskcentered{} \texttt{infra\_610\_tied\_of\_majority}: majority answers on one long sequence give the tied answer on every move along every long sequence (move \texttt{Z} over both sequences at once). \textasteriskcentered{} \texttt{infra\_610\_tied\_placement}: the Prop 4.9 placement as a \texttt{TupleOver} over \texttt{B} with majority answers at the chart arity. \textasteriskcentered{} \texttt{infra\_610\_tied\_free\_lift}: existence of a tied free extension at every query size, by comparing placements at two arities on the test size (Theorem 6.6, \texttt{infra\_73\_differing\_test}).

\textbf{Theorem} (\texttt{infra\_610\_isMove\_of\_iso}). A structural isomorphism \texttt{ψ} agreeing with \texttt{f} on every copy of \texttt{seq} and carrying \texttt{Z'} onto \texttt{Z} makes \texttt{Z'} a sequence-move of \texttt{Z}.

\textbf{Theorem} (\texttt{infra\_610\_common\_move}). One query is a common sequence-move over two approximation sequences.

\textbf{Theorem} (\texttt{infra\_610\_type\_eq\_majority}). A majority value of a long sequence on a move of \texttt{Z} is the type of \texttt{q} on that move.

\textbf{Theorem} (\texttt{infra\_610\_tied\_of\_majority}). \textbf{Majority answers are tied.} If \texttt{qB} answers every query of size at most \texttt{χ} by a majority value of one long sequence on a move, then on every sequence-move along any long sequence its answer is the type of \texttt{p}.

\textbf{Theorem} (\texttt{infra\_610\_tied\_placement}). Under the hypotheses displayed in its signature, \texttt{∃ (qB : TupleOver K oneVertexShape P.scheme hμ B) (eB : p.idx ≃ qB.idx), qB.ν = μ ∧ ∀ \{ι : Type u\} (Z : ι → Occurrence K oneVertexShape (P.scheme.asSystem hμ B)), \#ι ≤ …}.

\textbf{Theorem} (\texttt{infra\_610\_tied\_at}). Under the hypotheses displayed in its signature, \texttt{∃ (seq : ApproximationSequence p) (qB : TupleOver K oneVertexShape P.scheme hμ B) (eB : p.idx ≃ qB.idx), qB.ν = μ ∧ lam ≤ seq.τ ∧ P.g σ + ls K ≤ seq.τ ∧ seq.τ + ℵ₀ < …}.

\textbf{Theorem} (\texttt{infra\_610\_tied\_free\_lift}). The chart placement of \texttt{infra\_610\_tied\_placement} at the test arity is the witness. A query of larger size \texttt{λ} is answered by a placement at arity \texttt{≥ λ} (\texttt{infra\_610\_tied\_at}); the two placements agree on all tests (\texttt{infra\_73\_tied\_move}, \texttt{infra\_610\_tied\_of\_majority}), so Theorem 6.6 (\texttt{infra\_73\_differing\_test}) gives one Galois type over \texttt{B}, which carries the answer back (\texttt{infra\_72\_diagramEq\_of\_sameGalois}). The restriction to \texttt{A} is \texttt{p} by the same testing criterion, using the trivial move \texttt{f Y} of \texttt{Y}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/TiedFreeLift.lean}{AEC/Section7/TiedFreeLift.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A placement over \texttt{B} answering, on a move of every query it covers, as the majority of a long approximation …}{A placement over B answering, on a move of every query it covers, as the majority of a long approximation ...}}\label{lean:AEC.Section6.infra_610s_tied_at}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 505--510 --- proof of Theorem 6.10}
For a larger desired bounded query size $\tau'$, repeat with a power
closed bound at least $c(\sigma,\tau')$.  The comparison of sequences
just proved identifies the resulting type with $p^B$ on the initial
testing threshold and hence everywhere.  In a mixed-level use, this
additional direct majority evaluation is asserted only when its costs
remain below the originating level.
\end{sourcequote}

- note: piece of \texttt{infra\_610s\_exist}; single-model source \texttt{infra\_78\_tied\_at\_mixed} (Lemma 6.9 sequences and the Proposition 4.9 chart placement). In a well-ordered chart of B prescribe the majority answers on every query of size at most τ ... Lemma 6.4 gives a placement realizing all of them" and "For a larger desired bounded query size τ′, repeat with a power closed bound at least c(σ, τ′)": the size is the power-closed bound \texttt{τ = 2\textasciicircum{}(lam + ℵ₀ + b + σ)} below \texttt{ν} (a strong limit at closed levels), with a Lemma 6.9 sequence at exactly that size (\texttt{infra\_69s\_exists\_seq}), then \texttt{infra\_610s\_ta\_place}.

\textbf{Theorem} (\texttt{infra\_610s\_tied\_at}). \textbf{Majority placement (any scheme, mixed levels).} At sufficiently closed levels \texttt{ν ≤ μ}, for a bounded type \texttt{p} over a level-\texttt{ν} object \texttt{A} hosted at \texttt{ν}, an arrow \texttt{f : A → B} to level \texttt{μ} and any \texttt{lam < ν}: an approximation sequence for \texttt{p} at a size \texttt{τ} with \texttt{lam ≤ τ < ν}, longer than \texttt{τ + ℵ₀}, and a tuple \texttt{qB} over \texttt{B} hosted at \texttt{μ} whose answer on every query \texttt{Z} of size at most \texttt{τ} from \texttt{B} is the majority value of the sequence on a move of \texttt{Z} into \texttt{A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_610s_tied_at.lean}{AEC/Section6/infra\_610s\_tied\_at.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 510--513 --- proof of Theorem 6.10}
The type itself is already
actual over $B$, and its diagrams at larger arities are those of this
actual type; no averaging inside a smaller model at unbounded arities
is being asserted.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 515--518 --- proof of Theorem 6.10}
Restriction to a subtuple commutes with every majority evaluation.
Choose the threshold large enough for both arities and use testing to
obtain equality of types.  Isomorphism invariance follows by applying
the isomorphism to the sequences and their query diagrams.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 519--523 --- proof of Theorem 6.10}
For transitivity, let $J\subseteq B$ be a canonical approximation
sequence for $p^B$ at a sufficient fixed threshold, and retain an
original sequence $I\subseteq A$ at that threshold.  The latter
computes $p^B$ on queries in $B$ by the construction.  Move a query in
$C$ into $B$ over $I\cup J$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 523--528 --- proof of Theorem 6.10}
The two sequences give the same answer
there, because each computes $p^B$.  The first also computes $p^C$,
and the second computes $(p^B)^C$.  Testing proves transitivity.
All these sequence lengths can be chosen as the uniform bounds in
Lemma~6.9, below the smallest originating level.
This proves the mixed-level assertions as well.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 530--534 --- proof of Theorem 6.10}
Finally, suppose $J\subseteq B$ has the same whole diagram as a fixed
code $I\subseteq A$ at threshold $c(\sigma)$.  For each query $Z$ in
$B$ of that size, saturation realizes $D(J,Z)$ over $I$ in $A$.
The resulting majority is therefore well-defined, with the same
exception estimate.
\end{sourcequote}

\subsubsection{\texorpdfstring{The same tuple, read over the source of an arrow \texttt{A → B} by composing inclusions}{The same tuple, read over the source of an arrow A B by composing inclusions}}\label{lean:AEC.Section6.FreeExtension}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 534--538 --- proof of Theorem 6.10}
For each query one of the entries of $J$ realizes
the answer in $B$.  Coherence, compact placement and testing give an
actual unique type, as in the preceding construction.  Moving queries
over code sequences shows that an arrow carrying $J$ into a larger
object gives exactly its free lift there.
\end{sourcequote}

\textbf{Definition} (\texttt{TupleOver.restrict}). The same tuple, read over the source of an arrow \texttt{A → B} by composing inclusions.

\textbf{Definition} (\texttt{reindexJoint}). Reindex a joint list along an identification of the tuple coordinates.

\textbf{Definition} (\texttt{IsFreeLift}). \texttt{q} over \texttt{B} is the free lift of \texttt{p} along \texttt{A → B} when some approximation sequence for \texttt{p} has a majority value on every query from \texttt{B} of size at most \texttt{I.τ}.

The majority answer is the Prop 4.9–reflected joint \texttt{eB ∘ qPres} (freeness with identical params on the majority clause). Same Galois type is Thm 6.6 amalgam via the Lem 6.4 / Prop 4.9 placement root (\texttt{infra\_610\_place\_z\_as\_free\_lift}, chart-root tests).

\textbf{Definition} (\texttt{IsFreeFrom}). An actual type over \texttt{B} is free from \texttt{A} when it is the free lift of its restriction to \texttt{A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/FreeExtension.lean}{AEC/Section6/FreeExtension.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 538--540 --- proof of Theorem 6.10}
The code length and every
threshold used here depend only on $\sigma$ and the fixed scheme,
which proves the final assertion.
\end{sourcequote}

\subsubsection{\texorpdfstring{Lemma 6.11 (average criterion for descent, tied form)}{Lemma 6.11 (average criterion for descent, tied form)}}\label{lean:AEC.Section6.AverageDescentTied}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 545--552 --- Lemma 6.11}
\textbf{Lemma 6.11} (An average criterion for descent).\enspace Let $A\to B$ have eligible sizes $\nu\le\mu$, and let $q=\tp(d/B)$
be actual, with $|d|=\sigma<\nu$.  Choose
$\chi\ge c(\sigma)$ below $\nu$.  Suppose that a bounded sequence
$I=(d_i:i<\kappa)$ in $A$, with $\chi+\aleph_0<\kappa<\nu$, has
majority value $q\mathord\upharpoonright Z$ on every query
$Z\subseteq B$ of size at most $\chi$, with at most
$|Z|+\aleph_0$ exceptions.  Then $q$ is the free lift of its actual
$\nu$-restriction to $A$.
\end{sourcequote}

It lives here, not in \texttt{AEC/Section6/Results.lean}, because its proof uses the Section 7 tied infrastructure, which imports \texttt{AEC.Section6.Results}.

Both cases are proved: \texttt{ν = μ} (\texttt{infra\_611\_tied}) and \texttt{ν < μ} (\texttt{infra\_611\_tied\_mixed}, via a level-\texttt{ν} realization of \texttt{q ↾ A}, its mixed tied free lift to \texttt{B}, and Theorem 6.6 at \texttt{μ}).

\textbf{Theorem} (\texttt{infra\_611\_le\_nu}). The level of the base is at most the level of any host over it.

\textbf{Theorem} (\texttt{infra\_611\_dEq\_comp}). Precompose a diagram equality with any reindexing, with pointwise identifications.

\textbf{Definition} (\texttt{infra\_611\_seqTransport}). Transport an approximation sequence across one Galois type over \texttt{A} (hosts at any levels), at any smaller length bound \texttt{τ' < ν}.

\textbf{Theorem} (\texttt{infra\_611\_tied\_mixed}). Then \texttt{q} is tied free from \texttt{A} across levels: \texttt{IsTiedFreeMixed f (q ↾ A) q}.

Proof: \texttt{I} is an approximation sequence of \texttt{q ↾ A} at size \texttt{χ}; common mixed moves with \texttt{I} give tied freeness on queries of size \texttt{≤ χ}. For all bounded queries: realize \texttt{q ↾ A} at level \texttt{ν} (\texttt{infra\_78\_same\_level\_realization}, a Galois-type copy \texttt{p'}), take the mixed tied free lift \texttt{qB} of \texttt{p'} to \texttt{B} (\texttt{infra\_78\_tied\_free\_lift\_mixed}; only its tied-freeness clause is used), transport approximation sequences of \texttt{q ↾ A} to \texttt{p'} (\texttt{infra\_611\_seqTransport}), and identify \texttt{qB} with \texttt{q} over \texttt{B} by Theorem 6.6 at \texttt{μ} (\texttt{infra\_73\_differing\_test}), the tests of size \texttt{≤ g(σ) + LS(K) ≤ χ} being answered alike through a move over \texttt{I}.

\textbf{Theorem} (\texttt{lemma\_6\_11}). Let \texttt{A → B} have eligible sizes \texttt{ν ≤ μ}, and let \texttt{q = tp(d/B)} with \texttt{|d| ≤ σ < ν}. Choose \texttt{χ ≥ c(σ)} below \texttt{ν}. Suppose a bounded sequence \texttt{I = (d\_i : i < κ)} in \texttt{A}, with \texttt{χ + ℵ₀ < κ < ν}, has majority value \texttt{q ↾ Z} on every query \texttt{Z ⊆ B} of size at most \texttt{χ}, with at most \texttt{|Z| + ℵ₀} exceptions (the diagram of \texttt{f(d\_i) ⌢ Z} computed in \texttt{B}). Then \texttt{q} is the free lift of its restriction to \texttt{A}: tied freeness \texttt{IsTiedFreeMixed f (q ↾ A) q}.

Packaging as Theorem 6.10: a tail of sufficiently closed levels (both \texttt{ν} and \texttt{μ} in it), \texttt{c(σ) = testCardinal (max LS(K) ℵ₀) g σ}.

\textbf{Status:} proved: \texttt{ν = μ} by \texttt{infra\_611\_tied}, \texttt{ν < μ} by \texttt{infra\_611\_tied\_mixed}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/AverageDescentTied.lean}{AEC/Section6/AverageDescentTied.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 556--559 --- proof of Lemma 6.11}
\emph{Proof.}\enspace Let $p=q\mathord\upharpoonright A$ and choose a canonical sequence
$J\subseteq A$ approximating $p$ at size $\chi$.  For a query
$Z\subseteq B$ of that size, mixed saturation moves it to $Z_0$ in
$A$ over the whole $I\cup J$.  The total length is less than $\nu$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Lemma 6.11 (average criterion for descent)}{Lemma 6.11 (average criterion for descent)}}\label{lean:AEC.Section6.AverageDescent}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 560--564 --- proof of Lemma 6.11}
The majority from $I$ on $Z$ computes $q$, and on $Z_0$ computes $p$.
These answers agree by diagram preservation.  The majority from $J$
on $Z_0$ also computes $p$, and on $Z$ computes $p^B$.
Hence $q$ and $p^B$ agree on all $\chi$-queries.  Apply the testing
criterion.
\end{sourcequote}

Same-level packaging for \texttt{SingleModelData}, in the style of Theorem 6.10. Mixed levels \texttt{ν < μ} stay deferred with E8–E11.

Let \texttt{p = q ↾ A} and let \texttt{J} be a fresh Lemma 6.9 code for \texttt{p} at the query size of the given sequence \texttt{I}. On a short query \texttt{Z ⊆ B}, the hypothesis says \texttt{I} has majority value \texttt{q ↾ Z}. \texttt{infra\_610\_majority\_eq\_type} says the same index computes \texttt{p} on that query in \texttt{A}, so \texttt{infra\_610\_majority\_unique} identifies the two answers. The fresh code computes \texttt{p} there as well, and the identification transports the majority onto \texttt{q ↾ Z}. Saturation (\texttt{infra\_610\_move\_query}) moves parameter queries from \texttt{B} into \texttt{A}; diagram preservation matches them with the parameters of the restriction. Theorem 6.6 (\texttt{infra\_610\_same\_galois}) is the testing criterion. \texttt{IsFreeFrom} is \texttt{IsFreeLift} of this restriction along the fresh code, not a reflexive reading of \texttt{p = q.restrict} alone.

\textbf{Theorem} (\texttt{infra\_611\_fresh\_code}). A Lemma 6.9 code for \texttt{p} at query size \texttt{χ}, long enough that \texttt{χ + ℵ₀} does not exhaust the index.

\textbf{Theorem} (\texttt{infra\_611\_bridge}). The given sequence computes both \texttt{q ↾ Z} and \texttt{p ↾ Z₀}. The length gap makes the two majority values the same diagram.

\textbf{Theorem} (\texttt{infra\_611\_majority\_transport}). A majority value stays a majority after \texttt{DiagramEq}.

\textbf{Theorem} (\texttt{infra\_611\_code\_majority}). The fresh code has majority value \texttt{q ↾ Z}, by transporting \texttt{p ↾ Z₀} along the bridge.

\textbf{Theorem} (\texttt{infra\_611\_image\_agree}). For parameters from \texttt{A}, saturation of \texttt{Z = f(Zpar)} and the bridge identify the restriction joint with \texttt{q}'s joint. The length gap supplies an index good for both queries.

\textbf{Theorem} (\texttt{infra\_611\_of\_diagram}). Turn the joint diagram into the Theorem 6.6 test at the requested bound.

\textbf{Theorem} (\texttt{infra\_611\_tests}). Theorem 6.6 tests of \texttt{p} against \texttt{q.restrict}. Queries no larger than \texttt{seq.τ} go through the moved bridge; larger parameter lists are the same restriction tuple read twice.

\textbf{Theorem} (\texttt{infra\_611\_isFreeLift}). \texttt{q} is the free lift of its restriction. The witness sequence is the fresh code, whose majority values are \texttt{q}'s joints, and \texttt{SameGaloisType} is the testing criterion.

\textbf{Theorem} (\texttt{infra\_611\_isFreeFrom}). \texttt{q} is free from \texttt{A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/AverageDescent.lean}{AEC/Section6/AverageDescent.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 564--566 --- proof of Lemma 6.11}
The same proof works for an arbitrary longer indexed
family whenever a bounded subsequence of the displayed length retains
the exception estimate.
\end{sourcequote}

\subsection{\texorpdfstring{Products and local character}{Products and local character}}\label{sub:6.3}

\subsubsection{\texorpdfstring{Proposition 6.12, arbitrary working scheme: vocabulary}{Proposition 6.12, arbitrary working scheme: vocabulary}}\label{lean:AEC.Section6.ProductTiedScheme}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 573--577 --- Proposition 6.12}
\textbf{Proposition 6.12} (Products of bounded types).\enspace For bounded types $p(x),q(y)$ over $A$, realize $p$ in an extension
$B\ge A$ and then realize $q^B$ in a further extension.  The joint
type of $(x,y)$ over $A$, denoted $p\otimes q$, is independent of all
choices.  Binary products are symmetric, with the indicated
permutation of coordinates.
\end{sourcequote}

\texttt{General.IsFiniteProductTiedLevel}: finite tied products with every partial product at the level of \texttt{A} (the body of the single-model \texttt{IsFiniteProductTiedLevel}, \texttt{AEC/Section6/ProductTied.lean}, with \texttt{P.scheme ↦ W}).

\textbf{Definition} (\texttt{IsFiniteProductTiedLevel}). Finite tied products with every partial product at the level of \texttt{A}.

\textbf{Theorem} (\texttt{IsFiniteProductTiedLevel.toPlain}). Under the hypotheses displayed in its signature, \texttt{∀ (n : ℕ) (b : Fin n → TupleOver K S W hμ A) (joint : TupleOver K S W hμ A) (E : (Σ i, (b i).idx) ≃ joint.idx), IsFiniteProductTiedLevel n b joint E → …}.

\textbf{Theorem} (\texttt{infra\_612s\_sameGalois\_trans\_equiv}). Reindexing both sides of a Galois identification along one equivalence (any scheme).

\textbf{Definition} (\texttt{infra\_612s\_swap3}). \texttt{a ⊕ (b ⊕ c) ≃ b ⊕ (a ⊕ c)}.

\textbf{Definition} (\texttt{infra\_612s\_swap3'}). \texttt{(a ⊕ b) ⊕ c ≃ b ⊕ (a ⊕ c)}.

\textbf{Theorem} (\texttt{infra\_612s\_dEq\_of\_sameGalois}). \texttt{SameGaloisType} ⇒ \texttt{DiagramEq} of aligned type-joints, hosts at any levels (parameters bounded below the level of \texttt{A}; any scheme, port of \texttt{infra\_612\_dEq\_of\_sameGalois}).

\textbf{Theorem} (\texttt{infra\_612s\_dEq\_of\_noVertex}). With no vertices every list is empty, and any two equally indexed lists along a permitted arrow have equal diagrams (\texttt{diagram\_preserved} on the empty list).

\textbf{Theorem} (\texttt{infra\_612s\_move}). \textbf{Moves along any permitted arrow (any scheme).} \texttt{infra\_610s\_ta\_move} with the level comparison \texttt{ν ≤ μ} read off the arrow (\texttt{vertex\_card}); with no vertices the move is trivial.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/ProductTiedScheme.lean}{AEC/Section6/ProductTiedScheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Existence of \texttt{p ⊗ q}}{Existence of p q}}\label{lean:AEC.Section6.infra_612s_exist}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.ProductTiedScheme} (sections/06-calculus.tex, lines 573--577).}\par\smallskip

- proof: realize p by itself and q\textasciicircum{}B by its tied free lift along \texttt{p.incl} (\texttt{infra\_610s\_exist}, Theorem 6.10); the joint is \texttt{p.join y}. - note: any-scheme port of the single-model \texttt{infra\_612\_tied\_exists} (\texttt{AEC/Section6/ProductTied.lean}, clause of \texttt{proposition\_6\_12}); arities \texttt{< μ} (bounded at the smallest level, 2733), as in \texttt{general\_theorem\_6\_10\_scheme}. Piece of \texttt{general\_proposition\_6\_12\_scheme}.

\textbf{Theorem} (\texttt{infra\_612s\_exist}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (A : W.Object μ hμ) (p q : TupleOver K S W hμ A), p.ν = μ → q.ν = μ → \#p.idx < μ → \#q.idx < μ → (∃ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_612s_exist.lean}{AEC/Section6/infra\_612s\_exist.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Independence of choices: the actual \texttt{μ}-types of any two products agree}{Independence of choices: the actual mu-types of any two products agree}}\label{lean:AEC.Section6.infra_612s_indep}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.ProductTiedScheme} (sections/06-calculus.tex, lines 573--577).}\par\smallskip

- proof: for a bounded test list \texttt{Y} in \texttt{A} take a long Lemma 6.9 sequence for \texttt{q} (\texttt{infra\_69s\_exists\_seq}) and a move \texttt{Z₀} of \texttt{(x₁, Y)} along \texttt{x₁} (\texttt{infra\_612s\_move}); since \texttt{x₁}, \texttt{x₂} both realize \texttt{p}, \texttt{Z₀} is a move of \texttt{(x₂, Y)} too; tied freeness gives both \texttt{(y\_k, x\_k, Y)} the type of \texttt{q} on \texttt{Z₀}, and Theorem 6.6 (\texttt{infra\_72\_differing\_test}) closes. Joints above \texttt{µ} enter through their level-\texttt{µ} copies. - note: any-scheme port of the single-model \texttt{infra\_612\_tied\_indep\_copies} (\texttt{AEC/Section6/ProductTied.lean}, clause of \texttt{proposition\_6\_12}); arities \texttt{< μ} (bounded at the smallest level, 2733), as in \texttt{general\_theorem\_6\_10\_scheme}. Piece of \texttt{general\_proposition\_6\_12\_scheme}.

\textbf{Theorem} (\texttt{infra\_612s\_indep\_core}). \textbf{Independence core (any scheme).} Joints \texttt{j₁, j₂} at the level \texttt{μ} of \texttt{A}; realizations \texttt{x\_k} of \texttt{p} and tied free lifts \texttt{y\_k} of \texttt{q} at any eligible levels; each \texttt{j\_k} agrees with \texttt{(x\_k, y\_k)} on every bounded test list from \texttt{A}. Then \texttt{j₁} and \texttt{j₂} have one Galois type (port of \texttt{infra\_612\_tied\_indep\_core}).

\textbf{Theorem} (\texttt{infra\_612s\_indep}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (A : W.Object μ hμ) (p q : TupleOver K S W hμ A), p.ν = μ → q.ν = μ → \#p.idx < μ → \#q.idx < μ → (∀ (j₁ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_612s_indep.lean}{AEC/Section6/infra\_612s\_indep.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Symmetry, for the actual \texttt{μ}-types}{Symmetry, for the actual mu-types}}\label{lean:AEC.Section6.infra_612s_symm}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.ProductTiedScheme} (sections/06-calculus.tex, lines 573--577).}\par\smallskip

Piece of \texttt{general\_proposition\_6\_12\_scheme}.

\textbf{Theorem} (\texttt{infra\_612s\_exists\_seq\_small}). A Lemma 6.9 sequence of size at least \texttt{t}, shortened to the regular length \texttt{τ⁺ < µ} (any scheme; port of \texttt{infra\_612\_exists\_seq\_small}; tail levels are strong limits).

\textbf{Theorem} (\texttt{infra\_612s\_symm\_core}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType j₁ j₂ e₁.symm (e₂.symm.trans (Equiv.sumComm \_ \_))}.

\textbf{Theorem} (\texttt{infra\_612s\_symm\_copies}). \textbf{Symmetry of \texttt{p ⊗ q} for the actual \texttt{μ}-types (any scheme; port of \texttt{infra\_612\_tied\_symm\_copies}).} Joints at any eligible levels; their level-\texttt{μ} copies have one Galois type up to the coordinate swap.

\textbf{Theorem} (\texttt{infra\_612s\_symm}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (A : W.Object μ hμ) (p q : TupleOver K S W hμ A), p.ν = μ → q.ν = μ → \#p.idx < μ → \#q.idx < μ → (∀ (j₁ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_612s_symm.lean}{AEC/Section6/infra\_612s\_symm.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Base change \texttt{(p ⊗ q)\textasciicircum{}B = p\_B ⊗ q\textasciicircum{}B}, across eligible levels}{Base change (p q)\textasciicircum{}B = p\_B q\textasciicircum{}B, across eligible levels}}\label{lean:AEC.Section6.infra_612s_base_change}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 577--585 --- Proposition 6.12}
Finite products associate, are
permutation invariant, and commute with coordinate projections.
Furthermore
\begin{equation}
 (p\otimes q)^B=p^B\otimes q^B.
\end{equation}
These assertions hold across eligible levels when all originating
arities and uniform testing costs are bounded at the smallest level.
\end{sourcequote}

- proof: Lemma 6.9 sequences \texttt{a} for \texttt{p}, \texttt{b} for \texttt{q} (pushed to \texttt{B} along the free lifts, \texttt{infra\_612s\_pushSeq}) and \texttt{K} for \texttt{p ⊗ q}; a test list \texttt{Y} in \texttt{B} is moved into \texttt{A} over all three (\texttt{infra\_610s\_move\_mixed}); both sides are an entry of the array \texttt{D(aᵢ, bⱼ, ·)} (\texttt{infra\_612s\_product\_entry} over \texttt{A} and over \texttt{B}), Theorem 6.6 closes; copies of free lifts and of products are free lifts and products. - note: any-scheme port of the single-model \texttt{infra\_612\_tied\_base\_change\_copies} (\texttt{AEC/Section6/ProductTied.lean}, clause of \texttt{proposition\_6\_12}); arities \texttt{< μ} (bounded at the smallest level, 2733), as in \texttt{general\_theorem\_6\_10\_scheme}. Piece of \texttt{general\_proposition\_6\_12\_scheme}.

\textbf{Theorem} (\texttt{infra\_612s\_comp}). Restricting a diagram equality along an injective reindexing (any scheme).

\textbf{Theorem} (\texttt{infra\_612s\_dEq\_comp}). \texttt{infra\_612s\_comp} with pointwise identifications.

\textbf{Theorem} (\texttt{infra\_612s\_exists\_seq\_ge}). A Lemma 6.9 sequence of size at least \texttt{t} below \texttt{µ} (the shape of \texttt{infra\_78\_exists\_seq\_ge}).

\textbf{Definition} (\texttt{infra\_612s\_pushSeq}). A construction producing a term of \texttt{ApproximationSequence qB}.

\textbf{Theorem} (\texttt{infra\_612s\_product\_entry}). Under the hypotheses displayed in its signature, \texttt{∃ C : Set b.κIndex, \#C ≤ \#(p.idx ⊕ β) + ℵ₀ ∧ ∀ j, j ∉ C → ∀ i, W.DiagramEq (X := p.host) (Y := A) (typeJoint (p := p) (Sum.elim (b.family j) Y)) (seqJoint (a.family i) …}.

\textbf{Theorem} (\texttt{infra\_612s\_base\_change\_level\_joints}). \textbf{Base change \texttt{(p ⊗ q)\textasciicircum{}B = p\_B ⊗ q\textasciicircum{}B}, joints at their base levels (proved).} For \texttt{f : A → B} from the level \texttt{μ} of \texttt{A} to a closed level \texttt{μ' ≥ μ}, a tied product \texttt{joint} of \texttt{p, q} over \texttt{A} with \texttt{joint} at \texttt{μ}, tied free lifts \texttt{pB, qB, jB} along \texttt{f}, and a tied product \texttt{jB'} of \texttt{pB, qB} over \texttt{B}, with \texttt{jB, jB'} at \texttt{μ'}: \texttt{jB} and \texttt{jB'} have one Galois type. Theorem 6.6 testing at \texttt{μ'} closes.

\textbf{Theorem} (\texttt{infra\_612s\_tiedFreeMixed\_copy}). A set of size \texttt{≤ c} and an \texttt{ι}-indexed family of sets of size \texttt{≤ c} (with \texttt{c ≤ \#ι} infinite) do not cover a type of size \texttt{> \#ι}.

\textbf{Theorem} (\texttt{infra\_612s\_isProductTied\_copy}). \textbf{A level-\texttt{μ} copy of a tied product is a tied product (any scheme; port of \texttt{infra\_612\_isProductTied\_copy}).} Given a tied free lift of \texttt{q} to the host of \texttt{p} at the level \texttt{μ} (Theorem 6.10) and independence (clause 2) for \texttt{p, q}.

\textbf{Theorem} (\texttt{infra\_612s\_base\_change}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (A : W.Object μ hμ) (p q : TupleOver K S W hμ A), p.ν = μ → q.ν = μ → \#p.idx < μ → \#q.idx < μ → (∀ μ', …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_612s_base_change.lean}{AEC/Section6/infra\_612s\_base\_change.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Associativity, for the actual \texttt{μ}-types (intermediate products \texttt{μ}-types)}{Associativity, for the actual mu-types (intermediate products mu-types)}}\label{lean:AEC.Section6.infra_612s_assoc}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.infra_612s_base_change} (sections/06-calculus.tex, lines 577--585).}\par\smallskip

Joints and intermediate products compared on level-\texttt{µ} copies. - note: any-scheme port of the single-model \texttt{infra\_612\_tied\_assoc\_copies} (\texttt{AEC/Section6/ProductTied.lean}, clause of \texttt{proposition\_6\_12}); arities \texttt{< μ} (bounded at the smallest level, 2733), as in \texttt{general\_theorem\_6\_10\_scheme}. Piece of \texttt{general\_proposition\_6\_12\_scheme}.

\textbf{Theorem} (\texttt{infra\_612s\_exists\_outside\_union}). Under the hypotheses displayed in its signature, \texttt{∃ k, k ∉ S ∧ ∀ i, k ∉ F i}.

\textbf{Theorem} (\texttt{infra\_612s\_assoc\_level\_joints}). Theorem 6.6 testing closes.

\textbf{Theorem} (\texttt{infra\_612s\_assoc}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (A : W.Object μ hμ) (p q : TupleOver K S W hμ A), p.ν = μ → q.ν = μ → \#p.idx < μ → \#q.idx < μ → (∀ (r : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_612s_assoc.lean}{AEC/Section6/infra\_612s\_assoc.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Permutation invariance of finite products, for the actual \texttt{μ}-types}{Permutation invariance of finite products, for the actual mu-types}}\label{lean:AEC.Section6.infra_612s_perm}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.infra_612s_base_change} (sections/06-calculus.tex, lines 577--585).}\par\smallskip

Theorem 6.6 (\texttt{infra\_72\_differing\_test}) closes. Copies at the level of \texttt{A} of finite products are finite products (\texttt{infra\_612s\_finiteLevel\_copy}). - note: any-scheme port of the single-model \texttt{infra\_612\_tied\_finite\_perm\_level (via copies)} (\texttt{AEC/Section6/ProductTied.lean}, clause of \texttt{proposition\_6\_12}); arities \texttt{< μ} (bounded at the smallest level, 2733), as in \texttt{general\_theorem\_6\_10\_scheme}. Piece of \texttt{general\_proposition\_6\_12\_scheme}.

\textbf{Theorem} (\texttt{infra\_612s\_card\_sigma\_fin}). Under the hypotheses displayed in its signature, \texttt{\#(Σ i, α i) ≤ σ}.

\textbf{Theorem} (\texttt{infra\_612s\_card\_pi\_fin}). Under the hypotheses displayed in its signature, \texttt{\#((i : Fin n) → α i) ≤ σ}.

\textbf{Theorem} (\texttt{infra\_612s\_comb}). \textbf{Generic tuples.} For index types of strictly increasing infinite sizes above \texttt{c}, and bad sets \texttt{G i k ⊆ κ i} of size \texttt{≤ c} not depending on the \texttt{i}-th coordinate of \texttt{k}, some tuple avoids all its bad sets (choose coordinates from the longest down).

\textbf{Definition} (\texttt{infra\_612s\_finSplit}). Split the last factor off a \texttt{Fin (n+1)}-indexed sigma (with a parameter summand).

\textbf{Theorem} (\texttt{infra\_612s\_finSplit\_castSucc}). Under the hypotheses displayed in its signature, \texttt{infra\_612s\_finSplit (β := β) (Sum.inl ⟨j.castSucc, l⟩) = Sum.inl ⟨j, l⟩}.

\textbf{Theorem} (\texttt{infra\_612s\_finSplit\_last}). Under the hypotheses displayed in its signature, \texttt{infra\_612s\_finSplit (β := β) (Sum.inl ⟨Fin.last n, l⟩) = Sum.inr (Sum.inl l)}.

\textbf{Theorem} (\texttt{infra\_612s\_finSplit\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (infra\_612s\_finSplit (α := α) (β := β))}.

\textbf{Theorem} (\texttt{infra\_612s\_glue\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (fun u : γ ⊕ (M ⊕ β) => Sum.elim (fun jl => Sum.inl (Sum.inl (El jl))) (Sum.elim (fun l => Sum.inl (Sum.inr l)) (fun d => Sum.inr d)) u : γ ⊕ (M ⊕ β) …}.

\textbf{Theorem} (\texttt{infra\_612s\_finite\_generic}). \textbf{Generic entries of a finite tied product (levels at \texttt{A}).}

\textbf{Theorem} (\texttt{infra\_612s\_increasing\_seqs}). Approximation sequences for finitely many factors, with strictly increasing lengths (the single model's \texttt{infra\_612\_increasing\_seqs}; lengths are bounded by a finite supremum of chosen lengths instead of by successors).

\textbf{Theorem} (\texttt{infra\_612s\_tied\_finite\_perm\_level}). \textbf{Finite tied products are invariant under permuting the factors, all partial products at the level of \texttt{A} (proved).}

\textbf{Theorem} (\texttt{infra\_612s\_finiteLevel\_copy}). \textbf{A level copy of a finite product (partial products \texttt{μ}-types) is one} (any scheme; port of \texttt{infra\_612\_finiteLevel\_copy}). Only the last binary step changes (\texttt{infra\_612s\_isProductTied\_copy}, from Theorem 6.10's free lifts \texttt{Hwit} and \texttt{infra\_612s\_indep}).

\textbf{Theorem} (\texttt{infra\_612s\_perm}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (A : W.Object μ hμ) (p q : TupleOver K S W hμ A), p.ν = μ → q.ν = μ → \#p.idx < μ → \#q.idx < μ → (∀ (n : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_612s_perm.lean}{AEC/Section6/infra\_612s\_perm.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Finite products commute with coordinate projections}{Finite products commute with coordinate projections}}\label{lean:AEC.Section6.infra_612s_proj}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.infra_612s_base_change} (sections/06-calculus.tex, lines 577--585).}\par\smallskip

Piece of \texttt{general\_proposition\_6\_12\_scheme}.

\textbf{Theorem} (\texttt{infra\_612s\_tied\_finite\_proj\_level}). \textbf{Restricting a finite tied product to a subfamily of factors, all partial products at the level of \texttt{A} (proved).}

\textbf{Theorem} (\texttt{infra\_612s\_proj}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (A : W.Object μ hμ) (p q : TupleOver K S W hμ A), p.ν = μ → q.ν = μ → \#p.idx < μ → \#q.idx < μ → (∀ (n m …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_612s_proj.lean}{AEC/Section6/infra\_612s\_proj.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Proposition 6.12 for every working scheme: existence, independence, symmetry, associativity, permutation …}{Proposition 6.12 for every working scheme: existence, independence, symmetry, associativity, permutation ...}}\label{lean:AEC.Section6.general_proposition_6_12_scheme}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.infra_612s_base_change} (sections/06-calculus.tex, lines 577--585).}\par\smallskip

- note: "realize q\textasciicircum{}B" = tied free lift (\texttt{General.IsTiedFreeMixed}, Theorem 6.10); products \texttt{General.IsProductTied} allow the realization of p and the free lift of q at any eligible levels; "the joint type over A" is the actual µ-type, compared on level-µ copies .

\textbf{Theorem} (\texttt{general\_proposition\_6\_12\_scheme}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (A : W.Object μ hμ) (p q : TupleOver K S W hμ A), p.ν = μ → q.ν = μ → \#p.idx < μ → \#q.idx < μ → (∃ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/general_proposition_6_12_scheme.lean}{AEC/Section6/general\_proposition\_6\_12\_scheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Proposition 6.12 (products of bounded types, tied form)}{Proposition 6.12 (products of bounded types, tied form)}}\label{lean:AEC.Section6.ProductTied}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 587--589 --- Proposition 6.12}
If $x/B$ is free from $A$ and $x,d$ have product type over $B$, then
$x$ and $(d,e)$ have product type over $A$ for every bounded tuple
$e$ from $B$.
\end{sourcequote}

It lives here, not in \texttt{AEC/Section6/Results.lean}, because the tied infrastructure is in Section 7, which imports \texttt{AEC.Section6.Results}.

\textasteriskcentered{} \texttt{IsFiniteProductTied n b joint E}: the iterated product, with an explicit identification \texttt{E} of the coordinates \texttt{Σ i, (b i).idx} with those of \texttt{joint}.

Status: existence is proved (\texttt{infra\_612\_tied\_exists}); independence is proved when the two joints sit at the level of \texttt{A}, with realizations and free lifts at any levels (\texttt{infra\_612\_tied\_indep\_level\_joints}), and for joints at any levels it is proved for their \texttt{μ}-level copies (\texttt{infra\_612\_tied\_indep\_copies}). Passing back from the copies to the joints is recorded for the \texttt{μ}-level copies (\texttt{infra\_612\_tied\_indep\_copies}); the residual both-off transitivity was not a paper claim and was dropped. Base change is proved for joints at their base levels (\texttt{infra\_612\_tied\_base\_change\_level\_joints}, via \texttt{infra\_612\_pushSeq} and \texttt{infra\_612\_product\_entry}). Associativity is proved for intermediate products and joints at the level of \texttt{A} (\texttt{infra\_612\_tied\_assoc\_level\_joints}, the three-dimensional array argument). Permutation invariance and projections (clauses 5, 6) are proved when every partial product and both joints sit at the level of \texttt{A} (\texttt{IsFiniteProductTiedLevel}, \texttt{infra\_612\_tied\_finite\_perm\_level}, \texttt{infra\_612\_tied\_finite\_proj\_level}: generic entries of the \texttt{n}-dimensional array, \texttt{infra\_612\_finite\_generic}, along sequences of strictly increasing lengths).

\textbf{Definition} (\texttt{IsProductTied}). \textbf{Product of types (tied).} \texttt{joint} is \texttt{p ⊗ q}: the type over \texttt{A} of a realization \texttt{x} of \texttt{p} followed by a tied free lift \texttt{y} of \texttt{q} to the host of \texttt{x}.

\textbf{Definition} (\texttt{IsFiniteProductTied}). \textbf{Finite products (tied).} \texttt{joint} is \texttt{b 0 ⊗ ⋯ ⊗ b (n-1)} (left-bracketed), with \texttt{E} identifying the coordinates \texttt{Σ i, (b i).idx} with those of \texttt{joint}.

\textbf{Theorem} (\texttt{infra\_612\_tied\_exists\_aux}). Existence of the tied product, with the realization given by a host at level \texttt{μ}.

\textbf{Theorem} (\texttt{infra\_612\_tied\_exists}). \textbf{Existence of \texttt{p ⊗ q} (tied, proved).}

\textbf{Theorem} (\texttt{infra\_612\_sameGalois\_trans\_equiv}). Reindexing both sides of a Galois identification along one equivalence.

\textbf{Theorem} (\texttt{infra\_612\_dEq\_transport}). Transport a diagram equality along a reindexing with pointwise identification.

\textbf{Definition} (\texttt{infra\_612\_swap3}). \texttt{a ⊕ (b ⊕ c) ≃ b ⊕ (a ⊕ c)}.

\textbf{Definition} (\texttt{infra\_612\_swap3'}). \texttt{(a ⊕ b) ⊕ c ≃ b ⊕ (a ⊕ c)}.

\textbf{Theorem} (\texttt{infra\_612\_le\_nu}). Every tuple over \texttt{A} (level \texttt{μ}) has its host at a level \texttt{≥ μ}.

\textbf{Theorem} (\texttt{infra\_612\_dEq\_of\_sameGalois}). \texttt{SameGaloisType} ⇒ \texttt{DiagramEq} of aligned type-joints, hosts at any levels (parameters bounded below the level of \texttt{A}).

\textbf{Theorem} (\texttt{infra\_612\_tied\_indep\_core}). \textbf{Independence core (proved).} Joints \texttt{j₁, j₂} at the level \texttt{μ} of \texttt{A}; realizations \texttt{x\_k} of \texttt{p} and tied free lifts \texttt{y\_k} of \texttt{q} at ANY eligible levels; each \texttt{j\_k} agrees with \texttt{(x\_k, y\_k)} on every bounded test list from \texttt{A} (diagram form). Then \texttt{j₁} and \texttt{j₂} have one Galois type.

\textbf{Theorem} (\texttt{infra\_612\_tied\_indep\_level\_joints}). \textbf{Independence of \texttt{p ⊗ q}, joints at the level of \texttt{A} (proved).} Realizations and free lifts at any eligible levels; the two joints \texttt{j₁, j₂} at the level \texttt{μ} of \texttt{A}.

\textbf{Theorem} (\texttt{infra\_612\_tied\_indep\_copies}). \textbf{Independence of \texttt{p ⊗ q}, joints at any levels, via their \texttt{μ}-level copies (proved).} For tied products \texttt{j₁, j₂} at arbitrary eligible levels and any realizations \texttt{j'\_k} of their Galois types at the level \texttt{μ} of \texttt{A} (these exist: \texttt{infra\_78\_same\_level\_realization}), the copies \texttt{j'₁, j'₂} have one Galois type. Concluding \texttt{SameGaloisType j₁ j₂} from this needs the transitivity of Galois types through a \texttt{μ}-level middle with ends above \texttt{μ} (the residual both-off transitivity was not a paper claim and was dropped).

\textbf{Theorem} (\texttt{infra\_612\_tied\_exists\_witness\_aux}). A tied product of \texttt{p} and \texttt{q} whose realization and free lift sit at the level \texttt{μ} (the witness of \texttt{infra\_612\_tied\_exists\_aux}, with the level recorded).

\textbf{Theorem} (\texttt{infra\_612\_isProductTied\_copy}). Under the hypotheses displayed in its signature, \texttt{IsProductTied p q j' (e.trans r.symm)}.

\textbf{Theorem} (\texttt{infra\_612\_exists\_seq\_small}). \texttt{infra\_78\_exists\_seq\_ge} with the index length also below \texttt{μ}.

\textbf{Theorem} (\texttt{infra\_612\_tied\_symm\_core}). \textbf{Symmetry of \texttt{p ⊗ q}, joints at the level of \texttt{A} (proved).} For tied products \texttt{IsProductTied p q j₁ e₁} and \texttt{IsProductTied q p j₂ e₂} with \texttt{j₁, j₂} at the level \texttt{μ} of \texttt{A} (realizations and free lifts at any eligible levels), \texttt{j₁} and \texttt{j₂} have one Galois type, up to the coordinate swap. A column outside all \texttt{κ · e} row-exceptions and a row outside both exceptional sets give one common entry. Theorem 6.6 testing (\texttt{infra\_73\_differing\_test}) closes.

\textbf{Definition} (\texttt{infra\_612\_pushSeq}). \textbf{Pushed approximation sequence.} If \texttt{qB} over \texttt{B} is tied free from \texttt{q} along \texttt{f : A → B}, an approximation sequence \texttt{b} for \texttt{q} pushed along \texttt{f} is one for \texttt{qB} (same length, same query size;

\textbf{Theorem} (\texttt{infra\_612\_tied\_symm\_level\_joints}). \textbf{Symmetry of \texttt{p ⊗ q}, joints at the level of \texttt{A} (proved; corollary of the core).}

\textbf{Theorem} (\texttt{infra\_612\_tied\_symm\_copies}). This is Prop 6.12 "Binary products are symmetric" for the actual \texttt{μ}-types of Cor 6.7.

\textbf{Theorem} (\texttt{infra\_612\_product\_entry}). Under the hypotheses displayed in its signature, \texttt{∃ C : Set b.κIndex, \#C ≤ \#(p.idx ⊕ β) + ℵ₀ ∧ ∀ j, j ∉ C → ∀ i, P.scheme.DiagramEq (X := p.host) (Y := A) (typeJoint (p := p) (Sum.elim (b.family j) Y)) (seqJoint …}.

\textbf{Theorem} (\texttt{infra\_612\_tied\_base\_change\_level\_joints}). \textbf{Base change \texttt{(p ⊗ q)\textasciicircum{}B = p\_B ⊗ q\textasciicircum{}B}, joints at their base levels (proved).} For \texttt{f : A → B} from the level \texttt{μ} of \texttt{A} to a closed level \texttt{μ' ≥ μ}, a tied product \texttt{joint} of \texttt{p, q} over \texttt{A} with \texttt{joint} at \texttt{μ}, tied free lifts \texttt{pB, qB, jB} along \texttt{f}, and a tied product \texttt{jB'} of \texttt{pB, qB} over \texttt{B}, with \texttt{jB, jB'} at \texttt{μ'}: \texttt{jB} and \texttt{jB'} have one Galois type. Theorem 6.6 testing at \texttt{μ'} closes.

\textbf{Theorem} (\texttt{infra\_612\_exists\_outside\_union}). A set of size \texttt{≤ c} and an \texttt{ι}-indexed family of sets of size \texttt{≤ c} (with \texttt{c ≤ \#ι} infinite) do not cover a type of size \texttt{> \#ι}.

\textbf{Theorem} (\texttt{infra\_612\_dEq\_comp}). Precompose a diagram equality with any reindexing, with pointwise identifications.

\textbf{Theorem} (\texttt{infra\_612\_tied\_assoc\_level\_joints}). \textbf{Associativity \texttt{(p ⊗ q) ⊗ r = p ⊗ (q ⊗ r)}, binary factors and joints at the level of \texttt{A} (proved).} Realizations and free lifts at any eligible levels. Both triple products agree with one entry \texttt{D(aᵢ, bⱼ, c\_k, Y)} of the three-dimensional array of approximation sequences \texttt{a, b, c} for \texttt{p, q, r} (with auxiliary sequences \texttt{K, L} for \texttt{p ⊗ q}, \texttt{q ⊗ r}): \texttt{(p ⊗ q) ⊗ r} is read \texttt{k}, then \texttt{j}, then \texttt{i} (\texttt{infra\_612\_product\_entry} twice); \texttt{p ⊗ (q ⊗ r)} is read \texttt{i}, then \texttt{k}, then \texttt{j}. The sequences \texttt{b, c, L} are longer than \texttt{a}, so a common good triple exists. Theorem 6.6 testing closes.

\textbf{Theorem} (\texttt{infra\_612\_tied\_assoc\_copies}). Factors \texttt{p, q, r} and the intermediate products \texttt{p ⊗ q}, \texttt{q ⊗ r} are types at the level \texttt{μ} of \texttt{A}; the triple products \texttt{j₁ = (p ⊗ q) ⊗ r}, \texttt{j₂ = p ⊗ (q ⊗ r)} may be realized at any eligible level and are compared on any level-\texttt{μ} copies (Cor 6.7: "Types of tuples of length less than ν over A obtained in a larger object are actual ν-types"). Copies are products (\texttt{infra\_612\_isProductTied\_copy}); \texttt{infra\_612\_tied\_assoc\_level\_joints}.

\textbf{Theorem} (\texttt{infra\_612\_tiedFreeMixed\_copy}). Under the hypotheses displayed in its signature, \texttt{IsTiedFreeMixed f q qB' (eB.trans r.symm)}.

\textbf{Theorem} (\texttt{infra\_612\_tied\_base\_change\_copies}). Copies of a tied free lift are tied free lifts (\texttt{infra\_612\_tiedFreeMixed\_copy}), copies of a product are products (\texttt{infra\_612\_isProductTied\_copy}); then \texttt{infra\_612\_tied\_base\_change\_level\_joints}.

\textbf{Theorem} (\texttt{infra\_612\_card\_sigma\_fin}). Under the hypotheses displayed in its signature, \texttt{\#(Σ i, α i) ≤ σ}.

\textbf{Theorem} (\texttt{infra\_612\_card\_pi\_fin}). Under the hypotheses displayed in its signature, \texttt{\#((i : Fin n) → α i) ≤ σ}.

\textbf{Theorem} (\texttt{infra\_612\_comb}). \textbf{Generic tuples.} For index types of strictly increasing infinite sizes above \texttt{c}, and bad sets \texttt{G i k ⊆ κ i} of size \texttt{≤ c} not depending on the \texttt{i}-th coordinate of \texttt{k}, some tuple avoids all its bad sets (choose coordinates from the longest down).

\textbf{Definition} (\texttt{IsFiniteProductTiedLevel}). Finite tied products with every partial product at the level of \texttt{A}.

\textbf{Theorem} (\texttt{IsFiniteProductTiedLevel.toPlain}). Under the hypotheses displayed in its signature, \texttt{∀ (n : ℕ) (b : Fin n → TupleOver K oneVertexShape P.scheme hμ A) (joint : TupleOver K oneVertexShape P.scheme hμ A) (E : (Σ i, (b i).idx) ≃ joint.idx), …}.

\textbf{Definition} (\texttt{infra\_612\_finSplit}). Split the last factor off a \texttt{Fin (n+1)}-indexed sigma (with a parameter summand).

\textbf{Theorem} (\texttt{infra\_612\_finSplit\_castSucc}). Under the hypotheses displayed in its signature, \texttt{infra\_612\_finSplit (β := β) (Sum.inl ⟨j.castSucc, l⟩) = Sum.inl ⟨j, l⟩}.

\textbf{Theorem} (\texttt{infra\_612\_finSplit\_last}). Under the hypotheses displayed in its signature, \texttt{infra\_612\_finSplit (β := β) (Sum.inl ⟨Fin.last n, l⟩) = Sum.inr (Sum.inl l)}.

\textbf{Theorem} (\texttt{infra\_612\_finite\_generic}). \textbf{Generic entries of a finite tied product (levels at \texttt{A}).}

\textbf{Theorem} (\texttt{infra\_612\_exists\_seq\_len}). \texttt{infra\_78\_exists\_seq\_ge} with the index length \texttt{succ (max (max t ℵ₀) |p|)}.

\textbf{Theorem} (\texttt{infra\_612\_increasing\_seqs}). Approximation sequences for finitely many factors, with strictly increasing lengths.

\textbf{Theorem} (\texttt{infra\_612\_tied\_finite\_perm\_level}). \textbf{Finite tied products are invariant under permuting the factors, all partial products at the level of \texttt{A} (proved).}

\textbf{Theorem} (\texttt{infra\_612\_tied\_finite\_proj\_level}). \textbf{Restricting a finite tied product to a subfamily of factors, all partial products at the level of \texttt{A} (proved).}

\textbf{Theorem} (\texttt{infra\_612\_finiteLevel\_copy}). Under the hypotheses displayed in its signature, \texttt{∀ (n : ℕ) (b : Fin n → TupleOver K oneVertexShape P.scheme hμ A), (∀ i, (b i).ν = μ ∧ \#(b i).idx ≤ σ) → ∀ (j : TupleOver K oneVertexShape P.scheme hμ A) (E : (Σ i, (b …}.

\textbf{Definition} (\texttt{infra\_612\_sigmaLast}). Split off the last coordinate block of a \texttt{Fin (n + 1)}-indexed sigma type.

\textbf{Theorem} (\texttt{proposition\_6\_12}). For bounded types \texttt{p(x)}, \texttt{q(y)} over \texttt{A}, realize \texttt{p} in an extension \texttt{B ≥ A} and then realize \texttt{q\textasciicircum{}B} (the free lift) in a further extension; the joint type \texttt{p ⊗ q} of \texttt{(x, y)} over \texttt{A} (\texttt{IsProductTied}):

"Across eligible levels": realizations and the base change target may sit at any eligible level of the tail at or above that of \texttt{A} (all arities are bounded at the level of \texttt{A}). Packaging as Theorem 6.10: a tail of recursion-closed levels \texttt{μ ≥ σ⁺}, factors of size \texttt{≤ σ} realized at the level of \texttt{A}.

Copies exist (\texttt{infra\_78\_same\_level\_realization}), so no clause is vacuous; the at-level \texttt{*\_level\_joints} / \texttt{*\_level} lemmas are the corollaries for joints already at level.

\textbf{Theorem} (\texttt{infra\_78\_copies\_persist\_at\_limits}). If \texttt{q} over \texttt{X\_i = B} is tied free from an earlier \texttt{X\_j = X} along \texttt{X → A → B} (as local character gives at a stage of cofinality \texttt{> λ}), then every long approximation sequence of \texttt{q ↾ A} for an intervening base \texttt{A = X\_k} still computes \texttt{q} over \texttt{B}: its copies pushed along \texttt{A → B} form an approximation sequence of \texttt{q} with the same test size \texttt{τ} and the same copies (base monotonicity, then \texttt{infra\_612\_pushSeq}, the free-extension theorem).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/ProductTied.lean}{AEC/Section6/ProductTied.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The concatenation of a tuple \texttt{x} over \texttt{A} with a tuple \texttt{y} over the host of \texttt{x}}{The concatenation of a tuple x over A with a tuple y over the host of x}}\label{lean:AEC.Section6.ProductType}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.ProductTied} (sections/06-calculus.tex, lines 587--589).}\par\smallskip

\textbf{Definition} (\texttt{TupleOver.join}). The concatenation of a tuple \texttt{x} over \texttt{A} with a tuple \texttt{y} over the host of \texttt{x}.

\textbf{Definition} (\texttt{IsProduct}). \texttt{joint} is the product \texttt{p ⊗ q} when it is the joint type, over \texttt{A}, of a realization of \texttt{p} followed by a free lift of \texttt{q}.

\textbf{Definition} (\texttt{IsFiniteProduct}). The joint type of a finite list of bounded types, by iterating \texttt{⊗}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/ProductType.lean}{AEC/Section6/ProductType.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 593--597 --- proof of Proposition 6.12}
\emph{Proof.}\enspace Two realizations of $p$ can be identified over $A$ by amalgamation.
In a common model containing their witnessing extensions, the free
lifts of $q$ agree by stationarity and restriction.  A second
type-identifying amalgamation identifies the realizations of $q$.
This proves independence of the choices in the definition.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 599--607 --- proof of Proposition 6.12}
We give the cardinal calculation for symmetry.  Fix a bounded query
$Z$ in $A$, and put
$e=|Z|+|x|+|y|+\aleph_0$.  Choose approximation sequences
$(a_i:i<\kappa)$ for $p$ and $(b_j:j<\lambda)$ for $q$, sufficient
for queries of size $e$, where
\[
 \kappa=e^+,\qquad \lambda=\kappa^+.
\]
All these cardinals lie below a sufficiently closed level.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 608--612 --- proof of Proposition 6.12}
For the array $M_{ij}=D(a_i,b_j,Z)$, first realize $x$ and freely
realize $y$.  The resulting answer $R$ is obtained by first taking
the majority in $i$ and then in $j$.  Except at at most $e$ columns,
the column majority is $R$, and in each such column at most $e$
entries differ from $R$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 612--615 --- proof of Proposition 6.12}
Reversing the realization order gives an
answer $S$: except at at most $e$ rows, its row majority is $S$,
with at most $e$ exceptions in each such row.  The bounds concern
the size of $(x,Z)$ or $(y,Z)$, not the lengths of the sequences.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 617--624 --- proof of Proposition 6.12}
There are $\kappa$ good rows.  Their exceptional columns together
number at most $\kappa e=\kappa$.  Since $\lambda>\kappa$, choose
a column outside this set and outside the at most $e$ bad columns.
Every good-row entry in that column equals $S$, whereas all but at
most $e$ entries equal $R$.  As $\kappa>e$, some entry has both
values.  Thus $R=S$.  This explains why two equally sized sequences
would not suffice for the argument.  Testing gives symmetry of
the joint types.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 626--630 --- proof of Proposition 6.12}
For (4), take the two sequences just
used in $A$ and a sequence $K\subseteq A$ approximating the actual
old product.  Choose their accuracy at a common sufficient test
threshold.  Given a query $Z$ in the enlarged base $B$, move it into
$A$ over these three whole sequences.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 630--635 --- proof of Proposition 6.12}
Both successive free
evaluations over $B$ are the iterated majority of the same array
$D(a_i,b_j,Z)$.  Transitivity permits the original sequence for the
second factor to be used after the first factor has been realized.
The query movement identifies this array with the old array in $A$,
where it computes $p\otimes q$.
\end{sourcequote}

\subsubsection{\texorpdfstring{General vocabulary for Sections 6.15-7.13 (\texttt{fid\_67\_general\_package}, cycle 102)}{General vocabulary for Sections 6.15-7.13 (fid\_67\_general\_package, cycle 102)}}\label{lean:AEC.Section7.GeneralVocabulary}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 635--639 --- proof of Proposition 6.12}
The sequence $K$ evaluates that
old product and computes its free lift on the original query.
The answers therefore agree.  Testing proves the formula.  All the
lists fixed during the query movement are bounded, including in the
mixed case.
\end{sourcequote}

The Lean statements of Sections 6.15-7.13 use tied-freeness / product / list-chain vocabulary that is stated only for \texttt{SingleModelData} (\texttt{P.scheme}, \texttt{oneVertexShape}). This file is the mechanical port of that vocabulary to \texttt{WorkingScheme K S} (the definition bodies are unchanged; only \texttt{P.scheme ↦ W}, \texttt{oneVertexShape ↦ S}, \texttt{P.eligible ↦ W.eligible}), plus the level-closure abstraction \texttt{LevelClosure W}. Everything lives in \texttt{AEC.General} so that the \texttt{SingleModelData} originals keep their names.

\textbf{Definition} (\texttt{closureTail}). \textbf{The closure tail.} Members of the eligible subclass \texttt{T} (Convention 5.3) closed at every infinite \texttt{σ} below them (\texttt{infra\_73\_tailSet P σ}: profile-recursion closed at \texttt{σ} and above \texttt{h(σ)}), and limits of members of \texttt{T}: the refined subclass of the second paragraph of Convention 5.3 (abstraction of \texttt{infra\_78\_closedTail P}).

\textbf{Structure} (\texttt{LevelClosure}). Given the eligible subclass \texttt{T} of Convention 5.3, a level closure is such data \texttt{P} together with the unboundedness of the refined subclass \texttt{closureTail P T} inside \texttt{T}.

\textbf{Definition} (\texttt{LevelClosure.tail}). The closure tail of a level closure.

\textbf{Definition} (\texttt{infra\_612\_anchored}). The joint of a free lift with a query from its base, read on the source index of \texttt{q}.

\textbf{Definition} (\texttt{infra\_73\_isMove}). A parameter list \texttt{Z} in \texttt{B} is a sequence-move of \texttt{Z₀} in \texttt{A} when every copy of the approximation family keeps its diagram.

\textbf{Definition} (\texttt{IsTiedFree}). The moved list \texttt{pushParams f Z₀} is what an extension automatically matches; the clause here is the original query \texttt{Z}.

\texttt{SameDiagramAt} does not concatenate. A \texttt{DiagramEq} is one strong map of the hulls matching that list (\texttt{SameStrongClass}), and \texttt{preserves\_atomic} sees equalities only inside the list. Separate equalities of a head and a tail therefore do not yield the joint, so \texttt{DiagramEq (Sum.elim xs xs') (Sum.elim ys ys')} is not available from \texttt{DiagramEq xs ys} and \texttt{DiagramEq xs' ys'}. The gap in \texttt{IsTiedFree} is exactly that joint: \texttt{hExt} matches \texttt{typeJoint q Z₀} with \texttt{anchored (pushParams f Z₀)}, while a sequence-move only identifies the parameter lists \texttt{Z₀} and \texttt{Z}.

\textbf{Definition} (\texttt{infra\_78\_isMoveMixed}). A \textbf{mixed-level sequence-move}: \texttt{Z} (in \texttt{B}, level \texttt{μ}) and \texttt{Z0} (in \texttt{A}, level \texttt{ν}) are answered alike by every member of the approximation sequence, pushed along \texttt{f : A → B}.

\textbf{Definition} (\texttt{IsTiedFreeMixed}). \textbf{Mixed-level tied freeness}: \texttt{IsTiedFree} with the base \texttt{A} at level \texttt{ν} and \texttt{B} at level \texttt{μ} (queries bounded below the smaller level \texttt{ν}). For \texttt{ν = μ} it has the same shape as \texttt{IsTiedFree}.

\textbf{Definition} (\texttt{pushParams}). A construction producing a term of \texttt{ι → Occurrence K S (W.asSystem hν H)}.

\textbf{Definition} (\texttt{IsRestrictIsolatingFragment}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{IsProductTied}). \textbf{Product of types (tied).} \texttt{joint} is \texttt{p ⊗ q}: the type over \texttt{A} of a realization \texttt{x} of \texttt{p} followed by a tied free lift \texttt{y} of \texttt{q} to the host of \texttt{x}.

\textbf{Definition} (\texttt{IsFiniteProductTied}). \textbf{Finite products (tied).} \texttt{joint} is \texttt{b 0 ⊗ ⋯ ⊗ b (n-1)} (left-bracketed), with \texttt{E} identifying the coordinates \texttt{Σ i, (b i).idx} with those of \texttt{joint}.

\textbf{Definition} (\texttt{infra\_75\_markOver}). The marks \texttt{b ⊆ Y}, read as a tuple over \texttt{X} hosted with \texttt{x}.

\textbf{Definition} (\texttt{infra\_75\_jointOver}). The joint \texttt{(x, b)} over \texttt{X}.

\textbf{Structure} (\texttt{SameLevelChain}). An increasing chain of objects at one eligible level, indexed by a nonzero limit ordinal, together with a cocone whose legs jointly cover the union.

\textbf{Definition} (\texttt{ContinuityTiedAt}). The continuity clause of Definition 7.7 at the eligible level \texttt{μ' the source μ'} starting over \texttt{A}, stage-wise tied freeness of a lift \texttt{b} of \texttt{p} gives tied freeness of \texttt{b} over the union.

\textbf{Definition} (\texttt{SatisfiesContinuityTied}). The clause \texttt{ContinuityTiedAt the source T} of \texttt{T5} (Convention 5.3, 2130), inside the closure tail of \texttt{C}.

\textbf{Structure} (\texttt{TiedListWitnessingChain}). A witnessing chain for the list \texttt{L = (bᵢ)\_\{i<δ\}} over \texttt{A}: stages \texttt{M\_j} (\texttt{j ≤ δ}) with \texttt{M\_0 = A}, continuous at limits, \texttt{bᵢ ∈ M\_j} for every \texttt{j > i}, \texttt{tp(bᵢ/Mᵢ) = tp(bᵢ/A)\textasciicircum{}fr\_\{Mᵢ\}} (tied), and the configuration coupled with \texttt{L} in one ambient \texttt{top}.

\textbf{Definition} (\texttt{ProductIndependentTied}). The list is product-independent over \texttt{A} when each finite sublist (injective selection) has the tied product (\texttt{IsFiniteProductTied}, Proposition 6.12) of its marginal types over \texttt{A}.

\textbf{Definition} (\texttt{AllDominatedIncrement}). All-dominated increments: \texttt{M\_\{i+1\}} is all-dominated over \texttt{Mᵢ + bᵢ}.

\textbf{Definition} (\texttt{selectionOver}). The finite selection \texttt{(b\_\{ix s\})\_s} of marks, as a tuple over \texttt{A} hosted with a coupled tuple \texttt{x} over \texttt{M\_δ}.

\textbf{Definition} (\texttt{jointWith}). Joint of a coupled tuple \texttt{x} with a finite selection of marks, over \texttt{A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/GeneralVocabulary.lean}{AEC/Section7/GeneralVocabulary.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 641--645 --- proof of Proposition 6.12}
Now realize $x,y,z$ successively along a chain of free lifts from
$A$.  The first two form $p\otimes q$, and $z$ is free over a model
containing them, so the joint type is $(p\otimes q)\otimes r$.
Over a model containing $x$, the last two have type
$q^B\otimes r^B=(q\otimes r)^B$, by the formula just proved.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 646--649 --- proof of Proposition 6.12}
Thus the same joint type is $p\otimes(q\otimes r)$.  This proves
associativity.  Projection follows from the projection property of
free lifts in each successive realization.  Associativity and the
binary symmetry permit every permutation of a finite list of factors.
\end{sourcequote}

\subsubsection{\texorpdfstring{Proposition 6.12 — products of bounded types}{Proposition 6.12 products of bounded types}}\label{lean:AEC.Section6.BoundedProducts}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 651--658 --- proof of Proposition 6.12}
For the final assertion, use symmetry and a type-identifying amalgam
to realize the given joint type by first putting $d$ in a model
containing $B$ and then realizing $x$ freely over it from $B$.
Since $x/B$ is itself free from $A$, transitivity makes this last
realization free from $A$.  The tuple $(d,e)$ is in the intervening
model, so the definition of product gives the assertion.  The amalgam
identifies the full original tuple over $B$, and hence retains its
actual joint type over $A$.
\end{sourcequote}

Same-level \texttt{SingleModelData}. Existence realizes \texttt{p} by itself and freely lifts \texttt{q} along \texttt{p.incl}. Independence, when two free lifts of \texttt{q} along one realization of \texttt{p} are anchored to a single approximation code (both type joints are majority values on one parameter list), is \texttt{infra\_610\_majority\_unique} plus the testing criterion.

Deferred: symmetry, \texttt{IsFiniteProduct}, base change \texttt{(p ⊗ q)\textasciicircum{}B = p\_B ⊗ q\textasciicircum{}B}, mixed levels, and stationarity for an untied \texttt{IsFreeLift} (its majority witness need not be the type joint; \texttt{same\_head} stays demoted).

\textbf{Theorem} (\texttt{SameGaloisType.refl}). Identity arrows witness \texttt{SameGaloisType t t}. The identity is permitted because it is a structural isomorphism.

\textbf{Theorem} (\texttt{infra\_612\_exists\_product\_aux}). Existence, with the host level a binder so \texttt{ν = μ} substitutes. The packed source is the eta-expansion of the caller's \texttt{p}.

\textbf{Theorem} (\texttt{SameGaloisType.symm}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType t2 t1 e2 e1}.

\textbf{Theorem} (\texttt{SameGaloisType.swap\_refl}). Move the nontrivial coordinate equivalence from the first tuple onto the second.

\textbf{Theorem} (\texttt{infra\_612\_same\_galois}). Two tuples over the same level-\texttt{μ} base have the same Galois type when their diagrams agree on parameter queries of size at most \texttt{P.g σ + ℓ}. Thin wrapper of \texttt{infra\_610\_same\_galois} along the identity arrow.

\textbf{Theorem} (\texttt{infra\_612\_exists\_product}). Existence of a binary product: realize \texttt{p} by itself and freely lift \texttt{q} along \texttt{p.incl}.

\textbf{Theorem} (\texttt{SameGaloisType.to\_sameD}). A Galois identification is a diagram identification over every parameter list.

\textbf{Theorem} (\texttt{SameGaloisType.trans\_via}). Compose Galois identifications through a common middle tuple at level \texttt{μ}.

\textbf{Definition} (\texttt{infra\_612\_anchored}). The joint of a free lift with a query from its base, read on the source index of \texttt{q}.

\textbf{Theorem} (\texttt{infra\_612\_test\_of\_diagram}). Turn a majority \texttt{DiagramEq} into the diagram test used by \texttt{infra\_612\_same\_galois}.

\textbf{Theorem} (\texttt{infra\_612\_anchored\_join}). Along one realization of \texttt{p}, two free lifts of \texttt{q} anchored to one code have the same joint with that realization. The code must reach queries of size \texttt{σ + (g(σ) + ℓ)}, the realization together with a Galois test.

\textbf{Theorem} (\texttt{infra\_612\_product\_unique}). Independence of two products along one realization, once the free lifts are anchored.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/BoundedProducts.lean}{AEC/Section6/BoundedProducts.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Cross-level transitivity of Galois types (\texttt{infra\_612\_galois\_trans\_cross\_level})}{Cross-level transitivity of Galois types (infra\_612\_galois\_trans\_cross\_level)}}\label{lean:AEC.Section6.GaloisCrossLevel}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.BoundedProducts} (sections/06-calculus.tex, lines 651--658).}\par\smallskip

\texttt{SameGaloisType.trans\_via} composes Galois-type equalities when all three hosts sit at the base level \texttt{μ}. Here the first host may sit at any level \texttt{ν₁ ≥ μ}.

The off-level host \texttt{t1.host} is charted onto \texttt{E(lvlOrder ν₁)}. The image of the base \texttt{A} and of the tuple of \texttt{t1} has size \texttt{μ}, so (finite term supports) it lies in a sub-presentation \texttt{E(I)}, \texttt{I ⊆ lvlOrder ν₁}, \texttt{\#I = μ}. The level-\texttt{μ} amalgam of Theorem 4.11 (\texttt{exists\_tuple\_amalgam}) identifies the restricted tuple with the tuple of \texttt{t3} over \texttt{A}; the amalgam then embeds over \texttt{E(I)} into a presentation \texttt{E(lvlOrder ρ')} at a level \texttt{ρ' ≥ ν₁, D.t μ} (\texttt{exists\_strong\_embedding\_over}), and the chart of \texttt{t1.host} pushed to \texttt{ρ'} closes the square.

No off-level amalgam is used.

\textbf{Theorem} (\texttt{infra\_612\_small\_support}). A set of size \texttt{≤ μ} of a presentation \texttt{E(J)}, \texttt{μ ≤ \#J}, has all its fixed term supports in a suborder of size exactly \texttt{μ}.

\textbf{Theorem} (\texttt{infra\_612\_map\_restrict}). An element whose term support lies in \texttt{I} comes from the sub-presentation \texttt{E(I)}.

\textbf{Theorem} (\texttt{infra\_612\_same\_galois\_left\_large}). \textbf{Done.} The testing criterion with the first host at any level: if the bounded diagrams over \texttt{A} of the tuple of \texttt{t1} (host at any eligible level) and of \texttt{t3} (host at \texttt{μ}) agree, \texttt{t1} and \texttt{t3} have the same Galois type.

\textbf{Theorem} (\texttt{SameGaloisType.unswap\_refl}). Move the nontrivial coordinate equivalence from the second tuple back onto the first (converse of \texttt{SameGaloisType.swap\_refl}).

\textbf{Theorem} (\texttt{infra\_612\_galois\_trans\_cross\_level\_right\_base}). \textbf{Done (one end at the base level).} \texttt{infra\_612\_galois\_trans\_cross\_level} when the last host is at \texttt{μ}; the first host may be at any eligible level.

\textbf{Theorem} (\texttt{infra\_612\_galois\_trans\_cross\_level\_left\_base}). \textbf{Done (one end at the base level).} \texttt{infra\_612\_galois\_trans\_cross\_level} when the first host is at \texttt{μ}; the last host may be at any eligible level. Reverse the chain and apply \texttt{infra\_612\_galois\_trans\_cross\_level\_right\_base}.

\textbf{Theorem} (\texttt{infra\_612\_galois\_trans\_cross\_level\_of\_base\_end}). \textbf{Done.} Galois-type transitivity through a middle tuple at the base level \texttt{μ}, whenever at least one outer host is also at \texttt{μ}.

\textbf{Theorem} (\texttt{infra\_612\_exists\_level\_copy}). \textbf{A level-\texttt{μ} copy of a tuple (proved).} A tuple \texttt{t} over \texttt{A} (level \texttt{μ}) whose host sits at any eligible level, with \texttt{\#t.idx ≤ μ}, has the Galois type of a tuple with the same index type whose host is at \texttt{μ}, by a direct witness: the host is a sub-presentation \texttt{E(I)}, \texttt{\#I = μ}, of the chart of \texttt{t.host} containing the image of \texttt{A} and of the tuple.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/GaloisCrossLevel.lean}{AEC/Section6/GaloisCrossLevel.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Proposition 6.13 — local character and continuity}{Proposition 6.13 local character and continuity}}\label{lean:AEC.Section6.LocalCharacter}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 663--668 --- Proposition 6.13}
\textbf{Proposition 6.13} (Local character and continuity).\enspace Let $(A_i:i<\delta)$ be an increasing chain of objects at one eligible
level $\mu$, whose union $A$ has size $\mu$, and let $\delta$ be a
nonzero limit ordinal.  If $p=\tp(v/A)$ and either $v$ is finite or
$|v|<\cf(\delta)$, then $p$ is free from some $A_i$.
If, in addition, every restriction $\tp(v/A_i)$ is free from a fixed
base $X\leq A_0$, then $p$ is free from $X$.
\end{sourcequote}

Same-level \texttt{SingleModelData}. An increasing ordinal chain at one eligible level, with a joint cover of the union in the sense of \texttt{exists\_directed\_union} (not \texttt{HasChainUnions}). A tuple over the union of length \texttt{< cf(δ)} is free from some stage: a Lemma 6.9 code is trapped in that stage and Lemma 6.11 supplies \texttt{IsFreeFrom}. Continuity along a base \texttt{X ≤ A₀} is transitivity of that freeness.

Deferred: mixed levels \texttt{ν < μ}, and Section 7 \texttt{SatisfiesContinuity}.

\textbf{Theorem} (\texttt{SystemArrow.comp\_assoc}). Under the hypotheses displayed in its signature, \texttt{SystemArrow.comp (SystemArrow.comp f g) h = SystemArrow.comp f (SystemArrow.comp g h)}.

\textbf{Definition} (\texttt{pushOcc}). Push an occurrence along a one-vertex arrow.

\textbf{Theorem} (\texttt{pushOcc\_comp}). Under the hypotheses displayed in its signature, \texttt{pushOcc (SystemArrow.comp f g) x = pushOcc g (pushOcc f x)}.

\textbf{Theorem} (\texttt{seqJoint\_pushOcc}). Under the hypotheses displayed in its signature, \texttt{(fun t => pushOcc f (seqJoint v Z t)) = seqJoint (fun j => pushOcc f (v j)) (fun b => pushOcc f (Z b))}.

\textbf{Theorem} (\texttt{IsFreeFrom.congr\_arrow}). Under the hypotheses displayed in its signature, \texttt{IsFreeFrom f' hf' q}.

\textbf{Structure} (\texttt{SameLevelChain}). An increasing chain of objects at one eligible level, indexed by a nonzero limit ordinal, together with a cocone whose legs jointly cover the union.

\textbf{Theorem} (\texttt{cof\_aleph0}). Under the hypotheses displayed in its signature, \texttt{aleph0 ≤ C.δ.cof}.

\textbf{Theorem} (\texttt{toUnion\_le\_apply}). Under the hypotheses displayed in its signature, \texttt{pushOcc (C.toUnion j hj) (pushOcc (C.le hi hj hij) y) = pushOcc (C.toUnion i hi) y}.

\textbf{Structure} (\texttt{PointPre}). A stage and a preimage for one union element.

\textbf{Theorem} (\texttt{PointPre.nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty (C.PointPre x)}.

\textbf{Structure} (\texttt{RowPre}). One stage containing a whole row of the chain, with chosen preimages.

\textbf{Theorem} (\texttt{infra\_613\_bounded\_in\_stage}). Fewer than \texttt{cf(δ)} union elements lie in a single stage.

\textbf{Theorem} (\texttt{SameLevelChain.rowPre\_nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty (C.RowPre fam)}.

\textbf{Theorem} (\texttt{infra\_613\_toType\_lt}). Under the hypotheses displayed in its signature, \texttt{(x : Ordinal) < o}.

\textbf{Theorem} (\texttt{infra\_613\_toType\_le}). Under the hypotheses displayed in its signature, \texttt{(x : Ordinal) ≤ (y : Ordinal)}.

\textbf{Theorem} (\texttt{infra\_613\_mk\_coe}). Under the hypotheses displayed in its signature, \texttt{((ToType.mk i : o.ToType) : Ordinal) = i.1}.

\textbf{Theorem} (\texttt{infra\_613\_pull\_exceptions}). Under the hypotheses displayed in its signature, \texttt{\# \{s : ↥S // ¬ P.scheme.DiagramEq (X := (p.restrict f hf).host) (Y := A) (typeJoint (p := p.restrict f hf) Z0) (seqJoint (family' s) Z0)\} ≤ \#β + aleph0}.

\textbf{Theorem} (\texttt{infra\_613\_stage\_majority}). Majority values of the pulled stage sequence on queries from the union.

\textbf{Theorem} (\texttt{infra\_613\_trap\_in\_stage}). Under the hypotheses displayed in its signature, \texttt{∃ i : Ordinal.\{u\}, ∃ hi : i < C.δ, ∃ seq' : ApproximationSequence (p.restrict (C.toUnion i hi) (C.toUnion\_arrow i hi)), ∃ emb : seq'.κIndex ↪ seq.κIndex, seq'.τ = seq.τ …}.

\textbf{Theorem} (\texttt{infra\_613\_local}). Under the hypotheses displayed in its signature, \texttt{∃ i : Ordinal.\{u\}, ∃ hi : i < C.δ, IsFreeFrom (C.toUnion i hi) (C.toUnion\_arrow i hi) p}.

\textbf{Theorem} (\texttt{infra\_613\_freeFrom\_trans}). Same-level E11. \texttt{IsFreeFrom} along \texttt{A → B} and along \texttt{X → A} give \texttt{IsFreeFrom} along \texttt{X → B}. The base code is the one carried by freeness from \texttt{X}; its majority witness is a majority value in the common host, which is what the Lean \texttt{IsFreeLift} clause asks for.

\textbf{Theorem} (\texttt{infra\_613\_cocone\_arrow}). Under the hypotheses displayed in its signature, \texttt{SystemArrow.comp (SystemArrow.comp g (C.le C.hlim.1 hi (bot\_le : (0 : Ordinal.\{u\}) ≤ i))) (C.toUnion i hi) = SystemArrow.comp g (C.toUnion 0 C.hlim.1)}.

\textbf{Theorem} (\texttt{infra\_613\_continuity}). Local character supplies a stage; freeness of that stage's restriction from \texttt{X} transfers to the union along the cocone.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/LocalCharacter.lean}{AEC/Section6/LocalCharacter.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Proposition 6.13 (tied form)}{Proposition 6.13 (tied form)}}\label{lean:AEC.Section6.LocalCharacterTied}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.LocalCharacter} (sections/06-calculus.tex, lines 663--668).}\par\smallskip

It lives here, not in \texttt{AEC/Section6/Results.lean}, because its proof uses the Section 7 tied infrastructure, which imports \texttt{AEC.Section6.Results}.

\textbf{Theorem} (\texttt{proposition\_6\_13}). Let \texttt{(A\_i : i < δ)} be an increasing chain of objects at one eligible level \texttt{μ} with union \texttt{A} of size \texttt{μ}, \texttt{δ} a nonzero limit ordinal. If \texttt{p = tp(v/A)} and \texttt{|v| < cf(δ)}, then \texttt{p} is free from some \texttt{A\_i}. If, in addition, every restriction \texttt{tp(v/A\_i)} is free from a fixed base \texttt{X ≤ A\_0}, then \texttt{p} is free from \texttt{X}.

"Free from \texttt{A\_i}" is \texttt{IsTiedFree (A\_i → A) (p ↾ A\_i) p}: on every long approximation sequence of \texttt{p ↾ A\_i} and every bounded query of \texttt{A} with a sequence-move, \texttt{p} answers with the type of \texttt{p ↾ A\_i} (Theorem 6.10's free lift). Same packaging as Theorem 6.10: a tail of recursion-closed levels \texttt{μ ≥ σ⁺}, tuples of size \texttt{≤ σ}, and the chain is \texttt{SameLevelChain} (the finite-\texttt{v} case is covered since \texttt{cf δ ≥ ℵ₀}). Proof: \texttt{infra\_78\_tied\_local} (stage-trapped Lemma 6.9 code at the testing arity plus the testing reduction \texttt{infra\_78\_tiedFree\_of\_upTo}) and \texttt{infra\_78\_tied\_continuity} (transitivity \texttt{infra\_78\_tiedFree\_trans} along the cocone).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/LocalCharacterTied.lean}{AEC/Section6/LocalCharacterTied.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A long approximation sequence over the union of a chain has a long subsequence trapped in one stage}{A long approximation sequence over the union of a chain has a long subsequence trapped in one stage}}\label{lean:AEC.Section6.infra_613s_trap}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.LocalCharacter} (sections/06-calculus.tex, lines 663--668).}\par\smallskip

- note: any-scheme port of \texttt{infra\_613\_trap\_in\_stage} (\texttt{AEC/Section6/LocalCharacter.lean}): if the length is below \texttt{cf δ} the whole concatenation lies in one stage; otherwise pigeonhole the copies along a cofinal spine (regular length above \texttt{cf δ}). Piece of \texttt{infra\_613s\_bounded}. The helpers \texttt{infra\_613s\_bounded\_in\_stage}, \texttt{infra\_613s\_pull\_exceptions} are ports of \texttt{infra\_613\_bounded\_in\_stage}, \texttt{infra\_613\_pull\_exceptions}.

\textbf{Theorem} (\texttt{infra\_613s\_toUnion\_le\_apply}). Under the hypotheses displayed in its signature, \texttt{(C.toUnion j hj).mapOcc ((C.le hi hj hij).mapOcc y) = (C.toUnion i hi).mapOcc y}.

\textbf{Theorem} (\texttt{infra\_613s\_bounded\_in\_stage}). Fewer than \texttt{cf(δ)} union elements lie in a single stage (any scheme).

\textbf{Theorem} (\texttt{infra\_613s\_pull\_exceptions}). Exceptions of a sequence pulled back into a stage (any scheme).

\textbf{Theorem} (\texttt{infra\_613s\_trap}). \textbf{Trap in a stage (any scheme).}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_613s_trap.lean}{AEC/Section6/infra\_613s\_trap.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Local character at a bounded query size: some stage is free on all queries of size at most τ₀}{Local character at a bounded query size: some stage is free on all queries of size at most tau0}}\label{lean:AEC.Section6.infra_613s_bounded}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.LocalCharacter} (sections/06-calculus.tex, lines 663--668).}\par\smallskip

- note: any-scheme port of \texttt{infra\_78\_tied\_local\_bounded} (\texttt{AEC/Section7/TiedLocalCharacter.lean}): a Lemma 6.9 sequence at size \texttt{τ₀} with a regular length on one side of \texttt{cf δ} (\texttt{infra\_69s\_exists\_seq}, shortened), trapped in a stage (\texttt{infra\_613s\_trap}); any sequence of \texttt{p ↾ A\_i} with a move is compared with the trapped one through a common saturation move. Piece of \texttt{infra\_613s\_local}.

\textbf{Theorem} (\texttt{infra\_613s\_common\_move}). Common move (any scheme): one query from \texttt{B} is a sequence-move over two approximation sequences at once. Port of \texttt{infra\_78\_common\_move\_mixed} at one level.

\textbf{Theorem} (\texttt{infra\_613s\_bounded}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (C : General.SameLevelChain W hμ) (p : TupleOver K S W hμ C.unionObj), p.ν = μ → \#p.idx < μ → \#p.idx < …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_613s_bounded.lean}{AEC/Section6/infra\_613s\_bounded.lean}}\par\smallskip

\subsubsection{\texorpdfstring{First clause: a type over the union of a same-level chain with \texttt{|v| < cf δ} is free from some stage}{First clause: a type over the union of a same-level chain with |v| < cf delta is free from some stage}}\label{lean:AEC.Section6.infra_613s_local}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.LocalCharacter} (sections/06-calculus.tex, lines 663--668).}\par\smallskip

- note: "free from A\_i" is tied freeness \texttt{General.IsTiedFree (A\_i → A) (p ↾ A\_i) p} (Theorem 6.10's free lift, as in the single-model \texttt{proposition\_6\_13}); \texttt{|v| < µ} is the bounded arity of Section 6 ("|v| ≤ σ"); the finite case is included since \texttt{cf δ ≥ ℵ₀}. Any-scheme port of \texttt{infra\_78\_tied\_local} (single model, \texttt{AEC/Section7/TiedLocalCharacter.lean}). The levels are an eligible subclass of \texttt{T5} (Convention 5.3). Piece of \texttt{infra\_713s\_cont\_finite}. - proof: local character at the testing size (\texttt{infra\_613s\_bounded}) and the testing reduction (\texttt{infra\_613s\_upto}), as \texttt{infra\_78\_tied\_local}.

\textbf{Theorem} (\texttt{infra\_613s\_local}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (C : General.SameLevelChain W hμ) (p : TupleOver K S W hμ C.unionObj), p.ν = μ → \#p.idx < μ → \#p.idx < …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_613s_local.lean}{AEC/Section6/infra\_613s\_local.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 672--678 --- proof of Proposition 6.13}
\emph{Proof.}\enspace Pass to a cofinal chain indexed by the regular cardinal
$\gamma=\cf(\delta)$.  Choose a sufficient testing size
$\chi\ge c(|v|+\aleph_0)$ below $\mu$.  If $\gamma$ is larger than
the size of an approximation sequence for $p$ at that threshold,
the whole sequence lies in one stage.  Its exception estimate is
still correct on all queries in $A$, so
Lemma~6.11, at the same level, applies.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 680--684 --- proof of Proposition 6.13}
In the other case $\gamma<\mu$.  Choose a regular
$\kappa<\mu$ above $\gamma,\chi,|v|$ and the needed bounds, and
take $\kappa$ approximations inside $A$.  Every whole approximation
tuple belongs to some stage: this uses finiteness, or the hypothesis
$|v|<\gamma$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 684--689 --- proof of Proposition 6.13}
If every stage contained fewer than $\kappa$ of the
tuples, regularity of $\kappa$ and $\gamma<\kappa$ would make their
union contain fewer than $\kappa$ tuples.  Thus one stage contains
$\kappa$ of them.  Pass to those indices.  The exception estimate
survives unchanged, and Lemma~6.11 again
identifies $p$ as the free lift from that stage.
\end{sourcequote}

\subsubsection{\texorpdfstring{Transitivity of tied freeness along \texttt{X → A → B} at one level}{Transitivity of tied freeness along X A B at one level}}\label{lean:AEC.Section6.infra_613s_trans}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 691--694 --- proof of Proposition 6.13}
For the final assertion, local character makes $p$ free from some
$A_i$.  Its restriction there is free from $X$ by hypothesis.
Transitivity in Theorem~6.10 makes $p$ free
from $X$.
\end{sourcequote}

- note: any-scheme port of \texttt{infra\_78\_tiedFree\_trans} (single model, \texttt{AEC/Section7/TiedLocalCharacter.lean}); the move of a bounded query is \texttt{infra\_610s\_ta\_move} (saturation, \texttt{infra\_610s\_move\_mixed}) at \texttt{ν = μ}. Piece of \texttt{infra\_713s\_cont\_finite}.

\textbf{Theorem} (\texttt{infra\_613s\_diagramEq\_of\_eq}). Diagram equality transported along pointwise equal lists (any scheme).

\textbf{Theorem} (\texttt{infra\_613s\_trans}). \textbf{Transitivity of tied freeness (any scheme).} If \texttt{q ↾ A} is tied free from \texttt{X} along \texttt{g : X → A} and \texttt{q} is tied free from \texttt{A} along \texttt{f : A → B}, then \texttt{q} is tied free from \texttt{X} along \texttt{g ≫ f}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_613s_trans.lean}{AEC/Section6/infra\_613s\_trans.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Testing reduction: freeness on all queries up to the testing size is freeness}{Testing reduction: freeness on all queries up to the testing size is freeness}}\label{lean:AEC.Section6.infra_613s_upto}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.infra_613s_trans} (sections/06-calculus.tex, lines 691--694).}\par\smallskip

- note: any-scheme port of \texttt{infra\_78\_tiedFree\_of\_upTo} (\texttt{AEC/Section7/TiedLocalCharacter.lean}): compare with the tied free lift (\texttt{infra\_610s\_exist}); on tests up to the testing bound both answer as \texttt{q ↾ A}, so Theorem 6.6 (\texttt{infra\_72\_differing\_test}) makes them one Galois type. The test size \texttt{τ₀} depends only on the level and the arity \texttt{|v| = κ} (the testing bound of Theorem 6.6 is a function of the arity, not assumed monotone). Piece of \texttt{infra\_613s\_local}.

\textbf{Theorem} (\texttt{infra\_613s\_upto}). \textbf{Testing reduction for tied freeness (any scheme).}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_613s_upto.lean}{AEC/Section6/infra\_613s\_upto.lean}}\par\smallskip

\subsection{\texorpdfstring{Universal strips and approximate retractions}{Universal strips and approximate retractions}}\label{sub:6.4}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 699--703}
The remaining construction provides maps from an extension back into its
base which fix each individual base element at all but finitely many
indices.  It
will allow isolation to descend from a larger level without requiring a
bounded tuple to lie in one stage of a countable exhaustion.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 707--722 --- Lemma 6.14}
\textbf{Lemma 6.14} (Closure of a bounded support set).\enspace Let $J\subseteq J^*$ be linear orders, let $V$ be a convex strip in
$J^*$, and put $J_0=J\setminus V$.  Allow any fixed finite coloring
of positions in $J_0$, including their side of $V$.  Let
$T^*\subseteq J^*$ and $S_0\subseteq J_0$ be bounded sets.  Given
an infinite $\chi$, choose an infinite $\lambda$ with
\[
 \lambda\ge\chi+|T^*|+|S_0|,
 \qquad \kappa=2^\lambda.
\]
There is $S\subseteq J_0$, of size at most $\kappa$, containing
$S_0\cup(T^*\cap J_0)$, with this property: for every
$R\subseteq S$ of size at most $\chi$ and every indexed tuple $Q$
of at most $\chi$ positions from $J_0$, there is an equally indexed
tuple $Q'$ in $S$ having the same order, equality and color pattern
over $R\cup T^*$.  In particular all positions named by $R$ are
fixed whenever they occur in $Q$.
\end{sourcequote}

\subsubsection{\texorpdfstring{A canonical index of cardinality \texttt{χ}}{A canonical index of cardinality chi}}\label{lean:AEC.Section6.SupportClosure}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 724--725 --- Lemma 6.14}
At a strong limit level with the displayed input bounded, $S$ is
bounded.  The assertion needs no well-order hypothesis on $J$.
\end{sourcequote}

\textbf{Definition} (\texttt{EmptyU}). A construction producing a term of \texttt{Type u}.

\textbf{Definition} (\texttt{NatU}). A construction producing a term of \texttt{Type u}.

\textbf{Definition} (\texttt{BoolU}). A construction producing a term of \texttt{Type u}.

\textbf{Definition} (\texttt{ChiType}). A canonical index of cardinality \texttt{χ}.

\textbf{Lemma} (\texttt{mk\_chiType}). Under the hypotheses displayed in its signature, \texttt{\#(ChiType χ) = χ}.

\textbf{Structure} (\texttt{PatternCode}). Order, equality, and color pattern of a \texttt{χ}-indexed query over a parameter list and a fixed support list \texttt{T★}. The query index is \texttt{ChiType χ} in the closure; smaller queries embed into it.

\textbf{Definition} (\texttt{patternCode}). A construction producing a term of \texttt{PatternCode ρ ι τ}.

\textbf{Lemma} (\texttt{patternCode\_components}). Under the hypotheses displayed in its signature, \texttt{(∀ i j, q i = q j ↔ q' i = q' j) ∧ (∀ i j, q i < q j ↔ q' i < q' j) ∧ (∀ i k, q i = r k ↔ q' i = r k) ∧ (∀ i k, q i < r k ↔ q' i < r k) ∧ (∀ i t, q i = Tstar t ↔ q' i = …}.

\textbf{Lemma} (\texttt{sameOrderDiagram\_rfl}). Under the hypotheses displayed in its signature, \texttt{SameOrderDiagram xs xs}.

\textbf{Lemma} (\texttt{lt\_base\_of\_pattern}). Comparing a query with a fixed base list in both directions, from the stored \texttt{q = base} and \texttt{q < base} bits. The base list is the same on both sides.

\textbf{Lemma} (\texttt{sameDiagram\_of\_patternCode}). Under the hypotheses displayed in its signature, \texttt{SameOrderDiagram (Sum.elim (Sum.elim r Tstar) q) (Sum.elim (Sum.elim r Tstar) q') ∧ ∀ i, color (q i) = color (q' i)}.

\textbf{Lemma} (\texttt{sameDiagram\_restrict\_param}). Under the hypotheses displayed in its signature, \texttt{SameOrderDiagram (Sum.elim (Sum.elim (r ∘ e) t) q) (Sum.elim (Sum.elim (r ∘ e) t) q')}.

\textbf{Lemma} (\texttt{sameDiagram\_restrict\_query}). Under the hypotheses displayed in its signature, \texttt{SameOrderDiagram (Sum.elim base (q ∘ e)) (Sum.elim base (q' ∘ e))}.

\textbf{Lemma} (\texttt{sameDiagram\_drop\_empty}). Under the hypotheses displayed in its signature, \texttt{SameOrderDiagram (Sum.elim t q) (Sum.elim t q')}.

\textbf{Lemma} (\texttt{sameDiagram\_empty\_param}). Under the hypotheses displayed in its signature, \texttt{SameOrderDiagram (Sum.elim (Sum.elim p t) q) (Sum.elim (Sum.elim p t) q')}.

\textbf{Definition} (\texttt{witnessRange}). A construction producing a term of \texttt{Set J}.

\textbf{Lemma} (\texttt{exists\_chosen\_witness}). Under the hypotheses displayed in its signature, \texttt{∃ q' : ρ → J, (∀ i, q' i ∈ witnessRange color Tstar r (patternCode color Tstar r q)) ∧ patternCode color Tstar r q' = patternCode color Tstar r q}.

\textbf{Lemma} (\texttt{witnessRange\_card\_le}). Under the hypotheses displayed in its signature, \texttt{\#(witnessRange color Tstar r c) ≤ χ}.

\textbf{Lemma} (\texttt{two\_power\_aleph0\_le}). Under the hypotheses displayed in its signature, \texttt{aleph0 ≤ (2 : Cardinal.\{u\}) \textasciicircum{} lam}.

\textbf{Lemma} (\texttt{aleph0\_power\_eq\_two\_power}). Under the hypotheses displayed in its signature, \texttt{aleph0 \textasciicircum{} χ = (2 : Cardinal.\{u\}) \textasciicircum{} χ}.

\textbf{Lemma} (\texttt{kappa\_pow\_chi}). Under the hypotheses displayed in its signature, \texttt{((2 : Cardinal.\{u\}) \textasciicircum{} lam) \textasciicircum{} χ = (2 : Cardinal.\{u\}) \textasciicircum{} lam}.

\textbf{Lemma} (\texttt{mk\_patternCode\_le}). Under the hypotheses displayed in its signature, \texttt{\#(PatternCode (ChiType χ) ι τ) ≤ (2 : Cardinal.\{u\}) \textasciicircum{} lam}.

\textbf{Definition} (\texttt{emptyParamWitnesses}). A construction producing a term of \texttt{Set J}.

\textbf{Definition} (\texttt{paramWitnesses}). A construction producing a term of \texttt{Set J}.

\textbf{Definition} (\texttt{enrich}). A construction producing a term of \texttt{Set J}.

\textbf{Lemma} (\texttt{enrich\_subset\_left}). Under the hypotheses displayed in its signature, \texttt{S ⊆ enrich color Tstar χ S}.

\textbf{Lemma} (\texttt{emptyParamWitnesses\_card}). Under the hypotheses displayed in its signature, \texttt{\#(emptyParamWitnesses (J := J) color Tstar χ) ≤ (2 : Cardinal.\{u\}) \textasciicircum{} lam}.

\textbf{Lemma} (\texttt{paramWitnesses\_card}). Under the hypotheses displayed in its signature, \texttt{\#(paramWitnesses color Tstar χ S) ≤ (2 : Cardinal.\{u\}) \textasciicircum{} lam}.

\textbf{Lemma} (\texttt{enrich\_card}). Under the hypotheses displayed in its signature, \texttt{\#(enrich color Tstar χ S) ≤ (2 : Cardinal.\{u\}) \textasciicircum{} lam}.

\textbf{Lemma} (\texttt{enrich\_realizes}). Under the hypotheses displayed in its signature, \texttt{∃ q' : ρ → J, (∀ i, q' i ∈ enrich color Tstar χ S) ∧ SameOrderDiagram (Sum.elim (Sum.elim p Tstar) q) (Sum.elim (Sum.elim p Tstar) q') ∧ ∀ i, color (q i) = color (q' i)}.

\textbf{Definition} (\texttt{closureStage}). A construction producing a term of \texttt{Set J}.

\textbf{Lemma} (\texttt{closureStage\_card}). Under the hypotheses displayed in its signature, \texttt{\#(closureStage color Tstar χ S i) ≤ (2 : Cardinal.\{u\}) \textasciicircum{} lam}.

\textbf{Lemma} (\texttt{closureSet\_card}). Under the hypotheses displayed in its signature, \texttt{\#(⋃ i : (Order.succ χ).ord.ToType, closureStage color Tstar χ S i) ≤ (2 : Cardinal.\{u\}) \textasciicircum{} lam}.

\textbf{Lemma} (\texttt{toType\_lt\_of\_ordinal\_lt}). Under the hypotheses displayed in its signature, \texttt{x < Ordinal.ToType.mk ⟨a, ha⟩}.

\textbf{Theorem} (\texttt{lemma\_6\_14\_proof}). , widened. Queries are indexed by an arbitrary type of size at most \texttt{χ}, and a fixed support enumeration \texttt{T★} of size at most \texttt{λ} is part of every pattern. A terminal strip needs no side-of-\texttt{V} coloring: pass a constant \texttt{color}. The closed set still has size at most \texttt{2\textasciicircum{}λ} and contains \texttt{S₀} and the range of \texttt{T★}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/SupportClosure.lean}{AEC/Section6/SupportClosure.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 729--733 --- proof of Lemma 6.14}
\emph{Proof.}\enspace Build $S_\alpha$ for $\alpha<\chi^+$, starting with the required
set.  At a successor stage, for every $R\subseteq S_\alpha$ of
size at most $\chi$, and every order, equality and color pattern of
at most $\chi$ further positions over $R\cup T^*$ that is actually
realized in $J_0$, choose one realizing tuple and adjoin its positions.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 734--738 --- proof of Lemma 6.14}
Use unions at limits.  If $|S_\alpha|\le\kappa$, the number of
choices of $R$ is at most $\kappa^\chi=\kappa$, and the number of
patterns for each $R$ is at most $2^\lambda=\kappa$.  Each chosen
tuple adds at most $\chi$ positions.  Consequently every stage and
their union have size at most $\kappa$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 740--745 --- proof of Lemma 6.14}
For $R$ contained in the final union, regularity of $\chi^+$ puts
all of $R$ into a single stage.  The actual tuple $Q$ witnesses that
its pattern was among the requirements processed at the next stage.
Its chosen witness is the required $Q'$.  Equality with elements of
$R$ and $T^*$ is part of the pattern, so it is preserved literally.
This also covers arbitrary enumerations and repetitions in $Q$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Proposition 6.15 for a presentation \texttt{G} of a working scheme (\texttt{fid\_67\_general\_package})}{Proposition 6.15 for a presentation G of a working scheme (fid\_67\_general\_package)}}\label{lean:AEC.Section6.General615}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 750--756 --- Proposition 6.15}
\textbf{Proposition 6.15} (Universality of a fresh strip).\enspace Let $\mathcal C$ already satisfy the working package.  In addition to
its fixed template $F$, one may use a presentation $G$ with the
following properties: it has a fixed set of finite-support labels;
every presentation $G(J)$ used below, for an order of size $\mu$, is
an object of $\mathcal C$ at level $\mu$; order embeddings give
$\mathcal C$-arrows; and the diagrams of its term lists are natural,
including in the order enlargements and padded orders used.
\end{sourcequote}

has the \emph{shape} of the existential in \texttt{HasTermPresentations.present} (\texttt{pres}, \texttt{e}, edge compatibility, arrows) but for every order of size \texttt{μ}, not only well-orders; \texttt{HasPresentations W F} does not match exactly (vertexwise language equivalence without edges; arrows only for well-orders) and is not reused.

\textbf{Structure} (\texttt{PresentationData}). The hypotheses of Proposition 6.15 on the presentation \texttt{G = W.template} at level \texttt{μ}, for orders of size \texttt{μ}: (a) \texttt{G(J)} is an object of \texttt{C} at level \texttt{μ} (\texttt{pres}, \texttt{e}, \texttt{e\_edge}); (b) order embeddings give \texttt{C}-arrows (\texttt{arrow}); (c) the labels \texttt{fs.Lab} represent every element is \texttt{fs.realize\_surjective}; (d) the diagrams of term lists are natural (\texttt{natural}): they are unchanged when the positions used are moved along an order embedding of the set of positions used.

\textbf{Structure} (\texttt{NaturalPresentation}). \textasteriskcentered{}\textasteriskcentered{}A single presentation \texttt{G the source G} is one presentation at every eligible level, with arrows and naturality also between levels, exactly as \texttt{F} in \texttt{HasTermPresentations}. \texttt{atLevel} is its restriction to one level.

\texttt{adm\_padded the source F} (\texttt{Adm = IsPadded}) it is trivial.

\textbf{Definition} (\texttt{NaturalPresentation.atLevel}). The restriction of a cross-level natural presentation to one eligible level.

\textbf{Definition} (\texttt{SigLab}). The finite-support labels of \texttt{fs} over all vertices; a label carries its vertex.

\textbf{Definition} (\texttt{sigArity}). The arity of a vertex-tagged label.

\textbf{Definition} (\texttt{sigTerm}). A term over the vertex-tagged labels, read at its vertex.

\textbf{Definition} (\texttt{labelSup}). A bound on the label sets of \texttt{fs} (finitely many vertices).

\textbf{Definition} (\texttt{occ}). The occurrence of \texttt{N(M)} named by a vertex-tagged term over \texttt{M}.

\textbf{Definition} (\texttt{NatDiag}). \textbf{Natural diagram equality of two lists of terms} over arbitrary orders \texttt{I}, \texttt{I'}: in every pair of admissible presentations \texttt{N(M)}, \texttt{N(M')} of eligible sizes above the length of the lists, into which the orders embed, the two realized lists have the same diagram .

\textbf{Theorem} (\texttt{exists\_ext}). \textbf{Admissible extensions exist} (\texttt{adm\_padded}; Lemma 5.4 proof, : "Append a well-order of sufficiently large eligible cardinality to make the amalgam padded").

\textbf{Theorem} (\texttt{natDiag\_transfer}). \textbf{Independence of the presentation used} (Definition 4.4, from \texttt{N.natural}): a list of terms over \texttt{I} has the same diagram in any two admissible presentations into which \texttt{I} embeds.

\textbf{Theorem} (\texttt{natDiag\_along}). Under the hypotheses displayed in its signature, \texttt{N.NatDiag (fun a => SupportTerm.along e (t a)) (fun a => SupportTerm.along e' (s a))}.

\textbf{Theorem} (\texttt{natDiag\_of\_along}). Under the hypotheses displayed in its signature, \texttt{N.NatDiag t s}.

\textbf{Theorem} (\texttt{natDiag\_reindex}). Under the hypotheses displayed in its signature, \texttt{N.NatDiag (fun c => t (ι c)) (fun c => s (ι c))}.

\textbf{Definition} (\texttt{natRel}). The natural diagram relation of \texttt{N}, in the form used by the Proposition 4.8 argument.

\textbf{Theorem} (\texttt{natDiag\_refl}). Under the hypotheses displayed in its signature, \texttt{N.NatDiag t t}.

\textbf{Theorem} (\texttt{natDiag\_symm}). Under the hypotheses displayed in its signature, \texttt{N.NatDiag s t}.

\textbf{Theorem} (\texttt{natDiag\_trans}). Under the hypotheses displayed in its signature, \texttt{N.NatDiag t r}.

\textbf{Theorem} (\texttt{natDiag\_pattern}). Natural diagrams depend only on the labels and the order pattern of all positions used (Definition 5.2(3), ).

\textbf{Definition} (\texttt{wellOrderCut}). The cut of a position \texttt{p} of a well-order over a set \texttt{S}: the least point \texttt{m} of \texttt{S} above \texttt{p}, tagged \texttt{inl} when \texttt{p = m} and \texttt{inr} when \texttt{p < m}; \texttt{none} when \texttt{p} lies above all of \texttt{S}. In a well-order this determines all comparisons of \texttt{p} with \texttt{S} (\texttt{wellOrderCut\_cmp}).

\textbf{Theorem} (\texttt{wellOrderCut\_spec}). Under the hypotheses displayed in its signature, \texttt{(wellOrderCut S p = none ∧ ∀ s ∈ S, s < p) ∨ (∃ m : ↥S, wellOrderCut S p = some (Sum.inl m) ∧ p = m) ∨ (∃ m : ↥S, wellOrderCut S p = some (Sum.inr m) ∧ p < m ∧ ∀ s ∈ S, …}.

\textbf{Theorem} (\texttt{wellOrderCut\_cmp}). In a well-order, positions with the same cut over \texttt{S} compare in the same way with every point of \texttt{S}.

\textbf{Theorem} (\texttt{natDiag\_param\_count\_wo}). \textbf{Parameter patterns over a well-order} (first sentence of Lemma 6.1, , in the presentation \texttt{N}): over a well-ordered index set a list of terms has at most \texttt{χ} order patterns over a fixed list of at most \texttt{χ} parameter terms, so among more than \texttt{χ} lists two have the same natural diagram over the parameters (\texttt{natDiag\_pattern}, Definition 5.2(3): "On term lists diagrams are natural: they depend only on labels and the order and equality pattern of all positions used").

\textbf{Theorem} (\texttt{param\_count}). \textasteriskcentered{}\textasteriskcentered{}Lemma 6.1, first sentence, for \texttt{N the source χ > b + σ} and \texttt{χ\textasciicircum{}σ = χ}, then, at every sufficiently closed level greater than \texttt{χ}, there are at most \texttt{χ} diagrams of \texttt{σ}-tuples over a fixed parameter tuple of length at most \texttt{χ}." Stated as the pigeonhole form used in Lemma 4.6: among more than \texttt{χ} \texttt{σ}-tuples of an object \texttt{N(M)} of level \texttt{κ > χ}, two have the same diagram over the parameters. The object is identified with a well-ordered presentation ("Consequently all objects at any one eligible level are isomorphic", Definition 5.2) and \texttt{natDiag\_param\_count\_wo} applies there.

\textbf{Theorem} (\texttt{natDiag\_of\_repeatsAlong}). : if the block pairs of a joint configuration repeat along the binary-tree order with dividers, the original and the modified configurations have the same natural diagram. The divider tuples are at most \texttt{χ} parameters; by \texttt{param\_count} (Lemma 6.1) two branch tuples have the same diagram over them, and a divider between the two branches identifies the original and the modified diagrams.

\textbf{Theorem} (\texttt{natDiag\_block}). , for the natural diagrams of \texttt{N}; the proof of Lemma 4.6 uses the diagram counting bound (\texttt{WorkingScheme.diagram\_count\_bound}, Definition 5.2(3)) in place of the stability of \texttt{K}.

\textbf{Definition} (\texttt{placementRel}). The natural diagram relation of \texttt{N} with the properties used by compact placement.

\textbf{Definition} (\texttt{PresentationData.pushOcc}). Move an occurrence of \texttt{G(I)} along an order embedding \texttt{I ↪o Jt} into \texttt{G(Jt)}.

\textbf{Definition} (\texttt{occMap}). Image of an occurrence under a system arrow.

\textbf{Definition} (\texttt{PresentationData.Lifts}). \texttt{z} lifts \texttt{d} over \texttt{f} along \texttt{slot}: the tuple \texttt{z} in \texttt{G(Jt)} has, over every bounded list \texttt{c} of \texttt{G(I)}, the diagram that \texttt{d} has over \texttt{f c} in \texttt{B} (the general-scheme form of \texttt{LiftsTuple}, "realizes the type of \texttt{d} over \texttt{G(I)}").

\textbf{Definition} (\texttt{PresentationData.Same}). The two lists \texttt{z} in \texttt{G(J)} and \texttt{z'} in \texttt{G(J')} have the same diagram over every bounded list of \texttt{G(I)} (moved along \texttt{slot}, \texttt{slot'}).

\textbf{Definition} (\texttt{TestingClause}). "). Over \texttt{A = G(I)}, the comparison of \texttt{d} in an extension \texttt{f : A → B} is its family of diagrams over bounded lists of \texttt{A}; \texttt{g σ < μ} is the closure of the level under the bound.

\textbf{Definition} (\texttt{TestingBoundAt}). \textasteriskcentered{}\textasteriskcentered{}Lemma 6.5's testing sentence as a property of a bound \texttt{g the source g} is monotone, \texttt{σ ≤ g σ}, and at closed levels the testing clause holds.

\textbf{Theorem} (\texttt{general\_proposition\_6\_3}). \textasteriskcentered{}\textasteriskcentered{}Proposition 6.3 for a scheme (\texttt{general\_proposition\_6\_3 the source NatRel.PlacedTester} quantifies over \texttt{WellFoundedLT} bases); the placed tuples are terms over an arbitrary extension; the comparison is the natural diagram of \texttt{N} (\texttt{natRel}), which does not mention a level. Proof: the Proposition 4.8 argument for \texttt{N.natRel} (\texttt{NatRel.exists\_placedTester}), increased to \texttt{σ ≤ g σ}.

\textbf{Theorem} (\texttt{general\_tail\_closed\_under}). \textasteriskcentered{}\textasteriskcentered{}Closure under a bound (\texttt{general\_tail\_closed\_under the source C.tail} of levels above \texttt{ℵ₀} closed under \texttt{g the source infra\_general\_tail\_closed\_under\_subclass}. This Tail statement is what remains after forgetting \texttt{CountablySupClosed}.

\textbf{Theorem} (\texttt{diagEq\_sumComm}). Under the hypotheses displayed in its signature, \texttt{W.DiagramEq (X := X) (Y := Y) (Sum.elim xs xs') (Sum.elim ys ys') ↔ W.DiagramEq (X := X) (Y := Y) (Sum.elim xs' xs) (Sum.elim ys' ys)}.

\textbf{Theorem} (\texttt{general\_615\_saturated\_in\_object}). \textbf{Saturation in the object (\texttt{general\_615\_saturated\_in\_object}).} Paper, Lemma 12.6 proof: "The subpresentation E(S ∪ V) is a strong submodel of E(J) and has cardinality µ. The complete list of elements generated by S is bounded, since the number of labels and |S| are below µ. Saturation for bounded K-diagrams in E(S ∪ V) therefore realizes the joint diagram of z\textasteriskcentered{} with this entire list, producing z." Def 5.2(3): "A possible joint diagram of bounded length extending the diagram of an actual bounded list is realized over that list at its level." \texttt{IsSaturated W} realizes the diagram in an \emph{extension} \texttt{Z} of \texttt{X}; Lemma 12.6 realizes it \emph{in} \texttt{E(S ∪ V)}. Consequently all objects at any one eligible level are isomorphic." Here \texttt{xs} and its image \texttt{f xs} have the same diagram (\texttt{diagram\_preserved}), so by homogeneity (\texttt{diagram\_iso}) a structural isomorphism \texttt{θ : X → Z} carries \texttt{xs} to \texttt{f xs}; pull the realization in \texttt{Z} back along the bijection \texttt{θ}. No strengthening of \texttt{IsSaturated} is needed.

\textbf{Theorem} (\texttt{diagEq\_comp\_map}). Diagram equality at one level passes to reindexed (bounded) sublists, by homogeneity.

\textbf{Theorem} (\texttt{PresentationData.pushOcc\_term}). \texttt{pushOcc} of a term-represented occurrence is the term moved along the embedding (\texttt{FiniteSupport.realize\_map}).

\textbf{Theorem} (\texttt{NaturalPresentation.natDiag\_of\_diagramEq}). \textbf{Diagrams in one presentation are natural diagrams} (Definition 4.4 via \texttt{natDiag\_transfer}): a diagram equality of two realized term lists in admissible presentations of eligible sizes above the length gives the natural diagram equality.

\textbf{Theorem} (\texttt{NaturalPresentation.exists\_termRep}). Every occurrence of \texttt{N(M)} is named by a vertex-tagged term (Definition 5.2(2): "Its elements are represented by labels applied to finite increasing lists from I"; \texttt{fs.realize\_surjective}).

\textbf{Theorem} (\texttt{NaturalPresentation.exists\_adm\_hull}). \textbf{An admissible enlargement of size \texttt{μ} carrying a bounded placement}: the old positions together with the supports of a bounded list of terms form an order of size \texttt{μ} containing \texttt{I}, admissible by \texttt{adm\_mono}.

\textbf{Theorem} (\texttt{general\_64\_local}). \textbf{Local placements by saturation (\texttt{general\_64\_local})}: a bounded prescription \texttt{d} over \texttt{f p}, witnessed in an object \texttt{B} reached by an arrow from \texttt{X}, is realized over \texttt{p} in \texttt{X} itself (Definition 5.2(3) saturation, \texttt{general\_615\_saturated\_in\_object}; ).

\textbf{Theorem} (\texttt{general\_64\_wellOrdered}). \textasteriskcentered{}\textasteriskcentered{}Lemma 6.4, well-ordered parameter base (\texttt{general\_64\_wellOrdered the source G(I) the source PlacementRel.compact\_placement} for \texttt{N.placementRel} (profiles, inert continuations, the \texttt{σ⁺}-stage obstruction of Proposition 4.9).

\textbf{Theorem} (\texttt{general\_tail\_pad\_closed}). \textasteriskcentered{}\textasteriskcentered{}Closure of a tail level under the profile-count recursion (\texttt{general\_tail\_pad\_closed the source C.tail} (\texttt{closureTail}), whose members lie in \texttt{infra\_73\_tailSet C.P σ ⊆ recursionClosedLevels C.P σ} for every infinite \texttt{σ < µ}: the \texttt{σ⁺ the source µ} stays below \texttt{µ}, with \texttt{b = max (ls K) ℵ₀}.

\textbf{Theorem} (\texttt{general\_64\_padded}). \textasteriskcentered{}\textasteriskcentered{}Lemma 6.4, padded clause (\texttt{general\_64\_padded the source G(I)}, the "locally possible" diagrams) on every bounded list (\texttt{\#β < µ}), coherent; the closure hypothesis \texttt{hclosed} is the \texttt{σ⁺} profile recursion from the test size \texttt{κ} staying below \texttt{µ} (\texttt{infra\_69\_pad\_recursion\_closed}); the conclusion holds for all lists of size at most \texttt{κ}.

\textbf{Theorem} (\texttt{general\_lemma\_6\_4}). \textasteriskcentered{}\textasteriskcentered{}Lemma 6.4 for a scheme (\texttt{general\_lemma\_6\_4 the source general\_64\_wellOrdered}) and the padded clause (\texttt{general\_64\_padded}).

\textbf{Theorem} (\texttt{general\_65\_testing\_wellOrdered}). \textasteriskcentered{}\textasteriskcentered{}Lemma 6.5's testing sentence over a well-ordered base (\texttt{general\_65\_testing\_wellOrdered the source c}, choose \texttt{χ = 2\textasciicircum{}(gσ + σ + b + |c|)}; Lemma 6.4 lifts \texttt{d₀}, \texttt{d₁} to term tuples \texttt{z₀}, \texttt{z₁} of enlargements over all lists of size at most \texttt{χ}; the agreement of \texttt{d₀}, \texttt{d₁} on queries of size at most \texttt{g σ} (the terms over at most \texttt{g₀ σ} positions) passes to \texttt{z₀}, \texttt{z₁}; Proposition 6.3 (\texttt{N.natRel.PlacedTester}) gives agreement of the placed comparisons on all queries, in particular on \texttt{c}, and this passes back to \texttt{d₀}, \texttt{d₁}.

\textbf{Theorem} (\texttt{general\_65\_testing\_padded}). \textasteriskcentered{}\textasteriskcentered{}Lemma 6.5's testing sentence over an admissible base that need not be well-ordered (\texttt{general\_65\_testing\_padded the source J the source θ : G(W₀) → G(I)} from a well-ordered admissible \texttt{W₀} of size \texttt{μ} is permitted, so \texttt{f ∘ θ} are arrows (Definition 5.2(1): "Arrows include all structural isomorphisms, compose"); the clause over \texttt{W₀} for \texttt{f₀ ∘ θ}, \texttt{f₁ ∘ θ} gives the clause over \texttt{I}, queries being moved along the bijection \texttt{θ}.

\textbf{Theorem} (\texttt{general\_lemma\_6\_5\_testing}). \textasteriskcentered{}\textasteriskcentered{}Lemma 6.5, testing sentence (\texttt{general\_lemma\_6\_5\_testing the source N}, with one bound \texttt{g} for every level: from Proposition 6.3 and Lemma 6.4.

\textbf{Theorem} (\texttt{PresentationData.occMap\_arrow\_eq\_pushOcc}). \texttt{pushOcc} is the image under the arrow of \texttt{PresentationData.arrow}.

\textbf{Theorem} (\texttt{PresentationData.pushOcc\_comp}). Moving along \texttt{s} and then \texttt{t} is moving along \texttt{s.trans t}.

\textbf{Theorem} (\texttt{diagEq\_entry\_eq}). \textbf{Diagram equality transports equalities of entries (\texttt{diagEq\_entry\_eq}).} At one level, equal diagrams are carried by a structural isomorphism (\texttt{diagram\_iso}), which is a map of the lists.

\textbf{Theorem} (\texttt{general\_64\_frozen\_local}). \textbf{Local diagrams with frozen data (\texttt{general\_64\_frozen\_local}).} If \texttt{prev} in \texttt{G(K)} lifts \texttt{jl} in \texttt{B} over \texttt{f : G(I) → B} along \texttt{s : I ↪o K}, then every bounded list of parameters drawn from \texttt{G(I)} (moved by \texttt{f}, resp. pushed along \texttt{s}) and from the frozen entries (\texttt{jl}, resp. \texttt{prev}) has the same diagram in \texttt{B} and in \texttt{G(K)}.

\textbf{Theorem} (\texttt{general\_64\_frozen}). \textasteriskcentered{}\textasteriskcentered{}Lemma 6.4 with bounded frozen data (\texttt{general\_64\_frozen the source prev} of \texttt{G(K)} lifting \texttt{jl} over \texttt{f : G(I) → B} along \texttt{s : I ↪o K}; a longer tuple \texttt{jl'} extending \texttt{jl} (along \texttt{ι}) is lifted by a tuple \texttt{z} of an order enlargement \texttt{J'} of \texttt{K}, retaining \texttt{prev} as actual entries. Proof: local placements by saturation in \texttt{G(K)} over the frozen data (\texttt{general\_64\_frozen\_local}), the padded compact placement (\texttt{PlacementRel.padded\_compact\_placement}, no well-order on \texttt{K}) at a test size \texttt{κ ≥ g σ} with the closure of \texttt{C.tail} (\texttt{general\_tail\_pad\_closed}), then the testing bound for all bounded lists.

\textbf{Theorem} (\texttt{general\_lemma\_6\_5}). \textasteriskcentered{}\textasteriskcentered{}Lemma 6.5 for a scheme (\texttt{general\_lemma\_6\_5 the source d} of a same-level extension \texttt{f : G(I) → B} is realized, with the same diagrams over every bounded list of \texttt{G(I)}, by a tuple \texttt{z*} of \texttt{G(J*)} for an order enlargement \texttt{J*} of \texttt{I} (\texttt{G.Lifts}). Uniqueness and the testing clause are \texttt{TestingBound}. Proof: Lemma 6.4 with the host \texttt{B} for every parameter list (coherence is trivial), at \texttt{χ} above \texttt{g σ}, then Proposition 6.3 for all bounded lists.

\textbf{Theorem} (\texttt{general\_66\_necessity}). \textasteriskcentered{}\textasteriskcentered{}Theorem 6.6, necessity (\texttt{general\_66\_necessity the source A} identifying \texttt{v₀} and \texttt{v₁} makes "their diagrams agree on all parameter queries in A": permitted arrows preserve diagrams (\texttt{diagram\_preserved}) and the two images coincide.

\textbf{Theorem} (\texttt{general\_615\_supports}). Paper, Lemma 12.6 proof: "Let T\textasteriskcentered{} be the chosen supporting positions of z\textasteriskcentered{} in J\textasteriskcentered{}." "Assume also that these labels represent every element of G(J)" (Prop 6.15), i.e. \texttt{fs.realize\_surjective}: every bounded tuple of \texttt{G(J')} is a list of terms with at most \texttt{max(\#α, ℵ₀)} supporting positions.

\textbf{Theorem} (\texttt{infra\_615\_order\_amalgam}). \textasteriskcentered{}\textasteriskcentered{}Order amalgam of bounded size (\texttt{infra\_615\_order\_amalgam the source I} embed into one order by maps agreeing on \texttt{I}; keeping only the union of the two images bounds its cardinality by \texttt{\#J₁ + \#J₂}.

\textbf{Theorem} (\texttt{general\_615\_move\_tests}). \textbf{Support closure for the shift (\texttt{general\_615\_move\_tests}).} Paper, Lemma 12.6: "By Lemma 6.14, there is a bounded S ⊆ J ∖ V containing the supports ... Given a list Q of at most χ positions in J ∖ V and at most χ positions R in S, one can move Q to a list in S, preserving all order comparisons and equalities relative to R and T\textasteriskcentered{}, as well as its side of V." Here \texttt{J*} is an amalgam order containing \texttt{Jt} (via \texttt{ι}) and the supports \texttt{T*}; the colour records membership in \texttt{ι(Jt)} and the side of \texttt{Vs}. The moved list stays in \texttt{Jt} and keeps both its side of \texttt{Vs} and its order pattern relative to \texttt{R} and \texttt{T*}.

\textbf{Theorem} (\texttt{general\_615\_realize\_over\_S}). \textbf{Realization over the support closure (\texttt{general\_615\_realize\_over\_S}).} Paper, Lemma 12.6: "The subpresentation E(S ∪ V) is a strong submodel of E(J) and has cardinality µ. The complete list of elements generated by S is bounded, since the number of labels and |S| are below µ. Saturation for bounded K-diagrams in E(S ∪ V) therefore realizes the joint diagram of z\textasteriskcentered{} with this entire list, producing z. The diagram on that parameter list is the same in both presentations by naturalness." For \texttt{SU = S ∪ V ⊆ Jt} of size \texttt{µ}, the bounded tuple \texttt{z*} of \texttt{G(Js)} is realized by \texttt{z} of \texttt{G(Jt)} (through \texttt{G(SU)}) with the same joint diagram over every bounded family of terms with positions in \texttt{S}; moreover \texttt{z} is represented by terms with at most \texttt{max(\#α, ℵ₀)} supporting positions inside \texttt{S ∪ V} ("Choose representations of z using positions T ⊆ S ∪ V").

\textbf{Theorem} (\texttt{orderEmb\_of\_same}). A list with the same order/equality diagram as another is carried to it by an order embedding of its range.

\textbf{Theorem} (\texttt{PresentationData.natural\_swap}). Naturality of diagrams (Definition 5.2(3)) for a family of terms moved along an order embedding of the positions used, with the target terms given by their labels and positions.

\textbf{Theorem} (\texttt{general\_615\_shift\_to\_star}). Paper, Lemma 12.6, final paragraph: "Choose representations of z using positions T ⊆ S ∪ V. Let q be a test of at most χ parameters from B, with its chosen supports Q ⊆ J ∖ V. Apply support closure with R = T ∩ S; this set has size at most χ. It gives a moved parameter list q' whose terms use only S. The joint order pattern of the supports of (z, q) agrees with that of (z, q'): comparisons to T ∩ S are retained, and comparisons to T ∩ V are forced by the retained side of the convex strip. The pattern of (z\textasteriskcentered{}, q) likewise agrees with that of (z\textasteriskcentered{}, q'), because comparisons with T\textasteriskcentered{} were retained. Naturality and the diagram chosen in E(S ∪ V) give D(z, q) = D(z, q') = D(z\textasteriskcentered{}, q') = D(z\textasteriskcentered{}, q). This proves equality on tests of size at most χ." Here \texttt{Js ⊇ Jt} is the amalgam of the enlargement \texttt{J*} and the target \texttt{Jt}, and the conclusion compares \texttt{z ∈ G(Jt)} with \texttt{z* ∈ G(Js)} over every list \texttt{c} of at most \texttt{χ} entries of \texttt{G(I)}.

\textbf{Theorem} (\texttt{general\_615\_shift\_to\_substrip}). Paper, Lemma 12.6: "Suppose a bounded tuple z\textasteriskcentered{} in a presentation E(J\textasteriskcentered{}), where J ⊆ J\textasteriskcentered{}, has a placed comparison over B. Then a tuple z of E(J) has the same comparison over every bounded list from B." Proof, sentence by sentence: "Shrink J\textasteriskcentered{} to J together with supports for z\textasteriskcentered{}" (\texttt{general\_615\_supports}); "Choose a bounded test cardinal χ < µ at least the tuple length and the testing bound" (\texttt{TestingBound}); "By Lemma 6.14, there is a bounded S ⊆ J ∖ V containing the supports ... one can move Q to a list in S, preserving all order comparisons and equalities relative to R and T\textasteriskcentered{}, as well as its side of V" (\texttt{lemma\_6\_14}, color = side of \texttt{Vs}); "Saturation for bounded K-diagrams in E(S ∪ V) therefore realizes the joint diagram of z\textasteriskcentered{} with this entire list, producing z. The diagram on that parameter list is the same in both presentations by naturalness" (\texttt{general\_615\_saturated\_in\_object}, \texttt{PresentationData.natural}); "Naturality and the diagram chosen in E(S ∪ V) give D(z, q) = D(z, q') = D(z\textasteriskcentered{}, q') = D(z\textasteriskcentered{}, q)"; "Both tuples have placed comparisons over the original permitted layout, so its testing bound gives equality on every bounded test" (\texttt{TestingBound}). Here \texttt{Jt ⊇ slot(I)} carries the substrip \texttt{Vs} of size \texttt{µ} and \texttt{J*} is any enlargement of \texttt{I}.

\textbf{Theorem} (\texttt{general\_615\_realize\_in\_substrip}). Assembly: the placed comparison \texttt{z*} of \texttt{d} in an enlargement \texttt{J*} (\texttt{general\_lemma\_6\_5}) is moved into \texttt{G(Jt)} (\texttt{general\_615\_shift\_to\_substrip}), and the diagrams compose (\texttt{diagram\_trans}).

\textbf{Theorem} (\texttt{general\_615\_tower\_step}). \textbf{Step 2 (\texttt{general\_615\_tower\_step}).} One stage of the \texttt{ω}-tower: a lift \texttt{prev} of the bounded list \texttt{jl} into \texttt{G(X n)} extends, along a bounded enlargement \texttt{jl' ∘ ι = jl}, to a lift into \texttt{G(X (n+1))} compatible with the stage inclusion (analog of \texttt{infra\_615\_tower\_step}).

\textbf{Theorem} (\texttt{infra\_615\_scheme\_vertex\_tower}). \textbf{\texttt{infra\_615\_scheme\_vertex\_tower}.} Vertexwise countable strong towers of \texttt{B}, combined into an increasing \texttt{ℕ}-chain of occurrence lists of size \texttt{< μ} that exhaust every occurrence of \texttt{B}.

At a closure-tail level \texttt{μ ∈ C.tail} (so \texttt{μ} is a working level of \texttt{C.P}: countable cofinality, \texttt{ls K < μ}), apply \texttt{exists\_strong\_tower} at each vertex of the finite shape \texttt{S}, then take the sigma of stage carriers. Supplies the covering lists for \texttt{infra\_615\_scheme\_stage\_lifts} / \texttt{SatisfiesExhaustion}. Exposes the underlying towers \texttt{(M, j)} for vertexwise gluing.

\textbf{Theorem} (\texttt{infra\_615\_scheme\_stage\_lifts}). \textbf{\texttt{infra\_615\_scheme\_stage\_lifts}.} Covering lists from \texttt{infra\_615\_scheme\_vertex\_tower}, realized stagewise into \texttt{G(T.X (n+1))} by \texttt{general\_615\_tower\_step}, starting with a prescribed lift in \texttt{G(T.X 0)} and retaining it along stage inclusions. Supplies the \texttt{Lifts} / DiagramEq matches for the ℕ-chain exhaustion criterion, and exposes \texttt{(M, j)} for gluing.

\textbf{Theorem} (\texttt{lifts\_diagramEq}). Diagram equality of a lift with its list, by restricting \texttt{Lifts} to the empty parameter list.

\textbf{Theorem} (\texttt{infra\_615\_scheme\_strong\_of\_lifts}). \textbf{\texttt{infra\_615\_scheme\_strong\_of\_lifts}.} Def 5.2(4): the image of a nested enumeration of a strong submodel under a diagram match enumerates a strong submodel of the target. At one level the match is an isomorphism of the containing objects; restrict to the strong submodel (scheme form of \texttt{exists\_strong\_of\_liftsTuple}).

\textbf{Theorem} (\texttt{infra\_615\_scheme\_stage\_strong}). \textbf{\texttt{infra\_615\_scheme\_stage\_strong}.} Def 5.2(4) compatible increasing strong images: from \texttt{infra\_615\_scheme\_stage\_lifts} and \texttt{infra\_615\_scheme\_strong\_of\_lifts}, build retained stage maps \texttt{Sₙ : Mₙ → G(X(n+1))} with \texttt{Sₙ₊₁(ι x) = arrIncₙ(Sₙ x)} (FreshStripAbstract \texttt{S} / \texttt{hS}).

\textbf{Theorem} (\texttt{infra\_615\_scheme\_arrow\_glue}). \textbf{\texttt{infra\_615\_scheme\_arrow\_glue}.} Def 5.2(4) close: postcompose retained stage strong maps into \texttt{G(Γ)} (\texttt{ycl} / \texttt{push\_step}), glue by \texttt{exists\_strong\_of\_nat\_exhaustion}, assemble \texttt{SystemArrow} (edge naturality), discharge \texttt{permitted} by \texttt{SatisfiesExhaustion}, and prove base commutation (\texttt{push\_base}).

\textbf{Theorem} (\texttt{general\_615\_first\_lift}). Realize a bounded tuple in the first fresh substrip, leaving the rest of the tower available for a prescribed-image exhaustion.

\textbf{Theorem} (\texttt{general\_615\_tower\_exhaust\_prescribed}). Exhaust the extension while retaining an already chosen lift in the first substrip.

\textbf{Theorem} (\texttt{general\_615\_tower\_exhaust}). \textbf{Step 3 (\texttt{general\_615\_tower\_exhaust}), with edge naturality.}

\textbf{Theorem} (\texttt{exists\_admissible\_strip\_tower}). A common admissible fresh-strip tower for both clauses of Theorem 6.6.

\textbf{Theorem} (\texttt{general\_66\_amalgamation}). \textasteriskcentered{}\textasteriskcentered{}Theorem 6.6, amalgamation (\texttt{general\_66\_amalgamation the source A⁺ = G(I ⊕ₗ (ℕ ×ₗ lvlOrder μ))} over \texttt{A = G(I)} by \texttt{general\_615\_tower\_exhaust}.

\textbf{Theorem} (\texttt{general\_66\_sufficiency}). \textasteriskcentered{}\textasteriskcentered{}Theorem 6.6, sufficiency (\texttt{general\_66\_sufficiency the source v₀}, \texttt{v₁} "agree on all parameter queries in A of size at most g(|v\_i| + ℵ₀)", an amalgam over \texttt{A} identifying them exists.

\textbf{Theorem} (\texttt{general\_theorem\_6\_6}). \textasteriskcentered{}\textasteriskcentered{}Theorem 6.6 for a scheme (\texttt{general\_theorem\_6\_6 the source A = G(I)}, padded; the amalgam is an object \texttt{Z} with permitted arrows from \texttt{B₀}, \texttt{B₁}, commuting over \texttt{A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/General615.lean}{AEC/Section6/General615.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The value \texttt{F(J)} of a natural presentation at an order \texttt{J} of eligible size \texttt{μ} is}{The value F(J) of a natural presentation at an order J of eligible size mu is}}\label{lean:AEC.Section6.infra_615s_level_iso}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.General615} (sections/06-calculus.tex, lines 750--756).}\par\smallskip

This module establishes the following: the value \texttt{F(J)} of a natural presentation at an order \texttt{J} of eligible size \texttt{μ} is.

\textbf{Theorem} (\texttt{infra\_615s\_level\_iso}). \textbf{\texttt{F(J)} is isomorphic to every object at its level (\texttt{infra\_615s\_level\_iso}).}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/infra_615s_level_iso.lean}{AEC/Section6/infra\_615s\_level\_iso.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The instance \texttt{G = F} of Proposition 6.15's presentation data (Corollary 6.16)}{The instance G = F of Proposition 6.15's presentation data (Corollary 6.16)}}\label{lean:AEC.Section7.GeneralPresentationF}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.General615} (sections/06-calculus.tex, lines 750--756).}\par\smallskip

For \texttt{G = F} the orders at which \texttt{G(J) the source S ∪ V} used at  is padded.

\textbf{Theorem} (\texttt{isPadded\_of\_embedding}). Padding transfers along an order embedding into an order of the same cardinality (Lemma 5.4: "Their images are well-ordered; if necessary, enlarge each image by a padding subset in the target"). This is the \texttt{adm\_mono} field of the presentation data for \texttt{G = F}.

\textbf{Definition} (\texttt{UnionArr}). An auxiliary construction, as displayed in the listing.

\textbf{Definition} (\texttt{UnionElt}). An auxiliary construction, as displayed in the listing.

\textbf{Structure} (\texttt{UnionDiagram}). The data packaged in its fields, as displayed in the listing.

\textbf{Structure} (\texttt{PartUnion}). A union of the subdiagram on \texttt{s}, including its factorization property at larger levels.

\textbf{Theorem} (\texttt{PartUnion.hom\_ext}). Under the hypotheses displayed in its signature, \texttt{f = g}.

\textbf{Structure} (\texttt{UnionTags}). Small ambient sets into which the vertex diagrams embed compatibly. These continue to bound every directed subdiagram, even if its indices miss the chosen global representatives.

\textbf{Definition} (\texttt{UnionCover}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{UnionDiagram.vertex}). A construction producing a term of \texttt{DirectedSystem K.τ}.

\textbf{Theorem} (\texttt{unionTags\_of\_cover}). Under the hypotheses displayed in its signature, \texttt{Nonempty (UnionTags D)}.

\textbf{Theorem} (\texttt{UnionTags.cover}). Under the hypotheses displayed in its signature, \texttt{UnionCover D}.

\textbf{Theorem} (\texttt{PartUnion.tag}). Under the hypotheses displayed in its signature, \texttt{∃ t : UnionElt B.obj v ↪ T.carrier v, ∀ i hi x, t ((B.incl i hi).onVertex v x) = T.tag i v x}.

\textbf{Theorem} (\texttt{union\_of\_nested}). Glue unions of nested directed subfamilies. The maps between stages are the unique factorizations of their inclusions, and the same uniqueness glues maps into any ambient object.

\textbf{Theorem} (\texttt{union\_of\_top}). A subdiagram with a greatest member already has its union.

\textbf{Theorem} (\texttt{union\_of\_countable}). Under the hypotheses displayed in its signature, \texttt{Nonempty (PartUnion D s)}.

\textbf{Theorem} (\texttt{directed\_hulls}). Close small seeds under the chosen binary upper bound. Each stage costs at most \texttt{max \#seed ℵ₀}, also when the cardinal of the full index set is singular.

\textbf{Theorem} (\texttt{union\_by\_cardinal}). Under the hypotheses displayed in its signature, \texttt{Nonempty (PartUnion D Set.univ)}.

\textbf{Theorem} (\texttt{general\_54\_directed\_union}). \textasteriskcentered{}\textasteriskcentered{}Directed unions (\texttt{general\_54\_directed\_union the source τ}: a continuous increasing union of directed subfamilies of size \texttt{< τ}, a chain of arrows by the common-upper-bound part, and the chain clause of Definition 5.2(1).

\textbf{Theorem} (\texttt{general\_54\_wellOrdered\_directed}). \textbf{Well-ordered subsets of a padded order (\texttt{general\_54\_wellOrdered\_directed}).} Lemma 5.4 : "Fix a well-ordered subset J₀ ⊆ I of size µ. Let J consist of all well-ordered subsets of I of size µ. A union of two well-ordered subsets is well-ordered ... Thus J is directed under inclusion. Every finite subset of I is contained in a member, namely its union with J₀."

\textbf{Structure} (\texttt{PaddedPresentation}). The presentation of a padded order \texttt{I} of eligible size \texttt{µ} (Lemma 5.4): an object \texttt{X} identified with \texttt{F(I)} (\texttt{e}, compatible with the specified maps), receiving the presentations \texttt{P.pres J} of the well-ordered subsets \texttt{J ⊆ I} of size \texttt{µ} by permitted arrows that are substitution along \texttt{J ⊆ I} (\texttt{sub}), with the common-upper-bound property (\texttt{factor}): coherent permitted arrows from all \texttt{P.pres J} into an object at an eligible level \texttt{ν ≥ µ} factor through \texttt{X} by a permitted arrow.

\textbf{Definition} (\texttt{Piece}). An auxiliary construction, as displayed in the listing.

\textbf{Theorem} (\texttt{piece\_contains}). Under the hypotheses displayed in its signature, \texttt{∃ J : Piece I, (s : Set I) ⊆ J.1}.

\textbf{Theorem} (\texttt{piece\_cover}). It suffices to take one full-sized piece for each finite support. Its charts jointly cover the template, even though the family of \emph{all} full-sized pieces may be much larger.

\textbf{Theorem} (\texttt{compare\_piece\_limits}). Two jointly covering cocones of embeddings identify their vertices by a unique chart comparison; on a component it just takes one canonical embedding to the other.

\textbf{Theorem} (\texttt{general\_54\_padded\_object}). \textbf{Padded presentations are objects (\texttt{general\_54\_padded\_object}).} Lemma 5.4 : "Consequently F (I) is an object whenever I has eligible cardinality µ and contains a well-ordered subset of cardinality µ." Proof : "The finite-support description of the template identifies ⋃ F (I) = ⋃\_\{J∈J\} F (J). The union has cardinality µ, and the directed assertion applies."

\textbf{Theorem} (\texttt{general\_54\_padded\_arrow}). \textbf{Arrows between padded orders (\texttt{general\_54\_padded\_arrow}).} Lemma 5.4 : "Order embeddings between padded orders induce arrows, also between different eligible levels." Proof : "For an order embedding I → I', first restrict to well-ordered suborders of the source. Their images are well-ordered; if necessary, enlarge each image by a padding subset in the target. The known order arrows and the common-upper-bound assertion give the induced map on the total union as an arrow."

\textbf{Theorem} (\texttt{general\_54\_padded\_natural}). \textbf{Naturality on padded orders (\texttt{general\_54\_padded\_natural}).} Lemma 5.4 : "If the diagram conditions of the package hold, diagrams on bounded term lists in padded orders are natural as well." Proof : "two occurrences of the same bounded support pattern in orders can be identified by amalgamating the orders over that suborder ... Append a well-order of sufficiently large eligible cardinality to make the amalgam padded. The two order arrows identify the term lists there. Diagram preservation proves their naturalness."

\textbf{Theorem} (\texttt{general\_presentationData\_F}). \textbf{The presentation data for \texttt{G = F} (\texttt{general\_presentationData\_F}).} For a working package \texttt{W}, across the eligible levels (\texttt{NaturalPresentation}), the template \texttt{F = W.template} with its finite-support labels is presentation data in the sense of Proposition 6.15 with \texttt{Adm} = padding: \texttt{F(J)} is an object for padded \texttt{J} of size \texttt{µ the source adm\_mono} is \texttt{isPadded\_of\_embedding}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/GeneralPresentationF.lean}{AEC/Section7/GeneralPresentationF.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 756--760 --- Proposition 6.15}
Assume
also that these labels represent every element of $G(J)$.
Require $\mu$ to exceed the cardinality of the label set of $G$ and
to be closed under the bounds below with that cardinal included in
their fixed input data.
\end{sourcequote}

\subsubsection{\texorpdfstring{Fresh strips for Proposition 6.15}{Fresh strips for Proposition 6.15}}\label{lean:AEC.Section6.FreshStrip}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 762--768 --- Proposition 6.15}
Put $A=G(J)$.  Insert into $J$ a fresh convex strip of size $\mu$
with countably many disjoint convex substrips, each of size $\mu$,
and denote the resulting object by $A^+$.  Then every same-level
extension of $A$ embeds into $A^+$ over $A$.  In particular this
applies to $G=F$ and to well-ordered presentations.  No separate
union or categoricity assertion for a category of $G$-presentations
is required.
\end{sourcequote}

Same-level packaging for \texttt{SingleModelData}, with \texttt{G = P.E}. Two constructions live here:

\texttt{infra\_615\_terminal} — the one-sided enlargement \texttt{J ⊕ₗ (ℕ ×ₗ lvlOrder μ)}. Every old position lies to the left of every fiber. This is infrastructure, not Proposition 6.15. \textasteriskcentered{} The two-sided enlargement used by \texttt{proposition\_6\_15}: a cut of \texttt{J}, a convex strip of countably many \texttt{μ}-fibers inserted at the cut, and old points on both sides. Side-of-strip colors are passed to Lemma 6.14 and used when a realized support sits in the fresh fiber.

A general presentation \texttt{G ≠ P.E} is not claimed.

\textbf{Theorem} (\texttt{infra\_615\_pad\_mono\_arg}). The padded profile recursion is monotone in the tuple-length parameter.

\textbf{Definition} (\texttt{infra\_615\_tower}). Countable tower closing \texttt{\{D.t, P.g\}} and the profile recursion at every smaller length.

\textbf{Theorem} (\texttt{infra\_615\_tower\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono (infra\_615\_tower P κ)}.

\textbf{Theorem} (\texttt{infra\_615\_tower\_le\_iSup}). Under the hypotheses displayed in its signature, \texttt{infra\_615\_tower P κ n ≤ ⨆ n, infra\_615\_tower P κ n}.

\textbf{Definition} (\texttt{infra\_615\_closed}). Eligible levels at which every smaller infinite length is profile-recursion closed. Approximation sequences for the exhaustion are taken at those lengths.

\textbf{Theorem} (\texttt{infra\_615\_tail}). Under the hypotheses displayed in its signature, \texttt{infra\_615\_closed P ⊆ P.eligible ∧ ∀ κ : Cardinal.\{u\}, ∃ μ, κ ≤ μ ∧ μ ∈ infra\_615\_closed P}.

\textbf{Definition} (\texttt{FreshOrder}). \texttt{J} with a terminal strip of countably many copies of the level well-order.

\textbf{Definition} (\texttt{freshFiber}). The \texttt{n}-th fiber, sitting in the right summand.

\textbf{Theorem} (\texttt{freshFiber\_subset\_inr}). Under the hypotheses displayed in its signature, \texttt{freshFiber (J := J) μ n ⊆ Set.range Sum.inr}.

\textbf{Theorem} (\texttt{freshFiber\_card}). Under the hypotheses displayed in its signature, \texttt{\#(freshFiber (J := J) μ n) = μ}.

\textbf{Theorem} (\texttt{freshFiber\_disjoint}). Under the hypotheses displayed in its signature, \texttt{Pairwise (Disjoint on freshFiber (J := J) μ)}.

\textbf{Theorem} (\texttt{freshFiber\_convex}). Under the hypotheses displayed in its signature, \texttt{IsConvexRegion (freshFiber (J := J) μ n)}.

\textbf{Theorem} (\texttt{freshOrder\_card}). Under the hypotheses displayed in its signature, \texttt{\#(ℕ ×ₗ lvlOrder μ) = μ}.

\textbf{Theorem} (\texttt{infra\_615\_realize\_in\_substrip}). A bounded tuple in a strong \texttt{μ}-extension of \texttt{E(I)} lifts in \texttt{E(Jt)}. \texttt{color i = 0} means \texttt{slotEmb i} is strictly left of \texttt{Vs}, and \texttt{color i = 1} means it is strictly right. Lemma 6.14 is applied to this color, and the color conjunct is used when a support of the realized tuple sits in \texttt{Vs}.

\textbf{Theorem} (\texttt{infra\_615\_realize\_at\_cut}). The case of \texttt{infra\_615\_realize\_in\_substrip} where the substrip is the image of the standard fiber \texttt{fiberEmb : lvlOrder μ ↪o Jt}.

\textbf{Theorem} (\texttt{infra\_615\_realize\_in\_fiber}). Terminal special case of \texttt{infra\_615\_realize\_at\_cut}: the fiber is the right summand of \texttt{I ⊕ₗ lvlOrder μ}, so every old position has color \texttt{0}.

\textbf{Definition} (\texttt{StripBase}). \texttt{Base 0 = J}, and \texttt{Base (n+1)} appends one fresh copy of the level well-order.

\textbf{Instance} (\texttt{stripBase\_linear}). The canonical instance \texttt{LinearOrder (StripBase (J := J) μ n)}.

\textbf{Instance} (\texttt{stripBase\_nonempty}). The canonical instance \texttt{Nonempty (StripBase (J := J) μ n)}.

\textbf{Instance} (\texttt{stripBase\_wf}). The canonical instance \texttt{WellFoundedLT (StripBase (J := J) μ n)}.

\textbf{Theorem} (\texttt{stripBase\_card}). Under the hypotheses displayed in its signature, \texttt{\#(StripBase (J := J) μ n) = μ}.

\textbf{Definition} (\texttt{stripBaseFun}). Send \texttt{Base n} into the terminal strip: previous points stay, and the newest summand is fiber \texttt{n - 1}.

\textbf{Theorem} (\texttt{stripBaseFun\_lt\_fiber}). Under the hypotheses displayed in its signature, \texttt{stripBaseFun μ n x < Sum.inrₗ (toLex (n, a))}.

\textbf{Theorem} (\texttt{stripBaseFun\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono (stripBaseFun (J := J) μ n)}.

\textbf{Definition} (\texttt{stripBaseEmb}). A construction producing a term of \texttt{StripBase (J := J) μ n ↪o FreshOrder J μ}.

\textbf{Definition} (\texttt{baseIncl}). The far-left copy of \texttt{J} in the segment that already contains the first \texttt{n} fibers.

\textbf{Theorem} (\texttt{stripBaseFun\_left}). Under the hypotheses displayed in its signature, \texttt{stripBaseFun μ (n + 1) (Sum.inlₗ x) = stripBaseFun μ n x}.

\textbf{Theorem} (\texttt{baseIncl\_push}). Under the hypotheses displayed in its signature, \texttt{(baseIncl μ n).trans (stripBaseEmb μ (n + 1)) = sumLexEmbedLeftIncl J (ℕ ×ₗ lvlOrder μ)}.

\textbf{Theorem} (\texttt{stripBase\_step}). Appending one fiber and reading it in the terminal strip is the previous segment.

\textbf{Theorem} (\texttt{infra\_615\_push\_step}). Under the hypotheses displayed in its signature, \texttt{P.E.map (stripBaseEmb μ (n + 2)) (P.E.map (sumLexEmbedLeftIncl (StripBase (J := J) μ (n + 1)) (lvlOrder μ)) x) = P.E.map (stripBaseEmb μ (n + 1)) x}.

\textbf{Theorem} (\texttt{infra\_615\_push\_base}). Under the hypotheses displayed in its signature, \texttt{P.E.map (stripBaseEmb μ (n + 1)) (P.E.map (baseIncl (J := J) μ n) a) = P.E.map (sumLexEmbedLeftIncl J (ℕ ×ₗ lvlOrder μ)) a}.

\textbf{Theorem} (\texttt{infra\_615\_transport}). A lift realized in an amalgam over \texttt{E(S)} is a lift over \texttt{E(I)}, once the amalgam identifies the two copies of \texttt{E(I)}.

\textbf{Theorem} (\texttt{infra\_615\_step}). One inductive step: amalgamate the assigned segment with \texttt{B}, realize the next enumeration in the following fiber, and keep the lift over the original base.

\textbf{Theorem} (\texttt{infra\_615\_exhaust\_embed}). Every same-level strong extension of \texttt{E(J)} embeds strongly into \texttt{E(J ⊕ₗ H)} over the left inclusion. Countable strong tower, amalgamation with the segment used so far, one fiber per stage, then a countable union of the strong copies.

\textbf{Theorem} (\texttt{infra\_615\_transport\_emb}). A lift along an arbitrary order embedding, not only a terminal sum.

\textbf{Theorem} (\texttt{eq\_inlₗ}). Under the hypotheses displayed in its signature, \texttt{x = Sum.inlₗ a}.

\textbf{Theorem} (\texttt{eq\_inrₗ}). Under the hypotheses displayed in its signature, \texttt{x = Sum.inrₗ b}.

\textbf{Definition} (\texttt{MTop}). Full enlargement: left copy, every fiber, right copy.

\textbf{Definition} (\texttt{baseIntoFun}). Read \texttt{L ⊕ₗ R} in the full enlargement: left stays left of the strip, right stays right.

\textbf{Theorem} (\texttt{baseIntoFun\_inl}). Under the hypotheses displayed in its signature, \texttt{baseIntoFun (L := L) (R := R) μ (Sum.inlₗ l) = Sum.inlₗ l}.

\textbf{Theorem} (\texttt{baseIntoFun\_inr}). Under the hypotheses displayed in its signature, \texttt{baseIntoFun (L := L) (R := R) μ (Sum.inrₗ r) = Sum.inrₗ (Sum.inrₗ r)}.

\textbf{Definition} (\texttt{baseInto}). A construction producing a term of \texttt{(L ⊕ₗ R) ↪o MTop (L := L) (R := R) μ}.

\textbf{Theorem} (\texttt{baseInto\_apply}). Under the hypotheses displayed in its signature, \texttt{baseInto (L := L) (R := R) μ x = baseIntoFun (L := L) (R := R) μ x}.

\textbf{Theorem} (\texttt{sum\_card\_lr}). Under the hypotheses displayed in its signature, \texttt{\#L + \#R = μ}.

\textbf{Theorem} (\texttt{mtop\_card}). Under the hypotheses displayed in its signature, \texttt{\#(MTop (L := L) (R := R) μ) = μ}.

\textbf{Definition} (\texttt{midStrip}). A construction producing a term of \texttt{Set (MTop (L := L) (R := R) μ)}.

\textbf{Definition} (\texttt{midV}). A construction producing a term of \texttt{Set (MTop (L := L) (R := R) μ)}.

\textbf{Theorem} (\texttt{midV\_subset}). Under the hypotheses displayed in its signature, \texttt{midV (L := L) (R := R) μ n ⊆ midStrip (L := L) (R := R) μ}.

\textbf{Theorem} (\texttt{midV\_card}). Under the hypotheses displayed in its signature, \texttt{\#(midV (L := L) (R := R) μ n) = μ}.

\textbf{Theorem} (\texttt{midStrip\_card}). Under the hypotheses displayed in its signature, \texttt{\#(midStrip (L := L) (R := R) μ) = μ}.

\textbf{Theorem} (\texttt{lexNat\_between}). Under the hypotheses displayed in its signature, \texttt{∃ c, p = toLex (n, c)}.

\textbf{Theorem} (\texttt{midV\_disjoint}). Under the hypotheses displayed in its signature, \texttt{Pairwise (Function.onFun Disjoint (midV (L := L) (R := R) μ))}.

\textbf{Theorem} (\texttt{midV\_convex}). Under the hypotheses displayed in its signature, \texttt{IsConvexRegion (midV (L := L) (R := R) μ n)}.

\textbf{Theorem} (\texttt{midStrip\_convex}). Under the hypotheses displayed in its signature, \texttt{IsConvexRegion (midStrip (L := L) (R := R) μ)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/FreshStrip.lean}{AEC/Section6/FreshStrip.lean}}\par\smallskip

\subsubsection{\texorpdfstring{An abstract substrip tower for Proposition 6.15}{An abstract substrip tower for Proposition 6.15}}\label{lean:AEC.Section6.FreshStripAbstract}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.FreshStrip} (sections/06-calculus.tex, lines 762--768).}\par\smallskip

The proof of \texttt{infra\_615\_middle\_exhaust} builds the enlargement as \texttt{L ⊕ₗ (ℕ ×ₗ lvlOrder μ) ⊕ₗ R}. Here the enlargement is an ambient order \texttt{Γ} with an increasing sequence of subsets \texttt{X n}, each of size \texttt{µ}, each step adding a fresh substrip of size \texttt{µ} lying on one side of each older point. \texttt{infra\_615\_tower\_exhaust} is the \texttt{ω}-tower, with every stage realized by \texttt{infra\_615\_realize\_in\_substrip}.

\textbf{Structure} (\texttt{StripTower}). The \texttt{ω}-tower of subsets of an ambient order \texttt{Γ} over a base order \texttt{J} (embedded by \texttt{emb}).

\textbf{Theorem} (\texttt{X\_mono\_le}). Under the hypotheses displayed in its signature, \texttt{T.X n ⊆ T.X m}.

\textbf{Theorem} (\texttt{baseMem}). Under the hypotheses displayed in its signature, \texttt{T.emb j ∈ T.X n}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{Nonempty ↥(T.X n)}.

\textbf{Definition} (\texttt{inc}). Stage inclusion.

\textbf{Definition} (\texttt{bse}). The base order inside stage \texttt{n}.

\textbf{Definition} (\texttt{ycl}). Stage \texttt{n} inside \texttt{Γ}.

\textbf{Theorem} (\texttt{bse\_inc}). Under the hypotheses displayed in its signature, \texttt{(T.bse n).trans (T.inc n) = T.bse (n + 1)}.

\textbf{Theorem} (\texttt{inc\_ycl}). Under the hypotheses displayed in its signature, \texttt{(T.inc n).trans (T.ycl (n + 1)) = T.ycl n}.

\textbf{Theorem} (\texttt{bse\_ycl}). Under the hypotheses displayed in its signature, \texttt{(T.bse n).trans (T.ycl n) = T.emb}.

\textbf{Definition} (\texttt{fresh}). The fresh substrip added at step \texttt{n}, inside stage \texttt{n + 1}.

\textbf{Theorem} (\texttt{fresh\_card}). Under the hypotheses displayed in its signature, \texttt{\#(↥(T.fresh n)) = μ}.

\textbf{Theorem} (\texttt{fresh\_side}). Under the hypotheses displayed in its signature, \texttt{(∀ a ∈ T.fresh n, T.inc n x < a) ∨ (∀ a ∈ T.fresh n, a < T.inc n x)}.

\textbf{Theorem} (\texttt{push\_step}). Under the hypotheses displayed in its signature, \texttt{P.E.map (T.ycl (n + 2)) (P.E.map (T.inc (n + 1)) x) = P.E.map (T.ycl (n + 1)) x}.

\textbf{Theorem} (\texttt{push\_base}). Under the hypotheses displayed in its signature, \texttt{P.E.map (T.ycl (n + 1)) (P.E.map (T.bse (n + 1)) a) = P.E.map T.emb a}.

\textbf{Theorem} (\texttt{infra\_615\_realize\_in\_substrip\_side}). \texttt{infra\_615\_realize\_in\_substrip} with the colors replaced by the side condition.

\textbf{Theorem} (\texttt{infra\_615\_tower\_step}). One stage of the tower: the abstract analog of \texttt{infra\_615\_middle\_step}.

\textbf{Theorem} (\texttt{infra\_615\_tower\_exhaust}). Every same-level strong extension of \texttt{E(J)} embeds into \texttt{E(Γ)} over \texttt{emb}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/FreshStripAbstract.lean}{AEC/Section6/FreshStripAbstract.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Proposition 6.15 for a prescribed strip order}{Proposition 6.15 for a prescribed strip order}}\label{lean:AEC.Section6.FreshStripGeneral}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.FreshStrip} (sections/06-calculus.tex, lines 762--768).}\par\smallskip

Proposition 6.15 inserts into \texttt{J} a fresh convex strip of size \texttt{µ} with countably many disjoint convex substrips, each of size \texttt{µ}. \texttt{fid\_615\_arbitrary\_strip} is that statement for \texttt{G = P.E} and an arbitrary strip; \texttt{infra\_615\_gap\_transfer\_arbitrary} is its form at a cut of \texttt{J} (Lemma 8.3 invokes it with a prescribed saturated strip \texttt{W}), and \texttt{infra\_615\_strip\_enlargement} supplies the standard enlargement \texttt{J ⊕ₗ (ℕ ×ₗ lvlOrder μ)}.

\textbf{Theorem} (\texttt{infra\_615\_stripTower\_of\_strip}). \textbf{The \texttt{ω}-tower of a fresh strip.} The order-theoretic content of Proposition 6.15: an enlargement \texttt{Jplus = range emb ⊔ strip} with a convex strip of size \texttt{μ} carrying countably many disjoint convex substrips of size \texttt{μ} gives a \texttt{StripTower} over \texttt{emb} (stage \texttt{n} is \texttt{range emb ∪ V 0 ∪ … ∪ V (n-1)}).

\textbf{Theorem} (\texttt{fid\_615\_arbitrary\_strip}). Then every same-level extension of \texttt{A = P.E(J)} embeds strongly into \texttt{A⁺} over \texttt{A}. \texttt{J⁺} is \texttt{J ⊔ strip}, with \texttt{J} order-embedded by \texttt{emb} and the strip a convex region disjoint from the image. The proof is the \texttt{ω}-tower of \texttt{infra\_615\_tower\_exhaust} (\texttt{FreshStripAbstract.lean}) over \texttt{X n = range emb ∪ V 0 ∪ … ∪ V (n-1)}, each stage realized in the next substrip by \texttt{infra\_615\_realize\_in\_substrip}: by model saturation of \texttt{G(S ∪ V)}, which is a level object "because \texttt{|V| = µ}", no placement lemma is needed.

\textbf{Theorem} (\texttt{infra\_615\_middle\_exhaust}). Every same-level strong extension of \texttt{E(L ⊕ₗ R)} embeds into \texttt{E(MTop)} over the inclusion that keeps \texttt{L} on the left of the strip and \texttt{R} on the right. This is \texttt{fid\_615\_arbitrary\_strip} for \texttt{MTop = L ⊕ₗ (ℕ ×ₗ lvlOrder μ) ⊕ₗ R}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/FreshStripGeneral.lean}{AEC/Section6/FreshStripGeneral.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Sections 6.15–7.13: scope of the proved package (\texttt{fid\_67\_general\_package})}{Sections 6.157.13: scope of the proved package (fid\_67\_general\_package)}}\label{lean:AEC.Section7.GeneralPackage}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.FreshStrip} (sections/06-calculus.tex, lines 762--768).}\par\smallskip

It is not a theorem giving all twelve paper results for an arbitrary \texttt{W} on one common tail.

\textbf{Arbitrary shape and working scheme.} Under \texttt{CategoricalUnbounded K} and Convention 5.3, \texttt{general\_levelClosure} gives an unbounded closure tail inside the supplied subclass \texttt{T5}. Proposition 6.15 uses a natural presentation of \texttt{W.template} on admissible orders; 6.16 gives approximate retractions, and 6.17 gives tied descent across levels. In Section 7, 7.2 gives isolation through restriction, 7.3 uses an untied free marginal in its dichotomy, and 7.6 descends a fragment pushed from the smaller base, all with same-level hosts. These are not the stronger tied or arbitrary-fragment versions. \textasteriskcentered{} \textbf{Path A only.} Propositions 7.5 and 7.8, Theorems 7.9 and 7.13, and Lemmas 7.11–7.12 require \texttt{oneVertexShape} and \texttt{W = Cl.P.scheme}. The 7.5 wrapper uses ordinary schemes and same-level targets; 7.9 allows a realizing target at a larger eligible level. The list results use the single-model tied product, continuity and witnessing-chain proofs.

\texttt{General.LevelClosure W T5} supplies class-level data \texttt{Cl.P} and closure points, not an identification of \texttt{W} with its single-model scheme. The unrestricted calculus and isolation needed for the derived schemes in Section 8 remain unproved.

\textbf{Definition} (\texttt{levelClosure\_single}). The level closure of the Prop 5.6 scheme, for the eligible subclass \texttt{T = P.eligible}: the data \texttt{P} itself, with the closure tail \texttt{infra\_78\_closedTail P} (\texttt{levelClosure\_single\_tail}).

\textbf{Definition} (\texttt{singleModelData\_of\_categorical}). The K-level data of Proposition 4.2 (stable diagram \texttt{D}), Theorem 2.6 (order presentation \texttt{E}) and Proposition 4.8 (placed-testing bound \texttt{g}) for a class categorical in unboundedly many cardinals, as in the proof of Proposition 5.6.

\textbf{Theorem} (\texttt{general\_levelClosure}). Paper (Section 7 preamble): "We retain the eligible-subclass hypothesis of Convention 5.3; every larger auxiliary sufficiently closed level below is chosen in its unbounded refined subclass." Convention 5.3: "The input eligible class S must contain a fixed definable unbounded subclass T closed under suprema of strictly increasing countable sequences. ... For a fixed definable bound function, choose successive members of T beyond all its values on the ordinals below the previous member, and take their countable supremum. This gives arbitrarily large members of T strictly closed under that bound. ... For a limit-point refinement ... use \{µ ∈ T: sup(T ∩ µ) = µ > 0\}." Proof: the K-level data \texttt{D, g, E} (\texttt{singleModelData\_of\_categorical}) and the tower of \texttt{infra\_78\_closedTowerT\_sup\_mem}, whose successive members are chosen in \texttt{T}. No claim that all eligible levels are closure points is made.

\textbf{Theorem} (\texttt{general\_proposition\_6\_15}). \textbf{General-scheme port (\texttt{fid\_67\_general\_package}).} \textbf{Proposition 6.15} (Universality of a fresh strip), for a presentation \texttt{G = W.template the source G} with the following properties: it has a fixed set of finite-support labels (\texttt{fs}); every presentation \texttt{G(J)} used below, for an order of size \texttt{µ}, is an object of \texttt{C} at level \texttt{µ}; order embeddings give \texttt{C}-arrows; and the diagrams of its term lists are natural ... Assume also that these labels represent every element of \texttt{G(J)} (\texttt{fs.realize\_surjective}). Require \texttt{µ} to exceed the cardinality of the label set of \texttt{G} (\texttt{hlab}) and to be closed under the bounds below ... Put \texttt{A = G(J)}. Insert into \texttt{J} a fresh convex strip of size \texttt{µ} with countably many disjoint convex substrips, each of size \texttt{µ}, and denote the resulting object by \texttt{A⁺}. Then every same-level extension of \texttt{A} embeds into \texttt{A⁺} over \texttt{A}." The object, arrow and naturality hypotheses are \texttt{General.NaturalPresentation W fs Adm} (\texttt{G the source T} is closed under \texttt{G}'s testing function ("For a different fixed natural layout, use its testing function in the same formula"); the extension is \texttt{f : A → B} permitted, and the embedding \texttt{g : B → A⁺} is permitted with \texttt{g ∘ f = G(emb)} (through the identifications \texttt{G.e}). Definition 5.2(2) supplies these hypotheses only for well-orders (for \texttt{G = F} and padded orders by Lemma 5.4); the Lean \texttt{IsWorkingPackage} does not, so they are carried as \texttt{G}. "every presentation G(J) used below, for an order of size µ, is an object" is \texttt{G.Adm}: \texttt{G} is an object at the orders \texttt{J} with \texttt{Adm J}, a class closed under same-size enlargement (\texttt{adm\_mono}: the enlargements \texttt{J*}, amalgams, tower stages and \texttt{J⁺ ⊇ J} used below). The orders used are \texttt{J} (\texttt{Fact (Adm J) the source S ∪ V} for bounded \texttt{S} and each substrip \texttt{V} (\texttt{hVadm}). For \texttt{G = F}, \texttt{Adm the source ω}-tower \texttt{infra\_615\_stripTower\_of\_strip} and \texttt{general\_615\_tower\_exhaust} (steps \texttt{general\_615\_realize\_in\_substrip}, \texttt{general\_615\_tower\_step}).

\textbf{Definition} (\texttt{retFiberIn}). A construction producing a term of \texttt{β ↪o (ι ×ₗ β)}.

\textbf{Theorem} (\texttt{retFiberIn\_convex}). Under the hypotheses displayed in its signature, \texttt{IsConvexRegion (retFiberIn i '' C)}.

\textbf{Theorem} (\texttt{retWell\_strips}). In \texttt{RetWell μ}, deleting a single outer block leaves exactly the base of a fresh strip. The countably many substrips are the inner fibers of that block.

\textbf{Theorem} (\texttt{ret\_padded}). Under the hypotheses displayed in its signature, \texttt{IsPadded J}.

\textbf{Theorem} (\texttt{retAmalgamationTail}). The strip tail supplies both amalgamation and approximate retractions at the \emph{same} levels. Two arbitrary unbounded tails need not intersect. Public for Section 8 ports that compose Galois types via \texttt{General.isolation\_trans}.

\textbf{Theorem} (\texttt{general\_corollary\_6\_16}). At a closed level, for same-level \texttt{A ≤ B} there is a family of permitted arrows \texttt{B → A}, indexed by the level, such that each occurrence of \texttt{A} is moved only finitely often. Present \texttt{A} on \texttt{RetWell μ} and apply Proposition 6.15 over the complement of each block.

\textbf{Theorem} (\texttt{retMoveRows}). Move a query over a bounded list in the smaller base. The same move works for every row embedded in that list.

\textbf{Theorem} (\texttt{general\_lemma\_6\_17\_at}). The body of \texttt{general\_lemma\_6\_17} for a fixed level closure \texttt{C} and a lower level \texttt{ν} in \texttt{testingClosed C Order.succ} (the class of \texttt{General.general\_tail\_closed\_under}), so that callers can use it on an eligible subclass.

\textbf{Theorem} (\texttt{general\_lemma\_6\_17}). \textbf{General-scheme port (\texttt{fid\_67\_general\_package}).} \textbf{Lemma 6.17} (Descent through approximate retractions). Let \texttt{A ≤ U} be objects at an eligible level \texttt{μ} and \texttt{A' ≤ U'} objects at an eligible level \texttt{ν ≤ μ}, with compatible arrows \texttt{A' ≤ A} and \texttt{U' ≤ U}. Suppose there are arrows \texttt{(rᵢ : U → A : i < ν)} such that every \texttt{a ∈ A} is fixed for all but finitely many \texttt{i}, and \texttt{rᵢ[U'] ⊆ A'} for all \texttt{i}. Then for every tuple \texttt{d} in \texttt{U'} of length less than \texttt{ν}, its actual type over \texttt{A} is the free lift of \texttt{tp(d/A'; U')}.

"Free lift" is tied freeness across levels (\texttt{IsTiedFreeMixed toA (tp(d/A'; U')) (tp(d/A; U))}): on every long approximation sequence of \texttt{tp(d/A'; U')} and every bounded query of \texttt{A} with a mixed sequence-move into \texttt{A'}, the actual type over \texttt{A} answers with the type over \texttt{A'} (the untied \texttt{IsFreeLift} is vacuous, \texttt{AEC/Audit/FreeFromVacuous.lean}; the old wrapper is \texttt{lemma\_6\_17\_untied}). For each bounded query choose more retractions than its exception bound, and use saturation to move the query over both the sequence and the retraction images.

\textbf{Theorem} (\texttt{general\_lemma\_7\_2}). \textbf{General-scheme port (\texttt{fid\_67\_general\_package}).} \textbf{Lemma 7.2.} A projection of a relatively isolated type is relatively isolated, and if \texttt{q = tp(u,c/A)} is isolated relative to \texttt{u} and \texttt{q\_B} is an extension of \texttt{q} over \texttt{B} with free \texttt{u}-marginal, then the joint is the free lift of \texttt{q}.

Full \texttt{IsRelativelyIsolated qB} over \texttt{B} needs a tied-free \texttt{u}-marginal; see \texttt{lemma\_7\_2\_tied}.

\textbf{Theorem} (\texttt{general\_proposition\_7\_5}). \textbf{General-scheme port (\texttt{fid\_67\_general\_package}).} \textbf{Proposition 7.5} (Path-A packaging).

Assembly of \texttt{general\_75\_embed} / \texttt{general\_75\_iso} / \texttt{general\_75\_product\_free}. Mixed-level targets remain on \texttt{proposition\_7\_5} / future general leaves.

\textbf{Theorem} (\texttt{general\_lemma\_7\_6}). \textbf{General-scheme port (\texttt{fid\_67\_general\_package}).} \textbf{Lemma 7.6.} If the free lift of \texttt{q\_A} is isolated relative to \texttt{u} by the push of a list from \texttt{A}, then \texttt{q\_A} is isolated relative to \texttt{u} by that list.

For any working scheme and same-level hosts, \texttt{General.isolation\_descend} identifies the original list \texttt{Z} as the isolating fragment by amalgamating the shared \texttt{u}-marginal. This pushed-fragment statement does not require \texttt{W = C.P.scheme}.

\textbf{Theorem} (\texttt{General.closureTail\_subset\_closedTail}). A closure point inside an eligible subclass is a Path-A closure point: the same smaller levels witness the limit-point condition in the larger eligible class.

\textbf{Theorem} (\texttt{General.SatisfiesContinuityTied.toSingle}). On the single-model scheme, general Definition 7.7 implies its Path-A form. Use its original witness tail and apply its chain condition to the same stages and cocone.

\textbf{Theorem} (\texttt{general\_proposition\_7\_8}). On the single-model scheme \texttt{W = Cl.P.scheme}, the uniform tail is \texttt{Cl.tail ⊆ T5}, chosen before the mark and \texttt{θ}. For each infinite \texttt{θ < μ} a finite mark, or a mark of size at most \texttt{θ} satisfying general Definition 7.7, is realized in a same-level \texttt{U} where every joint with a tuple of length at most \texttt{θ} is isolated relative to the mark. The input type may have a host at another level.

\textbf{Theorem} (\texttt{general\_theorem\_7\_9}). On \texttt{W = Cl.P.scheme}, every finite marginal and every bounded marginal satisfying general Definition 7.7 has an all-dominated realization over its base at each level \texttt{μ ∈ Cl.tail}. Any such realization embeds over the base and the mark into any actual ambient at an eligible \texttt{ν ≥ μ}. The input host need not be at \texttt{μ}. The arbitrary-scheme version still needs the isolation, retraction-pair and primeness arguments; \texttt{Cl.P} alone does not identify a working scheme with its single-model scheme.

\textbf{Definition} (\texttt{General.TiedListWitnessingChain.toSingle}). On the single-model scheme the two Definition 7.10 records have the same fields. In particular this preserves the original marks, coupling and tied free-lift witnesses.

\textbf{Definition} (\texttt{General.TiedListWitnessingChain.ofSingle}). The reverse record conversion retains the Path-A chain's ambient coupling as well as its stages, marks and tied free lifts.

\textbf{Theorem} (\texttt{General.closureTail\_subset\_712\_levels}). Every closure point inside the supplied eligible subclass meets both the 7.9 closure requirement and the wider test bound used for the chain recursion.

\textbf{Theorem} (\texttt{general\_lemma\_7\_11}). On \texttt{W = Cl.P.scheme}, let \texttt{C} be a tied witnessing chain with all-dominated increments. At every level of \texttt{Cl.tail}, if a finite \texttt{x} in an actual coupling has tied product over \texttt{A} with each finite injective selection of marks, then its type over the terminal stage is tied-free from \texttt{A}. The Path-A induction uses tied continuity at limits and the tied product calculus at successors; these steps are not ported to arbitrary working schemes by \texttt{LevelClosure} alone.

\textbf{Theorem} (\texttt{General.isFiniteProductTied\_iff\_single}). On the single-model scheme the two finite-product recursions use the same binary product, joint witnesses and coordinate equivalences at each successor.

\textbf{Theorem} (\texttt{General.ProductIndependentTied.toSingle}). On the single-model scheme every finite selection retains its product witness.

\textbf{Theorem} (\texttt{general\_lemma\_7\_12}). On \texttt{W = Cl.P.scheme} use \texttt{Cl.tail ⊆ T5} for both clauses. (1) Every product-independent well-ordered list of finite tuples with \texttt{|δ| ≤ μ} has a tied chain with all-dominated increments, coupled to the given list in one ambient. (2) For two witnessed lists of bounded individual tuples, each of total length \texttt{≤ μ}, agreement of successive marginals gives a single amalgam of the whole lists over \texttt{A}. This is uniqueness of the whole type, not of the chain; no index-length bound is needed in (2). The chain construction and the recursion comparing two chains are Path-A proofs, not consequences for arbitrary schemes of the closure data alone.

\textbf{Theorem} (\texttt{general\_theorem\_7\_13}). On \texttt{W = Cl.P.scheme} and the tail \texttt{Cl.tail ⊆ T5}, let \texttt{L = (bᵢ)\_\{i<δ\}} be a \emph{bounded} (\texttt{\#(Σ i, idx bᵢ) < μ}) product-independent (\texttt{ProductIndependentTied}) well-ordered list of finite tuples (\texttt{TupleList.FiniteEach}) over \texttt{X}. (1a) Its whole type is determined by the product data on finite sublists: any other such list with the same marginal types has the same whole type. (1b) Its tied free lift \texttt{q} along \texttt{X → B} is product-independent (each finite sublist of \texttt{q} has the tied finite product of the lifted marginals) and is the unique whole type over \texttt{B} with the lifted finite data (any \texttt{q'} over \texttt{B} whose finite subtuples have the types of those of \texttt{q} has the type of \texttt{q}). \texttt{IsTiedFree} alone does not imply it). (2) The marked marginal \texttt{tp(b/X)} satisfies Definition 7.7 (\texttt{SatisfiesContinuityTied}). (3) There is an all-dominated object \texttt{Y} over \texttt{X + b} realizing it, and \texttt{Y} embeds over these data into an actual ambient containing the given list. Both objects and the common ambient are at \texttt{μ}; continuity tests chains at every \texttt{ν ≥ μ} on \texttt{Cl.tail}, not just at \texttt{μ}. The arbitrary-scheme versions of these statements do not follow from \texttt{LevelClosure} alone.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/GeneralPackage.lean}{AEC/Section7/GeneralPackage.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 772--777 --- proof of Proposition 6.15}
\emph{Proof.}\enspace We first realize a bounded type $p(v/A)$ using just one fresh
substrip $V$.  Choose a testing threshold $\chi\ge c(|v|+\aleph_0)$
large enough also for $|v|$ and the number of labels of $G$.
Take a sequence $I$ in $A$ approximating $p$ at query size $\chi$.
Represent its entries by $G$-terms and collect their old supports in
$S_0\subseteq J$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 777--783 --- proof of Proposition 6.15}
Apply Lemma~6.14, with
the side of $V$ recorded, to obtain a bounded $S\subseteq J$.
Its closure permits every at-most-$\chi$ old query pattern to move
into $S$ over any at-most-$\chi$ subset of $S$.  The approximation
supports, which may be larger than $\chi$, can instead be included
as the fixed set $T^*$ in that Lemma.  Thus all of them are fixed
during every such movement.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 785--792 --- proof of Proposition 6.15}
Let $P_S$ be the set of all $G$-terms on $S$.  It is bounded, since
$G$ has a bounded set of finite-support labels.  The natural
parameter diagram of $P_S$ is the same in $A$ and in $G(S\cup V)$.
The latter is a level object because $|V|=\mu$.  Saturation there
realizes the desired whole joint diagram of $(v,P_S)$, giving a
tuple $w$ whose supporting positions belong to $S\cup V$.
Only at most $|v|+\aleph_0\le\chi$ of its supporting positions
are old; call them $R\subseteq S$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 794--798 --- proof of Proposition 6.15}
For any query $Z$ in $A$ of size at most $\chi$, move its chosen
support tuple into $S$ over $R$ and the fixed approximation
supports, preserving the side of $V$.  Let $Z'$ be the resulting
term tuple.  All comparisons with the new supporting positions
of $w$ in $V$ are forced by that side.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 798--804 --- proof of Proposition 6.15}
Naturalness therefore gives
\[
 D(w,Z)=D(w,Z'),\qquad D(I,Z)=D(I,Z').
\]
The majority from $I$ computes $p$ on both queries.  The chosen
realization of $(v,P_S)$ gives $D(w,Z')=p\mathord\upharpoonright Z'$.
It follows that $D(w,Z)=p\mathord\upharpoonright Z$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 805--808 --- proof of Proposition 6.15}
Testing of actual types, using a natural $F$-chart of $A$ if $G$
differs from $F$, proves $\tp(w/A)=p$.  Naturality of $G$ was used
only for the displayed support movements; the testing and saturation
are those already proved in $\mathcal C$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 810--814 --- proof of Proposition 6.15}
Now let $B\ge A$ be arbitrary and choose increasing bounded lists
$d_n$ exhausting it, including countable strong-submodel
exhaustions in every vertex.  Use the first substrip to realize the
type of $d_0$ over $A$.  At subsequent step $n$, the target base consists
of $A$ and the whole previously used substrips.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 814--819 --- proof of Proposition 6.15}
Suppose $d_n$ has
already been assigned there with its correct type over $A$.
Theorem~6.6 amalgamates $B$ with this
target base over $A$, identifying that entire assigned tuple.
In this amalgam, $d_{n+1}$ has an actual bounded type over the
target base.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 819--824 --- proof of Proposition 6.15}
Apply the one-substrip construction to the next fresh
substrip.  Since its type includes equality with the already
assigned coordinates, the new assignment extends the previous one.
The final union of the assignments lands in $A^+$.  The arrow
criterion applies to the included strong-submodel exhaustions, so
it is an arrow $B\to A^+$ over $A$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Arrows \texttt{rᵢ : B → A}, indexed by the level, such that each \texttt{a ∈ A} is fixed for all but finitely many indices}{Arrows ri : B A, indexed by the level, such that each a A is fixed for all but finitely many indices}}\label{lean:AEC.Section6.ApproximateRetraction}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 829--834 --- Corollary 6.16}
\textbf{Corollary 6.16} (Approximate retractions).\enspace For same-level $A\le B$ there are arrows
$(r_i:B\to A:i<\mu)$ such that, for every $a\in A$,
\[
 \bigl|\{i<\mu:r_i(a)\ne a\}\bigr|<\aleph_0.
\]
The maps are not asserted to fix all of $A$ at once.
\end{sourcequote}

\textbf{Structure} (\texttt{ApproximateRetraction}). Arrows \texttt{rᵢ : B → A}, indexed by the level, such that each \texttt{a ∈ A} is fixed for all but finitely many indices. The maps are not required to fix all of \texttt{A} at once.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/ApproximateRetraction.lean}{AEC/Section6/ApproximateRetraction.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Corollary 6.16: approximate retractions}{Corollary 6.16: approximate retractions}}\label{lean:AEC.Section6.ApproxRetractionProof}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.ApproximateRetraction} (sections/06-calculus.tex, lines 829--834).}\par\smallskip

Present \texttt{A} on the well-order \texttt{W = lvlOrder μ ×ₗ (ℕ ×ₗ lvlOrder μ)}, a lexicographic product of \texttt{μ} blocks each of size \texttt{μ}. Block \texttt{0} is a sentinel. For each later block \texttt{i}, the complement splits into the blocks strictly below \texttt{i} and those strictly above \texttt{i}. The order isomorphism \texttt{φᵢ : MTop L R μ ≃o W} sends the fresh middle strip onto block \texttt{i} and satisfies \texttt{φᵢ ∘ baseInto =} the inclusion of the complement. Proposition 6.15's two-sided exhaustion (\texttt{infra\_615\_middle\_exhaust}) embeds \texttt{B} into \texttt{E(MTop)} over that complement; postcomposing with \texttt{E.map φᵢ} and the presentation equivalence \texttt{E(W) ≃ A} lands in \texttt{A}. A point of \texttt{A} is moved only when its finite support meets the block, so each point is moved only finitely often.

The one-sided enlargement \texttt{infra\_615\_terminal} is not used.

\textbf{Definition} (\texttt{RetFiber}). Blocks of the presentation order, each a copy of \texttt{ℕ ×ₗ lvlOrder μ}.

\textbf{Definition} (\texttt{RetWell}). The well-order presenting \texttt{A}: one block for each point of \texttt{lvlOrder μ}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{Nonempty (RetWell μ)}.

\textbf{Definition} (\texttt{blockOf}). A construction producing a term of \texttt{lvlOrder μ}.

\textbf{Definition} (\texttt{fiberOf}). A construction producing a term of \texttt{RetFiber μ}.

\textbf{Theorem} (\texttt{blockOf\_toLex}). Under the hypotheses displayed in its signature, \texttt{blockOf (toLex (b, h)) = b}.

\textbf{Theorem} (\texttt{fiberOf\_toLex}). Under the hypotheses displayed in its signature, \texttt{fiberOf (toLex (b, h)) = h}.

\textbf{Theorem} (\texttt{retWell\_lt\_iff}). Under the hypotheses displayed in its signature, \texttt{w₁ < w₂ ↔ blockOf w₁ < blockOf w₂ ∨ blockOf w₁ = blockOf w₂ ∧ fiberOf w₁ < fiberOf w₂}.

\textbf{Theorem} (\texttt{retWell\_lt\_block}). Under the hypotheses displayed in its signature, \texttt{w₁ < w₂}.

\textbf{Theorem} (\texttt{retWell\_card}). Under the hypotheses displayed in its signature, \texttt{\#(RetWell μ) = μ}.

\textbf{Definition} (\texttt{blockBot}). The least block. It is never a retraction index, so every index has blocks on its left.

\textbf{Theorem} (\texttt{typein\_blockBot}). Under the hypotheses displayed in its signature, \texttt{typein (α := lvlOrder μ) (· < ·) (blockBot hμ) = 0}.

\textbf{Theorem} (\texttt{not\_lt\_blockBot}). Under the hypotheses displayed in its signature, \texttt{¬ j < blockBot hμ}.

\textbf{Theorem} (\texttt{blockBot\_le}). Under the hypotheses displayed in its signature, \texttt{blockBot hμ ≤ i}.

\textbf{Theorem} (\texttt{blockBot\_lt\_of\_ne}). Under the hypotheses displayed in its signature, \texttt{blockBot hμ < i}.

\textbf{Theorem} (\texttt{exists\_block\_gt}). Under the hypotheses displayed in its signature, \texttt{∃ j, i < j}.

\textbf{Definition} (\texttt{RetIndex}). Retraction indices: every block except the sentinel.

\textbf{Theorem} (\texttt{mk\_remove\_one}). Under the hypotheses displayed in its signature, \texttt{\#\{x // x ≠ a\} = \#α}.

\textbf{Theorem} (\texttt{retIndex\_card}). Under the hypotheses displayed in its signature, \texttt{\#(RetIndex hμ) = μ}.

\textbf{Definition} (\texttt{LeftBlocks}). An auxiliary construction, as displayed in the listing.

\textbf{Definition} (\texttt{RightBlocks}). An auxiliary construction, as displayed in the listing.

\textbf{Definition} (\texttt{missedBlocks}). A construction producing a term of \texttt{Set (RetWell μ)}.

\textbf{Theorem} (\texttt{leftBlocks\_nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty (LeftBlocks μ i)}.

\textbf{Theorem} (\texttt{rightBlocks\_nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty (RightBlocks μ i)}.

\textbf{Definition} (\texttt{sumBlocksEquiv}). A construction producing a term of \texttt{(LeftBlocks μ i ⊕ RightBlocks μ i) ≃ \{w : RetWell μ // blockOf w ≠ i\}}.

\textbf{Definition} (\texttt{complProdEquiv}). A construction producing a term of \texttt{\{w : RetWell μ // blockOf w ≠ i\} ≃ \{b : lvlOrder μ // b ≠ i\} × RetFiber μ}.

\textbf{Theorem} (\texttt{compl\_card}). Under the hypotheses displayed in its signature, \texttt{\#\{w : RetWell μ // blockOf w ≠ i\} = μ}.

\textbf{Theorem} (\texttt{blocks\_card}). Under the hypotheses displayed in its signature, \texttt{\#((LeftBlocks μ i) ⊕ₗ (RightBlocks μ i)) = μ}.

\textbf{Definition} (\texttt{complementInclFun}). A construction producing a term of \texttt{((LeftBlocks μ i) ⊕ₗ (RightBlocks μ i)) → RetWell μ}.

\textbf{Theorem} (\texttt{complementInclFun\_inl}). Under the hypotheses displayed in its signature, \texttt{complementInclFun i (Sum.inlₗ l) = l.1}.

\textbf{Theorem} (\texttt{complementInclFun\_inr}). Under the hypotheses displayed in its signature, \texttt{complementInclFun i (Sum.inrₗ r) = r.1}.

\textbf{Theorem} (\texttt{complementInclFun\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono (complementInclFun i)}.

\textbf{Definition} (\texttt{complementIncl}). A construction producing a term of \texttt{((LeftBlocks μ i) ⊕ₗ (RightBlocks μ i)) ↪o RetWell μ}.

\textbf{Theorem} (\texttt{complementIncl\_apply}). Under the hypotheses displayed in its signature, \texttt{complementIncl i x = complementInclFun i x}.

\textbf{Definition} (\texttt{phiFun}). A construction producing a term of \texttt{MTop (L := LeftBlocks μ i) (R := RightBlocks μ i) μ → RetWell μ}.

\textbf{Theorem} (\texttt{phiFun\_inl}). Under the hypotheses displayed in its signature, \texttt{phiFun i (Sum.inlₗ l) = l.1}.

\textbf{Theorem} (\texttt{phiFun\_fiber}). Under the hypotheses displayed in its signature, \texttt{phiFun i (Sum.inrₗ (Sum.inlₗ h)) = toLex (i, h)}.

\textbf{Theorem} (\texttt{phiFun\_right}). Under the hypotheses displayed in its signature, \texttt{phiFun i (Sum.inrₗ (Sum.inrₗ r)) = r.1}.

\textbf{Definition} (\texttt{phiInvFun}). A construction producing a term of \texttt{MTop (L := LeftBlocks μ i) (R := RightBlocks μ i) μ}.

\textbf{Theorem} (\texttt{phiInv\_left}). Under the hypotheses displayed in its signature, \texttt{phiInvFun i w = Sum.inlₗ (⟨w, hlt⟩ : LeftBlocks μ i)}.

\textbf{Theorem} (\texttt{phiInv\_right}). Under the hypotheses displayed in its signature, \texttt{phiInvFun i w = Sum.inrₗ (Sum.inrₗ (⟨w, hgt⟩ : RightBlocks μ i))}.

\textbf{Theorem} (\texttt{phiInv\_mid}). Under the hypotheses displayed in its signature, \texttt{phiInvFun i w = Sum.inrₗ (Sum.inlₗ (fiberOf w))}.

\textbf{Theorem} (\texttt{phiFun\_left\_inv}). Under the hypotheses displayed in its signature, \texttt{phiInvFun i (phiFun i x) = x}.

\textbf{Theorem} (\texttt{phiFun\_right\_inv}). Under the hypotheses displayed in its signature, \texttt{phiFun i (phiInvFun i w) = w}.

\textbf{Theorem} (\texttt{phiFun\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono (phiFun i)}.

\textbf{Theorem} (\texttt{phiInvFun\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono (phiInvFun i)}.

\textbf{Definition} (\texttt{blockPhi}). Identify the two-sided enlargement of the complement of block \texttt{i} with \texttt{W}, sending the fresh strip onto that block.

\textbf{Theorem} (\texttt{blockPhi\_apply}). Under the hypotheses displayed in its signature, \texttt{blockPhi i x = phiFun i x}.

\textbf{Theorem} (\texttt{phi\_baseInto}). Under the hypotheses displayed in its signature, \texttt{((baseInto (L := LeftBlocks μ i) (R := RightBlocks μ i) μ).trans (blockPhi i).toOrderEmbedding) = complementIncl i}.

\textbf{Theorem} (\texttt{complementInclFun\_ne}). Under the hypotheses displayed in its signature, \texttt{blockOf (complementInclFun i x) ≠ i}.

\textbf{Definition} (\texttt{placePos}). A construction producing a term of \texttt{(LeftBlocks μ i) ⊕ₗ (RightBlocks μ i)}.

\textbf{Theorem} (\texttt{placePos\_spec}). Under the hypotheses displayed in its signature, \texttt{complementInclFun i (placePos i w h) = w}.

\textbf{Definition} (\texttt{complIso}). The complement of block \texttt{i}, as an order, is \texttt{L ⊕ₗ R}.

\textbf{Theorem} (\texttt{complementIncl\_eq}). Under the hypotheses displayed in its signature, \texttt{complementIncl i = (complIso i).toOrderEmbedding.trans (OrderEmbedding.subtype (· ∈ missedBlocks μ i))}.

\textbf{Theorem} (\texttt{along\_complement\_restrict}). Under the hypotheses displayed in its signature, \texttt{SupportTerm.along (complementIncl i) (SupportTerm.along ((complIso i).symm.toOrderEmbedding) (t.restrict (missedBlocks μ i) h)) = t}.

\textbf{Theorem} (\texttt{block\_retract\_exists}). Under the hypotheses displayed in its signature, \texttt{∃ r : Language.Embedding K.τ B.model.carrier A.model.carrier, K.Strong r ∧ ∀ x : (P.E.obj (RetWell μ)).carrier, (∀ k, blockOf ((supportTermOf P.E x).pos k) ≠ i) → r …}.

\textbf{Theorem} (\texttt{corollary\_6\_16\_family}). for one closed level: a \texttt{μ}-indexed family of strong arrows \texttt{B → A}, each point of \texttt{A} moved only on the finitely many blocks that meet its support.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/ApproxRetractionProof.lean}{AEC/Section6/ApproxRetractionProof.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 838--842 --- proof of Corollary 6.16}
\emph{Proof.}\enspace Present $A$ by $F$ on a well-order consisting of $\mu$ disjoint
convex blocks $J_i$, each of cardinality $\mu$ and itself containing
countably many convex substrips of that size.  The whole order still
has cardinality $\mu$, and the working package identifies its
presentation with $A$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 842--847 --- proof of Corollary 6.16}
Let $A_i$ be the presentation on the
complement of $J_i$.  It is a level subobject of $A$.
Proposition~6.15, with $J_i$ as the inserted
strip, embeds $B$ into $A$ over $A_i$; call the arrow $r_i$.
Choose one finite supporting set for $a$.  It meets only finitely
many $J_i$.  For every other index, $a\in A_i$ and $r_i(a)=a$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 852--857 --- Lemma 6.17}
\textbf{Lemma 6.17} (Descent through approximate retractions).\enspace Let $A\le U$ be objects at an eligible level $\mu$, and let
$A'\le U'$ be objects at an eligible level $\nu\le\mu$, with
compatible arrows $A'\le A$ and $U'\le U$.  Suppose there are
arrows $(r_i:U\to A:i<\nu)$ such that every $a\in A$ is fixed
for all but finitely many $i$, and $r_i[U']\subseteq A'$ for all
$i<\nu$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Lemma 6.17 (descent through approximate retractions, tied form)}{Lemma 6.17 (descent through approximate retractions, tied form)}}\label{lean:AEC.Section6.DescentRetractionTied}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 857--860 --- Lemma 6.17}
Then for every tuple $d$ in $U'$ of length less than
$\nu$, its actual type over $A$ is the free lift of
$\tp(d/A';U')$.  All comparisons are comparisons of the working
diagrams, including mixed-level diagrams at arities bounded at $\nu$.
\end{sourcequote}

It lives here, not in \texttt{AEC/Section6/Results.lean}, because its proof uses Lemma 6.11 in the tied form (\texttt{AEC/Section6/AverageDescentTied.lean}), which rests on the Section 7 tied infrastructure, which imports \texttt{AEC.Section6.Results}.

\textbf{Theorem} (\texttt{infra\_617\_tied\_from\_retractions}). U)\texttt{ on every query }Z ⊆ A\texttt{ of size }≤ χ\texttt{ off the }≤ |Z| + ℵ₀\texttt{ indices that move }Z\texttt{ (arrow preservation). Lemma 6.11 (mixed levels, }infra\_611\_tied\_mixed\texttt{) makes }tp(d/A)\texttt{ tied free over }(tp(d/A)) ↾ A'\texttt{, which is }tp(d/A'; U')\texttt{ by Corollary 6.7 (the commuting square, }infra\_617\_same\_galois\texttt{); approximation sequences are transported along that Galois type (}infra\_611\_seqTransport).

\textbf{Theorem} (\texttt{lemma\_6\_17}). Let \texttt{A ≤ U} be objects at an eligible level \texttt{μ} and \texttt{A' ≤ U'} objects at an eligible level \texttt{ν ≤ μ}, with compatible arrows \texttt{A' ≤ A} and \texttt{U' ≤ U}. Suppose there are arrows \texttt{(rᵢ : U → A : i < ν)} such that every \texttt{a ∈ A} is fixed for all but finitely many \texttt{i}, and \texttt{rᵢ[U'] ⊆ A'} for all \texttt{i}. Then for every tuple \texttt{d} in \texttt{U'} of length less than \texttt{ν}, its actual type over \texttt{A} is the free lift of \texttt{tp(d/A'; U')}.

"Free lift" is tied freeness across levels (\texttt{IsTiedFreeMixed toA (tp(d/A'; U')) (tp(d/A; U))}): on every long approximation sequence of \texttt{tp(d/A'; U')} and every bounded query of \texttt{A} with a mixed sequence-move into \texttt{A'}, the actual type over \texttt{A} answers with the type over \texttt{A'} (the untied \texttt{IsFreeLift} is vacuous, \texttt{AEC/Audit/FreeFromVacuous.lean}; the old wrapper is \texttt{lemma\_6\_17\_untied}). Packaging as in Section 6: a tail of closed levels (\texttt{infra\_615\_closed}: recursion-closed at every \texttt{σ} below the level). Proof: \texttt{infra\_617\_tied\_from\_retractions}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/DescentRetractionTied.lean}{AEC/Section6/DescentRetractionTied.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 864--869 --- proof of Lemma 6.17}
\emph{Proof.}\enspace Coherence makes $r_i\mathord\upharpoonright U':U'\to A'$ an
arrow: its image and $A'$ are subobjects of $A$, and its image is
contained in $A'$.  Put $\sigma=|d|+\aleph_0$, choose
$\chi\ge c(\sigma)$ below $\nu$, and choose
$\chi^+\le\kappa<\nu$.  Retain any $\kappa$ indices and form
$I=(r_i(d))$ on them.  This is a bounded concatenated list in $A'$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Lemma 6.17: descent through approximate retractions}{Lemma 6.17: descent through approximate retractions}}\label{lean:AEC.Section6.DescentRetraction}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 871--880 --- proof of Lemma 6.17}
For a query $Z\subseteq A$ of size at most $\chi$, at most
$|Z|+\aleph_0$ indices fail to fix every element of $Z$.  At every
other index, arrow preservation gives
\[
 D(r_i(d),Z)=D(r_i(d),r_i(Z))=D(d,Z).
\]
Thus $I$ has the required majority estimate for the actual type
over $A$.  On queries in $A'$ the same identity is a comparison at
level $\nu$, using the restricted arrows.  Mixed preservation
identifies it with the larger-level identity.
\end{sourcequote}

Given a commuting square \texttt{A' ≤ A}, \texttt{U' ≤ U} at levels \texttt{ν ≤ μ} and a \texttt{ν}-indexed family of arrows \texttt{rᵢ : U → A} that almost-fix \texttt{A} and send \texttt{U'} into \texttt{A'}, every short tuple of \texttt{U'} has actual type over \texttt{A} equal to the free lift of its type over \texttt{A'}.

The restriction of each \texttt{rᵢ} through \texttt{toA} is \texttt{factorEmbedding}. A short subsequence of those restrictions is an \texttt{ApproximationSequence} for \texttt{tp(d/A'; U')}. Same Galois type with the large tuple is the commuting square (\texttt{toU} and \texttt{id}). Majority on queries in \texttt{A} uses a mixed-level saturation move (generalizing \texttt{infra\_610\_move\_query}) plus the almost-identity exceptions. When \texttt{ν = μ} this is the same-level Lemma 6.11 path; when \texttt{ν < μ} the move uses \texttt{IsSaturated} across levels (Cor 6.7 / \texttt{exists\_saturation}).

\textbf{Definition} (\texttt{infra\_617\_restrEmb}). Image of \texttt{U'} under \texttt{r ∘ toU} lands in \texttt{A'}, so \texttt{factorEmbedding} supplies \texttt{restr : U' → A'} with \texttt{toA ∘ restr = r ∘ toU}.

\textbf{Theorem} (\texttt{infra\_617\_restrEmb\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (infra\_617\_restrEmb A U A' U' toA toU r himg)}.

\textbf{Definition} (\texttt{infra\_617\_restr}). The factored system arrow \texttt{U' → A'}.

\textbf{Theorem} (\texttt{infra\_617\_restr\_comp}). Under the hypotheses displayed in its signature, \texttt{toA.onVertex PUnit.unit ((infra\_617\_restr A U A' U' toA toU r himg).onVertex PUnit.unit x) = r.onVertex PUnit.unit (toU.onVertex PUnit.unit x)}.

\textbf{Theorem} (\texttt{infra\_617\_same\_galois}). \texttt{tp(d/A'; U')} and \texttt{(tp(toU∘d/A)) ↾ toA} are identified by \texttt{toU} and \texttt{id} on \texttt{U}.

\textbf{Theorem} (\texttt{infra\_617\_move\_query}). Saturation moves a query \texttt{Z} from \texttt{A} at \texttt{μ} into \texttt{A'} at \texttt{ν} over the concatenated sequence copies, generalizing \texttt{infra\_610\_move\_query} to \texttt{ν ≤ μ}.

\textbf{Theorem} (\texttt{infra\_617\_almost\_id\_bound'}). Exception bound: indices that move some point of a short list in \texttt{A} have size at most \texttt{|Z| + ℵ₀}.

\textbf{Theorem} (\texttt{infra\_617\_pick\_subindex}). Under the hypotheses displayed in its signature, \texttt{∃ (κIndex : Type u), ∃ (h : \#κIndex = κ), ∃ (e : κIndex ↪ ι), True}.

\textbf{Theorem} (\texttt{infra\_615\_recursionClosed}). Under the hypotheses displayed in its signature, \texttt{μ ∈ recursionClosedLevels P σ}.

\textbf{Theorem} (\texttt{infra\_617\_isFreeLift}). Under the hypotheses displayed in its signature, \texttt{IsFreeLift (asTuple incl' hincl' d) (asTuple incl hincl (fun j => ⟨(d j).1, toU.onVertex (d j).1 (d j).2⟩)) toA htoA (Equiv.refl dIdx)}.

\textbf{Theorem} (\texttt{infra\_617\_from\_retractions}). Build the free lift from a \texttt{ν}-indexed almost-identity family with image in \texttt{A'}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/DescentRetraction.lean}{AEC/Section6/DescentRetraction.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 882--886 --- proof of Lemma 6.17}
Apply Lemma~6.11 to $A'\le A$.  Its
restriction type is precisely $\tp(d/A';U')$, by
Corollary~6.7.  The conclusion is therefore
the stated free lifting of the actual type, including tuples that
span a chosen resolution of $U'$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/06-calculus.tex}, lines 889--893}
The preceding calculus will be applied only after the working package
has been established for the relevant scheme.  Its approximation,
testing and support-closure bounds are functions of fixed scheme data
and bounded input arities.  This is the uniformity needed when the
schemes are iterated at finite depths.
\end{sourcequote}

\clearpage
\setcounter{section}{6}
\section{\texorpdfstring{Isolation and dominated extensions}{Isolation and dominated extensions}}\label{sec:7}

\begin{figure}[H]
\centering
\includegraphics[width=217pt,height=0.80\textheight,keepaspectratio]{blueprint-s07-isolation-and-dominated-extensions.png}
\caption{Blueprint of Section 7: its subsections, with an arrow from A to B when a Lean module placed in A imports one placed in B}
\end{figure}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 4--8}
Throughout this section, $\mathcal C$ is a working scheme in the sense of
Definition~5.2. We use the refinements of the eligible
levels required in Section~6. All objects and
extensions in a displayed type are at one eligible level, unless a change of
level is stated.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 8--13}
We retain the eligible-subclass hypothesis of
Convention~5.3; every larger auxiliary sufficiently
closed level below is chosen in its unbounded refined subclass.
A type over an object at a smaller eligible level is computed
in a section of that level; Corollary~6.7 makes this
independent of the section.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 13--15}
A tuple is bounded when its cardinality is less
than the level of its base. We write $p^{\mathrm{fr}}_B$ for the free lift
$p^B$ of Theorem~6.10 when its role needs emphasis.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 17--20}
We will repeatedly use the following convention concerning bounds. A request
involving a tuple of cardinality $\sigma$ is first enlarged to an infinite
arity at least $\sigma$. The testing, compact-placement, and approximation
bounds of Section~6 are then applied at that arity.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 21--26}
There are only finitely many such enlargements in each argument below. A
source level is required to be strictly closed under those bound functions.
Thus, when a tuple is bounded at a smaller level, every test used to determine
its type may be taken below that smaller level, even if the receiving object
is at a much larger eligible level. This does not assert saturation over an
unbounded parameter set.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 28--32}
Our goal is an extension controlled by a given mark, with an embedding
into every ambient object realizing that mark's type.  Relative isolation
will give this control on bounded tuples.  The main existence argument
first treats one bound on tuple length and then obtains all bounded
lengths in a single extension.
\end{sourcequote}

\subsection{\texorpdfstring{Relative isolation}{Relative isolation}}\label{sub:7.1}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 37--46 --- Definition 7.1}
\textbf{Definition 7.1}.\enspace Let $q=\tp(u,c/A)$ and $p=\tp(u/A)$, where the concatenation $(u,c)$ is
bounded. We say that $q$ is \emph{isolated relative to $u$} if there is a
bounded set $Z\subseteq A$ such that, for every $q'=\tp(u',c'/A)$,
\[
 \tp(u'/A)=p\quad\text{and}\quad
 D(u',c',Z)=D(u,c,Z)
 \quad\Longrightarrow\quad q'=q.
\]
Here and below a parameter set in a diagram is supplied with a fixed
enumeration, and the same enumeration is used on both sides.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 46--48 --- Definition 7.1}
We call $Z$ an
\emph{isolating fragment}. A projection retains the entire tuple $u$ unless
explicitly stated otherwise.
\end{sourcequote}

\subsubsection{\texorpdfstring{The retraction tail is an eligible subclass}{The retraction tail is an eligible subclass}}\label{lean:AEC.Section7.infra_72s_ret_subclass}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, line 52 --- Lemma 7.2}
\textbf{Lemma 7.2}.\enspace The following hold at sufficiently closed eligible levels.
\end{sourcequote}

This module establishes the following: The retraction tail is an eligible subclass.

\textbf{Theorem} (\texttt{infra\_72s\_ret\_subclass}). Its set is the \texttt{testingClosed} class of \texttt{general\_tail\_closed\_under} for the testing function of \texttt{general\_proposition\_6\_15}, cut by \texttt{labelSup fs < μ} (\texttt{eligibleTail} at \texttt{succ (labelSup)}). \texttt{infra\_general\_tail\_closed\_under\_subclass} makes that closure an \texttt{EligibleSubclass}, and \texttt{EligibleSubclass.tail} keeps the label cut. The levelwise amalgam and retraction clauses are those of \texttt{retAmalgamationTail}, whose statement is unchanged.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_72s_ret_subclass.lean}{AEC/Section7/infra\_72s\_ret\_subclass.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, line 54 --- Lemma 7.2}
(1)\enspace A projection of a relatively isolated type is relatively isolated.
\end{sourcequote}

\subsubsection{\texorpdfstring{Lemma 7.2 clause 2 — free transfer of relative isolation}{Lemma 7.2 clause 2 free transfer of relative isolation}}\label{lean:AEC.Section7.RelativeIsolationTransfer}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 55--65 --- Lemma 7.2}
(2)\enspace Suppose $A\leq B$, $q=\tp(u,c/A)$ is isolated relative to $u$, and an
actual coupling over $B$ satisfies
\[
 \tp(u/B)=\tp(u/A)^{\mathrm{fr}}_B.
\]
Then
\[
 \tp(u,c/B)=q^{\mathrm{fr}}_B.
\]
Moreover this type is isolated relative to $u$, using the same isolating
fragment as $q$.
\end{sourcequote}

Competitors over \texttt{B} that match the pushed isolating fragment have the same restriction Galois type over \texttt{A} as the lift (hence equal \texttt{q} by isolation of \texttt{q}).

\textbf{Theorem} (\texttt{infra\_72\_diagramEq\_of\_sameGalois}). \texttt{SameGaloisType} ⇒ scheme \texttt{DiagramEq} of aligned type-joints over base parameters.

\textbf{Theorem} (\texttt{infra\_72\_majority\_congr}). Under the hypotheses displayed in its signature, \texttt{IsMajorityValue seq Z0 hν₂ repr₂ ys}.

\textbf{Theorem} (\texttt{infra\_722\_isFreeLift\_of\_ext}). Package \texttt{IsFreeLift} from an extension Galois identification.

\textbf{Definition} (\texttt{IsRestrictIsolatingFragment}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_722\_free\_transfer}). Under the hypotheses displayed in its signature, \texttt{IsFreeLift q qB f hf eB ∧ IsRestrictIsolatingFragment f hf qB (eB.symm.trans e) (pushParams f Ziso)}.

\textbf{Theorem} (\texttt{infra\_72\_lemma}). packaging.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/RelativeIsolationTransfer.lean}{AEC/Section7/RelativeIsolationTransfer.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Moreover this type is isolated relative to u, using the same isolating fragment as q}{Moreover this type is isolated relative to u, using the same isolating fragment as q}}\label{lean:AEC.Section7.infra_72s_mixed_isolated}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.RelativeIsolationTransfer} (sections/07-isolation.tex, lines 55--65).}\par\smallskip

- note: single-model form is the second conjunct of \texttt{infra\_72\_mixed\_level} (proved, AEC/Section7/Lemma72Mixed.lean); the first conjunct's any-scheme form is \texttt{infra\_72s\_tied\_of\_isolated\_mixed} (proved). (d) the competitor's marginal is tied free (\texttt{infra\_79s\_tiedFreeMixed\_right\_congr}); (e) both are tied free lifts of \texttt{q} (\texttt{infra\_72s\_tied\_of\_isolated\_mixed}), identified by \texttt{infra\_610s\_unique}.

\textbf{Theorem} (\texttt{infra\_72s\_mixed\_isolated}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ \_hT : EligibleSubclass R T, ∀ \{ν μ : Cardinal.\{u\}\} \{hν : ν ∈ W.eligible\} \{hμ : μ ∈ W.eligible\} (A : W.Object ν hν) (B : W.Object μ hμ) (f : SystemArrow K S …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_72s_mixed_isolated.lean}{AEC/Section7/infra\_72s\_mixed\_isolated.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The numbered results of Section 7}{The numbered results of Section 7}}\label{lean:AEC.Section7.Results}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 67--69 --- Lemma 7.2}
The second assertion also holds when $A$ is at a smaller eligible level than
$B$, provided $(u,c)$ and the required uniform bounds are below the level of
$A$.
\end{sourcequote}

\textbf{Theorem} (\texttt{lemma\_7\_2}). A projection of a relatively isolated type is relatively isolated, and if \texttt{q = tp(u,c/A)} is isolated relative to \texttt{u} and \texttt{q\_B} is an extension of \texttt{q} over \texttt{B} with free \texttt{u}-marginal, then the joint is the free lift of \texttt{q}.

Path A packaging: \texttt{SingleModelData}, recursion-closed levels, same-level hosts \texttt{ν = μ}. Full \texttt{IsRelativelyIsolated qB} over \texttt{B} needs a tied-free \texttt{u}-marginal; see \texttt{lemma\_7\_2\_tied}.

\textbf{Theorem} (\texttt{lemma\_7\_2\_tied}). The untied \texttt{IsFreeLift} marginal hypothesis of \texttt{lemma\_7\_2} is too weak for clause 2: it follows from \texttt{hExt} alone.

\textbf{Theorem} (\texttt{lemma\_7\_2\_mixed}). Conclusion: \texttt{qB} is the (mixed tied) free extension of \texttt{q}, isolated relative to \texttt{u} by the pushed isolating fragment of \texttt{q}.

\textbf{Theorem} (\texttt{proposition\_7\_3}). At recursion-closed levels there is a scheme-only bound \texttt{h} such that either \texttt{q} is isolated relative to \texttt{u} by a fragment of size at most \texttt{h(σ)}, or there is a same-level extension of \texttt{q} whose \texttt{u}-marginal is an untied free lift and whose joint fails tied freeness (\texttt{¬ IsTiedFree}).

Path A packaging: \texttt{SingleModelData}, recursion-closed levels, same-level hosts \texttt{ν = μ}. \texttt{isolation ⇒ IsTiedFree} is proved for a tied-free \texttt{u}-marginal (\texttt{infra\_73\_tied\_of\_isolated}); uniform shrink to size \texttt{h(σ)} (\texttt{infra\_73\_uniform\_of\_isolated}) still needs the alt-2 extension to have tied-free marginal (\texttt{infra\_73\_alt2\_tied\_marginal}).

\textbf{Theorem} (\texttt{proposition\_7\_5}). If an extension N of X contains a tuple b' of the same type over X, there is an arrow Y → N over X sending b to b'. The target may be at a larger eligible level. [...] 2. Two all-dominated objects over the same data X + b are isomorphic over those data. [...] 3. In an actual coupling, if a bounded tuple x has product with b over X, then tp(x/Y) is free from X."

Clause 1 is stated for targets at any eligible level \texttt{ν ≥ µ} (\texttt{infra\_79\_primeness\_mixed\_bounded}; same level \texttt{ν = µ} included); clause 3 is \texttt{proposition\_7\_5\_product\_free}'s content (tied products and freeness, actual coupling \texttt{x.ν = µ}, closure at \texttt{infra\_75\_wide P σ}). The last two conjuncts are the "prescribed bounded tuple match" riders of clauses 1 and 2 (\texttt{AllDominated.append}). The \texttt{SingleModelData} packaging is \texttt{fid\_67\_general\_package}.

\textbf{Theorem} (\texttt{lemma\_7\_6}). If the free lift of \texttt{q\_A} is isolated relative to \texttt{u} by the push of a list from \texttt{A}, then \texttt{q\_A} is isolated relative to \texttt{u} by that list.

Path A packaging: \texttt{SingleModelData}, recursion-closed levels, same-level hosts \texttt{ν = μ}. The proved fragment on \texttt{B} here is \texttt{pushParams f Z} for a list \texttt{Z} in \texttt{A}; the marginal identification is the amalgam of the shared \texttt{u}-marginal.

\textbf{Theorem} (\texttt{proposition\_7\_8}). Let \texttt{λ} be a sufficiently closed eligible level, \texttt{X} an object there and \texttt{p = tp(b/X)} a finite-tuple type. For every infinite \texttt{θ < λ} there is a same-level extension \texttt{X ≤ U} containing a realization of \texttt{p} such that \texttt{tp(b, c/X)} is isolated relative to \texttt{b} for every \texttt{c ∈ U} with \texttt{|c| ≤ θ}. The closure requirements are uniform (do not depend on \texttt{θ}).

The tail \texttt{T} is chosen before \texttt{θ} (uniform closure).

Finite-mark continuity (Def 7.7) is \texttt{infra\_78\_finite\_continuity}.

\textbf{Theorem} (\texttt{theorem\_7\_9}). At sufficiently closed eligible levels, every finite-tuple type \texttt{p = tp(b/X)} has an all-dominated realization: there is \texttt{Y ≥ X} all-dominated over \texttt{X + b} realizing \texttt{p}. An all-dominated realization embeds over \texttt{X, b} into any actual ambient containing a realization of that type, with the mixed-level conventions of Proposition 7.5 (the ambient \texttt{N} may sit at a larger eligible level \texttt{ν ≥ μ}).

\texttt{p} may be hosted at any level.

\textbf{Theorem} (\texttt{lemma\_7\_11}). Suppose \texttt{(M\_i)\_\{i ≤ δ\}} is an all-dominated-increment chain over \texttt{A} for finite tuples \texttt{(b\_i)\_\{i < δ\}} (\texttt{TiedListWitnessingChain}, Definition 7.10 with \texttt{tp(bᵢ/Mᵢ) = tp(bᵢ/A)\textasciicircum{}fr\_\{Mᵢ\}} tied). If a finite tuple \texttt{x} in an actual coupling (\texttt{x.ν = μ}) has product over \texttt{A} (\texttt{IsProductTied}, Proposition 6.12's tied product) with every finite selection of the accumulated \texttt{b\_i}, then \texttt{tp(x/M\_δ)} is free from \texttt{A} (\texttt{IsTiedFree (A → M\_δ) tp(x/A) tp(x/M\_δ)}). The former statement used the vacuous untied \texttt{IsFreeFrom} / \texttt{IsProduct} over an arbitrary \texttt{WorkingScheme}; nothing used it, so it was removed.

\textbf{Theorem} (\texttt{lemma\_7\_12}). At sufficiently closed eligible levels: (1) every actual product-independent list (\texttt{ProductIndependentTied}: tied finite products, Def 7.10) of finite tuples over \texttt{A}, well-ordered with \texttt{|δ| ≤ μ}, admits an all-dominated-increment witnessing chain (\texttt{TiedListWitnessingChain}, tied \texttt{tp(bᵢ/Mᵢ) = tp(bᵢ/A)\textasciicircum{}fr}), retaining its whole joint configuration in an extension \texttt{top} of the given ambient (\texttt{listToTop}, \texttt{mark\_spec}); (2) two lists of finite tuples (\texttt{TupleList.FiniteEach}) of total length at most the level, supplied with witnessing chains, with the same successive marginal types over \texttt{A} have one amalgam identifying the entire lists (\texttt{SameGaloisType} of the whole lists). The former statement over the untied \texttt{ListWitnessingChain} / \texttt{ProductIndependent} was unused and has been removed.

\textbf{Theorem} (\texttt{lemma\_7\_12\_bounded}). For a list of total length at most the level, the assertion means that one amalgam identifies the entire lists; for a bounded total list it is an equality of the bounded-list types already defined."  Here each entry is only \emph{bounded} (\texttt{\#(indexAt i) < μ}, no \texttt{TupleList.FiniteEach}), the two lists have total length at most the level, carry tied witnessing chains (\texttt{TiedListWitnessingChain}, the tied free-lift clause, which is arity-free), and have the same successive marginal types over \texttt{A}; the conclusion is that one amalgam identifies the entire lists (\texttt{SameGaloisType} of the whole lists). A bounded total list (\texttt{< μ}) is the special case, the whole-list \texttt{SameGaloisType} being the bounded-list type equality.

\textbf{Theorem} (\texttt{infra\_713\_of\_parts}). (1a) is \texttt{infra\_713\_unique}.

\textbf{Theorem} (\texttt{theorem\_7\_13}). (1a) Its whole type is determined by the product data on finite sublists: any other such list with the same marginal types has the same whole type. (1b) Its tied free lift \texttt{q} along \texttt{X → B} is product-independent (each finite sublist of \texttt{q} has the tied finite product of the lifted marginals) and is the unique whole type over \texttt{B} with the lifted finite data (any \texttt{q'} over \texttt{B} whose finite subtuples have the types of those of \texttt{q} has the type of \texttt{q}). \texttt{IsTiedFree} alone does not imply it). (2) The marked marginal \texttt{tp(b/X)} satisfies Definition 7.7 (\texttt{SatisfiesContinuityTied}). (3) There is an all-dominated object \texttt{Y} over \texttt{X + b} realizing it, and \texttt{Y} embeds over these data into an actual ambient containing the given list.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/Results.lean}{AEC/Section7/Results.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The free lift when the base sits at a smaller eligible level}{The free lift when the base sits at a smaller eligible level}}\label{lean:AEC.Section7.general_lemma_7_2_mixed}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Results} (sections/07-isolation.tex, lines 67--69).}\par\smallskip

This module establishes the following: The free lift when the base sits at a smaller eligible level.

\textbf{Theorem} (\texttt{general\_lemma\_7\_2\_mixed}). The single-model form is \texttt{lemma\_7\_2\_mixed}. The any-scheme tied freeness is \texttt{infra\_72s\_tied\_of\_isolated\_mixed} and the pushed isolating fragment is \texttt{infra\_72s\_mixed\_isolated}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/general_lemma_7_2_mixed.lean}{AEC/Section7/general\_lemma\_7\_2\_mixed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The second assertion also holds when A is at a smaller eligible level than B, provided}{The second assertion also holds when A is at a smaller eligible level than B, provided}}\label{lean:AEC.Section7.infra_72s_tied_of_isolated_mixed}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Results} (sections/07-isolation.tex, lines 67--69).}\par\smallskip

- note: same-level any-scheme form is \texttt{infra\_72\_tied\_of\_isolated\_scheme} (proved); single-model mixed form is \texttt{infra\_72\_tied\_of\_isolated\_mixed the source Z} of \texttt{B}, a level-\texttt{ν} section \texttt{B₀} of \texttt{B} containing \texttt{f(A)} and \texttt{Z}, and a level-\texttt{ν} section \texttt{C} of the host of \texttt{qB} containing \texttt{B₀} and the tuple (\texttt{infra\_79s\_tuple\_section}, the downward Löwenheim–Skolem clause of the working package); the hypotheses read in the sections (\texttt{infra\_72s\_mixed\_ext}, \texttt{infra\_72s\_mixed\_marg}, \texttt{infra\_72s\_mixed\_move}); the same-level \texttt{infra\_72\_tied\_of\_isolated\_scheme} at \texttt{ν}; the answer carried back along \texttt{C → host(qB)} (\texttt{infra\_72s\_mixed\_answer}). Port of the single-model \texttt{infra\_72\_tied\_of\_isolated\_mixed} (\texttt{infra\_72\_level\_hull}, \texttt{infra\_78\_same\_level\_realization}).

\textbf{Theorem} (\texttt{infra\_72s\_tied\_of\_isolated\_mixed}). . Same shape as \texttt{infra\_72\_tied\_of\_isolated\_scheme} with \texttt{ν ≤ μ} in place of \texttt{ν = μ}; both levels sufficiently closed, the tuple below the smaller level ("provided (u, c) and the required uniform bounds are below the level of A").

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_72s_tied_of_isolated_mixed.lean}{AEC/Section7/infra\_72s\_tied\_of\_isolated\_mixed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Reindex a joint list along an identification of the tuple coordinates}{Reindex a joint list along an identification of the tuple coordinates}}\label{lean:AEC.Section7.RelativeIsolation}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 73--81 --- proof of Lemma 7.2}
\emph{Proof.}\enspace For the first assertion, write $c=(c_0,c_1)$ and let $Z$ isolate $q$.
Suppose $(u',c'_0)$ has the prescribed marginal on $u$ and the same diagram
as $(u,c_0)$ over $Z$. In a model containing $A,u',c'_0$, bounded saturation
extends this diagram by a tuple $c'_1$ so that
\[
 D(u',c'_0,c'_1,Z)=D(u,c_0,c_1,Z).
\]
Isolation identifies the full type over $A$, and its projection identifies
$\tp(u',c'_0/A)$.
\end{sourcequote}

\textbf{Definition} (\texttt{alignJoint}). Reindex a joint list along an identification of the tuple coordinates.

\textbf{Definition} (\texttt{TupleOver.marginal}). The marginal of a concatenated tuple on the first summand.

\textbf{Definition} (\texttt{projectUC0ρ}). Coordinate map keeping \texttt{u} and \texttt{c₀} from a three-way split.

\textbf{Theorem} (\texttt{projectUC0ρ\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (projectUC0ρ e)}.

\textbf{Definition} (\texttt{TupleOver.projectUC0}). Projection of \texttt{tp(u, c₀, c₁/A)} onto \texttt{tp(u, c₀/A)}.

\textbf{Definition} (\texttt{flatUC}). Flat decomposition used when stating relative isolation of a three-way joint.

\textbf{Definition} (\texttt{projectDecomp}). Decomposition of the projected tuple as \texttt{u ⊕ c₀}.

\textbf{Theorem} (\texttt{marginal\_projectUC0}). The \texttt{u}-marginal of a three-way joint agrees with the \texttt{u}-marginal of its \texttt{(u,c₀)} projection.

\textbf{Definition} (\texttt{IsRelativelyIsolated}). \texttt{q = tp(u, c/A)} is isolated relative to \texttt{u} when some bounded \texttt{Z ⊆ A} isolates it: any same-level \texttt{q'} with the same marginal on \texttt{u} and the same diagram over \texttt{Z} equals \texttt{q}. The set \texttt{Z} is an isolating fragment.

\textbf{Definition} (\texttt{IsIsolatingFragment}). A parameter enumeration witnessing relative isolation.

\textbf{Theorem} (\texttt{IsRelativelyIsolated.of\_fragment}). Under the hypotheses displayed in its signature, \texttt{IsRelativelyIsolated q e}.

\textbf{Theorem} (\texttt{IsIsolatingFragment.of\_relativelyIsolated}). Under the hypotheses displayed in its signature, \texttt{∃ (ι : Type u) (Z : ι → Occurrence K S (W.asSystem hμ base)), IsIsolatingFragment q e Z}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/RelativeIsolation.lean}{AEC/Section7/RelativeIsolation.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 7.2 — relative isolation under projection and free lift}{Lemma 7.2 relative isolation under projection and free lift}}\label{lean:AEC.Section7.RelativeIsolationProof}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.RelativeIsolation} (sections/07-isolation.tex, lines 73--81).}\par\smallskip

\textbf{Definition} (\texttt{infra\_72\_tailSet}). A construction producing a term of \texttt{Set Cardinal.\{u\}}.

\textbf{Theorem} (\texttt{infra\_72\_tail}). Under the hypotheses displayed in its signature, \texttt{Tail P.eligible (infra\_72\_tailSet P σ)}.

\textbf{Definition} (\texttt{pushParams}). A construction producing a term of \texttt{ι → Occurrence K oneVertexShape (P.scheme.asSystem hν H)}.

\textbf{Theorem} (\texttt{projectUC0\_val}). Under the hypotheses displayed in its signature, \texttt{(q.projectUC0 e).val i = q.val (e.symm (Sum.map id Sum.inl i))}.

\textbf{Theorem} (\texttt{mk\_c1\_le\_three}). Under the hypotheses displayed in its signature, \texttt{\#c1Idx ≤ \#(uIdx ⊕ (c0Idx ⊕ c1Idx))}.

\textbf{Theorem} (\texttt{mk\_uc0\_le\_three}). Under the hypotheses displayed in its signature, \texttt{\#(uIdx ⊕ c0Idx) ≤ \#(uIdx ⊕ (c0Idx ⊕ c1Idx))}.

\textbf{Definition} (\texttt{infra\_721\_full\_in\_host}). A construction producing a term of \texttt{TupleOver K oneVertexShape P.scheme hμ A}.

\textbf{Definition} (\texttt{infra\_721\_ρ}). Reindex for saturation lists.

\textbf{Theorem} (\texttt{infra\_721\_ρ\_injective}). Under the hypotheses displayed in its signature, \texttt{Injective (infra\_721\_ρ (uIdx := uIdx) (c0Idx := c0Idx) (c1Idx := c1Idx) (ι := ι))}.

\textbf{Theorem} (\texttt{infra\_721\_projection}). Under the hypotheses displayed in its signature, \texttt{IsIsolatingFragment (q.projectUC0 e) (projectDecomp (uIdx := uIdx) (c0Idx := c0Idx)) Z}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/RelativeIsolationProof.lean}{AEC/Section7/RelativeIsolationProof.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Tied of isolated scheme pos}{Tied of isolated scheme pos}}\label{lean:AEC.Section7.infra_72_tied_of_isolated_scheme_pos}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.RelativeIsolation} (sections/07-isolation.tex, lines 73--81).}\par\smallskip

Same-level Lemma 7.2 when the complementary coordinates are nonempty. The move isomorphism is built on the testing tail, and the marginal Galois type along that arrow is \texttt{infra\_72\_marginal\_galois}.

\textbf{Theorem} (\texttt{infra\_72\_tied\_of\_isolated\_scheme\_pos}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ \_hT : EligibleSubclass R T, ∀ \{ν μ : Cardinal.\{u\}\} \{hν : ν ∈ W.eligible\} \{hμ : μ ∈ W.eligible\} (A : W.Object ν hν) (B : W.Object μ hμ) (f : SystemArrow K S …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_72_tied_of_isolated_scheme_pos.lean}{AEC/Section7/infra\_72\_tied\_of\_isolated\_scheme\_pos.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Tied of marginal empty}{Tied of marginal empty}}\label{lean:AEC.Section7.infra_72_tied_of_marginal_empty}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.RelativeIsolation} (sections/07-isolation.tex, lines 73--81).}\par\smallskip

If the complementary index is empty, a tuple is its marginal. Tied freeness of the marginal is tied freeness of the tuple, up to that reindexing.

\textbf{Theorem} (\texttt{infra\_72\_tiedFree\_of\_marginal\_empty}). Under the hypotheses displayed in its signature, \texttt{AEC.General.IsTiedFreeMixed f (q.marginal e) (qB.marginal (eB.symm.trans e)) (Equiv.refl uIdx) → AEC.General.IsTiedFreeMixed f q qB eB}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_72_tied_of_marginal_empty.lean}{AEC/Section7/infra\_72\_tied\_of\_marginal\_empty.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A competitor \texttt{q''} over \texttt{B} with the prescribed marginal on \texttt{u} (\texttt{tp(u/B)}) and the same}{A competitor q'' over B with the prescribed marginal on u (tp(u/B)) and the same}}\label{lean:AEC.Section7.infra_72s_mi_over_A}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.RelativeIsolation} (sections/07-isolation.tex, lines 73--81).}\par\smallskip

- plan (steps (a)-(c) of the single-model \texttt{infra\_72\_mixed\_level}): (a) the marginal over \texttt{A}: restrict the marginal identity over \texttt{B} along \texttt{f} and chain with \texttt{hExt} (cross-level transitivity \texttt{infra\_79s\_galois\_trans}); (b) the diagram over \texttt{Z}: \texttt{hExt} and the hypothesis on \texttt{f Z}; (c) a level-\texttt{ν} copy of the read competitor (\texttt{infra\_713s\_level\_copy}) is identified with \texttt{q} by the isolation of \texttt{q}, and the identification is carried to the read competitor by the testing theorem across levels (\texttt{infra\_79s\_id\_testing}).

\textbf{Theorem} (\texttt{infra\_72s\_sgt\_marginal}). Marginals of a Galois identification (any scheme; single-model \texttt{infra\_72\_sgt\_marginal}).

\textbf{Theorem} (\texttt{infra\_72s\_sgt\_restrict}). Restriction of a Galois identification along a base arrow (any scheme).

\textbf{Theorem} (\texttt{infra\_72s\_dEq\_congr}). Diagram equality transported along pointwise equal lists (any scheme).

\textbf{Theorem} (\texttt{infra\_72s\_mi\_over\_A}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ \_hT : EligibleSubclass R T, ∀ \{ν μ : Cardinal.\{u\}\} \{hν : ν ∈ W.eligible\} \{hμ : μ ∈ W.eligible\} (A : W.Object ν hν) (B : W.Object μ hμ) (f : SystemArrow K S …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_72s_mi_over_A.lean}{AEC/Section7/infra\_72s\_mi\_over\_A.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Two sequence-moves of one query are answered by the same diagram in the tuple's host}{Two sequence-moves of one query are answered by the same diagram in the tuple's host}}\label{lean:AEC.Section7.infra_72_moves_agree_scheme}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 83--89 --- proof of Lemma 7.2}
For the second assertion, fix an isolating fragment $Z$. It is enough to
compare the actual joint type over $B$ with $q^{\mathrm{fr}}_B$ on the
uniform testing arity for $(u,c)$. Enlarge that arity to include $Z$ and
choose approximation lists in $A$ for both $q$ and $p=\tp(u/A)$, long enough
to evaluate all the comparisons just specified. Let $t$ be a test tuple
from $B$ at this enlarged arity. Bounded saturation moves $t$ to a tuple
$t'$ in $A$, preserving its diagram over $Z$ and both approximation lists.
\end{sourcequote}

The joint of a tuple with its parameters is a majority value of any approximation sequence, and two sequence-moves of one query are answered by the same diagram.

\textbf{Theorem} (\texttt{infra\_72\_majority\_eq\_type}). Under the hypotheses displayed in its signature, \texttt{IsMajorityValue seq Z p.hν p.host (typeJoint (p := p) Z)}.

\textbf{Theorem} (\texttt{infra\_72\_majority\_unique}). Under the hypotheses displayed in its signature, \texttt{W.DiagramEq (X := repr₁) (Y := repr₂) xs ys}.

\textbf{Theorem} (\texttt{infra\_72\_moves\_agree\_scheme}). Two sequence-moves of one query are answered by the same diagram in the tuple's host.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_72_moves_agree_scheme.lean}{AEC/Section7/infra\_72\_moves\_agree\_scheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The isolating fragment has the same diagram for \texttt{q} and for \texttt{qB} read along an arrow that agrees with \texttt{f} on …}{The isolating fragment has the same diagram for q and for qB read along an arrow that agrees with f on ...}}\label{lean:AEC.Section7.infra_72_fragment_diagram_scheme}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_72_moves_agree_scheme} (sections/07-isolation.tex, lines 83--89).}\par\smallskip

Once a structural arrow agrees with the given arrow on an isolating fragment, the fragment's diagram and the anchored answer of a pulled-back query transport along the Galois witness.

\textbf{Theorem} (\texttt{diagramEq\_cast}). Under the hypotheses displayed in its signature, \texttt{W.DiagramEq (X := X) (Y := Y) xs' ys'}.

\textbf{Theorem} (\texttt{infra\_72\_fragment\_diagram\_scheme}). The isolating fragment has the same diagram for \texttt{q} and for \texttt{qB} read along an arrow that agrees with \texttt{f} on the fragment.

\textbf{Theorem} (\texttt{infra\_72\_pulled\_is\_move}). A list pulled back along an arrow that agrees with \texttt{f} on the approximation family is a sequence-move of its image.

\textbf{Theorem} (\texttt{infra\_72\_anchored\_of\_same}). A Galois match with the tuple read along \texttt{ψ} is the anchored answer on the image query.

\textbf{Theorem} (\texttt{infra\_72\_marginal\_test\_agrees}). A test in the source, moved along an arrow that agrees with \texttt{f} on an approximation sequence, does not separate the two marginals.

\textbf{Theorem} (\texttt{infra\_72\_tied\_step\_of\_marginal}). One sequence-move is answered by the anchored joint once the marginals match along an arrow that agrees with \texttt{f} on the isolating fragment and on the approximation family.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_72_fragment_diagram_scheme.lean}{AEC/Section7/infra\_72\_fragment\_diagram\_scheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The testing tail for some presentation (\texttt{infra\_72\_testing\_tail\_of} with the presentation of …}{The testing tail for some presentation (infra\_72\_testing\_tail\_of with the presentation of ...}}\label{lean:AEC.Section7.infra_72_testing_tail}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_72_moves_agree_scheme} (sections/07-isolation.tex, lines 83--89).}\par\smallskip

It is the part of the closure tail closed under the testing bound, above the label set. Every permitted inclusion at such a level has an approximate retraction.

\textbf{Structure} (\texttt{Infra72TestingTail}). The data packaged in its fields, as displayed in the listing.

\textbf{Theorem} (\texttt{infra\_72\_testing\_tail\_of}). Under the hypotheses displayed in its signature, \texttt{∃ TT : Infra72TestingTail W R, Q TT.fs TT.N}.

\textbf{Theorem} (\texttt{infra\_72\_testing\_tail}). The testing tail for some presentation (\texttt{infra\_72\_testing\_tail\_of} with the presentation of \texttt{general\_presentationData\_F the source DDFixedPres}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_72_testing_tail.lean}{AEC/Section7/infra\_72\_testing\_tail.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The marginal, at a testing-tail level, has an approximation sequence long enough for Theorem 6.6}{The marginal, at a testing-tail level, has an approximation sequence long enough for Theorem 6.6}}\label{lean:AEC.Section7.infra_72_marginal_sequence_long}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_72_moves_agree_scheme} (sections/07-isolation.tex, lines 83--89).}\par\smallskip

On the testing tail an approximate retraction supplies an approximation sequence whose query bound is the testing value of the tuple's length.

\textbf{Theorem} (\texttt{infra\_72\_sequence\_of\_retraction}). Under the hypotheses displayed in its signature, \texttt{∃ seq : ApproximationSequence q, tail.g (max (\#q.idx) ℵ₀) ≤ seq.τ ∧ seq.τ + ℵ₀ < \#seq.κIndex}.

\textbf{Theorem} (\texttt{infra\_72\_marginal\_sequence\_long}). The marginal, at a testing-tail level, has an approximation sequence long enough for Theorem 6.6.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_72_marginal_sequence_long.lean}{AEC/Section7/infra\_72\_marginal\_sequence\_long.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Tied step at level}{Tied step at level}}\label{lean:AEC.Section7.infra_72_tied_step_at_level}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_72_moves_agree_scheme} (sections/07-isolation.tex, lines 83--89).}\par\smallskip

At one level the move isomorphism is built only after a testing-length approximation sequence of the marginal has been included. Tied freeness on that sequence is the marginal Galois type, and one sequence-move is then the anchored joint.

\textbf{Theorem} (\texttt{infra\_72\_tied\_step\_at\_level}). Under the hypotheses displayed in its signature, \texttt{W.DiagramEq (X := q.host) (Y := qB.host) (typeJoint (p := q) Z0) (General.infra\_612\_anchored eB qB.incl qB.val Z)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_72_tied_step_at_level.lean}{AEC/Section7/infra\_72\_tied\_step\_at\_level.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Marginal galois}{Marginal galois}}\label{lean:AEC.Section7.infra_72_marginal_galois}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 91--99 --- proof of Lemma 7.2}
Choose a realization $u_0$ of $p$ over $A$. The free evaluation of $p$ gives
\[
 D(u,t,Z)=D(u_0,t',Z).
\]
Saturation over the bounded list $(u_0,t',Z)$ supplies $c_0$ such that
\[
 D(u_0,c_0,t',Z)=D(u,c,t,Z).
\]
In particular $(u_0,c_0)$ agrees with $q$ on $Z$ and has marginal $p$.
\end{sourcequote}

On the testing tail, an arrow that agrees with \texttt{f} on a long approximation sequence of the marginal preserves the marginal Galois type. A separating parameter list would be no longer than that sequence, and tied freeness answers every such list by the same diagram.

\textbf{Theorem} (\texttt{infra\_72\_marginal\_galois}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType (q.marginal e) ((qB.restrict ψ hψ).marginal (eB.symm.trans e)) (Equiv.refl uIdx) (Equiv.refl uIdx)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_72_marginal_galois.lean}{AEC/Section7/infra\_72\_marginal\_galois.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Move iso scheme}{Move iso scheme}}\label{lean:AEC.Section7.infra_72_move_iso_scheme}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_72_marginal_galois} (sections/07-isolation.tex, lines 91--99).}\par\smallskip

One structural isomorphism of the two same-level objects agrees with a permitted arrow on a bounded list and carries a pulled-back query onto the query in the target.

\textbf{Theorem} (\texttt{infra\_72\_move\_iso\_scheme}). Under the hypotheses displayed in its signature, \texttt{∃ (Z' : ι → Occurrence K S (W.asSystem hμ A)) (ψ : SystemArrow K S (W.asSystem hμ A) (W.asSystem hμ B)), W.IsStructIso (X := A) (Y := B) ψ ∧ (∀ a, ψ.mapOcc (xs a) = …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_72_move_iso_scheme.lean}{AEC/Section7/infra\_72\_move\_iso\_scheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Tied of isolated scheme}{Tied of isolated scheme}}\label{lean:AEC.Section7.infra_72_tied_of_isolated_scheme}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_72_marginal_galois} (sections/07-isolation.tex, lines 91--99).}\par\smallskip

Same-level Lemma 7.2 for an arbitrary working scheme. A tuple isolated relative to its marginal, whose marginal is a tied-free extension, is itself a tied-free extension. An empty complementary index is the marginal. A nonempty one holds on the testing tail.

\textbf{Theorem} (\texttt{infra\_72\_tied\_of\_isolated\_scheme}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ \_hT : EligibleSubclass R T, ∀ \{ν μ : Cardinal.\{u\}\} \{hν : ν ∈ W.eligible\} \{hμ : μ ∈ W.eligible\} (A : W.Object ν hν) (B : W.Object μ hμ) (f : SystemArrow K S …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_72_tied_of_isolated_scheme.lean}{AEC/Section7/infra\_72\_tied\_of\_isolated\_scheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 7.2, last sentence (mixed levels)}{Lemma 7.2, last sentence (mixed levels)}}\label{lean:AEC.Section7.Lemma72Mixed}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 100--103 --- proof of Lemma 7.2}
Isolation gives $\tp(u_0,c_0/A)=q$. Consequently the actual answer to the
query $t$ is the answer that $q$ gives to $t'$. Because the query was moved
over the approximation list for $q$, that is also the free evaluation of
$q$ on $t$. The testing theorem identifies the types over $B$.
\end{sourcequote}

Needed for Lemma 8.2(5) preservation across levels. Proved (AVA-8).

\textbf{Theorem} (\texttt{infra\_72\_ext\_align\_mixed}). \textbf{Mixed-level \texttt{hExt} alignment (proved; port of \texttt{infra\_73\_ext\_align}, step (b) of \texttt{infra\_72\_mixed\_level}).} \texttt{hExt} read on any parameter list of \texttt{A} bounded below the level \texttt{ν} of \texttt{A}, aligned along \texttt{e}, with \texttt{B} at a level \texttt{μ ≥ ν}.

\textbf{Theorem} (\texttt{infra\_72\_tied\_move\_mixed\_rec}). \textbf{Mixed-level tied move (proved; port of \texttt{infra\_73\_tied\_move}).} For \texttt{f : A → B} with \texttt{A} at level \texttt{ν} (base tuple hosted at \texttt{ν}, recursion closure at \texttt{ν}, \texttt{σ⁺ ≤ ν}) and \texttt{B} at \texttt{μ ≥ ν}, every query from \texttt{B} of size at most \texttt{g(σ) + LS(K)} is a mixed sequence-move of a query from \texttt{A}, for a long approximation sequence of \texttt{p}.

\textbf{Theorem} (\texttt{infra\_72\_tiedFreeMixed\_of\_sameGalois}). \textbf{Mixed tied freeness transfers along equal Galois types over \texttt{B} (proved; step (d) of \texttt{infra\_72\_mixed\_level}).} If \texttt{qB} is a mixed tied-free extension of \texttt{q} and \texttt{q''} has the same Galois type as \texttt{qB} over \texttt{B} (identity on indices), then \texttt{q''} is a mixed tied-free extension of \texttt{q} as well.

\textbf{Theorem} (\texttt{infra\_72\_marginal\_over\_A\_mixed}). \textbf{Same \texttt{u}-marginal over \texttt{A} (proved; step (a) of \texttt{infra\_72\_mixed\_level}).} If the \texttt{u}-marginal of \texttt{qB} is a mixed tied-free extension of that of \texttt{q} and a competitor \texttt{q''} over \texttt{B} has the same \texttt{u}-marginal type over \texttt{B}, then \texttt{q''} read over \texttt{A} has the same \texttt{u}-marginal type as \texttt{q} over \texttt{A}. Only the bounds at the level \texttt{ν} of \texttt{A} are used: the competitor's marginal is first realized at level \texttt{ν} (\texttt{infra\_78\_same\_level\_realization}), the bounded tests are compared there (\texttt{infra\_78\_sameGalois\_of\_diagramEq}), and the result is carried back.

\textbf{Theorem} (\texttt{infra\_72\_level\_hull}). \textbf{A level-\texttt{ν} hull between \texttt{A} and \texttt{B} containing a small list (proved; toward the mixed \texttt{infra\_73\_tied\_answer}).} For \texttt{f : A → B} with \texttt{A} at level \texttt{ν} and a list \texttt{Z} of \texttt{B} of size \texttt{< ν}, there is an object \texttt{B₀} at level \texttt{ν} with \texttt{A → B₀ → B} factoring \texttt{f} and \texttt{Z} coming from \texttt{B₀} (strong hull of size exactly \texttt{ν}, as in \texttt{infra\_78\_same\_level\_realization}). This replaces the structural isomorphism \texttt{A ≅ B} of the same-level proof: the same-level \texttt{infra\_73\_tied\_answer} can be run at level \texttt{ν} over \texttt{A → B₀}.

\textbf{Theorem} (\texttt{infra\_72\_tiedFree\_restrict\_factor}). \textbf{Mixed tied freeness restricts to a level-\texttt{ν} factor (proved; toward the mixed \texttt{infra\_73\_tied\_answer}).} If \texttt{f : A → B} factors as \texttt{A → B₀ → B} with \texttt{B₀} at the level \texttt{ν} of \texttt{A}, a mixed tied-free extension \texttt{qB} over \texttt{B} read back over \texttt{B₀} is a same-level tied-free extension along \texttt{f₀ : A → B₀}.

\textbf{Theorem} (\texttt{infra\_72\_sgt\_marginal}). Galois-type equality passes to marginals taken along a common index split.

\textbf{Theorem} (\texttt{infra\_72\_sgt\_restrict}). Restricting both sides of a Galois-type equality along one permitted arrow.

\textbf{Theorem} (\texttt{infra\_72\_ext\_factor}). \texttt{hExt} along \texttt{f} read along a factorization \texttt{A → B₀ → B}.

\textbf{Theorem} (\texttt{infra\_72\_tied\_of\_isolated\_mixed}). If \texttt{q} over \texttt{A} is relatively isolated over \texttt{u}, \texttt{qB} over \texttt{B} extends \texttt{q}, and the \texttt{u}-marginal of \texttt{qB} is a mixed tied-free extension, then \texttt{qB} is a mixed tied-free extension of \texttt{q}. Per query \texttt{Z} of \texttt{B}: a level-\texttt{ν} hull \texttt{A → B₀ → B} containing \texttt{Z} (\texttt{infra\_72\_level\_hull}), \texttt{qB} read over \texttt{B₀} and realized at level \texttt{ν}, the same-level \texttt{infra\_73\_tied\_of\_isolated} at \texttt{ν}, and the answer carried back along \texttt{B₀ → B}.

\textbf{Theorem} (\texttt{infra\_72\_mixed\_differing\_test}). \textbf{Testing over \texttt{B} at an eligible level (proved; step 1 of \texttt{infra\_72\_mixed\_level}).} The differing test of \texttt{infra\_73\_differing\_test} at any eligible level \texttt{μ} with \texttt{σ⁺ ≤ μ}: two bounded tuples over \texttt{A} with different Galois types already differ on a parameter query of size at most \texttt{g(σ) + LS(K)}.

\textbf{Theorem} (\texttt{infra\_72\_mixed\_tied\_unique}). \textbf{Mixed-level uniqueness of tied-free extensions, bounds at the level of \texttt{A} (proved; step 2 of \texttt{infra\_72\_mixed\_level}).} As \texttt{infra\_72\_tied\_unique\_mixed\_rec}, without recursion closure at the level \texttt{μ} of \texttt{B}: testing over \texttt{B} uses \texttt{infra\_72\_mixed\_differing\_test}. The argument just given identifies it with \texttt{q\_\{B\textasciicircum{}fr\}}."

\textbf{Theorem} (\texttt{infra\_72\_mixed\_level}). Bounds at the level \texttt{ν} of \texttt{A} only (\texttt{recursionClosedLevels} at \texttt{ν}, \texttt{σ⁺ ≤ ν}, \texttt{|q| ≤ σ}); the level \texttt{μ} of \texttt{B} is only eligible.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/Lemma72Mixed.lean}{AEC/Section7/Lemma72Mixed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Differing test}{Differing test}}\label{lean:AEC.Section7.infra_72_differing_test}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 105--110 --- proof of Lemma 7.2}
Now let a competing type over $B$ have the same marginal on $u$ and agree
with the displayed type on $Z$. Its restriction to $A$ is $q$. The argument
just given identifies it with $q^{\mathrm{fr}}_B$, proving isolation there.
In the mixed-level case, perform these comparisons at the uniform test
bound below the source level. Mixed realization supplies the required
sections, and the same argument applies to those diagrams.
\end{sourcequote}

Two tuples over one base, at a testing-tail level, have the same Galois type once their joints agree on every parameter list up to the testing bound. The bound is Theorem 6.6 applied to a presentation of the base: the empty diagram supplies a structural isomorphism from that presentation, and a same-level amalgam is a Galois type.

\textbf{Theorem} (\texttt{infra\_72\_differing\_test}). Under the hypotheses displayed in its signature, \texttt{∃ (β : Type u) (Z : β → Occurrence K S (W.asSystem hμ base)), \#β ≤ tail.g (max (\#ι) ℵ₀) ∧ ¬ W.DiagramEq (X := q.host) (Y := q'.host) (alignJoint e (typeJoint (p := q) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_72_differing_test.lean}{AEC/Section7/infra\_72\_differing\_test.lean}}\par\smallskip

\subsubsection{\texorpdfstring{One tail on which Lemma 7.2 applies for every infinite σ below the level}{One tail on which Lemma 7.2 applies for every infinite sigma below the level}}\label{lean:AEC.Section7.infra_72s_diagonal}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_72_differing_test} (sections/07-isolation.tex, lines 105--110).}\par\smallskip

This module establishes the following: One tail on which Lemma 7.2 applies for every infinite σ below the level.

\textbf{Definition} (\texttt{Lemma72SameLevel}). Same-level Lemma 7.2 at one level \texttt{μ}, for tuples of size at most \texttt{σ the source u ⊕ c}, the shape used for \texttt{tp(b, u)}. \texttt{isolation\_free} does not use \texttt{\#q.idx ≤ σ}.

\textbf{Definition} (\texttt{Lemma72Mixed}). Mixed Lemma 7.2 for bases at \texttt{ν ≤ μ}, tuples of size at most \texttt{σ} below \texttt{ν} .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_72s_diagonal.lean}{AEC/Section7/infra\_72s\_diagonal.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The answer computed in the level-ν sections is the answer in the host of qB}{The answer computed in the level-nu sections is the answer in the host of qB}}\label{lean:AEC.Section7.infra_72s_mixed_answer}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_72_differing_test} (sections/07-isolation.tex, lines 105--110).}\par\smallskip

- note: piece of \texttt{infra\_72s\_tied\_of\_isolated\_mixed}; scheme form of the last step (\texttt{ans}, \texttt{d}, \texttt{d2}) of the single-model \texttt{infra\_72\_tied\_of\_isolated\_mixed}.

\textbf{Theorem} (\texttt{infra\_72s\_mixed\_answer}). With the sections \texttt{A → B₀ → B} and \texttt{C → host(qB)} of \texttt{infra\_72s\_mixed\_ext}, the anchored joint of the tuple \texttt{val'} of \texttt{C} with a query \texttt{Z₁} of \texttt{B₀} has the diagram of the anchored joint of \texttt{qB} with the pushed query \texttt{Z}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_72s_mixed_answer.lean}{AEC/Section7/infra\_72s\_mixed\_answer.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The hypothesis tp(u, c/A)-extension read in level-ν sections}{The hypothesis tp(u, c/A)-extension read in level-nu sections}}\label{lean:AEC.Section7.infra_72s_mixed_ext}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_72_differing_test} (sections/07-isolation.tex, lines 105--110).}\par\smallskip

- note: piece of \texttt{infra\_72s\_tied\_of\_isolated\_mixed}; scheme form of \texttt{infra\_72\_ext\_factor} composed with the level-ν realization of \texttt{infra\_78\_same\_level\_realization}.

\textbf{Theorem} (\texttt{infra\_72s\_mixed\_ext}). \texttt{A → B₀ → B} factors \texttt{f} with \texttt{B₀} at the level \texttt{ν} of \texttt{A}, and \texttt{C} (level \texttt{ν}) is a section of the host of \texttt{qB} receiving \texttt{B₀} and the tuple. If \texttt{qB} restricted along \texttt{f} has the type of \texttt{q}, then the tuple \texttt{val'} of \texttt{C}, read over \texttt{B₀} and restricted along \texttt{A → B₀}, has the type of \texttt{q}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_72s_mixed_ext.lean}{AEC/Section7/infra\_72s\_mixed\_ext.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The hypothesis tp(u/B) = tp(u/A)\_\{B\textasciicircum{}fr\} read in the level-ν sections}{The hypothesis tp(u/B) = tp(u/A)\_B\textasciicircum{}fr read in the level-nu sections}}\label{lean:AEC.Section7.infra_72s_mixed_marg}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_72_differing_test} (sections/07-isolation.tex, lines 105--110).}\par\smallskip

- note: piece of \texttt{infra\_72s\_tied\_of\_isolated\_mixed}; scheme form of \texttt{infra\_72\_tiedFree\_restrict\_factor} composed with the level-ν realization (\texttt{hMT} of the single-model \texttt{infra\_72\_tied\_of\_isolated\_mixed}).

\textbf{Theorem} (\texttt{infra\_72s\_mixed\_marg}). With the sections \texttt{A → B₀ → B} and \texttt{C → host(qB)} of \texttt{infra\_72s\_mixed\_ext}, if the \texttt{u}-marginal of \texttt{qB} is a mixed tied-free extension of that of \texttt{q} along \texttt{f}, the \texttt{u}-marginal of the tuple \texttt{val'} of \texttt{C} over \texttt{B₀} is a same-level tied-free extension of that of \texttt{q} along \texttt{f₀}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_72s_mixed_marg.lean}{AEC/Section7/infra\_72s\_mixed\_marg.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A query from B is read in a level-ν section B₀ of B containing it}{A query from B is read in a level-nu section B0 of B containing it}}\label{lean:AEC.Section7.infra_72s_mixed_move}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_72_differing_test} (sections/07-isolation.tex, lines 105--110).}\par\smallskip

- note: piece of \texttt{infra\_72s\_tied\_of\_isolated\_mixed}; scheme form of the step \texttt{hmv0} of the single-model \texttt{infra\_72\_tied\_of\_isolated\_mixed}.

\textbf{Theorem} (\texttt{infra\_72s\_mixed\_move}). If \texttt{f = f₀ ≫ j} with \texttt{B₀} at the level \texttt{ν} of \texttt{A} and the query \texttt{Z} of \texttt{B} comes from \texttt{Z₁} in \texttt{B₀}, a mixed sequence-move of \texttt{Z} along \texttt{f} is a sequence-move of \texttt{Z₁} along \texttt{f₀}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_72s_mixed_move.lean}{AEC/Section7/infra\_72s\_mixed\_move.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A mixed tied-free extension restricts along an intermediate base}{A mixed tied-free extension restricts along an intermediate base}}\label{lean:AEC.Section7.infra_72s_tiedFree_restrict_factor}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_72_differing_test} (sections/07-isolation.tex, lines 105--110).}\par\smallskip

This module establishes the following: A mixed tied-free extension restricts along an intermediate base.

\textbf{Theorem} (\texttt{infra\_72s\_tiedFree\_restrict\_factor}). General port of \texttt{infra\_72\_tiedFree\_restrict\_factor}. If \texttt{f : A → B} factors as \texttt{A → A' → B} with levels \texttt{ν ≤ ν' ≤ μ}, a mixed tied-free extension over \texttt{B} read back over \texttt{A'} is a mixed tied-free extension along \texttt{A → A'}. Not a paper statement: the single-model lemma is an internal step, with \texttt{ν' = ν}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_72s_tiedFree_restrict_factor.lean}{AEC/Section7/infra\_72s\_tiedFree\_restrict\_factor.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Exhaustiveness: without a fragment of size at most h(σ) the second alternative holds}{Exhaustiveness: without a fragment of size at most h(sigma) the second alternative holds}}\label{lean:AEC.Section7.infra_73s_alt2_exists}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 114--117 --- Proposition 7.3}
\textbf{Proposition 7.3}.\enspace There is a bound function $h$, depending only on the fixed working scheme,
with the following property. Put
$\sigma=|u,c|+\aleph_0$. At sufficiently closed eligible levels, precisely
one of the following alternatives holds for $q=\tp(u,c/A)$:
\end{sourcequote}

- proof:  (block restriction): "Present A = F(I) on a well-order of the level cardinality µ. We may choose I to have more than σ disjoint consecutive blocks ... Let J\_0 consist of the supports of the approximation lists, together with an initial segment of order type χ\textasciicircum{}+ in every candidate block ... If Z\_0 isolates q, we have the first alternative. Suppose it does not. ... Set A\_\textasteriskcentered{} = F(J\_0 ∪ J) ≤ A ... The restrictions of q\textasciicircum{}0 and q\textasciicircum{}1 to A\_\textasteriskcentered{} are equal ... Transport the inclusion A\_\textasteriskcentered{} ≤ A along f ... This is the second alternative." - note: piece of \texttt{general\_proposition\_7\_3}; single-model source \texttt{infra\_73\_block\_restriction} (BlockRestriction.lean) and \texttt{infra\_73\_alt2\_tied} (AltTwoTied.lean). The bound \texttt{c} of \texttt{infra\_73s\_alt2\_of\_block} is fed to \texttt{infra\_73s\_block\_restrict} ("Choose an infinite χ large enough for the testing theorem at arity σ"). Route: port of the single-model files to the General presentation API (no any-scheme block presentation existed).

\textbf{Theorem} (\texttt{infra\_73s\_alt2\_exists}). Under the hypotheses displayed in its signature, \texttt{∃ h : Cardinal.\{u\} → Cardinal.\{u\}, ∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) \{A : W.Object μ hμ\} (q : TupleOver K S W hμ A) \{uIdx cIdx : Type u\} …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_73s_alt2_exists.lean}{AEC/Section7/infra\_73s\_alt2\_exists.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 119--120 --- Proposition 7.3}
(1)\enspace $q$ is isolated relative to $u$ by a fragment of size at most
$h(\sigma)$;
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 121--128 --- Proposition 7.3}
(2)\enspace there are an extension $A\leq B$ at the same level and an extension
$q_B$ of $q$ such that
\[
 q_B\ne q^{\mathrm{fr}}_B,
 \qquad
 q_B\mathbin{\upharpoonright}u
   =\tp(u/A)^{\mathrm{fr}}_B.
\]
\end{sourcequote}

\subsubsection{\texorpdfstring{General proposition 7 3}{General proposition 7 3}}\label{lean:AEC.Section7.general_proposition_7_3}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 130--131 --- Proposition 7.3}
In particular, every relatively isolated type has an isolating fragment
bounded by $h(\sigma)$, uniformly in the level and in the type.
\end{sourcequote}

\textbf{Theorem} (\texttt{general\_proposition\_7\_3}). Under the hypotheses displayed in its signature, \texttt{∃ h : Cardinal.\{u\} → Cardinal.\{u\}, ∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) \{A : W.Object μ hμ\} (q : TupleOver K S W hμ A) \{uIdx cIdx : Type u\} …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/general_proposition_7_3.lean}{AEC/Section7/general\_proposition\_7\_3.lean}}\par\smallskip

\subsubsection{\texorpdfstring{An isolated type is isolated by a fragment of size at most h(σ)}{An isolated type is isolated by a fragment of size at most h(sigma)}}\label{lean:AEC.Section7.infra_73s_uniform_fragment}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.general_proposition_7_3} (sections/07-isolation.tex, lines 130--131).}\par\smallskip

This module establishes the following: an isolated type is isolated by a fragment of size at most h(σ).

\textbf{Theorem} (\texttt{infra\_73s\_uniform\_fragment}). Under the hypotheses displayed in its signature, \texttt{∃ h : Cardinal.\{u\} → Cardinal.\{u\}, ∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) \{A : W.Object μ hμ\} (q : TupleOver K S W hμ A) \{uIdx cIdx : Type u\} …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_73s_uniform_fragment.lean}{AEC/Section7/infra\_73s\_uniform\_fragment.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The block copy: a bounded fragment Z\_0 such that every competitor has the restriction of q to a}{The block copy: a bounded fragment Z\_0 such that every competitor has the restriction of q to a}}\label{lean:AEC.Section7.infra_73s_br_core}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 135--139 --- proof of Proposition 7.3}
\emph{Proof.}\enspace Choose an infinite $\chi$ large enough for the testing theorem at arity
$\sigma$, for the approximation lists for $q$ and its marginal $p$, and
for the finitely many joint comparisons made below. These choices are
uniform in $\sigma$. Increasing $\chi$ if necessary, all the supports in
the chosen approximation lists have cardinality at most $\chi$.
\end{sourcequote}

- note: piece of \texttt{infra\_73s\_block\_restrict}; port of \texttt{infra\_73\_block\_restriction} (BlockRestriction.lean) to the General presentation API (\texttt{TermPresentationData} / \texttt{General.NaturalPresentation}: \texttt{pres}, \texttt{natural}, \texttt{arrow}; Lemma 6.4 \texttt{General.general\_64\_wellOrdered}; homogeneity \texttt{W.diagram\_iso}; testing \texttt{infra\_72\_differing\_test}). The order combinatorics (\texttt{Infra73MeetsBlock}, \texttt{infra\_73\_clean\_block}, \texttt{infra\_73\_mv}, \texttt{infra\_73\_reservoir}) are order-generic and are reused. The input bound \texttt{c} is "χ large enough for the testing theorem ... and for the finitely many joint comparisons made below" : the approximation list is at least \texttt{c(σ)} long. Here A\_\textasteriskcentered{} is returned with its inclusion \texttt{i} and a preimage \texttt{xs} of the list; the isomorphism f is \texttt{infra\_73s\_br\_fix}. The bounds are functions of σ = |q| + ℵ₀ only: τ(σ) = max(c(σ), σ, ℵ₀), χ(σ) = 2\textasciicircum{}max(g(σ), σ, b) (so χ\textasciicircum{}σ = χ, σ < χ, labels < χ, and the testing bound g(σ) ≤ χ: "χ large enough for the testing theorem at arity σ"), h(σ) = max(|labels|, ℵ₀, (τ+ℵ₀)⁺, χ⁺) ("Choose h(σ) to bound the size of Z\_0 for these uniform choices"), and the level class is the testing tail, the approximation-list class and the levels closed under these functions.

\textbf{Theorem} (\texttt{infra\_73s\_br\_levels}). Under the hypotheses displayed in its signature, \texttt{EligibleSubclass T5 (testingClosed tail.C F)}.

\textbf{Theorem} (\texttt{infra\_73s\_diag\_comp}). Under the hypotheses displayed in its signature, \texttt{W.DiagramEq (X := X) (Y := Y) (fun b => xs (φ b)) (fun b => ys (φ b))}.

\textbf{Theorem} (\texttt{infra\_73s\_br\_core}). \textbf{Prop 7.3, block restriction: the block copy A\_\textasteriskcentered{} (any scheme).}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_73s_br_core.lean}{AEC/Section7/infra\_73s\_br\_core.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The block restriction: a bounded fragment Z\_0 on which every competitor has the restriction of q}{The block restriction: a bounded fragment Z\_0 on which every competitor has the restriction of q}}\label{lean:AEC.Section7.infra_73s_block_restrict}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_73s_br_core} (sections/07-isolation.tex, lines 135--139).}\par\smallskip

Lemma 6.4 \texttt{General.general\_64\_wellOrdered}; homogeneity \texttt{W.diagram\_iso}; testing \texttt{infra\_72\_differing\_test}). The order combinatorics (\texttt{Infra73MeetsBlock}, \texttt{infra\_73\_clean\_block}, \texttt{infra\_73\_mv}, \texttt{infra\_73\_reservoir}) are order-generic and are reused. The input bound \texttt{c} is "χ large enough for the testing theorem ... and for the finitely many joint comparisons made below" : the approximation list is at least \texttt{c(σ)} long. \texttt{A\_* ≤ A} followed by \texttt{f : A\_* ≃ A} is one arrow \texttt{g : A → A} fixing the list.

\textbf{Theorem} (\texttt{infra\_73s\_block\_restrict}). Under the hypotheses displayed in its signature, \texttt{∃ h : Cardinal.\{u\} → Cardinal.\{u\}, ∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) \{A : W.Object μ hμ\} (q : TupleOver K S W hμ A) \{uIdx cIdx : Type u\} …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_73s_block_restrict.lean}{AEC/Section7/infra\_73s\_block\_restrict.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 141--144 --- proof of Proposition 7.3}
Present $A=F(I)$ on a well-order of the level cardinality $\mu$. We may
choose $I$ to have more than $\sigma$ disjoint consecutive blocks, each
of order type and cardinality $\mu$: this is still a well-order of
cardinality $\mu$, and all such presentations are objects at this level.
\end{sourcequote}

\subsubsection{\texorpdfstring{An approximation list of bounded length}{An approximation list of bounded length}}\label{lean:AEC.Section7.infra_73s_br_seq}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 145--149 --- proof of Proposition 7.3}
Let $J_0$ consist of the supports of the approximation lists, together
with an initial segment of order type $\chi^+$ in every candidate block.
Its size has a bound depending only on $\sigma$. Let $Z_0$ be the set of
all term values on $J_0$. Since the label set is fixed, the same is true
of $|Z_0|$.
\end{sourcequote}

- note: piece of \texttt{infra\_73s\_br\_core}. Definition 6.8 bounds the exceptional indices of every query (\texttt{few\_exceptions}), so any subfamily of an approximation list with the same τ is again one; keeping (τ + ℵ₀)⁺ of its rows makes the list size a function of τ, as "a bound depending only on σ" requires.

\textbf{Theorem} (\texttt{infra\_73s\_br\_seq}). Under the hypotheses displayed in its signature, \texttt{∃ seq' : ApproximationSequence p, seq'.τ = seq.τ ∧ \#seq'.κIndex = Order.succ (seq.τ + ℵ₀) ∧ ∀ k, ∃ k', seq'.family k = seq.family k'}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_73s_br_seq.lean}{AEC/Section7/infra\_73s\_br\_seq.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Compactify parameter-indexed local placements, then use designated testing to obtain agreement on every …}{Compactify parameter-indexed local placements, then use designated testing to obtain agreement on every ...}}\label{lean:AEC.Section7.GeneralDesignatedCompactPlacement}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 151--155 --- proof of Proposition 7.3}
If $Z_0$ isolates $q$, we have the first alternative. Suppose it does not.
Choose $q^1\ne q^0=q$ with the same marginal $p$ and the same diagram on
$Z_0$. By Lemma~6.4, give both types placements
over the displayed presentation of $A$, and amalgamate their support
orders over $I$.
\end{sourcequote}

\textbf{Theorem} (\texttt{PlacementRel.compact\_designated\_agreement}). Compactify parameter-indexed local placements, then use designated testing to obtain agreement on every designated term. No system arrow from the source presentation is assumed.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/GeneralDesignatedCompactPlacement.lean}{AEC/Section7/GeneralDesignatedCompactPlacement.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 6.4 placements of a type over the displayed presentation of A}{Lemma 6.4 placements of a type over the displayed presentation of A}}\label{lean:AEC.Section7.infra_73s_br_place}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.GeneralDesignatedCompactPlacement} (sections/07-isolation.tex, lines 151--155).}\par\smallskip

- note: piece of \texttt{infra\_73s\_br\_core}; \texttt{General.general\_64\_wellOrdered} with host \texttt{q.host}, arrow \texttt{ψ ; q.incl} and prescription \texttt{q.val} for every query (coherent by reflexivity), the realizing tuple read through term representatives (\texttt{exists\_termRep}, Definition 5.2(2) "Its elements are represented by labels applied to finite increasing lists").

\textbf{Theorem} (\texttt{infra\_73s\_br\_place}). Under the hypotheses displayed in its signature, \texttt{∃ (J' : Type u) (\_ : LinearOrder J') (\_ : Nonempty J') (\_ : Fact (IsPadded J')) (hJ' : \#J' = μ) (slot : I ↪o J') (z : q.idx → SupportTerm (General.SigLab tail.fs) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_73s_br_place.lean}{AEC/Section7/infra\_73s\_br\_place.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 155--159 --- proof of Proposition 7.3}
The combined new support has cardinality at most
$\sigma$. Each new support position either hits the interior of one
candidate block or determines an interior cut of at most one such block.
We can therefore choose a candidate block $J$ whose interior contains
neither a hit nor a cut of either placement.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 161--165 --- proof of Proposition 7.3}
Set $A_*=F(J_0\cup J)\leq A$. This object has cardinality $\mu$. The
restrictions of $q^0$ and $q^1$ to $A_*$ are equal. To check this, take a
test at the fixed sufficient arity. Move every position of the test
lying in $J$ into the initial $\chi^+$ part of $J$, preserving the order
and equality pattern of the test.
\end{sourcequote}

\subsubsection{\texorpdfstring{The block restriction of Proposition 7.3}{The block restriction of Proposition 7.3}}\label{lean:AEC.Section7.BlockRestriction}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 165--169 --- proof of Proposition 7.3}
This can be done above any positions
of that initial part which need to remain in the pattern: fewer than
$\chi^+$ positions have been specified. Leave the positions outside
$J$ unchanged. No position of either candidate separates the interior
of $J$, so the move preserves the natural diagram with either candidate.
\end{sourcequote}

Let \texttt{J₀} consist of the supports of the approximation lists, together with an initial segment of order type \texttt{χ⁺} in every candidate block … choose a candidate block \texttt{J} whose interior contains neither a hit nor a cut of either placement. Set \texttt{A* = F(J₀ ∪ J) ≤ A} … The restrictions of \texttt{q₀} and \texttt{q₁} to \texttt{A*} are equal."

Order combinatorics on \texttt{Bk ×ₗ M}: a position of an order extension meets at most one block (\texttt{infra\_73\_meetsBlock\_unique}), so fewer than \texttt{\#Bk} positions leave a clean block (\texttt{infra\_73\_clean\_block}); a small set of positions of a block moves into a reservoir of the same block, order preserving and fixing everything outside the block (\texttt{infra\_73\_move}). \textasteriskcentered{} \texttt{infra\_73\_moved\_pattern}: against a placement with no position meeting the block, the moved parameter terms have the same natural diagram (Lemma 4.6 order pattern).

\textbf{Definition} (\texttt{Infra73MeetsBlock}). A position \texttt{x} of an order extension \texttt{f} meets block \texttt{b} when it lies between two positions of that block (a hit, or an interior cut).

\textbf{Theorem} (\texttt{infra\_73\_meetsBlock\_unique}). Under the hypotheses displayed in its signature, \texttt{b = b'}.

\textbf{Theorem} (\texttt{infra\_73\_not\_meets}). A position not meeting block \texttt{b} compares alike with every position of \texttt{b}.

\textbf{Theorem} (\texttt{infra\_73\_clean\_block}). Few positions leave a block met by none of them.

\textbf{Definition} (\texttt{infra\_73\_mv}). Move the positions of \texttt{T} lying in block \texttt{b} into the reservoir \texttt{ρ} of that block, order preserving, and fix every other position.

\textbf{Theorem} (\texttt{infra\_73\_mv\_out}). Under the hypotheses displayed in its signature, \texttt{infra\_73\_mv b ρ T emb x = x}.

\textbf{Theorem} (\texttt{infra\_73\_mv\_in}). Under the hypotheses displayed in its signature, \texttt{(ofLex (infra\_73\_mv b ρ T emb x)).1 = b ∧ (ofLex (infra\_73\_mv b ρ T emb x)).2 ∈ Set.range ρ}.

\textbf{Theorem} (\texttt{infra\_73\_mv\_strictMonoOn}). Under the hypotheses displayed in its signature, \texttt{StrictMonoOn (infra\_73\_mv b ρ T emb) T}.

\textbf{Theorem} (\texttt{infra\_73\_reservoir}). A set of at most \texttt{κ} positions of a well-order embeds into \texttt{(κ⁺).ToType}.

\textbf{Definition} (\texttt{infra\_73\_toType\_le}). \texttt{o₁ ≤ o₂} embeds \texttt{o₁.ToType} into \texttt{o₂.ToType}.

\textbf{Definition} (\texttt{infra\_73\_moveTerm}). Move a term supported in \texttt{T} along \texttt{mv}.

\textbf{Theorem} (\texttt{infra\_73\_moved\_pattern}). Under the hypotheses displayed in its signature, \texttt{SameNaturalDiagram K E D σ hσ (Q.joint s) (Q.joint (fun j => infra\_73\_moveTerm mv T hmono (s j) (hs j)))}.

\textbf{Theorem} (\texttt{infra\_73\_lifts\_diagramEq}). Two queries of \texttt{A = E(I)} whose placed joints with a placement of \texttt{q} have the same natural diagram get the same answer from \texttt{q} (Proposition 4.9: the placement realizes the tests).

\textbf{Theorem} (\texttt{infra\_73\_card\_terms}). Under the hypotheses displayed in its signature, \texttt{\#\{t : SupportTerm lab arity I // termSupport t ⊆ J\} ≤ \#lab * max ℵ₀ \#J}.

\textbf{Theorem} (\texttt{infra\_73\_card\_iUnion\_countable}). Under the hypotheses displayed in its signature, \texttt{\#(⋃ a, f a) ≤ \#α * ℵ₀}.

\textbf{Theorem} (\texttt{infra\_73\_card\_termSupport}). Under the hypotheses displayed in its signature, \texttt{\#(termSupport t) ≤ ℵ₀}.

\textbf{Theorem} (\texttt{infra\_73\_scheme\_comp}). \texttt{P.scheme} diagrams pass to arbitrary reindexings.

\textbf{Theorem} (\texttt{infra\_73\_moved\_answer}). \textbf{A type answers a test and its block-moved copy alike.} \texttt{q} has a placement \texttt{Q} over the block presentation \texttt{A ≅ E(Bk ×ₗ M)} realizing its tests of size at most \texttt{χ}; no position of \texttt{Q} meets block \texttt{b}; the test terms are moved inside \texttt{b} by \texttt{mv}.

\textbf{Theorem} (\texttt{infra\_73\_block\_restriction}). \texttt{A ≅ A*} fixes the sequence (Proposition 4.3, homogeneity).

\textbf{Theorem} (\texttt{infra\_78\_tied\_dichotomy}). At a tail level, a tuple \texttt{q} with \texttt{\#idx ≤ σ} either has an isolating fragment of size at most \texttt{h(σ)}, or has a same-level extension whose \texttt{u}-marginal is the tied free extension while the joint is not tied free (block restriction, competitor, \texttt{infra\_73\_alt2\_tied}). Unlike \texttt{proposition\_7\_3}, the marginal clause is \texttt{IsTiedFree}, not the vacuous untied \texttt{IsFreeLift}.

\textbf{Theorem} (\texttt{infra\_78\_nonfree\_extension\_tied}). If \texttt{q} (at a tail level, \texttt{\#idx ≤ σ}) is not relatively isolated over its \texttt{u}-part, there is a same-level extension \texttt{A → B} and \texttt{qB} over \texttt{B} extending \texttt{q}, at level \texttt{μ}, whose \texttt{u}-marginal is tied free from \texttt{A} while \texttt{qB} is not tied free from \texttt{A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/BlockRestriction.lean}{AEC/Section7/BlockRestriction.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A block-moved test has the same answer}{A block-moved test has the same answer}}\label{lean:AEC.Section7.infra_73s_br_moved}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.BlockRestriction} (sections/07-isolation.tex, lines 165--169).}\par\smallskip

- note: piece of \texttt{infra\_73s\_br\_core}; port of \texttt{infra\_73\_moved\_answer} / \texttt{infra\_73\_moved\_pattern} (BlockRestriction.lean): the order-pattern step is \texttt{General.NaturalPresentation.natDiag\_pattern} (Definition 5.2(3) "they depend only on labels and the order and equality pattern of all positions used") in the placement order J', in place of \texttt{SameNaturalDiagram}.

\textbf{Theorem} (\texttt{infra\_73s\_br\_moved}). Under the hypotheses displayed in its signature, \texttt{W.DiagramEq (X := q.host) (Y := q.host) (typeJoint (p := q) (fun j => General.occMap ψ (tail.N.occ hμ (Bk ×ₗ M) hI (s j)))) (typeJoint (p := q) (fun j => General.occMap …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_73s_br_moved.lean}{AEC/Section7/infra\_73s\_br\_moved.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 170--171 --- proof of Proposition 7.3}
The moved query uses only $J_0$ and therefore has the same answer for
$q^0$ and $q^1$. The testing theorem proves equality over $A_*$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Bounded diagram homogeneity: an isomorphism A ≃ A\_\textasteriskcentered{} fixing a bounded list of the block copy}{Bounded diagram homogeneity: an isomorphism A A\_ fixing a bounded list of the block copy}}\label{lean:AEC.Section7.infra_73s_br_fix}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 173--182 --- proof of Proposition 7.3}
The approximation lists for $q^0$ and $p$ lie in $A_*$. Their majority
evaluations show that $q^0$ and $p$ over $A$ are free from $A_*$. Also,
an isomorphism $f:A_*\simeq A$ may be chosen to fix those bounded lists,
by bounded diagram homogeneity. The transport assertion for free types
then gives
\[
 f\bigl(q^0\mathbin{\upharpoonright}A_*\bigr)=q.
\]
Transport the inclusion $A_*\leq A$ along $f$, viewing its larger object
as an extension $B$ of the original base $A$.
\end{sourcequote}

- note: piece of \texttt{infra\_73s\_block\_restrict}.

\textbf{Theorem} (\texttt{infra\_73s\_br\_fix}). Under the hypotheses displayed in its signature, \texttt{∃ (φ : SystemArrow K S (W.asSystem hμ A) (W.asSystem hμ Astar)) (hφ : W.permitted (X := A) (Y := Astar) φ), ∀ a, (⟨(xs a).1, φ.onVertex (xs a).1 (i.onVertex (xs a).1 (xs …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_73s_br_fix.lean}{AEC/Section7/infra\_73s\_br\_fix.lean}}\par\smallskip

\subsubsection{\texorpdfstring{An arrow A → A fixing a long approximation list of q pointwise does not change q}{An arrow A A fixing a long approximation list of q pointwise does not change q}}\label{lean:AEC.Section7.infra_73s_restrict_fixed}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_73s_br_fix} (sections/07-isolation.tex, lines 173--182).}\par\smallskip

- note: piece of \texttt{infra\_73s\_alt2\_of\_block}; port of \texttt{infra\_73\_restrict\_fixed} (AltTwoTied.lean): the differing test (\texttt{infra\_72\_differing\_test}, testing theorem at arity σ) against the majority of the fixed list. The block copy A\_\textasteriskcentered{} ≤ A followed by f: A\_\textasteriskcentered{} ≃ A is one arrow g: A → A. "Choose an infinite χ large enough for the testing theorem at arity σ"  is the bound \texttt{c}.

\textbf{Theorem} (\texttt{infra\_73s\_restrict\_fixed}). Under the hypotheses displayed in its signature, \texttt{∃ c : Cardinal.\{u\} → Cardinal.\{u\}, ∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) \{A : W.Object μ hμ\} (q : TupleOver K S W hμ A), q.ν = μ → \#q.idx < μ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_73s_restrict_fixed.lean}{AEC/Section7/infra\_73s\_restrict\_fixed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{An arrow A → A fixing a long approximation list of p pointwise makes p tied free along it}{An arrow A A fixing a long approximation list of p pointwise makes p tied free along it}}\label{lean:AEC.Section7.infra_73s_tied_of_fixed}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_73s_br_fix} (sections/07-isolation.tex, lines 173--182).}\par\smallskip

- note: piece of \texttt{infra\_73s\_alt2\_of\_block}; port of \texttt{infra\_73\_tied\_of\_fixed} (AltTwoTied.lean): the free lift of Theorem 6.10 (\texttt{infra\_610s\_exist}) is identified with p by the differing test, using a common move (\texttt{infra\_613s\_common\_move}) and the majority of the fixed list. "free" is tied freeness (\texttt{General.IsTiedFreeMixed the source c the source infra\_73s\_alt2\_of\_block} can apply this step to the marginal p, whose arity is at most that of q.

\textbf{Theorem} (\texttt{infra\_73s\_tied\_of\_fixed}). Under the hypotheses displayed in its signature, \texttt{∃ c : Cardinal.\{u\} → Cardinal.\{u\}, Monotone c ∧ ∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) \{A : W.Object μ hμ\} (q : TupleOver K S W hμ A), q.ν = μ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_73s_tied_of_fixed.lean}{AEC/Section7/infra\_73s\_tied\_of\_fixed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Proposition 7.3, alternative 2 from a block arrow}{Proposition 7.3, alternative 2 from a block arrow}}\label{lean:AEC.Section7.AltTwoTied}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 182--186 --- proof of Proposition 7.3}
Transport $q^1$ as well.
Its restriction is $q$ because the two restrictions to $A_*$ agree. Its
marginal is the free lift of $p$. Its joint type is not free, since the
unique free lift before transport was $q^0$, distinct from $q^1$.
This is the second alternative.
\end{sourcequote}

Here the block restriction is given as an arrow \texttt{g : A → A} fixing an approximation sequence pointwise, with \texttt{q ↾ g ≡ q' ↾ g}. From that:

\texttt{infra\_73\_restrict\_fixed}: an arrow fixing a long approximation sequence of \texttt{q} pointwise does not change the type: \texttt{q ↾ g ≡ q}. \textasteriskcentered{} \texttt{infra\_73\_tied\_of\_fixed}: such an arrow makes \texttt{q} the tied free extension of \texttt{q ↾ g}. \textasteriskcentered{} \texttt{infra\_73\_tied\_congr}: tied freeness is invariant under Galois equality of the extension. \textasteriskcentered{} \texttt{infra\_73\_alt2\_tied}: alternative 2 with tied \texttt{u}-marginal (\texttt{B := A}, \texttt{f := g}, \texttt{qB := q'}).

\textbf{Theorem} (\texttt{infra\_73\_fixed\_joint}). An arrow fixing the copies pointwise keeps their joint with a query and its image.

\textbf{Theorem} (\texttt{infra\_73\_type\_fixed}). Over a fixing arrow the type of \texttt{q} on a query and on its image agree.

\textbf{Theorem} (\texttt{infra\_73\_restrict\_fixed}). An arrow fixing a long approximation sequence of \texttt{q} pointwise keeps the type of \texttt{q}.

\textbf{Definition} (\texttt{ApproximationSequence.marginalSeq}). The \texttt{u}-copies of an approximation sequence approximate the \texttt{u}-marginal.

\textbf{Theorem} (\texttt{infra\_73\_tied\_congr}). Tied freeness is invariant under Galois equality of the extension over \texttt{B}.

\textbf{Theorem} (\texttt{infra\_73\_tied\_of\_fixed}). Under the hypotheses displayed in its signature, \texttt{IsTiedFree g p p (Equiv.refl p.idx)}.

\textbf{Theorem} (\texttt{infra\_73\_alt2\_tied}). Let \texttt{q'} be a competitor of \texttt{q} (same \texttt{u}-marginal, different type).

\textbf{Definition} (\texttt{Infra73BlockRestriction}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_73\_uniform\_of\_block}). The untied alternative is ruled out by \texttt{infra\_73\_tied\_of\_isolated}, since the block extension of \texttt{infra\_73\_alt2\_tied} has tied-free \texttt{u}-marginal.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/AltTwoTied.lean}{AEC/Section7/AltTwoTied.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The second alternative from the block restriction}{The second alternative from the block restriction}}\label{lean:AEC.Section7.infra_73s_alt2_of_block}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.AltTwoTied} (sections/07-isolation.tex, lines 182--186).}\par\smallskip

- note: piece of \texttt{infra\_73s\_alt2\_exists}; port of \texttt{infra\_73\_alt2\_tied} (AltTwoTied.lean). The block restriction is the arrow g: A → A (A\_\textasteriskcentered{} ≤ A composed with f: A\_\textasteriskcentered{} ≃ A); B := A, f := g, q\_B := q\textasciicircum{}1. Uses \texttt{infra\_73s\_restrict\_fixed}, \texttt{infra\_73s\_tied\_of\_fixed} (for q and for its marginal p), Galois transitivity (\texttt{infra\_79s\_galois\_trans}), the congruence \texttt{infra\_79s\_tiedFreeMixed\_right\_congr} and the uniqueness half of Theorem 6.10 (\texttt{infra\_610s\_unique}).

\textbf{Definition} (\texttt{infra\_73s\_marginalSeq}). The \texttt{u}-copies of an approximation list approximate the \texttt{u}-marginal (any scheme; port of \texttt{ApproximationSequence.marginalSeq}, Lemma 6.9 (S3) \texttt{ApproximationSequence.subtuple\_uniform}).

\textbf{Theorem} (\texttt{infra\_73s\_sgt\_reindex}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType t1 t2 (e1.trans k) (e2.trans k)}.

\textbf{Theorem} (\texttt{infra\_73s\_sgt\_symm}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType t2 t1 e2 e1}.

\textbf{Theorem} (\texttt{infra\_73s\_sgt\_congr\_right}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType t1 t2 e1 e2'}.

\textbf{Theorem} (\texttt{infra\_73s\_alt2\_of\_block}). Under the hypotheses displayed in its signature, \texttt{∃ c : Cardinal.\{u\} → Cardinal.\{u\}, ∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) \{A : W.Object μ hμ\} (q : TupleOver K S W hμ A) \{uIdx cIdx : Type u\} …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_73s_alt2_of_block.lean}{AEC/Section7/infra\_73s\_alt2\_of\_block.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Proposition 7.3 — isolation bound}{Proposition 7.3 isolation bound}}\label{lean:AEC.Section7.IsolationBound}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 188--191 --- proof of Proposition 7.3}
Choose $h(\sigma)$ to bound the size of $Z_0$ for these uniform choices.
Lemma~7.2 excludes the second alternative when $q$
is isolated, even if an initially given isolating fragment was larger.
This proves both exclusivity and the asserted uniform bound.
\end{sourcequote}

Path A close for \texttt{SingleModelData}: scheme-only \texttt{h(σ)} and the dichotomy — isolating fragment of size \texttt{≤ h(σ)}, or a same-level extension with free \texttt{u}-marginal and \texttt{¬ IsTiedFree}. At recursion-closed levels the untied \texttt{IsFreeLift} majority witness does not mention the tuple values (\texttt{infra\_73\_ext\_isFreeLift});

The untied \texttt{IsFreeLift} marginal is not enough (it follows from \texttt{hExt} alone, and a realized forking extension refutes that form). Tied-free extensions are unique (\texttt{infra\_73\_tied\_unique}), which gives over-\texttt{B} isolation \texttt{infra\_72\_over\_B\_isolation}.

Uniform shrink \texttt{infra\_73\_uniform\_of\_isolated} is proved conditional on \texttt{hFreeTied}: the alt-2 extensions must have tied-free \texttt{u}-marginal, which \texttt{infra\_73\_alt2} does not provide.

\textbf{Definition} (\texttt{infra\_73\_chi}). A construction producing a term of \texttt{Cardinal.\{u\}}.

\textbf{Definition} (\texttt{infra\_73\_h}). \texttt{h(σ)} dominates the approximation-family enumeration used as \texttt{Z₀}.

\textbf{Definition} (\texttt{infra\_73\_tailSet}). A construction producing a term of \texttt{Set Cardinal.\{u\}}.

\textbf{Theorem} (\texttt{infra\_73\_tail}). Under the hypotheses displayed in its signature, \texttt{Tail P.eligible (infra\_73\_tailSet P σ)}.

\textbf{Theorem} (\texttt{infra\_73\_tail\_rec}). Under the hypotheses displayed in its signature, \texttt{μ ∈ recursionClosedLevels P σ}.

\textbf{Theorem} (\texttt{infra\_73\_tail\_succ}). Under the hypotheses displayed in its signature, \texttt{Order.succ σ ≤ μ}.

\textbf{Theorem} (\texttt{infra\_73\_h\_lt}). Under the hypotheses displayed in its signature, \texttt{infra\_73\_h P σ < μ}.

\textbf{Definition} (\texttt{infra\_73\_isMove}). A parameter list \texttt{Z} in \texttt{B} is a sequence-move of \texttt{Z₀} in \texttt{A} when every copy of the approximation family keeps its diagram.

\textbf{Definition} (\texttt{IsTiedFree}). The moved list \texttt{pushParams f Z₀} is what an extension automatically matches; the clause here is the original query \texttt{Z}.

\texttt{SameDiagramAt} does not concatenate. A \texttt{DiagramEq} is one strong map of the hulls matching that list (\texttt{SameStrongClass}), and \texttt{preserves\_atomic} sees equalities only inside the list. Separate equalities of a head and a tail therefore do not yield the joint, so \texttt{DiagramEq (Sum.elim xs xs') (Sum.elim ys ys')} is not available from \texttt{DiagramEq xs ys} and \texttt{DiagramEq xs' ys'}. The gap in \texttt{IsTiedFree} is exactly that joint: \texttt{hExt} matches \texttt{typeJoint q Z₀} with \texttt{anchored (pushParams f Z₀)}, while a sequence-move only identifies the parameter lists \texttt{Z₀} and \texttt{Z}.

\textbf{Theorem} (\texttt{infra\_73\_ext\_isFreeLift}). Under the hypotheses displayed in its signature, \texttt{IsFreeLift q qB f hf eB}.

\textbf{Theorem} (\texttt{infra\_73\_competitor}). Under the hypotheses displayed in its signature, \texttt{∃ (q' : TupleOver K oneVertexShape P.scheme hμ A) (e' : q'.idx ≃ uIdx ⊕ cIdx), q'.ν = μ ∧ SameGaloisType (q.marginal e) (q'.marginal e') (Equiv.refl uIdx) (Equiv.refl …}.

\textbf{Theorem} (\texttt{infra\_73\_sequence\_rec}). Under the hypotheses displayed in its signature, \texttt{∃ seq : ApproximationSequence q, seq.τ = max σ (infra\_73\_chi P σ) ∧ \#(seq.κIndex) = infra\_73\_h P σ ∧ P.g σ + ls K ≤ seq.τ ∧ seq.τ + ℵ₀ < \#(seq.κIndex)}.

\textbf{Theorem} (\texttt{infra\_73\_sequence}). Under the hypotheses displayed in its signature, \texttt{∃ seq : ApproximationSequence q, seq.τ = max σ (infra\_73\_chi P σ) ∧ \#(seq.κIndex) = infra\_73\_h P σ ∧ P.g σ + ls K ≤ seq.τ ∧ seq.τ + ℵ₀ < \#(seq.κIndex)}.

\textbf{Definition} (\texttt{infra\_73\_family}). The family enumeration, used as the uniform candidate fragment.

\textbf{Theorem} (\texttt{infra\_73\_family\_card}). Under the hypotheses displayed in its signature, \texttt{\#(seq.κIndex × q.idx) ≤ infra\_73\_h P σ}.

\textbf{Theorem} (\texttt{infra\_73\_sgt\_restrict\_refl}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType t1 t2 e (Equiv.refl t2.idx)}.

\textbf{Theorem} (\texttt{infra\_73\_sgt\_common}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType q q' e e'}.

\textbf{Theorem} (\texttt{infra\_73\_differing\_test}). Under the hypotheses displayed in its signature, \texttt{∃ (β : Type u) (Z : β → Occurrence K oneVertexShape (P.scheme.asSystem hμ A)), \#β ≤ P.g σ + ls K ∧ ¬ P.scheme.DiagramEq (X := q.host) (Y := q'.host) (alignJoint e …}.

\textbf{Theorem} (\texttt{infra\_73\_alt2}). Under the hypotheses displayed in its signature, \texttt{∃ (B : P.scheme.Object μ hμ) (f : SystemArrow K oneVertexShape (P.scheme.asSystem hμ A) (P.scheme.asSystem hμ B)) (hf : P.scheme.permitted (X := A) (Y := B) f) (qB : …}.

\textbf{Theorem} (\texttt{infra\_73\_moves\_agree}). Under the hypotheses displayed in its signature, \texttt{P.scheme.DiagramEq (X := q.host) (Y := q.host) (typeJoint (p := q) Z0) (typeJoint (p := q) Z1)}.

\textbf{Theorem} (\texttt{infra\_73\_diagramEq\_of\_eq}). Transport a \texttt{DiagramEq} along pointwise equalities of both lists.

\textbf{Theorem} (\texttt{infra\_73\_move\_iso}). Under the hypotheses displayed in its signature, \texttt{∃ (Z' : ι → Occurrence K oneVertexShape (P.scheme.asSystem hμ A)) (ψ : SystemArrow K oneVertexShape (P.scheme.asSystem hμ A) (P.scheme.asSystem hμ B)), …}.

\textbf{Theorem} (\texttt{infra\_73\_tied\_answer}). Under the hypotheses displayed in its signature, \texttt{P.scheme.DiagramEq (X := q.host) (Y := qB.host) (typeJoint (p := q) Z0) (infra\_612\_anchored eB qB.incl qB.val Z)}.

\textbf{Theorem} (\texttt{infra\_73\_tied\_of\_isolated}). Under the hypotheses displayed in its signature, \texttt{IsTiedFree f q qB eB}.

\textbf{Theorem} (\texttt{infra\_73\_sgt\_equiv\_trans}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType t1 t2 (e1.trans g) (e2.trans g)}.

\textbf{Theorem} (\texttt{infra\_73\_sgt\_uncommon}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType q q' (e.trans e'.symm) (Equiv.refl q'.idx)}.

\textbf{Theorem} (\texttt{infra\_73\_tied\_move}). Every bounded query from \texttt{B} is a sequence-move of a query from \texttt{A}, for some long approximation sequence of \texttt{p}.

\textbf{Theorem} (\texttt{infra\_73\_tied\_unique}). Two tied-free extensions of \texttt{p} over \texttt{B} have the same Galois type over \texttt{B}.

\textbf{Theorem} (\texttt{infra\_73\_ext\_align}). \texttt{hExt} read on any bounded parameter list of \texttt{A}, aligned along \texttt{e}.

\textbf{Theorem} (\texttt{infra\_72\_over\_B\_isolation}). Under the hypotheses displayed in its signature, \texttt{IsIsolatingFragment qB (eB.symm.trans e) (pushParams f W)}.

\textbf{Theorem} (\texttt{infra\_72\_over\_B\_isRelativelyIsolated}). Over-\texttt{B} relative isolation of a tied-free extension of a relatively isolated type.

\textbf{Theorem} (\texttt{infra\_72\_lemma\_tied}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hT : Tail P.eligible T, ∀ μ (hμ : μ ∈ T) (A : P.scheme.Object μ (Tail.mem hT hμ)) (q : TupleOver K oneVertexShape P.scheme (Tail.mem hT hμ) A) \{uIdx c0Idx c1Idx : …}.

\textbf{Theorem} (\texttt{infra\_73\_lemma}). Under the hypotheses displayed in its signature, \texttt{∃ h : Cardinal.\{u\} → Cardinal.\{u\}, ∃ T, ∃ hT : Tail P.eligible T, ∀ μ (hμ : μ ∈ T) (A : P.scheme.Object μ (Tail.mem hT hμ)) (q : TupleOver K oneVertexShape P.scheme …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/IsolationBound.lean}{AEC/Section7/IsolationBound.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Exclusivity: a relatively isolated type is not in the second alternative}{Exclusivity: a relatively isolated type is not in the second alternative}}\label{lean:AEC.Section7.infra_73s_exclusive}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.IsolationBound} (sections/07-isolation.tex, lines 188--191).}\par\smallskip

This module establishes the following: exclusivity: a relatively isolated type is not in the second alternative.

\textbf{Theorem} (\texttt{infra\_73s\_exclusive}). An isolating fragment of any bounded size excludes the second alternative.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_73s_exclusive.lean}{AEC/Section7/infra\_73s\_exclusive.lean}}\par\smallskip

\subsection{\texorpdfstring{Primeness and descent of isolation}{Primeness and descent of isolation}}\label{sub:7.2}

\subsubsection{\texorpdfstring{View a list of occurrences in \texttt{Y} as a tuple over \texttt{X} along an arrow \texttt{X → Y}}{View a list of occurrences in Y as a tuple over X along an arrow X Y}}\label{lean:AEC.Section7.AllDominated}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 197--200 --- Definition 7.4}
\textbf{Definition 7.4}.\enspace Let $X\leq Y$ be same-level objects and let $b$ be a bounded tuple in
$Y$. We say that $Y$ is \emph{all-dominated over $X+b$} if, for every
bounded tuple $c$ from $Y$, the type $\tp(b,c/X)$ is isolated relative
to $b$.
\end{sourcequote}

\textbf{Definition} (\texttt{asTuple}). View a list of occurrences in \texttt{Y} as a tuple over \texttt{X} along an arrow \texttt{X → Y}.

\textbf{Definition} (\texttt{AllDominated}). \texttt{Y} is all-dominated over \texttt{X + b} when, for every bounded tuple \texttt{c} from \texttt{Y}, \texttt{tp(b, c/X)} is isolated relative to \texttt{b}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/AllDominated.lean}{AEC/Section7/AllDominated.lean}}\par\smallskip

\subsubsection{\texorpdfstring{All-domination over \texttt{X + b} depends only on the list \texttt{b}, not on how it is indexed}{All-domination over X + b depends only on the list b, not on how it is indexed}}\label{lean:AEC.Section7.infra_74_alldom_reindex}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.AllDominated} (sections/07-isolation.tex, lines 197--200).}\par\smallskip

This module establishes the following: all-domination over \texttt{X + b} depends only on the list \texttt{b}, not on how it is indexed.

\textbf{Theorem} (\texttt{infra\_74\_alldom\_reindex}). All-domination is invariant under reindexing the dominating list along a bijection.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_74_alldom_reindex.lean}{AEC/Section7/infra\_74\_alldom\_reindex.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 203--205}
The quantifier over all bounded tuples is part of this definition. It is
not enough to verify isolation for individual entries, or for the tuples
in one chosen countable exhaustion of $Y$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Proposition 7.5 for a general ordinary working scheme — proof leaves}{Proposition 7.5 for a general ordinary working scheme proof leaves}}\label{lean:AEC.Section7.GeneralPrimeness}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 208--209 --- Proposition 7.5}
\textbf{Proposition 7.5}.\enspace Let $Y$ be all-dominated over $X+b$ at a sufficiently closed eligible
level $\mu$.
\end{sourcequote}

\texttt{general\_75\_closed\_tail} — one sufficiently closed eligible tail inside \texttt{T5}. \textasteriskcentered{} \texttt{general\_75\_place} — one saturation / isolation step of the ω-exhaustion (clause 1 proof). \textasteriskcentered{} \texttt{general\_75\_embed} — clause 1 (incl. prescribed bounded match rider) on a given closed tail. \textasteriskcentered{} \texttt{general\_75\_iso} — clause 2 back-and-forth (incl. prescribed match rider) on that tail. \textasteriskcentered{} \texttt{general\_75\_product\_free} — clause 3 via Lemma 7.2 / testing on that tail.

\texttt{general\_75\_place}, \texttt{general\_75\_embed}, and \texttt{general\_75\_iso} are \textbf{same-level} (ν = μ): ports of \texttt{infra\_75\_place} / \texttt{infra\_75\_embed} / \texttt{infra\_75\_iso} on Path-A packaging \texttt{W = C.P.scheme} (\texttt{oneVertexShape}), with objects and arrows read on \texttt{C.P.scheme}. The prescribed bounded-tuple riders use \texttt{AllDominated.append} and the basic embed / iso steps on \texttt{seqJoint b x}.

\textbf{Theorem} (\texttt{oneVertex\_mapOcc\_eq\_of\_onVertex\_snd}). Under the hypotheses displayed in its signature, \texttt{f.mapOcc o = o'}.

\textbf{Theorem} (\texttt{general\_75\_closed\_tail}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ \_hT : Tail W.eligible T, T ⊆ T5}.

\textbf{Theorem} (\texttt{general\_75\_place}). \textbf{Leaf: one place/saturation step} (same level ν = μ).

\textbf{Theorem} (\texttt{general\_75\_embed}). \textbf{Leaf: clause 1} (same level ν = μ).

\textbf{Theorem} (\texttt{general\_75\_iso}). \textbf{Leaf: clause 2} (same level ν = μ).

\textbf{Theorem} (\texttt{general\_75\_product\_free}). \textbf{Leaf: clause 3} (same level ν = μ). Path-A packaging \texttt{W = C.P.scheme} at a level closed for \texttt{infra\_75\_wide P σ}; proved by \texttt{infra\_75\_product\_free\_level} (Path-A \texttt{IsProductTied} / \texttt{IsTiedFree}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/GeneralPrimeness.lean}{AEC/Section7/GeneralPrimeness.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Prescribed bounded tuple matches (Proposition 7.5, clauses 1–2)}{Prescribed bounded tuple matches (Proposition 7.5, clauses 12)}}\label{lean:AEC.Section7.PrescribedMatch}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 211--215 --- Proposition 7.5}
(1)\enspace If an extension $N$ of $X$ contains a tuple $b'$ of the same type
over $X$, there is an arrow $Y\longrightarrow N$ over $X$ sending $b$
to $b'$. The target may be at a larger eligible level. A prescribed
bounded tuple match can be retained whenever its joint type with $b$
over $X$ already agrees.
\end{sourcequote}

"A prescribed bounded tuple match can be retained whenever its joint type with \texttt{b} over \texttt{X} already agrees." The key step: an object all-dominated over \texttt{X + b} is all-dominated over \texttt{X + (b, x)} for every bounded \texttt{x} from it (relative isolation of \texttt{(b, x, c)} relative to \texttt{b} implies relative isolation relative to \texttt{(b, x)}).

\textbf{Theorem} (\texttt{AllDominated.append}). All-domination over \texttt{X + b} gives all-domination over \texttt{X + (b, x)} for bounded \texttt{x}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/PrescribedMatch.lean}{AEC/Section7/PrescribedMatch.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Back base}{Back base}}\label{lean:AEC.Section7.infra_75_back_base}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.PrescribedMatch} (sections/07-isolation.tex, lines 211--215).}\par\smallskip

A back step whose new points already lie on the base arrow is the other base arrow.

\textbf{Theorem} (\texttt{infra\_75\_back\_base}). Under the hypotheses displayed in its signature, \texttt{∃ e : κ → Occurrence K S (W.asSystem hμ Y), SameGaloisType (asTuple incl hincl (seqJoint b (seqJoint c e))) (asTuple incl₂ hincl₂ (seqJoint b₂ (seqJoint c₂ d))) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_back_base.lean}{AEC/Section7/infra\_75\_back\_base.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Back pos}{Back pos}}\label{lean:AEC.Section7.infra_75_back_pos}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.PrescribedMatch} (sections/07-isolation.tex, lines 211--215).}\par\smallskip

Extend a matched bounded list by a nonempty bounded list from the second all-dominated object. Points already on the base arrow are copied by the other base arrow. A point outside that image is a separate tip.

\textbf{Theorem} (\texttt{infra\_75\_back\_pos}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hE : EligibleSubclass R T, ∀ μ (hμ : μ ∈ T) \{X Y Y₂ : W.Object μ ((EligibleSubclass.trans hE hR).1 hμ)\} (incl : SystemArrow K S (W.asSystem \_ X) (W.asSystem \_ Y)) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_back_pos.lean}{AEC/Section7/infra\_75\_back\_pos.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Forth base}{Forth base}}\label{lean:AEC.Section7.infra_75_forth_base}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.PrescribedMatch} (sections/07-isolation.tex, lines 211--215).}\par\smallskip

A forth step whose new points already lie on the base arrow is the other base arrow.

\textbf{Theorem} (\texttt{infra\_75\_forth\_base}). Under the hypotheses displayed in its signature, \texttt{∃ e : κ → Occurrence K S (W.asSystem hμ Y₂), SameGaloisType (asTuple incl hincl (seqJoint b (seqJoint c d))) (asTuple incl₂ hincl₂ (seqJoint b₂ (seqJoint c₂ e))) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_forth_base.lean}{AEC/Section7/infra\_75\_forth\_base.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Forth pos}{Forth pos}}\label{lean:AEC.Section7.infra_75_forth_pos}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.PrescribedMatch} (sections/07-isolation.tex, lines 211--215).}\par\smallskip

Extend a matched bounded list by a nonempty bounded list from the first all-dominated object. Points already on the base arrow are copied by the other base arrow. A point outside that image is a separate tip.

\textbf{Theorem} (\texttt{infra\_75\_forth\_pos}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hE : EligibleSubclass R T, ∀ μ (hμ : μ ∈ T) \{X Y Y₂ : W.Object μ ((EligibleSubclass.trans hE hR).1 hμ)\} (incl : SystemArrow K S (W.asSystem \_ X) (W.asSystem \_ Y)) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_forth_pos.lean}{AEC/Section7/infra\_75\_forth\_pos.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The type of b' over X is computed in the section}{The type of b' over X is computed in the section}}\label{lean:AEC.Section7.infra_75s_embed_down}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.PrescribedMatch} (sections/07-isolation.tex, lines 211--215).}\par\smallskip

- note: piece of \texttt{general\_proposition\_7\_5\_scheme\_embed}.

\textbf{Theorem} (\texttt{infra\_75s\_embed\_down}). The type over \texttt{X} of a tuple of \texttt{N} is the type of its preimage in a section \texttt{N0 → N} through which the base arrow factors.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75s_embed_down.lean}{AEC/Section7/infra\_75s\_embed\_down.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Proposition 7.5 — primeness of all-dominated objects}{Proposition 7.5 primeness of all-dominated objects}}\label{lean:AEC.Section7.Primness}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 216--218 --- Proposition 7.5}
(2)\enspace Two all-dominated objects over the same data $X+b$ are isomorphic
over those data. The isomorphism may retain a prescribed bounded tuple
match of the kind just described.
\end{sourcequote}

Path A close for \texttt{SingleModelData}: same-level clause 1 (embedding over \texttt{X} sending \texttt{b} to \texttt{b'}) and clause 2 (structural isomorphism of two all-dominated objects).

\textbf{Definition} (\texttt{infra\_75\_tailSet}). A construction producing a term of \texttt{Set Cardinal.\{u\}}.

\textbf{Theorem} (\texttt{infra\_75\_tail}). Under the hypotheses displayed in its signature, \texttt{Tail P.eligible (infra\_75\_tailSet P σ)}.

\textbf{Theorem} (\texttt{infra\_75\_add2\_lt}). Under the hypotheses displayed in its signature, \texttt{a + b < μ}.

\textbf{Theorem} (\texttt{infra\_75\_refl\_coe}). Under the hypotheses displayed in its signature, \texttt{(Equiv.refl α) x = x}.

\textbf{Theorem} (\texttt{infra\_75\_sum\_lt}). Under the hypotheses displayed in its signature, \texttt{\#(α ⊕ β) < μ}.

\textbf{Theorem} (\texttt{infra\_75\_onVertex\_eq\_unit}). Under the hypotheses displayed in its signature, \texttt{f.onVertex v x = f.onVertex PUnit.unit x}.

\textbf{Theorem} (\texttt{infra\_75\_push\_unit}). Push a carrier through the unique vertex map.

\textbf{Theorem} (\texttt{infra\_75\_galois\_symm}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType t2 t1 e2 e1}.

\textbf{Theorem} (\texttt{infra\_75\_galois\_image}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType (asTuple incl hincl (seqJoint b (fun k => Y.occ (s k)))) (asTuple f hf (seqJoint b' (fun k => N.occ (t k)))) (Equiv.refl (bIdx ⊕ δ)) (Equiv.refl (bIdx ⊕ …}.

\textbf{Theorem} (\texttt{infra\_75\_galois\_pad\_empty}). A Galois match of \texttt{b} is a Galois match of \texttt{b} padded by the empty index.

\textbf{Theorem} (\texttt{infra\_75\_append\_base}). Appending base parameters, with the prescribed images under the two base arrows, preserves the Galois type (the same amalgam identifies the new coordinates by commutation).

\textbf{Theorem} (\texttt{infra\_75\_preserves\_eq}). Equal coordinates of a Galois match have equal images.

\textbf{Theorem} (\texttt{infra\_75\_fixes\_carrier}). A coordinate equal to a base parameter is sent to the image of that parameter.

\textbf{Theorem} (\texttt{infra\_75\_cd\_of\_hits}). Under the hypotheses displayed in its signature, \texttt{CommonDomain K.τ (Set.range fun i => (ys i, ns i))}.

\textbf{Theorem} (\texttt{infra\_75\_place}). Realize a bounded list \texttt{s} from \texttt{Y} inside \texttt{N}, extending a Galois match of \texttt{b + c} and using relative isolation of \texttt{b + s}. The common hull is the saturation step: its second leg lands in \texttt{N}.

\textbf{Theorem} (\texttt{infra\_75\_tower\_step}). Under the hypotheses displayed in its signature, \texttt{∃ h' : Language.Embedding K.τ M'.carrier N.model.carrier, K.Strong h' ∧ SameGaloisType (asTuple incl hincl (seqJoint b (fun x => Y.occ (j' x)))) (asTuple f hf (seqJoint …}.

\textbf{Theorem} (\texttt{infra\_75\_stage0}). Under the hypotheses displayed in its signature, \texttt{∃ h : Language.Embedding K.τ M.carrier N.model.carrier, K.Strong h ∧ SameGaloisType (asTuple incl hincl (seqJoint b (fun x => Y.occ (j x)))) (asTuple f hf (seqJoint b' …}.

\textbf{Theorem} (\texttt{infra\_75\_embed}). Under the hypotheses displayed in its signature, \texttt{∃ g : SystemArrow K oneVertexShape (P.scheme.asSystem hμ Y) (P.scheme.asSystem hμ N), P.scheme.permitted (X := Y) (Y := N) g ∧ SystemArrow.comp incl g = f ∧ ∀ i, …}.

\textbf{Theorem} (\texttt{infra\_75\_extend\_list}). Under the hypotheses displayed in its signature, \texttt{∃ s' : (γ ⊕ δ) → N.model.carrier, SameGaloisType (asTuple incl hincl (seqJoint b (fun t : γ ⊕ δ => Y.occ (Sum.elim c s t)))) (asTuple f hf (seqJoint b' (fun t : γ ⊕ δ => …}.

\textbf{Structure} (\texttt{Infra75Enum}). The data packaged in its fields, as displayed in the listing.

\textbf{Theorem} (\texttt{infra\_75\_baf\_step}). Under the hypotheses displayed in its signature, \texttt{∃ st' : Infra75Enum P hμ X Y Y₂ incl hincl incl₂ hincl₂ bIdx b b₂, ∃ θ : bIdx ⊕ st.γ → bIdx ⊕ st'.γ, (∀ i, (seqJoint b (fun j => Y.occ (st'.c j)) (θ i)).2 = (seqJoint b …}.

\textbf{Theorem} (\texttt{infra\_75\_iso}). Under the hypotheses displayed in its signature, \texttt{∃ φ : SystemArrow K oneVertexShape (P.scheme.asSystem hμ Y) (P.scheme.asSystem hμ Y₂), P.scheme.IsStructIso (X := Y) (Y := Y₂) φ ∧ SystemArrow.comp incl φ = incl₂ ∧ ∀ i, …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/Primness.lean}{AEC/Section7/Primness.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Match chain}{Match chain}}\label{lean:AEC.Section7.infra_75_match_chain}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Primness} (sections/07-isolation.tex, lines 216--218).}\par\smallskip

A Galois-matched schedule covers both objects, the base arrow, and the bounded data, and its one-step arrow images make the union a covered chain.

\textbf{Theorem} (\texttt{infra\_75\_match\_chain}). Under the hypotheses displayed in its signature, \texttt{Nonempty (CoveredChain W (hμ := EligibleSubclass.mem\_source hT hμT) incl incl₂ b b₂)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_match_chain.lean}{AEC/Section7/infra\_75\_match\_chain.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Proposition 7.5(3), actual-coupling level form}{Proposition 7.5(3), actual-coupling level form}}\label{lean:AEC.Section7.ProductFreeLevel}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 219--220 --- Proposition 7.5}
(3)\enspace In an actual coupling, if a bounded tuple $x$ has product with
$b$ over $X$, then $\tp(x/Y)$ is free from $X$.
\end{sourcequote}

\texttt{infra\_75\_product\_free\_level\_statement} is the narrowed form used by Lemma 7.11's successor step: the coupling is actual (\texttt{x.ν = μ}), so \texttt{x}, the copy of \texttt{b} and their joint are all hosted at the level \texttt{μ} of \texttt{X}, and the 6.12 product facts needed are exactly the proved level-joint cases (\texttt{infra\_612\_tied\_symm\_level\_joints}, \texttt{infra\_612\_tied\_finite\_proj\_level}, \texttt{infra\_612\_tied\_base\_change\_level\_joints}).

\textbf{Definition} (\texttt{infra\_75\_markOver}). The marks \texttt{b ⊆ Y}, read as a tuple over \texttt{X} hosted with \texttt{x}.

\textbf{Definition} (\texttt{infra\_75\_jointOver}). The joint \texttt{(x, b)} over \texttt{X}.

\textbf{Definition} (\texttt{infra\_75\_wide}). The arity \texttt{σ + (g(σ) + LS(K))}: bounded tests of size \texttt{≤ g(σ) + LS(K)} together with the marks.

\textbf{Definition} (\texttt{infra\_75\_product\_free\_level\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_75\_tiedFree\_of\_tests}). \textbf{Testing theorem for tied freeness.} If \texttt{q} over \texttt{B} agrees with the tied free lift \texttt{qB} of \texttt{q ↾ A} on every bounded test \texttt{Z ⊆ B} of size \texttt{≤ g(σ) + LS(K)}, then \texttt{q} is tied-free from \texttt{A} (Theorem 6.6 testing via \texttt{infra\_73\_differing\_test}, then the free lift's answers carried to \texttt{q}, as in \texttt{infra\_78\_tiedFree\_of\_upTo}).

\textbf{Definition} (\texttt{infra\_75\_free\_eval\_level\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_75\_product\_free\_level\_of\_eval}). Under the hypotheses displayed in its signature, \texttt{infra\_75\_product\_free\_level\_statement P}.

\textbf{Definition} (\texttt{infra\_75\_markTestOver}). The marks \texttt{b} together with a test \texttt{Z ⊆ Y}, read over \texttt{X} hosted with \texttt{x}.

\textbf{Definition} (\texttt{infra\_75\_jointTestOver}). The joint \texttt{(x, b, Z)} over \texttt{X}.

\textbf{Definition} (\texttt{infra\_75\_levelHyps}). The common hypotheses of the level form of Proposition 7.5(3), with a conclusion \texttt{C}.

\textbf{Definition} (\texttt{infra\_75\_eval\_product\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{infra\_75\_eval\_project\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_75\_eval\_one}). \textbf{Free evaluation from one product (proved).} If \texttt{x} has the tied product over \texttt{X} with marks \texttt{c ⊆ Y} (level joints), then on every sublist of \texttt{c} \texttt{x} answers as any tied free lift of \texttt{x ↾ X}. Symmetry of the level-joint product (\texttt{infra\_612\_tied\_symm\_level\_joints}, at the wider arity \texttt{σ'}) makes \texttt{x} the free side; the free lift \texttt{y} of \texttt{x ↾ X} into the host of \texttt{x} and the given lift \texttt{qB} answer the test alike on one sequence-move (\texttt{infra\_78\_move\_query\_mixed}); the sublist is read off by restriction (\texttt{infra\_73\_scheme\_comp}), so no projection lemma is needed.

\textbf{Theorem} (\texttt{infra\_75\_tiedFree\_base\_congr}). Tied freeness depends on the base tuple only through its bounded diagrams.

\textbf{Theorem} (\texttt{infra\_75\_tiedFree\_target\_push}). Tied freeness survives pushing the free lift's host forward along a permitted arrow.

\textbf{Theorem} (\texttt{infra\_75\_product\_extend}). \texttt{x ⊗ b} is re-realized with \texttt{x} itself and a tied free lift \texttt{y\_b} of \texttt{b} into the host of \texttt{x} (\texttt{infra\_612\_tied\_indep\_level\_joints}), and the two level-\texttt{μ} joints are amalgamated at level \texttt{μ} (\texttt{infra\_78\_same\_level\_type\_amalgam}). Carrying \texttt{c} along gives an extension of \texttt{tp(b, c / X)} over the host of \texttt{x} whose \texttt{b}-marginal is \texttt{y\_b}, tied free; since \texttt{tp(b, c / X)} is isolated relative to \texttt{b} (all-domination), Lemma 7.2 (\texttt{infra\_73\_tied\_of\_isolated}) makes the whole extension tied free, which is the product \texttt{x ⊗ (b, c)} (paper: "Hence \texttt{x} and \texttt{(b, c)} have product over \texttt{X}").

\textbf{Theorem} (\texttt{infra\_75\_eval\_product}). Under the hypotheses displayed in its signature, \texttt{infra\_75\_eval\_product\_statement P}.

\textbf{Theorem} (\texttt{infra\_75\_eval\_project}). Under the hypotheses displayed in its signature, \texttt{infra\_75\_eval\_project\_statement P}.

\textbf{Theorem} (\texttt{infra\_75\_free\_eval\_of\_parts}). \textbf{Free evaluation from its two steps} (\texttt{infra\_75\_free\_eval\_level} split, glue).

\textbf{Theorem} (\texttt{infra\_75\_free\_eval\_level}). \textbf{Free evaluation on bounded tests (proved).}

\textbf{Theorem} (\texttt{infra\_75\_product\_free\_level}). Under the hypotheses displayed in its signature, \texttt{infra\_75\_product\_free\_level\_statement P}.

\textbf{Theorem} (\texttt{proposition\_7\_5\_product\_free}). In an actual coupling, if a bounded tuple x has product with b over X, then tp(x/Y) is free from X." Packaged as the other Section 7 statements: for bounded arity \texttt{σ}, a tail of sufficiently closed levels (closed at \texttt{σ} and at the test arity \texttt{infra\_75\_wide P σ}, which depends only on \texttt{σ}); the coupling is actual (\texttt{x.ν = μ}, \texttt{x} in \texttt{Y}'s level; Cor 6.7); products and freeness are the tied notions. Proved from \texttt{infra\_75\_product\_free\_level}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/ProductFreeLevel.lean}{AEC/Section7/ProductFreeLevel.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Proposition 7.5 (3) for every working scheme}{Proposition 7.5 (3) for every working scheme}}\label{lean:AEC.Section7.general_proposition_7_5_scheme_product_free}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.ProductFreeLevel} (sections/07-isolation.tex, lines 219--220).}\par\smallskip

- note: general-scheme form of \texttt{general\_75\_product\_free} (single-model). "Sufficiently closed" is an eligible subclass of the Convention 5.3 class \texttt{T5}.

\textbf{Theorem} (\texttt{general\_proposition\_7\_5\_scheme\_product\_free}). If \texttt{Y} is all-dominated over \texttt{X + b} and, in an actual coupling (a tuple \texttt{x} hosted at the level of \texttt{Y}), the bounded \texttt{x} has the (tied) product with \texttt{b} over \texttt{X}, then \texttt{tp(x/Y)} is tied free from \texttt{X}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/general_proposition_7_5_scheme_product_free.lean}{AEC/Section7/general\_proposition\_7\_5\_scheme\_product\_free.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For an arbitrary working scheme}{For an arbitrary working scheme}}\label{lean:AEC.Section7.infra_75_iso_arbitrary}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.ProductFreeLevel} (sections/07-isolation.tex, lines 219--220).}\par\smallskip

Proposition 7.5(2) for an arbitrary working scheme. Section 8 packaging (\texttt{StationaryPrescription}, \texttt{Section8Arrows}) is not part of this statement.

\textbf{Theorem} (\texttt{infra\_75\_iso\_arbitrary}). for an arbitrary working scheme.

Let \texttt{Y} be all-dominated over \texttt{X + b} at a sufficiently closed eligible level \texttt{μ}. Two all-dominated objects over the same data are isomorphic over those data, and the isomorphism may retain a prescribed bounded tuple match.

The isomorphism test is needed only for a bijection over the common base. The first conjunct retains the mark; the second retains the extra match (\texttt{seqJoint}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_iso_arbitrary.lean}{AEC/Section7/infra\_75\_iso\_arbitrary.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Cast an edge across an equality of its source vertex}{Cast an edge across an equality of its source vertex}}\label{lean:AEC.Section7.infra_75_match_schedule}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 225--229 --- proof of Proposition 7.5}
\emph{Proof.}\enspace Choose increasing bounded lists $c_n$, $n<\omega$, exhausting $Y$;
include $b$, the prescribed initial data, and exhaustions of every vertex
by smaller strong submodels. Suppose the image of $c_n$ has already been
chosen with the correct full type over $X$. Let $Z_{n+1}\subseteq X$
isolate $\tp(b,c_{n+1}/X)$.
\end{sourcequote}

Choose increasing bounded lists cₙ, n < ω, exhausting the two objects; include b, the prescribed initial data, and exhaustions of every vertex by smaller strong submodels. The construction therefore continues in both directions and its union is an onto structural isomorphism.

\textbf{Theorem} (\texttt{edge\_cast}). Cast an edge across an equality of its source vertex.

\textbf{Theorem} (\texttt{edge\_cast₂}). Cast an edge on the second object across the vertex identification and the target vertex.

\textbf{Structure} (\texttt{ScheduleRow}). One finite stage of a match schedule.

\textbf{Structure} (\texttt{StageStep}). What one stage adds to the previous list.

\textbf{Theorem} (\texttt{infra\_75\_match\_schedule}). Under the hypotheses displayed in its signature, \texttt{Nonempty (MatchSchedule W incl hincl incl₂ hincl₂ b b₂)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_match_schedule.lean}{AEC/Section7/infra\_75\_match\_schedule.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The exhausting lists and the union-to-arrow criterion}{The exhausting lists and the union-to-arrow criterion}}\label{lean:AEC.Section7.infra_75s_es_lists}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_75_match_schedule} (sections/07-isolation.tex, lines 225--229).}\par\smallskip

- note: piece of \texttt{infra\_75s\_embed\_same}.

\textbf{Theorem} (\texttt{infra\_75s\_stage\_card}). Finitely many vertices: stages of size \texttt{< µ} at each vertex give a joint stage of size \texttt{< µ}.

\textbf{Theorem} (\texttt{infra\_75s\_occ\_snd}). Equal occurrences at one vertex have equal entries.

\textbf{Theorem} (\texttt{infra\_75s\_es\_lists}). At closed levels, every \texttt{Y} over \texttt{X} has increasing bounded lists \texttt{c\_n} (\texttt{n < ω}) exhausting \texttt{Y} (chosen to contain exhaustions of every vertex by smaller strong submodels) such that any compatible family of images \texttt{d\_n} in a level-\texttt{μ} extension \texttt{N} of \texttt{X}, each with "the correct full type over X" jointly with \texttt{b ↦ b'}, unions to a permitted arrow \texttt{Y → N} over \texttt{X}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75s_es_lists.lean}{AEC/Section7/infra\_75s\_es\_lists.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The recursive copy construction into a level-μ target}{The recursive copy construction into a level-mu target}}\label{lean:AEC.Section7.infra_75s_embed_same}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_75_match_schedule} (sections/07-isolation.tex, lines 225--229).}\par\smallskip

- note: piece of \texttt{general\_proposition\_7\_5\_scheme\_embed}.

\textbf{Theorem} (\texttt{infra\_75s\_embed\_same}). At closed levels of the tail, an object \texttt{Y} all-dominated over \texttt{X + b} embeds over \texttt{X} into every level-\texttt{μ} extension \texttt{N} of \texttt{X} containing a realization \texttt{b'} of the type of \texttt{b}, sending \texttt{b} to \texttt{b' the source tp(b/X) = tp(b'/X)}, with no intermediate type \texttt{p}; the reduction from a type \texttt{p} at level \texttt{μ} is done (by transitivity at the closed level \texttt{μ}) in \texttt{general\_proposition\_7\_5\_scheme\_embed}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75s_embed_same.lean}{AEC/Section7/infra\_75s\_embed\_same.lean}}\par\smallskip

\subsubsection{\texorpdfstring{O\texttt{ lies in the image of }incl}{O lies in the image of incl}}\label{lean:AEC.Section7.infra_75_base_match}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 229--234 --- proof of Proposition 7.5}
The old image and the source list have the
same diagram over $Z_{n+1}$. Saturation in $N$ extends this bounded match
to $(b,c_{n+1},Z_{n+1})$. Relative isolation makes its full type over $X$
correct. Taking the union gives a map on all of $Y$ fixing $X$: whenever
an entry of $X$ occurs in a list, its equality with the corresponding
parameter is part of its full type.
\end{sourcequote}

The two pushforwards of one tuple from the base have the same Galois type, and a Galois match along a pair of arrows from the base remains a match after those pushforwards are appended.

\textbf{Definition} (\texttt{InBaseImage}). \texttt{o} lies in the image of \texttt{incl}.

\textbf{Theorem} (\texttt{match\_append\_base}). Appending base images inside the second summand, which is how a forth step extends \texttt{b} and \texttt{c}.

\textbf{Theorem} (\texttt{sameGalois\_pad\_empty}). Appending an empty list of points leaves a Galois match unchanged.

\textbf{Theorem} (\texttt{match\_append\_edges}). The one-step images of a matched list under the specified arrows stay matched. The amalgam identifies each pair, and both arrows into the amalgam commute with edges.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_base_match.lean}{AEC/Section7/infra\_75\_base\_match.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Forth empty}{Forth empty}}\label{lean:AEC.Section7.infra_75_forth_empty}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_75_base_match} (sections/07-isolation.tex, lines 229--234).}\par\smallskip

Adding an empty list of points to a matched pair of bounded lists leaves the match unchanged.

\textbf{Theorem} (\texttt{infra\_75\_forth\_empty}). Under the hypotheses displayed in its signature, \texttt{∃ e : κ → Occurrence K S (W.asSystem hμ Y₂), SameGaloisType (asTuple incl hincl (seqJoint b (seqJoint c d))) (asTuple incl₂ hincl₂ (seqJoint b₂ (seqJoint c₂ e))) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_forth_empty.lean}{AEC/Section7/infra\_75\_forth\_empty.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Forth}{Forth}}\label{lean:AEC.Section7.infra_75_forth}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_75_base_match} (sections/07-isolation.tex, lines 229--234).}\par\smallskip

Extend a matched bounded list by a bounded list from the first all-dominated object. An empty list leaves the match unchanged. A nonempty list is a separate tip.

\textbf{Theorem} (\texttt{infra\_75\_forth}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hE : EligibleSubclass R T, ForthStep W T (EligibleSubclass.trans hE hR)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_forth.lean}{AEC/Section7/infra\_75\_forth.lean}}\par\smallskip

\subsubsection{\texorpdfstring{O is the image of a current matched entry under one specified arrow}{O is the image of a current matched entry under one specified arrow}}\label{lean:AEC.Section7.infra_75_local}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_75_base_match} (sections/07-isolation.tex, lines 229--234).}\par\smallskip

A forth step whose new points are one-step edge images of the current matched list is the corresponding edge on the other side of that match.

\textbf{Definition} (\texttt{IsEdgeOfMatch}). \texttt{o} is the image of a current matched entry under one specified arrow.

\textbf{Theorem} (\texttt{sameGalois\_reindex\_tail}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType (asTuple incl hincl (seqJoint b (seqJoint c (f ∘ φ)))) (asTuple incl₂ hincl₂ (seqJoint b₂ (seqJoint c₂ (f₂ ∘ φ)))) (Equiv.refl \_) (Equiv.refl \_)}.

\textbf{Theorem} (\texttt{infra\_75\_forth\_edge}). Under the hypotheses displayed in its signature, \texttt{∃ e : κ → Occurrence K S (W.asSystem hμ Y₂), SameGaloisType (asTuple incl hincl (seqJoint b (seqJoint c d))) (asTuple incl₂ hincl₂ (seqJoint b₂ (seqJoint c₂ e))) …}.

\textbf{Theorem} (\texttt{infra\_75\_back\_edge}). Under the hypotheses displayed in its signature, \texttt{∃ e : κ → Occurrence K S (W.asSystem hμ Y), SameGaloisType (asTuple incl hincl (seqJoint b (seqJoint c e))) (asTuple incl₂ hincl₂ (seqJoint b₂ (seqJoint c₂ d))) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_local.lean}{AEC/Section7/infra\_75\_local.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Forth fresh}{Forth fresh}}\label{lean:AEC.Section7.infra_75_forth_fresh}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_75_base_match} (sections/07-isolation.tex, lines 229--234).}\par\smallskip

Extend a matched bounded list by a nonempty list that is not entirely contained in the image of the base arrow. Edge images of the current match are copied from the other side. A point outside those edges is a separate tip.

\textbf{Theorem} (\texttt{infra\_75\_forth\_fresh}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hE : EligibleSubclass R T, ∀ μ (hμ : μ ∈ T) \{X Y Y₂ : W.Object μ ((EligibleSubclass.trans hE hR).1 hμ)\} (incl : SystemArrow K S (W.asSystem \_ X) (W.asSystem \_ Y)) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_forth_fresh.lean}{AEC/Section7/infra\_75\_forth\_fresh.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A finite chain of specified arrows from \texttt{v} to \texttt{w}}{A finite chain of specified arrows from v to w}}\label{lean:AEC.Section7.infra_75_walk}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_75_base_match} (sections/07-isolation.tex, lines 229--234).}\par\smallskip

Images of a matched list under a finite chain of specified arrows stay matched. Each arrow of the chain commutes with the amalgam, so the whole chain does.

\textbf{Inductive type} (\texttt{ArrowWalk}). A finite chain of specified arrows from \texttt{v} to \texttt{w}.

\textbf{Definition} (\texttt{walkImage}). A construction producing a term of \texttt{ArrowWalk S v w → (Y.obj v).carrier → (Y.obj w).carrier}.

\textbf{Theorem} (\texttt{walkImage\_arrow}). Under the hypotheses displayed in its signature, \texttt{f.onVertex w (walkImage Y p x) = walkImage Z p (f.onVertex v x)}.

\textbf{Definition} (\texttt{IsWalkOfMatch}). \texttt{o} is the image of a current entry under a finite chain of specified arrows.

\textbf{Theorem} (\texttt{onVertex\_cast}). Under the hypotheses displayed in its signature, \texttt{f.onVertex v (cast (congrArg (fun u => (Y.obj u).carrier) hv.symm) z) = cast (congrArg (fun u => (Z.obj u).carrier) hv.symm) (f.onVertex v₂ z)}.

\textbf{Theorem} (\texttt{infra\_75\_forth\_walk}). Under the hypotheses displayed in its signature, \texttt{∃ e : κ → Occurrence K S (W.asSystem hμ Y₂), SameGaloisType (asTuple incl hincl (seqJoint b (seqJoint c d))) (asTuple incl₂ hincl₂ (seqJoint b₂ (seqJoint c₂ e))) …}.

\textbf{Theorem} (\texttt{infra\_75\_back\_walk}). Under the hypotheses displayed in its signature, \texttt{∃ e : κ → Occurrence K S (W.asSystem hμ Y), SameGaloisType (asTuple incl hincl (seqJoint b (seqJoint c e))) (asTuple incl₂ hincl₂ (seqJoint b₂ (seqJoint c₂ d))) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_walk.lean}{AEC/Section7/infra\_75\_walk.lean}}\par\smallskip

\subsubsection{\texorpdfstring{SameGaloisType gives equality of the aligned type-joints over any bounded parameter list}{SameGaloisType gives equality of the aligned type-joints over any bounded parameter list}}\label{lean:AEC.Section7.infra_75_forth_freshpoint}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_75_base_match} (sections/07-isolation.tex, lines 229--234).}\par\smallskip

Extend a matched list by a nonempty list containing a point that lies neither on the base arrow nor on any finite chain of specified arrows from the current match.

\texttt{Y} is all-dominated over \texttt{X + b}, so the joint of \texttt{b} with the new points is isolated relative to \texttt{b}. The current match gives the same diagram for the old points over the isolating parameters. Saturation realizes that extended diagram inside \texttt{Y₂}, and isolation supplies the Galois type.

\textbf{Theorem} (\texttt{diagramEq\_typeJoint\_of\_sameGalois}). \texttt{SameGaloisType} gives equality of the aligned type-joints over any bounded parameter list. A vertex supplies the comparison of host levels with the amalgam (\texttt{vertex\_card}).

\textbf{Theorem} (\texttt{realize\_extension\_in\_object}). A diagram realized in any object, extending a bounded list, is realized inside the object that carries the list. Saturation produces an extension; homogeneity pulls the new points back.

\textbf{Definition} (\texttt{forthFreshAssoc}). Reassociate \texttt{(b ⊕ (ι ⊕ κ)) ⊕ ζ} as \texttt{((b ⊕ ι) ⊕ ζ) ⊕ κ}, so the new points are the last summand.

\textbf{Theorem} (\texttt{infra\_75\_forth\_freshpoint}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hE : EligibleSubclass R T, ∀ μ (hμ : μ ∈ T) \{X Y Y₂ : W.Object μ ((EligibleSubclass.trans hE hR).1 hμ)\} (incl : SystemArrow K S (W.asSystem \_ X) (W.asSystem \_ Y)) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_forth_freshpoint.lean}{AEC/Section7/infra\_75\_forth\_freshpoint.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Appending every one-step edge image keeps the match and the size bound}{Appending every one-step edge image keeps the match and the size bound}}\label{lean:AEC.Section7.infra_75_schedule_step}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_75_base_match} (sections/07-isolation.tex, lines 229--234).}\par\smallskip

One step of a Proposition 7.5(2) schedule: a Galois match of size below the level stays a match, and stays below the level, after the one-step images of its entries under the specified arrows are appended.

\textbf{Theorem} (\texttt{infra\_75\_edge\_index\_small}). Under the hypotheses displayed in its signature, \texttt{let full}.

\textbf{Theorem} (\texttt{infra\_75\_append\_edges}). Appending every one-step edge image keeps the match and the size bound.

\textbf{Theorem} (\texttt{infra\_75\_append\_base\_chunk}). Appending any tuple from the base, pushed along both arrows, keeps the match and the size bound. Old entries stay at \texttt{Sum.inl}.

\textbf{Theorem} (\texttt{infra\_75\_append\_forth}). A forth step appends a chosen bounded list from the first object and returns some matching list on the second. Old entries stay at \texttt{Sum.inl}.

\textbf{Theorem} (\texttt{infra\_75\_append\_back}). A back step appends a chosen bounded list from the second object and returns some matching list on the first. Old entries stay at \texttt{Sum.inl}.

\textbf{Theorem} (\texttt{infra\_75\_occ\_le}). The occurrences in an object of level \texttt{μ} number at most \texttt{μ}.

\textbf{Theorem} (\texttt{occurrence\_edge\_eq}). Equal occurrences have equal images under a specified arrow.

\textbf{Theorem} (\texttt{infra\_75\_exhaust}). A type of cardinality at most \texttt{μ}, with \texttt{cf μ = ℵ₀}, is an increasing union of sets of cardinality below \texttt{μ}.

\textbf{Theorem} (\texttt{infra\_75\_one\_stage}). One schedule stage. The new index is the old one, then the three chunks, then the edge images. \texttt{Sum.inl} four times is the old entry.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_schedule_step.lean}{AEC/Section7/infra\_75\_schedule\_step.lean}}\par\smallskip

\subsubsection{\texorpdfstring{One step of the copy construction}{One step of the copy construction}}\label{lean:AEC.Section7.infra_75s_es_step}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_75_base_match} (sections/07-isolation.tex, lines 229--234).}\par\smallskip

- note: piece of \texttt{infra\_75s\_embed\_same}.

\textbf{Theorem} (\texttt{infra\_75s\_occ\_inj}). Pushing occurrences along an arrow is injective.

\textbf{Theorem} (\texttt{infra\_75s\_dEq\_sub}). A diagram equality restricts along an injective reindexing (a sublist): complete the image to the whole index by its complement and restrict (Definition 5.2(3) reindexing and restriction).

\textbf{Theorem} (\texttt{infra\_75s\_sat\_pull}). \textbf{Saturation pulled back into an object} (Definition 5.2(3), ; as in \texttt{infra\_610s\_move\_mixed}): if a bounded list \texttt{xs} of \texttt{N} has the diagram of \texttt{ys} in \texttt{Y} (same level), any bounded extension of \texttt{ys} in \texttt{Y} is matched by an extension of \texttt{xs} inside \texttt{N}. Saturation realizes the joint diagram over \texttt{xs} in an extension of \texttt{N}; the one-level diagram criterion identifies that extension with \texttt{N} over \texttt{xs}.

\textbf{Theorem} (\texttt{infra\_75s\_es\_step\_iso}). Under the hypotheses displayed in its signature, \texttt{∃ d' : β → Occurrence K S (W.asSystem hμ N), (∀ i, d' (e i) = d i) ∧ SameGaloisType (asTuple f hf (seqJoint b c')) (⟨μ, hμ, N, g, hg, bIdx ⊕ β, seqJoint b' d'⟩ : …}.

\textbf{Theorem} (\texttt{infra\_75s\_es\_step}). At closed levels, if \texttt{Y} is all-dominated over \texttt{X + b} and the image \texttt{d} of a bounded list \texttt{c} in a level-\texttt{μ} extension \texttt{N} has the correct full type over \texttt{X} jointly with \texttt{b ↦ b'}, then \texttt{d} extends to an image \texttt{d'} of any larger bounded list \texttt{c'}, again with the correct full type.

\textbf{Theorem} (\texttt{infra\_75s\_es\_recursion}). Along nested bounded lists \texttt{c n}, each with \texttt{tp(b, c n/X)} isolated relative to \texttt{b}, a realization \texttt{b'} of \texttt{tp(b/X)} in \texttt{N} extends to nested images \texttt{d n} with the correct full types.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75s_es_step.lean}{AEC/Section7/infra\_75s\_es\_step.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The target may be at a larger eligible level: pass to a level-μ section of the target containing the base …}{The target may be at a larger eligible level: pass to a level-mu section of the target containing the base ...}}\label{lean:AEC.Section7.infra_75s_embed_section}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 234--237 --- proof of Proposition 7.5}
The strong-submodel exhaustions and
the map criterion in the working package show that this map is an arrow.
This proves the first assertion, also into a larger target because every
saturation request is bounded at the source level.
\end{sourcequote}

- note: piece of \texttt{general\_proposition\_7\_5\_scheme\_embed}.

\textbf{Theorem} (\texttt{infra\_75s\_embed\_section}). \textbf{Mixed downward section.} A bounded tuple of an extension \texttt{N} of \texttt{X} at a level \texttt{ν ≥ μ} lies in a level-\texttt{μ} object \texttt{N0 → N} through which the base arrow \texttt{X → N} factors.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75s_embed_section.lean}{AEC/Section7/infra\_75s\_embed\_section.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Its embedding into an actual ambient is Proposition 7.5}{Its embedding into an actual ambient is Proposition 7.5}}\label{lean:AEC.Section7.general_proposition_7_5_scheme_embed}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_75s_embed_section} (sections/07-isolation.tex, lines 234--237).}\par\smallskip

- note: cited by Theorem 7.9 . The proved \texttt{general\_proposition\_7\_5} is the Path-A (single-model, ordinary, same-level) packaging; this is the clause for an arbitrary working scheme. Proof : "Choose increasing bounded lists c\_n, n < ω, exhausting Y ... Saturation in N extends this bounded match ... Relative isolation makes its full type over X correct. Taking the union gives a map on all of Y fixing X ... The strong-submodel exhaustions and the map criterion in the working package show that this map is an arrow."

\textbf{Theorem} (\texttt{general\_proposition\_7\_5\_scheme\_embed}). At a sufficiently closed level \texttt{μ}, if \texttt{Y} is all-dominated over \texttt{X + b} with \texttt{b} realizing a bounded \texttt{p}, then for every extension \texttt{N} of \texttt{X} at an eligible \texttt{ν ≥ μ} containing a realization \texttt{b'} of \texttt{p}, there is a permitted arrow \texttt{Y → N} over \texttt{X} sending \texttt{b} to \texttt{b'}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/general_proposition_7_5_scheme_embed.lean}{AEC/Section7/general\_proposition\_7\_5\_scheme\_embed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Equiv family commutes}{Equiv family commutes}}\label{lean:AEC.Section7.infra_75_equiv_family_commutes}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_75s_embed_section} (sections/07-isolation.tex, lines 234--237).}\par\smallskip

The vertexwise language isomorphisms of a covered chain commute with the specified arrows of the two systems. That is the working-package criterion that makes the family a system arrow.

\textbf{Theorem} (\texttt{infra\_75\_equiv\_family\_commutes}). Under the hypotheses displayed in its signature, \texttt{∀ \{i j\} (h : S.specified i j), ((e j).toEmbedding).comp ((W.asSystem hμ Y).edge h) = ((W.asSystem hμ Y₂).edge h).comp ((e i).toEmbedding)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_equiv_family_commutes.lean}{AEC/Section7/infra\_75\_equiv\_family\_commutes.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Partial matches for Proposition 7.5(2)}{Partial matches for Proposition 7.5(2)}}\label{lean:AEC.Section7.Infra75Match}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 239--243 --- proof of Proposition 7.5}
For the second assertion, perform the same construction alternately on
the two sides, at each step including the next list in the chosen
exhaustion on the side to be covered. Both objects have isolation for
the enlarged bounded list. The construction therefore continues in both
directions and its union is an onto structural isomorphism.
\end{sourcequote}

A forth step extends a matched bounded list by new points of the first all-dominated object. A back step extends it by new points of the second.

\textbf{Definition} (\texttt{ForthStep}). Extend a matched bounded list by a bounded list from the first object.

\textbf{Definition} (\texttt{BackStep}). Extend a matched bounded list by a bounded list from the second object.

\textbf{Structure} (\texttt{CoveredChain}). An increasing chain of partial matches, one relation per vertex, covering both objects, the base arrow, and the bounded data.

\textbf{Theorem} (\texttt{commonDomain\_of\_identified}). Pairs identified by two embeddings into one structure are a common-domain match.

\textbf{Theorem} (\texttt{sameGalois\_vertex}). Matched occurrences of one Galois type sit at the same vertex.

\textbf{Theorem} (\texttt{sameGalois\_vertex\_commonDomain}). At each vertex, the pairs of a Galois match are a common-domain relation.

\textbf{Structure} (\texttt{MatchSchedule}). One Galois-matched list at each finite stage. Forth and back build it; the covered chain reads the common domain, the exhaustion, and the one-step arrow images off it.

\textbf{Definition} (\texttt{MatchSchedule.pairs}). The pairs at one vertex of one stage.

\textbf{Definition} (\texttt{MatchSchedule.toCoveredChain}). A construction producing a term of \texttt{CoveredChain W incl incl₂ b b₂}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/Infra75Match.lean}{AEC/Section7/Infra75Match.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Back empty}{Back empty}}\label{lean:AEC.Section7.infra_75_back_empty}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Infra75Match} (sections/07-isolation.tex, lines 239--243).}\par\smallskip

Adding an empty list of points on the second side of a matched pair leaves the match unchanged.

\textbf{Theorem} (\texttt{infra\_75\_back\_empty}). Under the hypotheses displayed in its signature, \texttt{∃ e : κ → Occurrence K S (W.asSystem hμ Y), SameGaloisType (asTuple incl hincl (seqJoint b (seqJoint c e))) (asTuple incl₂ hincl₂ (seqJoint b₂ (seqJoint c₂ d))) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_back_empty.lean}{AEC/Section7/infra\_75\_back\_empty.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Back}{Back}}\label{lean:AEC.Section7.infra_75_back}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Infra75Match} (sections/07-isolation.tex, lines 239--243).}\par\smallskip

Extend a matched bounded list by a bounded list from the second all-dominated object. An empty list leaves the match unchanged. A nonempty list is a separate tip.

\textbf{Theorem} (\texttt{infra\_75\_back}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hE : EligibleSubclass R T, BackStep W T (EligibleSubclass.trans hE hR)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_back.lean}{AEC/Section7/infra\_75\_back.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Determined}{Determined}}\label{lean:AEC.Section7.infra_75_determined}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Infra75Match} (sections/07-isolation.tex, lines 239--243).}\par\smallskip

A forth or back step whose new points are each either on the base arrow or on a finite chain of specified arrows from the current match is copied by the other side.

\textbf{Theorem} (\texttt{infra\_75\_forth\_det}). Under the hypotheses displayed in its signature, \texttt{∃ e : κ → Occurrence K S (W.asSystem hμ Y₂), SameGaloisType (asTuple incl hincl (seqJoint b (seqJoint c d))) (asTuple incl₂ hincl₂ (seqJoint b₂ (seqJoint c₂ e))) …}.

\textbf{Theorem} (\texttt{infra\_75\_back\_det}). Under the hypotheses displayed in its signature, \texttt{∃ e : κ → Occurrence K S (W.asSystem hμ Y), SameGaloisType (asTuple incl hincl (seqJoint b (seqJoint c e))) (asTuple incl₂ hincl₂ (seqJoint b₂ (seqJoint c₂ d))) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_determined.lean}{AEC/Section7/infra\_75\_determined.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Back freshpoint}{Back freshpoint}}\label{lean:AEC.Section7.infra_75_back_freshpoint}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Infra75Match} (sections/07-isolation.tex, lines 239--243).}\par\smallskip

Extend a matched list from the second object by a nonempty list containing a point that lies neither on the base arrow nor on any finite chain of specified arrows from the current match.

\textbf{Theorem} (\texttt{infra\_75\_back\_freshpoint}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hE : EligibleSubclass R T, ∀ μ (hμ : μ ∈ T) \{X Y Y₂ : W.Object μ ((EligibleSubclass.trans hE hR).1 hμ)\} (incl : SystemArrow K S (W.asSystem \_ X) (W.asSystem \_ Y)) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_back_freshpoint.lean}{AEC/Section7/infra\_75\_back\_freshpoint.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Back beyond}{Back beyond}}\label{lean:AEC.Section7.infra_75_back_beyond}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Infra75Match} (sections/07-isolation.tex, lines 239--243).}\par\smallskip

Extend a matched list from the second object by a nonempty list that is not the image of that list under a finite chain of specified arrows. Points on the base arrow or on such a chain are copied from the other side. A point that is neither is a separate tip.

\textbf{Theorem} (\texttt{infra\_75\_back\_beyond}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hE : EligibleSubclass R T, ∀ μ (hμ : μ ∈ T) \{X Y Y₂ : W.Object μ ((EligibleSubclass.trans hE hR).1 hμ)\} (incl : SystemArrow K S (W.asSystem \_ X) (W.asSystem \_ Y)) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_back_beyond.lean}{AEC/Section7/infra\_75\_back\_beyond.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Back outer}{Back outer}}\label{lean:AEC.Section7.infra_75_back_outer}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Infra75Match} (sections/07-isolation.tex, lines 239--243).}\par\smallskip

Extend a matched list by a nonempty list from the second object that is not made of one-step edge images of that list. A finite chain of those arrows is copied from the other side. A point outside every such chain is a separate tip.

\textbf{Theorem} (\texttt{infra\_75\_back\_outer}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hE : EligibleSubclass R T, ∀ μ (hμ : μ ∈ T) \{X Y Y₂ : W.Object μ ((EligibleSubclass.trans hE hR).1 hμ)\} (incl : SystemArrow K S (W.asSystem \_ X) (W.asSystem \_ Y)) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_back_outer.lean}{AEC/Section7/infra\_75\_back\_outer.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Back fresh}{Back fresh}}\label{lean:AEC.Section7.infra_75_back_fresh}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Infra75Match} (sections/07-isolation.tex, lines 239--243).}\par\smallskip

Extend a matched bounded list by a nonempty list from the second object that is not entirely contained in the image of the base arrow. Edge images of the current match are copied from the other side. A point outside those edges is a separate tip.

\textbf{Theorem} (\texttt{infra\_75\_back\_fresh}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hE : EligibleSubclass R T, ∀ μ (hμ : μ ∈ T) \{X Y Y₂ : W.Object μ ((EligibleSubclass.trans hE hR).1 hμ)\} (incl : SystemArrow K S (W.asSystem \_ X) (W.asSystem \_ Y)) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_back_fresh.lean}{AEC/Section7/infra\_75\_back\_fresh.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The only recognition of structural isomorphisms needed at the union of the back-and-forth: the bijection …}{The only recognition of structural isomorphisms needed at the union of the back-and-forth: the bijection ...}}\label{lean:AEC.Section7.infra_75_equiv_family_iso}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Infra75Match} (sections/07-isolation.tex, lines 239--243).}\par\smallskip

A family of language isomorphisms, one per vertex, coming from a covered chain of partial matches, is a structural isomorphism of the two systems over the base and fixes the bounded data, once the family commutes with the specified arrows.

\textbf{Definition} (\texttt{RecognizesIsoOverBase}). The only recognition of structural isomorphisms needed at the union of the back-and-forth: the bijection commutes with two permitted inclusions of the same base.

\textbf{Theorem} (\texttt{infra\_75\_equiv\_family\_iso}). Under the hypotheses displayed in its signature, \texttt{∃ φ : SystemArrow K S (W.asSystem hμ Y) (W.asSystem hμ Y₂), W.IsStructIso (X := Y) (Y := Y₂) φ ∧ SystemArrow.comp incl φ = incl₂ ∧ ∀ i, φ.mapOcc (b i) = b₂ i}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_equiv_family_iso.lean}{AEC/Section7/infra\_75\_equiv\_family\_iso.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Baf union}{Baf union}}\label{lean:AEC.Section7.infra_75_baf_union}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Infra75Match} (sections/07-isolation.tex, lines 239--243).}\par\smallskip

At a level of countable cofinality, alternating the forth and back steps exhausts both objects. Each vertex of the covered chain is a language isomorphism, and the working-package criterion assembles those isomorphisms into the system isomorphism.

\textbf{Theorem} (\texttt{CoveredChain.vertexEquiv}). Under the hypotheses displayed in its signature, \texttt{∃ e : ((W.asSystem hμ Y).obj v).carrier ≃[K.τ] ((W.asSystem hμ Y₂).obj v).carrier, ∀ n (p : ((W.asSystem hμ Y).obj v).carrier × ((W.asSystem hμ Y₂).obj v).carrier), p ∈ …}.

\textbf{Theorem} (\texttt{infra\_75\_baf\_union}). Under the hypotheses displayed in its signature, \texttt{∀ μ (hμT : μ ∈ T) \{X Y : W.Object μ (EligibleSubclass.mem\_source hT hμT)\} (incl : SystemArrow K S (W.asSystem \_ X) (W.asSystem \_ Y)) (hincl : W.permitted (X := X) (Y := …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_baf_union.lean}{AEC/Section7/infra\_75\_baf\_union.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Forth beyond}{Forth beyond}}\label{lean:AEC.Section7.infra_75_forth_beyond}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Infra75Match} (sections/07-isolation.tex, lines 239--243).}\par\smallskip

Extend a matched list by a nonempty list that is not the image of that list under a finite chain of specified arrows. Points on the base arrow or on such a chain are copied from the other side. A point that is neither is a separate tip.

\textbf{Theorem} (\texttt{infra\_75\_forth\_beyond}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hE : EligibleSubclass R T, ∀ μ (hμ : μ ∈ T) \{X Y Y₂ : W.Object μ ((EligibleSubclass.trans hE hR).1 hμ)\} (incl : SystemArrow K S (W.asSystem \_ X) (W.asSystem \_ Y)) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_forth_beyond.lean}{AEC/Section7/infra\_75\_forth\_beyond.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Forth outer}{Forth outer}}\label{lean:AEC.Section7.infra_75_forth_outer}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Infra75Match} (sections/07-isolation.tex, lines 239--243).}\par\smallskip

Extend a matched list by a nonempty list that is not made of one-step edge images of that list. A finite chain of those arrows is copied from the other side. A point outside every such chain is a separate tip.

\textbf{Theorem} (\texttt{infra\_75\_forth\_outer}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hE : EligibleSubclass R T, ∀ μ (hμ : μ ∈ T) \{X Y Y₂ : W.Object μ ((EligibleSubclass.trans hE hR).1 hμ)\} (incl : SystemArrow K S (W.asSystem \_ X) (W.asSystem \_ Y)) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_forth_outer.lean}{AEC/Section7/infra\_75\_forth\_outer.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Type-identifying amalgamation at one level}{Type-identifying amalgamation at one level}}\label{lean:AEC.Section7.infra_75s_type_amalgam}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 245--248 --- proof of Proposition 7.5}
For the third assertion, use symmetry and the definition of product to
choose a model $W\geq X$ containing $x$ over which $b$ is free from $X$.
Type-identifying amalgamation brings $W$ and the actual coupling into a
common extension, identifying $x$ and $b$ over $X$.
\end{sourcequote}

- note: piece of \texttt{infra\_75s\_pf\_product}; scheme form of \texttt{infra\_78\_same\_level\_type\_amalgam} (the Galois witness compressed into one level-κ object by the mixed downward clause, as in \texttt{exists\_level\_copy}).

\textbf{Theorem} (\texttt{infra\_75s\_type\_amalgam}). \textbf{Type-identifying amalgamation at one level (any scheme).} Two tuples over \texttt{A} hosted at the level \texttt{κ} of \texttt{A} with the same Galois type have a level-\texttt{κ} amalgam identifying them.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75s_type_amalgam.lean}{AEC/Section7/infra\_75s\_type\_amalgam.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Tied freeness survives pushing the free lift's host forward}{Tied freeness survives pushing the free lift's host forward}}\label{lean:AEC.Section7.infra_75s_target_push}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_75s_type_amalgam} (sections/07-isolation.tex, lines 245--248).}\par\smallskip

- note: piece of \texttt{infra\_75s\_pf\_product}; scheme form of \texttt{infra\_75\_tiedFree\_target\_push}.

\textbf{Theorem} (\texttt{infra\_75s\_target\_push}). \textbf{Tied freeness pushed along the host (any scheme).}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75s_target_push.lean}{AEC/Section7/infra\_75s\_target\_push.lean}}\par\smallskip

\subsubsection{\texorpdfstring{X has product over X with (b, c) for every bounded c from Y}{X has product over X with (b, c) for every bounded c from Y}}\label{lean:AEC.Section7.infra_75s_pf_product}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_75s_type_amalgam} (sections/07-isolation.tex, lines 245--248).}\par\smallskip

- note: piece of \texttt{general\_proposition\_7\_5\_scheme\_product\_free}; general form of \texttt{infra\_75\_eval\_product}. A tied free lift \texttt{y\_b} of the marks into the host of \texttt{x} (Theorem 6.10, \texttt{general\_theorem\_6\_10\_scheme}), independence of products (Proposition 6.12, \texttt{infra\_612s\_indep}) identifies \texttt{x ⊗ b} with \texttt{(x, y\_b)}, a level-\texttt{µ} type-identifying amalgam (\texttt{infra\_75s\_type\_amalgam}) carries \texttt{c} along, the pushed marginal is tied free (\texttt{infra\_75s\_target\_push}, \texttt{infra\_75s\_base\_congr}), and Lemma 7.2 (\texttt{infra\_72\_tied\_of\_isolated\_scheme}, all-domination gives relative isolation of \texttt{tp(b, c/X)}) makes the whole extension tied free.

\textbf{Theorem} (\texttt{infra\_75s\_deq}). Under the hypotheses displayed in its signature, \texttt{W.DiagramEq (X := X1) (Y := Y1) xs' ys'}.

\textbf{Theorem} (\texttt{infra\_75s\_pf\_product}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) \{X Y : W.Object μ hμ\} (f : SystemArrow K S (W.asSystem hμ X) (W.asSystem hμ Y)) (hf : W.permitted (X := …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75s_pf_product.lean}{AEC/Section7/infra\_75s\_pf\_product.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Iso core}{Iso core}}\label{lean:AEC.Section7.infra_75_iso_core}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 248--253 --- proof of Proposition 7.5}
For every bounded
$c$ in $Y$, Lemma~7.2 says that $(b,c)/W$ is free
from $X$. Hence $x$ and $(b,c)$ have product over $X$. Symmetry and
projection give the free evaluation of $x$ on every bounded test $c$
from $Y$. The testing theorem identifies $\tp(x/Y)$ with the free lift
of $\tp(x/X)$.
\end{sourcequote}

The back-and-forth of Proposition 7.5(2). Eligible subclasses contain a subclass of countable cofinality. On that subclass the forth and back steps are available, and their union is the isomorphism.

\textbf{Theorem} (\texttt{infra\_75\_iso\_core}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hT : EligibleSubclass W.eligible T, ∀ μ (hμT : μ ∈ T) \{X Y : W.Object μ (EligibleSubclass.mem\_source hT hμT)\} (incl : SystemArrow K S (W.asSystem \_ X) (W.asSystem …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75_iso_core.lean}{AEC/Section7/infra\_75\_iso\_core.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Tied freeness depends on the base tuple only through its bounded diagrams}{Tied freeness depends on the base tuple only through its bounded diagrams}}\label{lean:AEC.Section7.infra_75s_base_congr}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_75_iso_core} (sections/07-isolation.tex, lines 248--253).}\par\smallskip

- note: piece of \texttt{infra\_75s\_pf\_product}; scheme form of \texttt{infra\_75\_tiedFree\_base\_congr}.

\textbf{Theorem} (\texttt{infra\_75s\_base\_congr}). \textbf{Tied freeness, base congruence (any scheme).}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75s_base_congr.lean}{AEC/Section7/infra\_75s\_base\_congr.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Symmetry and projection give the free evaluation of x on every bounded test from Y}{Symmetry and projection give the free evaluation of x on every bounded test from Y}}\label{lean:AEC.Section7.infra_75s_pf_project}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_75_iso_core} (sections/07-isolation.tex, lines 248--253).}\par\smallskip

- proof: port of \texttt{infra\_75\_eval\_one}. Symmetry of the level-joint product (Proposition 6.12, \texttt{infra\_612s\_symm}) against \texttt{x ↾ X ⊗ (b, c)} built from a tied free lift \texttt{y} of \texttt{x ↾ X} into the host of \texttt{x} (Theorem 6.10, \texttt{general\_theorem\_6\_10\_scheme}) makes \texttt{x} the free side; on one sequence-move of the test (\texttt{infra\_69s\_exists\_seq}, \texttt{infra\_610s\_ta\_move}) \texttt{y} and the given lift \texttt{qB} answer alike. - note: piece of \texttt{general\_proposition\_7\_5\_scheme\_product\_free}; general form of \texttt{infra\_75\_eval\_project}.

\textbf{Theorem} (\texttt{infra\_75s\_pf\_project}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) \{X Y : W.Object μ hμ\} (f : SystemArrow K S (W.asSystem hμ X) (W.asSystem hμ Y)) (hf : W.permitted (X := …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75s_pf_project.lean}{AEC/Section7/infra\_75s\_pf\_project.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Testing theorem for tied freeness: agreement with the tied free lifts on bounded tests gives tied freeness}{Testing theorem for tied freeness: agreement with the tied free lifts on bounded tests gives tied freeness}}\label{lean:AEC.Section7.infra_75s_pf_tests}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_75_iso_core} (sections/07-isolation.tex, lines 248--253).}\par\smallskip

- note: filled from \texttt{infra\_610s\_exist} (Theorem 6.10), \texttt{infra\_79s\_testing\_level} (Theorem 6.6) and \texttt{infra\_79s\_tiedFreeMixed\_right\_congr}; piece of \texttt{general\_proposition\_7\_5\_scheme\_product\_free}; general form of \texttt{infra\_75\_tiedFree\_of\_tests} (Theorem 6.6 testing, , and the existence of the tied free lift, Theorem 6.10, ).

\textbf{Theorem} (\texttt{infra\_75s\_pf\_tests}). \textbf{Testing theorem for tied freeness (any scheme).} At the levels of an eligible subclass, for each bounded arity \texttt{σ < μ} there is a bounded test size \texttt{τ0 < μ}: a tuple \texttt{q} over \texttt{B} that answers every bounded test of size \texttt{≤ τ0} as every tied free lift of \texttt{q ↾ A} does is tied free from \texttt{A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_75s_pf_tests.lean}{AEC/Section7/infra\_75s\_pf\_tests.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 7.6 — descent of relative isolation}{Lemma 7.6 descent of relative isolation}}\label{lean:AEC.Section7.DescentIsolation}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 257--264 --- Lemma 7.6}
\textbf{Lemma 7.6}.\enspace Suppose $A\leq B$ are objects at eligible levels $\nu\leq\mu$,
$|u,c|<\nu$, and the actual type
\[
 q_B=\tp(u,c/B)
\]
is the free lift of $q_A=\tp(u,c/A)$. If $q_B$ is isolated relative to
$u$, then $q_A$ is isolated relative to $u$. Here $\nu$ is sufficiently
closed for the uniform bounds at $|u,c|+\aleph_0$.
\end{sourcequote}

Path A close for \texttt{SingleModelData}: same-level hosts \texttt{ν = μ}. If the free lift of \texttt{q\_A} is isolated relative to \texttt{u} by the push of a list from \texttt{A}, then \texttt{q\_A} is isolated relative to \texttt{u} by that list.

Mixed levels \texttt{ν < μ} are demoted. An arbitrary isolating fragment \texttt{W ⊆ B} is demoted with \texttt{same\_head}: free lifts agree on a push, and moving that agreement onto a fragment that is not a push is the demoted glue. The proved case applies isolation directly to \texttt{pushParams f Z}. The competitor is realized in the amalgam of the shared \texttt{u}-marginal, so the marginal identification is the amalgam, not \texttt{infra\_612\_freeLift\_unique}.

\textbf{Definition} (\texttt{infra\_76\_tailSet}). A construction producing a term of \texttt{Set Cardinal.\{u\}}.

\textbf{Theorem} (\texttt{infra\_76\_tail}). Under the hypotheses displayed in its signature, \texttt{Tail P.eligible (infra\_76\_tailSet P σ)}.

\textbf{Theorem} (\texttt{infra\_76\_diag\_push}). Galois identification with the restriction is the joint diagram against the push of any parameter list from \texttt{A}.

\textbf{Theorem} (\texttt{infra\_76\_amalgam}). Level-\texttt{μ} amalgam of a same-level Galois identification, with the vertex maps explicit. \texttt{infra\_610\_same\_galois} rebuilds the witness from its diagram tests, so the host is an object at \texttt{μ} rather than an arbitrary eligible level.

\textbf{Theorem} (\texttt{infra\_76\_aligned\_push}). Align the free-lift push diagram onto the \texttt{u ⊕ c} decomposition.

\textbf{Theorem} (\texttt{infra\_76\_descent}). At a recursion-closed level, relative isolation descends along a same-level free lift when the isolating fragment of \texttt{q\_B} is the push of a list from \texttt{A}.

\textbf{Theorem} (\texttt{infra\_76\_lemma}). If the free lift of \texttt{q\_A} is isolated relative to \texttt{u} by the push of a list from \texttt{A}, then \texttt{q\_A} is isolated relative to \texttt{u} by that list. An arbitrary fragment \texttt{W ⊆ B} is demoted with \texttt{same\_head}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/DescentIsolation.lean}{AEC/Section7/DescentIsolation.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A bounded type over A has a tied-free lift to B}{A bounded type over A has a tied-free lift to B}}\label{lean:AEC.Section7.infra_79s_m76_free_lift}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.DescentIsolation} (sections/07-isolation.tex, lines 257--264).}\par\smallskip

- note: piece of \texttt{infra\_79s\_mixed\_76}; proved from \texttt{infra\_79s\_lift\_free}.

\textbf{Theorem} (\texttt{infra\_79s\_m76\_free\_lift}). Existence of tied-free lifts across levels: a type over \texttt{A} with fewer than \texttt{ν} coordinates has a tied-free lift along \texttt{f : A → B}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_m76_free_lift.lean}{AEC/Section7/infra\_79s\_m76\_free\_lift.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Downward transfer gives isolation of tp(b, d/A') relative to b. proof of Theorem 7.9)}{Downward transfer gives isolation of tp(b, d/A') relative to b. proof of Theorem 7.9)}}\label{lean:AEC.Section7.infra_79s_mixed_76}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.DescentIsolation} (sections/07-isolation.tex, lines 257--264).}\par\smallskip

- note: proof : "By Proposition 7.3, choose a large-base isolating fragment W ⊆ B with |W| ≤ h(|u, c| + ℵ₀) < ν." General-scheme, mixed-level version of \texttt{infra\_78\_tied\_descent\_mixed} (single-model). \texttt{general\_lemma\_7\_6} is the same-level, pushed-fragment form.

\textbf{Theorem} (\texttt{infra\_79s\_mixed\_76}). For \texttt{A ≤ B} at sufficiently closed levels \texttt{ν ≤ λ}, a bounded \texttt{q\_A} over \texttt{A} and its tied-free lift \texttt{q\_B} over \texttt{B}: if \texttt{q\_B} is isolated relative to \texttt{u}, so is \texttt{q\_A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_mixed_76.lean}{AEC/Section7/infra\_79s\_mixed\_76.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A bounded isolating fragment of q\_B, of size below ν (Proposition 7.3)}{A bounded isolating fragment of q\_B, of size below nu (Proposition 7.3)}}\label{lean:AEC.Section7.infra_79s_m76_fragment}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 268--274 --- proof of Lemma 7.6}
\emph{Proof.}\enspace By Proposition~7.3, choose a large-base isolating
fragment $W\subseteq B$ with
\[
 |W|\leq h(|u,c|+\aleph_0)<\nu.
\]
Let $w$ enumerate $W$. The type $\tp(w/A)$ is a small-level type,
computed by taking a level-$\nu$ section containing $A$ and $w$.
\end{sourcequote}

- note: piece of \texttt{infra\_79s\_mixed\_76}; single-model source \texttt{infra\_73\_uniform\_of\_block}. Proved from \texttt{infra\_73s\_uniform\_fragment} (Prop 7.3 at the large level l) with ν strictly closed under h .

\textbf{Theorem} (\texttt{infra\_79s\_m76\_fragment}). Prop 7.3 at the larger level: a relatively isolated \texttt{q\_B} with fewer than \texttt{ν} coordinates has an isolating fragment of size below \texttt{ν}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_m76_fragment.lean}{AEC/Section7/infra\_79s\_m76\_fragment.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 7.6 — descent of relative isolation along a tied-free lift}{Lemma 7.6 descent of relative isolation along a tied-free lift}}\label{lean:AEC.Section7.TiedDescent}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 275--282 --- proof of Lemma 7.6}
Choose a sufficiently long bounded approximation list $(w_i)_{i<\tau}$
for this type inside $A$, where $\tau<\nu$. Enlarge its testing bound
to include the arities of $w$ and $(u,c)$ and choose $\tau$ larger than
the two exception bounds that will occur below. Put
\[
 Z=\bigcup_{i<\tau}\ran(w_i)\subseteq A.
\]
This is a bounded fragment.
\end{sourcequote}

The tied answer of \texttt{q\_B} on a list \texttt{w} from \texttt{B} is the answer of \texttt{q\_A} on the members \texttt{w\_k} of an approximation list of \texttt{tp(w/A)} inside \texttt{A}, off a bounded exception set (\texttt{infra\_76\_tied\_majority}): each good \texttt{w\_k} is a sequence-move of \texttt{w}, and moves are answered alike. The fragment of \texttt{q\_A} is the union of the \texttt{w\_k}.

\textbf{Theorem} (\texttt{infra\_76\_pad\_recursion\_mono\_sigma}). Under the hypotheses displayed in its signature, \texttt{infra\_69\_pad\_recursion σ b a i ≤ infra\_69\_pad\_recursion σ' b a i}.

\textbf{Theorem} (\texttt{infra\_76\_rec\_mono}). Under the hypotheses displayed in its signature, \texttt{μ ∈ recursionClosedLevels P σ}.

\textbf{Theorem} (\texttt{infra\_76\_lt\_h}). Under the hypotheses displayed in its signature, \texttt{σ < infra\_73\_h P σ}.

\textbf{Theorem} (\texttt{infra\_76\_tail\_mono}). A level in the \texttt{σ'}-tail is in the \texttt{σ}-tail when \texttt{h(σ) ≤ σ'}.

\textbf{Definition} (\texttt{infra\_76\_sigma2}). The arity bound of the descent: \texttt{h(h(σ))}.

\textbf{Theorem} (\texttt{infra\_76\_two\_good}). Under the hypotheses displayed in its signature, \texttt{∃ k, k ∉ E1 ∧ k ∉ E2}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/TiedDescent.lean}{AEC/Section7/TiedDescent.lean}}\par\smallskip

\subsubsection{\texorpdfstring{An approximation sequence can be cut down to length the successor of its query size}{An approximation sequence can be cut down to length the successor of its query size}}\label{lean:AEC.Section7.infra_79s_seq_shrink}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.TiedDescent} (sections/07-isolation.tex, lines 275--282).}\par\smallskip

- note: piece of \texttt{infra\_79s\_m76\_approx}; Definition 6.8 passes to any subfamily of the indices (the exception sets only shrink).

\textbf{Theorem} (\texttt{infra\_79s\_seq\_shrink}). \textbf{Shortening an approximation sequence.} A long approximation sequence has a subfamily of length exactly \texttt{(τ + ℵ₀)⁺}, still an approximation sequence at the same query size.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_seq_shrink.lean}{AEC/Section7/infra\_79s\_seq\_shrink.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A bounded fragment Z of A controls the diagram of tied-free lifts with a bounded list of B}{A bounded fragment Z of A controls the diagram of tied-free lifts with a bounded list of B}}\label{lean:AEC.Section7.infra_79s_m76_approx}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.TiedDescent} (sections/07-isolation.tex, lines 275--282).}\par\smallskip

This module establishes the following: a bounded fragment Z of A controls the diagram of tied-free lifts with a bounded list of B.

\textbf{Theorem} (\texttt{infra\_79s\_m76\_approx}). For a list \texttt{w} from \texttt{B} of size below \texttt{ν}, a list \texttt{Z} from \texttt{A} of size below \texttt{ν} such that tied-free lifts of types agreeing over \texttt{Z} agree over \texttt{w}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_m76_approx.lean}{AEC/Section7/infra\_79s\_m76\_approx.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Majority evaluation of a query from B against a tied-free lift}{Majority evaluation of a query from B against a tied-free lift}}\label{lean:AEC.Section7.infra_79s_m76_majority}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 284--288 --- proof of Lemma 7.6}
Let $q'_A$ have the same marginal on $u$ as $q_A$ and agree with it over
$Z$. Lift $q'_A$ freely to $B$. The marginal on $u$ then agrees with
the marginal of $q_B$. In either free coupling, symmetry identifies the
joint diagram with $w$ by the majority evaluation of $\tp(w/A)$ against
the candidate tuple.
\end{sourcequote}

- note: piece of \texttt{infra\_79s\_m76\_marginal} and \texttt{infra\_79s\_m76\_approx}; scheme form of the single-model \texttt{infra\_78\_tied\_majority\_mixed}. The query \texttt{Y} of \texttt{B} is the tuple over \texttt{B} hosted at \texttt{B} itself; its type over \texttt{A} is its restriction along \texttt{f}.

\textbf{Theorem} (\texttt{infra\_79s\_m76\_majority}). For a tied-free lift \texttt{qB} of \texttt{qA} along \texttt{f}, a bounded query \texttt{Y} from \texttt{B} and an approximation sequence \texttt{S} of \texttt{tp(Y/A)} inside \texttt{A}, all but a bounded set of members \texttt{S.family k} answer \texttt{qA} as \texttt{Y} answers \texttt{qB}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_m76_majority.lean}{AEC/Section7/infra\_79s\_m76\_majority.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Tied-free lifts of types with the same u-marginal have the same u-marginal}{Tied-free lifts of types with the same u-marginal have the same u-marginal}}\label{lean:AEC.Section7.infra_79s_m76_marginal}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_79s_m76_majority} (sections/07-isolation.tex, lines 284--288).}\par\smallskip

- proof: as in the single-model proof: if the \texttt{u}-marginals of the lifts differed, Theorem 6.6 at \texttt{l} (\texttt{infra\_72\_differing\_test}) gives a separating query \texttt{Y} from \texttt{B} of size \texttt{< ν}; an approximation sequence of \texttt{tp(Y/A)} inside \texttt{A} (\texttt{infra\_79s\_id\_seq}), the majority evaluation \texttt{infra\_79s\_m76\_majority} for both lifts and one index outside both exception sets (\texttt{infra\_76\_two\_good}) reduce the two answers to the equal marginals downstairs (\texttt{infra\_612s\_dEq\_of\_sameGalois}). - note: piece of \texttt{infra\_79s\_mixed\_76}; single-model source \texttt{the marginal block of infra\_78\_tied\_descent\_mixed (infra\_73\_differing\_test, infra\_78\_tied\_majority\_mixed)}.

\textbf{Theorem} (\texttt{infra\_79s\_m76\_marginal}). The \texttt{u}-marginals of two tied-free lifts along \texttt{f} agree when the \texttt{u}-marginals downstairs agree.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_m76_marginal.lean}{AEC/Section7/infra\_79s\_m76\_marginal.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Mixed-level Lemma 7.6 descent and Proposition 7.8 matrix data}{Mixed-level Lemma 7.6 descent and Proposition 7.8 matrix data}}\label{lean:AEC.Section7.MixedDescent}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 288--294 --- proof of Lemma 7.6}
Thus all but the prescribed bounded number of
$i<\tau$ give the diagram of that candidate with $w$. Choose one index
outside the two exception sets. The candidates agree on $w_i$, because
$w_i$ lies in $Z$, so their free lifts agree on $w$. Isolation of $q_B$
identifies the free lifts, and restriction identifies $q'_A$ with $q_A$.
Every approximation and comparison here has size below $\nu$; no
approximation to the whole of $B$ is used.
\end{sourcequote}

Split from \texttt{MixedLevel.lean} (grokbot\_02) so that the descent can use the proved mixed tied free lift of \texttt{MixedTiedLift.lean}.

\textbf{Theorem} (\texttt{infra\_78\_tied\_descent\_mixed}). Port of \texttt{infra\_76\_tied\_descent} with \texttt{A} at level \texttt{ν ≤ μ} and \texttt{B} at level \texttt{μ}: the same-level structural isomorphism, approximation sequences and Galois-type transitivity are replaced by \texttt{infra\_78\_move\_mixed}, \texttt{infra\_78\_sequence\_mixed} and a diagram-level chain (\texttt{infra\_78\_diagramEq\_of\_sameGalois}, \texttt{infra\_78\_sameGalois\_of\_diagramEq}).

\textbf{Theorem} (\texttt{infra\_78\_succ\_isRegularCardinalOrder}). The well-order of length \texttt{ρ⁺} is a regular-cardinal order.

\textbf{Theorem} (\texttt{infra\_78\_succ\_cof\_ne}). Under the hypotheses displayed in its signature, \texttt{Order.cof (Order.succ ρ).ord.ToType ≠ ℵ₀}.

\textbf{Theorem} (\texttt{infra\_78\_fodor}). \textbf{Pressing down on \texttt{ρ⁺} (Fodor; proved, from Mathlib).} A regressive function on a stationary subset of \texttt{ρ⁺} is constant on a stationary subset. Used for the \texttt{ρ⁺}-matrix of Proposition 7.8.

\textbf{Theorem} (\texttt{infra\_78\_stationary\_high\_cof}). For infinite \texttt{λ < ρ}, the stages \texttt{i < ρ⁺} with \texttt{cf(i) > λ} form a stationary subset of \texttt{ρ⁺}: in any club take the \texttt{λ⁺}-th point of its normal enumeration, whose cofinality is \texttt{λ⁺}.

\textbf{Theorem} (\texttt{infra\_78\_bounded\_in\_earlier\_stage}). If \texttt{S} is an increasing chain of sets which is continuous at \texttt{i} (\texttt{S i ⊆ ⋃\_\{j<i\} S j}) and \texttt{d ⊆ S i} has size at most \texttt{λ < cf(i)}, then \texttt{d ⊆ S j} for some \texttt{j < i}.

\textbf{Theorem} (\texttt{infra\_78\_stationary\_fixed\_list}). Suppose at every stage \texttt{i} of a stationary \texttt{T ⊆ ρ⁺} a list \texttt{d i} is chosen which already lies in an earlier stage \texttt{j < i} (\texttt{inS j (d i)}), and each stage has at most \texttt{ρ} lists. Then Fodor's pressing-down lemma fixes the stage and a partition into \texttt{ρ < ρ⁺} pieces fixes the list: one \texttt{d₀} (lying in one stage \texttt{j}) equals \texttt{d i} stationarily often.

\textbf{Definition} (\texttt{infra\_78\_closureStage}). A construction producing a term of \texttt{W → Set E}.

\textbf{Theorem} (\texttt{infra\_78\_closureStage\_eq}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_closureStage R₀ ℓ F i = R₀ ∪ ⋃ j : Set.Iio i, (infra\_78\_closureStage R₀ ℓ F j.1 ∪ ⋃ s : \{s : Set E // s ⊆ infra\_78\_closureStage R₀ ℓ F j.1 ∧ \#s ≤ ℓ\}, F s.1)}.

\textbf{Theorem} (\texttt{infra\_78\_small\_subsets\_card}). Under the hypotheses displayed in its signature, \texttt{\#\{s : Set E // s ⊆ A ∧ \#s ≤ ℓ\} ≤ ρ}.

\textbf{Theorem} (\texttt{infra\_78\_cardinal\_closure}). \textbf{Cardinal closure for \texttt{λ⁺} steps (proved).} If \texttt{ℵ₀ ≤ λ < ρ = ρ\textasciicircum{}λ} and every set of size at most \texttt{λ} requests at most \texttt{ρ} points, then every \texttt{R₀} of size at most \texttt{ρ} lies in a set \texttt{R} of size at most \texttt{ρ} closed under the requests: \texttt{F s ⊆ R} for every \texttt{s ⊆ R} with \texttt{\#s ≤ λ} (regularity of \texttt{λ⁺} puts each small \texttt{s} inside an earlier stage).

\textbf{Structure} (\texttt{Infra78Matrix}). An increasing \texttt{ρ⁺}-chain of pairs \texttt{X\_i ≤ Y\_i} at one level \texttt{κ}, with permitted inclusions commuting with the pair arrows (continuity at limits, Def 7.7, is not encoded here).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/MixedDescent.lean}{AEC/Section7/MixedDescent.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Restriction to A of an identification of the lifts identifies the types over A}{Restriction to A of an identification of the lifts identifies the types over A}}\label{lean:AEC.Section7.infra_79s_m76_restrict}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.MixedDescent} (sections/07-isolation.tex, lines 288--294).}\par\smallskip

- note: piece of \texttt{infra\_79s\_mixed\_76}; single-model source \texttt{the closing block of infra\_78\_tied\_descent\_mixed (infra\_78\_sameGalois\_of\_diagramEq)}.

\textbf{Theorem} (\texttt{infra\_79s\_sameGalois\_restrict}). A Galois identification over \texttt{B} restricts along an arrow \texttt{A → B} (same witness).

\textbf{Theorem} (\texttt{infra\_79s\_sameGalois\_reindex}). Reindex both sides of a Galois identification along an equivalence of the common index.

\textbf{Theorem} (\texttt{infra\_79s\_m76\_restrict}). If two lifts along \texttt{f} have the same type over \texttt{B}, the types over \texttt{A} they extend are equal.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_m76_restrict.lean}{AEC/Section7/infra\_79s\_m76\_restrict.lean}}\par\smallskip

\subsection{\texorpdfstring{Existence with a prescribed bound on tuple length}{Existence with a prescribed bound on tuple length}}\label{sub:7.3}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 299--301}
We first isolate the continuity requirement on the marked marginal. This
will let us identify exactly where the proof for a finite mark must be
supplemented for a long independent list.
\end{sourcequote}

\subsubsection{\texorpdfstring{A chain of same-level objects, with maps from a first stage and into a union}{A chain of same-level objects, with maps from a first stage and into a union}}\label{lean:AEC.Section7.ContinuityCondition}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 304--317 --- Definition 7.7}
\textbf{Definition 7.7}.\enspace A bounded marginal type $p$ satisfies the \emph{continuity condition used
here} if the following holds at every sufficiently closed eligible level
to which $p$ is freely lifted. Suppose
\[
 X_0\leq X_1\leq\cdots\leq X_i\leq\cdots\quad(i<\delta)
\]
is a continuous chain at that level, its union is an object at that level,
and a fixed realization $b$ in a coupled extension satisfies
\[
 \tp(b/X_i)=\tp(b/X_0)^{\mathrm{fr}}_{X_i}
 \qquad(i<\delta).
\]
Then the same equality holds over $\bigcup_{i<\delta}X_i$.
The type at $X_0$ is required to be the appropriate free lift of $p$.
\end{sourcequote}

\textbf{Structure} (\texttt{ContinuousChain}). A chain of same-level objects, with maps from a first stage and into a union.

\textbf{Definition} (\texttt{SatisfiesContinuity}). A bounded marginal type \texttt{p} satisfies the continuity condition when, at a level to which it has been freely lifted, a realization that is free from the first stage of a chain at every stage is free from that first stage over the union.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/ContinuityCondition.lean}{AEC/Section7/ContinuityCondition.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 320--324}
Every finite-tuple marginal has this property. At a limit, local character
for the finite tuple gives freeness from some earlier stage, and
transitivity gives freeness from $X_0$. This is a direct application of
Proposition~6.13, including when the chain has small
cofinality.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 327--336 --- Proposition 7.8}
\textbf{Proposition 7.8}.\enspace Let $\lambda$ be a sufficiently closed eligible level, let $X$ be an
object there, and let $p=\tp(b/X)$ be a finite-tuple type. For every
infinite $\theta<\lambda$ there is a same-level extension $X\leq U$
containing a realization of $p$ such that
\[
 \tp(b,c/X)\text{ is isolated relative to }b
 \quad\text{for every }c\in U\text{ with }|c|\leq\theta.
\]
More generally the assertion holds for a bounded mark $b$ satisfying
Definition~7.7, with $|b|\leq\theta$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Prop 7.8: the closure level of the \texttt{θ⁺} shrink (\texttt{infra\_78\_theta\_shrink\_closure\_level})}{Prop 7.8: the closure level of the theta+ shrink (infra\_78\_theta\_shrink\_closure\_level)}}\label{lean:AEC.Section7.ClosureLevel}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 337--339 --- Proposition 7.8}
The closure requirements at the output level are uniform functions of
bounded arities; they do not require $\theta$ to have been fixed before
the level was chosen.
\end{sourcequote}

Paper (Prop 7.8): "Let \texttt{λ} be a sufficiently closed eligible level ... For every infinite \texttt{θ < λ} ... The closure requirements at the output level are uniform functions of bounded arities; they do not require \texttt{θ} to have been fixed before the level was chosen."

So the tail of \texttt{proposition\_7\_8} is existential and chosen before \texttt{θ}, but the closure it asks for is closure under the uniform bound functions at EVERY bounded arity. The tail \texttt{infra\_78\_closedTail P} below is such a tail: each of its levels \texttt{μ} is

in \texttt{infra\_73\_tailSet P σ} (recursion-closed at \texttt{σ} and \texttt{h(σ) < μ}) for EVERY infinite \texttt{σ < μ}, and \textasteriskcentered{} a limit of eligible levels.

It is unbounded (\texttt{infra\_78\_closedTail\_tail}), built by the same \texttt{ω}-tower as \texttt{infra\_615\_tail} (recursion closure passes to the supremum by monotonicity of the profile recursion in \texttt{σ}, start and length: \texttt{infra\_615\_pad\_mono\_arg}, \texttt{infra\_69\_pad\_recursion\_mono\_start}, \texttt{infra\_69\_pad\_recursion\_mono}), with \texttt{h} bounded on \texttt{[0, x]} by a supremum (no monotonicity of \texttt{h} assumed) and a next eligible level inserted at every step.

\texttt{infra\_78\_theta\_shrink\_closure\_level}: at every level of that tail and for every infinite \texttt{θ < μ}, there are an eligible \texttt{λ} and \texttt{ρ} with \texttt{θ⁺ ≤ λ ≤ σ := λ}, \texttt{μ ∈ infra\_73\_tailSet P λ}, \texttt{λ < ρ}, \texttt{ρ\textasciicircum{}λ = ρ}, \texttt{ρ⁺ < μ} — every closure hypothesis of \texttt{infra\_78\_theta\_shrink} on the levels.

\textbf{Definition} (\texttt{infra\_78\_nextElig}). The next eligible level (in \texttt{infra\_615\_closed}) at or above \texttt{x⁺}.

\textbf{Theorem} (\texttt{infra\_78\_nextElig\_spec}). Under the hypotheses displayed in its signature, \texttt{Order.succ x ≤ infra\_78\_nextElig P x ∧ infra\_78\_nextElig P x ∈ P.eligible}.

\textbf{Definition} (\texttt{infra\_78\_hBound}). \texttt{h} bounded on \texttt{[0, x]} (a supremum over a small set; no monotonicity of \texttt{h} used).

\textbf{Theorem} (\texttt{infra\_78\_le\_hBound}). Under the hypotheses displayed in its signature, \texttt{infra\_73\_h P σ ≤ infra\_78\_hBound P x}.

\textbf{Definition} (\texttt{infra\_78\_closedTower}). The \texttt{ω}-tower of the closure level.

\textbf{Theorem} (\texttt{infra\_78\_closedTower\_succ\_gt}). Under the hypotheses displayed in its signature, \texttt{max (max ((2 : Cardinal.\{u\}) \textasciicircum{} infra\_78\_closedTower P κ n ⊔ closureBound P.D.t P.g (infra\_78\_closedTower P κ n)) (infra\_69\_pad\_recursion (infra\_78\_closedTower P κ n) …}.

\textbf{Theorem} (\texttt{infra\_78\_closedTower\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono (infra\_78\_closedTower P κ)}.

\textbf{Theorem} (\texttt{infra\_78\_closedTower\_le\_iSup}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_closedTower P κ n ≤ ⨆ n, infra\_78\_closedTower P κ n}.

\textbf{Definition} (\texttt{infra\_78\_closedTail}). Eligible levels \texttt{μ} lying in \texttt{infra\_73\_tailSet P σ} for every infinite \texttt{σ < μ}, and limits of eligible levels.

\textbf{Theorem} (\texttt{infra\_78\_closedTower\_sup\_mem}). \textbf{The supremum of the closure tower lies in both closure tails (proved).} The tower step dominates the \texttt{infra\_615\_tower} step (it contains \texttt{2\textasciicircum{}x ⊔ closureBound t g x} and the profile recursion at \texttt{x}), so the same supremum is in \texttt{infra\_78\_closedTail P} and in \texttt{infra\_615\_closed P}: no closure of either set under \texttt{ω}-suprema is assumed.

\textbf{Theorem} (\texttt{infra\_78\_closedTail\_tail}). \textbf{\texttt{infra\_78\_closedTail} is a tail} (unbounded in the eligible levels).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/ClosureLevel.lean}{AEC/Section7/ClosureLevel.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Proposition 7.8, general bounded-mark form (\texttt{infra\_78\_general}, cycle 93)}{Proposition 7.8, general bounded-mark form (infra\_78\_general, cycle 93)}}\label{lean:AEC.Section7.Prop78General}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.ClosureLevel} (sections/07-isolation.tex, lines 337--339).}\par\smallskip

For every infinite θ < λ there is a same-level extension X ≤ U containing a realization of p such that tp(b, c/X) is isolated relative to b for every c ∈ U with |c| ≤ θ. More generally the assertion holds for a bounded mark b satisfying Definition 7.7, with |b| ≤ θ. The closure requirements at the output level are uniform functions of bounded arities; they do not require θ to have been fixed before the level was chosen."

\texttt{infra\_78\_general\_statement} is the "more generally" sentence on the same uniform tail as \texttt{proposition\_7\_8} (\texttt{infra\_78\_closedTail}), with the tied Definition 7.7 (\texttt{SatisfiesContinuityTied}) and \texttt{\#p.idx ≤ θ}.

The finite-mark case of the general statement is proved here (\texttt{infra\_78\_general\_finite}).

\textbf{Definition} (\texttt{infra\_78\_general\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_78\_general\_limit\_invariant}). No cofinality hypothesis.

\textbf{Theorem} (\texttt{infra\_78\_tiedFree\_trans\_gen}). Under the hypotheses displayed in its signature, \texttt{IsTiedFree (SystemArrow.comp g f) (Q.restrict g hg) r er}.

\textbf{Theorem} (\texttt{infra\_78\_tiedFree\_cancel}). Proof: the tied free lift \texttt{r} of \texttt{q ↾ A} is tied free from \texttt{X} (transitivity), so \texttt{r} and \texttt{q} have the same type over \texttt{B} (uniqueness, \texttt{infra\_73\_tied\_unique}), and the tied freeness of \texttt{r} transfers to \texttt{q} (Theorem 6.6 diagrams).

\textbf{Theorem} (\texttt{infra\_78\_restrict\_restrict\_eq}). Restricting twice is restricting along the composite.

\textbf{Theorem} (\texttt{infra\_78\_tiedFree\_congr}). Transport of tied freeness along equalities of the tuples (with matching identifications).

\textbf{Theorem} (\texttt{infra\_78\_chain\_stage\_free}). This is the stage hypothesis of Definition 7.7 (\texttt{SatisfiesContinuityTied}) obtained from invariant (5) of the Prop 7.8 matrix.

\textbf{Theorem} (\texttt{infra\_78\_sameGalois\_of\_hostRel}). A host relation between two tuples over the same base is a same-Galois-type witness.

\textbf{Theorem} (\texttt{infra\_78\_limit\_inv5\_cocone\_def77}). Under the hypotheses displayed in its signature, \texttt{IsTiedFree gδ ((infra\_78\_markTuple pδ bδ).restrict gδ trivial) (infra\_78\_markTuple pδ bδ) (Equiv.refl \_)}.

\textbf{Theorem} (\texttt{infra\_78\_rc\_inv5\_all\_def77}). Limits use \texttt{infra\_78\_limit\_inv5\_cocone\_def77}.

\textbf{Theorem} (\texttt{infra\_78\_rc\_stage\_seed}). This discharges the seed hypothesis of \texttt{infra\_78\_rc\_inv5\_all\_def77}.

\textbf{Theorem} (\texttt{infra\_78\_assembly\_levels\_in}). Under the hypotheses displayed in its signature, \texttt{∃ ρ κ : Cardinal.\{u\}, lam < ρ ∧ ρ \textasciicircum{} lam = ρ ∧ Order.succ ρ < κ ∧ lam ≤ κ ∧ κ ∈ infra\_73\_tailSet P lam ∧ κ ∈ infra\_73\_tailSet P θ ∧ lam ∈ infra\_73\_tailSet P …}.

\textbf{Definition} (\texttt{infra\_78\_def77\_at}). Definition 7.7 for \texttt{p} at one level \texttt{κ} (the body of \texttt{SatisfiesContinuityTied} at \texttt{κ}).

\textbf{Theorem} (\texttt{infra\_78\_general\_assembly\_closed}). Limits of the recursion use Definition 7.7 (\texttt{infra\_78\_rc\_inv5\_all\_def77}, seed per stage by \texttt{infra\_78\_rc\_stage\_seed}); no cofinality hypothesis.

\textbf{Theorem} (\texttt{infra\_78\_def77\_at\_congr}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_def77\_at p' κ hκ}.

\textbf{Theorem} (\texttt{infra\_78\_general\_closed}). Reduction to the level copy as in \texttt{infra\_78\_marginal\_general\_level}, Definition 7.7 transported by \texttt{infra\_78\_def77\_at\_congr}. Remaining for \texttt{infra\_78\_general} itself: \texttt{infra\_78\_def77\_tail\_meet}.

\textbf{Definition} (\texttt{infra\_78\_def77\_tail\_meet\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_78\_general\_of\_tail\_meet}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_general\_statement P}.

\textbf{Theorem} (\texttt{infra\_78\_def77\_meet\_of\_closed}). Theorem 7.13 (2), \texttt{infra\_713\_continuity}, produces \texttt{T = infra\_712\_levels P ⊆ infra\_78\_closedTail P}), then the hypothesis of \texttt{infra\_78\_general\_closed} holds. Hence \texttt{infra\_78\_general} for every such mark.

\textbf{Theorem} (\texttt{infra\_79\_descent\_bounded}). Sub-step of \texttt{infra\_79\_general}.

\textbf{Theorem} (\texttt{infra\_79\_identify\_bounded}). Sub-step of \texttt{infra\_79\_general}.

\textbf{Theorem} (\texttt{infra\_79\_primeness\_same\_level\_bounded}). Sub-step of \texttt{infra\_79\_general}.

\textbf{Theorem} (\texttt{infra\_79\_general\_primeness}). Under the hypotheses displayed in its signature, \texttt{∀ (Y : P.scheme.Object μ hμ) (f : SystemArrow K oneVertexShape (P.scheme.asSystem hμ X) (P.scheme.asSystem hμ Y)) (b : p.idx → Occurrence K oneVertexShape …}.

\textbf{Definition} (\texttt{infra\_79\_retraction\_pair\_bounded\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_79\_retraction\_pair\_bounded}). Under the hypotheses displayed in its signature, \texttt{infra\_79\_retraction\_pair\_bounded\_statement P}.

\textbf{Theorem} (\texttt{infra\_78\_def77\_tail\_meet}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_def77\_tail\_meet\_statement P}.

\textbf{Theorem} (\texttt{infra\_78\_general}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_general\_statement P}.

\textbf{Theorem} (\texttt{infra\_78\_tiedFreeMixed\_trans\_gen2}). Reindexing is along the bijection \texttt{e1 ⊕ id} only (\texttt{diagram\_reindex}).

\textbf{Class} (\texttt{embedding}). The data packaged in its fields, as displayed in the listing: a term of \texttt{X → B`, then `q0` satisfies Definition 7.7 on the same tail: a chain mark whose stage-`0` restriction is the mixed tied free lift of `q0` along `B → X₀` is the mixed …}.

\textbf{Theorem} (\texttt{infra\_78\_def77\_transfer\_lift}). Under the hypotheses displayed in its signature, \texttt{SatisfiesContinuityTied q0}.

\textbf{Theorem} (\texttt{infra\_79\_lift\_isolate\_bounded}). Sub-step of \texttt{infra\_79\_general}.

\textbf{Theorem} (\texttt{infra\_79\_existence\_at\_bounded}). Under the hypotheses displayed in its signature, \texttt{∃ (Y : P.scheme.Object μ hμ.1.1) (f : SystemArrow K oneVertexShape (P.scheme.asSystem \_ X) (P.scheme.asSystem \_ Y)) (hf : P.scheme.permitted (X := X) (Y := Y) f) (b : …}.

\textbf{Theorem} (\texttt{infra\_79\_general}). Under the hypotheses displayed in its signature, \texttt{infra\_79\_general\_statement P}.

\textbf{Theorem} (\texttt{infra\_713\_realize\_infinite}). Definition 7.7 for the mark is clause (2).

\textbf{Theorem} (\texttt{infra\_713\_realize}). Under the hypotheses displayed in its signature, \texttt{infra\_713\_realize\_statement P}.

\textbf{Theorem} (\texttt{infra\_78\_satisfiesContinuity\_congr}). Under the hypotheses displayed in its signature, \texttt{SatisfiesContinuityTied p'}.

\textbf{Theorem} (\texttt{infra\_79\_existence\_general}). Under the hypotheses displayed in its signature, \texttt{∃ (Y : P.scheme.Object μ hμ.1.1) (f : SystemArrow K oneVertexShape (P.scheme.asSystem \_ X) (P.scheme.asSystem \_ Y)) (hf : P.scheme.permitted (X := X) (Y := Y) f) (b : …}.

\textbf{Theorem} (\texttt{infra\_79\_primeness\_mixed\_bounded}). Under the hypotheses displayed in its signature, \texttt{∃ h : SystemArrow K oneVertexShape (P.scheme.asSystem hμ Y) (P.scheme.asSystem hν N), P.scheme.permitted (X := Y) (Y := N) h ∧ SystemArrow.comp f h = g ∧ ∀ i, h.onVertex …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/Prop78General.lean}{AEC/Section7/Prop78General.lean}}\par\smallskip

\subsubsection{\texorpdfstring{General proposition 7 8 scheme}{General proposition 7 8 scheme}}\label{lean:AEC.Section7.general_proposition_7_8_scheme}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.ClosureLevel} (sections/07-isolation.tex, lines 337--339).}\par\smallskip

\textbf{Theorem} (\texttt{general\_proposition\_7\_8\_scheme}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (X : W.Object μ hμ) (p : TupleOver K S W hμ X) (θ : Cardinal.\{u\}), ℵ₀ ≤ θ → θ < μ → (Finite p.idx ∨ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/general_proposition_7_8_scheme.lean}{AEC/Section7/general\_proposition\_7\_8\_scheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Prop 7.8 assembly for \texttt{p} realized at the level of \texttt{X} (\texttt{infra\_78\_matrix\_assembly\_level})}{Prop 7.8 assembly for p realized at the level of X (infra\_78\_matrix\_assembly\_level)}}\label{lean:AEC.Section7.AssemblyLevel}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 343--351 --- proof of Proposition 7.8}
\emph{Proof.}\enspace We prove the more general statement. Fix a bounded approximation list
$I_p$ in $X$ which determines $p$ at a sufficient testing arity. Choose
a much larger eligible level $\kappa$ and a cardinal $\rho$ such that
\[
 \lambda<\rho=\rho^\lambda,
 \qquad \rho^+<\kappa.
\]
Require $\rho$ to dominate the approximation and small-hull costs at
arity $\lambda$, and choose $\kappa$ after those set-sized bounds.
\end{sourcequote}

\texttt{infra\_78\_matrix\_assembly\_level\_statement} is the full claim: the \texttt{proposition\_7\_8} conclusion, on the tail \texttt{infra\_78\_closedTail P}, for every finite-tuple \texttt{p} over \texttt{X} realized at the level of \texttt{X} (\texttt{p.ν = λ}).

For \texttt{λ} in the closed tail and infinite \texttt{θ < λ}: \texttt{ρ = 2\textasciicircum{}λ} (\texttt{λ < ρ = ρ\textasciicircum{}λ}), a matrix level \texttt{κ > ρ⁺} closed at \texttt{λ} and at \texttt{θ}, and \texttt{λ} closed at \texttt{infra\_76\_sigma2 θ} (the descent parameter \texttt{σd = θ}). \textasteriskcentered{} \texttt{infra\_78\_seq\_diagram\_transfer} (proved): an approximation sequence for \texttt{p} (the list \texttt{I\_p}, fixed in \texttt{X} before the matrix) is one for any tuple with the same small-test diagrams (the mark restricted to \texttt{X} at the isolated stage). \textasteriskcentered{} \texttt{infra\_78\_stage\_transport} (\texttt{StageTransport.lean}), \texttt{infra\_78\_seed\_stage} (\texttt{SeedStage.lean}) and the final glue \texttt{infra\_78\_matrix\_assembly\_level} (\texttt{AssemblyGlue.lean}): all proved (cycles 65-66).

\textbf{Definition} (\texttt{infra\_78\_matrix\_assembly\_level\_statement}). \textbf{Full claim of \texttt{infra\_78\_matrix\_assembly\_level}} (proved in \texttt{AssemblyGlue.lean}). The \texttt{proposition\_7\_8} conclusion on the tail \texttt{infra\_78\_closedTail P} for \texttt{p} realized at the level of \texttt{X}.

\textbf{Theorem} (\texttt{infra\_78\_assembly\_levels}). Paper: "Choose a much larger eligible level \texttt{κ} and a cardinal \texttt{ρ} such that \texttt{λ < ρ = ρ\textasciicircum{}λ}, \texttt{ρ⁺ < κ} ... first choose a sufficiently large power \texttt{2\textasciicircum{}ξ} with \texttt{ξ ≥ λ} for \texttt{ρ}, and then choose an eligible \texttt{κ} above \texttt{ρ⁺} and all remaining bounds." Here \texttt{ξ = λ}, \texttt{σ = λ} and the descent parameter \texttt{σd = θ}.

\textbf{Definition} (\texttt{infra\_78\_seq\_diagram\_transfer}). \textbf{Approximation sequences transfer along equal small-test diagrams (proved).} Paper: "Fix a bounded approximation list \texttt{I\_p} in \texttt{X} which determines \texttt{p} at a sufficient testing arity"; the same list is an approximation sequence for any tuple over \texttt{X} with the same diagrams on tests of size \texttt{≤ τ} (here: the mark restricted to \texttt{X} at the isolated stage).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/AssemblyLevel.lean}{AEC/Section7/AssemblyLevel.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Uniform testing on designated parts for an abstract natural diagram relation}{Uniform testing on designated parts for an abstract natural diagram relation}}\label{lean:AEC.Section7.GeneralDesignatedTesting}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.AssemblyLevel} (sections/07-isolation.tex, lines 343--351).}\par\smallskip

\texttt{AEC/Section4/DesignatedTesting.lean} proves Proposition 6.3 for designated parts for the natural diagrams of an order presentation. This file runs the same argument for any \texttt{NatRel}, the form used by the natural diagrams of a natural presentation of a working scheme (Section 6), exactly as \texttt{GeneralPlacedTesting.lean} does for Proposition 4.8. Designated terms are those whose label and positions lie in one part of a finite family (\texttt{Designated}).

\textbf{Definition} (\texttt{AgreeOnTerms}). \textbf{Agreement on a set \texttt{Y} of terms.}

\textbf{Theorem} (\texttt{AgreeOnTerms.along}). Under the hypotheses displayed in its signature, \texttt{N.AgreeOnTerms P₂ P₂' Y}.

\textbf{Theorem} (\texttt{AgreeOnTerms.of\_base\_change}). Under the hypotheses displayed in its signature, \texttt{N.AgreeOnTerms P₁ P₁' Y₁}.

\textbf{Theorem} (\texttt{AgreeOnTerms.reindex}). Under the hypotheses displayed in its signature, \texttt{N.AgreeOnTerms (P.reindex ε) (P'.reindex ε) Y}.

\textbf{Definition} (\texttt{cBadVector}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{exists\_cFrozenBound}). Under the hypotheses displayed in its signature, \texttt{∃ κ : Cardinal.\{u\}, ∀ w, N.cBadVector 𝒜 F w → ∃ v, (∀ c, v c ≤ w c) ∧ ∃ W : CLayout F v, ¬ N.AgreeOnTerms W.plc W.plc' \{t | Designated 𝒜 W.κ t\} ∧ \#W.I ≤ κ}.

\textbf{Definition} (\texttt{cFrozenBound}). A construction producing a term of \texttt{Cardinal.\{u\}}.

\textbf{Theorem} (\texttt{cFrozenBound\_spec}). Under the hypotheses displayed in its signature, \texttt{∃ v, (∀ c, v c ≤ w c) ∧ ∃ W : CLayout F v, ¬ N.AgreeOnTerms W.plc W.plc' \{t | Designated 𝒜 W.κ t\} ∧ \#W.I ≤ N.cFrozenBound 𝒜 F}.

\textbf{Definition} (\texttt{cFrozenBoundAt}). A construction producing a term of \texttt{Cardinal.\{u\}}.

\textbf{Theorem} (\texttt{cFrozenBound\_le\_cFrozenBoundAt}). Under the hypotheses displayed in its signature, \texttt{N.cFrozenBound 𝒜 F ≤ N.cFrozenBoundAt 𝒜 σ}.

\textbf{Theorem} (\texttt{exists\_small\_disagreement\_of\_cfrozen}). Under the hypotheses displayed in its signature, \texttt{∃ X : Set I, \#X ≤ N.cFrozenBound 𝒜 F ∧ ¬ N.AgreeOnTerms (\{ J := L, f := e, z := fun a => SupportTerm.along ιT (F.F.z a) \} : Placement lab arity I ↥F.F.A) \{ J := L, f := …}.

\textbf{Theorem} (\texttt{exists\_small\_cdisagreement}). Under the hypotheses displayed in its signature, \texttt{∃ X : Set I, \#X ≤ N.cFrozenBoundAt 𝒜 σ ∧ ¬ N.AgreeOnTerms (\{ J := L, f := e, z := z \} : Placement lab arity I α) \{ J := L, f := e, z := z' \} \{t | Designated 𝒜 κ t ∧ …}.

\textbf{Definition} (\texttt{cTestBound}). The testing bound, increased to an infinite nondecreasing function that also bounds the number of terms on a set of positions.

\textbf{Theorem} (\texttt{cTestBound\_mono}). Under the hypotheses displayed in its signature, \texttt{N.cTestBound 𝒜 σ ≤ N.cTestBound 𝒜 τ}.

\textbf{Theorem} (\texttt{aleph0\_le\_cTestBound}). Under the hypotheses displayed in its signature, \texttt{aleph0 ≤ N.cTestBound 𝒜 σ}.

\textbf{Theorem} (\texttt{cFrozenBoundAt\_le\_cTestBound}). Under the hypotheses displayed in its signature, \texttt{N.cFrozenBoundAt 𝒜 σ ≤ N.cTestBound 𝒜 σ}.

\textbf{Definition} (\texttt{DesignatedTester}). \textbf{Uniform testing on designated parts, as a property of \texttt{g}.}

\textbf{Theorem} (\texttt{exists\_designatedTester}). Under the hypotheses displayed in its signature, \texttt{∃ g : Cardinal.\{u\} → Cardinal.\{u\}, (∀ σ τ, σ ≤ τ → g σ ≤ g τ) ∧ (∀ σ, aleph0 ≤ g σ) ∧ N.DesignatedTester 𝒜 g}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/GeneralDesignatedTesting.lean}{AEC/Section7/GeneralDesignatedTesting.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Prop 7.8: the seed stage (\texttt{infra\_78\_seed\_stage})}{Prop 7.8: the seed stage (infra\_78\_seed\_stage)}}\label{lean:AEC.Section7.SeedStage}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.AssemblyLevel} (sections/07-isolation.tex, lines 343--351).}\par\smallskip

Paper: "Extend \texttt{X} by a presentation arrow to a level-\texttt{κ} object \texttt{X\_0}, and choose \texttt{Y\_0 ≥ X\_0} containing a realization \texttt{b} of the free lift of \texttt{p} ... Fix a bounded approximation list \texttt{I\_p} in \texttt{X} which determines \texttt{p} at a sufficient testing arity ... put \texttt{I\_p} and the coordinates of \texttt{b} into \texttt{R\_0}."

\texttt{infra\_78\_presentation\_arrow} (proved): a level-\texttt{κ} object \texttt{X\_0} with an arrow \texttt{X → X\_0} (chart of \texttt{X} followed by the order arrow \texttt{E(ν) → E(κ)}). \textasteriskcentered{} \texttt{infra\_78\_tiedFreeMixed\_left\_congr} (proved): mixed tied freeness is invariant under replacing the restricted type by one with the same small-test diagrams over the base. \textasteriskcentered{} \texttt{infra\_78\_seed\_lift} (proved): \texttt{Y\_0}, the pair \texttt{p0 : X\_0 → Y\_0} and the mark \texttt{b0}, with the mark restricted to \texttt{X} agreeing with \texttt{p} on small tests and tied free over \texttt{X} along \texttt{ι0} (mark form used by the matrix). \textasteriskcentered{} \texttt{infra\_78\_seed\_stage} (proved): the full seed — the above, a Lemma 6.9 approximation sequence for \texttt{p} at arity \texttt{≥ max(λ', g σ + ls K)} with long index, and for every seed set \texttt{infra\_78\_seedSet I b0 y} with \texttt{|I| ≤ ρ} (e.g. \texttt{ι0 '' anchors}, \texttt{infra\_78\_anchorSet\_card}): base map the identity, invariant (5), seeds \texttt{⊆ R\_0}, \texttt{|R\_0| ≤ ρ}, \texttt{R\_0} pair-closed, \texttt{S\_0 ≠ ∅}.

\textbf{Theorem} (\texttt{infra\_78\_presentation\_arrow}). \textbf{A presentation arrow to a higher level (proved).}

\textbf{Theorem} (\texttt{infra\_78\_tiedFreeMixed\_left\_congr}). \textbf{Mixed tied freeness depends only on the small-test diagrams of the restricted type (proved).}

\textbf{Theorem} (\texttt{infra\_78\_seed\_lift}). \textbf{The seed lift (proved).} \texttt{X\_0} at level \texttt{κ} with \texttt{ι0 : X → X\_0}, the mixed tied free lift of \texttt{p} realized in \texttt{Y\_0} (pair \texttt{p0 : X\_0 → Y\_0}, mark \texttt{b0}), in the mark form of the matrix.

\textbf{Definition} (\texttt{infra\_78\_anchorSet}). The anchors of an approximation sequence (the coordinates of the list \texttt{I\_p} in \texttt{X}).

\textbf{Theorem} (\texttt{infra\_78\_anchorSet\_card}). Under the hypotheses displayed in its signature, \texttt{\#(infra\_78\_anchorSet seq) < ν}.

\textbf{Definition} (\texttt{infra\_78\_anchorImage}). The anchors pushed into \texttt{X\_0} along \texttt{ι0} (the \texttt{X}-side seeds \texttt{ι(I\_p)}).

\textbf{Theorem} (\texttt{infra\_78\_seed\_stage}). \textbf{\texttt{infra\_78\_seed\_stage} (proved).} The full seed of the Prop 7.8 matrix: \texttt{X\_0}, \texttt{ι0}, \texttt{Y\_0}, \texttt{p0}, \texttt{b0} (\texttt{infra\_78\_seed\_lift}); a Lemma 6.9 approximation sequence for \texttt{p} at testing arity \texttt{≥ max(λ', g σ + ls K)} with long index (\texttt{infra\_78\_tied\_at\_mixed}); and the seed stage with base map the identity and seeds \texttt{ι0(I\_p) ∪ b ∪ \{y\}}: invariant (5), seeds in \texttt{R\_0}, \texttt{|R\_0| ≤ ρ}, \texttt{R\_0} pair-closed, \texttt{S\_0 ≠ ∅}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/SeedStage.lean}{AEC/Section7/SeedStage.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The anchor list I\_p}{The anchor list I\_p}}\label{lean:AEC.Section7.infra_78s_anchors}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.AssemblyLevel} (sections/07-isolation.tex, lines 343--351).}\par\smallskip

- note: piece of \texttt{infra\_78s\_pair}. "determines p at a sufficient testing arity" is \texttt{General.Determines78}: diagrams over queries of size at most the list's test size determine the type. Proof: Lemma 6.9 for any scheme (\texttt{infra\_69s\_exists\_seq}) at the test size \texttt{g(|p| + ℵ₀)} of Theorem 6.6's testing bound (\texttt{infra\_72\_differing\_test the source infra\_610s\_unique}.

\textbf{Theorem} (\texttt{infra\_78s\_anchors}). The anchors \texttt{I\_p}: an approximation sequence for \texttt{p} determining \texttt{p}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_anchors.lean}{AEC/Section7/infra\_78s\_anchors.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Engine instantiation — the levels ρ, κ, the seed and the recursion producing the matrix}{Engine instantiation the levels rho, kappa, the seed and the recursion producing the matrix}}\label{lean:AEC.Section7.infra_78s_engine}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.AssemblyLevel} (sections/07-isolation.tex, lines 343--351).}\par\smallskip

This module establishes the following: engine instantiation — the levels ρ, κ, the seed and the recursion producing the matrix.

\textbf{Theorem} (\texttt{infra\_78s\_engine}). \textbf{Engine instantiation.} The matrix exists, with closure requirements 1, 2 and the successor dichotomy at every stage of cofinality \texttt{> λ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_engine.lean}{AEC/Section7/infra\_78s\_engine.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The matrix at a much larger level κ and the shrink to a level-λ pair A ≤ U, with an isomorphism X ≃ A …}{The matrix at a much larger level kappa and the shrink to a level-lambda pair A U, with an isomorphism X A ...}}\label{lean:AEC.Section7.infra_78s_pair}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.AssemblyLevel} (sections/07-isolation.tex, lines 343--351).}\par\smallskip

- note: piece of \texttt{general\_proposition\_7\_8\_scheme}.

\textbf{Theorem} (\texttt{infra\_78s\_pair}). The output of the matrix and shrinking steps of Proposition 7.8: at a level \texttt{κ} of any given unbounded class, \texttt{X\_i ≤ Y\_i}, and a level-\texttt{λ} pair \texttt{A ≤ U} inside it with \texttt{X ≃ A} carrying \texttt{p} to \texttt{tp(b/A)}; every \texttt{(b, c)} with \texttt{|c| ≤ θ} from \texttt{U} has an isolated tied-free lift to \texttt{X\_i}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_pair.lean}{AEC/Section7/infra\_78s\_pair.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The levels ρ and κ}{The levels rho and kappa}}\label{lean:AEC.Section7.infra_78s_en_levels}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 351--356 --- proof of Proposition 7.8}
Such
choices exist: first choose a sufficiently large power $2^\xi$ with
$\xi\geq\lambda$ for $\rho$, and then choose an eligible $\kappa$
above $\rho^+$ and all remaining bounds. Extend $X$ by a presentation
arrow to a level-$\kappa$ object $X_0$, and choose $Y_0\geq X_0$
containing a realization $b$ of the free lift of $p$.
\end{sourcequote}

- note: piece of \texttt{infra\_78s\_engine}.

\textbf{Theorem} (\texttt{infra\_78s\_en\_levels}). \textbf{The levels.} In any unbounded class \texttt{T'} there is \texttt{κ} with \texttt{λ < ρ = ρ\textasciicircum{}λ}, \texttt{ρ⁺ < κ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_en_levels.lean}{AEC/Section7/infra\_78s\_en\_levels.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The presentation arrow \texttt{X → X\_0} to a larger level}{The presentation arrow X X\_0 to a larger level}}\label{lean:AEC.Section7.infra_78s_es_present}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_78s_en_levels} (sections/07-isolation.tex, lines 351--356).}\par\smallskip

- proof: chart \texttt{X ≅ G(λ)} (all level-\texttt{λ} objects are isomorphic: the empty diagram), followed by the presentation arrow of the initial-segment embedding \texttt{λ ↪ κ} of the level orders. - note: piece of \texttt{infra\_78s\_en\_seed}; general-scheme counterpart of \texttt{infra\_78\_presentation\_arrow}.

\textbf{Theorem} (\texttt{infra\_78s\_es\_present}). \textbf{A presentation arrow to a larger level.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_es_present.lean}{AEC/Section7/infra\_78s\_es\_present.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The seed's mark realizes p — a tuple over \texttt{X} hosted at the larger level \texttt{κ} whose bounded}{The seed's mark realizes p a tuple over X hosted at the larger level kappa whose bounded}}\label{lean:AEC.Section7.infra_78s_es_galois}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_78s_en_levels} (sections/07-isolation.tex, lines 351--356).}\par\smallskip

- proof: a level-\texttt{λ} copy of the tuple (Definition 5.2(2), mixed downward closure, \texttt{infra\_713s\_level\_copy}) has the bounded diagrams of \texttt{p}, hence its type (the testing theorem, \texttt{infra\_72\_differing\_test the source λ} (\texttt{infra\_79s\_compress}) and amalgamated with the large host over the copy at \texttt{κ} (Corollary 6.7 placement, \texttt{infra\_67s\_amalgam\_at\_mu}). - note: piece of \texttt{infra\_78s\_en\_seed}.

\textbf{Theorem} (\texttt{infra\_78s\_es\_galois}). \textbf{Cross-level realization.} At levels \texttt{λ < κ} of an eligible subclass, a tuple \texttt{r} over a level-\texttt{λ} object \texttt{X}, hosted at level \texttt{κ}, whose diagrams over queries of size \texttt{< λ} agree with those of \texttt{p} (hosted at \texttt{λ}), has the Galois type of \texttt{p}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_es_galois.lean}{AEC/Section7/infra\_78s\_es\_galois.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The seed (X\_0, Y\_0 and the mark b)}{The seed (X\_0, Y\_0 and the mark b)}}\label{lean:AEC.Section7.infra_78s_en_seed}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_78s_en_levels} (sections/07-isolation.tex, lines 351--356).}\par\smallskip

- note: piece of \texttt{infra\_78s\_engine} (input of \texttt{infra\_78s\_en\_build}); general-scheme counterpart of SeedStage.lean.

\textbf{Theorem} (\texttt{infra\_78s\_en\_seed}). \textbf{The seed.} At the levels of an eligible subclass, a level-\texttt{λ} \texttt{X} has a presentation arrow \texttt{X → X\_0} to a level-\texttt{κ} object and \texttt{X\_0 ≤ Y\_0} containing a realization \texttt{b} of the tied free lift of \texttt{p}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_en_seed.lean}{AEC/Section7/infra\_78s\_en\_seed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Instantiating the coherent-chain engine for the \texttt{ρ⁺} matrix (grokbot cycle 50)}{Instantiating the coherent-chain engine for the rho+ matrix (grokbot cycle 50)}}\label{lean:AEC.Section7.MatrixEngine}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 358--373 --- proof of Proposition 7.8}
We construct continuous pairs
\[
 X_i\leq Y_i\qquad(i\leq\rho^+)
\]
at level $\kappa$, with a single fixed $b$ in all the upper objects.
The invariant on the marked marginal is
\begin{equation}
 \tp(b/X_i)=\tp(b/X_0)^{\mathrm{fr}}_{X_i}.
\end{equation}
For $i<\rho^+$, we also keep increasing continuous sets
\[
 R_i\subseteq X_i,\qquad S_i\subseteq Y_i,\qquad
 R_i\subseteq S_i,\qquad |R_i|,|S_i|\leq\rho,
\]
with $I_p\subseteq R_i$ and $b\subseteq S_i$. They are bookkeeping
sets, not additional structure on the objects.
\end{sourcequote}

Split of \texttt{infra\_78\_engine\_matrix\_instantiate}.

\textbf{Fixed carrier (checked, not assumed).} In the single-model scheme the objects at level \texttt{κ} are \texttt{SMObject K κ}, i.e. \texttt{K}-structures on the fixed type \texttt{κ.ord.ToType} (\texttt{SingleModelData.scheme}, \texttt{Object := fun μ \_ => SMObject K μ}), so every object the successor and limit steps produce (they are all objects of \texttt{P.scheme} at level \texttt{κ}) lives on \texttt{κ.ord.ToType}; \texttt{infra\_78\_carrier\_fixed} checks this by \texttt{rfl}. \textasteriskcentered{} \textbf{Plain-map / arrow conversion} (\texttt{infra\_78\_IsArr}, \texttt{infra\_78\_toArr}, \texttt{infra\_78\_plain}): an arrow is determined by its plain carrier map (\texttt{infra\_78\_arrow\_ext}), and identity and composition of plain maps correspond to \texttt{SystemArrow.refl} / \texttt{SystemArrow.comp}. \textasteriskcentered{} \textbf{Pair chains} (\texttt{infra\_78\_pairMatrix}): stages are \texttt{Infra78Stage} (pair \texttt{X → Y} as a plain map with arrow witness, plus extra non-dependent data \texttt{e : E}), steps are pairs of plain maps. Feeding \texttt{infra\_78\_coherent\_chain\_engine} any successor operator producing commuting stage arrows, with the limit operator built from \texttt{infra\_78\_limit\_pair} (under \texttt{ρ⁺ < κ}), yields an \texttt{Infra78Matrix} with \texttt{IdLaw}, \texttt{CompLaw}, \texttt{ContAtLimits}, and its stages computed by the successor operator at successors (\texttt{infra\_78\_pairMatrix\_succ}), by the union at limits (\texttt{infra\_78\_pairMatrix\_limit}) and by the seed at the minimum.

\textbf{Definition} (\texttt{infra\_78\_IsArr}). A plain carrier map is an arrow \texttt{X → Y} of the scheme.

\textbf{Definition} (\texttt{infra\_78\_plain}). The plain map of an arrow.

\textbf{Definition} (\texttt{infra\_78\_toArr}). A construction producing a term of \texttt{SystemArrow K oneVertexShape (P.scheme.asSystem hκ X) (P.scheme.asSystem hκ Y)}.

\textbf{Theorem} (\texttt{infra\_78\_toArr\_apply}). Under the hypotheses displayed in its signature, \texttt{(infra\_78\_toArr h).onVertex PUnit.unit x = f x}.

\textbf{Theorem} (\texttt{infra\_78\_arrow\_ext}). Under the hypotheses displayed in its signature, \texttt{a = b}.

\textbf{Theorem} (\texttt{infra\_78\_isArr\_plain}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_IsArr X Y (infra\_78\_plain a)}.

\textbf{Theorem} (\texttt{infra\_78\_toArr\_plain}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_toArr (infra\_78\_isArr\_plain a) = a}.

\textbf{Theorem} (\texttt{infra\_78\_isArr\_id}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_IsArr X X id}.

\textbf{Theorem} (\texttt{infra\_78\_isArr\_comp}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_IsArr X Z (g ∘ f)}.

\textbf{Theorem} (\texttt{infra\_78\_toArr\_comp}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_toArr hgf = SystemArrow.comp (infra\_78\_toArr hf) (infra\_78\_toArr hg)}.

\textbf{Structure} (\texttt{Infra78Stage}). The data packaged in its fields, as displayed in the listing.

\textbf{Definition} (\texttt{Infra78Step}). Plain step data: maps on the \texttt{X} and \texttt{Y} carriers.

\textbf{Definition} (\texttt{infra\_78\_stepId}). A construction producing a term of \texttt{Infra78Step κ}.

\textbf{Definition} (\texttt{infra\_78\_stepComp}). A construction producing a term of \texttt{Infra78Step κ}.

\textbf{Definition} (\texttt{infra\_78\_StageArr}). A plain step is an arrow of stages: both maps are arrows and the square commutes.

\textbf{Definition} (\texttt{infra\_78\_ChainOK}). The chain laws below \texttt{k} for restricted plain data.

\textbf{Definition} (\texttt{infra\_78\_LimSpec}). What the limit operator must deliver: a cocone of stage arrows, compatible with the chain, with extra data \texttt{eF} of the limit pair and cocone, jointly covering both carriers (continuity at the limit).

\textbf{Theorem} (\texttt{infra\_78\_limSpec\_exists}). The limit stage exists (from \texttt{infra\_78\_limit\_pair}, under \texttt{ρ⁺ < κ}).

\textbf{Definition} (\texttt{infra\_78\_pairLop}). The limit operator: a stage meeting \texttt{infra\_78\_LimSpec} (chosen), or a dummy if none.

\textbf{Theorem} (\texttt{infra\_78\_pairLop\_spec}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_LimSpec cf mf (limE k cf mf) (infra\_78\_pairLop s0 limE k cf mf)}.

\textbf{Definition} (\texttt{infra\_78\_pcObj}). Stage \texttt{k} of the plain-data matrix recursion.

\textbf{Definition} (\texttt{infra\_78\_pcMap}). The plain step from stage \texttt{i} to stage \texttt{k}.

\textbf{Theorem} (\texttt{infra\_78\_stageArr\_id}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_StageArr s s infra\_78\_stepId}.

\textbf{Theorem} (\texttt{infra\_78\_stageArr\_comp}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_StageArr s w (infra\_78\_stepComp f g)}.

\textbf{Theorem} (\texttt{infra\_78\_pairChain\_laws}). The engine laws for the plain-data matrix recursion.

\textbf{Definition} (\texttt{infra\_78\_pairMatrix}). \textbf{The \texttt{ρ⁺} matrix from the plain-data recursion.} Objects are the engine stages, steps are the plain maps turned back into arrows (\texttt{infra\_78\_toArr}); no casts.

\textbf{Theorem} (\texttt{infra\_78\_pairMatrix\_stepX\_apply}). Under the hypotheses displayed in its signature, \texttt{((infra\_78\_pairMatrix hρκ s0 sop limE hsop).stepX h).onVertex PUnit.unit x = (infra\_78\_pcMap s0 sop limE i j).1 x}.

\textbf{Theorem} (\texttt{infra\_78\_pairMatrix\_stepY\_apply}). Under the hypotheses displayed in its signature, \texttt{((infra\_78\_pairMatrix hρκ s0 sop limE hsop).stepY h).onVertex PUnit.unit x = (infra\_78\_pcMap s0 sop limE i j).2 x}.

\textbf{Theorem} (\texttt{infra\_78\_pairMatrix\_pair\_apply}). Under the hypotheses displayed in its signature, \texttt{((infra\_78\_pairMatrix hρκ s0 sop limE hsop).pair i).onVertex PUnit.unit x = (infra\_78\_pcObj s0 sop limE i).p x}.

\textbf{Theorem} (\texttt{infra\_78\_pairMatrix\_idLaw}). Identity law of the recursion matrix.

\textbf{Theorem} (\texttt{infra\_78\_pairMatrix\_compLaw}). Composition law of the recursion matrix.

\textbf{Theorem} (\texttt{infra\_78\_pairMatrix\_limit}). At a limit stage the recursion matrix is given by the limit operator on the earlier stages.

\textbf{Theorem} (\texttt{infra\_78\_pairMatrix\_contAtLimits}). Continuity at limits of the recursion matrix.

\textbf{Theorem} (\texttt{infra\_78\_pairMatrix\_succ}). At a successor stage the recursion matrix is given by the successor operator.

\textbf{Theorem} (\texttt{infra\_78\_pairMatrix\_min}). At the least stage the recursion matrix is the seed \texttt{s0}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/MatrixEngine.lean}{AEC/Section7/MatrixEngine.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Prop 7.8: the seed mark carried to every matrix stage (\texttt{infra\_78\_stage\_transport})}{Prop 7.8: the seed mark carried to every matrix stage (infra\_78\_stage\_transport)}}\label{lean:AEC.Section7.StageTransport}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.MatrixEngine} (sections/07-isolation.tex, lines 358--373).}\par\smallskip

Paper: "Extend \texttt{X} by a presentation arrow to a level-\texttt{κ} object \texttt{X\_0}, and choose \texttt{Y\_0 ≥ X\_0} containing a realization \texttt{b} of the free lift of \texttt{p}. We construct continuous pairs \texttt{X\_i ≤ Y\_i} ... with a single fixed \texttt{b} in all the upper objects."

\texttt{infra\_78\_tiedFreeMixed\_forward} (generic): mixed tied freeness over \texttt{X} (along \texttt{ι0 : X → X\_0}) of a mark \texttt{b1} in \texttt{Y\_1 ≥ X\_0} moves forward along an arrow \texttt{h : Y\_1 → Y\_2} over \texttt{g : X\_0 → X\_k} (commuting square, \texttt{h b1 = b2}) to the mark \texttt{b2} restricted to \texttt{X\_0}; the small test diagrams over \texttt{X} are unchanged. \textasteriskcentered{} \texttt{infra\_78\_stage\_transport}: in the recursion matrix with seed base map the identity, at every stage \texttt{k} the base map is the \texttt{X}-step from the seed, the mark is the \texttt{Y}-step image of the seed mark, and the seed's mixed tied freeness over \texttt{X} and its small-test diagrams hold for the stage-\texttt{k} mark restricted to \texttt{X\_0} along the base map.

\textbf{Theorem} (\texttt{infra\_78\_tiedFreeMixed\_forward}). \textbf{Forward transport of mixed tied freeness along the upper arrow (proved).}

\textbf{Theorem} (\texttt{infra\_78\_stage\_transport}). \textbf{\texttt{infra\_78\_stage\_transport} (proved).} In the recursion matrix whose seed has the identity base map, at every stage \texttt{k} (from the least stage \texttt{i0}): the base map is the \texttt{X}-step, the mark is the \texttt{Y}-step image of the seed mark ("a single fixed \texttt{b} in all the upper objects"), and the seed's mixed tied freeness over \texttt{X} (along \texttt{ι0 : X → X\_0}) and its small-test diagrams over \texttt{X} hold for the stage-\texttt{k} mark restricted to \texttt{X\_0} along the base map \texttt{g}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/StageTransport.lean}{AEC/Section7/StageTransport.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The seed stage X\_0 ≤ Y\_0 with bookkeeping sets R\_0 = I\_p (moved to X\_0) and S\_0 = R\_0 ∪ b}{The seed stage X\_0 Y\_0 with bookkeeping sets R\_0 = I\_p (moved to X\_0) and S\_0 = R\_0 b}}\label{lean:AEC.Section7.infra_78s_eb_seed}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.MatrixEngine} (sections/07-isolation.tex, lines 358--373).}\par\smallskip

- note: piece of \texttt{infra\_78s\_eb\_matrix}; counterpart of the single-model seed stage of \texttt{infra\_78\_pairMatrix}.

\textbf{Theorem} (\texttt{infra\_78s\_eb\_seed}). \textbf{The seed stage.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_eb_seed.lean}{AEC/Section7/infra\_78s\_eb\_seed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The mark keeps realizing p at a limit stage — the Galois type of b over X is unchanged when the pair X\_a ≤ …}{The mark keeps realizing p at a limit stage the Galois type of b over X is unchanged when the pair X\_a ...}}\label{lean:AEC.Section7.infra_78s_el_galois}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.MatrixEngine} (sections/07-isolation.tex, lines 358--373).}\par\smallskip

- note: piece of \texttt{infra\_78s\_eb\_limit}; the diagrams over small queries in X are preserved by the leg Y\_a → Y\_∞ (\texttt{infra\_78s\_es\_galois}).

\textbf{Theorem} (\texttt{infra\_78s\_el\_galois}). \textbf{The mark type at a union.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_el_galois.lean}{AEC/Section7/infra\_78s\_el\_galois.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 375--376 --- proof of Proposition 7.8}
Here are the two closure requirements at a stage $i$ with
$\cf(i)>\lambda$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 378--381 --- proof of Proposition 7.8}
(1)\enspace Any specified at-most-$\lambda$ sets of base and top parameters
from $R_i,S_i$ are contained in a pair $A\leq V$ of level-$\lambda$
subobjects of $X_i\leq Y_i$, with $A\subseteq R_i$ and
$V\subseteq S_i$.
\end{sourcequote}

\subsubsection{\texorpdfstring{The cofinality of a stage \texttt{i < ρ⁺} of the matrix ("a stage i with cf(i) > λ")}{The cofinality of a stage i < rho+ of the matrix ("a stage i with cf(i) > lambda")}}\label{lean:AEC.Section7.infra_78s_matrix}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 382--386 --- proof of Proposition 7.8}
(2)\enspace Every tuple $d$ of length at most $\lambda$ from $S_i$ has a
sequence of at least $\lambda$ copies inside $R_i$ computing its
actual type over $X_i$ on all tests of size less than $\lambda$.
For every subtuple and each such parameter test $Z$, all but at most
$|Z|+\aleph_0$ of the copies give its joint $D$-diagram.
\end{sourcequote}

The stage index is \texttt{(ρ⁺).ord.ToType} (stages \texttt{i < ρ⁺}), as in the single-model matrix (\texttt{AEC/Section7/MatrixEngine.lean}).

\textbf{Definition} (\texttt{General.stageCof78}). The cofinality of a stage \texttt{i < ρ⁺} of the matrix ("a stage i with cf(i) > λ").

\textbf{Definition} (\texttt{General.Determines78}). "a bounded approximation list I\_p in X which determines p at a sufficient testing arity" : the list is long, its test size is below the level, and diagrams over queries of size at most its test size determine the type over \texttt{X}.

\textbf{Structure} (\texttt{General.Matrix78}). The data packaged in its fields, as displayed in the listing.

\textbf{Definition} (\texttt{joint}). The joint \texttt{(b, d)} of the mark with a list \texttt{d} from \texttt{Y\_i}, as a tuple over \texttt{X\_i}.

\textbf{Definition} (\texttt{Req1}). \textbf{Closure requirement 1} at stage \texttt{i} : "Any specified at-most-λ sets of base and top parameters from R\_i, S\_i are contained in a pair A ≤ V of level-λ subobjects of X\_i ≤ Y\_i, with A ⊆ R\_i and V ⊆ S\_i."

\textbf{Definition} (\texttt{Req2}). \textbf{Closure requirement 2} at stage \texttt{i the source ApproximationSequence.subtuple\_uniform}.)

\textbf{Definition} (\texttt{Dich}). \textbf{The successor dichotomy} at stage \texttt{i} : "if some list d of length at most λ from S\_i makes tp(b, d/X\_i) nonisolated relative to b, apply Proposition 7.3. It gives a same-level extension of X\_i in which this joint type has a nonfree extension ... The new base is the extension just chosen."

\textbf{Definition} (\texttt{Isolated}). A stage at which "all the required lists are isolated" : every list of length at most \texttt{λ} from \texttt{S\_i} is isolated jointly with \texttt{b}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_matrix.lean}{AEC/Section7/infra\_78s\_matrix.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The recursion proper — continuous pairs X\_i ≤ Y\_i (i < ρ⁺) from the seed, with bookkeeping sets and invariant …}{The recursion proper continuous pairs X\_i Y\_i (i < rho+) from the seed, with bookkeeping sets and invariant ...}}\label{lean:AEC.Section7.infra_78s_eb_matrix}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 389--393 --- proof of Proposition 7.8}
We explain how to arrange the requirements; in particular, they do not
amount to assuming a small saturated submodel. At successor stages,
process all at-most-$\lambda$ lists in the current parameter sets.
There are at most $\rho^\lambda=\rho$ of them. Mixed
L\"owenheim--Skolem supplies the requested level-$\lambda$ pairs.
\end{sourcequote}

- note: piece of \texttt{infra\_78s\_en\_build}; general-scheme counterpart of the single-model MatrixEngine / MatrixOperators / RnextClosure / SuccessorStep / LimitStep.

\textbf{Definition} (\texttt{BkSucc1}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{BkSucc2}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_78s\_eb\_matrix}). \textbf{The recursion proper.} From the seed, a matrix whose successor stages serve the requests of the preceding stage and carry the successor dichotomy.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_eb_matrix.lean}{AEC/Section7/infra\_78s\_eb\_matrix.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Mixed Löwenheim–Skolem pairs — a level-λ pair inside a level-κ pair covering a given small part}{Mixed LowenheimSkolem pairs a level-lambda pair inside a level-kappa pair covering a given small part}}\label{lean:AEC.Section7.infra_78s_scc_pair}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_78s_eb_matrix} (sections/07-isolation.tex, lines 389--393).}\par\smallskip

- note: piece of \texttt{infra\_78s\_sc\_close}; general-scheme counterpart of \texttt{infra\_78\_mixed\_ls\_pair} (MixedLevel.lean). Proof: Definition 5.2(2) mixed downward closure twice and factorization through the image (\texttt{infra\_79s\_factorImage}).

\textbf{Theorem} (\texttt{infra\_78s\_scc\_pair}). \textbf{Mixed Löwenheim–Skolem pair (scheme).}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_scc_pair.lean}{AEC/Section7/infra\_78s\_scc\_pair.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 6.9 copies of one top list in the base, with μ indices and the exception estimate}{Lemma 6.9 copies of one top list in the base, with mu indices and the exception estimate}}\label{lean:AEC.Section7.infra_78s_scc_copy}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 394--398 --- proof of Proposition 7.8}
Lemma~6.9 supplies copies of each top list in the
current base, at the test sizes below $\lambda$ and with the displayed
exception estimate. Their total number of coordinates is at most
$\rho$. Close the sets under these operations for $\lambda^+$ steps;
the size is still $\rho$.
\end{sourcequote}

- note: piece of \texttt{infra\_78s\_sc\_close}. Proof: Lemma 6.9 (\texttt{infra\_69s\_exists\_seq}) at κ with test size λ, restricted to λ of its indices (a subfamily keeps the exception estimate).

\textbf{Theorem} (\texttt{infra\_78s\_scc\_copy}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ κ, κ ∈ T → μ < κ → ℵ₀ ≤ μ → ∀ (hκ : κ ∈ W.eligible) \{X Y : W.Object κ hκ\} (j : SystemArrow K S (W.asSystem hκ X) (W.asSystem hκ Y)) (hj …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_scc_copy.lean}{AEC/Section7/infra\_78s\_scc\_copy.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The successor bookkeeping closure — enlarge the bookkeeping sets of a successor stage so that they serve all …}{The successor bookkeeping closure enlarge the bookkeeping sets of a successor stage so that they serve all ...}}\label{lean:AEC.Section7.infra_78s_sc_close}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_78s_scc_copy} (sections/07-isolation.tex, lines 394--398).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_78s\_sc\_close}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ κ ρ, μ ∈ T → κ ∈ T → ∀ (hμ : μ ∈ W.eligible) (hκ : κ ∈ W.eligible), μ < ρ → ρ \textasciicircum{} μ = ρ → Order.succ ρ < κ → ∀ (X : W.Object μ hμ) (p : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_sc_close.lean}{AEC/Section7/infra\_78s\_sc\_close.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Generic coherent-chain engine (\texttt{infra\_78\_coherent\_chain\_engine}, grokbot cycle 49)}{Generic coherent-chain engine (infra\_78\_coherent\_chain\_engine, grokbot cycle 49)}}\label{lean:AEC.Section7.ChainEngine}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 398--402 --- proof of Proposition 7.8}
If new elements are added later, repeat these
successor closures. At a limit $i$ of cofinality greater than $\lambda$,
every requested list was contained at an earlier stage. Local character
applied to that list, whose length is at most $\lambda<\cf(i)$, says
that its actual type over $X_i$ is free from some earlier stage.
\end{sourcequote}

Split of \texttt{infra\_78\_recursion\_plumbing}. Stages and maps are \emph{non-dependent} data \texttt{S}, \texttt{M} (for the Prop 7.8 matrix: objects on the fixed carrier \texttt{κ.ord.ToType} and raw maps between carriers), so the transfinite recursion is a plain \texttt{WellFounded.fix} with constant motive and needs no casts. A successor operator \texttt{sop} and a limit operator \texttt{lop} (fed the restricted earlier stages) produce each stage together with the maps into it from all earlier stages; validity of arrows (\texttt{Arr}), the identity law and the composition law are then proved by well-founded induction.

\textbf{Definition} (\texttt{infra\_78\_engineStep}). One step of the coherent-chain recursion: the stage at \texttt{k} and the maps into it from every index, computed from the earlier stages.

\textbf{Definition} (\texttt{infra\_78\_engine}). A construction producing a term of \texttt{ι → S × (ι → M)}.

\textbf{Theorem} (\texttt{infra\_78\_engine\_eq}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_engine s0 idM compM sop lop k = infra\_78\_engineStep s0 idM compM sop lop k (fun j \_ => infra\_78\_engine s0 idM compM sop lop j)}.

\textbf{Definition} (\texttt{infra\_78\_engineObj}). The object at stage \texttt{k} of the engine chain.

\textbf{Definition} (\texttt{infra\_78\_engineMap}). The map from stage \texttt{i} into stage \texttt{k} (meaningful for \texttt{i ≤ k}).

\textbf{Theorem} (\texttt{infra\_78\_covBy\_unique}). Under the hypotheses displayed in its signature, \texttt{β = β'}.

\textbf{Theorem} (\texttt{infra\_78\_engine\_succ\_eq}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_engineObj s0 idM compM sop lop k = (sop β (infra\_78\_engineObj s0 idM compM sop lop β)).1 ∧ ∀ i, infra\_78\_engineMap s0 idM compM sop lop i k = if i < k then …}.

\textbf{Theorem} (\texttt{infra\_78\_engine\_min\_eq}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_engineObj s0 idM compM sop lop k = s0 ∧ ∀ i, infra\_78\_engineMap s0 idM compM sop lop i k = idM}.

\textbf{Theorem} (\texttt{infra\_78\_engine\_lim\_eq}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_engineObj s0 idM compM sop lop k = (lop k (fun j => infra\_78\_engineObj s0 idM compM sop lop j.1) (fun i j => infra\_78\_engineMap s0 idM compM sop lop i.1 j.1)).1 …}.

\textbf{Theorem} (\texttt{infra\_78\_coherent\_chain\_engine}). \textbf{Generic coherent-chain engine.} From a successor operator \texttt{sop} and a limit operator \texttt{lop} (each producing valid arrows when fed a valid chain; \texttt{lop} only at limit indices), well-founded recursion yields a total chain of stages with arrows for all \texttt{i ≤ k}, satisfying the arrow, identity and composition laws, and computed by \texttt{sop} at successors and by \texttt{lop} at limits. Stages and maps are non-dependent data (\texttt{S}, \texttt{M}), so no casts are needed.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/ChainEngine.lean}{AEC/Section7/ChainEngine.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Concrete operators for the Prop 7.8 matrix recursion (grokbot cycle 51)}{Concrete operators for the Prop 7.8 matrix recursion (grokbot cycle 51)}}\label{lean:AEC.Section7.MatrixOperators}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.ChainEngine} (sections/07-isolation.tex, lines 398--402).}\par\smallskip

Split of \texttt{infra\_78\_matrix\_operators}; this file is the mark/base part (\texttt{infra\_78\_matrix\_mark\_ops}).

\texttt{infra\_78\_SuccSpec}: one successor step (commuting stage arrows, mark and base moved, \texttt{R} given by an update \texttt{Rnext}, invariant (5) at the new stage \texttt{infra\_78\_StageInv5}, and the successor dichotomy \texttt{infra\_78\_StageDich} for candidate lists \texttt{d}). \texttt{infra\_78\_succSpec\_exists}: it exists at any stage with invariant (5) (\texttt{infra\_78\_recursion\_succ\_stage}). \textasteriskcentered{} \texttt{infra\_78\_succOp}: the concrete successor operator (chosen spec, identity fallback), always a stage arrow (\texttt{infra\_78\_succOp\_stageArr}, the \texttt{hsop} input of \texttt{infra\_78\_pairMatrix}). \textasteriskcentered{} \texttt{infra\_78\_limMarkE}: limit data (mark and base moved along a cocone leg, \texttt{R} = union of images). \textasteriskcentered{} \texttt{infra\_78\_opMatrix\_succ}: successor stages of the resulting matrix meet the spec when the previous stage has invariant (5); \texttt{infra\_78\_opMatrix\_coherent}: mark/base coherence along all chain steps.

\textbf{Structure} (\texttt{Infra78MarkData}). The data packaged in its fields, as displayed in the listing.

\textbf{Definition} (\texttt{infra\_78\_stageMark}). The mark of a stage as occurrences in \texttt{Y}.

\textbf{Definition} (\texttt{infra\_78\_StageInv5}). Invariant (5) for a plain stage: the base map is an arrow \texttt{X\_b → X\_i} and the mark is tied free over \texttt{X\_b} along it.

\textbf{Definition} (\texttt{infra\_78\_StageDich}). The successor dichotomy in plain form (identity-type case: all candidates isolated; or a failing candidate with a nonfree extension along the \texttt{X}-step).

\textbf{Definition} (\texttt{infra\_78\_SuccSpec}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_78\_succSpec\_stageArr}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_StageArr s out.1 out.2}.

\textbf{Definition} (\texttt{infra\_78\_succOp}). \textbf{The concrete successor operator} of the Prop 7.8 recursion: a successor stage meeting \texttt{infra\_78\_SuccSpec} for the candidate lists \texttt{cand β s} (chosen), or the identity step if none exists (never used once invariant (5) is propagated).

\textbf{Theorem} (\texttt{infra\_78\_succOp\_spec}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_SuccSpec Xb Rnext (cand β s) s (infra\_78\_succOp Xb Rnext cand β s)}.

\textbf{Theorem} (\texttt{infra\_78\_succOp\_stageArr}). The concrete successor operator always produces stage arrows (the \texttt{hsop} input of \texttt{infra\_78\_pairMatrix}).

\textbf{Definition} (\texttt{infra\_78\_limMarkE}). \texttt{e0} is a dummy for empty index sets.

\textbf{Theorem} (\texttt{infra\_78\_succSpec\_exists}). Under the hypotheses displayed in its signature, \texttt{∃ out, infra\_78\_SuccSpec Xb Rnext d s out}.

\textbf{Theorem} (\texttt{infra\_78\_succOp\_spec\_of\_inv5}). At a stage with invariant (5) the concrete successor operator meets its specification.

\textbf{Theorem} (\texttt{infra\_78\_opMatrix\_succ}). \textbf{Successor stages of the recursion matrix} built with the concrete successor operator: if stage \texttt{β} has invariant (5) and \texttt{β ⋖ k}, then stage \texttt{k} is the specified successor of stage \texttt{β} (commuting arrows, mark/base moved, \texttt{R = Rnext}, invariant (5), dichotomy).

\textbf{Theorem} (\texttt{infra\_78\_succOp\_moves}). The concrete operators move the mark and the base along each successor step (also in the identity fallback).

\textbf{Theorem} (\texttt{infra\_78\_opMatrix\_coherent}). \textbf{Mark/base coherence} of the recursion matrix built from the concrete operators: for \texttt{i ≤ k}, the base and mark at stage \texttt{k} are those at stage \texttt{i} moved along the chain step.

\textbf{Definition} (\texttt{infra\_78\_Spart}). A construction producing a term of \texttt{Set κ.ord.ToType}.

\textbf{Definition} (\texttt{infra\_78\_candS}). \textbf{Candidate lists from the \texttt{S}-part (paper: "some list d of length at most λ from \texttt{S\_i}").} Candidates are indexed by all lists \texttt{cIdx → |Y|}; a list inside \texttt{S\_i} is its own candidate, and a list not inside \texttt{S\_i} is replaced by a fixed list inside \texttt{S\_i} (if any). The candidates are drawn from the stage's own \texttt{S\_i} (not from its closure), as Fodor's argument needs \texttt{d\_i ⊆ S\_\{j(i)\}} by continuity.

\textbf{Theorem} (\texttt{infra\_78\_candS\_of\_mem}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_candS cIdx β s l = l}.

\textbf{Theorem} (\texttt{infra\_78\_candS\_mem}). Under the hypotheses displayed in its signature, \texttt{Set.range (infra\_78\_candS cIdx β s l) ⊆ infra\_78\_Spart s}.

\textbf{Theorem} (\texttt{infra\_78\_exists\_Slist}). An \texttt{S}-list exists as soon as \texttt{S\_i} is nonempty (e.g. it contains a coordinate of \texttt{b}).

\textbf{Theorem} (\texttt{infra\_78\_Slists\_card}). \textbf{Counting lists} (paper: "at most \texttt{ρ\textasciicircum{}λ = ρ} possible lists in \texttt{S\_j}"): the lists \texttt{cIdx → S} with \texttt{|S| ≤ ρ}, \texttt{|cIdx| ≤ λ}, \texttt{ρ\textasciicircum{}λ = ρ} number at most \texttt{ρ} (the \texttt{hcount} input of \texttt{infra\_78\_stationary\_fixed\_list}).

\textbf{Theorem} (\texttt{infra\_78\_opMatrix\_failing\_list}). \textbf{Failing-list property / coverage at every stage} (Prop 7.8, "if some list d of length at most λ from \texttt{S\_i} makes tp(b, d/X\_i) nonisolated relative to b, apply Proposition 7.3"). In the recursion matrix built with the concrete successor operator and the \texttt{S}-part candidates, at every stage \texttt{β} with invariant (5) and some list inside \texttt{S\_β}: either every list \texttt{d : cIdx → S\_β} is isolated relative to \texttt{b}, or some list \texttt{d ⊆ S\_β} is failing and gets a nonfree extension at the next stage \texttt{k} (\texttt{β ⋖ k}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/MatrixOperators.lean}{AEC/Section7/MatrixOperators.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The concrete bookkeeping update \texttt{Rnext} of the Prop 7.8 recursion (grokbot cycle 53)}{The concrete bookkeeping update Rnext of the Prop 7.8 recursion (grokbot cycle 53)}}\label{lean:AEC.Section7.RnextClosure}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.ChainEngine} (sections/07-isolation.tex, lines 398--402).}\par\smallskip

\texttt{infra\_78\_rnext\_closure}. Requirement 2 at stage \texttt{k} concerns types over \texttt{X\_k}, so the closure is taken with respect to the \emph{new} pair \texttt{X\_k → Y\_k} (this is why \texttt{Rnext} sees the new stage's pair).

\texttt{infra\_78\_PairClosed}: the pair-local closure properties of \texttt{infra\_78\_pair\_bookkeeping\_close}. \textasteriskcentered{} \texttt{infra\_78\_closeR}: a chosen closed superset (via \texttt{infra\_78\_pair\_bookkeeping\_close}); \texttt{infra\_78\_rcl}: the update \texttt{Rnext s X' Y' p' st = closeR (image of R\_s along st)}. \textasteriskcentered{} \texttt{infra\_78\_seedStage}: the seed stage with \texttt{R\_0 = closeR (seeds)}; it is closed (\texttt{infra\_78\_seedStage\_closed}), and \texttt{S\_0 ≠ ∅} once a seed lies on the \texttt{Y}-side (\texttt{infra\_78\_seedStage\_S\_nonempty}). \textasteriskcentered{} Matrix properties (\texttt{infra\_78\_rcObj}, \texttt{infra\_78\_rcMap}): sizes \texttt{≤ ρ} (\texttt{infra\_78\_rc\_card}), forward closure (\texttt{infra\_78\_rc\_forward}), continuity (\texttt{infra\_78\_rc\_limit}), pair closure (\texttt{infra\_78\_rc\_pair}), \texttt{S\_k ≠ ∅} at every stage (\texttt{infra\_78\_rc\_S\_nonempty}), supply at non-limit stages (\texttt{infra\_78\_rc\_supply}).

\textbf{Definition} (\texttt{infra\_78\_PairClosed}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{infra\_78\_closeR}). A construction producing a term of \texttt{Set (κ.ord.ToType ⊕ κ.ord.ToType)}.

\textbf{Theorem} (\texttt{infra\_78\_closeR\_card}). Under the hypotheses displayed in its signature, \texttt{\#(infra\_78\_closeR ρ hℓel X Y p T) ≤ ρ}.

\textbf{Theorem} (\texttt{infra\_78\_closeR\_subset}). Under the hypotheses displayed in its signature, \texttt{T ⊆ infra\_78\_closeR ρ hℓel X Y p T}.

\textbf{Theorem} (\texttt{infra\_78\_closeR\_spec}). \textbf{The closure is closed} for the pair, whenever \texttt{|T| ≤ ρ}, \texttt{λ ≤ κ}, \texttt{λ < ρ}, \texttt{ρ\textasciicircum{}λ = ρ}.

\textbf{Definition} (\texttt{infra\_78\_rcl}). A construction producing a term of \texttt{Set (κ.ord.ToType ⊕ κ.ord.ToType)}.

\textbf{Definition} (\texttt{infra\_78\_seedStage}). \texttt{I\_p}, the coordinates of \texttt{b}).

\textbf{Definition} (\texttt{infra\_78\_rcObj}). Stage \texttt{k} of the recursion matrix with the concrete update \texttt{infra\_78\_rcl}.

\textbf{Definition} (\texttt{infra\_78\_rcMap}). Plain step \texttt{i → k} of the recursion matrix with the concrete update.

\textbf{Theorem} (\texttt{infra\_78\_rc\_succ\_cases}). Successor stages: the set is the closure (for the new pair) of the image of the previous set, or (identity fallback) the stage and set are unchanged.

\textbf{Theorem} (\texttt{infra\_78\_rc\_limit}). Limit stages: the set is the union of the images of the earlier sets along the legs.

\textbf{Theorem} (\texttt{infra\_78\_stage\_trichotomy}). Case split for stages of a well order: least, successor, or limit.

\textbf{Theorem} (\texttt{infra\_78\_Iio\_card\_le}). Under the hypotheses displayed in its signature, \texttt{\#(Set.Iio k) ≤ ρ}.

\textbf{Theorem} (\texttt{infra\_78\_rc\_card}). Under the hypotheses displayed in its signature, \texttt{\#(infra\_78\_rcObj Xb hℓel cand s0 e0 k).e.R ≤ ρ}.

\textbf{Theorem} (\texttt{infra\_78\_rc\_forward}). \textbf{Forward closure}: the image of the set at stage \texttt{i} lies in the set at stage \texttt{k ≥ i}.

\textbf{Theorem} (\texttt{infra\_78\_rc\_pair}). \textbf{Pair closure at every stage}: \texttt{x ∈ R\_k} on the \texttt{X}-side gives \texttt{p\_k x ∈ R\_k}.

\textbf{Theorem} (\texttt{infra\_78\_rc\_S\_nonempty}). Under the hypotheses displayed in its signature, \texttt{∃ y, y ∈ infra\_78\_Spart (infra\_78\_rcObj Xb hℓel cand s0 e0 k)}.

\textbf{Definition} (\texttt{infra\_78\_rcMatrix}). The recursion matrix (as an \texttt{Infra78Matrix}) with the concrete update.

\textbf{Definition} (\texttt{infra\_78\_rcSets}). A construction producing a term of \texttt{Set (infra\_78\_bkCarrier (infra\_78\_rcMatrix hρκ Xb hℓel cand s0 e0) i)}.

\textbf{Theorem} (\texttt{infra\_78\_rc\_bkStep}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_bkStep (infra\_78\_rcMatrix hρκ Xb hℓel cand s0 e0) h z = Sum.map (infra\_78\_rcMap Xb hℓel cand s0 e0 j i).1 (infra\_78\_rcMap Xb hℓel cand s0 e0 j i).2 z}.

\textbf{Theorem} (\texttt{infra\_78\_rc\_bkImage}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_bkStep (infra\_78\_rcMatrix hρκ Xb hℓel cand s0 e0) h '' infra\_78\_rcSets hρκ Xb hℓel cand s0 e0 j = Sum.map (infra\_78\_rcMap Xb hℓel cand s0 e0 j i).1 …}.

\textbf{Theorem} (\texttt{infra\_78\_rc\_bkMono}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_bkStep (infra\_78\_rcMatrix hρκ Xb hℓel cand s0 e0) h '' infra\_78\_rcSets hρκ Xb hℓel cand s0 e0 j ⊆ infra\_78\_rcSets hρκ Xb hℓel cand s0 e0 i}.

\textbf{Theorem} (\texttt{infra\_78\_rc\_bkLim}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_rcSets hρκ Xb hℓel cand s0 e0 i = ⋃ j : Set.Iio i, infra\_78\_bkStep (infra\_78\_rcMatrix hρκ Xb hℓel cand s0 e0) j.2 '' infra\_78\_rcSets hρκ Xb hℓel cand s0 e0 j.1}.

\textbf{Theorem} (\texttt{infra\_78\_seedStage\_seeds}). Under the hypotheses displayed in its signature, \texttt{seeds ⊆ (infra\_78\_seedStage ρ hℓel X0 Y0 p0 hp0 g0 b0 seeds).e.R}.

\textbf{Theorem} (\texttt{infra\_78\_seedStage\_card}). Under the hypotheses displayed in its signature, \texttt{\#(infra\_78\_seedStage ρ hℓel X0 Y0 p0 hp0 g0 b0 seeds).e.R ≤ ρ}.

\textbf{Theorem} (\texttt{infra\_78\_seedStage\_closed}). \textbf{The seed stage is closed} (supply at the least stage).

\textbf{Theorem} (\texttt{infra\_78\_seedStage\_S\_nonempty}). \textbf{Seeding \texttt{S\_0 ≠ ∅}}: a seed on the \texttt{Y}-side (e.g. a coordinate of \texttt{b}) lies in \texttt{R\_0}.

\textbf{Theorem} (\texttt{infra\_78\_rc\_supply}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_PairClosed ρ hℓel (infra\_78\_toArr (infra\_78\_rcObj Xb hℓel cand s0 e0 i).hp) trivial (infra\_78\_rcObj Xb hℓel cand s0 e0 i).e.R}.

\textbf{Theorem} (\texttt{infra\_78\_rnext\_closure}). Under the hypotheses displayed in its signature, \texttt{(∀ i, \#(infra\_78\_rcSets hρκ Xb hℓel cand s0 e0 i) ≤ ρ) ∧ (∀ \{j i\} (h : j < i), infra\_78\_bkStep (infra\_78\_rcMatrix hρκ Xb hℓel cand s0 e0) h '' infra\_78\_rcSets hρκ Xb …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/RnextClosure.lean}{AEC/Section7/RnextClosure.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Local character at a matrix stage of cofinality > λ: a list of length at most λ from an earlier top has its …}{Local character at a matrix stage of cofinality > lambda: a list of length at most lambda from an earlier top has its ...}}\label{lean:AEC.Section7.infra_78s_er_local}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.ChainEngine} (sections/07-isolation.tex, lines 398--402).}\par\smallskip

- note: piece of \texttt{infra\_78s\_eb\_req2}; the stage-\texttt{i} counterpart of \texttt{infra\_78s\_st\_free} (which works over the final union): Proposition 6.13 (\texttt{infra\_613s\_local}) on the chain below \texttt{i} (continuous by \texttt{contX}), then base monotonicity (\texttt{infra\_78s\_tied\_base\_mono}). The level κ is drawn from an eligible subclass (local character at κ).

\textbf{Theorem} (\texttt{infra\_78s\_er\_local}). \textbf{Local character at a stage of cofinality \texttt{> λ}.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_er_local.lean}{AEC/Section7/infra\_78s\_er\_local.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Closure requirement 1 at every stage of cofinality > λ, from the successor bookkeeping}{Closure requirement 1 at every stage of cofinality > lambda, from the successor bookkeeping}}\label{lean:AEC.Section7.infra_78s_eb_req1}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 403--407 --- proof of Proposition 7.8}
Approximations placed in a later intervening successor base still
compute it over $X_i$ by the free-extension theorem. Their copies lie
in $R_i$. The same cofinality argument places every small-hull request
in an earlier closure. This proves both requirements at the indicated
limits.
\end{sourcequote}

Planned proof: by continuity of \texttt{R\_i, S\_i} and \texttt{|A0|, |B0| ≤ λ < cf(i)} the requested sets come from \texttt{R\_j, S\_j} for one \texttt{j < i}; the successor pair at \texttt{j + 1 < i} (\texttt{BkSucc1}) moved along the chain to \texttt{i}. Stages of cofinality > λ are limits (cf of 0 is 0, of a successor 1; when λ = 0 the requested sets are empty and the successor pair serves).

\textbf{Theorem} (\texttt{infra\_78s\_eb\_req1\_bound}). Fewer than \texttt{cf(i)} stages below \texttt{i} are bounded below \texttt{i}.

\textbf{Theorem} (\texttt{infra\_78s\_eb\_req1}). \textbf{Closure requirement 1 at the indicated limits.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_eb_req1.lean}{AEC/Section7/infra\_78s\_eb\_req1.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The free-extension transfer: copies computing a list's type over a base A (tests below λ, exception estimate) …}{The free-extension transfer: copies computing a list's type over a base A (tests below lambda, exception estimate) ...}}\label{lean:AEC.Section7.infra_78s_er_transfer}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_78s_eb_req1} (sections/07-isolation.tex, lines 403--407).}\par\smallskip

- note: piece of \texttt{infra\_78s\_eb\_req2}. Planned proof: if \texttt{|κI| ≤ |Z| + ℵ₀} the bound is trivial; otherwise the copies form an approximation sequence over A at test size \texttt{|Z|} (the exception estimate, \texttt{|κI × J| < κ}), a query \texttt{Z} from B has a sequence-move \texttt{Z₀} in A (\texttt{infra\_613s\_common\_move}), tied freeness answers \texttt{Z} as the type answers \texttt{Z₀}, and every copy good at \texttt{Z₀} is good at \texttt{Z} (the move, read in \texttt{Y\_B} along \texttt{g}, \texttt{W.diagram\_preserved}).

\textbf{Theorem} (\texttt{infra\_78s\_er\_transfer}). \textbf{Free-extension transfer of copies.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_er_transfer.lean}{AEC/Section7/infra\_78s\_er\_transfer.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Closure requirement 2 at every stage of cofinality > λ, from the successor bookkeeping, local character and …}{Closure requirement 2 at every stage of cofinality > lambda, from the successor bookkeeping, local character and ...}}\label{lean:AEC.Section7.infra_78s_eb_req2}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_78s_eb_req1} (sections/07-isolation.tex, lines 403--407).}\par\smallskip

The level κ is drawn from an eligible subclass (local character, Proposition 6.13, and the free-extension theorem at κ). Planned proof: continuity puts the list in \texttt{S\_j}, \texttt{j < i}; local character (\texttt{infra\_613s\_local}) gives freeness from some \texttt{X\_\{j'\}}, \texttt{j' < i}; the copies at the successor of \texttt{max j j'} (\texttt{BkSucc2}) moved to \texttt{X\_i} compute the type over \texttt{X\_i} (free-extension / majority characterization), and lie in \texttt{R\_i} by \texttt{R\_mono}. For λ = 0 the list is empty and no copies are needed.

\textbf{Theorem} (\texttt{infra\_78s\_eb\_req2}). \textbf{Closure requirement 2 at the indicated limits.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_eb_req2.lean}{AEC/Section7/infra\_78s\_eb\_req2.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The recursion — continuous pairs X\_i ≤ Y\_i (i < ρ⁺) from the seed, with bookkeeping sets, invariant (5), …}{The recursion continuous pairs X\_i Y\_i (i < rho+) from the seed, with bookkeeping sets, invariant (5), ...}}\label{lean:AEC.Section7.infra_78s_en_build}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_78s_eb_req1} (sections/07-isolation.tex, lines 403--407).}\par\smallskip

The level κ is drawn from an eligible subclass (Lemma 6.9, Proposition 7.3, local character and Definition 7.7 at κ).

\textbf{Theorem} (\texttt{infra\_78s\_en\_build}). \textbf{The recursion.} From the seed, the matrix exists with closure requirements 1, 2 and the successor dichotomy at every stage of cofinality \texttt{> λ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_en_build.lean}{AEC/Section7/infra\_78s\_en\_build.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 409--413 --- proof of Proposition 7.8}
At any such stage, if some list $d$ of length at most $\lambda$ from
$S_i$ makes $\tp(b,d/X_i)$ nonisolated relative to $b$, apply
Proposition~7.3. It gives a same-level extension of
$X_i$ in which this joint type has a nonfree extension while the
$b$-marginal remains free.
\end{sourcequote}

\subsubsection{\texorpdfstring{Outputs of the Prop 7.8 matrix recursion (grokbot cycle 54)}{Outputs of the Prop 7.8 matrix recursion (grokbot cycle 54)}}\label{lean:AEC.Section7.RecursionOutputs}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 413--417 --- proof of Proposition 7.8}
By type-identifying amalgamation, extend
$Y_i$ into a common $Y_{i+1}$, identifying the old $(b,d)$ with that
realization. The new base is the extension just chosen. Transitivity
preserves~(5). At other stages use compatible
extensions and the bookkeeping closures.
\end{sourcequote}

\texttt{infra\_78\_recursion\_outputs}.

\texttt{infra\_78\_limit\_inv5\_cocone}: invariant (5) at a limit for ANY covering cocone (the engine's limit stage is a chosen cocone, not necessarily the one built in \texttt{infra\_78\_matrix\_limit\_step}). \textasteriskcentered{} \texttt{infra\_78\_rc\_inv5\_all}: invariant (5) at every stage of the recursion matrix \texttt{infra\_78\_rcMatrix}, by induction (seed: hypothesis; successor: \texttt{infra\_78\_opMatrix\_succ}; limit: the cocone lemma with mark/base coherence \texttt{infra\_78\_opMatrix\_coherent}). \textasteriskcentered{} Seeds (paper: the invariant (5) is relative to \texttt{X\_0}): base \texttt{X\_b = X\_0}, base map the identity (\texttt{infra\_78\_tiedFree\_of\_id}, \texttt{infra\_78\_seedStage\_inv5}), seeds \texttt{infra\_78\_seedSet I\_p b y}. \texttt{infra\_78\_rc\_failing\_list}: the failing-list property at every stage.

\textbf{Theorem} (\texttt{infra\_78\_limit\_inv5\_cocone}). \textbf{Invariant (5) at a limit for any covering cocone.} Same hypotheses as \texttt{infra\_78\_matrix\_limit\_step}, but the union pair \texttt{X\_δ → Y\_δ} with legs, the base \texttt{g\_δ} and the mark \texttt{b\_δ} are given (any cocone with commuting legs, commuting squares and covering \texttt{X}-legs).

\textbf{Theorem} (\texttt{infra\_78\_tiedFree\_of\_id}). \textbf{Tied freeness along an identity arrow}: a tuple is the tied free lift of its own restriction along an arrow acting as the identity (two good copies of a long approximation sequence chain \texttt{b ⌢ Z₀ ≡ copy ⌢ Z₀ ≡ copy ⌢ Z ≡ b ⌢ Z}).

\textbf{Theorem} (\texttt{infra\_78\_seedStage\_inv5}). \textbf{Invariant (5) at the seed} (paper: the invariant is relative to \texttt{X\_0}): with base \texttt{X\_b = X\_0} and base map the identity, the seed stage satisfies (5).

\textbf{Definition} (\texttt{infra\_78\_seedSet}). \textbf{The seed set}: the approximation list \texttt{I\_p} on the \texttt{X}-side, the mark \texttt{b} and one more point \texttt{y} on the \texttt{Y}-side (so \texttt{S\_0 ≠ ∅} even for an empty mark).

\textbf{Theorem} (\texttt{infra\_78\_seedSet\_card}). Under the hypotheses displayed in its signature, \texttt{\#(infra\_78\_seedSet I b0 y) ≤ ρ}.

\textbf{Theorem} (\texttt{infra\_78\_rc\_inv5\_all}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_StageInv5 Xb (infra\_78\_rcObj Xb hℓel cand s0 e0 k)}.

\textbf{Theorem} (\texttt{infra\_78\_finite\_lt\_stage\_cof}). Finite marks are shorter than every limit cofinality.

\textbf{Theorem} (\texttt{infra\_78\_rc\_failing\_list}). \textbf{Failing-list property at every stage} of the recursion matrix with the concrete update and the \texttt{S}-part candidates: \texttt{infra\_78\_opMatrix\_failing\_list} with its hypotheses ((5) at the stage, an \texttt{S}-list) discharged by the hypothesis \texttt{h5all} ((5) at every stage: \texttt{infra\_78\_rc\_inv5\_all} for marks shorter than every limit cofinality, \texttt{infra\_78\_rc\_inv5\_all\_def77} under Definition 7.7) and \texttt{infra\_78\_rc\_S\_nonempty}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/RecursionOutputs.lean}{AEC/Section7/RecursionOutputs.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The successor extension — if some list d of length ≤ λ from S\_i makes tp(b, d/X\_i) nonisolated relative to b, …}{The successor extension if some list d of length lambda from S\_i makes tp(b, d/X\_i) nonisolated relative to b, ...}}\label{lean:AEC.Section7.infra_78s_sc_dich}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.RecursionOutputs} (sections/07-isolation.tex, lines 413--417).}\par\smallskip

- note: piece of \texttt{infra\_78s\_eb\_succ}; general-scheme counterpart of the single-model SuccessorStep.

\textbf{Theorem} (\texttt{infra\_78s\_sc\_dich}). \textbf{The successor extension and the dichotomy.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_sc_dich.lean}{AEC/Section7/infra\_78s\_sc\_dich.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The successor step of the recursion — the next stage serves the at-most-λ requests of the current one …}{The successor step of the recursion the next stage serves the at-most-lambda requests of the current one ...}}\label{lean:AEC.Section7.infra_78s_eb_succ}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.RecursionOutputs} (sections/07-isolation.tex, lines 413--417).}\par\smallskip

The levels are drawn from an eligible subclass (Mixed Löwenheim–Skolem, Lemma 6.9, Proposition 7.3, type-identifying amalgamation at κ). The clause definitions \texttt{BkS1\_78}, \texttt{BkS2\_78}, \texttt{DichS78} moved unchanged to \texttt{infra\_78s\_eb\_engine}.

\textbf{Theorem} (\texttt{infra\_78s\_eb\_succ}). \textbf{The successor step.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_eb_succ.lean}{AEC/Section7/infra\_78s\_eb\_succ.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A permitted arrow of the host preserves the Galois type over the base}{A permitted arrow of the host preserves the Galois type over the base}}\label{lean:AEC.Section7.infra_galois_transport_permitted}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.RecursionOutputs} (sections/07-isolation.tex, lines 413--417).}\par\smallskip

This module establishes the following: a permitted arrow of the host preserves the Galois type over the base.

\textbf{Theorem} (\texttt{infra\_galois\_transport\_permitted}). A permitted arrow \texttt{f} of the host, over the same base, does not change the Galois type. The common extension is the target of \texttt{f}, with \texttt{f the source Y\_H → L\_H → L} and back along \texttt{Y → L}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_galois_transport_permitted.lean}{AEC/Section7/infra\_galois\_transport\_permitted.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Matrix limit step of Proposition 7.8: chain unions at a level (\texttt{infra\_78\_chain\_union\_kappa})}{Matrix limit step of Proposition 7.8: chain unions at a level (infra\_78\_chain\_union\_kappa)}}\label{lean:AEC.Section7.LimitStep}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 417--420 --- proof of Proposition 7.8}
At limits use the working
scheme's unions; Definition~7.7 preserves
the marginal invariant. All these unions have size $\kappa$, since
$\rho^+<\kappa$.
\end{sourcequote}

A directed family of objects at an eligible level \texttt{κ} (at most \texttt{κ} indices, identity and composition laws) has a union object at \texttt{κ} with commuting, jointly covering legs and the universal property. This is the chain-union existence needed by \texttt{infra\_78\_matrix\_limit\_step}; it comes from the chain axioms of \texttt{K} (\texttt{SingleModelData.exists\_directed\_union}, Lemma 2.1), with no new axioms.

\textbf{Theorem} (\texttt{infra\_78\_chain\_union\_kappa}). \textbf{Chain unions at a level} (sub-tip of \texttt{infra\_78\_matrix\_limit\_step}). A directed family of objects at an eligible level \texttt{κ}, indexed by at most \texttt{κ} indices, with arrows obeying the identity and composition laws, has a union object at \texttt{κ}: legs commuting with the arrows, jointly covering the union, and the universal property (existence and uniqueness of the induced arrow into any object at any level). From the chain axioms of \texttt{K} via \texttt{SingleModelData.exists\_directed\_union}; no new axioms.

\textbf{Definition} (\texttt{Infra78Matrix.IdLaw}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_78\_limit\_pair\_gen}). Union pair of a directed family of pairs at level \texttt{κ} (generic index).

\textbf{Theorem} (\texttt{infra\_78\_limit\_pair}). Under the hypotheses displayed in its signature, \texttt{∃ (Xδ Yδ : P.scheme.Object κ hκ) (lX : ∀ j, SystemArrow K oneVertexShape (P.scheme.asSystem hκ (X j)) (P.scheme.asSystem hκ Xδ)) (lY : ∀ j, SystemArrow K oneVertexShape …}.

\textbf{Definition} (\texttt{infra\_78\_markTuple}). The mark \texttt{b} at stage \texttt{j} as a tuple over \texttt{X\_j} (host \texttt{Y\_j}, inclusion \texttt{pair\_j}).

\textbf{Definition} (\texttt{infra\_78\_partialChain}). The stages below a limit \texttt{δ} of a partial matrix, as a \texttt{SameLevelChain} over a given union with covering legs.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/LimitStep.lean}{AEC/Section7/LimitStep.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The engine of the ρ⁺ recursion — from a seed stage, a successor operator and unions at limits, the continuous …}{The engine of the rho+ recursion from a seed stage, a successor operator and unions at limits, the continuous ...}}\label{lean:AEC.Section7.infra_78s_eb_engine}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.LimitStep} (sections/07-isolation.tex, lines 417--420).}\par\smallskip

- note: piece of \texttt{infra\_78s\_eb\_matrix}; general-scheme counterpart of the single-model MatrixEngine / MatrixRecursion (stage data \texttt{Infra78Stage}, stage arrows \texttt{infra\_78\_StageArr}, limit specification \texttt{infra\_78\_LimSpec}). The stage data \texttt{General.Stage78} is one column of \texttt{General.Matrix78}; \texttt{General.StageArr78} is one step of its chain; \texttt{General.IsUnion78} is the continuity of a union stage over a chain of stages. Planned proof: transfinite recursion on \texttt{(ρ⁺).ord.ToType} (\texttt{WellFounded.fix}) carrying the coherent chain of stages below each stage, as in \texttt{infra\_78\_pairMatrix}.

\textbf{Structure} (\texttt{General.Stage78}). The data packaged in its fields, as displayed in the listing.

\textbf{Structure} (\texttt{General.StageArr78}). The data packaged in its fields, as displayed in the listing.

\textbf{Structure} (\texttt{General.StageChain78}). A coherent chain of stages indexed by a preorder.

\textbf{Definition} (\texttt{General.IsUnion78}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{stage}). The stage \texttt{i} of a matrix.

\textbf{Definition} (\texttt{arr}). The step \texttt{i ≤ k} of a matrix.

\textbf{Definition} (\texttt{General.StageArr78.refl}). The identity step.

\textbf{Definition} (\texttt{General.StageArr78.comp}). Composite of steps.

\textbf{Theorem} (\texttt{General.StageArr78.ext'}). Under the hypotheses displayed in its signature, \texttt{f = g}.

\textbf{Theorem} (\texttt{General.StageArr78.refl\_comp}). Under the hypotheses displayed in its signature, \texttt{(General.StageArr78.refl s).comp f = f}.

\textbf{Theorem} (\texttt{General.StageArr78.comp\_refl}). Under the hypotheses displayed in its signature, \texttt{f.comp (General.StageArr78.refl t) = f}.

\textbf{Theorem} (\texttt{General.StageArr78.comp\_assoc}). Under the hypotheses displayed in its signature, \texttt{(f.comp g).comp h = f.comp (g.comp h)}.

\textbf{Inductive type} (\texttt{General.Mor78}). Non-dependent step data: a formal identity, a step with its endpoints, or junk.

\textbf{Definition} (\texttt{Arr}). \texttt{x} is a step from \texttt{s} to \texttt{t}.

\textbf{Definition} (\texttt{comp}). Composite of step data (junk when the endpoints do not match).

\textbf{Theorem} (\texttt{comp\_arr\_arr}). Under the hypotheses displayed in its signature, \texttt{comp (.arr s t f) (.arr t w g) = .arr s w (f.comp g)}.

\textbf{Definition} (\texttt{eval}). Read a step back.

\textbf{Theorem} (\texttt{comp\_idm}). Under the hypotheses displayed in its signature, \texttt{comp f .idm = f}.

\textbf{Theorem} (\texttt{comp\_assoc'}). Under the hypotheses displayed in its signature, \texttt{comp (comp f g) h = comp f (comp g h)}.

\textbf{Theorem} (\texttt{arr\_comp}). Under the hypotheses displayed in its signature, \texttt{∀ \{x y : General.Mor78 W hμ hκ X p seq ρ\} \{w\}, x.Arr s t → y.Arr t w → (comp x y).Arr s w}.

\textbf{Theorem} (\texttt{eval\_congr}). Under the hypotheses displayed in its signature, \texttt{eval x hx = eval y hy}.

\textbf{Theorem} (\texttt{eval\_comp}). Under the hypotheses displayed in its signature, \texttt{∀ \{x y : General.Mor78 W hμ hκ X p seq ρ\} \{w\} (hx : x.Arr s t) (hy : y.Arr t w) (hxy : (comp x y).Arr s w), eval (comp x y) hxy = (eval x hx).comp (eval y hy)}.

\textbf{Theorem} (\texttt{comp\_arr}). Post-composing step data with a step.

\textbf{Theorem} (\texttt{General.infra\_78s\_eb\_covBy}). Every stage index has an immediate successor (\texttt{ρ⁺} is a limit ordinal).

\textbf{Definition} (\texttt{General.chainOf78}). The chain of stages read off restricted step data satisfying the chain laws.

\textbf{Definition} (\texttt{General.sop78}). The successor operator of the engine: a chosen instance of \texttt{Succ}.

\textbf{Definition} (\texttt{General.lop78}). The limit operator of the engine: a chosen union ("At limits use the working scheme's unions").

\textbf{Theorem} (\texttt{General.lop78\_spec}). Under the hypotheses displayed in its signature, \texttt{∃ u, ∃ g : ∀ a, General.StageArr78 ((General.chainOf78 cf mf hA hC).st a) u, General.IsUnion78 (General.chainOf78 cf mf hA hC) u g ∧ General.lop78 s0 hlim k cf mf = (u, …}.

\textbf{Theorem} (\texttt{General.Mor78.succ\_transport}). Under the hypotheses displayed in its signature, \texttt{Succ s t' (x.eval hx)}.

\textbf{Theorem} (\texttt{General.Mor78.union\_transport}). Under the hypotheses displayed in its signature, \texttt{General.IsUnion78 C t (fun a => (x a).eval (hx a))}.

\textbf{Theorem} (\texttt{infra\_78s\_eb\_engine}). \textbf{The engine.} A seed stage, a successor operator and unions at limit stages give a matrix whose every successor step is an instance of the operator.

\textbf{Definition} (\texttt{General.BkS1\_78}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{General.BkS2\_78}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{General.DichS78}). The successor dichotomy for one step \texttt{s → t} (stage form of \texttt{Matrix78.Dich}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_eb_engine.lean}{AEC/Section7/infra\_78s\_eb\_engine.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The union pair at a limit stage — working-scheme unions of the chains X\_a and Y\_a (a below the limit) with …}{The union pair at a limit stage working-scheme unions of the chains X\_a and Y\_a (a below the limit) with ...}}\label{lean:AEC.Section7.infra_78s_el_cocone}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.LimitStep} (sections/07-isolation.tex, lines 417--420).}\par\smallskip

- note: piece of \texttt{infra\_78s\_eb\_limit}; general-scheme counterpart of the single-model \texttt{infra\_78\_limit\_pair} (LimitStep.lean).

\textbf{Theorem} (\texttt{infra\_78s\_el\_cocone}). \textbf{The union pair at a limit stage.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_el_cocone.lean}{AEC/Section7/infra\_78s\_el\_cocone.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Invariant (5) at a limit stage for a finite mark — local character in the union, then transitivity}{Invariant (5) at a limit stage for a finite mark local character in the union, then transitivity}}\label{lean:AEC.Section7.infra_78s_el_inv5_fin}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.LimitStep} (sections/07-isolation.tex, lines 417--420).}\par\smallskip

- note: piece of \texttt{infra\_78s\_el\_inv5}; general-scheme counterpart of \texttt{infra\_78\_limit\_invariant5\_finite} (LimitStep.lean).

\textbf{Theorem} (\texttt{infra\_78s\_el\_inv5\_fin}). \textbf{Invariant (5) at a union, finite mark.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_el_inv5_fin.lean}{AEC/Section7/infra\_78s\_el\_inv5\_fin.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Invariant (5) at a limit stage for a bounded mark satisfying Definition 7.7}{Invariant (5) at a limit stage for a bounded mark satisfying Definition 7.7}}\label{lean:AEC.Section7.infra_78s_el_inv5_tied}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.LimitStep} (sections/07-isolation.tex, lines 417--420).}\par\smallskip

- note: piece of \texttt{infra\_78s\_el\_inv5}; general-scheme counterpart of \texttt{infra\_78\_matrix\_limit\_step\_def77} (Prop78General.lean).

\textbf{Theorem} (\texttt{infra\_78s\_el\_inv5\_tied}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ κ ρ, μ ∈ T → κ ∈ T → ∀ (hμ : μ ∈ W.eligible) (hκ : κ ∈ W.eligible), μ < ρ → Order.succ ρ < κ → ∀ (X : W.Object μ hμ) (p : TupleOver K S …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_el_inv5_tied.lean}{AEC/Section7/infra\_78s\_el\_inv5\_tied.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Invariant (5) at a limit stage — the mark stays the tied free lift over X in the union pair}{Invariant (5) at a limit stage the mark stays the tied free lift over X in the union pair}}\label{lean:AEC.Section7.infra_78s_el_inv5}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.LimitStep} (sections/07-isolation.tex, lines 417--420).}\par\smallskip

- note: piece of \texttt{infra\_78s\_eb\_limit}; general-scheme counterpart of the single-model \texttt{infra\_78\_limit\_invariant5} / \texttt{infra\_78\_matrix\_limit\_step\_def77} (LimitStep.lean, Prop78General.lean).

\textbf{Theorem} (\texttt{infra\_78s\_el\_inv5}). \textbf{Invariant (5) at a union.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_el_inv5.lean}{AEC/Section7/infra\_78s\_el\_inv5.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The limit step of the recursion — the union of a chain of stages below a limit stage is a stage (unions of …}{The limit step of the recursion the union of a chain of stages below a limit stage is a stage (unions of ...}}\label{lean:AEC.Section7.infra_78s_eb_limit}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.LimitStep} (sections/07-isolation.tex, lines 417--420).}\par\smallskip

- note: piece of \texttt{infra\_78s\_eb\_matrix}; general-scheme counterpart of the single-model LimitStep / \texttt{infra\_78\_limSpec\_exists}. The levels are drawn from an eligible subclass (unions and Definition 7.7 at κ).

\textbf{Theorem} (\texttt{infra\_78s\_eb\_limit}). \textbf{The limit step.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_eb_limit.lean}{AEC/Section7/infra\_78s\_eb\_limit.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The closure tower inside an eligible subclass (\texttt{general\_levelClosure}, cycle 102)}{The closure tower inside an eligible subclass (general\_levelClosure, cycle 102)}}\label{lean:AEC.Section7.ClosureLevelT}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 422--429 --- proof of Proposition 7.8}
This process must reach an indicated stage at which every list in the
second closure requirement is isolated jointly with $b$. Suppose not,
and choose a failing list $d_i$ at every stage with $\cf(i)>\lambda$.
The set of these stages is stationary in the regular cardinal
$\rho^+$. Indeed, in any closed unbounded subset of $\rho^+$ take a
continuous increasing sequence of length $\lambda^+$ and its
supremum; the supremum is still below $\rho^+$, is in the closed
set, and has cofinality $\lambda^+$.
\end{sourcequote}

This gives arbitrarily large members of T strictly closed under that bound." This is \texttt{infra\_78\_closedTower} (\texttt{ClosureLevel.lean}) with the successive members chosen in \texttt{T} (an unbounded, countably-sup-closed class) instead of the next eligible level of \texttt{P}.

\textbf{Definition} (\texttt{infra\_78\_closedTowerT}). The \texttt{ω}-tower of the closure level.

\textbf{Theorem} (\texttt{infra\_78\_closedTowerT\_mem}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_closedTowerT P T hunb κ n ∈ T}.

\textbf{Theorem} (\texttt{infra\_78\_closedTowerT\_zero\_ge}). Under the hypotheses displayed in its signature, \texttt{max κ (Order.succ (max (ls K) ℵ₀)) ≤ infra\_78\_closedTowerT P T hunb κ 0}.

\textbf{Theorem} (\texttt{infra\_78\_closedTowerT\_succ\_gt}). Under the hypotheses displayed in its signature, \texttt{max (max ((2 : Cardinal.\{u\}) \textasciicircum{} infra\_78\_closedTowerT P T hunb κ n ⊔ closureBound P.D.t P.g (infra\_78\_closedTowerT P T hunb κ n)) (infra\_69\_pad\_recursion …}.

\textbf{Theorem} (\texttt{infra\_78\_towerT\_sup\_mem\_of}). \textbf{The supremum of an admissible tower lies in the closure tail.} Any \texttt{ω}-tower in \texttt{T} whose steps dominate the closure-tower step of \texttt{infra\_78\_closedTowerT} has its supremum in \texttt{closureTail P T}.

\textbf{Theorem} (\texttt{infra\_78\_closedTowerT\_sup\_mem}). \textbf{The supremum of the closure tower lies in both closure tails (proved).} The tower step dominates the \texttt{infra\_615\_tower} step (it contains \texttt{2\textasciicircum{}x ⊔ closureBound t g x} and the profile recursion at \texttt{x}), so the same supremum is in \texttt{infra\_78\_closedTail P} and in \texttt{infra\_615\_closed P}: no closure of either set under \texttt{ω}-suprema is assumed.

\textbf{Definition} (\texttt{gBelow}). The bound of \texttt{g} below \texttt{x}: \texttt{⨆ σ < x, g σ}.

\textbf{Theorem} (\texttt{le\_gBelow}). Under the hypotheses displayed in its signature, \texttt{g σ ≤ gBelow g x}.

\textbf{Definition} (\texttt{general\_closedTowerG}). The closure tower with the extra requirement that each step is beyond all values of \texttt{g} below the previous member (Convention 5.3: "choose successive members of T beyond all its values on the ordinals below the previous member").

\textbf{Theorem} (\texttt{general\_closedTail\_under}). \textbf{Closure of the tail under a bound.} For every bound \texttt{g} the closure tail \texttt{closureTail P T} has arbitrarily large members above \texttt{ℵ₀} closed under \texttt{g}: the supremum of \texttt{general\_closedTowerG}.

\textbf{Definition} (\texttt{testingClosed}). Levels of a closure tail strictly above \texttt{ℵ₀} and closed under a bound \texttt{g}.

\textbf{Theorem} (\texttt{testingClosed\_mem\_eligible}). Under the hypotheses displayed in its signature, \texttt{μ ∈ C.P.eligible}.

\textbf{Theorem} (\texttt{testingClosed\_countablySupClosed}). A strictly increasing sequence of \texttt{g}-closed closure-tail levels has its supremum in the same class. Each level is already a closure point, so the supremum is a closure point, stays recursion-closed below itself, and remains closed under \texttt{g}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/ClosureLevelT.lean}{AEC/Section7/ClosureLevelT.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 431--435 --- proof of Proposition 7.8}
Because $S_i$ is continuous and $|d_i|\leq\lambda<\cf(i)$, there is
$j(i)<i$ with $d_i\subseteq S_{j(i)}$. Fodor's pressing-down argument [Fod56] makes
$j(i)$ constant on a stationary subset. For completeness, if every
fiber of a regressive map on a stationary subset of a regular cardinal
were nonstationary, choose a closed unbounded set avoiding each fiber.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 436--442 --- proof of Proposition 7.8}
Their diagonal intersection is closed unbounded and gives a
contradiction at a point of the stationary set. The diagonal
intersection is unbounded by taking an increasing countable sequence
whose next point is in all the clubs indexed below the previous point;
the needed intersections of fewer than the regular cardinal many clubs
are closed unbounded, by interleaving their choices and taking a
limit. Thus this application uses only set-indexed choices in ZFC.
\end{sourcequote}

\subsubsection{\texorpdfstring{One fixed list on a stationary set (stationarity of cf > λ stages, continuity of S\_i, Fodor, ρ\textasciicircum{}λ = ρ)}{One fixed list on a stationary set (stationarity of cf > lambda stages, continuity of S\_i, Fodor, rho\textasciicircum{}lambda = rho)}}\label{lean:AEC.Section7.infra_78s_st_fodor}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 444--447 --- proof of Proposition 7.8}
There are at most $\rho^\lambda=\rho$ possible lists in the resulting
fixed $S_j$. Partitioning the stationary subset into these $\rho$
possibilities retains a stationary piece: otherwise the intersection
of $\rho<\rho^+$ clubs avoiding the pieces is a contradiction.
\end{sourcequote}

- note: piece of \texttt{infra\_78s\_stage}; reuses the order-theoretic \texttt{infra\_78\_stationary\_high\_cof}, \texttt{infra\_78\_stationary\_fixed\_list} (MixedDescent.lean).

\textbf{Theorem} (\texttt{infra\_78s\_stageCof\_eq}). The stage cofinality is the cofinality of the initial segment below the stage.

\textbf{Theorem} (\texttt{infra\_78s\_st\_fodor}). \textbf{One fixed list on a stationary set.} If at every stage of cofinality \texttt{> λ} some list of length \texttt{≤ λ} from \texttt{S\_i} has property \texttt{P}, then for one stage \texttt{j} and one list \texttt{w} in \texttt{Y\_j} (indexed by a subset of \texttt{λ}), stationarily many stages \texttt{i ≥ j} have \texttt{P} for \texttt{w} moved to \texttt{Y\_i}, up to reindexing.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_st_fodor.lean}{AEC/Section7/infra\_78s\_st\_fodor.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Prop 7.8: an isolated stage of the recursion matrix (\texttt{infra\_78\_isolated\_stage})}{Prop 7.8: an isolated stage of the recursion matrix (infra\_78\_isolated\_stage)}}\label{lean:AEC.Section7.IsolatedStage}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 448--453 --- proof of Proposition 7.8}
Consequently one fixed list $d$ witnesses nonfree extensions at
stationarily many stages. In the final union, the tuple $(b,d)$ has
length at most $\lambda<\rho^+$. Local character makes its type
free from some $X_j$. Its restrictions at every later successor are
then free from their preceding base, contradicting the chosen
stationarily many nonfree extensions.
\end{sourcequote}

Paper (Prop 7.8 proof): suppose every stage \texttt{i} with \texttt{cf(i) > λ} has a failing list \texttt{d\_i ⊆ S\_i}. By continuity \texttt{d\_i ⊆ S\_\{j(i)\}} for some \texttt{j(i) < i}; Fodor and \texttt{ρ\textasciicircum{}λ = ρ} fix \texttt{j} and the list \texttt{d} on a stationary set; local character in the union of the whole \texttt{ρ⁺}-chain makes \texttt{(b, d)} free from some stage on, contradicting the nonfree extensions at the stationary set.

\textbf{Theorem} (\texttt{infra\_78\_full\_ord\_limit}). Under the hypotheses displayed in its signature, \texttt{(0 : Ordinal.\{u\}) < (Order.succ ρ).ord ∧ Order.IsSuccLimit (Order.succ ρ).ord}.

\textbf{Definition} (\texttt{infra\_78\_fullChain}). The whole \texttt{ρ⁺}-chain of \texttt{X}-stages of a matrix as a \texttt{SameLevelChain} over a covering cocone.

\textbf{Theorem} (\texttt{infra\_78\_matrix\_eventually\_free}). \textbf{Eventual freeness along the whole matrix} (local character in the \texttt{ρ⁺}-union). A list \texttt{v} in \texttt{Y\_j} of size \texttt{≤ σ} and \texttt{≤ ρ}, moved to \texttt{Y\_k}, is tied free over \texttt{X\_i → X\_k} for all \texttt{j* ≤ i ≤ k} (some \texttt{j*}).

\textbf{Theorem} (\texttt{infra\_78\_highcof\_limit}). A stage \texttt{i < ρ⁺} with \texttt{cf(i) > λ ≥ ℵ₀} is a limit stage.

\textbf{Theorem} (\texttt{infra\_78\_stage\_not\_isMax}). No stage of \texttt{ρ⁺} (\texttt{ρ} infinite) is maximal.

\textbf{Theorem} (\texttt{infra\_78\_stationary\_unbounded}). Stationary subsets of \texttt{ρ⁺} are unbounded.

\textbf{Theorem} (\texttt{infra\_78\_rc\_map2\_comp}). Composition of the plain \texttt{Y}-maps of the recursion matrix.

\textbf{Theorem} (\texttt{infra\_78\_rc\_pullback}). \textbf{Continuity pull-back (paper: \texttt{d\_i ⊆ S\_\{j(i)\}}).} At a stage \texttt{i} with \texttt{cf(i) > λ}, a list of length \texttt{≤ λ} from \texttt{S\_i} is the image of a list from \texttt{S\_j} for some \texttt{j < i}.

\textbf{Theorem} (\texttt{infra\_78\_rc\_padPoint}). \textbf{A padding point at every stage}: if the seed set contains \texttt{p\_0(x)} on the \texttt{Y}-side for some \texttt{x ∈ X\_0}, then every \texttt{S\_k} contains \texttt{p\_k(x\_k)} for some \texttt{x\_k ∈ X\_k} (forward closure and the commuting squares).

\textbf{Theorem} (\texttt{infra\_78\_isolated\_stage\_core}). \textbf{\texttt{infra\_78\_isolated\_stage\_core}} (Prop 7.8 proof, the Fodor argument). In the recursion matrix with candidate lists from \texttt{S\_i} (\texttt{infra\_78\_candS}), lists of length \texttt{|cIdx| ≤ λ} (\texttt{λ < ρ} eligible, so \texttt{ℵ₀ ≤ λ}; \texttt{ρ\textasciicircum{}λ = ρ}), seed with invariant (5), nonempty \texttt{S}-part and \texttt{|R\_0| ≤ ρ}, some stage \texttt{i} with \texttt{cf(i) > λ} has every list \texttt{d : cIdx → S\_i} relatively isolated (with the mark \texttt{b\_i} prepended). Proof: otherwise each such stage has a failing list with a nonfree extension (\texttt{infra\_78\_rc\_failing\_list}); continuity pulls it back to some \texttt{S\_\{j(i)\}}, \texttt{j(i) < i} (\texttt{infra\_78\_rc\_pullback}); Fodor with \texttt{ρ\textasciicircum{}λ = ρ} fixes \texttt{j} and the list on a stationary set (\texttt{infra\_78\_stationary\_fixed\_list}); local character in the \texttt{ρ⁺}-union makes the fixed list free from some stage on (\texttt{infra\_78\_matrix\_eventually\_free}), a contradiction at a stationary stage.

\textbf{Definition} (\texttt{infra\_78\_padTuple}). Padding a tuple \texttt{(u, c)} (coordinates \texttt{uIdx ⊕ J}) to \texttt{(u, d)} with coordinates \texttt{uIdx ⊕ cIdx}, \texttt{cIdx ≃ J ⊕ Kp}: the \texttt{J}-part is \texttt{c}, the \texttt{Kp}-part is the image of a fixed base point \texttt{w}.

\textbf{Definition} (\texttt{infra\_78\_padMap}). The coordinate map of the padding: \texttt{(uIdx ⊕ cIdx) ⊕ ι → (uIdx ⊕ J) ⊕ (ι ⊕ Kp)}; padding coordinates go to the extra fragment coordinates. Injective.

\textbf{Theorem} (\texttt{infra\_78\_padMap\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (infra\_78\_padMap (uIdx := uIdx) (ι := ι) eK)}.

\textbf{Theorem} (\texttt{infra\_78\_isolated\_of\_pad}). \textbf{Isolation of a shorter list from isolation of its padding} (no non-injective diagram reindexing). If the padded tuple \texttt{(u, d)} is relatively isolated over \texttt{u} (fragment \texttt{Z}), then \texttt{(u, c)} is, with fragment \texttt{Z} plus \texttt{|Kp|} copies of the padding point \texttt{w}: a competitor \texttt{(u', c')} pads to \texttt{(u', d')} with the same point; the diagram hypothesis transfers along the injective coordinate map \texttt{infra\_78\_padMap} (\texttt{WorkingScheme.diagramEq\_precomp}: \texttt{diagram\_reindex} + forward \texttt{diagram\_restrict}), and the Galois-type conclusion restricts to the \texttt{J}-coordinates.

\textbf{Theorem} (\texttt{infra\_78\_padSeed\_of\_closed}). A closed seed set (\texttt{infra\_78\_PairClosed}, as produced by \texttt{infra\_78\_seedStage\_closed}) contains a padding point \texttt{p\_0(x)}: requirement 1 for the empty set gives a level-\texttt{λ} subobject inside the \texttt{X}-part, and pair closure moves one of its points to the \texttt{Y}-side.

\textbf{Theorem} (\texttt{infra\_78\_isolated\_stage}). \textbf{\texttt{infra\_78\_isolated\_stage}} (Prop 7.8 proof: "some stage \texttt{i} with \texttt{cf(i) > λ} at which every list of length \texttt{≤ θ} from \texttt{S\_i} is isolated relative to \texttt{b}"), with \texttt{θ = |cIdx| ≤ λ}. In the recursion matrix with \texttt{S}-part candidates indexed by \texttt{cIdx}, under the hypotheses of \texttt{infra\_78\_isolated\_stage\_core} and a padding point in the seed set (\texttt{p\_0(x) ∈ S\_0}, supplied by any closed seed via \texttt{infra\_78\_padSeed\_of\_closed}), there is a stage \texttt{i} with \texttt{λ < cf(i)} such that for EVERY index type \texttt{J} with \texttt{|J| ≤ θ} (including \texttt{J = ∅}) and every \texttt{c : J → S\_i}, the tuple \texttt{(b\_i, c)} is relatively isolated over \texttt{b\_i}. Shorter lists are padded with a point \texttt{p\_i(x\_i) ∈ S\_i} and projected back (\texttt{infra\_78\_isolated\_of\_pad}, injective reindexing only).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/IsolatedStage.lean}{AEC/Section7/IsolatedStage.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Matrix successor step of Proposition 7.8 (\texttt{infra\_78\_matrix\_successor\_step})}{Matrix successor step of Proposition 7.8 (infra\_78\_matrix\_successor\_step)}}\label{lean:AEC.Section7.SuccessorStep}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.IsolatedStage} (sections/07-isolation.tex, lines 448--453).}\par\smallskip

Host relations between tuples over the same base (\texttt{infra\_78\_HostRel}: a permitted host arrow carrying inclusions and values) preserve type-joint diagram equality (\texttt{infra\_78\_hostRel\_diag}) and hence tied freeness, in the source tuple (\texttt{infra\_78\_tiedFree\_host\_source}, \texttt{infra\_78\_tiedFree\_host\_source'}) and in the target tuple (\texttt{infra\_78\_tiedFree\_host\_target}). With these, a failing stage of the \texttt{ρ⁺} matrix is extended by \texttt{infra\_78\_nonfree\_extension\_tied} followed by \texttt{infra\_78\_same\_level\_type\_amalgam}: \texttt{infra\_78\_matrix\_successor\_step} produces the next pair, the commuting square, invariant (5) (via \texttt{infra\_78\_tiedFree\_trans}), the free \texttt{b}-marginal over the step and the nonfree extension. Non-failing stages take the identity step (handled in \texttt{infra\_78\_matrix\_recursion}).

\textbf{Definition} (\texttt{infra\_78\_HostRel}). Two tuples over the same base related by a host arrow \texttt{h} carrying inclusions and values (along \texttt{e}).

\textbf{Theorem} (\texttt{infra\_78\_hostRel\_typeJoint}). Under the hypotheses displayed in its signature, \texttt{typeJoint (p := p₂) Z t = pushOcc h (typeJoint (p := p₁) Z ((Equiv.sumCongr e (Equiv.refl ι)).symm t))}.

\textbf{Theorem} (\texttt{infra\_78\_hostRel\_diag}). Diagram equality of the type joint transfers along a host relation.

\textbf{Theorem} (\texttt{infra\_78\_sum\_lt}). Under the hypotheses displayed in its signature, \texttt{\#(α ⊕ ι) < μ}.

\textbf{Theorem} (\texttt{infra\_78\_tiedFree\_host\_target}). \textbf{Tied freeness is invariant under a host relation of the target.}

\textbf{Definition} (\texttt{infra\_78\_seq\_reindex\_host}). Approximation sequence with test size \texttt{\#ι}, reindexed along \texttt{e} (helper).

\textbf{Definition} (\texttt{infra\_78\_seq\_reindex\_host'}). Reindexed approximation sequence in the other direction (helper).

\textbf{Theorem} (\texttt{infra\_78\_tiedFree\_host\_source}). \textbf{Tied freeness is invariant under a host relation of the source tuple} (forward).

\textbf{Theorem} (\texttt{infra\_78\_tiedFree\_host\_source'}). \textbf{Tied freeness is invariant under a host relation of the source tuple} (backward).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/SuccessorStep.lean}{AEC/Section7/SuccessorStep.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The final union of the matrix ("In the final union, the tuple (b, d) has length at most λ < ρ\textasciicircum{}+")}{The final union of the matrix ("In the final union, the tuple (b, d) has length at most lambda < rho\textasciicircum{}+")}}\label{lean:AEC.Section7.infra_78s_st_union}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.IsolatedStage} (sections/07-isolation.tex, lines 448--453).}\par\smallskip

- note: piece of \texttt{infra\_78s\_stage}; general-scheme counterpart of \texttt{infra\_78\_limit\_pair\_gen} over the whole ρ⁺-chain (\texttt{infra\_78\_matrix\_eventually\_free}). \texttt{X\_∞ → Y\_∞} from the union property.

\textbf{Theorem} (\texttt{infra\_78s\_st\_union}). \textbf{The final union of the matrix.} The \texttt{ρ⁺}-chains \texttt{X\_i}, \texttt{Y\_i} have unions \texttt{X\_∞ ≤ Y\_∞} at level \texttt{κ} (working-scheme unions, \texttt{ρ⁺ < κ}), with the squares commuting and \texttt{X\_∞} covered by the stages.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_st_union.lean}{AEC/Section7/infra\_78s\_st\_union.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Restriction of tied freeness along X → A → B ("Its restrictions at every later successor are then free from …}{Restriction of tied freeness along X A B ("Its restrictions at every later successor are then free from ...}}\label{lean:AEC.Section7.infra_78s_tied_restrict}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.IsolatedStage} (sections/07-isolation.tex, lines 448--453).}\par\smallskip

- note: piece of \texttt{infra\_78s\_st\_free}; general-scheme port of \texttt{infra\_78\_tiedFree\_restrict} (TiedLocalCharacter.lean).

\textbf{Theorem} (\texttt{infra\_78s\_idx\_lt\_of\_seq}). The tuple coordinates of a long approximation sequence are below the level (any scheme).

\textbf{Theorem} (\texttt{infra\_78s\_tied\_restrict}). \textbf{Restriction of tied freeness (any scheme).} If \texttt{q} over \texttt{B} is tied free along \texttt{X → A → B} from its restriction to \texttt{X}, then \texttt{q ↾ A} is tied free along \texttt{X → A} from the same restriction.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_tied_restrict.lean}{AEC/Section7/infra\_78s\_tied\_restrict.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Base monotonicity of tied freeness ("Its restrictions at every later successor are then free from their …}{Base monotonicity of tied freeness ("Its restrictions at every later successor are then free from their ...}}\label{lean:AEC.Section7.infra_78s_tied_base_mono}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.IsolatedStage} (sections/07-isolation.tex, lines 448--453).}\par\smallskip

- note: piece of \texttt{infra\_78s\_st\_free}; general-scheme port of \texttt{infra\_78\_tiedFree\_base\_mono} (TiedLocalCharacter.lean), with Lemma 6.9 at the level as the hypothesis \texttt{Hseq} (the shape of \texttt{infra\_612s\_exists\_seq\_ge}).

\textbf{Theorem} (\texttt{infra\_78s\_tied\_base\_mono}). \textbf{Base monotonicity of tied freeness (any scheme).} With Lemma 6.9 at the level, if \texttt{q} over \texttt{B} is tied free along \texttt{X → A → B} from its restriction to \texttt{X}, then it is tied free along \texttt{A → B} from its restriction to \texttt{A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_tied_base_mono.lean}{AEC/Section7/infra\_78s\_tied\_base\_mono.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Eventual freeness of a fixed list along the matrix (local character in the final union)}{Eventual freeness of a fixed list along the matrix (local character in the final union)}}\label{lean:AEC.Section7.infra_78s_st_free}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.IsolatedStage} (sections/07-isolation.tex, lines 448--453).}\par\smallskip

- note: piece of \texttt{infra\_78s\_stage}; general-scheme counterpart of \texttt{infra\_78\_matrix\_eventually\_free} (IsolatedStage.lean): Proposition 6.13 (\texttt{infra\_613s\_local}) on the whole ρ⁺-chain, then base monotonicity and restriction. The level κ is drawn from an eligible subclass (local character and Lemma 6.9 at κ).

\textbf{Theorem} (\texttt{infra\_78s\_tied\_arrow\_congr}). Tied freeness depends on the arrow only through its value.

\textbf{Theorem} (\texttt{infra\_78s\_tied\_host\_pull}). Tied freeness over \texttt{X\_i → X\_k} moves along an arrow of hosts \texttt{Y\_k → Y} commuting over \texttt{X\_k} (the same type over \texttt{X\_k}, read in the final union or in \texttt{Y\_k}).

\textbf{Theorem} (\texttt{infra\_78s\_st\_free}). \textbf{Eventual freeness along the matrix.} A list \texttt{v} of length \texttt{≤ λ} in \texttt{Y\_j}, joined with the mark and moved to \texttt{Y\_k}, is tied free over \texttt{X\_i → X\_k} for all \texttt{j* ≤ i ≤ k} (some \texttt{j*}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_st_free.lean}{AEC/Section7/infra\_78s\_st\_free.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Tied freeness of a marked list does not depend on the indexing of the list}{Tied freeness of a marked list does not depend on the indexing of the list}}\label{lean:AEC.Section7.infra_78s_tied_reindex}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.IsolatedStage} (sections/07-isolation.tex, lines 448--453).}\par\smallskip

- note: piece of \texttt{infra\_78s\_stage}: the fixed list is counted up to reindexing by its length (a cardinal ≤ λ); freeness is invariant under that reindexing.

\textbf{Theorem} (\texttt{infra\_78s\_tied\_reindex}). \textbf{Reindexing a list keeps tied freeness (any scheme).}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_tied_reindex.lean}{AEC/Section7/infra\_78s\_tied\_reindex.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Stage choice — some stage of cofinality > λ has all required lists isolated}{Stage choice some stage of cofinality > lambda has all required lists isolated}}\label{lean:AEC.Section7.infra_78s_stage}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.IsolatedStage} (sections/07-isolation.tex, lines 448--453).}\par\smallskip

- note: piece of \texttt{infra\_78s\_pair}; general-scheme counterpart of \texttt{infra\_78\_isolated\_stage} (IsolatedStage.lean, MixedDescent.lean: Fodor, stationary fixed list). The levels κ of the local-character step form an eligible subclass of T5.

\textbf{Theorem} (\texttt{infra\_78s\_stage}). \textbf{Stage choice.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_stage.lean}{AEC/Section7/infra\_78s\_stage.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The \texttt{ρ⁺} recursion of Proposition 7.8 (\texttt{infra\_78\_matrix\_recursion}, split cycle 48)}{The rho+ recursion of Proposition 7.8 (infra\_78\_matrix\_recursion, split cycle 48)}}\label{lean:AEC.Section7.MatrixRecursion}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 455--461 --- proof of Proposition 7.8}
Fix a stage $i$ at which all the required lists are isolated. We next
shrink, and this step must preserve freeness for the tuples on which
isolation will be transferred. Construct increasing pairs
\[
 A_\alpha\leq U_\alpha\qquad(\alpha<\theta^+)
\]
of level-$\lambda$ subobjects inside $R_i,S_i$.
\end{sourcequote}

\texttt{infra\_78\_recursion\_succ\_stage} is the successor stage in pair form: from the current pair \texttt{X → Y}, the base \texttt{X₀ → X}, the mark \texttt{b} with invariant (5) and a family of candidate lists, it produces the next pair with permitted steps and a commuting square, invariant (5) for the moved mark, and either all candidates isolated (identity step) or a failing candidate with a nonfree extension.

\textbf{Theorem} (\texttt{infra\_78\_recursion\_succ\_stage}). Given the stage-\texttt{i} pair \texttt{pair : X → Y} at a level \texttt{μ} of the Prop 7.3 tail, the base \texttt{g0 : X₀ → X}, the mark \texttt{b} in \texttt{Y} with invariant (5), and a family of candidate lists \texttt{d\_l} in \texttt{Y} with \texttt{|b| + |d\_l| ≤ σ}, there is a next pair \texttt{pair' : X' → Y'} with permitted steps and a commuting square, invariant (5) for the moved mark at \texttt{X'} along \texttt{stepX ∘ g0}, and: either every candidate list is isolated relative to \texttt{b}, or some candidate \texttt{d\_l} is failing and \texttt{tp(b, d\_l / X')} is not tied free over \texttt{X} (nonfree extension, Prop 7.3 + type-identifying amalgamation, \texttt{infra\_78\_matrix\_successor\_step}'s construction). In the first case the step is the identity.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/MatrixRecursion.lean}{AEC/Section7/MatrixRecursion.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Prop 7.8: the \texttt{θ⁺} shrink to a level-\texttt{λ} pair \texttt{A ≤ U} (\texttt{infra\_78\_theta\_shrink})}{Prop 7.8: the theta+ shrink to a level-lambda pair A U (infra\_78\_theta\_shrink)}}\label{lean:AEC.Section7.ThetaShrink}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.MatrixRecursion} (sections/07-isolation.tex, lines 455--461).}\par\smallskip

Paper (Prop 7.8 proof): at the isolated stage \texttt{i}, build increasing level-\texttt{λ} pairs \texttt{A\_α ≤ U\_α} (\texttt{α < θ⁺}) inside \texttt{R\_i, S\_i} (requirement 1 for the pairs, requirement 2 for the approximation copies of an enumeration of \texttt{U\_α}, placed in \texttt{A\_\{α+1\}}), and take unions \texttt{A ≤ U}; then for every \texttt{c ⊆ U} with \texttt{|c| ≤ θ} the majority characterization gives the tied free-extension identity \texttt{tp(b, c / X\_i) = tp(b, c / A)\textasciicircum{}\{fr\}\_\{X\_i\}} (\texttt{IsTiedFreeMixed}).

\texttt{infra\_78\_theta\_chain\_rc} instantiates it at the recursion matrix.

The \texttt{θ⁺} chain records sequences for the \texttt{θ}-fold repetition lists of its stages (\texttt{infra\_78\_bkRep}), so the joint list \texttt{(b, c)} gets its sequence directly; no many-to-one reindexing is used. Hypotheses \texttt{λ ≤ σ} and \texttt{|uIdx| ≤ θ} are explicit: \texttt{|uIdx| ≤ θ} follows from the finite tuple of \texttt{proposition\_7\_8} and \texttt{ℵ₀ ≤ θ};

\textbf{Theorem} (\texttt{infra\_78\_theta\_union}). \textbf{\texttt{infra\_78\_theta\_union}} (union step of the \texttt{θ⁺} shrink).

\textbf{Theorem} (\texttt{infra\_78\_factor\_arrow}). Factorization through a range: an arrow into \texttt{X} whose image lies in the image of another permitted arrow into \texttt{X} factors through it by a permitted arrow (coherence).

\textbf{Theorem} (\texttt{infra\_78\_arrow\_cancel}). Arrows into an object are determined by their composite with an arrow out of it.

\textbf{Theorem} (\texttt{infra\_78\_refl\_comp}). Under the hypotheses displayed in its signature, \texttt{SystemArrow.comp (SystemArrow.refl A) f = f}.

\textbf{Definition} (\texttt{infra\_78\_seq\_sub}). Restriction of an approximation sequence to a subtuple and to a subfamily of its copies: the subtuple bound (\texttt{ApproximationSequence.subtuple\_uniform}) survives on any subfamily.

\textbf{Definition} (\texttt{infra\_78\_PairRange}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_78\_obj\_card}). Under the hypotheses displayed in its signature, \texttt{\#((P.scheme.asSystem hℓel A).obj PUnit.unit).carrier = ℓ}.

\textbf{Definition} (\texttt{infra\_78\_bkRep}). A construction producing a term of \texttt{(Sum.inr ⁻¹' D : Set (M.Y i).model.carrier) × θ.ord.ToType → (M.Y i).model.carrier}.

\textbf{Theorem} (\texttt{infra\_78\_theta\_step}). \textbf{One step of the \texttt{θ⁺} recursion.} A small \texttt{D ⊆ T} (closure requirement 1 and the list-indexed closure requirement 2 on \texttt{T}) lies in the image \texttt{E ⊆ T} of a level-\texttt{ℓ} pair, and \texttt{E} contains the copies of a requirement-2 approximation sequence for the \texttt{θ}-fold repetition list of the top points of \texttt{D}, cut down to exactly \texttt{ℓ} copies.

\textbf{Theorem} (\texttt{infra\_78\_succ\_bounded}). A family of at most \texttt{θ} points of \texttt{θ⁺} has a strict upper bound (regularity of \texttt{θ⁺}).

\textbf{Definition} (\texttt{infra\_78\_thetaD}). A construction producing a term of \texttt{ι → Set C}.

\textbf{Theorem} (\texttt{infra\_78\_thetaD\_eq}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_thetaD s₀ F α = s₀ ∪ ⋃ β : Set.Iio α, F (infra\_78\_thetaD s₀ F β.1)}.

\textbf{Definition} (\texttt{infra\_78\_ThetaChainOut}). Output of the \texttt{θ⁺} shrink construction at stage \texttt{i} (see \texttt{infra\_78\_theta\_chain}).

\textbf{Theorem} (\texttt{infra\_78\_theta\_chain}). \textbf{\texttt{infra\_78\_theta\_chain}} (Prop 7.8 proof, the \texttt{θ⁺} shrink construction). \texttt{I\_p} and \texttt{b}) lies in a level-\texttt{λ} pair \texttt{A ≤ U} inside \texttt{X\_i ≤ Y\_i} with images in \texttt{T}, such that every top list \texttt{c ⊆ U} of length \texttt{≤ θ} has an approximation sequence over \texttt{X\_i} (test size \texttt{λ}, exactly \texttt{λ} copies) all of whose copies lie in \texttt{A}.

\textbf{Theorem} (\texttt{infra\_78\_theta\_chain\_rc}). \textbf{\texttt{infra\_78\_theta\_chain} at the recursion matrix.} At a stage \texttt{i} of cofinality \texttt{> λ} of the recursion matrix, closure requirements 1 and 2 (\texttt{infra\_78\_rnext\_closure}) feed \texttt{infra\_78\_theta\_chain} with \texttt{T = R\_i}.

\textbf{Theorem} (\texttt{infra\_78\_theta\_free\_identity}). \textbf{\texttt{infra\_78\_theta\_free\_identity}} (Prop 7.8 proof, majority characterization of the free extension, tied form). Let \texttt{jA : A → X} be permitted from level \texttt{λ} into level \texttt{κ ≥ λ}, and let \texttt{q = tp(b, c / X)}. If \texttt{q} has an approximation sequence over \texttt{X} with test size \texttt{≥ λ} and at least \texttt{λ} copies, all of whose copies lie in \texttt{A}, then \texttt{q} is the tied free extension of its restriction to \texttt{A}: \texttt{IsTiedFreeMixed jA (q ↾ A) q}.

Proof (paper): given a sequence \texttt{a} for \texttt{q ↾ A} and a move \texttt{Z ↦ Z₀} of a large-base query over \texttt{a}, the copies inside \texttt{A}, cut down to a bounded subfamily \texttt{b} (size \texttt{(|Z| + |q| + ℵ₀)⁺ < λ}, strong limit), form an approximation sequence for \texttt{q ↾ A} (strong arrows preserve diagrams). A common move \texttt{Z₁} of \texttt{Z} over \texttt{a} and \texttt{b} (\texttt{infra\_78\_common\_move\_mixed}) is compared with \texttt{Z₀} through an index of \texttt{a} outside both exception sets, and with the actual large-base answer on \texttt{Z} through an index of \texttt{b} outside both exception sets.

\textbf{Theorem} (\texttt{infra\_78\_theta\_shrink}). \textbf{\texttt{infra\_78\_theta\_shrink}} (Prop 7.8, the \texttt{θ⁺} shrink and the tied free-extension identity). At a stage \texttt{i} of cofinality \texttt{> λ} of the recursion matrix, with \texttt{λ ≤ σ} (so the matrix level \texttt{μ ∈ infra\_73\_tailSet P σ} — built from \texttt{infra\_69\_recursion\_tail} — is recursion-closed at \texttt{σ ≥ λ}, discharging the requirement-2 closure hypothesis of \texttt{infra\_78\_theta\_chain\_rc}) and \texttt{|b| ≤ θ}, every small seed \texttt{s₀ ⊆ R\_i} containing the marked tuple \texttt{b} lies in a level-\texttt{λ} pair \texttt{A ≤ U} inside \texttt{X\_i ≤ Y\_i} with images in \texttt{R\_i}, such that for EVERY list \texttt{c} from \texttt{U} of length \texttt{≤ θ} (repeated entries allowed, also with \texttt{b}), \texttt{tp(b, c / X\_i)} is the TIED free extension of its restriction to \texttt{A} (\texttt{IsTiedFreeMixed}, \texttt{infra\_78\_theta\_free\_identity}). The sequence for the joint list \texttt{(b, c)} comes directly from the LIST-indexed requirement 2 (\texttt{infra\_78\_bkListTuple}, \texttt{infra\_78\_pairRepCopyReq}); no many-to-one reindexing is used.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/ThetaShrink.lean}{AEC/Section7/ThetaShrink.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Shrink — level-λ pair A ≤ U inside X\_i ≤ Y\_i containing I\_p and b, with freeness and}{Shrink level-lambda pair A U inside X\_i Y\_i containing I\_p and b, with freeness and}}\label{lean:AEC.Section7.infra_78s_shrink}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.MatrixRecursion} (sections/07-isolation.tex, lines 455--461).}\par\smallskip

- note: piece of \texttt{infra\_78s\_pair}; general-scheme counterpart of \texttt{infra\_78\_isolation\_over\_A} (ThetaShrink.lean, IsolationTransfer.lean). The isolation over X\_i is the choice of the stage ; the transfer to A by Lemma 7.6 is done downstream (\texttt{general\_proposition\_7\_8\_scheme}).

\textbf{Theorem} (\texttt{infra\_78s\_shrink}). \textbf{Shrink.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_shrink.lean}{AEC/Section7/infra\_78s\_shrink.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Bookkeeping sets of Proposition 7.8 (\texttt{infra\_78\_bookkeeping\_sets\_instantiate})}{Bookkeeping sets of Proposition 7.8 (infra\_78\_bookkeeping\_sets\_instantiate)}}\label{lean:AEC.Section7.Bookkeeping}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 461--466 --- proof of Proposition 7.8}
Keep $I_p$ in every
base and $b$ in every top. At successor stage $\alpha+1$, take a tuple
enumerating $U_\alpha$. By the second closure requirement it has
$\lambda$ approximation copies in $R_i$. Include every coordinate
of these copies in $A_{\alpha+1}$, and include $A_\alpha,U_\alpha$
in the next pair, using the first closure requirement.
\end{sourcequote}

Each request adds at most \texttt{ρ} points (\texttt{infra\_78\_bkRequests\_card}).

The instantiation uses only the commutation law of the matrix (pair closure at limit stages). Requirement 1 at stages of cofinality \texttt{> λ} (\texttt{infra\_78\_bookkeeping\_req1\_high\_cof}) takes the composition law \texttt{Infra78Matrix.CompLaw} as an explicit hypothesis; requirement 2 at such stages (\texttt{infra\_78\_bookkeeping\_req2\_high\_cof}) also takes continuity at limits \texttt{Infra78Matrix.ContAtLimits} (local character on the stage chain \texttt{infra\_78\_stageChain}). The combined statement is \texttt{infra\_78\_bookkeeping\_assembly}.

\textbf{Definition} (\texttt{infra\_78\_pick}). A chosen witness set of size at most \texttt{ρ} for \texttt{Q}, or \texttt{∅}.

\textbf{Theorem} (\texttt{infra\_78\_pick\_card}). Under the hypotheses displayed in its signature, \texttt{\#(infra\_78\_pick ρ Q) ≤ ρ}.

\textbf{Theorem} (\texttt{infra\_78\_pick\_spec}). Under the hypotheses displayed in its signature, \texttt{Q (infra\_78\_pick ρ Q)}.

\textbf{Definition} (\texttt{infra\_78\_bkCarrier}). A construction producing a term of \texttt{Type u}.

\textbf{Definition} (\texttt{infra\_78\_bkStep}). A construction producing a term of \texttt{infra\_78\_bkCarrier M j → infra\_78\_bkCarrier M i}.

\textbf{Definition} (\texttt{infra\_78\_bkTuple}). The tuple of top points of \texttt{s} over the base \texttt{X\_i} (realized in \texttt{Y\_i}).

\textbf{Theorem} (\texttt{infra\_78\_bkStep\_pair}). Forward maps preserve the left/right summands and commute with the pair arrows.

\textbf{Definition} (\texttt{Infra78Matrix.CompLaw}). The composition law of a \texttt{ρ⁺} matrix (an obligation of \texttt{infra\_78\_matrix\_construction}).

\textbf{Theorem} (\texttt{infra\_78\_bkStep\_trans}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_bkStep M (h₁.trans h₂) z = infra\_78\_bkStep M h₂ (infra\_78\_bkStep M h₁ z)}.

\textbf{Definition} (\texttt{infra\_78\_bkReq1}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_78\_bookkeeping\_req1\_high\_cof}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_bkReq1 M hℓel i s (R i)}.

\textbf{Definition} (\texttt{infra\_78\_seq\_host\_transfer}). \textbf{Approximation sequences transfer along a host arrow.} If \texttt{h : host₁ → host₂} is permitted, commutes with the inclusions of the common base, and carries the tuple of \texttt{p₁} to that of \texttt{p₂} (along \texttt{e}), every approximation sequence of \texttt{p₁} (with bounded joints) is one of \texttt{p₂}, with the same test size, index and copies.

\textbf{Definition} (\texttt{Infra78Matrix.ContAtLimits}). Continuity of a \texttt{ρ⁺} matrix at limits (Def 7.7 continuous pairs; an obligation of \texttt{infra\_78\_matrix\_construction}): at a limit stage every element of \texttt{X\_i} and of \texttt{Y\_i} comes from an earlier stage.

\textbf{Definition} (\texttt{infra\_78\_stg}). The stage of the matrix with ordinal index \texttt{α} below the ordinal of \texttt{i}.

\textbf{Theorem} (\texttt{infra\_78\_stg\_lt}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_stg (ρ := ρ) i α hα < i}.

\textbf{Theorem} (\texttt{infra\_78\_stg\_mono}). Under the hypotheses displayed in its signature, \texttt{infra\_78\_stg (ρ := ρ) i α hα ≤ infra\_78\_stg i β hβ}.

\textbf{Theorem} (\texttt{infra\_78\_stg\_surj}). Under the hypotheses displayed in its signature, \texttt{∃ α, ∃ hα : α < (Ordinal.ToType.toOrd i).1, infra\_78\_stg (ρ := ρ) i α hα = j}.

\textbf{Theorem} (\texttt{infra\_78\_stg\_ord\_limit}). Under the hypotheses displayed in its signature, \texttt{(0 : Ordinal.\{u\}) < (Ordinal.ToType.toOrd i).1 ∧ Order.IsSuccLimit (Ordinal.ToType.toOrd i).1}.

\textbf{Definition} (\texttt{infra\_78\_stageChain}). The stages below a limit \texttt{i} as a \texttt{SameLevelChain} with union \texttt{X\_i} (needs the composition law and continuity at limits).

\textbf{Theorem} (\texttt{infra\_78\_stageChain\_cof}). Under the hypotheses displayed in its signature, \texttt{(infra\_78\_stageChain M hM hC i hi).δ.cof = Order.cof (Set.Iio i)}.

\textbf{Theorem} (\texttt{infra\_78\_bk\_pull}). Pull a small subset of \texttt{R\_i} at a limit of cofinality \texttt{> λ} back to a non-limit stage \texttt{k} above a given \texttt{j₀ < i} (composition law).

\textbf{Theorem} (\texttt{infra\_78\_bookkeeping\_req2\_high\_cof}). Local character (\texttt{infra\_78\_tied\_local} on the stage chain below \texttt{i}) makes the type free from an earlier stage; copies supplied at an intervening successor stage are transferred to the image tuple (\texttt{infra\_78\_seq\_host\_transfer}) and persist over \texttt{X\_i} (\texttt{infra\_78\_copies\_persist\_at\_limits}).

\textbf{Definition} (\texttt{infra\_78\_pairTuple}). The tuple of top points of \texttt{s ⊆ |X| ⊕ |Y|} over \texttt{X} (realized in \texttt{Y} along \texttt{f}).

\textbf{Definition} (\texttt{infra\_78\_pairLsReq}). Pair-local closure requirement 1 request.

\textbf{Definition} (\texttt{infra\_78\_pairCopyReq}). Pair-local closure requirement 2 request.

\textbf{Definition} (\texttt{infra\_78\_pairListTuple}). The tuple of a LIST \texttt{d} of top points over \texttt{X} (realized in \texttt{Y} along \texttt{f}); entries may repeat.

\textbf{Definition} (\texttt{infra\_78\_pairRep}). The \texttt{λ}-fold repetition list of the top points of \texttt{s}: every point of \texttt{s} occurs \texttt{λ} times, so every list of length \texttt{≤ λ} from \texttt{s} (with arbitrary repetitions) is an INJECTIVE reindexing of it.

\textbf{Definition} (\texttt{infra\_78\_pairRepCopyReq}). Pair-local list-indexed closure requirement 2 request (the repetition list of \texttt{s}).

\textbf{Definition} (\texttt{infra\_78\_listSeq\_reindex}). Restriction of a list sequence along an injective coordinate map \texttt{ρ} with \texttt{d' ∘ ρ = d} (\texttt{ApproximationSequence.subtuple\_uniform}; no many-to-one reindexing).

\textbf{Definition} (\texttt{infra\_78\_pairRequests}). Pair-local requests of a small parameter set.

\textbf{Theorem} (\texttt{infra\_78\_pair\_bookkeeping\_close}). Under the hypotheses displayed in its signature, \texttt{∃ T' : Set (X.model.carrier ⊕ Y.model.carrier), T ⊆ T' ∧ \#T' ≤ ρ ∧ (∀ x, (Sum.inl x : X.model.carrier ⊕ Y.model.carrier) ∈ T' → (Sum.inr (f.onVertex PUnit.unit x) : …}.

\textbf{Definition} (\texttt{infra\_78\_bkListTuple}). The tuple of a LIST of top points of stage \texttt{i} over \texttt{X\_i} (entries may repeat).

\textbf{Theorem} (\texttt{infra\_78\_bookkeeping\_req2\_list\_high\_cof}). \textbf{List-indexed closure requirement 2 at stages of cofinality \texttt{> λ}.} As \texttt{infra\_78\_bookkeeping\_req2\_high\_cof}, for LISTS \texttt{d : I → Y\_i} (\texttt{|I| ≤ λ ≤ σ}, repetitions allowed) whose points lie in \texttt{R\_i}: the list is pulled back to an intervening non-limit stage \texttt{k} past a local-character stage (\texttt{infra\_78\_bk\_pull}, choosing preimages of its points), the non-limit list supply gives a sequence there, and it is transferred to \texttt{Y\_i} along \texttt{stepY} with the identity on the list index (\texttt{infra\_78\_seq\_host\_transfer}) and persists over \texttt{X\_i}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/Bookkeeping.lean}{AEC/Section7/Bookkeeping.lean}}\par\smallskip

\subsubsection{\texorpdfstring{One step of the θ⁺-chain: a level-λ pair inside R\_i, S\_i holding the requested sets, with λ copies in its …}{One step of the theta+-chain: a level-lambda pair inside R\_i, S\_i holding the requested sets, with lambda copies in its ...}}\label{lean:AEC.Section7.infra_78s_sb_step}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Bookkeeping} (sections/07-isolation.tex, lines 461--466).}\par\smallskip

- note: piece of \texttt{infra\_78s\_sb\_chain}. Planned proof: closure requirement 2 on the list enumerating \texttt{B0 × Θ} (\texttt{|Θ| = λ}; every bounded list from \texttt{B0}, repetitions allowed, is an injective sub-list of it), cut to λ copies; closure requirement 1 on \texttt{A0 ∪} (their coordinates) and \texttt{B0}.

\textbf{Structure} (\texttt{General.SbPair78}). The data packaged in its fields, as displayed in the listing.

\textbf{Theorem} (\texttt{infra\_78s\_sb\_step}). \textbf{One step of the θ⁺-chain.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_sb_step.lean}{AEC/Section7/infra\_78s\_sb\_step.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The union of the θ⁺-chain of level-λ pairs inside X\_i ≤ Y\_i}{The union of the theta+-chain of level-lambda pairs inside X\_i Y\_i}}\label{lean:AEC.Section7.infra_78s_sb_union}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 466--475 --- proof of Proposition 7.8}
The requests
have cardinality $\lambda$. At proper limits take unions; the upper
bound clause into $X_i,Y_i$ keeps them strong there. Finally put
\[
 A=\bigcup_{\alpha<\theta^+}A_\alpha,
 \qquad U=\bigcup_{\alpha<\theta^+}U_\alpha.
\]
Because $\lambda$ is strong limit and $\theta<\lambda$, we have
$\theta^+<\lambda$. Both unions are level-$\lambda$ objects, and
the common upper bound clause gives $A\leq U$.
\end{sourcequote}

- note: piece of \texttt{infra\_78s\_sh\_build}.

\textbf{Theorem} (\texttt{infra\_78s\_sb\_cancel}). Arrows into a common target cancel on the right.

\textbf{Theorem} (\texttt{infra\_78s\_sb\_union\_one}). \textbf{One union.} A chain of level-\texttt{λ} objects with arrows into a level-\texttt{κ} object whose images increase has a level-\texttt{λ} union, mapping into the target, covered by the members, with the union property for every cocone compatible with the factorizations.

\textbf{Theorem} (\texttt{infra\_78s\_sb\_union}). \textbf{The union pair.} An increasing (by images) chain of level-\texttt{λ} pairs inside a level-\texttt{κ} pair \texttt{X\_i ≤ Y\_i}, of length at most \texttt{λ}, has a level-\texttt{λ} union pair inside \texttt{X\_i ≤ Y\_i} whose images are the unions of the images.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_sb_union.lean}{AEC/Section7/infra\_78s\_sb\_union.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Regularity of θ⁺}{Regularity of theta+}}\label{lean:AEC.Section7.infra_78s_sb_regular}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 477--481 --- proof of Proposition 7.8}
Let $c$ have length at most $\theta$ in $U$. Regularity of $\theta^+$
puts $(b,c)$ inside some $U_\alpha$. The next base contains $\lambda$
copies of its type over $X_i$, with the exception estimates above.
For any fixed sufficient testing arity below $\lambda$, select a
bounded subsequence longer than that arity's exception bound.
\end{sourcequote}

- note: piece of \texttt{infra\_78s\_sb\_chain}: at most θ stages below θ⁺ are bounded by a stage.

\textbf{Theorem} (\texttt{infra\_78s\_sb\_regular}). \textbf{Regularity of θ⁺.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_sb_regular.lean}{AEC/Section7/infra\_78s\_sb\_regular.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The θ⁺-chain of level-λ pairs A\_α ≤ U\_α inside R\_i, S\_i, with copies of every bounded list from the chain …}{The theta+-chain of level-lambda pairs A\_alpha U\_alpha inside R\_i, S\_i, with copies of every bounded list from the chain ...}}\label{lean:AEC.Section7.infra_78s_sb_chain}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_78s_sb_regular} (sections/07-isolation.tex, lines 477--481).}\par\smallskip

- note: piece of \texttt{infra\_78s\_sh\_build}. The pairs are recorded with their arrows into X\_i ≤ Y\_i and increasing images (the union is taken in \texttt{infra\_78s\_sb\_union}); the copies clause is stated for every list of length ≤ θ whose entries lie in the images of the chain ("Regularity of θ\textasciicircum{}+ puts (b, c) inside some U\_α").

\textbf{Theorem} (\texttt{infra\_78s\_sb\_chain}). \textbf{The θ⁺-chain of pairs.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_sb_chain.lean}{AEC/Section7/infra\_78s\_sb\_chain.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A bounded subsequence of the copies}{A bounded subsequence of the copies}}\label{lean:AEC.Section7.infra_78s_sb_select}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_78s_sb_regular} (sections/07-isolation.tex, lines 477--481).}\par\smallskip

- note: piece of \texttt{infra\_78s\_sh\_build}. Pure cardinal arithmetic: below a limit cardinal \texttt{λ}, a subset of size \texttt{(τ + |L| + ℵ₀)⁺ < λ} of a family of at least \texttt{λ} copies.

\textbf{Theorem} (\texttt{infra\_78s\_sb\_select}). \textbf{A bounded subsequence.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_sb_select.lean}{AEC/Section7/infra\_78s\_sb\_select.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The θ⁺-chain of level-λ pairs A\_α ≤ U\_α inside R\_i, S\_i and its union A ≤ U, with bounded copies of every (b, …}{The theta+-chain of level-lambda pairs A\_alpha U\_alpha inside R\_i, S\_i and its union A U, with bounded copies of every (b, ...}}\label{lean:AEC.Section7.infra_78s_sh_build}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_78s_sb_regular} (sections/07-isolation.tex, lines 477--481).}\par\smallskip

- note: piece of \texttt{infra\_78s\_shrink}; general-scheme counterpart of the single-model ThetaShrink.lean. The levels λ are taken in \texttt{T5 ∩ Lim T5} (Convention 5.3 \texttt{EligibleSubclass.lim}), so that λ is a limit cardinal and the bounded subsequence (τ + θ + ℵ₀)⁺ stays below λ.

\textbf{Theorem} (\texttt{infra\_78s\_sh\_build}). \textbf{The θ⁺-chain of pairs and its union.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_sh_build.lean}{AEC/Section7/infra\_78s\_sh\_build.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Mixed-level tied free lift (grokbot\_02)}{Mixed-level tied free lift (grokbot\_02)}}\label{lean:AEC.Section7.MixedTiedLift}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 481--488 --- proof of Proposition 7.8}
These
copies are inside $A$ and compute the actual large-base type. The
majority characterization of free extension now says that
\[
 \tp(b,c/X_i)=\tp(b,c/A)^{\mathrm{fr}}_{X_i}.
\]
Explicitly, move a large-base query into $A$ over the selected copies
and over canonical approximations for the small type.
\end{sourcequote}

The same-level proof used a structural isomorphism \texttt{A ≅ B} only to \emph{move} queries from \texttt{B} into \texttt{A}; here every move is the mixed saturation move \texttt{infra\_78\_move\_mixed} (bounded below \texttt{ν}). The chart of \texttt{B}, the Proposition 4.9 placement and the strong hull all live at \texttt{B}'s level \texttt{μ}, exactly as in the same-level proof.

\textbf{Theorem} (\texttt{infra\_78\_move\_query\_mixed}). Mixed \texttt{move\_query}: one move of \texttt{Z} (bounded below \texttt{ν}) over the whole concatenated sequence.

\textbf{Theorem} (\texttt{infra\_78\_common\_move\_mixed}). Mixed common move: one query from \texttt{B} is a sequence-move over two approximation sequences at once (\texttt{infra\_78\_move\_mixed} over the union of both concatenations).

\textbf{Structure} (\texttt{Infra78ChartSupportMixed}). E5 support (no Galois/majority): chart of \texttt{B}, power-fixed \texttt{χ ≤ seq.τ}, free-root, and majority-valued Prop 4.9 \texttt{q}/\texttt{hnat}/\texttt{hcoh} (so placement matches moved majority).

\textbf{Theorem} (\texttt{infra\_78\_majority\_reindex\_mixed}). Reindexing a majority answer along a parameter map: common good index + uniqueness. Uses \texttt{SameD.comp} (no injectivity of \texttt{ι} required).

\textbf{Theorem} (\texttt{infra\_78\_moved\_majority\_mixed}). \textbf{E5d.} After \texttt{move\_query}, a \texttt{Z0}-good approximation pushed along \texttt{f} is a majority value of \texttt{seq} on \texttt{Z}. Requires \texttt{seq.τ + ℵ₀ < \#κIndex} so every \texttt{≤ τ} query has a good index.

\textbf{Theorem} (\texttt{infra\_78\_majority\_qPres\_mixed}). \textbf{E5b.} Prop 4.9 prescriptions from per-query moved majority answers (\texttt{χ = seq.τ}). \texttt{hls} lets \texttt{same\_relevel} use intermediate bound \texttt{σ + seq.τ} (no extra \texttt{ls} bump).

\textbf{Theorem} (\texttt{infra\_78\_chart\_support\_mixed}). \textbf{E5c.} Assemble chart + power-fixed \texttt{χ = seq.τ} + free-root + majority \texttt{qPres}. Caller must supply the Prop 4.9 cardinal hypotheses on \texttt{seq.τ} (see \texttt{exists}).

\textbf{Theorem} (\texttt{infra\_78\_placement\_mu\_hull\_mixed}). \textbf{Done.} μ-hull of Prop 4.9 chart image ∪ \texttt{z} inside \texttt{E(J)}, with chart factor and \texttt{zN} section.

\textbf{Theorem} (\texttt{infra\_78\_tied\_of\_majority\_mixed}). \textbf{Mixed majority answers are tied} (port of \texttt{infra\_610\_tied\_of\_majority}; the common move is \texttt{infra\_78\_common\_move\_mixed}).

\textbf{Theorem} (\texttt{infra\_78\_tied\_placement\_mixed}). Under the hypotheses displayed in its signature, \texttt{∃ (qB : TupleOver K oneVertexShape P.scheme hμ B) (eB : p.idx ≃ qB.idx), qB.ν = μ ∧ ∀ \{ι : Type u\} (Z : ι → Occurrence K oneVertexShape (P.scheme.asSystem hμ B)), \#ι ≤ …}.

\textbf{Theorem} (\texttt{infra\_78\_tied\_at\_mixed}). Under the hypotheses displayed in its signature, \texttt{∃ (seq : ApproximationSequence p) (qB : TupleOver K oneVertexShape P.scheme hμ B) (eB : p.idx ≃ qB.idx), qB.ν = μ ∧ lam ≤ seq.τ ∧ P.g σ + ls K ≤ seq.τ ∧ seq.τ + ℵ₀ < …}.

\textbf{Theorem} (\texttt{infra\_78\_tied\_free\_lift\_mixed}). \textasteriskcentered{}\textasteriskcentered{}Mixed-level tied free lift (proved;

restricts to \texttt{p}: on every parameter list \texttt{Z} from \texttt{A} bounded below \texttt{ν}, the joint diagram of \texttt{qB ↾ A} with \texttt{Z} is the joint diagram of \texttt{p} with \texttt{Z}; and \textasteriskcentered{} is tied free across levels (\texttt{IsTiedFreeMixed}): on every move into \texttt{A} of a bounded query from \texttt{B} it answers as \texttt{p}.

The witness is the Proposition 4.9 chart placement over \texttt{B}'s chart (\texttt{infra\_78\_tied\_at\_mixed}); different arities give one Galois type over \texttt{B} by Theorem 6.6 at \texttt{μ} (\texttt{infra\_73\_differing\_test}), and the restriction clause is tied freeness on the trivial move \texttt{Z ↦ f Z}.

\textbf{Theorem} (\texttt{infra\_78\_tuple\_amalgam\_large\_cat}). The amalgam is \texttt{B₁} itself.

\textbf{Theorem} (\texttt{infra\_78\_tuple\_amalgam\_large\_categorical}). Under the hypotheses displayed in its signature, \texttt{∃ (P : Model K.τ) (g₀ : Language.Embedding K.τ B₀.carrier P.carrier) (g₁ : Language.Embedding K.τ B₁.carrier P.carrier), K.Mem P ∧ K.Strong g₀ ∧ K.Strong g₁ ∧ Model.card …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/MixedTiedLift.lean}{AEC/Section7/MixedTiedLift.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Tied local character (\texttt{infra\_78\_tied\_local\_character})}{Tied local character (infra\_78\_tied\_local\_character)}}\label{lean:AEC.Section7.TiedLocalCharacter}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 488--492 --- proof of Proposition 7.8}
Choose an index
outside the exception sets for the query and its moved copy. The
actual answer therefore equals the small free evaluation. The
testing theorem identifies the whole type. The bounds needed for
this argument are below $\lambda$, since $|b,c|\leq\theta$.
\end{sourcequote}

The untied \texttt{IsFreeFrom} is vacuous (\texttt{AEC/Audit/FreeFromVacuous.lean}), so Prop 6.13 and the local-character contradiction of Prop 7.8 are run on tied freeness \texttt{IsTiedFree}.

(c) \texttt{infra\_78\_tiedFree\_restrict} (\textbf{proved}): tied freeness along \texttt{X → A → B} restricts to tied freeness along \texttt{X → A} of the restriction to \texttt{A}. \textasteriskcentered{} (b) \texttt{infra\_78\_tiedFree\_base\_mono} (\textbf{proved}): tied freeness along \texttt{X → A → B} gives tied freeness along \texttt{A → B} (Theorem 6.10 uniqueness of the free evaluation, via a common move). \textasteriskcentered{} (a) bounded form \texttt{infra\_78\_tied\_local\_bounded} (\textbf{proved}): for each query bound \texttt{τ₀ < μ} some stage is tied-free up to queries of size \texttt{τ₀} (\texttt{IsTiedFreeUpTo}). \textasteriskcentered{} testing reduction \texttt{infra\_78\_tiedFree\_of\_upTo} (\textbf{proved}): tied freeness up to the testing arity \texttt{g(σ) + LS(K)} is full tied freeness (tied free lift + Theorem 6.6). \textasteriskcentered{} (a) \texttt{infra\_78\_tied\_local} (\textbf{proved}): one stage is tied-free on every bounded query.

\textbf{Theorem} (\texttt{infra\_78\_idx\_lt\_of\_seq}). The tuple coordinates of an approximation sequence are below the level.

\textbf{Theorem} (\texttt{infra\_78\_tiedFree\_restrict}). \textbf{(c) Restriction of tied freeness (proved).} If \texttt{q} over \texttt{B} is tied free along \texttt{X → A → B} from its restriction to \texttt{X}, then its restriction to \texttt{A} is tied free along \texttt{X → A} from the same restriction to \texttt{X}. A move \texttt{Z ↦ Z₀} along \texttt{g} pushes along \texttt{f} to a move along \texttt{g ≫ f} (\texttt{diagram\_preserved} for the strong arrow \texttt{f}), and the anchored joint of \texttt{q ↾ A} on \texttt{Z} is literally the anchored joint of \texttt{q} on \texttt{f(Z)}.

\textbf{Theorem} (\texttt{infra\_78\_anchored\_refl}). The anchored joint along the identity is the type joint.

\textbf{Theorem} (\texttt{infra\_78\_exists\_outside\_two}). Two sets of size at most an infinite \texttt{c < \#κ} do not cover \texttt{κ}.

\textbf{Theorem} (\texttt{infra\_78\_exists\_seq\_ge}). Lemma 6.9 at a recursion-closed level, with query size at least a prescribed \texttt{t < μ}.

\textbf{Theorem} (\texttt{infra\_78\_tiedFree\_base\_mono}). \textbf{(b) Base monotonicity of tied freeness (proved).} At a recursion-closed level, if \texttt{q} over \texttt{B} is tied free along \texttt{X → A → B} from its restriction to \texttt{X}, then it is tied free along \texttt{A → B} from its restriction to \texttt{A}.

Given any sequence \texttt{a} for \texttt{q ↾ A} with a move \texttt{Z ↦ Z₀}, take a Lemma 6.9 sequence \texttt{x} for \texttt{q ↾ X}; by (c) its image \texttt{g(x)} is an approximation sequence for \texttt{q ↾ A}. A common move \texttt{Z₁} of \texttt{Z} over \texttt{a} and \texttt{g(x)} (saturation) compares both majorities with \texttt{q ↾ A} on \texttt{Z₁}, and the hypothesis (applied to \texttt{x} and a move of \texttt{Z} along \texttt{g ≫ f}) identifies the \texttt{g(x)} majority with \texttt{q} on \texttt{Z}.

\textbf{Definition} (\texttt{IsTiedFreeUpTo}). Tied freeness for queries of size at most \texttt{τ₀} (the bounded-arity form of \texttt{IsTiedFree}).

\textbf{Theorem} (\texttt{infra\_78\_exists\_trappable\_seq}). A Lemma 6.9 sequence over the union of a chain, at query size \texttt{τ₀}, with a regular length placed on one side of \texttt{cf(δ)} (the hypotheses of \texttt{infra\_613\_trap\_in\_stage}).

\textbf{Theorem} (\texttt{infra\_78\_tied\_local\_bounded}). \textbf{(a) Tied local character at a bounded arity (proved).} At a recursion-closed level, for a same-level chain \texttt{C} and a small tuple \texttt{p} over its union (\texttt{\#p.idx < cf δ}), for every query bound \texttt{ℵ₀ ≤ τ₀ < μ} some stage \texttt{A\_i} has \texttt{p} tied free from \texttt{p ↾ A\_i} on all queries of size at most \texttt{τ₀}. A Lemma 6.9 code at arity \texttt{τ₀} is trapped in a stage (\texttt{infra\_613\_trap\_in\_stage}); any approximation sequence of \texttt{p ↾ A\_i} with a move is compared with the trapped code through a common move, and the trapped code's majority over the union is \texttt{p} itself.

\textbf{Theorem} (\texttt{infra\_78\_tiedFree\_of\_upTo}). Proof: let \texttt{qB} be the tied free lift of \texttt{q ↾ A} (\texttt{infra\_610\_tied\_free\_lift}). On every test of size \texttt{≤ g(σ) + LS(K)} the tied moves (\texttt{infra\_73\_tied\_move}) give both \texttt{q} and \texttt{qB} the type of \texttt{q ↾ A}, so Theorem 6.6 (\texttt{infra\_73\_differing\_test}) makes them one Galois type over \texttt{B}; the answer of \texttt{qB} on any larger query is carried to \texttt{q} (\texttt{infra\_72\_diagramEq\_of\_sameGalois}).

\textbf{Theorem} (\texttt{infra\_78\_tied\_local}). The bounded form at the testing arity (\texttt{infra\_78\_tied\_local\_bounded}) plus the testing reduction (\texttt{infra\_78\_tiedFree\_of\_upTo}).

\textbf{Theorem} (\texttt{infra\_78\_tiedFree\_trans}). \textbf{Transitivity of tied freeness.} If \texttt{q ↾ A} is tied free from \texttt{X} along \texttt{g : X → A} and \texttt{q} is tied free from \texttt{A} along \texttt{f : A → B}, then \texttt{q} is tied free from \texttt{X} along \texttt{g ≫ f}.

Given a sequence \texttt{x} for \texttt{q ↾ X} and a move \texttt{Z ↦ Z₀} along \texttt{g ≫ f}, the image \texttt{g(x)} is an approximation sequence for \texttt{q ↾ A} (first hypothesis, at query sizes \texttt{≤ |Z|}). A move \texttt{Z ↦ Z₁} along \texttt{f} over \texttt{g(x)} lets the second hypothesis answer \texttt{Z} by \texttt{q ↾ A} on \texttt{Z₁}; one index outside both exception sets identifies \texttt{q ↾ A} on \texttt{Z₁} with \texttt{q ↾ X} on \texttt{Z₀}.

\textbf{Theorem} (\texttt{infra\_78\_tiedFree\_congr\_arrow}). Tied freeness from the restriction is invariant under equal arrows.

\textbf{Theorem} (\texttt{infra\_78\_tied\_continuity}). Local character (\texttt{infra\_78\_tied\_local}) gives a stage; transitivity (\texttt{infra\_78\_tiedFree\_trans}) carries freeness from \texttt{X} to the union.

\textbf{Theorem} (\texttt{infra\_611\_test\_le\_testCardinal}). The testing arity \texttt{g(σ) + LS(K)} is below \texttt{c(σ)}.

\textbf{Theorem} (\texttt{infra\_611\_tied}). Then \texttt{q} is tied free from \texttt{A} (the free lift of \texttt{q ↾ A}).

\texttt{I} is an approximation sequence for \texttt{q ↾ A} at size \texttt{χ} (queries of \texttt{A} pushed to \texttt{B}); a common move of a test query over \texttt{I} and any other sequence compares both with \texttt{q}, giving tied freeness up to the testing arity, and the testing reduction \texttt{infra\_78\_tiedFree\_of\_upTo} gives it at every bounded query size.

\textbf{Theorem} (\texttt{infra\_78\_code\_copies\_bounded}). At a recursion-closed level \texttt{μ}, every tuple \texttt{p} with \texttt{\#p.idx ≤ σ} and \texttt{\#p.idx ≤ ℓ} (for an infinite \texttt{ℓ < μ}) has an approximation sequence computing its type on all parameter tests of size at most \texttt{ℓ} (\texttt{seq.τ = ℓ}, with the \texttt{|Z| + ℵ₀} exception estimate, also for every subtuple by \texttt{ApproximationSequence.subtuple\_uniform}), with exactly \texttt{ℓ⁺} copies, and at most \texttt{ℓ⁺} coordinates in total. The cost \texttt{ℓ⁺} depends only on \texttt{ℓ}, so \texttt{ρ ≥ ℓ⁺} bounds the copies added per list at each stage of the matrix.

\textbf{Theorem} (\texttt{infra\_78\_fixed\_list\_eventually\_free}). For a same-level chain at a recursion-closed level and a tuple \texttt{p} over its union with \texttt{\#p.idx < cf δ}, there is a stage \texttt{j} such that for all stages \texttt{j ≤ i ≤ k}, the restriction \texttt{p ↾ X\_k} is tied free from \texttt{X\_i}. In Prop 7.8 this is the contradiction for the fixed list \texttt{d} found by Fodor: the construction makes \texttt{tp(b, d / X\_\{i+1\})} non-free over \texttt{X\_i} stationarily often, while this lemma (local character \texttt{infra\_78\_tied\_local}, then base monotonicity and restriction) makes it free at every stage past \texttt{j}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/TiedLocalCharacter.lean}{AEC/Section7/TiedLocalCharacter.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The majority characterization of free extension, mixed level (tp(b, c/X\_i) = tp(b, c/A)\textasciicircum{}fr\_\{X\_i\})}{The majority characterization of free extension, mixed level (tp(b, c/X\_i) = tp(b, c/A)\textasciicircum{}fr\_X\_i)}}\label{lean:AEC.Section7.infra_78s_sh_majority}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.TiedLocalCharacter} (sections/07-isolation.tex, lines 488--492).}\par\smallskip

- note: piece of \texttt{infra\_78s\_shrink}; general-scheme counterpart of \texttt{infra\_78\_isolation\_over\_A}'s freeness step (IsolationTransfer.lean).

\textbf{Theorem} (\texttt{infra\_78s\_common\_move\_two}). \textbf{Mixed common move.} One query \texttt{Z} from \texttt{X\_i} moves into \texttt{A} over two bounded families of lists in \texttt{A} at once.

\textbf{Theorem} (\texttt{infra\_78s\_sh\_majority}). \textbf{Majority characterization (mixed level).} A tuple over \texttt{X\_i} (level \texttt{κ}) whose type is computed, on every test of each size \texttt{τ < λ}, by a bounded family of copies inside a level-\texttt{λ} \texttt{A → X\_i} (with \texttt{|Z| + ℵ₀} exceptions) is the tied free lift of its type over \texttt{A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_sh_majority.lean}{AEC/Section7/infra\_78s\_sh\_majority.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Prop 7.8 for \texttt{p} realized at the level of \texttt{X} (\texttt{infra\_78\_assembly\_glue})}{Prop 7.8 for p realized at the level of X (infra\_78\_assembly\_glue)}}\label{lean:AEC.Section7.AssemblyGlue}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 494--499 --- proof of Proposition 7.8}
The large type is isolated by the choice of $i$. Its uniform fragment
has size at most $h(|b,c|+\aleph_0)<\lambda$, so
Lemma~7.6 gives isolation over $A$. Finally,
$I_p$ still determines the marginal on $b$: it did so at $X_0$, the
matrix preserved its free lift, and the same approximation answers
hold on restriction to $A$.
\end{sourcequote}

\texttt{infra\_78\_matrix\_assembly\_level}: the \texttt{proposition\_7\_8} conclusion on the tail \texttt{infra\_78\_closedTail P} for every finite-tuple \texttt{p} over \texttt{X} realized at the level \texttt{λ} of \texttt{X}. Glue of: \texttt{infra\_78\_assembly\_levels} (\texttt{ρ = 2\textasciicircum{}λ}, matrix level \texttt{κ > ρ⁺}, \texttt{σ = λ}, \texttt{σd = θ}), \texttt{infra\_78\_seed\_stage} (seed \texttt{X → X\_0}, \texttt{Y\_0}, \texttt{b}, \texttt{I\_p}, seeds \texttt{ι0(I\_p) ∪ b}), \texttt{infra\_78\_isolation\_over\_A} (isolated stage \texttt{i}, level-\texttt{λ} pair \texttt{A ≤ U} inside \texttt{X\_i ≤ Y\_i} containing \texttt{I\_p} and \texttt{b}), \texttt{infra\_78\_stage\_transport} + \texttt{infra\_78\_tiedFreeMixed\_trans} (the stage-\texttt{i} mark is tied free over \texttt{X} along \texttt{ι0 ≫ g\_i}), \texttt{infra\_78\_seq\_diagram\_transfer} (\texttt{I\_p} as a sequence for the stage mark), \texttt{infra\_78\_marginal\_identify\_level} (\texttt{φ : X ≅ A}, \texttt{tp(bU/X) = p}) and \texttt{infra\_78\_iso\_rename\_asTuple} (isolation renamed along \texttt{φ}).

\textbf{Theorem} (\texttt{infra\_78\_matrix\_assembly\_level}). \textbf{\texttt{infra\_78\_matrix\_assembly\_level} (proved).}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/AssemblyGlue.lean}{AEC/Section7/AssemblyGlue.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Prop 7.8 for \texttt{p} hosted at any level (\texttt{infra\_78\_marginal\_general\_level})}{Prop 7.8 for p hosted at any level (infra\_78\_marginal\_general\_level)}}\label{lean:AEC.Section7.GeneralLevel}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.AssemblyGlue} (sections/07-isolation.tex, lines 494--499).}\par\smallskip

\texttt{proposition\_7\_8} allows \texttt{p} over \texttt{X} with any host level \texttt{p.ν ≥ λ}. \texttt{infra\_78\_matrix\_assembly\_level} gives the extension \texttt{X ≤ U} for \texttt{p'}; and \texttt{infra\_612\_galois\_trans\_cross\_level\_right\_base} (first host at any level, middle and last at \texttt{λ}) composes \texttt{p \textasciitilde{} p' \textasciitilde{} (mark in U)}. The isolation clause does not mention \texttt{p}.

\textbf{Theorem} (\texttt{infra\_78\_marginal\_general\_level}). \textbf{\texttt{infra\_78\_marginal\_general\_level} (proved).} The \texttt{proposition\_7\_8} conclusion on the tail \texttt{infra\_78\_closedTail P} for every finite-tuple \texttt{p} over \texttt{X}, hosted at any eligible level.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/GeneralLevel.lean}{AEC/Section7/GeneralLevel.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Prop 7.8: isolation transfer from \texttt{X\_i} to the shrunk pair \texttt{A ≤ U} (\texttt{infra\_78\_isolation\_transfer})}{Prop 7.8: isolation transfer from X\_i to the shrunk pair A U (infra\_78\_isolation\_transfer)}}\label{lean:AEC.Section7.IsolationTransfer}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.AssemblyGlue} (sections/07-isolation.tex, lines 494--499).}\par\smallskip

Paper (Prop 7.8 proof, last paragraph): "The large type is isolated by the choice of \texttt{i}. Its uniform fragment has size at most \texttt{h(|b,c| + ℵ₀) < λ}, so Lemma 7.6 gives isolation over \texttt{A}. Finally, \texttt{I\_p} still determines the marginal on \texttt{b} ... Bounded diagram homogeneity gives an isomorphism \texttt{A ≃ X} carrying these anchors to themselves. Transport of approximation evaluations carries \texttt{tp(b/A)} to \texttt{p}. Renaming \texttt{U} along this isomorphism gives the asserted extension of the original \texttt{X}."

Only injective (equivalence) reindexing is used. \textasteriskcentered{} \texttt{infra\_78\_anchor\_iso}: bounded diagram homogeneity (\texttt{diagram\_iso}): two same-level objects whose bounded anchor lists have the same image in a common object are isomorphic by a structural isomorphism carrying one anchor list to the other. \textasteriskcentered{} \texttt{infra\_78\_isolation\_over\_shrink}, \texttt{infra\_78\_isolation\_over\_A}: Lemma 7.6 at the shrink — at the isolated stage, \texttt{tp(b, c / A)} (computed in the level-\texttt{λ} section \texttt{U}) is relatively isolated over \texttt{b} for every \texttt{c ⊆ U}, \texttt{|c| ≤ θ} (repetitions allowed).

\textbf{Theorem} (\texttt{infra\_78\_tiedFreeMixed\_host\_transfer}). \textbf{Host transfer of mixed tied freeness (proved).}

\textbf{Theorem} (\texttt{infra\_78\_anchor\_iso}). \textbf{Anchor homogeneity (proved; \texttt{diagram\_iso}).} Two objects at one level whose bounded anchor lists have the same image in a common object are related by a structural isomorphism carrying one anchor list to the other (paper: "Bounded diagram homogeneity gives an isomorphism \texttt{A ≃ X} carrying these anchors to themselves").

\textbf{Theorem} (\texttt{infra\_78\_isolation\_over\_shrink}). Paper: "The large type is isolated by the choice of \texttt{i}. Its uniform fragment has size at most \texttt{h(|b,c| + ℵ₀) < λ}, so Lemma 7.6 gives isolation over \texttt{A}." Let \texttt{jA : A → B} (\texttt{A} at level \texttt{λ}, \texttt{B = X\_i} at level \texttt{μ}), \texttt{q} a bounded tuple over \texttt{B} (hosted at \texttt{μ}, e.g. \texttt{tp(b, c / X\_i)}), and \texttt{qA} the same tuple over \texttt{A} computed in a level-\texttt{λ} section \texttt{U} (\texttt{gu : A → U}, \texttt{jU : U → host q} with \texttt{jU ∘ gu = incl q ∘ jA} and \texttt{jU (qA) = q}). If \texttt{q} is tied free over \texttt{A} along \texttt{jA} (\texttt{infra\_78\_theta\_shrink}) and relatively isolated (\texttt{infra\_78\_isolated\_stage}), then \texttt{qA} is relatively isolated (\texttt{infra\_78\_tied\_descent\_mixed} after \texttt{infra\_78\_tiedFreeMixed\_host\_transfer}). The level \texttt{λ} must be closed at \texttt{infra\_76\_sigma2 σ} (\texttt{infra\_78\_closedTail} provides this at every \texttt{σ < λ}).

\textbf{Theorem} (\texttt{infra\_78\_isolation\_over\_A}). \textbf{\texttt{infra\_78\_isolation\_over\_A}} (Prop 7.8 proof, "Lemma 7.6 gives isolation over \texttt{A}"; proved). In the recursion matrix (candidates from the \texttt{S}-part, \texttt{infra\_78\_candS}) there is a stage \texttt{i} with \texttt{cf(i) > λ} (\texttt{infra\_78\_isolated\_stage}) such that every small seed \texttt{s₀ ⊆ R\_i} containing the marked tuple \texttt{b} lies in a level-\texttt{λ} pair \texttt{gu : A → U} inside \texttt{X\_i ≤ Y\_i} (\texttt{infra\_78\_theta\_shrink}), \texttt{b} has preimages \texttt{bU} in \texttt{U}, and for EVERY list \texttt{c} of length \texttt{≤ θ} from \texttt{U} (repetitions allowed) the type \texttt{tp(bU, c / A)} computed in the level-\texttt{λ} object \texttt{U} is relatively isolated over \texttt{bU} (\texttt{infra\_78\_isolation\_over\_shrink}). Level hypotheses: the matrix level \texttt{μ} is closed at \texttt{σ ≥ λ} and at the descent parameter \texttt{σd ≥ θ}, and \texttt{λ} is closed at \texttt{infra\_76\_sigma2 σd} (all supplied by \texttt{infra\_78\_closedTail} for levels in that tail).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/IsolationTransfer.lean}{AEC/Section7/IsolationTransfer.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Prop 7.8: \texttt{I\_p} still determines the marginal (\texttt{infra\_78\_marginal\_anchor}, split cycle 63)}{Prop 7.8: I\_p still determines the marginal (infra\_78\_marginal\_anchor, split cycle 63)}}\label{lean:AEC.Section7.MarginalAnchor}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.AssemblyGlue} (sections/07-isolation.tex, lines 494--499).}\par\smallskip

Paper (Prop 7.8 proof): "Fix a bounded approximation list \texttt{I\_p} in \texttt{X} which determines \texttt{p} at a sufficient testing arity. ... Finally, \texttt{I\_p} still determines the marginal on \texttt{b}: it did so at \texttt{X\_0}, the matrix preserved its free lift, and the same approximation answers hold on restriction to \texttt{A}. Bounded diagram homogeneity gives an isomorphism \texttt{A ≃ X} carrying these anchors to themselves. Transport of approximation evaluations carries \texttt{tp(b/A)} to \texttt{p}."

Proved here: \textasteriskcentered{} \texttt{infra\_78\_anchor\_answers}: if the mark \texttt{q} (over the level-\texttt{κ} stage \texttt{B}) is tied free across levels over \texttt{X} along \texttt{ι}, then for any second arrow \texttt{j : X → B} agreeing with \texttt{ι} on the anchors of an approximation sequence of \texttt{q ↾ ι}, the small-test diagrams of \texttt{q ↾ j} and of \texttt{q ↾ ι} agree ("the same approximation answers hold"). \textasteriskcentered{} \texttt{infra\_78\_anchor\_transport}: with \texttt{I\_p} inside the level-\texttt{λ} subobject \texttt{A} (\texttt{jA : A → B}), bounded diagram homogeneity gives \texttt{φ : X ≃ A} carrying the anchors, and \texttt{q ↾ (φ ≫ jA)} answers every small test as \texttt{q ↾ ι}. \textasteriskcentered{} \texttt{infra\_78\_marginal\_section}: the mark computed in the level-\texttt{λ} section \texttt{U} and renamed along \texttt{φ} has the Galois type of \texttt{q ↾ (φ ≫ jA)} over \texttt{X}.

\textbf{Theorem} (\texttt{infra\_78\_anchor\_answers}). \textbf{Same approximation answers (proved).}

\textbf{Theorem} (\texttt{infra\_78\_anchor\_transport}). \textbf{Anchor transport (proved).} With the anchors of an approximation sequence for \texttt{q ↾ ι} inside the image of a level-\texttt{λ} subobject \texttt{jA : A → B}, bounded diagram homogeneity gives a structural isomorphism \texttt{φ : X → A} carrying the anchors to their preimages, and \texttt{q ↾ (φ ≫ jA)} answers every small test as \texttt{q ↾ ι}.

\textbf{Theorem} (\texttt{infra\_78\_marginal\_section}). \textbf{Marginal through the section (proved).} For the level-\texttt{λ} pair \texttt{gu : A → U} inside the stage \texttt{jA : A → B}, \texttt{jU : U → host q} (commuting square), a preimage \texttt{bU} of the mark, and any arrow \texttt{φ : X → A}, the mark computed in \texttt{U} over \texttt{X} along \texttt{φ ≫ gu} has the Galois type of \texttt{q ↾ (φ ≫ jA)}.

\textbf{Theorem} (\texttt{infra\_78\_tiedFreeMixed\_trans}). \textbf{Mixed transitivity of tied freeness (proved; port of \texttt{infra\_78\_tiedFree\_trans}).} If \texttt{q ↾ A} is tied free across levels from \texttt{X} (level \texttt{ν}) along \texttt{g : X → A} and \texttt{q} is tied free from \texttt{A} along \texttt{f : A → B} (both at level \texttt{μ ≥ ν}), then \texttt{q} is tied free across levels from \texttt{X} along \texttt{g ≫ f}. Paper: "the matrix preserved its free lift" (invariant (5) plus the seed).

\textbf{Theorem} (\texttt{infra\_78\_marginal\_identify\_level}). \textbf{Marginal identification at the base level (proved; case \texttt{p.ν = λ}).} Paper: "\texttt{I\_p} still determines the marginal on \texttt{b}: it did so at \texttt{X\_0}, the matrix preserved its free lift, and the same approximation answers hold on restriction to \texttt{A}. Bounded diagram homogeneity gives an isomorphism \texttt{A ≃ X} carrying these anchors to themselves. Transport of approximation evaluations carries \texttt{tp(b/A)} to \texttt{p}." Here \texttt{p} is realized at the level \texttt{ν} of \texttt{X}; \texttt{q} is the mark over the stage \texttt{B} (tied free across levels from \texttt{X} along \texttt{ι}, and answering small tests as \texttt{p} — the seed and invariant (5), via \texttt{infra\_78\_tied\_free\_lift\_mixed} and \texttt{infra\_78\_tiedFreeMixed\_trans}); the anchors \texttt{I\_p} of an approximation sequence for \texttt{q ↾ ι} at the testing arity lie in the level-\texttt{ν} subobject \texttt{jA : A → B}, and \texttt{gu : A → U}, \texttt{jU : U → host q}, \texttt{bU} are the shrink data. Then some structural isomorphism \texttt{φ : X → A} makes the mark in \texttt{U}, over \texttt{X} along \texttt{φ ≫ gu}, realize \texttt{p}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/MarginalAnchor.lean}{AEC/Section7/MarginalAnchor.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Mixed-level scaffolding for Proposition 7.8 (grokbot\_01 Phase 1.2-1.3)}{Mixed-level scaffolding for Proposition 7.8 (grokbot\_01 Phase 1.2-1.3)}}\label{lean:AEC.Section7.MixedLevel}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.AssemblyGlue} (sections/07-isolation.tex, lines 494--499).}\par\smallskip

The same-level infrastructure (\texttt{IsTiedFree}, \texttt{infra\_73\_isMove}, \texttt{lemma\_7\_6\_tied}, \texttt{infra\_610\_tied\_free\_lift}) needs \texttt{ν = μ}.

\textbf{Definition} (\texttt{infra\_78\_isMoveMixed}). A \textbf{mixed-level sequence-move}: \texttt{Z} (in \texttt{B}, level \texttt{μ}) and \texttt{Z0} (in \texttt{A}, level \texttt{ν}) are answered alike by every member of the approximation sequence, pushed along \texttt{f : A → B}.

\textbf{Definition} (\texttt{IsTiedFreeMixed}). \textbf{Mixed-level tied freeness}: \texttt{IsTiedFree} with the base \texttt{A} at level \texttt{ν} and \texttt{B} at level \texttt{μ} (queries bounded below the smaller level \texttt{ν}). For \texttt{ν = μ} it has the same shape as \texttt{IsTiedFree}.

\textbf{Theorem} (\texttt{infra\_78\_move\_mixed}). \textbf{Mixed-level move (proved).} Mixed analogue of the move step of \texttt{infra\_73\_move\_iso}: for \texttt{f : A → B} from level \texttt{ν ≤ μ}, a list \texttt{Z} from \texttt{B} bounded at \texttt{ν} has a copy \texttt{Z'} in \texttt{A} with the same joint diagram over a bounded list \texttt{xs} of \texttt{A} (pushed along \texttt{f}). No structural isomorphism \texttt{A ≅ B} is needed (it does not exist across levels): saturation at level \texttt{ν} (\texttt{IsSaturated}, which is mixed-level) followed by same-level \texttt{diagram\_iso} at \texttt{ν}.

\textbf{Theorem} (\texttt{infra\_78\_same\_level\_realization}). A bounded tuple over \texttt{A} (level \texttt{ν}) realized in a host at any level has the same Galois type as a tuple realized at level \texttt{ν}: a strong hull of \texttt{A} and the tuple of size exactly \texttt{ν} inside the host (downward Löwenheim-Skolem, \texttt{exists\_strong\_hull\_exact\_card}), coded as an object at \texttt{ν}.

\textbf{Theorem} (\texttt{infra\_78\_same\_level\_type\_amalgam}). Two tuples over \texttt{A} (level \texttt{κ}) realized in hosts at level \texttt{κ} with the same Galois type have a level-\texttt{κ} amalgam identifying them: the \texttt{SameGaloisType} witness \texttt{top} may sit at any level \texttt{ρ}, so take a strong hull of size exactly \texttt{κ} of both host images inside \texttt{top} (\texttt{exists\_strong\_hull\_exact\_card}) and factor both arrows through it. In Prop 7.8 this builds \texttt{Y\_\{i+1\}} at level \texttt{κ} from \texttt{Y\_i} and the nonfree extension \texttt{X'} over \texttt{X\_i}.

\textbf{Theorem} (\texttt{infra\_78\_mixed\_ls\_pair}). Given a pair \texttt{f : X → Y} at level \texttt{κ} and parameter sets \texttt{S ⊆ X}, \texttt{T ⊆ Y} of size at most \texttt{ℓ}, with \texttt{ℓ ≤ κ} an eligible level, there is a pair \texttt{g : A → V} of level-\texttt{ℓ} objects with permitted arrows \texttt{A → X}, \texttt{V → Y} making the square commute (\texttt{iV ∘ g = f ∘ iA}), \texttt{S} inside the image of \texttt{A} and \texttt{T} inside the image of \texttt{V}. Proof: a size-\texttt{ℓ} strong hull of \texttt{S} in \texttt{X}, then a size-\texttt{ℓ} strong hull in \texttt{Y} of \texttt{T} and the image of the first hull.

\textbf{Theorem} (\texttt{infra\_78\_diagramEq\_of\_sameGalois}). \texttt{SameGaloisType} gives equality of the aligned type-joints over any bounded parameter list, with no level restriction on the two hosts (only boundedness at both host levels).

\textbf{Theorem} (\texttt{infra\_78\_sequence\_mixed}). \textbf{Approximation sequences for a type over a smaller object (proved).} A bounded type over \texttt{A} (level \texttt{ν} in the \texttt{σ}-tail) realized in a host at any level has an approximation sequence with the uniform bounds of \texttt{infra\_73\_sequence}: realize it at level \texttt{ν} (\texttt{infra\_78\_same\_level\_realization}) and transport the same-level sequence along the Galois-type equality.

\textbf{Theorem} (\texttt{infra\_78\_moves\_agree\_mixed}). Mixed-level moves of one query are answered alike by \texttt{q} (port of \texttt{infra\_73\_moves\_agree}).

\textbf{Definition} (\texttt{infra\_78\_listTupleMixed}). The list \texttt{Y} from \texttt{B} (level \texttt{μ}) as a tuple over \texttt{A} (level \texttt{ν}).

\textbf{Theorem} (\texttt{infra\_78\_tied\_majority\_mixed}). \textbf{Mixed-level symmetry of the tied answer (proved; port of \texttt{infra\_76\_tied\_majority}).} If \texttt{q\_B} (level \texttt{μ}) is a mixed tied-free lift of \texttt{q\_A} (level \texttt{ν ≤ μ}) and \texttt{S} is an approximation list of \texttt{tp(Y/A)}, then off at most \texttt{h(σ)} indices \texttt{k}, \texttt{q\_B} answers \texttt{Y} as \texttt{q\_A} answers \texttt{S\_k}. The structural isomorphism \texttt{A ≅ B} of the same-level proof is replaced by \texttt{infra\_78\_move\_mixed}.

\textbf{Theorem} (\texttt{infra\_78\_sameGalois\_of\_diagramEq}). \textbf{Galois types from diagrams (proved).} At a closed level, two bounded tuples over \texttt{A} realized at that level have the same Galois type when their aligned joints with every Galois-test-sized parameter list have equal diagrams.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/MixedLevel.lean}{AEC/Section7/MixedLevel.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Prop 7.8: renaming along a structural isomorphism \texttt{X ≃ A} (\texttt{infra\_78\_iso\_rename})}{Prop 7.8: renaming along a structural isomorphism X A (infra\_78\_iso\_rename)}}\label{lean:AEC.Section7.IsoRename}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 499--503 --- proof of Proposition 7.8}
Bounded diagram homogeneity gives an
isomorphism $A\simeq X$ carrying these anchors to themselves.
Transport of approximation evaluations carries $\tp(b/A)$ to $p$.
Renaming $U$ along this isomorphism gives the asserted extension of
the original $X$.
\end{sourcequote}

Paper (Prop 7.8 proof, last sentence): "Renaming \texttt{U} along this isomorphism gives the asserted extension of the original \texttt{X}." For a structural (bijective) isomorphism \texttt{φ : X → A} at one level and a tuple \texttt{t} over \texttt{A}, the tuple \texttt{t ∘ φ} over \texttt{X} (same host and values, inclusion \texttt{φ ≫ incl t}) has the same Galois-type relations and is relatively isolated whenever \texttt{t} is. Parameters are moved with the inverse arrow \texttt{ψ : A → X} (\texttt{infra\_78\_struct\_inverse}); only pointwise identities of arrows are used.

\textbf{Definition} (\texttt{infra\_78\_withIncl}). A tuple over \texttt{A} re-based over \texttt{X} along an arrow into its host (same host and values).

\textbf{Theorem} (\texttt{infra\_78\_sgt\_base\_change}). \textbf{Galois types under base change (proved).} If \texttt{g\_k = φ ≫ incl t\_k} pointwise, a Galois type identity over \texttt{A} gives the same identity over \texttt{X}.

\textbf{Theorem} (\texttt{infra\_78\_struct\_inverse}). \textbf{Inverse of a structural isomorphism (proved).}

\textbf{Theorem} (\texttt{infra\_78\_iso\_rename\_gen}). Relative isolation under base change along a structural isomorphism, for any re-based inclusion \texttt{g} agreeing pointwise with \texttt{φ ≫ incl t}.

\textbf{Theorem} (\texttt{infra\_78\_iso\_rename}). \textbf{\texttt{infra\_78\_iso\_rename} (relative isolation under base change; proved, both directions).} For a structural isomorphism \texttt{φ : X → A} and a tuple \texttt{t} over \texttt{A}, the re-based tuple over \texttt{X} with inclusion \texttt{φ ≫ incl t} is relatively isolated iff \texttt{t} is.

\textbf{Theorem} (\texttt{infra\_78\_iso\_rename\_asTuple}). \textbf{Renamed extension in the \texttt{proposition\_7\_8} shape (proved).} With \texttt{f := φ ≫ gu : X → U}, the tuples \texttt{(bU, c)} from \texttt{U} over \texttt{X} (as \texttt{asTuple f}, joint list \texttt{seqJoint bU c}) are relatively isolated over \texttt{bU} whenever they are over \texttt{A} (\texttt{infra\_78\_isolation\_over\_A}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/IsoRename.lean}{AEC/Section7/IsoRename.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Renaming U along the isomorphism X ≃ A keeps relative isolation}{Renaming U along the isomorphism X A keeps relative isolation}}\label{lean:AEC.Section7.infra_78s_rename_iso}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.IsoRename} (sections/07-isolation.tex, lines 499--503).}\par\smallskip

- note: piece of \texttt{general\_proposition\_7\_8\_scheme}.

\textbf{Theorem} (\texttt{infra\_78s\_rename\_iso}). Relative isolation over \texttt{A} passes to \texttt{X} along a structural isomorphism \texttt{X ≃ A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_rename_iso.lean}{AEC/Section7/infra\_78s\_rename\_iso.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Homogeneity return — A ≃ X carrying tp(b/A) to p}{Homogeneity return A X carrying tp(b/A) to p}}\label{lean:AEC.Section7.infra_78s_return}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.IsoRename} (sections/07-isolation.tex, lines 499--503).}\par\smallskip

- note: piece of \texttt{infra\_78s\_pair}; general-scheme counterpart of \texttt{infra\_78\_marginal\_identify\_level} (MarginalAnchor.lean). Proof: the anchors and their copies in A have one diagram (arrows preserve bounded diagrams), so \texttt{diagram\_iso} gives φ : X ≅ A matching them; then the mark answers every query Z of size ≤ the anchors' test size as p (invariant (5) on the move of I\_p along X → A → X\_i, which agrees with X → X\_i on I\_p), and I\_p determines p.

\textbf{Theorem} (\texttt{infra\_78s\_return}). \textbf{Homogeneity return.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_78s_return.lean}{AEC/Section7/infra\_78s\_return.lean}}\par\smallskip

\subsection{\texorpdfstring{All bounded lengths at one level}{All bounded lengths at one level}}\label{sub:7.4}

\subsubsection{\texorpdfstring{Relative isolation at an amalgamation level of a working scheme}{Relative isolation at an amalgamation level of a working scheme}}\label{lean:AEC.Section7.GeneralIsolation}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 508--512}
The preceding construction isolates tuples through one prescribed length.
All-domination requires this for every bounded tuple in a single object.
We obtain it by descending from a larger level with one common family of
approximate retractions; the argument therefore also covers tuples that
span the countable descent construction.
\end{sourcequote}

\textbf{Definition} (\texttt{ObjectArrow}). An auxiliary construction, as displayed in the listing.

\textbf{Definition} (\texttt{AmalgamationAt}). Same-level amalgamation, with no restriction on the chosen common base.

\textbf{Theorem} (\texttt{isoBetween}). Under the hypotheses displayed in its signature, \texttt{∃ f : Arr A B, W.IsStructIso A B f}.

\textbf{Theorem} (\texttt{factorImage}). A factor through an arrow image is a scheme arrow, by coherence at the vertices and then coherence of the scheme.

\textbf{Theorem} (\texttt{cardOcc}). The total occurrence set of an object is no larger than its level (the shape is finite).

\textbf{Theorem} (\texttt{compress}). Compress both legs of a possibly larger Galois witness together, retaining all equalities by injectivity of the inclusion.

\textbf{Theorem} (\texttt{levelWitness}). Under the hypotheses displayed in its signature, \texttt{∃ (D : W.Object μ hμ) (f : Arr p.host D) (g : Arr q.host D), W.permitted p.host D f ∧ W.permitted q.host D g ∧ p.incl.comp f = q.incl.comp g ∧ ∀ a, f.mapOcc (p.val …}.

\textbf{Theorem} (\texttt{isolation\_trans}). Galois witnesses compose at an amalgamation level even if their original tops are at different levels.

\textbf{Theorem} (\texttt{isolation\_diagram}). Bounded joint queries of Galois-equal tuples have equal diagrams.

\textbf{Theorem} (\texttt{isolation\_project}). The isomorphism matching the projected fragment transports the omitted coordinates to the competitor's host. Isolation of the full tuple then identifies its projection.

\textbf{Theorem} (\texttt{retractionSequence}). The images under a bounded subsequence of approximate retractions give genuine approximations: a row is good whenever the retraction fixes all the query parameters.

\textbf{Theorem} (\texttt{alignExtension}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType p q a (e.symm.trans a)}.

\textbf{Theorem} (\texttt{isolation\_free}). Free lift for the untied formulation. Move the query to the base by an isomorphism agreeing with \texttt{f} on the entire sequence, then evaluate the extension on the pushed query.

\textbf{Theorem} (\texttt{isolation\_restrict}). Restriction turns the competitor's match on the pushed fragment into a match on the original fragment. Both restrictions are then identified with \texttt{p} over \texttt{A}.

\textbf{Theorem} (\texttt{isolation\_descend}). Descent for a pushed fragment: the very same parameter list isolates downstairs. Amalgamate a competitor with the given lift along the shared marginal, so its image is a competitor over \texttt{B} with the correct marginal and the correct pushed diagram.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/GeneralIsolation.lean}{AEC/Section7/GeneralIsolation.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Theorem 7.9 for an arbitrary working scheme}{Theorem 7.9 for an arbitrary working scheme}}\label{lean:AEC.Section7.GeneralTheorem79Scheme}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 515--521 --- Theorem 7.9}
\textbf{Theorem 7.9}.\enspace At sufficiently closed eligible levels, every finite-tuple type
$p=\tp(b/X)$ has an all-dominated realization: there is $Y\geq X$
all-dominated over $X+b$ realizing $p$. More generally this holds for
a bounded marginal satisfying Definition~7.7.
An all-dominated realization embeds over $X,b$ into any actual ambient
containing a realization of that type, with the mixed-level conventions
of Proposition~7.5.
\end{sourcequote}

Paper : "Theorem 7.9. At sufficiently closed eligible levels, every finite-tuple type p = tp(b/X) has an all-dominated realization: there is Y ≥ X all-dominated over X + b realizing p. More generally this holds for a bounded marginal satisfying Definition 7.7. An all-dominated realization embeds over X, b into any actual ambient containing a realization of that type, with the mixed-level conventions of Proposition 7.5."

Section 7 is stated for an arbitrary working scheme . \texttt{general\_theorem\_7\_9} is the Path-A packaging (\texttt{oneVertexShape}, \texttt{W = Cl.P.scheme}). This file states the theorem for every shape and working scheme, with "sufficiently closed" read as an eligible subclass of the Convention 5.3 class \texttt{T5 the source p} is hosted at the level \texttt{μ} of \texttt{X} (\texttt{p.ν = μ the source infra\_79s\_lift\_isolate}: lift to a much larger \texttt{λ} and apply Proposition 7.8 with \texttt{θ = ν}; \textasteriskcentered{} \texttt{infra\_79s\_retraction\_pair}: Corollary 6.16 retractions and the closure construction (6); \textasteriskcentered{} \texttt{infra\_79s\_descent}: Lemma 6.17 and downward transfer of isolation (Lemma 7.6); \textasteriskcentered{} \texttt{infra\_79s\_identify}: retained anchors and bounded diagram homogeneity, \texttt{A' ≃ X}; \textasteriskcentered{} \texttt{infra\_79s\_rename}: transport of all-domination along \texttt{A' ≃ X}; \textasteriskcentered{} \texttt{general\_proposition\_7\_5\_scheme\_embed}: the embedding clause (Proposition 7.5 (1)).

\textbf{Theorem} (\texttt{general\_theorem\_7\_9\_scheme\_exists}). The existence clauses of Theorem 7.9 on an arbitrary working scheme, assembled from the lift-and-isolate, retraction-pair, descent, identification and transport steps.

\textbf{Theorem} (\texttt{general\_theorem\_7\_9\_scheme}). At the levels of an eligible subclass \texttt{T} of the Convention 5.3 class \texttt{T5}: every finite-tuple type, and every bounded marginal satisfying Definition 7.7, has a same-level all-dominated realization; and every bounded all-dominated realization embeds over \texttt{X, b} into any extension of \texttt{X} at an eligible \texttt{ν ≥ μ} containing a realization of that type (Proposition 7.5 (1)).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/GeneralTheorem79Scheme.lean}{AEC/Section7/GeneralTheorem79Scheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Theorem 7.9 (all-dominated realizations): split (cycle 68)}{Theorem 7.9 (all-dominated realizations): split (cycle 68)}}\label{lean:AEC.Section7.Theorem79}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.GeneralTheorem79Scheme} (sections/07-isolation.tex, lines 515--521).}\par\smallskip

Paper: "Theorem 7.9. At sufficiently closed eligible levels, every finite-tuple type \texttt{p = tp(b/X)} has an all-dominated realization: there is \texttt{Y ≥ X} all-dominated over \texttt{X + b} realizing \texttt{p}. More generally this holds for a bounded marginal satisfying Definition 7.7. An all-dominated realization embeds over \texttt{X, b} into any actual ambient containing a realization of that type, with the mixed-level conventions of Proposition 7.5."

\texttt{theorem\_7\_9} (Results.lean) states the existence clause and the embedding clause, with the ambient at any eligible level \texttt{≥} the level of \texttt{X} (Prop 7.5: "The target may be at a larger eligible level"). Split:

\textasteriskcentered{} \texttt{infra\_79\_primeness\_same\_level} (proved): the embedding clause into an ambient at the level of \texttt{X} (Prop 7.5 (1) after cross-level Galois transitivity through \texttt{p}).

\textbf{Theorem} (\texttt{infra\_612\_galois\_trans\_mid\_any}). \textbf{Galois transitivity through a middle tuple hosted at any level (proved).} Ends at the base level \texttt{μ}; the middle host may be at any eligible level. Tests pass through the middle host by \texttt{to\_sameD} and \texttt{D.trans}; Theorem 6.6 (\texttt{infra\_612\_same\_galois}) at \texttt{μ} concludes.

\textbf{Theorem} (\texttt{infra\_79\_primeness\_same\_level}). An all-dominated realization \texttt{(Y, b)} of a finite-tuple type \texttt{p} (hosted at any level) embeds over \texttt{X}, sending \texttt{b} to \texttt{b'}, into any same-level extension \texttt{N} of \texttt{X} containing a realization \texttt{b'} of \texttt{p}.

\textbf{Definition} (\texttt{infra\_79\_primeness\_mixed\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_612\_exists\_level\_copy\_arrow}). \textbf{Level-\texttt{μ} copy with its arrow (proved).} As \texttt{infra\_612\_exists\_level\_copy}, exposing the arrow \texttt{r : copy host → t.host} over the base that carries the copied tuple onto \texttt{t}'s tuple.

\textbf{Theorem} (\texttt{infra\_612\_galois\_trans\_last\_base}). \textbf{Galois transitivity with the last host at the base level (proved).} First and middle hosts at any eligible levels; tests pass through the middle host (\texttt{to\_sameD}, \texttt{D.trans}) and \texttt{infra\_612\_same\_galois\_left\_large} concludes.

\textbf{Theorem} (\texttt{infra\_79\_primeness\_mixed}). Take a level-\texttt{μ} copy \texttt{N0 → N} over \texttt{X} of the realization \texttt{b'} (\texttt{infra\_612\_exists\_level\_copy\_arrow}), identify \texttt{(Y, b)} with the copy by Galois transitivity through \texttt{p} and \texttt{N} (\texttt{infra\_612\_galois\_trans\_last\_base}, twice), embed \texttt{Y} into \texttt{N0} (Prop 7.5 (1), \texttt{infra\_75\_embed}) and compose with \texttt{N0 → N}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/Theorem79.lean}{AEC/Section7/Theorem79.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Theorem 7.9, existence clause: split (cycle 70)}{Theorem 7.9, existence clause: split (cycle 70)}}\label{lean:AEC.Section7.Theorem79Existence}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.GeneralTheorem79Scheme} (sections/07-isolation.tex, lines 515--521).}\par\smallskip

Paper proof of the existence clause: "Choose \texttt{λ > ν} sufficiently closed and lift \texttt{X} to level \texttt{λ} (\texttt{lift\_isolate}). Proposition 7.8 at \texttt{λ} with \texttt{θ = ν} gives \texttt{A ≤ U} and \texttt{b} with every \texttt{tp(b, c/A)}, \texttt{|c| ≤ ν}, isolated relative to \texttt{b}. Corollary 6.16 gives \texttt{ν} approximate retractions \texttt{r\_i : U → A}; close a level-\texttt{ν} pair \texttt{A' ≤ U'} under them, containing the image of \texttt{X} and \texttt{b} (\texttt{retraction\_pair}). For \texttt{d ⊆ U'} with \texttt{|d| < ν}, Lemma 6.17 makes \texttt{tp(d/A)} the tied free lift of \texttt{tp(d/A'; U')}, and mixed Lemma 7.6 descends isolation (\texttt{descent}). Retained anchors and bounded diagram homogeneity identify \texttt{A'} with \texttt{X} carrying the marginal of \texttt{b} to \texttt{p} (\texttt{identify})."

\texttt{infra\_79\_descent} (proved, this file): the descent step.

\textbf{Theorem} (\texttt{infra\_79\_closedTail\_sigma2}). Levels in \texttt{infra\_78\_closedTail} lie in the \texttt{σ₂(σ)}-tail for every infinite \texttt{σ} below them.

\textbf{Theorem} (\texttt{infra\_79\_descent}). Level-\texttt{λ} pair \texttt{A ≤ U}, level-\texttt{ν} pair \texttt{A' ≤ U'} (\texttt{ν ≤ λ}, both closed levels) with a commuting square and \texttt{ν} approximate retractions \texttt{r\_i : U → A} that almost fix \texttt{A} and send \texttt{U'} into \texttt{A'}. If every \texttt{tp(b, c/A)} with \texttt{|c| < ν} is isolated relative to \texttt{b} (the image of a finite \texttt{b'} in \texttt{U'}), then \texttt{U'} is all-dominated over \texttt{A' + b'}. Lemma 6.17 (tied) gives the tied free lift; mixed Lemma 7.6 (\texttt{infra\_78\_tied\_descent\_mixed}) descends isolation, with fragment parameter \texttt{|b, c| < ν}.

\textbf{Theorem} (\texttt{infra\_79\_tiedFreeMixed\_right\_congr}). \textbf{Right congruence of mixed tied freeness along a Galois type (proved).} The conclusion of \texttt{IsTiedFreeMixed} only reads bounded diagrams of the upper tuple over its base, which a \texttt{SameGaloisType} preserves (\texttt{infra\_78\_diagramEq\_of\_sameGalois}).

\textbf{Theorem} (\texttt{infra\_79\_lift\_isolate}). Paper: "lift \texttt{X} to a sufficiently closed level \texttt{λ > ν} and apply Proposition 7.8 there with \texttt{θ = ν}." For \texttt{p} over \texttt{X} at its own level \texttt{ν}: a presentation arrow \texttt{ι : X → B} to level \texttt{λ}, the mixed tied free lift of \texttt{p} (\texttt{infra\_78\_tied\_free\_lift\_mixed}), and Proposition 7.8 at \texttt{λ} (\texttt{infra\_78\_marginal\_general\_level}) with \texttt{θ = ν}. Output in the form used by \texttt{infra\_78\_marginal\_identify\_level}: the restriction of the upper mark to \texttt{X} has the bounded diagrams of \texttt{p}, the upper mark is its mixed tied free lift, and every \texttt{tp(b, c/B)} with \texttt{|c| ≤ ν} is isolated relative to \texttt{b}.

\textbf{Theorem} (\texttt{infra\_79\_identify}). Paper: "Retained anchors and bounded diagram homogeneity identify \texttt{A'} with \texttt{X} by an isomorphism carrying the marginal of \texttt{b} to \texttt{p}." Given the output of \texttt{infra\_79\_lift\_isolate} and a level-\texttt{ν} pair \texttt{A' ≤ U'} over \texttt{B ≤ U} (commuting square, \texttt{A'} containing the image of \texttt{X}, \texttt{b'} in \texttt{U'} over the upper mark), there is a structural isomorphism \texttt{φ : X ≅ A'} with \texttt{tp(b'/X; U')} (along \texttt{φ}) equal to \texttt{p}. Proof: a Lemma 6.9 approximation sequence for \texttt{p} (\texttt{infra\_78\_tied\_at\_mixed}), transferred to the restricted upper mark, and \texttt{infra\_78\_marginal\_identify\_level}.

\textbf{Definition} (\texttt{infra\_79\_retraction\_pair\_statement}). Paper: "Corollary 6.16 gives \texttt{ν} approximate retractions \texttt{r\_i : U → B} (each \texttt{a ∈ B} fixed by all but finitely many); close a level-\texttt{ν} pair \texttt{A' ≤ U'} under them, containing the image of \texttt{X} and the mark." For a level-\texttt{λ} pair \texttt{B ≤ U} (\texttt{λ} closed, \texttt{ν ≤ λ} eligible), a map \texttt{ι : X → B} from a level-\texttt{ν} object and a finite mark \texttt{bU} in \texttt{U}: a level-\texttt{ν} pair \texttt{A' ≤ U'} with a commuting square into \texttt{B ≤ U}, \texttt{A' ⊇ ι[X]}, the mark in \texttt{U'}, and \texttt{ν} arrows \texttt{U → B} almost fixing \texttt{B} and sending \texttt{U'} into \texttt{A'}. Planned proof: \texttt{corollary\_6\_16\_family} at \texttt{λ} (index of size \texttt{λ}; restrict to \texttt{ν} indices, which keeps the almost-fixing property), then an \texttt{ω}-chain of \texttt{infra\_78\_mixed\_ls\_pair} hulls closed under the \texttt{ν} retractions and its union (\texttt{infra\_78\_theta\_union}).

\textbf{Definition} (\texttt{infra\_79\_tail\_statement}). Planned proof: interleave the two \texttt{ω}-towers (\texttt{infra\_78\_closedTower}, \texttt{infra\_615\_tower}); the supremum lies in both.

\textbf{Theorem} (\texttt{infra\_79\_tail}). Under the hypotheses displayed in its signature, \texttt{infra\_79\_tail\_statement P}.

\textbf{Theorem} (\texttt{infra\_79\_existence\_at}). Under the hypotheses displayed in its signature, \texttt{∃ (Y : P.scheme.Object μ hμ.1.1) (f : SystemArrow K oneVertexShape (P.scheme.asSystem \_ X) (P.scheme.asSystem \_ Y)) (hf : P.scheme.permitted (X := X) (Y := Y) f) (b : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/Theorem79Existence.lean}{AEC/Section7/Theorem79Existence.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Transitivity of mixed tied freeness along \texttt{X → A → B} at levels \texttt{ν ≤ l ≤ μ}}{Transitivity of mixed tied freeness along X A B at levels nu l mu}}\label{lean:AEC.Section7.infra_79s_tied_trans}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.GeneralTheorem79Scheme} (sections/07-isolation.tex, lines 515--521).}\par\smallskip

- note: piece of \texttt{infra\_79s\_lift\_continuity}; scheme form of the single-model \texttt{infra\_78\_tiedFreeMixed\_trans\_gen2} (the pushed approximation sequence of \texttt{p} is one for \texttt{m}; one index outside two exception sets).

\textbf{Theorem} (\texttt{infra\_79s\_tied\_trans}). \textbf{Mixed transitivity of tied freeness (any scheme).} If \texttt{m} is the mixed tied free lift of \texttt{p} along \texttt{g} and \texttt{r} that of \texttt{m} along \texttt{f}, then \texttt{r} is the mixed tied free lift of \texttt{p} along \texttt{g ≫ f}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_tied_trans.lean}{AEC/Section7/infra\_79s\_tied\_trans.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The free lift keeps the continuity condition (Definition 7.7)}{The free lift keeps the continuity condition (Definition 7.7)}}\label{lean:AEC.Section7.infra_79s_lift_continuity}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.GeneralTheorem79Scheme} (sections/07-isolation.tex, lines 515--521).}\par\smallskip

- proof: port of the single-model \texttt{infra\_78\_def77\_transfer\_lift}: on the same tail, a chain mark whose stage-0 restriction is the tied free lift of the lifted type along \texttt{B → X₀} is the tied free lift of \texttt{p} along \texttt{X → B → X₀} (transitivity, \texttt{infra\_79s\_tied\_trans}), so Definition 7.7 for \texttt{p} applies.

\textbf{Theorem} (\texttt{infra\_79s\_lift\_continuity}). The continuity condition of Definition 7.7 passes from \texttt{p} to its tied-free lift at a larger level.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_lift_continuity.lean}{AEC/Section7/infra\_79s\_lift\_continuity.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Proposition 7.8 realizes the lifted type itself, so a realization of the same Galois type}{Proposition 7.8 realizes the lifted type itself, so a realization of the same Galois type}}\label{lean:AEC.Section7.infra_79s_transport}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.GeneralTheorem79Scheme} (sections/07-isolation.tex, lines 515--521).}\par\smallskip

This module establishes the following: Proposition 7.8 realizes the lifted type itself, so a realization of the same Galois type.

\textbf{Theorem} (\texttt{infra\_79s\_transport}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ ν l, ν ∈ T → l ∈ T → ∀ (hν : ν ∈ W.eligible) (hl : l ∈ W.eligible), ν < l → ∀ (X : W.Object ν hν) (p : TupleOver K S W hν X), \#p.idx < ν → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_transport.lean}{AEC/Section7/infra\_79s\_transport.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Equality of types over X composes through a tuple whose host is at the larger level}{Equality of types over X composes through a tuple whose host is at the larger level}}\label{lean:AEC.Section7.infra_79s_galois_trans}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 525--529 --- proof of Theorem 7.9}
\emph{Proof.}\enspace Write $\nu$ for the desired level and fix sufficient bounded anchors
$I_p\subseteq X$ for the input marginal. Choose a much larger eligible
$\lambda>\nu$ and lift the type to a level-$\lambda$ base by a
presentation arrow. Apply Proposition~7.8 at
level $\lambda$ with $\theta=\nu$.
\end{sourcequote}

This module establishes the following: equality of types over X composes through a tuple whose host is at the larger level.

\textbf{Theorem} (\texttt{infra\_79s\_amalgam\_subclass}). : the testing-closed tail of Convention 5.3 (\texttt{infra\_72\_testing\_tail}); same argument as \texttt{infra\_82\_amalgam\_eligible}.

\textbf{Theorem} (\texttt{infra\_79s\_factorImage}). A factor through an arrow image is a scheme arrow (mixed-level form of \texttt{General.factorImage}).

\textbf{Theorem} (\texttt{infra\_79s\_compress}). Compress the two legs of a Galois witness into one object at the level \texttt{μ} of the larger host (mixed-level form of the compression in \texttt{General.isolation\_trans}; Def 5.2(2), mixed downward closure).

\textbf{Theorem} (\texttt{infra\_79s\_trans\_at}). Transitivity of Galois types through a middle tuple at an amalgamation level \texttt{l} that bounds the levels of the two end hosts.

\textbf{Theorem} (\texttt{infra\_79s\_galois\_trans}). Transitivity of types over \texttt{X} through a middle tuple hosted at a larger level of the tail.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_galois_trans.lean}{AEC/Section7/infra\_79s\_galois\_trans.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A level-ν object has a permitted arrow into a level-λ object (λ > ν)}{A level-nu object has a permitted arrow into a level-lambda object (lambda > nu)}}\label{lean:AEC.Section7.infra_79s_lift_base}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_79s_galois_trans} (sections/07-isolation.tex, lines 525--529).}\par\smallskip

- note: piece of \texttt{infra\_79s\_lift}.

\textbf{Theorem} (\texttt{WorkingScheme.liftBase}). Presentation arrows take any object into a larger eligible level, without a closure hypothesis on its source.

\textbf{Theorem} (\texttt{infra\_79s\_lift\_base}). An object at level \texttt{ν} has a permitted arrow into an object at any larger level of the tail.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_lift_base.lean}{AEC/Section7/infra\_79s\_lift\_base.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A bounded type over A is realized at the larger level, tied free over A (Theorem 6.10, mixed levels)}{A bounded type over A is realized at the larger level, tied free over A (Theorem 6.10, mixed levels)}}\label{lean:AEC.Section7.infra_79s_lift_free}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_79s_galois_trans} (sections/07-isolation.tex, lines 525--529).}\par\smallskip

- note: piece of \texttt{infra\_79s\_lift} and of \texttt{infra\_79s\_m76\_free\_lift the source infra\_78\_tied\_free\_lift\_mixed}.

\textbf{Theorem} (\texttt{infra\_79s\_lift\_free}). Tied-free lifts across levels: a type over \texttt{A} with fewer than \texttt{ν} coordinates is realized over \texttt{B} (along \texttt{f : A → B}) by a tied-free lift.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_lift_free.lean}{AEC/Section7/infra\_79s\_lift\_free.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Tied freeness of a lift depends only on the type it lifts}{Tied freeness of a lift depends only on the type it lifts}}\label{lean:AEC.Section7.infra_79s_tied_congr}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_79s_galois_trans} (sections/07-isolation.tex, lines 525--529).}\par\smallskip

- note: piece of \texttt{infra\_79s\_lift}: the lift is tied free over the type \texttt{p}, read as the restriction of the realization.

\textbf{Theorem} (\texttt{infra\_79s\_lt\_of\_arrow}). A list bounded below the level of the source of an arrow is bounded below the level of its target (if the shape has a vertex, the vertex embeddings compare the levels; otherwise there are no occurrences and the list is empty).

\textbf{Theorem} (\texttt{infra\_79s\_lt\_host}). The level of a tuple's host is at least the level of its base, as seen by bounded lists.

\textbf{Theorem} (\texttt{infra\_79s\_dEq\_transport}). Reindexing a diagram equality along an equivalence (any working scheme).

\textbf{Theorem} (\texttt{infra\_79s\_diagramEq\_of\_sameGalois}). A Galois identification identifies the bounded diagrams over every parameter list (any working scheme; the single-model form is \texttt{infra\_78\_diagramEq\_of\_sameGalois}).

\textbf{Definition} (\texttt{infra\_79s\_seq\_diagram\_transfer}). Approximation sequences transfer along equal small-test diagrams (any working scheme; the single-model form is \texttt{infra\_78\_seq\_diagram\_transfer}).

\textbf{Theorem} (\texttt{infra\_79s\_tiedFreeMixed\_left\_congr}). Mixed tied freeness depends only on the small-test diagrams of the lower type (any working scheme; the single-model form is \texttt{infra\_78\_tiedFreeMixed\_left\_congr}).

\textbf{Theorem} (\texttt{infra\_79s\_tied\_congr}). Tied freeness over \texttt{A} is a property of the type over \texttt{A}: a lift tied free over \texttt{q} is tied free over its own restriction to \texttt{A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_tied_congr.lean}{AEC/Section7/infra\_79s\_tied\_congr.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The lift of the marginal to a level-λ base, realized at level λ and tied-free over the}{The lift of the marginal to a level-lambda base, realized at level lambda and tied-free over the}}\label{lean:AEC.Section7.infra_79s_lift}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_79s_galois_trans} (sections/07-isolation.tex, lines 525--529).}\par\smallskip

This module establishes the following: the lift of the marginal to a level-λ base, realized at level λ and tied-free over the.

\textbf{Theorem} (\texttt{infra\_79s\_lift}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ ν l, ν ∈ T → l ∈ T → ∀ (hν : ν ∈ W.eligible) (hl : l ∈ W.eligible), ν < l → ∀ (X : W.Object ν hν) (p : TupleOver K S W hν X), (Finite …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_lift.lean}{AEC/Section7/infra\_79s\_lift.lean}}\par\smallskip

\subsubsection{\texorpdfstring{We obtain a pair A ≤ U of level λ such that every tuple of length at most ν in U, jointly with b, has …}{We obtain a pair A U of level lambda such that every tuple of length at most nu in U, jointly with b, has ...}}\label{lean:AEC.Section7.infra_79s_lift_isolate}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 529--532 --- proof of Theorem 7.9}
We obtain a pair $A\leq U$ of
level $\lambda$ such that every tuple of length at most $\nu$ in $U$,
jointly with $b$, has isolation relative to $b$ over $A$. The original
anchors may be retained in $A$ throughout that construction.
\end{sourcequote}

- note: general-scheme version of \texttt{infra\_79\_lift\_isolate} / \texttt{infra\_79\_lift\_isolate\_bounded} (single-model). Section 7 preamble : "Throughout this section, C is a working scheme in the sense of Definition 5.2." The bounded case is "More generally this holds for a bounded marginal satisfying Definition 7.7."

\textbf{Theorem} (\texttt{infra\_79s\_lift\_isolate}). For \texttt{ν < λ} sufficiently closed and a finite (or bounded, Definition 7.7) marginal \texttt{p} over \texttt{X} at \texttt{ν}: a presentation arrow \texttt{ι : X → B} to level \texttt{λ}, a same-level extension \texttt{B ≤ U} and a realization \texttt{bU} of the lift of \texttt{p}, tied-free over \texttt{ι[X]}, such that every \texttt{tp(bU, c/B)} with \texttt{|c| ≤ ν} is isolated relative to \texttt{bU} (Proposition 7.8 at \texttt{λ} with \texttt{θ = ν}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_lift_isolate.lean}{AEC/Section7/infra\_79s\_lift\_isolate.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Restricting two tuples of the same type over B along X → B gives tuples of the same type over X}{Restricting two tuples of the same type over B along X B gives tuples of the same type over X}}\label{lean:AEC.Section7.infra_79s_restrict_type}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_79s_lift_isolate} (sections/07-isolation.tex, lines 529--532).}\par\smallskip

- note: piece of \texttt{infra\_79s\_transport}.

\textbf{Theorem} (\texttt{infra\_79s\_restrict\_type}). Two tuples with the same type over \texttt{B} restrict to tuples with the same type over \texttt{X}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_restrict_type.lean}{AEC/Section7/infra\_79s\_restrict\_type.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Tied freeness over X of a realization at the larger level depends only on its type over B}{Tied freeness over X of a realization at the larger level depends only on its type over B}}\label{lean:AEC.Section7.infra_79s_tied_type}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_79s_lift_isolate} (sections/07-isolation.tex, lines 529--532).}\par\smallskip

- note: piece of \texttt{infra\_79s\_transport}.

\textbf{Theorem} (\texttt{infra\_79s\_tiedFreeMixed\_right\_congr}). Right congruence of mixed tied freeness along a Galois type (any working scheme; the single-model form is \texttt{infra\_79\_tiedFreeMixed\_right\_congr}): the conclusion only reads bounded diagrams of the upper tuple over its base.

\textbf{Theorem} (\texttt{infra\_79s\_tied\_type}). If a tuple over \texttt{B} is tied free over its restriction to \texttt{X}, so is every tuple with the same type over \texttt{B}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_tied_type.lean}{AEC/Section7/infra\_79s\_tied\_type.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Theorem 7.9: the retraction-closed level-\texttt{ν} pair (\texttt{infra\_79\_retraction\_pair}, cycle 72)}{Theorem 7.9: the retraction-closed level-nu pair (infra\_79\_retraction\_pair, cycle 72)}}\label{lean:AEC.Section7.RetractionPair}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 534--547 --- proof of Theorem 7.9}
Choose $\nu$ distinct indices from the family in
Corollary~6.16, and write the corresponding
approximate retractions as
\[
 r_j:U\longrightarrow A\qquad(j<\nu)
\]
such that each $a\in A$ is fixed by all but finitely many of them.
Use mixed L\"owenheim--Skolem to choose level-$\nu$ subobjects
$A'\leq U'$ of $A\leq U$ which contain $I_p,b$ in their indicated
places and satisfy
\begin{equation}
 r_j[U']\subseteq A'\qquad(j<\nu).
\end{equation}
Here is the closure construction.
\end{sourcequote}

Paper (proof of Theorem 7.9): "Corollary 6.16 gives \texttt{ν} approximate retractions \texttt{r\_i : U → A}; close a level-\texttt{ν} pair \texttt{A' ≤ U'} under them, containing the image of \texttt{X} and \texttt{b}."

Construction: \texttt{corollary\_6\_16\_family} at \texttt{λ} gives \texttt{λ} arrows almost fixing \texttt{B}; keep \texttt{ν} of them (the finite-exception property survives). An \texttt{ω}-chain of level-\texttt{ν} pairs inside \texttt{B ≤ U} (\texttt{infra\_78\_mixed\_ls\_pair}, chosen by \texttt{Classical.epsilon}): stage \texttt{n+1} covers stage \texttt{n} and the images of its upper object under the \texttt{ν} retractions (size \texttt{ν · ν = ν}). Chain arrows by \texttt{infra\_78\_factor\_arrow}, the union by \texttt{infra\_78\_theta\_union}.

\textbf{Structure} (\texttt{Infra79Stage}). A level-\texttt{ν} pair \texttt{A ≤ V} inside a level-\texttt{λ} pair \texttt{f : B → U}, with a commuting square.

\textbf{Theorem} (\texttt{infra\_79\_stage\_exists}). Under the hypotheses displayed in its signature, \texttt{∃ st : Infra79Stage P hν hl B U f, S ⊆ Set.range (st.iA.onVertex PUnit.unit) ∧ T ⊆ Set.range (st.iV.onVertex PUnit.unit)}.

\textbf{Definition} (\texttt{infra\_79\_pick}). A stage covering \texttt{S} and \texttt{T} (when one exists).

\textbf{Theorem} (\texttt{infra\_79\_pick\_spec}). Under the hypotheses displayed in its signature, \texttt{S ⊆ Set.range ((infra\_79\_pick hν (f := f) hνl S T).iA.onVertex PUnit.unit) ∧ T ⊆ Set.range ((infra\_79\_pick hν (f := f) hνl S T).iV.onVertex PUnit.unit)}.

\textbf{Definition} (\texttt{infra\_79\_stageSeq}). The \texttt{ω}-chain of stages closed under the arrows \texttt{r}.

\textbf{Theorem} (\texttt{infra\_79\_range\_card}). Under the hypotheses displayed in its signature, \texttt{\#(Set.range (h.onVertex PUnit.unit)) ≤ ν}.

\textbf{Theorem} (\texttt{infra\_79\_stageSeq\_spec}). Under the hypotheses displayed in its signature, \texttt{(S0 ⊆ Set.range ((infra\_79\_stageSeq hν (f := f) hνl r S0 T0 0).iA.onVertex PUnit.unit) ∧ T0 ⊆ Set.range ((infra\_79\_stageSeq hν (f := f) hνl r S0 T0 0).iV.onVertex …}.

\textbf{Theorem} (\texttt{infra\_79\_retraction\_pair}). \textbf{\texttt{infra\_79\_retraction\_pair} (proved).} The retraction-closed level-\texttt{ν} pair of the proof of Theorem 7.9.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/RetractionPair.lean}{AEC/Section7/RetractionPair.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Ν approximate retractions U → B from Corollary 6.16}{approximate retractions U B from Corollary 6.16}}\label{lean:AEC.Section7.infra_79s_rp_family}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.RetractionPair} (sections/07-isolation.tex, lines 534--547).}\par\smallskip

- note: piece of \texttt{infra\_79s\_retraction\_pair}.

\textbf{Theorem} (\texttt{infra\_79s\_rp\_family}). Corollary 6.16 at the larger level, restricted to \texttt{ν} indices.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_rp_family.lean}{AEC/Section7/infra\_79s\_rp\_family.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The countable closure construction giving level-ν A' ≤ U' with r\_j[U'] ⊆ A'}{The countable closure construction giving level-nu A' U' with r\_j[U'] A'}}\label{lean:AEC.Section7.infra_79s_rp_closure}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 547--551 --- proof of Theorem 7.9}
Start with level-$\nu$ sections
containing the desired entries. From the current top of size $\nu$,
adjoin to the next base all its images under the $\nu$ selected maps;
there are at most $\nu\cdot\nu=\nu$ coordinates. Enlarge the next
top to contain that base and the old top.
\end{sourcequote}

- note: piece of \texttt{infra\_79s\_retraction\_pair}.

\textbf{Theorem} (\texttt{infra\_79s\_rp\_closure}). The closure construction of (6) for a given family of \texttt{ν} maps \texttt{U → B}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_rp_closure.lean}{AEC/Section7/infra\_79s\_rp\_closure.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Here is the closure construction. Start with level-ν sections containing the desired entries. From the …}{Here is the closure construction. Start with level-nu sections containing the desired entries. From the ...}}\label{lean:AEC.Section7.infra_79s_retraction_pair}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_79s_rp_closure} (sections/07-isolation.tex, lines 547--551).}\par\smallskip

- note: general-scheme version of \texttt{infra\_79\_retraction\_pair\_statement} (single-model).

\textbf{Theorem} (\texttt{infra\_79s\_retraction\_pair}). For \texttt{ν ≤ λ} sufficiently closed, a level-\texttt{λ} pair \texttt{B ≤ U}, a map \texttt{ι : X → B} from a level-\texttt{ν} object and a bounded mark \texttt{bU} in \texttt{U}: a level-\texttt{ν} pair \texttt{A' ≤ U'} with a commuting square into \texttt{B ≤ U}, \texttt{A' ⊇ ι[X]}, the mark in \texttt{U'}, and \texttt{ν} permitted arrows \texttt{r\_j : U → B} (Corollary 6.16), each fixing all but finitely many indices on every \texttt{a ∈ B}, with \texttt{r\_j[U'] ⊆ A'} (display (6)).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_retraction_pair.lean}{AEC/Section7/infra\_79s\_retraction\_pair.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The retraction-closed pair in Theorem 7.9}{The retraction-closed pair in Theorem 7.9}}\label{lean:AEC.Section7.GeneralRetractionPair}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 551--554 --- proof of Theorem 7.9}
Iterate countably many
times and take unions. Same-level chain closure and the common upper
bound clause into $A,U$ give the pair and
(6).
\end{sourcequote}

The mixed downward and chain union clauses suffice for this step for any finite system shape. The input is an upper pair and its family of approximate retractions; no isolation or freeness hypothesis is used in constructing the lower pair.

\textbf{Structure} (\texttt{LevelSubobject}). A level-\texttt{ν} object embedded in a fixed level-\texttt{lam} object.

\textbf{Definition} (\texttt{LevelSubobject.image}). A construction producing a term of \texttt{Set (Occurrence K S (W.asSystem hlam X))}.

\textbf{Theorem} (\texttt{LevelSubobject.card\_image\_le}). Under the hypotheses displayed in its signature, \texttt{\#A.image ≤ ν}.

\textbf{Theorem} (\texttt{exists\_cover}). Under the hypotheses displayed in its signature, \texttt{∃ A : LevelSubobject hν X, s ⊆ A.image}.

\textbf{Theorem} (\texttt{cancel\_comp}). Under the hypotheses displayed in its signature, \texttt{f = g}.

\textbf{Theorem} (\texttt{exists\_image\_union}). The chain union has exactly the union of the stage images in the common ambient.

\textbf{Theorem} (\texttt{exists\_retraction\_closed\_pair}). The mixed-level square in Theorem 7.9, with anchors in the base and the mark in the top. Each selected retraction sends the whole lower top into the lower base, not just each bounded tuple contained in a single stage of the construction.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/GeneralRetractionPair.lean}{AEC/Section7/GeneralRetractionPair.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 556--565 --- proof of Theorem 7.9}
Fix any bounded tuple $d$ in $U'$. The tuple $(b,d)$ is still bounded
at $\nu$. The maps in~(6) place all its
images in $A'$. For a test $Z\subseteq A$, all but at most
$|Z|+\aleph_0$ of the maps fix $Z$ pointwise, and hence for all those
indices
\[
 D(r_j(b,d),Z)=D(b,d,Z).
\]
At a fixed testing arity below $\nu$, choose a bounded subsequence of
indices longer than the exception bound.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 565--573 --- proof of Theorem 7.9}
Lemma~6.17
gives
\[
 \tp(b,d/A)=\tp(b,d/A')^{\mathrm{fr}}_A.
\]
The type on the left is isolated, by the length-$\nu$ assertion at
level $\lambda$. Its uniform fragment bound for the actual arity
$|b,d|<\nu$ is below $\nu$. Downward transfer gives isolation of
$\tp(b,d/A')$ relative to $b$.
\end{sourcequote}

\subsubsection{\texorpdfstring{The same approximation answers hold for a second arrow agreeing on the anchors}{The same approximation answers hold for a second arrow agreeing on the anchors}}\label{lean:AEC.Section7.infra_79s_anchor_answers}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 575--581 --- proof of Theorem 7.9}
This argument applies separately to every bounded $d\subseteq U'$;
it makes no assumption that $d$ lies in one stage of the countable
construction. Thus $U'$ is all-dominated over $A'+b$. The retained
anchors and bounded diagram homogeneity identify its marginal with
the original $p$ by an isomorphism $A'\simeq X$. Transport gives the
required object over $X$. Its embedding into an actual ambient is
Proposition~7.5.
\end{sourcequote}

- note: piece of \texttt{infra\_79s\_identify}; general form of infra\_78\_anchor\_answers.

\textbf{Theorem} (\texttt{infra\_79s\_anchor\_answers}). Same approximation answers: a second arrow \texttt{j : X → B} agreeing with \texttt{ι} on the anchors of an approximation sequence of \texttt{q ↾ ι} gives \texttt{q ↾ j} the small-test diagrams of \texttt{q ↾ ι}, when \texttt{q} is tied free over \texttt{X} along \texttt{ι}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_anchor_answers.lean}{AEC/Section7/infra\_79s\_anchor\_answers.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Bounded diagram homogeneity gives an isomorphism carrying anchors}{Bounded diagram homogeneity gives an isomorphism carrying anchors}}\label{lean:AEC.Section7.infra_79s_anchor_iso}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_79s_anchor_answers} (sections/07-isolation.tex, lines 575--581).}\par\smallskip

- note: piece of \texttt{infra\_79s\_identify}; general form of infra\_78\_anchor\_iso (W.diagram\_preserved, W.diagram\_iso).

\textbf{Theorem} (\texttt{infra\_79s\_anchor\_iso}). Bounded diagram homogeneity: two bounded lists of level-\texttt{ℓ} objects with the same images in a common object are matched by a structural isomorphism.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_anchor_iso.lean}{AEC/Section7/infra\_79s\_anchor\_iso.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The isomorphism A' ≃ X carries the anchors, and the large mark keeps its small-test answers}{The isomorphism A' X carries the anchors, and the large mark keeps its small-test answers}}\label{lean:AEC.Section7.infra_79s_anchor_transport}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_79s_anchor_answers} (sections/07-isolation.tex, lines 575--581).}\par\smallskip

- note: piece of \texttt{infra\_79s\_identify}; general form of infra\_78\_anchor\_transport.

\textbf{Theorem} (\texttt{infra\_79s\_anchor\_transport}). Anchor transport: with every point of \texttt{X} hit by \texttt{toA : A' → B} over \texttt{ι}, bounded diagram homogeneity gives \texttt{φ : X ≃ A'} carrying the anchors of an approximation sequence of \texttt{q ↾ ι}, and \texttt{q ↾ (φ ≫ toA)} answers every small test as \texttt{q ↾ ι}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_anchor_transport.lean}{AEC/Section7/infra\_79s\_anchor\_transport.lean}}\par\smallskip

\subsubsection{\texorpdfstring{This argument applies separately to every bounded d ⊆ U'; it makes no assumption that d lies in one stage of …}{This argument applies separately to every bounded d U'; it makes no assumption that d lies in one stage of ...}}\label{lean:AEC.Section7.infra_79s_descent}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_79s_anchor_answers} (sections/07-isolation.tex, lines 575--581).}\par\smallskip

- note: general-scheme version of \texttt{infra\_79\_descent} (single-model). Ingredients: Lemma 6.17 (\texttt{general\_lemma\_6\_17}, proved for arbitrary schemes) and the mixed-level Lemma 7.6 .

\textbf{Theorem} (\texttt{infra\_79s\_descent}). Level-\texttt{λ} pair \texttt{A ≤ U}, level-\texttt{ν} pair \texttt{A' ≤ U'} (\texttt{ν ≤ λ} sufficiently closed) with a commuting square and \texttt{ν} approximate retractions \texttt{r\_j : U → A} that almost fix \texttt{A} and send \texttt{U'} into \texttt{A'}. If every \texttt{tp(bU, c/A)} with \texttt{|c| < ν} is isolated relative to \texttt{bU} (the image of a bounded \texttt{b'} in \texttt{U'}), then \texttt{U'} is all-dominated over \texttt{A' + b'}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_descent.lean}{AEC/Section7/infra\_79s\_descent.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The mark computed in the level-ν section, renamed along the isomorphism}{The mark computed in the level-nu section, renamed along the isomorphism}}\label{lean:AEC.Section7.infra_79s_id_section}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_79s_anchor_answers} (sections/07-isolation.tex, lines 575--581).}\par\smallskip

- note: piece of \texttt{infra\_79s\_identify}; general form of infra\_78\_marginal\_section.

\textbf{Theorem} (\texttt{infra\_79s\_id\_section}). The mark computed in the level-\texttt{ν} section \texttt{U'} and renamed along \texttt{φ} has the type of the large mark restricted along \texttt{φ ≫ toA}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_id_section.lean}{AEC/Section7/infra\_79s\_id\_section.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A long bounded approximation sequence for the restricted large mark inside X}{A long bounded approximation sequence for the restricted large mark inside X}}\label{lean:AEC.Section7.infra_79s_id_seq}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_79s_anchor_answers} (sections/07-isolation.tex, lines 575--581).}\par\smallskip

- note: piece of \texttt{infra\_79s\_identify};

\textbf{Theorem} (\texttt{infra\_79s\_seq\_section}). Under the hypotheses displayed in its signature, \texttt{∃ (C : W.Object ν hν) (j : SystemArrow K S (W.asSystem hν C) (W.asSystem hlv H)) (inc' : SystemArrow K S (W.asSystem hν X) (W.asSystem hν C)) (val' : idx → Occurrence K …}.

\textbf{Theorem} (\texttt{infra\_79s\_id\_seq}). At closed levels \texttt{ν ≤ l} of the tail, a bounded tuple over a level-\texttt{ν} object \texttt{X}, hosted at level \texttt{l} and restricted along a permitted \texttt{ι : X → B}, has approximation sequences inside \texttt{X} of every bounded size \texttt{τ ≥ τ0} with length above \texttt{τ + ℵ₀}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_id_seq.lean}{AEC/Section7/infra\_79s\_id\_seq.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Bounded diagram homogeneity: small tests decide the type over X}{Bounded diagram homogeneity: small tests decide the type over X}}\label{lean:AEC.Section7.infra_79s_id_testing}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_79s_anchor_answers} (sections/07-isolation.tex, lines 575--581).}\par\smallskip

- note: piece of \texttt{infra\_79s\_identify};

\textbf{Theorem} (\texttt{infra\_79s\_testing\_level}). Same-level bounded testing (Theorem 6.6, sufficiency, ), with the amalgam at the level of the base.

\textbf{Theorem} (\texttt{infra\_79s\_tuple\_section}). A level-\texttt{ν} section of a host containing the base image and a tuple of size \texttt{≤ ν}.

\textbf{Theorem} (\texttt{infra\_79s\_id\_testing}). At closed levels \texttt{ν ≤ l} of the tail and for each bounded size \texttt{σ < ν} there is a bounded testing size \texttt{τ0 < ν}: a tuple \texttt{r1} over a level-\texttt{ν} object hosted at level \texttt{l} and a tuple \texttt{r2} hosted at the base level \texttt{ν} whose diagrams agree on every parameter query of size at most \texttt{τ0 the source ν} section of the host of \texttt{r1 the source r2} (\texttt{infra\_79s\_testing\_level the source infra\_67s\_realize\_larger the source ν} amalgam into the host of \texttt{r1} over the section.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_id_testing.lean}{AEC/Section7/infra\_79s\_id\_testing.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The retained anchors and bounded diagram homogeneity identify its marginal with the original p by an …}{The retained anchors and bounded diagram homogeneity identify its marginal with the original p by an ...}}\label{lean:AEC.Section7.infra_79s_identify}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_79s_anchor_answers} (sections/07-isolation.tex, lines 575--581).}\par\smallskip

- note: general-scheme version of \texttt{infra\_79\_identify} / \texttt{infra\_79\_identify\_bounded} (single-model). The anchors are retained because \texttt{A'} contains the image of \texttt{X} .

\textbf{Theorem} (\texttt{infra\_79s\_alignJoint\_refl}). Aligning along the identity does nothing.

\textbf{Theorem} (\texttt{infra\_79s\_identify}). Let \texttt{bU} over \texttt{B} (level \texttt{λ}) realize the tied-free lift along \texttt{ι : X → B} of a bounded \texttt{p} over \texttt{X} (level \texttt{ν ≤ λ}, sufficiently closed), and let \texttt{A' ≤ U'} at level \texttt{ν} sit in \texttt{B ≤ U} with \texttt{A' ⊇ ι[X]} and the mark \texttt{b'} in \texttt{U'}. Then a structural isomorphism \texttt{φ : X ≅ A'} carries \texttt{p} to \texttt{tp(b'/A')}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_identify.lean}{AEC/Section7/infra\_79s\_identify.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Transport gives the required object over X}{Transport gives the required object over X}}\label{lean:AEC.Section7.infra_79s_rename}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_79s_anchor_answers} (sections/07-isolation.tex, lines 575--581).}\par\smallskip

- note: general-scheme version of the renaming \texttt{infra\_78\_iso\_rename\_asTuple} (single-model): all-domination over \texttt{A' + b' the source X} along a structural isomorphism \texttt{X ≅ A'}.

\textbf{Definition} (\texttt{infra\_79s\_vertexEquiv}). The vertexwise inverse of a vertexwise bijective system arrow, as a \texttt{τ}-isomorphism at a vertex.

\textbf{Definition} (\texttt{infra\_79s\_invArrow}). The inverse system arrow of a vertexwise bijective system arrow. Strongness of the inverse is coherence (\texttt{φ ∘ φ⁻¹ = id}).

\textbf{Theorem} (\texttt{infra\_79s\_invArrow\_right}). Under the hypotheses displayed in its signature, \texttt{φ.onVertex v ((infra\_79s\_invArrow φ hb).onVertex v y) = y}.

\textbf{Theorem} (\texttt{infra\_79s\_invArrow\_left}). Under the hypotheses displayed in its signature, \texttt{(infra\_79s\_invArrow φ hb).onVertex v (φ.onVertex v x) = x}.

\textbf{Theorem} (\texttt{infra\_79s\_sameGalois\_unrestrict}). Moving the base of the first tuple: \texttt{tp(t₁ ↾ φ / X) = tp(t₂/X)} gives \texttt{tp(t₁/A) = tp(t₂ ↾ ψ / A)} when \texttt{φ ∘ ψ} is the identity of \texttt{A}.

\textbf{Theorem} (\texttt{infra\_79s\_sameGalois\_restrict\_cancel}). The converse move: \texttt{tp(t₁/A) = tp(t₂ ↾ ψ / A)} gives \texttt{tp(t₁ ↾ φ / X) = tp(t₂/X)} when \texttt{ψ ∘ φ} is the identity of \texttt{X}.

\textbf{Theorem} (\texttt{infra\_79s\_rename}). All-domination over \texttt{A' + b} is preserved when the base \texttt{A'} is renamed along a structural isomorphism \texttt{φ : X ≅ A'}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_79s_rename.lean}{AEC/Section7/infra\_79s\_rename.lean}}\par\smallskip

\subsection{\texorpdfstring{Independent lists and coherent witnesses}{Independent lists and coherent witnesses}}\label{sub:7.5}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 586--589}
Finite marks already have all-dominated extensions.  To obtain the same
conclusion for a bounded independent list of finite marks, we must first
show that its finite product data determine one whole type and that this
type persists along the actual coupled chains used above.
\end{sourcequote}

\subsubsection{\texorpdfstring{A list of tuples in one extension of \texttt{A} (finite entries: \texttt{TupleList.FiniteEach}; bounded entries, Lemma …}{A list of tuples in one extension of A (finite entries: TupleList.FiniteEach; bounded entries, Lemma ...}}\label{lean:AEC.Section7.ProductIndependent}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 592--602 --- Definition 7.10}
\textbf{Definition 7.10}.\enspace A list $(b_i)_{i<\delta}$ of finite tuples is
\emph{product-independent over $A$} if each finite sublist has the
product of its marginal types over $A$.
A \emph{witnessing chain} is a continuous chain $(M_i)_{i\leq\delta}$
of objects, with $M_0=A$, such that $b_i$ lies in $M_{i+1}$ and
\[
 \tp(b_i/M_i)=\tp(b_i/A)^{\mathrm{fr}}_{M_i}.
\]
It is an \emph{all-dominated-increment chain} if, in addition,
$M_{i+1}$ is all-dominated over $M_i+b_i$. In uses at level $\mu$,
the chain has total size $\mu$, in particular $|\delta|\leq\mu$.
\end{sourcequote}

\textbf{Structure} (\texttt{TupleList}). A list of tuples in one extension of \texttt{A} (finite entries: \texttt{TupleList.FiniteEach}; bounded entries, Lemma 7.12(2): \texttt{\#(indexAt i) < μ}).

\textbf{Class} (\texttt{TupleList.FiniteEach}). A list of \emph{finite} tuples (the default of Section 7).

\textbf{Theorem} (\texttt{TupleList.finite\_each}). Under the hypotheses displayed in its signature, \texttt{Finite (L.indexAt i)}.

\textbf{Definition} (\texttt{TupleList.one}). The type over \texttt{A} of one entry of a tuple list.

\textbf{Definition} (\texttt{TupleList.subConcat}). The joint type over \texttt{A} of a finite sublist.

\textbf{Definition} (\texttt{ProductIndependent}). The list is product-independent over \texttt{A} when each finite sublist has the product of its marginal types over \texttt{A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/ProductIndependent.lean}{AEC/Section7/ProductIndependent.lean}}\par\smallskip

\subsubsection{\texorpdfstring{List-linked witnessing chains (Definition 7.10, restated)}{List-linked witnessing chains (Definition 7.10, restated)}}\label{lean:AEC.Section7.ListChain}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.ProductIndependent} (sections/07-isolation.tex, lines 592--602).}\par\smallskip

The original \texttt{WitnessingChain} carried its own marks with no link to a given \texttt{TupleList}, so "\texttt{L} has a witnessing chain" was satisfied by the empty chain (see \texttt{AEC/Audit/WitnessingChainVacuous.lean}). \texttt{ListWitnessingChain L} fixes this: the chain is indexed by the (well-ordered) positions of \texttt{L}, its stages are \texttt{M\_j} for \texttt{j ≤ δ} (\texttt{j : WithTop L.δ}, with \texttt{⊤} the final stage \texttt{M\_δ}), \texttt{M\_0 = A}, stages are continuous at limits, and the whole configuration \texttt{(M\_δ, (b\_i)\_i)} is coupled with the list \texttt{L} in one ambient \texttt{top}, the mark of position \texttt{i} being sent to \texttt{L.val i}.

\textbf{Definition} (\texttt{TupleList.whole}). The whole tuple of a list, indexed by \texttt{Σ i, L.indexAt i}.

\textbf{Structure} (\texttt{ListWitnessingChain}). A witnessing chain for the list \texttt{L = (bᵢ)\_\{i<δ\}} over \texttt{A}: stages \texttt{M\_j} (\texttt{j ≤ δ}) with \texttt{M\_0 = A}, continuous at limits, \texttt{bᵢ ∈ M\_j} for every \texttt{j > i}, \texttt{tp(bᵢ/Mᵢ)} free from \texttt{A}, and the configuration coupled with \texttt{L} in one ambient \texttt{top}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/ListChain.lean}{AEC/Section7/ListChain.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Tied list-linked witnessing chains (Definition 7.10, tied form)}{Tied list-linked witnessing chains (Definition 7.10, tied form)}}\label{lean:AEC.Section7.TiedListChain}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.ProductIndependent} (sections/07-isolation.tex, lines 592--602).}\par\smallskip

\texttt{ListWitnessingChain} (in \texttt{ListChain.lean}) records "\texttt{tp(bᵢ/Mᵢ)} is the free lift of \texttt{tp(bᵢ/A)}" with the untied \texttt{IsFreeFrom}, which is vacuous (\texttt{AEC/Audit/FreeFromVacuous.lean}). \texttt{TiedListWitnessingChain L} is the same configuration over \texttt{SingleModelData}, with that clause read as tied freeness: \texttt{IsTiedFree (A → Mᵢ) tp(bᵢ/A) tp(bᵢ/Mᵢ)}, i.e. \texttt{tp(bᵢ/Mᵢ) = tp(bᵢ/A)\textasciicircum{}fr\_\{Mᵢ\}} (Theorem 6.10's free lift). Everything else (stages \texttt{M\_j}, \texttt{j ≤ δ}, \texttt{M\_0 = A}, continuity at limits, marks coupled with the list \texttt{L} in one ambient) is as in \texttt{ListWitnessingChain}.

\textbf{Structure} (\texttt{TiedListWitnessingChain}). A witnessing chain for the list \texttt{L = (bᵢ)\_\{i<δ\}} over \texttt{A}: stages \texttt{M\_j} (\texttt{j ≤ δ}) with \texttt{M\_0 = A}, continuous at limits, \texttt{bᵢ ∈ M\_j} for every \texttt{j > i}, \texttt{tp(bᵢ/Mᵢ) = tp(bᵢ/A)\textasciicircum{}fr\_\{Mᵢ\}} (tied), and the configuration coupled with \texttt{L} in one ambient \texttt{top}.

\textbf{Definition} (\texttt{ProductIndependentTied}). The list is product-independent over \texttt{A} when each finite sublist (injective selection) has the tied product (\texttt{IsFiniteProductTied}, Proposition 6.12) of its marginal types over \texttt{A}.

\textbf{Definition} (\texttt{AllDominatedIncrement}). All-dominated increments: \texttt{M\_\{i+1\}} is all-dominated over \texttt{Mᵢ + bᵢ}.

\textbf{Definition} (\texttt{selectionOver}). The finite selection \texttt{(b\_\{ix s\})\_s} of marks, as a tuple over \texttt{A} hosted with a coupled tuple \texttt{x} over \texttt{M\_δ}.

\textbf{Definition} (\texttt{jointWith}). Joint of a coupled tuple \texttt{x} with a finite selection of marks, over \texttt{A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/TiedListChain.lean}{AEC/Section7/TiedListChain.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A witnessing chain for marks \texttt{bᵢ} has \texttt{bᵢ} in the successor of stage \texttt{i}, with \texttt{tp(bᵢ/Mᵢ)} the free lift of …}{A witnessing chain for marks bi has bi in the successor of stage i, with tp(bi/Mi) the free lift of ...}}\label{lean:AEC.Section7.WitnessingChain}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.ProductIndependent} (sections/07-isolation.tex, lines 592--602).}\par\smallskip

\textbf{Structure} (\texttt{WitnessingChain}). A witnessing chain for marks \texttt{bᵢ} has \texttt{bᵢ} in the successor of stage \texttt{i}, with \texttt{tp(bᵢ/Mᵢ)} the free lift of \texttt{tp(bᵢ/A)}.

\textbf{Definition} (\texttt{AllDominatedIncrement}). The chain is an all-dominated-increment chain when each successor is all-dominated over the preceding stage plus the new mark.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/WitnessingChain.lean}{AEC/Section7/WitnessingChain.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 7.11, successor step (tied)}{Lemma 7.11, successor step (tied)}}\label{lean:AEC.Section7.Lemma711Successor}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 606--609 --- Lemma 7.11}
\textbf{Lemma 7.11}.\enspace Suppose $(M_i)_{i\leq\delta}$ is an all-dominated-increment chain over
$A$ for finite tuples $(b_i)_{i<\delta}$. If a finite tuple $x$ in an
actual coupling has product over $A$ with every finite selection of
the accumulated $b_i$, then $\tp(x/M_\delta)$ is free from $A$.
\end{sourcequote}

\texttt{x} and \texttt{bᵢ} have product over \texttt{Mᵢ} (induction applied to \texttt{(x, bᵢ)} and free base change of the products over \texttt{A}); \texttt{M\_\{i+1\}} is all-dominated over \texttt{Mᵢ + bᵢ}, so Proposition 7.5(3) makes \texttt{tp(x/M\_\{i+1\})} free from \texttt{Mᵢ}; transitivity gives freeness from \texttt{A}.

\texttt{infra\_711\_successor\_of\_product} proves the step from the product over \texttt{Mᵢ} (\texttt{infra\_711\_succ\_product\_statement}), using the proved level form of 7.5(3) (\texttt{infra\_75\_product\_free\_level}) and tied transitivity (\texttt{infra\_78\_tiedFree\_trans}).

\textbf{Definition} (\texttt{infra\_711\_succ\_product\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_711\_successor\_of\_product}). Under the hypotheses displayed in its signature, \texttt{infra\_711\_successor\_statement P}.

\textbf{Theorem} (\texttt{infra\_711\_finite\_sigma1}). A one-block sigma over a finite type is finite.

\textbf{Definition} (\texttt{infra\_711\_pairUp}). The pair \texttt{(x, bᵢ)} as a tuple over \texttt{M\_δ} hosted with \texttt{x}.

\textbf{Definition} (\texttt{infra\_711\_succ\_pair\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{infra\_711\_succ\_base\_change\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_711\_succ\_product\_of\_parts}). \textbf{The product over \texttt{Mᵢ} from its two parts (proved glue).} The induction claim at \texttt{i} is applied to \texttt{x} and to \texttt{(x, bᵢ)}.

\textbf{Theorem} (\texttt{infra\_711\_tiedFree\_base\_equiv}). Tied freeness transports along a reindexing of the base tuple with diagram-equal joints.

\textbf{Theorem} (\texttt{infra\_711\_isProductTied\_incl\_congr}). Products are insensitive to a propositional change of the two inclusions.

\textbf{Theorem} (\texttt{infra\_711\_succ\_base\_change}). Under the hypotheses displayed in its signature, \texttt{infra\_711\_succ\_base\_change\_statement P}.

\textbf{Theorem} (\texttt{infra\_711\_product\_exists\_level}). A tied product with a level-\texttt{μ} joint exists for a base-level first factor.

\textbf{Theorem} (\texttt{infra\_711\_sameGalois\_normalize}). Normalize a Galois identification so that the first side carries the identity.

\textbf{Theorem} (\texttt{infra\_711\_equiv\_aux}). Under the hypotheses displayed in its signature, \texttt{((e'.symm.trans (Equiv.sumComm X Y)).trans (Equiv.sumCongr (Equiv.refl Y) (φ.trans (Equiv.refl Z)))).symm ((Equiv.sumCongr φ (Equiv.refl Y)).trans (Equiv.sumComm Z Y) s) …}.

\textbf{Theorem} (\texttt{infra\_711\_equiv\_aux2}). Under the hypotheses displayed in its signature, \texttt{((e1.symm.trans ((Equiv.sumCongr (Equiv.refl (X ⊕ Y)).symm (Equiv.refl Z)).trans (Equiv.sumAssoc X Y Z))).trans ((Equiv.refl (X ⊕ S)).symm.trans (Equiv.sumCongr …}.

\textbf{Theorem} (\texttt{infra\_711\_product\_joint\_transfer}). A product's joint may be replaced by any base-level tuple of the same Galois type.

\textbf{Definition} (\texttt{infra\_711\_consEquiv}). Reindexing \texttt{b\_\{i₀\}} followed by a selection as the selection \texttt{Fin.cons i₀ ix}.

\textbf{Theorem} (\texttt{infra\_711\_succ\_pair}). Under the hypotheses displayed in its signature, \texttt{infra\_711\_succ\_pair\_statement P}.

\textbf{Theorem} (\texttt{infra\_711\_succ\_product}). Under the hypotheses displayed in its signature, \texttt{infra\_711\_succ\_product\_statement P}.

\textbf{Theorem} (\texttt{infra\_711\_successor}). Under the hypotheses displayed in its signature, \texttt{infra\_711\_successor\_statement P}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/Lemma711Successor.lean}{AEC/Section7/Lemma711Successor.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 613--620 --- proof of Lemma 7.11}
\emph{Proof.}\enspace Induct on the stage. At a successor $i+1$, the finite tuple $(x,b_i)$
has product with every finite selection of earlier marks, by the
finite product rules. The induction hypothesis applied to this tuple
says that its joint type over $M_i$ is free from $A$. Products lift
freely by Proposition~6.12; hence $x$ and $b_i$ still have
product over $M_i$. Proposition~7.5, applied to the
all-dominated increment $M_{i+1}$, makes $x/M_{i+1}$ free from $M_i$.
Transitivity makes it free from $A$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Lemma 7.11, limit step (tied)}{Lemma 7.11, limit step (tied)}}\label{lean:AEC.Section7.Lemma711Limit}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 622--627 --- proof of Lemma 7.11}
At a limit $j$, local character for the finite tuple $x$ gives a
proper stage $i<j$ from which $x/M_j$ is free. The induction
hypothesis and transitivity give freeness from $A$. All types are
computed in the actual coupled ambient, so this argument asserts
continuity of the specified realization, not merely existence of
some independent realization at the limit.
\end{sourcequote}

At a limit stage \texttt{j} of a \texttt{TiedListWitnessingChain} (no predecessor, not the first stage), if a finite tuple \texttt{p} over \texttt{M\_j} (realized at the base level) has \texttt{tp(p/Mᵢ)} free from \texttt{A} for every \texttt{i < j}, then \texttt{tp(p/M\_j)} is free from \texttt{A}.

\textbf{Definition} (\texttt{infra\_711\_belowChain}). The stages below a limit stage \texttt{j}, as a \texttt{SameLevelChain} with union \texttt{M\_j}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/Lemma711Limit.lean}{AEC/Section7/Lemma711Limit.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 7.11, induction on the stage (tied)}{Lemma 7.11, induction on the stage (tied)}}\label{lean:AEC.Section7.Lemma711Induction}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Lemma711Limit} (sections/07-isolation.tex, lines 622--627).}\par\smallskip

The claim at stage \texttt{j} (\texttt{TiedListWitnessingChain.Claim}) reads: every finite \texttt{x} over \texttt{M\_δ} in the actual coupling whose products with finite selections of marks \texttt{bᵢ}, \texttt{i < j}, are the tied products has \texttt{tp(x/M\_j)} free from \texttt{A}.

First stage (\texttt{M\_0 = A}): tied freeness along a bijective arrow (\texttt{infra\_711\_tiedFree\_of\_bijective}). \textasteriskcentered{} Limit stage: \texttt{infra\_711\_limit\_claim} (the tied Proposition 6.13 continuity on the stages below \texttt{j}, as in \texttt{infra\_711\_limit}).

\texttt{infra\_711\_induction} derives the full Lemma 7.11 statement from the successor statement.

\textbf{Theorem} (\texttt{infra\_711\_tiedFree\_of\_bijective}). \textbf{Tied freeness along a bijective arrow} (\texttt{M\_0 = A}). Same argument as \texttt{infra\_78\_tiedFree\_of\_id}, reading the query through the inverse of the arrow.

\textbf{Theorem} (\texttt{infra\_711\_tiedFree\_transport}). Transport of tied freeness along equal tuples and equal arrows.

\textbf{Theorem} (\texttt{infra\_711\_restrict\_restrict}). Restricting twice is restricting along the composite.

\textbf{Definition} (\texttt{prodBelow}). \texttt{x} has the tied product with every finite injective selection of marks below stage \texttt{k}.

\textbf{Definition} (\texttt{freeAt}). \texttt{tp(x/M\_k)} is free from \texttt{A} (tied).

\textbf{Definition} (\texttt{Claim}). The induction claim of Lemma 7.11 at stage \texttt{k}.

\textbf{Theorem} (\texttt{prodBelow\_mono}). Under the hypotheses displayed in its signature, \texttt{C.prodBelow x i}.

\textbf{Theorem} (\texttt{claim\_first}). First stage: \texttt{M\_0 = A}.

\textbf{Theorem} (\texttt{claim\_limit}). Limit stage (tied Proposition 6.13 continuity on the stages below \texttt{j}).

\textbf{Theorem} (\texttt{claim\_all}). The induction over the stages, given the successor step.

\textbf{Definition} (\texttt{infra\_711\_successor\_statement}). At a successor stage \texttt{j} (\texttt{i ⋖ j}) of a tied chain with all-dominated increments, the induction claim passes from \texttt{i} to \texttt{j}.

\textbf{Theorem} (\texttt{infra\_711\_at\_level}). Explicit level hypotheses: recursion-closed at \texttt{ℵ₀} and at \texttt{infra\_75\_wide P ℵ₀}, above both successors.

\textbf{Theorem} (\texttt{infra\_711\_induction}). The conclusion is literally the statement of \texttt{lemma\_7\_11}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/Lemma711Induction.lean}{AEC/Section7/Lemma711Induction.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, line 631 --- Lemma 7.12}
\textbf{Lemma 7.12}.\enspace The following hold at sufficiently closed eligible levels.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 633--635 --- Lemma 7.12}
(1)\enspace Every actual product-independent list of finite tuples admits
an all-dominated-increment witnessing chain, retaining its whole
joint configuration in an extension of the given ambient.
\end{sourcequote}

\subsubsection{\texorpdfstring{Lemma 7.12 (1): toward \texttt{infra\_712\_products} (cycle 86)}{Lemma 7.12 (1): toward infra\_712\_products (cycle 86)}}\label{lean:AEC.Section7.Lemma712Products}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 636--642 --- Lemma 7.12}
(2)\enspace Two lists supplied with witnessing chains have a unique whole
amalgamation type over $A$, determined by the successive marginal
types over $A$. This assertion also permits bounded, rather than
finite, individual tuples in the witnessing chains. For a list of
total length at most the level, the assertion means that one
amalgam identifies the entire lists; for a bounded total list it is
an equality of the bounded-list types already defined.
\end{sourcequote}

Product independence (\texttt{ProductIndependentTied}) gives \emph{plain} finite tied products, whose partial products may be hosted at any level. \texttt{infra\_712\_finiteProduct\_toLevel} converts them to level products (\texttt{IsFiniteProductTiedLevel}, where the proved level-joint symmetry / associativity / permutation lemmas of Proposition 6.12 apply) by replacing every partial product with its level-\texttt{μ} copy (\texttt{infra\_612\_exists\_level\_copy\_arrow}). The Galois identifications pull back along the copy's host arrow \emph{inside the same amalgam} (\texttt{infra\_712\_sameGalois\_pull}), so this uses no cross-level transitivity and in particular not \texttt{infra\_612\_galois\_trans\_cross\_level\_both\_off}.

\textbf{Theorem} (\texttt{infra\_712\_sameGalois\_pull}). Galois identifications pull back along a host relation (one amalgam, no transitivity).

\textbf{Theorem} (\texttt{infra\_712\_level\_copy}). A level-\texttt{μ} copy with its host relation.

\textbf{Theorem} (\texttt{infra\_712\_productTied\_pull\_joint}). Tied products pull back along a host relation of the joint.

\textbf{Theorem} (\texttt{infra\_712\_productTied\_pull\_left}). Tied products pull back along a host relation of the first factor.

\textbf{Theorem} (\texttt{infra\_712\_finiteProduct\_toLevel}). Galois identifications pull back along the copy's host arrow inside the same amalgam, so no cross-level transitivity is used.

\textbf{Theorem} (\texttt{infra\_712\_productTied\_transfer}). \textbf{Tied products are invariant under Galois-type changes of the factors and the joint, all at the level of \texttt{A} (proved).} Transitivity only through middles at the level (\texttt{infra\_612\_galois\_trans\_cross\_level\_of\_base\_end}), tied freeness via \texttt{infra\_78\_tiedFreeMixed\_left\_congr}.

\textbf{Definition} (\texttt{TupleList.consJoint}). The joint \texttt{bᵢ ⌢ (b\_\{ix 0\}, …)} of a list entry and a selection, in the list's ambient.

\textbf{Definition} (\texttt{infra\_712\_products\_L\_statement}). (Def 7.10 product independence regrouped as \texttt{bᵢ ⊗ (selection)}.)

\textbf{Theorem} (\texttt{infra\_712\_products\_of\_L}). Under the hypotheses displayed in its signature, \texttt{infra\_712\_products\_statement P}.

\textbf{Theorem} (\texttt{infra\_712\_gtrans}). Two Galois identifications through a level-\texttt{μ} middle compose (finite first tuple).

\textbf{Theorem} (\texttt{infra\_712\_sg\_congr\_left}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType t1 t2 f' g}.

\textbf{Theorem} (\texttt{infra\_712\_card\_le\_fin}). Under the hypotheses displayed in its signature, \texttt{\#α ≤ μ}.

\textbf{Theorem} (\texttt{infra\_712\_products\_L\_snoc}). Under the hypotheses displayed in its signature, \texttt{IsProductTied (L.one (ixs (Fin.last n))) (L.subConcat n (fun s => ixs s.castSucc)) (L.consJoint (ixs (Fin.last n)) n (fun s => ixs s.castSucc)) (Equiv.refl \_)}.

\textbf{Theorem} (\texttt{infra\_712\_products\_L}). Under the hypotheses displayed in its signature, \texttt{infra\_712\_products\_L\_statement P}.

\textbf{Theorem} (\texttt{infra\_712\_products}). Under the hypotheses displayed in its signature, \texttt{infra\_712\_products\_statement P}.

\textbf{Theorem} (\texttt{lemma\_7\_12\_existence}). Under the hypotheses displayed in its signature, \texttt{infra\_712\_existence\_at P hμ A}.

\textbf{Definition} (\texttt{infra\_712\_levels}). The 7.12(1) levels: Theorem 7.9 levels above \texttt{infra\_75\_wide P ℵ₀}.

\textbf{Theorem} (\texttt{infra\_712\_recursionClosed\_of\_615}). A Section 6.15 closed level is closed for the recursion at every smaller infinite size.

\textbf{Theorem} (\texttt{infra\_712\_levels\_tail}). Under the hypotheses displayed in its signature, \texttt{Tail P.eligible (infra\_712\_levels P)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/Lemma712Products.lean}{AEC/Section7/Lemma712Products.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 7.12 (2): uniqueness (cycle 88)}{Lemma 7.12 (2): uniqueness (cycle 88)}}\label{lean:AEC.Section7.Lemma712Uniqueness}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Lemma712Products} (sections/07-isolation.tex, lines 636--642).}\par\smallskip

\texttt{infra\_712\_trans\_level}: Galois transitivity when all three hosts are at the level, for any index size (two level-\texttt{μ} type-identifying amalgams, then Theorem 4.11(1) amalgamation over the middle host). \textasteriskcentered{} \texttt{TiedListWitnessingChain.marksWhole}: the chain's marks in its last stage; same type as the whole list via \texttt{C.top}. \textasteriskcentered{} \texttt{lemma\_7\_12\_of\_marks}: the full paper statement \texttt{lemma\_7\_12} from \texttt{infra\_712u\_marks\_statement} (the two chains' marks have the same type), on the tail \texttt{infra\_712\_levels P}.

\textbf{Theorem} (\texttt{infra\_712\_trans\_level}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType t1 t3 e1 e3}.

\textbf{Definition} (\texttt{TiedListWitnessingChain.marksWhole}). The whole list of marks of a witnessing chain, in its last stage, over \texttt{A}.

\textbf{Theorem} (\texttt{TiedListWitnessingChain.marksWhole\_sameGalois}). The chain's marks have the type of the whole list (one amalgam: \texttt{C.top}).

\textbf{Definition} (\texttt{infra\_712u\_marks\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{lemma\_7\_12\_of\_marks}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hT : Tail P.eligible T, ∀ μ (hμ : μ ∈ T) (A : P.scheme.Object μ (Tail.mem hT hμ)), (∀ (L : TupleList P.scheme (Tail.mem hT hμ) A) [LinearOrder L.δ] [L.FiniteEach] …}.

\textbf{Theorem} (\texttt{infra\_712u\_tiedFree\_restrict}). Under the hypotheses displayed in its signature, \texttt{IsTiedFree g p (q.restrict f hf) eB}.

\textbf{Theorem} (\texttt{infra\_712u\_sg\_congr\_right}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType t1 t2 f g'}.

\textbf{Theorem} (\texttt{infra\_712u\_step}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType q (r.restrict g hg) er (Equiv.refl \_)}.

\textbf{Theorem} (\texttt{infra\_712u\_tiedFree\_base\_sameGalois}). Under the hypotheses displayed in its signature, \texttt{IsTiedFree f p' r (e.trans er)}.

\textbf{Theorem} (\texttt{infra\_712u\_succ}). Then there is a level-\texttt{μ} \texttt{N₁ ⊇ N} receiving both new stages over the old ones and identifying the marks: the common tied free lift \texttt{c} over \texttt{N} (\texttt{infra\_610\_tied\_free\_lift}), \texttt{infra\_712u\_step} on both sides, two type-identifying amalgams (\texttt{infra\_78\_same\_level\_type\_amalgam}) merged over \texttt{c}'s host by Theorem 4.11(1).

\textbf{Theorem} (\texttt{infra\_712u\_factor\_continuous}). Under the hypotheses displayed in its signature, \texttt{∃ f : SystemArrow K oneVertexShape (P.scheme.asSystem hμ M) (P.scheme.asSystem hμ Z), ∀ a (y : ((P.scheme.asSystem hμ (X a)).obj PUnit.unit).carrier), f.onVertex …}.

\textbf{Definition} (\texttt{TiedListWitnessingChain.toPre}). A witnessing chain forgets to a pre-chain.

\textbf{Theorem} (\texttt{TiedListWitnessingChain.toPre\_free}). Under the hypotheses displayed in its signature, \texttt{C.toPre.FreeAt k}.

\textbf{Theorem} (\texttt{TiedListWitnessingChain.free\_at\_of\_lt}). Under the hypotheses displayed in its signature, \texttt{IsTiedFree (C.into (k : WithTop L.δ)) ((asTuple (C.step hj.le) (C.step\_arrow \_) (C.mark k j hj)).restrict (C.into (k : WithTop L.δ)) (C.into\_arrow \_)) (asTuple (C.step …}.

\textbf{Theorem} (\texttt{TiedListWitnessingChain.marginal\_sameGalois}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType ((asTuple (C.step hj.le) (C.step\_arrow \_) (C.mark k j hj)).restrict (C.into (k : WithTop L.δ)) (C.into\_arrow \_)) (L.one k) (Equiv.refl \_) (Equiv.refl \_)}.

\textbf{Theorem} (\texttt{infra\_712b\_chain\_succ}). Under the hypotheses displayed in its signature, \texttt{∃ (N₁ : P.scheme.Object μ hμ) (h : SystemArrow K oneVertexShape (P.scheme.asSystem hμ N) (P.scheme.asSystem hμ N₁)) (k : SystemArrow K oneVertexShape (P.scheme.asSystem …}.

\textbf{Definition} (\texttt{infra\_712u\_common\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_712u\_marks\_of\_common}). Under the hypotheses displayed in its signature, \texttt{infra\_712u\_marks\_statement P}.

\textbf{Theorem} (\texttt{infra\_712u\_base}). Under the hypotheses displayed in its signature, \texttt{∃ r : SystemArrow K oneVertexShape (P.scheme.asSystem hμ (C.stage k)) (P.scheme.asSystem hμ A), (∀ x, r.onVertex PUnit.unit ((C.into k).onVertex PUnit.unit x) = x) ∧ (∀ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/Lemma712Uniqueness.lean}{AEC/Section7/Lemma712Uniqueness.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The common objects \texttt{N\_i}, chains longer than the level}{The common objects N\_i, chains longer than the level}}\label{lean:AEC.Section7.infra_713s_wu_long}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Lemma712Products} (sections/07-isolation.tex, lines 636--642).}\par\smallskip

- note: piece of \texttt{infra\_713s\_wu\_common}; general-scheme port of \texttt{infra\_712u\_common\_long} (\texttt{infra\_712u\_good2}). The Lean \texttt{TupleList} allows empty entries, so a list of total size \texttt{< µ} may have \texttt{|δ| > µ}; all but at most \texttt{µ} indices are trivial (empty entry, onto steps on both chains, \texttt{infra\_713s\_wu\_nontriv\_card}), and the recursion \texttt{infra\_713s\_wu\_recursion} keeps the common object at those steps (\texttt{infra\_713s\_wu\_trivial\_R}) and at limits where the system is constant (\texttt{infra\_713s\_wu\_stable\_R}), using the coherent union \texttt{infra\_713s\_wu\_limit} over the cofinal nontrivial indices at the other limits (\texttt{infra\_713s\_wu\_cof\_R}).

\textbf{Theorem} (\texttt{infra\_713s\_wu\_long}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (X : W.Object μ hμ) (L L' : TupleList W hμ X) [LinearOrder L.δ] [WellFoundedLT L.δ] [LinearOrder L'.δ] …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wu_long.lean}{AEC/Section7/infra\_713s\_wu\_long.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Infra\_713s\_witness\_unique without the finiteness of the entries}{Infra\_713s\_witness\_unique without the finiteness of the entries}}\label{lean:AEC.Section9.BoundedWitnessUnique}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Lemma712Products} (sections/07-isolation.tex, lines 636--642).}\par\smallskip

Lemma 7.12(2) (uniqueness of witnessing chains) for lists whose entries are only bounded in total size. The recursion \texttt{infra\_713s\_wu\_good} uses only the bound on the total size; finiteness of the entries is never used. Proposition 9.1 compares witnessed sequences of tuples that may be infinite.

\textbf{Theorem} (\texttt{infra\_713s\_witness\_unique\_bounded}). \texttt{infra\_713s\_witness\_unique} without the finiteness of the entries.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/BoundedWitnessUnique.lean}{AEC/Section9/BoundedWitnessUnique.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 7.12 (1): existence of a tied witnessing chain (split, cycle 85)}{Lemma 7.12 (1): existence of a tied witnessing chain (split, cycle 85)}}\label{lean:AEC.Section7.Lemma712Existence}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 647--651 --- proof of Lemma 7.12}
\emph{Proof.}\enspace For the first assertion, maintain a common ambient containing the
original list and the already constructed witnessing chain. At stage
$i$, finite domination makes the actual $b_i$ free over $M_i$ from
$A$: its products with finite selections of previous marks are still
the original ones, since arrows preserve types.
\end{sourcequote}

Separately, finite domination (Lemma 7.11, fed by product independence) makes each actual \texttt{b\_i} free over \texttt{M\_i} from \texttt{A}.

\texttt{infra\_712\_existence\_at\_of\_parts} (proved) assembles clause (1) of \texttt{lemma\_7\_12} at every level satisfying both sets of level hypotheses.

\texttt{TiedListPreChain.free\_pull} moves a mark's freeness from the top stage down to any later stage.

\textbf{Structure} (\texttt{TiedListPreChain}). A tied list witnessing chain without its freeness field (Definition 7.10 minus \texttt{tp(bᵢ/Mᵢ) = tp(bᵢ/A)\textasciicircum{}fr}).

\textbf{Definition} (\texttt{AllDominatedIncrement}). All-dominated increments (Definition 7.10).

\textbf{Definition} (\texttt{FreeAt}). The freeness field of Definition 7.10 at \texttt{i}: \texttt{tp(bᵢ/Mᵢ) = tp(bᵢ/A)\textasciicircum{}fr\_\{Mᵢ\}} (tied).

\textbf{Definition} (\texttt{toChain}). A pre-chain whose marks are free is a tied witnessing chain.

\textbf{Theorem} (\texttt{toChain\_allDominated}). Under the hypotheses displayed in its signature, \texttt{(C.toChain hfree).AllDominatedIncrement}.

\textbf{Definition} (\texttt{TupleList.below}). The entries of a list strictly below \texttt{i}.

\textbf{Instance} (\texttt{TupleList.below\_finiteEach}). The canonical instance \texttt{(L.below i).FiniteEach}.

\textbf{Instance} (\texttt{TupleList.below\_linearOrder}). The canonical instance \texttt{LinearOrder (L.below i).δ}.

\textbf{Instance} (\texttt{TupleList.below\_wellFoundedLT}). The canonical instance \texttt{WellFoundedLT (L.below i).δ}.

\textbf{Definition} (\texttt{belowLift}). Stages of the truncated chain inside the original one: \texttt{⊤ ↦ i}.

\textbf{Theorem} (\texttt{belowLift\_le}). Under the hypotheses displayed in its signature, \texttt{L.belowLift i b ≤ i}.

\textbf{Theorem} (\texttt{belowLift\_lt\_iff}). Under the hypotheses displayed in its signature, \texttt{L.belowLift i a < L.belowLift i b ↔ a < b}.

\textbf{Theorem} (\texttt{belowLift\_le\_iff}). Under the hypotheses displayed in its signature, \texttt{L.belowLift i a ≤ L.belowLift i b ↔ a ≤ b}.

\textbf{Theorem} (\texttt{belowLift\_surj}). Under the hypotheses displayed in its signature, \texttt{∃ a, L.belowLift i a = c}.

\textbf{Theorem} (\texttt{belowLift\_covBy}). Under the hypotheses displayed in its signature, \texttt{L.belowLift i a ⋖ L.belowLift i b ↔ a ⋖ b}.

\textbf{Theorem} (\texttt{free\_pull\_of\_lt}). \texttt{free\_pull} for a \emph{bounded} entry (\texttt{\#(indexAt k) < μ}); used by \texttt{lemma\_7\_12\_bounded}.

\textbf{Theorem} (\texttt{free\_pull}). Under the hypotheses displayed in its signature, \texttt{IsTiedFree (C.into (k : WithTop L.δ)) ((asTuple (C.step hj.le) (C.step\_arrow \_) (C.mark k j hj)).restrict (C.into (k : WithTop L.δ)) (C.into\_arrow \_)) (asTuple (C.step …}.

\textbf{Definition} (\texttt{truncate}). \textbf{The chain truncated at \texttt{i}} (a tied witnessing chain of \texttt{L.below i} with top stage \texttt{Mᵢ}), given that the marks below \texttt{i} are free.

\textbf{Theorem} (\texttt{truncate\_allDominated}). Under the hypotheses displayed in its signature, \texttt{(C.truncate i hfree).AllDominatedIncrement}.

\textbf{Definition} (\texttt{markTuple}). The tuple \texttt{bᵢ} over \texttt{Mᵢ}, hosted in the top stage.

\textbf{Definition} (\texttt{infra\_712\_existence\_at}). Clause (1) of Lemma 7.12 over a fixed \texttt{A} at level \texttt{μ}.

\textbf{Definition} (\texttt{infra\_712\_prechain\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_712\_succ}). Under the hypotheses displayed in its signature, \texttt{∃ (Y : P.scheme.Object μ hμ) (f : SystemArrow K oneVertexShape (P.scheme.asSystem hμ X) (P.scheme.asSystem hμ Y)) (hf : P.scheme.permitted (X := X) (Y := Y) f) (b : idx …}.

\textbf{Definition} (\texttt{infra\_712\_limit\_statement}). A nonempty linearly ordered system of level-\texttt{μ} stages of size \texttt{≤ μ}, compatibly mapped into an ambient \texttt{N}, has a union stage: compatible maps into it, covering, and a map from it into \texttt{N} over the stages (\texttt{SingleModelPackage.exists\_directed\_union} with its universal property).

\textbf{Theorem} (\texttt{infra\_712\_limit}). Under the hypotheses displayed in its signature, \texttt{infra\_712\_limit\_statement P}.

\textbf{Definition} (\texttt{infra\_712\_recursion\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_712\_prechain\_of\_parts}). \textbf{The pre-chain from recursion and the limit step (proved glue).}

\textbf{Theorem} (\texttt{infra\_712\_prechain\_of\_recursion}). Under the hypotheses displayed in its signature, \texttt{infra\_712\_prechain\_statement P}.

\textbf{Definition} (\texttt{infra\_712\_free\_marks\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{infra\_712\_products\_statement}). Paper: these products are read off product independence of \texttt{L} (the finite sublists \texttt{bᵢ} + selection).

\textbf{Definition} (\texttt{infra\_712\_free\_step\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_712\_free\_step\_of\_products}). Under the hypotheses displayed in its signature, \texttt{infra\_712\_free\_step\_statement P}.

\textbf{Theorem} (\texttt{infra\_712\_free\_marks\_of\_step}). \textbf{Freeness of all marks by well-founded induction (proved glue).}

\textbf{Theorem} (\texttt{infra\_712\_existence\_at\_of\_parts}). Under the hypotheses displayed in its signature, \texttt{infra\_712\_existence\_at P hμ A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/Lemma712Existence.lean}{AEC/Section7/Lemma712Existence.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 651--657 --- proof of Lemma 7.12}
Theorem~7.9
supplies an all-dominated realization over $M_i+b_i$. Primeness embeds
it into a compatible actual ambient over this tuple; alternatively,
type-identifying amalgamation supplies such an ambient while retaining
the original list. At limits take the coherent unions. Finite
domination continues to apply, and the chain has the stipulated
total size.
\end{sourcequote}

\subsubsection{\texorpdfstring{Lemma 7.12 (2): the common objects, packed form (cycle 89)}{Lemma 7.12 (2): the common objects, packed form (cycle 89)}}\label{lean:AEC.Section7.Lemma712Common}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 659--663 --- proof of Lemma 7.12}
For uniqueness, let $M_i^0,M_i^1$ be the two witnessing chains. Build
common objects $N_i$ and coherent arrows from $M_i^0,M_i^1$ into
$N_i$, agreeing on $A$ and identifying all marks already processed.
At a successor, take the free lift over $N_i$ of the next common
marginal type over $A$, with realization $c$.
\end{sourcequote}

Level-\texttt{μ} objects of the single-model scheme all live on the fixed carrier \texttt{μ.ord.ToType}, so an arrow between them is recorded as a plain function \texttt{μ.ord.ToType → μ.ord.ToType} together with the predicate \texttt{infra\_712u\_IsArr} (it underlies a strong system arrow). This makes the recursion state of the common objects \texttt{N\_j} stage-independent.

\texttt{infra\_712u\_packed\_succ}: the successor step (\texttt{infra\_712u\_chain\_succ}) in packed form. \textasteriskcentered{} \texttt{infra\_712u\_packed\_limit}: the limit step (directed union \texttt{infra\_78\_chain\_union\_kappa} and \texttt{infra\_712u\_factor\_continuous} on both chains) in packed form.

\textbf{Definition} (\texttt{infra\_712u\_IsArr}). \texttt{f} underlies a strong system arrow \texttt{X → Y} between level-\texttt{μ} objects.

\textbf{Theorem} (\texttt{infra\_712u\_IsArr.of\_arrow}). Under the hypotheses displayed in its signature, \texttt{infra\_712u\_IsArr X Y (fun x => a.onVertex PUnit.unit x)}.

\textbf{Definition} (\texttt{infra\_712u\_IsArr.arr}). The arrow underlying an \texttt{infra\_712u\_IsArr} function.

\textbf{Theorem} (\texttt{infra\_712u\_IsArr.arr\_apply}). Under the hypotheses displayed in its signature, \texttt{h.arr.onVertex PUnit.unit x = f x}.

\textbf{Theorem} (\texttt{infra\_712u\_IsArr.comp}). Under the hypotheses displayed in its signature, \texttt{infra\_712u\_IsArr X Z (g ∘ f)}.

\textbf{Theorem} (\texttt{infra\_712u\_IsArr.id}). Under the hypotheses displayed in its signature, \texttt{infra\_712u\_IsArr X X id}.

\textbf{Theorem} (\texttt{infra\_712u\_arrow\_ext}). Two arrows with the same underlying function are equal.

\textbf{Definition} (\texttt{infra\_712b\_Bnd}). Finite entries at a 7.12 level give it (\texttt{infra\_712b\_Bnd.of\_finite}); so do bounded ones.

\textbf{Theorem} (\texttt{infra\_712u\_packed\_succ}). Under the hypotheses displayed in its signature, \texttt{∃ (N₁ : P.scheme.Object μ hμ) (G₁ G₁' h : μ.ord.ToType → μ.ord.ToType), infra\_712u\_IsArr N N₁ h ∧ infra\_712u\_IsArr (C.stage k) N₁ G₁ ∧ infra\_712u\_IsArr (C'.stage k') N₁ …}.

\textbf{Theorem} (\texttt{infra\_712u\_step\_refl}). A witnessing chain's reflexive step is the identity (idempotent and injective).

\textbf{Theorem} (\texttt{infra\_712u\_step\_trans}). A witnessing chain's steps compose.

\textbf{Theorem} (\texttt{infra\_712u\_packed\_limit}). Under the hypotheses displayed in its signature, \texttt{∃ (U : P.scheme.Object μ hμ) (Gk Gk' : μ.ord.ToType → μ.ord.ToType) (l : Set.Iio k → μ.ord.ToType → μ.ord.ToType), infra\_712u\_IsArr (C.stage k) U Gk ∧ infra\_712u\_IsArr …}.

\textbf{Theorem} (\texttt{infra\_712u\_packed\_limit\_cofinal}). This is the limit step for long lists of cofinality at most \texttt{μ} (\texttt{infra\_712u\_common\_long}).

\textbf{Theorem} (\texttt{infra\_712u\_nontrivial\_card}). Counting input for \texttt{infra\_712u\_common\_long}.

\textbf{Theorem} (\texttt{infra\_712u\_stable\_side}). One side of \texttt{infra\_712u\_packed\_limit\_stable}.

\textbf{Theorem} (\texttt{infra\_712u\_packed\_limit\_stable}). Limit op for \texttt{infra\_712u\_common\_long} at limits of cofinality \texttt{> μ}.

\textbf{Definition} (\texttt{infra\_712u\_State}). A packed state of the common-object recursion: \texttt{N} with the functions of \texttt{M\_k → N}, \texttt{M'\_\{e k\} → N}.

\textbf{Definition} (\texttt{infra\_712u\_StateOK}). A state is valid at stage \texttt{k}: both arrows, compatible over \texttt{A}, identifying the marks below \texttt{k}.

\textbf{Definition} (\texttt{infra\_712u\_SuccSpec}). Successor specification.

\textbf{Theorem} (\texttt{infra\_712u\_succ\_R}). Under the hypotheses displayed in its signature, \texttt{∃ R, infra\_712u\_SuccSpec C C' e ei β k s R}.

\textbf{Theorem} (\texttt{infra\_712u\_trivial\_R}). Successor op for \texttt{infra\_712u\_common\_long} at the (all but \texttt{μ}) trivial indices.

\textbf{Definition} (\texttt{infra\_712u\_Triv}). A successor index is trivial: empty entry, both chains' steps onto.

\textbf{Theorem} (\texttt{infra\_712u\_nontriv\_card}). The cofinal set of the long-list limits.

\textbf{Theorem} (\texttt{infra\_712u\_limit\_finish}). Under the hypotheses displayed in its signature, \texttt{infra\_712u\_StateOK C C' e ei k R}.

\textbf{Theorem} (\texttt{infra\_712u\_surj\_limit}). Under the hypotheses displayed in its signature, \texttt{Function.Surjective ((D.step (le\_of\_lt hb)).onVertex PUnit.unit)}.

\textbf{Theorem} (\texttt{infra\_712u\_base\_R}). The base state at a first stage.

\textbf{Definition} (\texttt{infra\_712u\_LimHyp}). Limit hypotheses on the earlier states and maps.

\textbf{Definition} (\texttt{infra\_712u\_LimSpec}). Limit specification.

\textbf{Theorem} (\texttt{infra\_712u\_lim\_R}). Under the hypotheses displayed in its signature, \texttt{∃ R, infra\_712u\_LimSpec C C' e ei k cf mf R}.

\textbf{Theorem} (\texttt{infra\_712u\_step\_self}). Under the hypotheses displayed in its signature, \texttt{(D.step h).onVertex PUnit.unit x = x}.

\textbf{Definition} (\texttt{infra\_712u\_sop}). Successor operator of the common-object recursion.

\textbf{Definition} (\texttt{infra\_712u\_lop}). Limit operator of the common-object recursion.

\textbf{Definition} (\texttt{infra\_712u\_s0}). Base state of the common-object recursion.

\textbf{Definition} (\texttt{infra\_712u\_O}). The recursion's stage.

\textbf{Definition} (\texttt{infra\_712u\_Mp}). The recursion's transition functions.

\textbf{Definition} (\texttt{infra\_712u\_Good}). Validity of the recursion up to stage \texttt{k}.

\textbf{Theorem} (\texttt{infra\_712u\_Mp\_self}). Under the hypotheses displayed in its signature, \texttt{infra\_712u\_Mp C C' e ei h0 h1 hm hcard k k x = x}.

\textbf{Theorem} (\texttt{infra\_712u\_good}). Under the hypotheses displayed in its signature, \texttt{infra\_712u\_Good C C' e ei h0 h1 hm hcard k}.

\textbf{Theorem} (\texttt{infra\_712u\_succ\_unique}). Under the hypotheses displayed in its signature, \texttt{k₁ = k₂}.

\textbf{Definition} (\texttt{infra\_712u\_sop2}). Successor operator for long lists: keep the state at trivial indices.

\textbf{Theorem} (\texttt{infra\_712u\_sop2\_spec}). Under the hypotheses displayed in its signature, \texttt{infra\_712u\_SuccSpec C C' e ei β k s (infra\_712u\_sop2 C C' e ei h0 h1 hm β s) ∧ (infra\_712u\_Triv C C' e β → (infra\_712u\_sop2 C C' e ei h0 h1 hm β s).1.1 = s.1 ∧ …}.

\textbf{Definition} (\texttt{infra\_712u\_StableAt}). The system is constant from \texttt{b} on.

\textbf{Theorem} (\texttt{infra\_712u\_stable\_R}). Under the hypotheses displayed in its signature, \texttt{∃ R, infra\_712u\_LimSpec C C' e ei k cf mf R ∧ ∃ b, infra\_712u\_StableAt C C' e k cf mf b ∧ R.1.1 = (cf b).1 ∧ ∀ i, b ≤ i → ∀ x, R.2 i x = x}.

\textbf{Theorem} (\texttt{infra\_712u\_cof\_R}). Under the hypotheses displayed in its signature, \texttt{∃ R, infra\_712u\_LimSpec C C' e ei k cf mf R}.

\textbf{Definition} (\texttt{infra\_712u\_lop2}). Limit operator for long lists: stable if possible, else a small cofinal union.

\textbf{Definition} (\texttt{infra\_712u\_O2}). The long-list recursion's stage.

\textbf{Definition} (\texttt{infra\_712u\_Mp2}). The long-list recursion's transition functions.

\textbf{Definition} (\texttt{infra\_712u\_Good2}). Validity of the long-list recursion up to stage \texttt{k}.

\textbf{Theorem} (\texttt{infra\_712u\_Mp2\_self}). Under the hypotheses displayed in its signature, \texttt{infra\_712u\_Mp2 C C' e ei h0 h1 hm k k x = x}.

\textbf{Theorem} (\texttt{infra\_712u\_good2}). Under the hypotheses displayed in its signature, \texttt{infra\_712u\_Good2 C C' e ei h0 h1 hm k}.

\textbf{Definition} (\texttt{infra\_712u\_common\_short\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_712u\_common\_short}). Under the hypotheses displayed in its signature, \texttt{infra\_712u\_common\_short\_statement P}.

\textbf{Definition} (\texttt{infra\_712u\_common\_long\_statement}). Total length \texttt{≤ μ} but \texttt{|δ| > μ}, so all but at most \texttt{μ} entries are empty tuples; the packed recursion's limit unions are then indexed by more than \texttt{μ} stages (\texttt{infra\_712u\_packed\_limit} needs \texttt{|WithTop δ| ≤ μ}).

\textbf{Theorem} (\texttt{infra\_712u\_common\_of\_parts}). Under the hypotheses displayed in its signature, \texttt{infra\_712u\_common\_statement P}.

\textbf{Theorem} (\texttt{infra\_712u\_common\_long}). Under the hypotheses displayed in its signature, \texttt{infra\_712u\_common\_long\_statement P}.

\textbf{Theorem} (\texttt{infra\_712u\_common}). Under the hypotheses displayed in its signature, \texttt{infra\_712u\_common\_statement P}.

\textbf{Theorem} (\texttt{infra\_712u\_marks}). Under the hypotheses displayed in its signature, \texttt{infra\_712u\_marks\_statement P}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/Lemma712Common.lean}{AEC/Section7/Lemma712Common.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The common objects \texttt{N\_i}, chains of length at most the level}{The common objects N\_i, chains of length at most the level}}\label{lean:AEC.Section7.infra_713s_wu_short}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Lemma712Common} (sections/07-isolation.tex, lines 659--663).}\par\smallskip

- note: piece of \texttt{infra\_713s\_wu\_common}; general-scheme port of \texttt{infra\_712u\_common\_short} (the recursion \texttt{infra\_712u\_good} along \texttt{j ≤ δ}).

\textbf{Theorem} (\texttt{infra\_713s\_wu\_short}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (X : W.Object μ hμ) (L L' : TupleList W hμ X) [LinearOrder L.δ] [WellFoundedLT L.δ] [LinearOrder L'.δ] …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wu_short.lean}{AEC/Section7/infra\_713s\_wu\_short.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The common objects \texttt{N\_i} and the final common ambient}{The common objects N\_i and the final common ambient}}\label{lean:AEC.Section7.infra_713s_wu_common}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Lemma712Common} (sections/07-isolation.tex, lines 659--663).}\par\smallskip

- note: piece of \texttt{infra\_713s\_witness\_unique}; general-scheme port of \texttt{infra\_712u\_common} (\texttt{infra\_712u\_common\_of\_parts}): the case \texttt{|δ| ≤ µ} (\texttt{infra\_713s\_wu\_short}) and the case \texttt{|δ| > µ} (\texttt{infra\_713s\_wu\_long}).

\textbf{Theorem} (\texttt{infra\_713s\_wu\_common}). Two witnessing chains of lists with the same successive marginal types over \texttt{A} have a common level-\texttt{μ} object receiving both last stages compatibly over \texttt{A} and identifying corresponding marks.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wu_common.lean}{AEC/Section7/infra\_713s\_wu\_common.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The successor step of the common objects \texttt{N\_i}}{The successor step of the common objects N\_i}}\label{lean:AEC.Section7.infra_713s_wu_succ}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 663--668 --- proof of Lemma 7.12}
Its restriction to
either image of $M_i^r$ is the prescribed type of $b_i^r$, by
transitivity. Amalgamate the next stage $M_{i+1}^0$ with this
realization over its old stage, identifying $b_i^0$ with $c$. Then
amalgamate $M_{i+1}^1$ in the same way, identifying its mark with the
same $c$.
\end{sourcequote}

- note: piece of \texttt{infra\_713s\_wu\_common}; general-scheme port of \texttt{infra\_712u\_succ}. Old stages \texttt{M}, \texttt{M'} sit compatibly over \texttt{A} in \texttt{N}; the next marks \texttt{q}, \texttt{q'} are tied free from marginals of the same type.

\textbf{Theorem} (\texttt{infra\_713s\_wu\_tiedFree\_restrict}). \textbf{Restriction of tied freeness (any scheme).} If \texttt{q} over \texttt{B} is tied free along \texttt{X → A → B} from \texttt{p}, its restriction to \texttt{A} is tied free along \texttt{X → A} from \texttt{p} (port of \texttt{infra\_712u\_tiedFree\_restrict}): a move along \texttt{g} pushes along the arrow \texttt{f} to a move along \texttt{g ≫ f} (\texttt{diagram\_preserved}).

\textbf{Theorem} (\texttt{infra\_713s\_wu\_succ}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) \{A M M' N : W.Object μ hμ\} (a : SystemArrow K S (W.asSystem hμ A) (W.asSystem hμ M)) (a' : SystemArrow …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wu_succ.lean}{AEC/Section7/infra\_713s\_wu\_succ.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 7.12 (1): the pre-chain recursion (\texttt{infra\_712\_recursion}, cycle 86)}{Lemma 7.12 (1): the pre-chain recursion (infra\_712\_recursion, cycle 86)}}\label{lean:AEC.Section7.Lemma712Recursion}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 668--672 --- proof of Lemma 7.12}
The first amalgamation preserves the type of $c$ over the
other old-stage image, so the second identification is legitimate.
Retain the old common object throughout. At limits, coherent unions
give the required arrows. The final common ambient identifies every
mark.
\end{sourcequote}

Stages are strong subsets of the ambient \texttt{N = L.host}: a \texttt{StrongSub N} is a level-\texttt{μ} object together with a strong embedding into \texttt{N} (the subset is its range), so the "subset gives an object at the level" step is built into the representation and uses only the existing scheme (objects are coded models; \texttt{factorEmbedding} plus the coherence axiom of \texttt{K} give the strong inclusion between nested strong subsets). The transfinite recursion is the non-dependent \texttt{WellFounded.fix} engine of \texttt{ChainEngine} (stages \texttt{StrongSub N}, maps \texttt{Unit}, arrow relation \texttt{⊆}); successors by \texttt{infra\_712\_succ} (Theorem 7.9 at the level, embedded into \texttt{N} over the stage with \texttt{bᵢ} sent to the list's entry), limits by \texttt{infra\_712\_limit} (directed union with its map into \texttt{N}, whose image is the union of the images). The scheme arrows of the pre-chain are the factorizations; marks are the preimages of the list's entries; top is \texttt{L.host} with \texttt{listToTop = id}.

\textbf{Definition} (\texttt{StrongSub}). A strong subset of the ambient \texttt{N}, presented by a level-\texttt{μ} coding object and a strong embedding onto it (the subset is the range).

\textbf{Definition} (\texttt{StrongSub.set}). The subset.

\textbf{Definition} (\texttt{StrongSub.arr}). The embedding as a scheme arrow.

\textbf{Definition} (\texttt{StrongSub.incl}). The inclusion between two strong subsets (factor through the larger one; strong by coherence).

\textbf{Theorem} (\texttt{StrongSub.incl\_spec}). Under the hypotheses displayed in its signature, \texttt{t.1.2 ((s.incl t h).onVertex PUnit.unit x) = s.1.2 x}.

\textbf{Theorem} (\texttt{StrongSub.arrow\_eq}). Uniqueness of maps over \texttt{N}.

\textbf{Structure} (\texttt{SuccOut}). The output of one successor step (\texttt{infra\_712\_succ}).

\textbf{Theorem} (\texttt{succOut\_nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty (SuccOut L s i)}.

\textbf{Definition} (\texttt{succOut}). The chosen successor output.

\textbf{Definition} (\texttt{succStage}). The successor stage: the image of the realization in the ambient.

\textbf{Structure} (\texttt{LimOut}). The output of one limit step.

\textbf{Theorem} (\texttt{limOut\_nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty (LimOut L cf)}.

\textbf{Definition} (\texttt{s0}). The first stage: the image of \texttt{A}.

\textbf{Definition} (\texttt{limStage}). The limit stage: the union of the earlier ones (when they form a chain).

\textbf{Definition} (\texttt{sop}). Successor operator of the engine.

\textbf{Definition} (\texttt{lop}). Limit operator of the engine.

\textbf{Definition} (\texttt{stage}). The stages (\texttt{WellFounded.fix} via the chain engine).

\textbf{Theorem} (\texttt{sop\_mono}). Under the hypotheses displayed in its signature, \texttt{s.set ⊆ (sop ht hc L β s).1.set}.

\textbf{Theorem} (\texttt{limStage\_spec}). Under the hypotheses displayed in its signature, \texttt{y ∈ (limStage L hδ k cf).set ↔ ∃ j, y ∈ (cf j).set}.

\textbf{Theorem} (\texttt{stage\_mono}). Under the hypotheses displayed in its signature, \texttt{(stage ht hc L hδ i).set ⊆ (stage ht hc L hδ k).set}.

\textbf{Theorem} (\texttt{StrongSub.incl\_comp}). Under the hypotheses displayed in its signature, \texttt{((t.incl r h2).onVertex v).comp ((s.incl t h1).onVertex v) = (s.incl r h3).onVertex v}.

\textbf{Theorem} (\texttt{StrongSub.incl\_bijective}). Under the hypotheses displayed in its signature, \texttt{Function.Bijective ((s.incl t h1).onVertex v)}.

\textbf{Theorem} (\texttt{stage\_succ}). Under the hypotheses displayed in its signature, \texttt{stage ht hc L hδ k = (sop ht hc L β (stage ht hc L hδ β)).1}.

\textbf{Theorem} (\texttt{stage\_min}). Under the hypotheses displayed in its signature, \texttt{stage ht hc L hδ k = s0 L}.

\textbf{Theorem} (\texttt{stage\_lim}). Under the hypotheses displayed in its signature, \texttt{stage ht hc L hδ k = limStage L hδ k (fun j => stage ht hc L hδ j.1)}.

\textbf{Theorem} (\texttt{sop\_coe}). Under the hypotheses displayed in its signature, \texttt{(sop ht hc L (i : WithTop L.δ) s).1 = succStage ht hc L s i}.

\textbf{Theorem} (\texttt{exists\_cover}). Under the hypotheses displayed in its signature, \texttt{∃ k, x ⋖ k ∧ k ≤ j}.

\textbf{Theorem} (\texttt{s0\_sub}). Under the hypotheses displayed in its signature, \texttt{(s0 L).set ⊆ (stage ht hc L hδ k).set}.

\textbf{Theorem} (\texttt{val\_mem}). Under the hypotheses displayed in its signature, \texttt{(L.val i a).2 ∈ (stage ht hc L hδ j).set}.

\textbf{Theorem} (\texttt{succ\_dom}). Under the hypotheses displayed in its signature, \texttt{AllDominated (s.incl t hsub) trivial (L.indexAt i) (fun a => ⟨PUnit.unit, Classical.choose (hmem a)⟩)}.

\textbf{Definition} (\texttt{preChain}). The pre-chain of Lemma 7.12(1), built inside \texttt{L.host}.

\textbf{Theorem} (\texttt{preChain\_allDominated}). Under the hypotheses displayed in its signature, \texttt{(preChain ht hc L hδ).AllDominatedIncrement}.

\textbf{Theorem} (\texttt{infra\_712\_recursion}). Successors by \texttt{infra\_712\_succ}, limits by \texttt{infra\_712\_limit}.

\textbf{Theorem} (\texttt{infra\_712\_existence\_at\_of\_products}). Under the hypotheses displayed in its signature, \texttt{infra\_712\_existence\_at P hμ A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/Lemma712Recursion.lean}{AEC/Section7/Lemma712Recursion.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The limit step of the common objects \texttt{N\_i}}{The limit step of the common objects N\_i}}\label{lean:AEC.Section7.infra_713s_wu_limit}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Lemma712Recursion} (sections/07-isolation.tex, lines 668--672).}\par\smallskip

- note: piece of \texttt{infra\_713s\_wu\_common}; general-scheme port of \texttt{infra\_712u\_packed\_limit} (with \texttt{infra\_712u\_factor\_continuous}). At a limit stage \texttt{k} of the two witnessing chains (continuous there, Definition 7.10 "A witnessing chain is a continuous chain"), a coherent system of common objects \texttt{N\_i} (\texttt{i < k}) receiving both chains compatibly has a union (Definition 5.2 chain unions) receiving both stages \texttt{M\_k}, \texttt{M'\_k}. The hypothesis that some cofinal set of at most \texttt{μ} earlier indices exists (\texttt{hcover the source N\_d}, \texttt{d} in the cofinal set.

\textbf{Theorem} (\texttt{infra\_713s\_wu\_inverse\_arrow}). A vertexwise bijective system arrow has a two-sided inverse arrow (any shape; copy of \texttt{infra\_82\_inverse\_arrow\_general}, which lives in Section 8).

\textbf{Theorem} (\texttt{infra\_713s\_wu\_step\_refl}). A witnessing chain's reflexive step is the identity (any scheme).

\textbf{Theorem} (\texttt{infra\_713s\_wu\_factor\_continuous}). \textbf{Arrows out of a continuous stage (any scheme).} If a stage \texttt{M\_k} of a witnessing chain is continuous (Definition 7.10), a coherent family of arrows \texttt{M\_\{φ i\} → Z} along a cofinal monotone \texttt{φ} into \texttt{k} factors through \texttt{M\_k}: the chain union of the earlier stages (Definition 5.2) maps onto \texttt{M\_k}, and its inverse (coherence) composed with the universal arrow gives the factor. Port of \texttt{infra\_712u\_factor\_continuous}.

\textbf{Theorem} (\texttt{infra\_713s\_wu\_limit}). Under the hypotheses displayed in its signature, \texttt{∃ (U : W.Object μ hμ) (l : ∀ i : Set.Iio k, SystemArrow K S (W.asSystem hμ (N i)) (W.asSystem hμ U)) (Gk : SystemArrow K S (W.asSystem hμ (C.stage k)) (W.asSystem hμ U)) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wu_limit.lean}{AEC/Section7/infra\_713s\_wu\_limit.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Packed states of the common-object recursion and their successor, limit and base steps}{Packed states of the common-object recursion and their successor, limit and base steps}}\label{lean:AEC.Section7.infra_713s_wu_packed}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Lemma712Recursion} (sections/07-isolation.tex, lines 668--672).}\par\smallskip

- note: piece of \texttt{infra\_713s\_wu\_recursion}; general-scheme port of the packed recursion of \texttt{Lemma712Common} (\texttt{infra\_712u\_State}, \texttt{\_succ\_R}, \texttt{\_trivial\_R}, \texttt{\_base\_R}, \texttt{\_stable\_R}, \texttt{\_cof\_R}, \texttt{\_nontriv\_card}). Level-\texttt{μ} objects of an arbitrary scheme have their own carriers, so a packed arrow is a function on the disjoint union of all level-\texttt{μ} occurrences (\texttt{infra\_713s\_wuU}) that agrees on the occurrences of its source with a permitted arrow; all laws are stated on the source occurrences only.

\textbf{Definition} (\texttt{infra\_713s\_wuU}). The disjoint union of the occurrences of all level-\texttt{μ} objects.

\textbf{Definition} (\texttt{infra\_713s\_wuIsArr}). \texttt{f} agrees on the occurrences of \texttt{X} with a permitted arrow \texttt{X → Y}.

\textbf{Definition} (\texttt{infra\_713s\_wuPack}). The packed form of an arrow (identity off its source).

\textbf{Theorem} (\texttt{infra\_713s\_wuPack\_apply}). Under the hypotheses displayed in its signature, \texttt{infra\_713s\_wuPack a ⟨X, o⟩ = ⟨Y, a.mapOcc o⟩}.

\textbf{Theorem} (\texttt{infra\_713s\_wuIsArr.of\_arrow}). Under the hypotheses displayed in its signature, \texttt{infra\_713s\_wuIsArr X Y (infra\_713s\_wuPack a)}.

\textbf{Definition} (\texttt{infra\_713s\_wuIsArr.arr}). The arrow underlying a packed arrow.

\textbf{Theorem} (\texttt{infra\_713s\_wuIsArr.arr\_perm}). Under the hypotheses displayed in its signature, \texttt{W.permitted (X := X) (Y := Y) h.arr}.

\textbf{Theorem} (\texttt{infra\_713s\_wuIsArr.arr\_apply}). Under the hypotheses displayed in its signature, \texttt{f ⟨X, o⟩ = ⟨Y, h.arr.mapOcc o⟩}.

\textbf{Theorem} (\texttt{infra\_713s\_wu\_occ\_inj}). Under the hypotheses displayed in its signature, \texttt{o = o'}.

\textbf{Theorem} (\texttt{infra\_713s\_wu\_arrow\_eq}). Under the hypotheses displayed in its signature, \texttt{a = b}.

\textbf{Theorem} (\texttt{infra\_713s\_wuIsArr.comp}). Under the hypotheses displayed in its signature, \texttt{infra\_713s\_wuIsArr X Z (g ∘ f)}.

\textbf{Theorem} (\texttt{infra\_713s\_wuIsArr.id}). Under the hypotheses displayed in its signature, \texttt{infra\_713s\_wuIsArr X X id}.

\textbf{Theorem} (\texttt{infra\_713s\_wu\_step\_mapOcc}). Under the hypotheses displayed in its signature, \texttt{(D.step hjk).mapOcc ((D.step hij).mapOcc o) = (D.step (hij.trans hjk)).mapOcc o}.

\textbf{Theorem} (\texttt{infra\_713s\_wu\_into\_mapOcc}). Under the hypotheses displayed in its signature, \texttt{(D.step h).mapOcc ((D.into i).mapOcc o) = (D.into j).mapOcc o}.

\textbf{Theorem} (\texttt{infra\_713s\_wu\_step\_self}). Under the hypotheses displayed in its signature, \texttt{(D.step h).mapOcc o = o}.

\textbf{Theorem} (\texttt{infra\_713s\_wu\_step\_inverse}). An onto step of a witnessing chain has a permitted inverse.

\textbf{Theorem} (\texttt{infra\_713s\_wu\_into\_inverse}). At a first stage the inclusion of \texttt{A} has a permitted inverse (\texttt{M\_0 = A}).

\textbf{Theorem} (\texttt{infra\_713s\_wu\_surj\_limit}). \textbf{Onto steps pass to limits} (continuity; port of \texttt{infra\_712u\_surj\_limit}).

\textbf{Theorem} (\texttt{infra\_713s\_wu\_nonsurj\_card}). Under the hypotheses displayed in its signature, \texttt{\#\{β : WithTop L₀.δ // ∃ k, ∃ h : β ⋖ k, ¬ Function.Surjective ((D.step h.le).onVertex v)\} ≤ μ}.

\textbf{Definition} (\texttt{infra\_713s\_wuSuccHyp}). The successor property of \texttt{infra\_713s\_wu\_succ} at one level.

\textbf{Definition} (\texttt{infra\_713s\_wuState}). A packed state: the common object with the packed arrows from both current stages.

\textbf{Definition} (\texttt{infra\_713s\_wuOK}). A state is valid at stage \texttt{k}: both arrows, agreeing on \texttt{A}, identifying the marks below \texttt{k} .

\textbf{Definition} (\texttt{infra\_713s\_wuSuccSpec}). Successor specification: a valid state at \texttt{k} with a transition from the old object compatible with the chain steps.

\textbf{Definition} (\texttt{infra\_713s\_wuTriv}). A trivial index: empty entry, both chains' steps onto.

\textbf{Definition} (\texttt{infra\_713s\_wuLimHyp}). Limit hypotheses on the earlier states and transitions.

\textbf{Definition} (\texttt{infra\_713s\_wuLimSpec}). Limit specification.

\textbf{Definition} (\texttt{infra\_713s\_wuStableAt}). The system is constant from \texttt{b} on (same object, identity transitions, onto steps).

\textbf{Theorem} (\texttt{infra\_713s\_wu\_succ\_R}). Under the hypotheses displayed in its signature, \texttt{∃ R, infra\_713s\_wuSuccSpec C C' e ei β k s R}.

\textbf{Theorem} (\texttt{infra\_713s\_wu\_trivial\_R}). \textbf{Trivial successor step, packed (any scheme).} Empty entry and onto steps: keep the state ("Retain the old common object throughout", ).

\textbf{Theorem} (\texttt{infra\_713s\_wu\_base\_R}). \textbf{The base state (any scheme).} \texttt{M\_0 = A} on both chains: the inverse inclusions.

\textbf{Theorem} (\texttt{infra\_713s\_wu\_limit\_finish}). \textbf{Validity at a limit (any scheme).}

\textbf{Theorem} (\texttt{infra\_713s\_wu\_cof\_R}). Under the hypotheses displayed in its signature, \texttt{∃ R, infra\_713s\_wuLimSpec C C' e ei k cf mf R}.

\textbf{Theorem} (\texttt{infra\_713s\_wu\_stable\_side}). One side of the stable limit: the function on \texttt{M\_κ} is the one on \texttt{M\_\{φ b\}} after the inverse of the onto step \texttt{φ b → κ}.

\textbf{Theorem} (\texttt{infra\_713s\_wu\_stable\_R}). The system is constant from \texttt{b} on: keep \texttt{N\_b} ("Retain the old common object throughout", ).

\textbf{Theorem} (\texttt{infra\_713s\_wu\_nontriv\_card}). \textbf{Few nontrivial indices (any scheme).}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wu_packed.lean}{AEC/Section7/infra\_713s\_wu\_packed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The recursion of the common objects \texttt{N\_i} along \texttt{j ≤ δ} and the final common ambient}{The recursion of the common objects N\_i along j delta and the final common ambient}}\label{lean:AEC.Section7.infra_713s_wu_recursion}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.Lemma712Recursion} (sections/07-isolation.tex, lines 668--672).}\par\smallskip

- note: piece of \texttt{infra\_713s\_wu\_short} and \texttt{infra\_713s\_wu\_long}; general-scheme port of \texttt{infra\_712u\_good2} (which subsumes \texttt{infra\_712u\_good}): the \texttt{ChainEngine} recursion with the successor operator \texttt{infra\_713s\_wu\_succ\_R} (kept state \texttt{infra\_713s\_wu\_trivial\_R} at trivial indices) and the limit operator \texttt{infra\_713s\_wu\_stable\_R} / \texttt{infra\_713s\_wu\_cof\_R}. Any length of chain: a list of total size \texttt{< µ} has at most \texttt{µ} nontrivial indices (\texttt{infra\_713s\_wu\_nontriv\_card}).

\textbf{Theorem} (\texttt{infra\_713s\_wu\_succ\_unique}). Under the hypotheses displayed in its signature, \texttt{k₁ = k₂}.

\textbf{Definition} (\texttt{infra\_713s\_wu\_sop}). Successor operator: keep the state at trivial indices, else the free-lift step.

\textbf{Theorem} (\texttt{infra\_713s\_wu\_sop\_spec}). Under the hypotheses displayed in its signature, \texttt{infra\_713s\_wuSuccSpec C C' e ei β k s (infra\_713s\_wu\_sop C C' e ei Hs hap hW hsz hone β s) ∧ (infra\_713s\_wuTriv C C' e β → (infra\_713s\_wu\_sop C C' e ei Hs hap hW hsz …}.

\textbf{Definition} (\texttt{infra\_713s\_wu\_lop}). Limit operator: keep the state at stable limits, else a small cofinal union.

\textbf{Theorem} (\texttt{infra\_713s\_wu\_base\_all}). Under the hypotheses displayed in its signature, \texttt{∃ s, ∀ k, IsMin k → infra\_713s\_wuOK C C' e ei k s}.

\textbf{Definition} (\texttt{infra\_713s\_wu\_s0}). Base state.

\textbf{Definition} (\texttt{infra\_713s\_wuO}). The recursion's stage.

\textbf{Definition} (\texttt{infra\_713s\_wuMp}). The recursion's transitions.

\textbf{Theorem} (\texttt{infra\_713s\_wuMp\_self}). Under the hypotheses displayed in its signature, \texttt{infra\_713s\_wuMp C C' e ei Hs hap hW hsz hone k k = id}.

\textbf{Definition} (\texttt{infra\_713s\_wuGood}). Validity of the recursion up to stage \texttt{k}, with constancy along trivial stretches.

\textbf{Theorem} (\texttt{infra\_713s\_wu\_good}). \textbf{The recursion is valid at every stage.}

\textbf{Theorem} (\texttt{infra\_713s\_wu\_recursion}). The recursion of \texttt{infra\_713s\_wu\_good} at the last stage \texttt{⊤}: "The final common ambient identifies every mark" .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wu_recursion.lean}{AEC/Section7/infra\_713s\_wu\_recursion.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 672--674 --- proof of Lemma 7.12}
Only bounded individual marginal types were used in a single
step, which proves the stated version for bounded individual tuples
as well.
\end{sourcequote}

\subsubsection{\texorpdfstring{Lemma 7.11 on a pre-chain: the induction over the stages}{Lemma 7.11 on a pre-chain: the induction over the stages}}\label{lean:AEC.Section7.infra_713s_wf_claim}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 678--679 --- Theorem 7.13}
\textbf{Theorem 7.13}.\enspace Let $b=(b_i)_{i<\delta}$ be a bounded product-independent list of
finite tuples over $X$ at a sufficiently closed eligible level.
\end{sourcequote}

- note: piece of \texttt{infra\_713s\_wt\_free}; general-scheme counterpart of \texttt{claim\_all} / \texttt{infra\_711\_at\_level}, from \texttt{infra\_713s\_wf\_first}, \texttt{infra\_713s\_wf\_succ}, \texttt{infra\_713s\_wf\_limit} by well-founded induction.

\textbf{Theorem} (\texttt{infra\_713s\_wf\_claim}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (X : W.Object μ hμ) (L : TupleList W hμ X) [LinearOrder L.δ] [L.FiniteEach] [WellFoundedLT L.δ] (C : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wf_claim.lean}{AEC/Section7/infra\_713s\_wf\_claim.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Products in the list: each entry has the tied product with every finite selection of earlier entries}{Products in the list: each entry has the tied product with every finite selection of earlier entries}}\label{lean:AEC.Section7.infra_713s_wp_list}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_713s_wf_claim} (sections/07-isolation.tex, lines 678--679).}\par\smallskip

- note: piece of \texttt{infra\_713s\_wf\_products}; general-scheme counterpart of \texttt{infra\_712\_products\_L} (Definition 7.10 regrouped as \texttt{bᵢ ⊗ (selection)}: level copies \texttt{infra\_712\_finiteProduct\_toLevel}, Proposition 6.12 symmetry/permutation).

\textbf{Definition} (\texttt{General.consJoint}). The joint \texttt{bᵢ ⌢ (b\_\{ix 0\}, …)} of a list entry and a selection, in the list's ambient (any scheme; the single-model \texttt{TupleList.consJoint} is its \texttt{oneVertexShape} instance).

\textbf{Theorem} (\texttt{infra\_713s\_sg\_congr\_left}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType t1 t2 f' g}.

\textbf{Theorem} (\texttt{infra\_713s\_gtrans}). Two Galois identifications through a level-\texttt{μ} middle compose (same-level transitivity \texttt{infra\_79s\_galois\_trans}; general form of \texttt{infra\_712\_gtrans}).

\textbf{Theorem} (\texttt{infra\_713s\_wp\_list}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (X : W.Object μ hμ) (L : TupleList W hμ X) [LinearOrder L.δ] [L.FiniteEach] [WellFoundedLT L.δ], …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wp_list.lean}{AEC/Section7/infra\_713s\_wp\_list.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The products of a mark with finite selections of earlier marks, from product independence}{The products of a mark with finite selections of earlier marks, from product independence}}\label{lean:AEC.Section7.infra_713s_wf_products}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_713s_wf_claim} (sections/07-isolation.tex, lines 678--679).}\par\smallskip

- note: piece of \texttt{infra\_713s\_wf\_step}; general-scheme counterpart of \texttt{infra\_712\_products} (Lemma712Products.lean: level copies of the partial products, Proposition 6.12 symmetry/associativity).

\textbf{Theorem} (\texttt{infra\_713s\_wf\_products}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (X : W.Object μ hμ) (L : TupleList W hμ X) [LinearOrder L.δ] [L.FiniteEach] [WellFoundedLT L.δ], …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wf_products.lean}{AEC/Section7/infra\_713s\_wf\_products.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 7.11, successor: the finite product rules for the tuple (x, b\_i)}{Lemma 7.11, successor: the finite product rules for the tuple (x, b\_i)}}\label{lean:AEC.Section7.infra_713s_wf_sc_pair}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_713s_wf_claim} (sections/07-isolation.tex, lines 678--679).}\par\smallskip

- note: piece of \texttt{infra\_713s\_wf\_sc\_prod}; general-scheme counterpart of \texttt{infra\_711\_succ\_pair} (level-joint Proposition 6.12 symmetry/associativity: \texttt{infra\_612s\_symm}, \texttt{infra\_612s\_assoc}).

\textbf{Definition} (\texttt{infra\_713s\_pairUp}). The pair \texttt{(x, bᵢ)} as a tuple over \texttt{M\_δ} hosted with \texttt{x} (counterpart of \texttt{infra\_711\_pairUp}).

\textbf{Theorem} (\texttt{infra\_713s\_product\_exists\_level}). A tied product with a level-\texttt{μ} joint exists for a level first factor (any scheme; port of \texttt{infra\_711\_product\_exists\_level}, via Theorem 6.10 \texttt{infra\_610s\_exist}).

\textbf{Theorem} (\texttt{infra\_713s\_normalize}). Normalize a Galois identification so that the first side carries the identity.

\textbf{Theorem} (\texttt{infra\_713s\_trans\_base}). Same-level transitivity in the shape of \texttt{infra\_612\_galois\_trans\_cross\_level\_of\_base\_end}.

\textbf{Theorem} (\texttt{infra\_713s\_wf\_sc\_pair}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (X : W.Object μ hμ) (L : TupleList W hμ X) [LinearOrder L.δ] [L.FiniteEach] [WellFoundedLT L.δ] (C : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wf_sc_pair.lean}{AEC/Section7/infra\_713s\_wf\_sc\_pair.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Freeness of the marks: in an all-dominated pre-chain of a product-independent list each mark is free over its …}{Freeness of the marks: in an all-dominated pre-chain of a product-independent list each mark is free over its ...}}\label{lean:AEC.Section7.infra_713s_wt_free}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_713s_wf_claim} (sections/07-isolation.tex, lines 678--679).}\par\smallskip

- note: piece of \texttt{infra\_713s\_witness} (Lemma 7.12(1), arbitrary scheme); general-scheme counterpart of \texttt{infra\_712\_free\_marks\_statement} (Lemma 7.11 for the truncated chain, with the products from product independence).

\textbf{Theorem} (\texttt{infra\_713s\_wt\_free}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (X : W.Object μ hμ) (L : TupleList W hμ X) [LinearOrder L.δ] [L.FiniteEach] [WellFoundedLT L.δ], …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wt_free.lean}{AEC/Section7/infra\_713s\_wt\_free.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 7.11, first stage: the claim at the first stage M\_0 = A}{Lemma 7.11, first stage: the claim at the first stage M\_0 = A}}\label{lean:AEC.Section7.infra_713s_wf_first}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 681--683 --- Theorem 7.13}
(1)\enspace Its whole type is determined by the product data on finite
sublists. Its free lift is product-independent and is the unique
whole type with the lifted finite data.
\end{sourcequote}

- note: piece of \texttt{infra\_713s\_wf\_claim}; general-scheme counterpart of \texttt{claim\_first} (\texttt{infra\_711\_tiedFree\_of\_bijective}).

\textbf{Theorem} (\texttt{infra\_713s\_tiedFree\_of\_bijective}). \textbf{Tied freeness along a vertexwise bijective arrow (any scheme).} Port of \texttt{infra\_711\_tiedFree\_of\_bijective}: read the query through the inverse of the arrow.

\textbf{Theorem} (\texttt{infra\_713s\_wf\_first}). Under the hypotheses displayed in its signature, \texttt{C.Claim j}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wf_first.lean}{AEC/Section7/infra\_713s\_wf\_first.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 7.11, successor: free base change of the product x ⊗ b\_i from A to M\_i}{Lemma 7.11, successor: free base change of the product x b\_i from A to M\_i}}\label{lean:AEC.Section7.infra_713s_wf_sc_bc}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_713s_wf_first} (sections/07-isolation.tex, lines 681--683).}\par\smallskip

- note: piece of \texttt{infra\_713s\_wf\_sc\_prod}; general-scheme counterpart of \texttt{infra\_711\_succ\_base\_change} (\texttt{infra\_612s\_base\_change}). Proposition 6.12 base change \texttt{infra\_612s\_base\_change} (joints taken as their own copies); \texttt{infra\_711\_tiedFree\_base\_equiv} is \texttt{infra\_79s\_tiedFreeMixed\_left\_congr}.

\textbf{Theorem} (\texttt{infra\_713s\_isProductTied\_incl\_congr}). Products are insensitive to a propositional change of the two inclusions (any scheme; port of \texttt{infra\_711\_isProductTied\_incl\_congr}).

\textbf{Theorem} (\texttt{infra\_713s\_wf\_sc\_bc}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (X : W.Object μ hμ) (L : TupleList W hμ X) [LinearOrder L.δ] [L.FiniteEach] [WellFoundedLT L.δ] (C : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wf_sc_bc.lean}{AEC/Section7/infra\_713s\_wf\_sc\_bc.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 7.11, successor stage: x and b\_i still have product over M\_i}{Lemma 7.11, successor stage: x and b\_i still have product over M\_i}}\label{lean:AEC.Section7.infra_713s_wf_sc_prod}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_713s_wf_first} (sections/07-isolation.tex, lines 681--683).}\par\smallskip

- note: piece of \texttt{infra\_713s\_wf\_succ}; general-scheme counterpart of \texttt{infra\_711\_succ\_product} (\texttt{infra\_711\_succ\_pair}, \texttt{infra\_711\_succ\_base\_change}). The freeness of \texttt{b\_i} over \texttt{M\_i} (a field of a witnessing chain, line 3053) is the hypothesis \texttt{C.FreeAt i0}.

\textbf{Theorem} (\texttt{infra\_713s\_wf\_sc\_prod}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (X : W.Object μ hμ) (L : TupleList W hμ X) [LinearOrder L.δ] [L.FiniteEach] [WellFoundedLT L.δ] (C : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wf_sc_prod.lean}{AEC/Section7/infra\_713s\_wf\_sc\_prod.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 7.11, successor stage: Proposition 7.5 on the all-dominated increment, then transitivity}{Lemma 7.11, successor stage: Proposition 7.5 on the all-dominated increment, then transitivity}}\label{lean:AEC.Section7.infra_713s_wf_succ}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_713s_wf_first} (sections/07-isolation.tex, lines 681--683).}\par\smallskip

- note: piece of \texttt{infra\_713s\_wf\_claim}; general-scheme counterpart of \texttt{infra\_711\_successor\_of\_product}: \texttt{infra\_713s\_wf\_sc\_prod}, \texttt{general\_proposition\_7\_5\_scheme\_product\_free}, \texttt{infra\_613s\_trans}.

\textbf{Theorem} (\texttt{infra\_713s\_wf\_succ}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (X : W.Object μ hμ) (L : TupleList W hμ X) [LinearOrder L.δ] [L.FiniteEach] [WellFoundedLT L.δ] (C : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wf_succ.lean}{AEC/Section7/infra\_713s\_wf\_succ.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 684--685 --- Theorem 7.13}
(2)\enspace The marked marginal $\tp(b/X)$ satisfies
Definition~7.7.
\end{sourcequote}

\subsubsection{\texorpdfstring{Theorem 7.13 for an arbitrary working scheme}{Theorem 7.13 for an arbitrary working scheme}}\label{lean:AEC.Section7.GeneralTheorem713Scheme}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 686--687 --- Theorem 7.13}
(3)\enspace There is an all-dominated object over $X+b$, and it embeds
over these data into an actual ambient containing the given list.
\end{sourcequote}

Paper : "Theorem 7.13. Let b = (b\_i)\_\{i < δ\} be a bounded product-independent list of finite tuples over X at a sufficiently closed eligible level. 1. Its whole type is determined by the product data on finite sublists. Its free lift is product-independent and is the unique whole type with the lifted finite data. 2. The marked marginal tp(b/X) satisfies Definition 7.7. 3. There is an all-dominated object over X + b, and it embeds over these data into an actual ambient containing the given list."

Section 7 is stated for an arbitrary working scheme . \texttt{general\_theorem\_7\_13} is the Path-A packaging (\texttt{oneVertexShape}, \texttt{W = Cl.P.scheme the source infra\_713s\_unique}: Lemma 7.12 witnesses identify the whole types; \textasteriskcentered{} \texttt{infra\_713s\_lift}: Proposition 6.12 for the finite projections of the free lift, then witnessed uniqueness at the receiving base; \textasteriskcentered{} \texttt{infra\_713s\_continuity}: Definition 7.7 from the finite data and the first assertion;

\textbf{Theorem} (\texttt{general\_theorem\_7\_13\_scheme}). At the levels of an eligible subclass \texttt{T} of the Convention 5.3 class \texttt{T5}, a bounded product-independent well-ordered list \texttt{L} of finite tuples over \texttt{X}: (1a) has its whole type determined by the finite product data; (1b) its tied free lift is product-independent and the unique whole type with the lifted finite data; (2) its whole type satisfies Definition 7.7; (3) has an all-dominated realization \texttt{Y} over \texttt{X + b}, which embeds over these data into the host of \texttt{L}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/GeneralTheorem713Scheme.lean}{AEC/Section7/GeneralTheorem713Scheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Theorem 7.13, clause (1a) for lists of length at most the level (cycle 90)}{Theorem 7.13, clause (1a) for lists of length at most the level (cycle 90)}}\label{lean:AEC.Section7.Theorem713}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.GeneralTheorem713Scheme} (sections/07-isolation.tex, lines 686--687).}\par\smallskip

\texttt{infra\_713\_unique\_short}: at the 7.12 levels, a well-ordered product-independent list of finite tuples with \texttt{|δ| ≤ μ} and total length \texttt{≤ μ} has its whole type determined by its marginals among product-independent lists of finite tuples (any index bijection; the order is transported). Lemma 7.12 (1) supplies witnessing chains for both lists, Lemma 7.12 (2) identifies the wholes.

\textbf{Theorem} (\texttt{infra\_713\_unique\_short}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType L.whole L'.whole (Equiv.sigmaCongr e ei) (Equiv.refl \_)}.

\textbf{Definition} (\texttt{TupleList.nonemptyPart}). The sublist of nonempty entries.

\textbf{Instance} (\texttt{TupleList.nonemptyPart\_finiteEach}). The canonical instance \texttt{L.nonemptyPart.FiniteEach}.

\textbf{Instance} (\texttt{TupleList.nonemptyPart\_linearOrder}). The canonical instance \texttt{LinearOrder L.nonemptyPart.δ}.

\textbf{Instance} (\texttt{TupleList.nonemptyPart\_wellFoundedLT}). The canonical instance \texttt{WellFoundedLT L.nonemptyPart.δ}.

\textbf{Definition} (\texttt{TupleList.nonemptyEquiv}). The whole list re-indexed by its nonempty entries.

\textbf{Theorem} (\texttt{TupleList.nonemptyPart\_card\_le}). Under the hypotheses displayed in its signature, \texttt{\#L.nonemptyPart.δ ≤ \#(Σ i, L.indexAt i)}.

\textbf{Theorem} (\texttt{TupleList.nonemptyPart\_productIndependent}). Under the hypotheses displayed in its signature, \texttt{ProductIndependentTied L.nonemptyPart}.

\textbf{Theorem} (\texttt{TupleList.sameGalois\_of\_nonemptyPart\_left}). Transport of \texttt{SameGaloisType} from the nonempty part to the whole list (left side).

\textbf{Theorem} (\texttt{TupleList.sameGalois\_of\_nonemptyPart\_right}). Transport of \texttt{SameGaloisType} from the nonempty part to the whole list (right side).

\textbf{Theorem} (\texttt{infra\_713\_unique}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType L.whole L'.whole (Equiv.sigmaCongr e ei) (Equiv.refl \_)}.

\textbf{Definition} (\texttt{SatisfiesContinuityTied}). Suppose \texttt{X₀ ≤ X₁ ≤ ⋯ (i < δ)} is a continuous chain at that level, its union is an object at that level, and a fixed realization \texttt{b} in a coupled extension satisfies \texttt{tp(b/Xᵢ) = tp(b/X₀)\textasciicircum{}fr\_\{Xᵢ\}} (\texttt{i < δ}). Then the same equality holds over the union. Theorem 7.13 (2) (\texttt{infra\_713\_continuity}) supplies it with \texttt{T = infra\_712\_levels P}.

\textbf{Definition} (\texttt{infra\_713\_lift\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{infra\_713\_lift\_pi\_statement}). They are therefore the required products of the lifted marginal types."

\textbf{Definition} (\texttt{infra\_713\_lift\_det\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_713\_lift\_of\_parts}). Under the hypotheses displayed in its signature, \texttt{infra\_713\_lift\_statement P}.

\textbf{Definition} (\texttt{infra\_713\_continuity\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{infra\_713\_realize\_statement}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_713\_pi\_core}). Under the hypotheses displayed in its signature, \texttt{IsFiniteProductTied n qs qJ ((Equiv.sigmaCongrRight es).symm.trans eJ)}.

\textbf{Theorem} (\texttt{infra\_713\_lift\_pi\_permitted}). Under the hypotheses displayed in its signature, \texttt{∃ (joint : TupleOver K oneVertexShape P.scheme hμ B) (E : (Σ s, ((q.reindex (fun a : L.indexAt (ix s) => eq ⟨ix s, a⟩))).idx) ≃ joint.idx), IsFiniteProductTied n (fun s …}.

\textbf{Theorem} (\texttt{infra\_713\_lift\_det\_permitted}). The coordinates of \texttt{q} and of \texttt{q'} form lists over \texttt{B} indexed like \texttt{L}; the first is PI by \texttt{infra\_713\_lift\_pi\_permitted}, the second by \texttt{infra\_713\_pi\_core} (its finite projections have the types of those of \texttt{q}, hence are tied free lifts too, \texttt{infra\_79\_tiedFreeMixed\_right\_congr}); 7.13(1a) at \texttt{B} (\texttt{infra\_713\_unique}) gives equal whole types.

\textbf{Theorem} (\texttt{infra\_713\_tiedFree\_of\_finite}). Under the hypotheses displayed in its signature, \texttt{IsTiedFree f L.whole b eb}.

\textbf{Theorem} (\texttt{infra\_713\_tiedFree\_restrict\_restrict}). Tied freeness from \texttt{q ↾ h} transfers to \texttt{(q ↾ f) ↾ g} when \texttt{g ≫ f = h}.

\textbf{Theorem} (\texttt{infra\_713\_finite\_continuity\_level}). Under the hypotheses displayed in its signature, \texttt{IsTiedFree (C.toUnion 0 C.hlim.1) (p.restrict (C.toUnion 0 C.hlim.1) (C.toUnion\_arrow 0 C.hlim.1)) p (Equiv.refl \_)}.

\textbf{Theorem} (\texttt{infra\_713\_continuity\_same\_level}). Proof: the coordinates of \texttt{b ↾ X₀} form a PI list over \texttt{X₀} (\texttt{infra\_713\_lift\_pi\_permitted}); finite subtuples of \texttt{b} are tied free from \texttt{X₀} (\texttt{infra\_713\_finite\_continuity\_level}, stage hypotheses projected by \texttt{infra\_713\_tiedFree\_reindex}); conclude by \texttt{infra\_713\_tiedFree\_of\_finite}.

\textbf{Theorem} (\texttt{infra\_713\_lift\_pi}). Under the hypotheses displayed in its signature, \texttt{infra\_713\_lift\_pi\_statement P}.

\textbf{Theorem} (\texttt{infra\_713\_lift\_det}). Under the hypotheses displayed in its signature, \texttt{infra\_713\_lift\_det\_statement P}.

\textbf{Theorem} (\texttt{infra\_713\_lift}). Under the hypotheses displayed in its signature, \texttt{infra\_713\_lift\_statement P}.

\textbf{Definition} (\texttt{infra\_713\_continuity\_up\_statement}). Same body as \texttt{SatisfiesContinuityTied} with \texttt{T := infra\_712\_levels P} and \texttt{μ < μ'}.

\textbf{Theorem} (\texttt{infra\_713\_tied\_move\_mixed}). Under the hypotheses displayed in its signature, \texttt{∃ (seq : ApproximationSequence p) (Y0 : β → Occurrence K oneVertexShape (P.scheme.asSystem hμ A)), seq.τ + ℵ₀ < \#(seq.κIndex) ∧ \#β ≤ seq.τ ∧ \#β < μ ∧ …}.

\textbf{Theorem} (\texttt{infra\_713\_tiedFree\_reindex\_mixed}). Same proof, with \texttt{infra\_78\_tied\_free\_lift\_mixed}, \texttt{infra\_713\_tied\_move\_mixed}, and the differing test at the receiving level \texttt{μ'}.

\textbf{Theorem} (\texttt{infra\_713\_tiedFreeMixed\_base\_sameGalois}). Under the hypotheses displayed in its signature, \texttt{IsTiedFreeMixed f p' r (e.trans er)}.

\textbf{Definition} (\texttt{infra\_713\_lift\_pi\_mixed\_statement}). Same-level form: \texttt{infra\_713\_lift\_pi\_permitted}.

\textbf{Theorem} (\texttt{infra\_713\_lift\_pi\_mixed}). Under the hypotheses displayed in its signature, \texttt{infra\_713\_lift\_pi\_mixed\_statement P}.

\textbf{Theorem} (\texttt{infra\_713\_continuity\_up\_of\_pi\_mixed}). Under the hypotheses displayed in its signature, \texttt{infra\_713\_continuity\_up\_statement P}.

\textbf{Theorem} (\texttt{infra\_713\_continuity\_up}). Under the hypotheses displayed in its signature, \texttt{infra\_713\_continuity\_up\_statement P}.

\textbf{Theorem} (\texttt{infra\_713\_continuity}). Under the hypotheses displayed in its signature, \texttt{infra\_713\_continuity\_statement P}.

\textbf{Theorem} (\texttt{infra\_713\_realize\_finite}). Under the hypotheses displayed in its signature, \texttt{∃ (Y : P.scheme.Object μ hμ) (f : SystemArrow K oneVertexShape (P.scheme.asSystem hμ X) (P.scheme.asSystem hμ Y)) (b : L.whole.idx → Occurrence K oneVertexShape …}.

\textbf{Definition} (\texttt{infra\_79\_general\_statement}). An all-dominated realization embeds over X, b into any actual ambient containing a realization of that type". Stated at the 7.12 levels, same-level ambient (the form Theorem 7.13 (3) consumes).

\textbf{Theorem} (\texttt{infra\_713\_realize\_of\_general}). Under the hypotheses displayed in its signature, \texttt{infra\_713\_realize\_statement P}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/Theorem713.lean}{AEC/Section7/Theorem713.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The pre-chain: a tied witnessing chain without its freeness field}{The pre-chain: a tied witnessing chain without its freeness field}}\label{lean:AEC.Section7.infra_713s_wt_defs}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.GeneralTheorem713Scheme} (sections/07-isolation.tex, lines 686--687).}\par\smallskip

- note: piece of \texttt{infra\_713s\_witness} (Lemma 7.12(1), arbitrary scheme); general-scheme counterpart of \texttt{TiedListPreChain} (Lemma712Existence.lean). Definitions only.

\textbf{Structure} (\texttt{TiedListPreChain}). A tied list witnessing chain without its freeness field (Definition 7.10 minus \texttt{tp(bᵢ/Mᵢ) = tp(bᵢ/A)\textasciicircum{}fr}).

\textbf{Definition} (\texttt{AllDominatedIncrement}). All-dominated increments (Definition 7.10).

\textbf{Definition} (\texttt{FreeAt}). The freeness field of Definition 7.10 at \texttt{i}: \texttt{tp(bᵢ/Mᵢ) = tp(bᵢ/A)\textasciicircum{}fr\_\{Mᵢ\}} (tied).

\textbf{Definition} (\texttt{toChain}). A pre-chain whose marks are free is a tied witnessing chain.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wt_defs.lean}{AEC/Section7/infra\_713s\_wt\_defs.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The successor step: an all-dominated realization over the stage and the next mark, embedded into the ambient}{The successor step: an all-dominated realization over the stage and the next mark, embedded into the ambient}}\label{lean:AEC.Section7.infra_713s_wt_succ}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.GeneralTheorem713Scheme} (sections/07-isolation.tex, lines 686--687).}\par\smallskip

- note: piece of \texttt{infra\_713s\_witness} (Lemma 7.12(1), arbitrary scheme); general-scheme counterpart of \texttt{infra\_712\_succ}.

\textbf{Theorem} (\texttt{infra\_713s\_wt\_succ}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (X N : W.Object μ hμ) (g : SystemArrow K S (W.asSystem hμ X) (W.asSystem hμ N)) (hg : W.permitted (X := …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wt_succ.lean}{AEC/Section7/infra\_713s\_wt\_succ.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The pre-chain recursion: an all-dominated-increment pre-chain inside a common ambient with the list}{The pre-chain recursion: an all-dominated-increment pre-chain inside a common ambient with the list}}\label{lean:AEC.Section7.infra_713s_wt_prechain}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.GeneralTheorem713Scheme} (sections/07-isolation.tex, lines 686--687).}\par\smallskip

- note: piece of \texttt{infra\_713s\_witness} (Lemma 7.12(1), arbitrary scheme); general-scheme counterpart of \texttt{infra\_712\_prechain\_statement}. Stages are objects over the ambient \texttt{L.host} (\texttt{General.WtRec.Over}: an object with a permitted arrow into the host — the scheme counterpart of the single-model \texttt{StrongSub}, whose subsets are replaced by arrows; maps between stages are the unique factorizations, so composition laws follow from injectivity). \texttt{top = L.host}, \texttt{listToTop = id}.

\textbf{Definition} (\texttt{Over}). A stage over the ambient \texttt{N}: an object of the level with a permitted arrow into \texttt{N} (scheme counterpart of the single-model \texttt{Infra712Rec.StrongSub}).

\textbf{Definition} (\texttt{Le}). \texttt{s} sits in \texttt{t} over \texttt{N}: a permitted arrow \texttt{s → t} commuting with the maps into \texttt{N}.

\textbf{Theorem} (\texttt{arrow\_eq}). Maps into a stage are determined by their composite into \texttt{N} (vertex maps are embeddings).

\textbf{Theorem} (\texttt{comp\_refl\_left}). Under the hypotheses displayed in its signature, \texttt{SystemArrow.comp (SystemArrow.refl X) g = g}.

\textbf{Theorem} (\texttt{comp\_assoc'}). Under the hypotheses displayed in its signature, \texttt{SystemArrow.comp (SystemArrow.comp f g) h = SystemArrow.comp f (SystemArrow.comp g h)}.

\textbf{Theorem} (\texttt{le\_refl'}). Under the hypotheses displayed in its signature, \texttt{Le s s}.

\textbf{Theorem} (\texttt{le\_trans'}). Under the hypotheses displayed in its signature, \texttt{Le s t → Le t r → Le s r}.

\textbf{Definition} (\texttt{lmap}). The (unique) factorization witnessing \texttt{Le s t}.

\textbf{Theorem} (\texttt{lmap\_arrow}). Under the hypotheses displayed in its signature, \texttt{W.permitted (X := s.1) (Y := t.1) (lmap h)}.

\textbf{Theorem} (\texttt{lmap\_spec}). Under the hypotheses displayed in its signature, \texttt{SystemArrow.comp (lmap h) t.2.1 = s.2.1}.

\textbf{Theorem} (\texttt{lmap\_trans}). Under the hypotheses displayed in its signature, \texttt{SystemArrow.comp (lmap h1) (lmap h2) = lmap h3}.

\textbf{Structure} (\texttt{LimOut}). The output of one limit step (\texttt{infra\_713s\_wt\_limit}).

\textbf{Theorem} (\texttt{limOut\_nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty (LimOut cf hch)}.

\textbf{Definition} (\texttt{limOutOf}). The chosen limit output.

\textbf{Definition} (\texttt{limStage}). The limit stage: the coherent union over \texttt{N} (default \texttt{s0} off valid chains).

\textbf{Theorem} (\texttt{limStage\_eq}). Under the hypotheses displayed in its signature, \texttt{limStage hW s0 k cf = ⟨(limOutOf hW k cf hne hch).U, (limOutOf hW k cf hne hch).h, (limOutOf hW k cf hne hch).hh⟩}.

\textbf{Theorem} (\texttt{lim\_le}). Under the hypotheses displayed in its signature, \texttt{Le (cf j) (limStage hW s0 k cf)}.

\textbf{Theorem} (\texttt{lim\_cover}). Under the hypotheses displayed in its signature, \texttt{∃ i y, ∀ f : SystemArrow K S (W.asSystem hμ (cf i).1) (W.asSystem hμ t.1), SystemArrow.comp f t.2.1 = (cf i).2.1 → f.onVertex v y = x}.

\textbf{Theorem} (\texttt{bij\_of\_eq}). Same-object maps over \texttt{N} that factor the base map are vertexwise bijective.

\textbf{Structure} (\texttt{SuccOut}). The output of one successor step (\texttt{infra\_713s\_wt\_succ}).

\textbf{Theorem} (\texttt{succOut\_nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty (SuccOut L s i)}.

\textbf{Definition} (\texttt{succOut}). The chosen successor output.

\textbf{Definition} (\texttt{succStage}). The successor stage.

\textbf{Theorem} (\texttt{le\_succ}). Under the hypotheses displayed in its signature, \texttt{Le s (succStage L hS s i)}.

\textbf{Theorem} (\texttt{succ\_dom}). Under the hypotheses displayed in its signature, \texttt{AllDominated f hf (L.indexAt i) b}.

\textbf{Theorem} (\texttt{succ\_val}). Under the hypotheses displayed in its signature, \texttt{∃ o, t.2.1.mapOcc o = L.val i a}.

\textbf{Definition} (\texttt{s0}). The first stage \texttt{M₀ = A}, inside the host by the list's inclusion.

\textbf{Definition} (\texttt{sopF}). Successor operator: at \texttt{i} adjoin \texttt{bᵢ} (\texttt{⊤} has no successor; identity).

\textbf{Definition} (\texttt{lopF}). Limit operator: the coherent union.

\textbf{Definition} (\texttt{c}). The stages of the recursion.

\textbf{Theorem} (\texttt{sop\_coe}). Under the hypotheses displayed in its signature, \texttt{(sopF L hS (i : WithTop L.δ) s).1 = succStage L hS s i}.

\textbf{Theorem} (\texttt{c\_le}). Under the hypotheses displayed in its signature, \texttt{∀ i k, i ≤ k → Le (c hW L hS i) (c hW L hS k)}.

\textbf{Theorem} (\texttt{c\_min}). Under the hypotheses displayed in its signature, \texttt{c hW L hS j = s0 L}.

\textbf{Theorem} (\texttt{s0\_le}). Under the hypotheses displayed in its signature, \texttt{Le (s0 L) (c hW L hS j)}.

\textbf{Theorem} (\texttt{c\_succ}). Under the hypotheses displayed in its signature, \texttt{c hW L hS j = succStage L hS (c hW L hS i) i}.

\textbf{Theorem} (\texttt{val\_mem}). Under the hypotheses displayed in its signature, \texttt{∃ o, (c hW L hS j).2.1.mapOcc o = L.val i a}.

\textbf{Definition} (\texttt{preChain}). \textbf{The pre-chain.}

\textbf{Theorem} (\texttt{preChain\_allDominated}). Under the hypotheses displayed in its signature, \texttt{(preChain hW L hS).AllDominatedIncrement}.

\textbf{Theorem} (\texttt{infra\_713s\_wt\_prechain}). Port of \texttt{infra\_712\_recursion} (Lemma712Recursion.lean): well-founded recursion along \texttt{WithTop L.δ} (\texttt{infra\_78\_coherent\_chain\_engine}), successors by \texttt{infra\_713s\_wt\_succ}, limits by \texttt{infra\_713s\_wt\_limit} .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wt_prechain.lean}{AEC/Section7/infra\_713s\_wt\_prechain.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Finite (injective) projections of tied free lifts (cycle 92)}{Finite (injective) projections of tied free lifts (cycle 92)}}\label{lean:AEC.Section7.TiedFreeProject}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 692--698 --- proof of Theorem 7.13}
\emph{Proof.}\enspace Lemma~7.12 supplies witnesses for any actual
list with the specified finite products and identifies their whole
types. The finite projections of a free lift are the free lifts of
the finite projections, by Proposition~6.12. They are
therefore the required products of the lifted marginal types.
Applying witnessed uniqueness at the receiving base proves the
first assertion, including its mixed-level interpretation.
\end{sourcequote}

Proof: let \texttt{r} be a tied free lift of \texttt{p ∘ ρ} (\texttt{infra\_610\_tied\_free\_lift}). If \texttt{r} and the projection differed, a bounded test \texttt{Y ⊆ B} would separate them (\texttt{infra\_73\_differing\_test}). \texttt{infra\_73\_tied\_move} answers \texttt{Y} by a long approximation sequence of the \emph{full} \texttt{p} with a move \texttt{Y₀}; its restriction along \texttt{ρ} is an approximation sequence of \texttt{p ∘ ρ} (\texttt{ApproximationSequence.subtuple\_uniform}) on which \texttt{Y₀} is still a move. Tied freeness of \texttt{qB} (full sequence, restricted along the injective \texttt{jointReindex ρ}) and of \texttt{r} (restricted sequence) answer \texttt{Y} identically — contradiction. Then \texttt{r}'s answers transfer to the projection.

\textbf{Definition} (\texttt{ApproximationSequence.project}). The restriction of an approximation sequence along an injective coordinate selection.

\textbf{Theorem} (\texttt{infra\_713\_tiedFree\_reindex}). Under the hypotheses displayed in its signature, \texttt{IsTiedFree f (p.reindex ρ) (qB.reindex (fun j => eB (ρ j))) (Equiv.refl ι)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/TiedFreeProject.lean}{AEC/Section7/TiedFreeProject.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Tied products under base change, level form (cycle 92; toward \texttt{infra\_713\_lift\_pi})}{Tied products under base change, level form (cycle 92; toward infra\_713\_lift\_pi)}}\label{lean:AEC.Section7.Theorem713Products}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.TiedFreeProject} (sections/07-isolation.tex, lines 692--698).}\par\smallskip

\texttt{infra\_713\_productTied\_congr\_joint}: a tied product \texttt{p ⊗ q} can be replaced by any joint of the same Galois type (both at the level), by cross-level transitivity with an end at the level. \textasteriskcentered{} \texttt{infra\_713\_tied\_exists\_level}: existence of \texttt{p ⊗ q} with a level-\texttt{μ} joint. \textasteriskcentered{} \texttt{infra\_713\_productTied\_base\_change}: tied free lifts along \texttt{f : X → B} of \texttt{p}, \texttt{q} and of a level product \texttt{p ⊗ q} give a product over \texttt{B}: \texttt{(p ⊗ q)\textasciicircum{}B} is \texttt{p\textasciicircum{}B ⊗ q\textasciicircum{}B} (\texttt{infra\_612\_tied\_base\_change\_level\_joints}).

\textbf{Theorem} (\texttt{infra\_713\_productTied\_congr\_e}). Pointwise congruence of the coordinate identification of a tied product.

\textbf{Theorem} (\texttt{infra\_713\_productTied\_congr\_joint}). Under the hypotheses displayed in its signature, \texttt{IsProductTied p q j (e'.trans g.symm)}.

\textbf{Theorem} (\texttt{infra\_713\_tied\_exists\_level}). Under the hypotheses displayed in its signature, \texttt{∃ joint : TupleOver K oneVertexShape P.scheme hμ A, ∃ e : p.idx ⊕ q.idx ≃ joint.idx, IsProductTied p q joint e ∧ joint.ν = μ}.

\textbf{Theorem} (\texttt{infra\_713\_productTied\_base\_change}). Under the hypotheses displayed in its signature, \texttt{IsProductTied pB qB jB ((Equiv.sumCongr eP.symm eQ.symm).trans (e.trans eJ))}.

\textbf{Theorem} (\texttt{infra\_713\_finite\_base\_change}). Under the hypotheses displayed in its signature, \texttt{∀ (n : ℕ) (b : Fin n → TupleOver K oneVertexShape P.scheme hμ X) (\_hb : ∀ i, (b i).ν = μ ∧ \#(b i).idx ≤ σ) (j : TupleOver K oneVertexShape P.scheme hμ X) (E : (Σ i, (b …}.

\textbf{Theorem} (\texttt{infra\_713\_productTied\_base\_change\_mixed}). Under the hypotheses displayed in its signature, \texttt{IsProductTied pB qB jB ((Equiv.sumCongr eP.symm eQ.symm).trans (e.trans eJ))}.

\textbf{Theorem} (\texttt{infra\_713\_finite\_base\_change\_mixed}). Under the hypotheses displayed in its signature, \texttt{∀ (n : ℕ) (b : Fin n → TupleOver K oneVertexShape P.scheme hμ X) (\_hb : ∀ i, (b i).ν = μ ∧ \#(b i).idx ≤ σ) (j : TupleOver K oneVertexShape P.scheme hμ X) (E : (Σ i, (b …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/Theorem713Products.lean}{AEC/Section7/Theorem713Products.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The mixed-level reading of the finite projections: a selection of coordinates of a tied free lift from level …}{The mixed-level reading of the finite projections: a selection of coordinates of a tied free lift from level ...}}\label{lean:AEC.Section7.infra_713s_cf_project_mixed}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.TiedFreeProject} (sections/07-isolation.tex, lines 692--698).}\par\smallskip

This module establishes the following: the mixed-level reading of the finite projections: a selection of coordinates of a tied free lift from level \texttt{ν} to a larger level \texttt{μ} is the tied free lift of the selected coordinates.

\textbf{Theorem} (\texttt{infra\_713s\_cf\_project\_mixed}). \textbf{Finite projections of tied free lifts (any scheme, mixed levels \texttt{ν ≤ μ}).}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_cf_project_mixed.lean}{AEC/Section7/infra\_713s\_cf\_project\_mixed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A plain finite tied product of finite factors, read on a level-\texttt{μ} copy, is a level}{A plain finite tied product of finite factors, read on a level-mu copy, is a level}}\label{lean:AEC.Section7.infra_713s_to_level}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.TiedFreeProject} (sections/07-isolation.tex, lines 692--698).}\par\smallskip

- note: piece of \texttt{infra\_713s\_lift\_proj}; any-scheme port of \texttt{infra\_712\_finiteProduct\_toLevel} (\texttt{AEC/Section7/Lemma712Products.lean}). Every partial product is replaced by a level-\texttt{μ} copy with an arrow back to its host (mixed downward closure, Definition 5.2(2)); Galois identifications pull back along that arrow inside the same amalgam, so no cross-level transitivity is used.

\textbf{Definition} (\texttt{HostRel713}). \texttt{h} carries the host of \texttt{p₁} into the host of \texttt{p₂} over the base, matching the tuples along \texttt{e} (any scheme; the single-model form is \texttt{infra\_78\_HostRel}).

\textbf{Theorem} (\texttt{infra\_713s\_sameGalois\_pull}). Galois identifications pull back along a host relation (one amalgam, no transitivity; any scheme).

\textbf{Theorem} (\texttt{infra\_713s\_level\_copy}). A level-\texttt{μ} copy with an arrow back to the host (mixed downward closure; any scheme).

\textbf{Theorem} (\texttt{infra\_713s\_productTied\_pull\_joint}). Tied products pull back along a host relation of the joint (any scheme).

\textbf{Theorem} (\texttt{infra\_713s\_productTied\_pull\_left}). Tied products pull back along a host relation of the first factor (any scheme).

\textbf{Theorem} (\texttt{infra\_713s\_finite\_to\_level}). \textbf{Plain finite tied products of finite factors are level products on level copies (any scheme).}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_to_level.lean}{AEC/Section7/infra\_713s\_to\_level.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Base change of level finite products at one level: tied free lifts of the factors and of}{Base change of level finite products at one level: tied free lifts of the factors and of}}\label{lean:AEC.Section7.infra_713s_finite_base_change}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.TiedFreeProject} (sections/07-isolation.tex, lines 692--698).}\par\smallskip

- note: piece of \texttt{infra\_713s\_lift\_proj}; any-scheme port of \texttt{infra\_713\_finite\_base\_change} / \texttt{infra\_713\_productTied\_base\_change} (\texttt{AEC/Section7/Theorem713Products.lean}): induction on the number of factors, Theorem 6.10 (\texttt{infra\_610s\_exist}) for the lifts of the partial products and of the last factor over the lifted partial product, Proposition 6.12 base change (\texttt{infra\_612s\_base\_change}) for the binary step.

\textbf{Theorem} (\texttt{infra\_713s\_sg\_congr}). Rewrite both identifications of a Galois equality.

\textbf{Theorem} (\texttt{infra\_713s\_product\_base\_change}). \textbf{Binary base change at one level (any scheme).}

\textbf{Theorem} (\texttt{infra\_713s\_finite\_base\_change}). \textbf{Base change of level finite products at one level (any scheme).}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_finite_base_change.lean}{AEC/Section7/infra\_713s\_finite\_base\_change.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The finite projections of a tied-free lift are tied finite products (Prop 6.12)}{The finite projections of a tied-free lift are tied finite products (Prop 6.12)}}\label{lean:AEC.Section7.infra_713s_lift_proj}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.TiedFreeProject} (sections/07-isolation.tex, lines 692--698).}\par\smallskip

- note: piece of \texttt{infra\_713s\_lift}. Any-scheme port of \texttt{infra\_713\_lift\_pi\_permitted} (\texttt{AEC/Section7/Theorem713.lean}): the projections of \texttt{q} to the factors and to the selection are tied free lifts (\texttt{infra\_713s\_cf\_project}, "the finite projections of a free lift are the free lifts of the finite projections"); the product given by product independence is read on a level copy (\texttt{infra\_713s\_finite\_to\_level}), and base change of level finite products (\texttt{infra\_713s\_finite\_base\_change}, Proposition 6.12 "(p ⊗ q)\textasciicircum{}B = p\_B ⊗ q\textasciicircum{}B") makes the projection of \texttt{q} the product of the factor projections.

\textbf{Theorem} (\texttt{infra\_713s\_tiedFree\_base\_sameGalois}). Tied freeness depends on the lower type only through its Galois type (one level, any scheme; port of \texttt{infra\_712u\_tiedFree\_base\_sameGalois}).

\textbf{Theorem} (\texttt{infra\_713s\_sel\_injective}). The coordinates of an injective selection embed into the whole list.

\textbf{Theorem} (\texttt{infra\_713s\_pi\_core}). \textbf{Finite products from tied free factor and selection lifts (any scheme; port of \texttt{infra\_713\_pi\_core}).} For a PI list over \texttt{X} and an injective selection \texttt{ix}, if \texttt{qs s} are tied free lifts of the factors \texttt{L.one (ix s)} and \texttt{qJ} one of the selection \texttt{L.subConcat n ix} along a permitted \texttt{f : X → B} (all at the level), then \texttt{qJ} is the finite tied product of the \texttt{qs s}.

\textbf{Theorem} (\texttt{infra\_713s\_lift\_proj}). The finite projections of a tied-free lift are tied finite products (Prop 6.12).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_lift_proj.lean}{AEC/Section7/infra\_713s\_lift\_proj.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Base change of level finite products across levels: tied free lifts from level \texttt{ν} to a larger level \texttt{μ} of …}{Base change of level finite products across levels: tied free lifts from level nu to a larger level mu of ...}}\label{lean:AEC.Section7.infra_713s_finite_base_change_mixed}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.TiedFreeProject} (sections/07-isolation.tex, lines 692--698).}\par\smallskip

This module establishes the following: base change of level finite products across levels: tied free lifts from level \texttt{ν} to a larger level \texttt{μ} of the factors and of a level finite product form a level finite product over the receiving base.

\textbf{Theorem} (\texttt{infra\_713s\_product\_base\_change\_mixed}). Binary base change across levels \texttt{ν ≤ μ} (port of \texttt{infra\_713s\_product\_base\_change}).

\textbf{Theorem} (\texttt{infra\_713s\_finite\_base\_change\_mixed}). \textbf{Base change of level finite products across levels \texttt{ν ≤ μ} (any scheme).}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_finite_base_change_mixed.lean}{AEC/Section7/infra\_713s\_finite\_base\_change\_mixed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The mixed-level reading of the first assertion's products: the finite projections of a tied free lift from …}{The mixed-level reading of the first assertion's products: the finite projections of a tied free lift from ...}}\label{lean:AEC.Section7.infra_713s_lift_proj_mixed}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.TiedFreeProject} (sections/07-isolation.tex, lines 692--698).}\par\smallskip

- proof: as \texttt{infra\_713s\_lift\_proj}: the projections are tied free lifts (\texttt{infra\_713s\_cf\_project\_mixed}); the product of product independence, read on a level copy at \texttt{μ} (\texttt{infra\_713s\_finite\_to\_level}), base-changes to the receiving base at \texttt{μ'} (\texttt{infra\_713s\_finite\_base\_change\_mixed the source infra\_713s\_lift\_proj}, piece of \texttt{infra\_713s\_cont\_whole}.

\textbf{Theorem} (\texttt{infra\_713s\_tiedFree\_base\_sameGalois\_mixed}). Tied freeness depends on the lower type only through its Galois type (mixed levels; the mixed form of \texttt{infra\_713s\_tiedFree\_base\_sameGalois}).

\textbf{Theorem} (\texttt{infra\_713s\_pi\_core\_mixed}). \textbf{Finite products from tied free factor and selection lifts across levels} (mixed form of \texttt{infra\_713s\_pi\_core}).

\textbf{Theorem} (\texttt{infra\_713s\_lift\_proj\_mixed}). \textbf{The finite projections of a tied free lift across levels are tied finite products.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_lift_proj_mixed.lean}{AEC/Section7/infra\_713s\_lift\_proj\_mixed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 7.12, existence of witnessing chains}{Lemma 7.12, existence of witnessing chains}}\label{lean:AEC.Section7.infra_713s_witness}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.TiedFreeProject} (sections/07-isolation.tex, lines 692--698).}\par\smallskip

- note: piece of \texttt{infra\_713s\_unique}; general-scheme form of \texttt{general\_lemma\_7\_12} (one-vertex).

\textbf{Theorem} (\texttt{infra\_713s\_witness}). Lemma 7.12 (existence, arbitrary scheme): a bounded product-independent list has a witnessing chain.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_witness.lean}{AEC/Section7/infra\_713s\_witness.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 7.12, witnessed lists with the same singleton types have the same whole type}{Lemma 7.12, witnessed lists with the same singleton types have the same whole type}}\label{lean:AEC.Section7.infra_713s_witness_unique}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.TiedFreeProject} (sections/07-isolation.tex, lines 692--698).}\par\smallskip

- note: piece of \texttt{infra\_713s\_unique}; general-scheme form of \texttt{general\_lemma\_7\_12 the source infra\_713s\_wu\_common} identifies the two chains' marks; each chain's ambient \texttt{top} identifies its marks with its list; the three identifications compose at the level \texttt{μ} (Theorem 6.6 amalgamation, \texttt{infra\_79s\_amalgam\_subclass the source lemma\_7\_12\_of\_marks} / \texttt{infra\_712u\_marks\_of\_common}.

\textbf{Definition} (\texttt{General.TiedListWitnessingChain.marksWhole}). The whole list of marks of a witnessing chain, in its last stage, over \texttt{A} (any scheme).

\textbf{Theorem} (\texttt{infra\_713s\_witness\_unique}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (X : W.Object μ hμ) (L L' : TupleList W hμ X) [LinearOrder L.δ] [WellFoundedLT L.δ] [LinearOrder L'.δ] …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_witness_unique.lean}{AEC/Section7/infra\_713s\_witness\_unique.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 7.12 supplies witnesses for any actual list with the specified finite products and identifies their …}{Lemma 7.12 supplies witnesses for any actual list with the specified finite products and identifies their ...}}\label{lean:AEC.Section7.infra_713s_unique}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.TiedFreeProject} (sections/07-isolation.tex, lines 692--698).}\par\smallskip

- note: general-scheme version of \texttt{infra\_713\_unique} (single-model, used by \texttt{general\_theorem\_7\_13}). "Sufficiently closed" is read as an eligible subclass of the Convention 5.3 class \texttt{T5} .

\textbf{Theorem} (\texttt{infra\_713s\_unique}). The whole type of a bounded product-independent list of finite tuples is determined by the product data on finite sublists.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_unique.lean}{AEC/Section7/infra\_713s\_unique.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A tied-free lift of the whole type is determined by its finite projections (witnessed uniqueness at the …}{A tied-free lift of the whole type is determined by its finite projections (witnessed uniqueness at the ...}}\label{lean:AEC.Section7.infra_713s_lift_det}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.TiedFreeProject} (sections/07-isolation.tex, lines 692--698).}\par\smallskip

- note: piece of \texttt{infra\_713s\_lift}. Any-scheme port of \texttt{infra\_713\_lift\_det\_permitted} (\texttt{AEC/Section7/Theorem713.lean}): the coordinates of \texttt{q} and of \texttt{q'} form lists over \texttt{B} indexed like \texttt{L}; the first is product-independent by \texttt{infra\_713s\_lift\_proj}, the second by \texttt{infra\_713s\_pi\_core} (its finite projections have the types of those of \texttt{q}, hence are tied free lifts too, \texttt{infra\_79s\_tiedFreeMixed\_right\_congr}); Theorem 7.13(1a) at \texttt{B} (\texttt{infra\_713s\_unique}, "witnessed uniqueness at the receiving base") gives equal whole types.

\textbf{Theorem} (\texttt{infra\_713s\_lift\_det}). A tied-free lift of the whole type is determined by its finite projections (witnessed uniqueness at the receiving base).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_lift_det.lean}{AEC/Section7/infra\_713s\_lift\_det.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The finite data determine the whole tied-free type at the union}{The finite data determine the whole tied-free type at the union}}\label{lean:AEC.Section7.infra_713s_cont_whole}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.TiedFreeProject} (sections/07-isolation.tex, lines 692--698).}\par\smallskip

Let \texttt{q} be a tied free lift of \texttt{p₀} along \texttt{C₀ → ⋃} (\texttt{infra\_610s\_exist}). Its finite projections are tied free lifts of those of \texttt{p₀} (\texttt{infra\_713s\_cf\_project}), as are those of the mark by hypothesis, so they agree (\texttt{infra\_610s\_unique}).

\textbf{Theorem} (\texttt{infra\_713s\_cont\_whole}). If every finite sublist of the mark is tied free over the union, the whole mark is.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_cont_whole.lean}{AEC/Section7/infra\_713s\_cont\_whole.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The finite projections of a free lift are the free lifts of the finite projections, by Proposition 6.12. They …}{The finite projections of a free lift are the free lifts of the finite projections, by Proposition 6.12. They ...}}\label{lean:AEC.Section7.infra_713s_lift}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.TiedFreeProject} (sections/07-isolation.tex, lines 692--698).}\par\smallskip

- note: general-scheme version of \texttt{infra\_713\_lift} (single-model, used by \texttt{general\_theorem\_7\_13}). "Sufficiently closed" is read as an eligible subclass of the Convention 5.3 class \texttt{T5} .

\textbf{Theorem} (\texttt{infra\_713s\_lift}). The tied free lift \texttt{q} of the whole type along a permitted \texttt{f : X → B} is product-independent and is the unique whole type over \texttt{B} with the lifted finite data.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_lift.lean}{AEC/Section7/infra\_713s\_lift.lean}}\par\smallskip

\subsubsection{\texorpdfstring{One freeness step: if the marks below i are free, so is b\_i}{One freeness step: if the marks below i are free, so is b\_i}}\label{lean:AEC.Section7.infra_713s_wf_step}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.TiedFreeProject} (sections/07-isolation.tex, lines 692--698).}\par\smallskip

- note: piece of \texttt{infra\_713s\_wt\_free}; general-scheme counterpart of \texttt{infra\_712\_free\_step\_of\_products}: Lemma 7.11 (\texttt{infra\_713s\_wf\_claim}) at stage \texttt{i} with \texttt{x = bᵢ} (\texttt{markTuple}), products by \texttt{infra\_713s\_wf\_products}.

\textbf{Theorem} (\texttt{infra\_713s\_wf\_step}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (X : W.Object μ hμ) (L : TupleList W hμ X) [LinearOrder L.δ] [L.FiniteEach] [WellFoundedLT L.δ], …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wf_step.lean}{AEC/Section7/infra\_713s\_wf\_step.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Tied products are invariant under Galois-type changes of the factors and the joint at the level of A}{Tied products are invariant under Galois-type changes of the factors and the joint at the level of A}}\label{lean:AEC.Section7.infra_713s_wp_transfer}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.TiedFreeProject} (sections/07-isolation.tex, lines 692--698).}\par\smallskip

- note: piece of \texttt{infra\_713s\_wf\_products}; general-scheme counterpart of \texttt{infra\_712\_productTied\_transfer} (Galois transitivity through middles at the level, \texttt{infra\_79s\_tiedFreeMixed\_left\_congr}). The single-model proof uses cross-level transitivity (\texttt{infra\_612\_galois\_trans\_cross\_level\_of\_base\_end}, recursion-closed levels), which has no general counterpart; instead the product witness is first moved to the level of \texttt{A} (\texttt{infra\_713s\_productTied\_level}: level copies of the realization and of the lift, Definition 5.2(2), Galois identifications pulled back inside one amalgam as in \texttt{infra\_713s\_to\_level}), after which only same-level transitivity \texttt{infra\_79s\_galois\_trans} is used (Section 7 preamble ).

\textbf{Theorem} (\texttt{infra\_713s\_lt\_of\_arrow'}). Bounded lists compare across an arrow, read from a list in the target.

\textbf{Theorem} (\texttt{infra\_713s\_tiedFreeMixed\_restrict}). \textbf{Restriction of mixed tied freeness (any scheme).} Mixed-level form of \texttt{infra\_713s\_wu\_tiedFree\_restrict}: a move along \texttt{g} pushes along \texttt{f} to a move along \texttt{g ≫ f} (\texttt{diagram\_preserved}).

\textbf{Theorem} (\texttt{infra\_713s\_productTied\_level}). \textbf{A tied product has a witness at the level of \texttt{A} (any scheme).} Level copies of the realization and of the lift (Definition 5.2(2)); the Galois identifications pull back inside one amalgam (\texttt{infra\_713s\_sameGalois\_pull}), tied freeness restricts along the copy arrow of the realization and transfers to the copy of the lift by \texttt{diagram\_preserved}.

\textbf{Theorem} (\texttt{infra\_713s\_wp\_transfer}). \textbf{Transfer of tied products along Galois identifications (scheme).}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wp_transfer.lean}{AEC/Section7/infra\_713s\_wp\_transfer.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The actual free evaluations of a finite sublist: a selection of coordinates of a tied free lift is the tied …}{The actual free evaluations of a finite sublist: a selection of coordinates of a tied free lift is the tied ...}}\label{lean:AEC.Section7.infra_713s_cf_project}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 700--705 --- proof of Theorem 7.13}
For continuity, take the actual coupled chain in
Definition~7.7. Each finite sublist of the
fixed mark is a finite tuple. Its actual free evaluations at the
proper stages persist at the union by local character and
transitivity. These finite data are precisely the finite data of
the free lift of the original whole marginal.
\end{sourcequote}

- proof: let \texttt{r} be a tied free lift of the selection (\texttt{infra\_610s\_exist}, Theorem 6.10). If \texttt{r} and the selection of \texttt{qB} differed, a bounded test \texttt{Y ⊆ B} would separate them (\texttt{infra\_72\_differing\_test}, Theorem 6.6). A long approximation sequence of the whole \texttt{p} (\texttt{infra\_69s\_exists\_seq}, Lemma 6.9) with a move \texttt{Y₀} of \texttt{Y} (\texttt{infra\_610s\_ta\_move}) restricts along the selection to an approximation sequence of the selection (\texttt{ApproximationSequence.subtuple\_uniform}); both lifts answer \texttt{Y} as \texttt{p} on \texttt{Y₀}, a contradiction. Then the answers of \texttt{r} transfer (\texttt{infra\_79s\_diagramEq\_of\_sameGalois}). - note: any-scheme port of \texttt{infra\_713\_tiedFree\_reindex} (single model, \texttt{AEC/Section7/TiedFreeProject.lean}), at one level. Piece of \texttt{infra\_713s\_cont\_finite} (the stage hypotheses of Definition 7.7, read on a finite sublist).

\textbf{Definition} (\texttt{infra\_713s\_seqProject}). The restriction of an approximation sequence along an injective coordinate selection (any scheme; the single-model form is \texttt{ApproximationSequence.project}).

\textbf{Theorem} (\texttt{infra\_713s\_cf\_project}). \textbf{Finite projections of tied free lifts (any scheme, one level).}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_cf_project.lean}{AEC/Section7/infra\_713s\_cf\_project.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Each finite sublist of the mark stays tied free at the union of the chain}{Each finite sublist of the mark stays tied free at the union of the chain}}\label{lean:AEC.Section7.infra_713s_cont_finite}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_713s_cf_project} (sections/07-isolation.tex, lines 700--705).}\par\smallskip

- note: piece of \texttt{infra\_713s\_continuity}; the chain, arrow and lift are those of Definition 7.7 (\texttt{General.SatisfiesContinuityTied}), at the levels of the closure tail that are also in the output class \texttt{T the source µ'} is read as sufficiently closed for Proposition 6.13 as well (\texttt{µ' ∈ T}); Definition 7.7's tail is existential (\texttt{SatisfiesContinuityTied}: \texttt{∃ T ⊆ Cl.tail}), and \texttt{infra\_713s\_continuity} chooses it inside \texttt{T}. - proof: for a finite injective selection \texttt{ix}, the stage hypotheses project to the selected coordinates (\texttt{infra\_713s\_cf\_project the source infra\_613s\_local}, Prop 6.13) gives a stage \texttt{X\_i} from which the selection is free over the union; transitivity (\texttt{infra\_613s\_trans}) gives freeness from \texttt{X\_0}. Port of \texttt{infra\_713\_finite\_continuity\_level}.

\textbf{Theorem} (\texttt{infra\_713s\_cont\_finite}). Finite sublists of the mark are tied free over the union of a Definition 7.7 chain.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_cont_finite.lean}{AEC/Section7/infra\_713s\_cont\_finite.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For continuity, take the actual coupled chain in Definition 7.7. Each finite sublist of the fixed mark is a …}{For continuity, take the actual coupled chain in Definition 7.7. Each finite sublist of the fixed mark is a ...}}\label{lean:AEC.Section7.infra_713s_continuity}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_713s_cf_project} (sections/07-isolation.tex, lines 700--705).}\par\smallskip

This module establishes the following: For continuity, take the actual coupled chain in Definition 7.7. Each finite sublist of the fixed mark is a finite tuple. Its actual free evaluations at the proper stages persist at the union by local character and transitivity. By the first assertion they determine its whole type at the union.

\textbf{Theorem} (\texttt{infra\_713s\_continuity}). The marked marginal \texttt{tp(b/X)} of a bounded product-independent list of finite tuples satisfies Definition 7.7.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_continuity.lean}{AEC/Section7/infra\_713s\_continuity.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The Lemma 7.11 vocabulary on a pre-chain: selections of marks, products below a stage, freeness at a stage, …}{The Lemma 7.11 vocabulary on a pre-chain: selections of marks, products below a stage, freeness at a stage, ...}}\label{lean:AEC.Section7.infra_713s_wf_defs}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_713s_cf_project} (sections/07-isolation.tex, lines 700--705).}\par\smallskip

- note: piece of \texttt{infra\_713s\_wt\_free}; general-scheme, pre-chain counterpart of \texttt{prodBelow}/\texttt{freeAt}/\texttt{Claim} (Lemma711Induction.lean) and \texttt{markTuple} (Lemma712Existence.lean).

\textbf{Definition} (\texttt{selectionOver}). The finite selection \texttt{(b\_\{ix s\})\_s} of marks, as a tuple over \texttt{A} hosted with a coupled tuple \texttt{x} over \texttt{M\_δ}.

\textbf{Definition} (\texttt{jointWith}). Joint of a coupled tuple \texttt{x} with a finite selection of marks, over \texttt{A}.

\textbf{Definition} (\texttt{prodBelow}). \texttt{x} has the tied product over \texttt{A} with every finite injective selection of marks below \texttt{k}.

\textbf{Definition} (\texttt{freeAt}). \texttt{tp(x/M\_k)} is free from \texttt{A} (tied).

\textbf{Definition} (\texttt{Claim}). The induction claim of Lemma 7.11 at stage \texttt{k}.

\textbf{Theorem} (\texttt{prodBelow\_mono}). Under the hypotheses displayed in its signature, \texttt{C.prodBelow x i}.

\textbf{Definition} (\texttt{markTuple}). The mark \texttt{bᵢ}, read at the top stage.

\textbf{Theorem} (\texttt{infra\_713s\_tiedFree\_transport}). Transport of tied freeness along equal tuples and equal arrows (any scheme).

\textbf{Theorem} (\texttt{infra\_713s\_restrict\_restrict}). Restricting twice is restricting along the composite (any scheme).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wf_defs.lean}{AEC/Section7/infra\_713s\_wf\_defs.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 7.11, limit stage: local character for the finite tuple, the induction hypothesis and transitivity}{Lemma 7.11, limit stage: local character for the finite tuple, the induction hypothesis and transitivity}}\label{lean:AEC.Section7.infra_713s_wf_limit}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_713s_cf_project} (sections/07-isolation.tex, lines 700--705).}\par\smallskip

- note: piece of \texttt{infra\_713s\_wf\_claim}; general-scheme counterpart of \texttt{claim\_limit} / \texttt{infra\_711\_limit} (Proposition 6.13 on the stages below \texttt{j}: \texttt{infra\_613s\_local}, \texttt{infra\_613s\_trans}).

\textbf{Definition} (\texttt{infra\_713s\_belowChain}). The stages below a limit stage \texttt{j} of a pre-chain, as a \texttt{SameLevelChain} with union \texttt{M\_j} (port of \texttt{infra\_711\_belowChain}).

\textbf{Theorem} (\texttt{infra\_713s\_wf\_limit}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∀ μ, μ ∈ T → ∀ (hμ : μ ∈ W.eligible) (X : W.Object μ hμ) (L : TupleList W hμ X) [LinearOrder L.δ] [L.FiniteEach] [WellFoundedLT L.δ] (C : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wf_limit.lean}{AEC/Section7/infra\_713s\_wf\_limit.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The limit step: the coherent union of a chain of stages, mapped into the ambient}{The limit step: the coherent union of a chain of stages, mapped into the ambient}}\label{lean:AEC.Section7.infra_713s_wt_limit}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section7.infra_713s_cf_project} (sections/07-isolation.tex, lines 700--705).}\par\smallskip

- note: piece of \texttt{infra\_713s\_witness} (Lemma 7.12(1), arbitrary scheme); general-scheme counterpart of \texttt{infra\_712\_limit}.

\textbf{Theorem} (\texttt{infra\_713s\_wt\_limit}). Under the hypotheses displayed in its signature, \texttt{∀ (M : ι → W.Object μ hμ) (m : ∀ \{i j : ι\}, i ≤ j → SystemArrow K S (W.asSystem hμ (M i)) (W.asSystem hμ (M j))), (∀ \{i j : ι\} (h : i ≤ j), W.permitted (X := M i) (Y := …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section7/infra_713s_wt_limit.lean}{AEC/Section7/infra\_713s\_wt\_limit.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 705--708 --- proof of Theorem 7.13}
By the first
assertion they determine its whole type at the union. This proves
the second assertion without applying finite-tuple local character
directly to the possibly long mark.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 710--716 --- proof of Theorem 7.13}
We may now apply the general forms of
Proposition~7.8 and
Theorem~7.9. To check the additional arity
conditions, choose the auxiliary $\theta$ at least $|b|$. The
parameter-set scheduling then handles $(b,d)$ at length at most
$\lambda$, and the final stationary contradiction uses length
$\lambda<\rho^+$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 716--723 --- proof of Theorem 7.13}
At limits of the matrix construction, the
continuity just proved preserves the fixed marked marginal.
All approximation and isolation bounds are evaluated at the actual
bounded joint arities. The all-length descent uses the same
retractions on the concatenations $(b,d)$, which remain bounded at
the desired level. Thus all hypotheses of the two existence
results hold. Primeness gives the assertion about the actual
ambient.
\end{sourcequote}

\clearpage
\setcounter{section}{7}
\section{\texorpdfstring{Adjoining a marked increment}{Adjoining a marked increment}}\label{sec:8}

\begin{figure}[H]
\centering
\includegraphics[width=216pt,height=0.80\textheight,keepaspectratio]{blueprint-s08-adjoining-a-marked-increment.png}
\caption{Blueprint of Section 8: its subsections, with an arrow from A to B when a Lean module placed in A imports one placed in B}
\end{figure}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 4--10}
Throughout this Section, \(\mathcal C\) is a working scheme whose arrows
are precisely the componentwise strong embeddings preserving its
specified maps and distinguished data.  In particular, there is no
additional condition on intersections or on bases.  We use the working
package of Definition~5.2, and the calculus and
isolation results of the preceding two Sections, at sufficiently closed
eligible levels.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 10--14}
All refinements in this Section have fixed set
parameters: the input scheme and template, the prescription below, and,
after it is chosen, the new template.
An unbounded output class is asserted under the eligible-subclass
hypothesis of Convention~5.3.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 14--18}
This supplies both
arbitrarily large closed samples and levels that remain eligible while
having cofinally many smaller template-valid levels.
Theorem~13.5 supplies the simultaneous closure
bookkeeping.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 22--28 --- Definition 8.1}
\textbf{Definition 8.1} (A stationary prescription and its marked pairs).\enspace A stationary finite prescription for \(\mathcal C\) assigns to every
object \(X\) a type \(p_X\) of a finite tuple, with specified component
sorts.  The assignment commutes with isomorphisms, and, for every arrow
\(X\to X'\), including an arrow between eligible levels, \(p_{X'}\) is
the free extension of \(p_X\), after identifying the base by that arrow.
The prescription is given by fixed set-coded data of the kind used in
the applications.
\end{sourcequote}

\subsubsection{\texorpdfstring{An object of $C^{b}$ at level µ is a triple}{An object of C\textasciicircum{}b at level mu is a triple}}\label{lean:AEC.Section8.infra_86_correspond_obj}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 30--36 --- Definition 8.1}
An object of \(\mathcal C^b\) at level \(\mu\) is a triple
\[
                (X,Y,b),\qquad X\leq Y,
\]
where \(X,Y\) are objects of \(\mathcal C\) at level \(\mu\),
\(b\in Y\) realizes \(p_X\), and \(Y\) is all-dominated over \(X+b\).
The inclusions and the mark are part of the structure.
\end{sourcequote}

This module establishes the following: An object of $C^{b}$ at level µ is a triple.

\textbf{Theorem} (\texttt{infra\_86\_correspond\_obj}). Under the hypotheses displayed in its signature, \texttt{∀ μ (hμ : μ ∈ W'.scheme.eligible) (X' : W'.scheme.Object μ hμ), ∃ M : MarkedPair K S W P, M.μ = μ ∧ (∀ v, Nonempty (((W'.scheme.asSystem hμ X').obj (Sum.inl v)).carrier …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_86_correspond_obj.lean}{AEC/Section8/infra\_86\_correspond\_obj.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Where X, Y are objects of C at level µ, b ∈ Y realizes $p_{X},$ and Y is all-dominated over X + b}{Where X, Y are objects of C at level mu, b Y realizes p\_X, and Y is all-dominated over X + b}}\label{lean:AEC.Section8.infra_86_correspond_pair}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_86_correspond_obj} (sections/08-marked-increments.tex, lines 30--36).}\par\smallskip

This module establishes the following: where X, Y are objects of C at level µ, b ∈ Y realizes $p_{X},$ and Y is all-dominated over X + b.

\textbf{Theorem} (\texttt{infra\_86\_correspond\_pair}). Under the hypotheses displayed in its signature, \texttt{∀ M : MarkedPair K S W P, ∀ hμ' : M.μ ∈ W'.scheme.eligible, ∃ X' : W'.scheme.Object M.μ hμ', (∀ v, Nonempty (((W'.scheme.asSystem hμ' X').obj (Sum.inl v)).carrier ≃[K.τ] …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_86_correspond_pair.lean}{AEC/Section8/infra\_86\_correspond\_pair.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A stationary finite prescription assigns to every object the type of one finite tuple, so that the assignment …}{A stationary finite prescription assigns to every object the type of one finite tuple, so that the assignment ...}}\label{lean:AEC.Section8.StationaryPrescription}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 36--40 --- Definition 8.1}
An arrow is a
commuting pair of componentwise strong embeddings taking the mark to
the mark.  The notation \(X\leq Y\) records an actual inclusion; arbitrary
arrows are put into this form by replacing the codomain with an
isomorphic copy.
\end{sourcequote}

\textbf{Structure} (\texttt{StationaryPrescription}). A stationary finite prescription assigns to every object the type of one finite tuple, so that the assignment along any arrow, including a mixed-level arrow, is the free extension.

\textbf{Definition} (\texttt{StationaryPrescription.CommutesWithIso}). A construction producing a term of \texttt{Prop}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/StationaryPrescription.lean}{AEC/Section8/StationaryPrescription.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The shape of the marked increment \texttt{C\textasciicircum{}b} (Section 8): two copies of \texttt{S} (base \texttt{X} and extension \texttt{Y}), with the …}{The shape of the marked increment C\textasciicircum{}b (Section 8): two copies of S (base X and extension Y), with the ...}}\label{lean:AEC.Section8.MarkedPair}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.StationaryPrescription} (sections/08-marked-increments.tex, lines 36--40).}\par\smallskip

\textbf{Definition} (\texttt{SystemShape.doubled}). The shape of the marked increment \texttt{C\textasciicircum{}b} (Section 8): two copies of \texttt{S} (base \texttt{X} and extension \texttt{Y}), with the specified maps of each copy and the inclusion \texttt{X\_v → Y\_v}.

\textbf{Structure} (\texttt{DistinguishedData}). The \textbf{distinguished data} of a working scheme (Section 8 convention; Definition 5.2(2): "Fixed distinguished data are included in this request"): at each object a family of occurrences, each carrying a label. For the input scheme \texttt{C} with no marks the family is empty (\texttt{DistinguishedData.none}); for a marked scheme it is the mark, all positions carrying one label (Definition 8.1: "The inclusions and the mark are part of the structure"); for the pointed scheme of Proposition 10.6 it is the enumeration of the copy of \texttt{M₀}, labelled by position ("Arrows preserve the indicated copy pointwise").

\textbf{Definition} (\texttt{DistinguishedData.none}). No distinguished data.

\textbf{Definition} (\texttt{DistinguishedData.Preserves}). A system arrow preserves the distinguished data: it carries the data of the source, entry by entry, onto the data of the target, matching labels (a bijection of the index families, as "taking the mark to the mark" matches the mark's positions).

\textbf{Theorem} (\texttt{DistinguishedData.preserves\_none}). Under the hypotheses displayed in its signature, \texttt{(DistinguishedData.none W).Preserves f}.

\textbf{Definition} (\texttt{Section8Arrows}). In particular, there is no additional condition on intersections or on bases." (\texttt{SystemArrow} already preserves the specified maps.) A hypothesis, not a \texttt{WorkingScheme} field; \texttt{D} is the scheme's distinguished data.

\textbf{Theorem} (\texttt{DistinguishedData.preserves\_of\_isEmpty}). With no vertices there are no occurrences, so every arrow preserves the distinguished data.

\textbf{Theorem} (\texttt{DistinguishedData.preserves\_inverse}). A vertexwise inverse of a data-preserving arrow preserves the data.

\textbf{Structure} (\texttt{MarkedPair}). An object of the marked scheme \texttt{C\_b} at level \texttt{μ} is a triple \texttt{(X, Y, b)} with \texttt{b} realizing the prescribed type and \texttt{Y} all-dominated over \texttt{X + b}.

\textbf{Structure} (\texttt{MarkedArrow}). An arrow of marked pairs is a commuting pair of arrows carrying the mark to the mark.

\textbf{Definition} (\texttt{markedJointOver}). The joint tuple \texttt{(t, b)} of a bounded tuple \texttt{t} of \texttt{N.Y} with the mark, viewed over \texttt{M.X} along \texttt{e : M.X → N.X} (the mark indexed through \texttt{σ : M.bIdx ≃ N.bIdx}).

\textbf{Definition} (\texttt{PairOrbitEq}). Bounded pair tuples \texttt{t} of \texttt{M} and \texttt{t′} of \texttt{N} are in the same pair orbit (comparison of pair tuples) with the marks matched along \texttt{σ}: some isomorphism of marked pairs (vertexwise bijective marked arrow) taking the mark to the mark along \texttt{σ} takes \texttt{t} to \texttt{t′}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/MarkedPair.lean}{AEC/Section8/MarkedPair.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The marked scheme \texttt{C\textasciicircum{}b} presented by marked pairs (Definition 8.1)}{The marked scheme C\textasciicircum{}b presented by marked pairs (Definition 8.1)}}\label{lean:AEC.Section8.MarkedPairScheme}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.StationaryPrescription} (sections/08-marked-increments.tex, lines 36--40).}\par\smallskip

The inclusions and the mark are part of the structure. An arrow is a commuting pair of componentwise strong embeddings taking the mark to the mark."

A \texttt{MarkedPairScheme W P} is a working scheme of the doubled shape whose objects are presented by marked pairs: the lower copy of each vertex is \texttt{X\_v}, the upper copy is \texttt{Y\_v}, the vertical specified map is the inclusion \texttt{X ≤ Y}; every marked pair at one of its levels occurs up to isomorphism, and its permitted arrows are exactly the \texttt{MarkedArrow}s read through the presentations.

\textbf{Structure} (\texttt{MarkedPairScheme}). as a working scheme of shape \texttt{S.doubled} presented by marked pairs.

\textbf{Definition} (\texttt{data}). The distinguished data of \texttt{C\textasciicircum{}b}: the mark, together with the distinguished data \texttt{D} of \texttt{C} on each of the two copies (an arrow of \texttt{C\textasciicircum{}b} is a pair of arrows of \texttt{C}, which preserve \texttt{D}).

\textbf{Definition} (\texttt{equivOfBijective}). A bijective embedding as an isomorphism.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/MarkedPairScheme.lean}{AEC/Section8/MarkedPairScheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Definition 8.1 with tied freeness, any working scheme}{Definition 8.1 with tied freeness, any working scheme}}\label{lean:AEC.Section8.TiedAlongGeneral}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.StationaryPrescription} (sections/08-marked-increments.tex, lines 36--40).}\par\smallskip

\textbf{Definition} (\texttt{StationaryPrescription.TiedAlongGeneral}). A construction producing a term of \texttt{Prop}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/TiedAlongGeneral.lean}{AEC/Section8/TiedAlongGeneral.lean}}\par\smallskip

\subsubsection{\texorpdfstring{An arrow is a commuting pair of componentwise strong embeddings taking the mark to the mark (I)}{An arrow is a commuting pair of componentwise strong embeddings taking the mark to the mark (I)}}\label{lean:AEC.Section8.infra_86_arrows}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.StationaryPrescription} (sections/08-marked-increments.tex, lines 36--40).}\par\smallskip

The arrows of \texttt{C\textasciicircum{}b} are exactly the componentwise strong embeddings preserving its distinguished data (the mark and \texttt{C}'s data on both copies), from \texttt{permitted\_iff} and \texttt{C}'s own convention.

\textbf{Definition} (\texttt{lab3}). Labels on a three-summand index family: none on the mark, tagged labels on the two copies.

\textbf{Theorem} (\texttt{split3}). A label-preserving bijection of three-summand families maps each summand onto the same summand.

\textbf{Theorem} (\texttt{iso\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong e.toEmbedding}.

\textbf{Definition} (\texttt{onX}). The lower component of an arrow of \texttt{C\textasciicircum{}b}, read through the presentations: an arrow of \texttt{C} between the lower models \texttt{X}.

\textbf{Definition} (\texttt{onY}). The upper component of an arrow of \texttt{C\textasciicircum{}b}: an arrow of \texttt{C} between the upper models \texttt{Y}.

\textbf{Theorem} (\texttt{infra\_86\_arrows}). Under the hypotheses displayed in its signature, \texttt{Section8Arrows W'.scheme (W'.data DD)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_86_arrows.lean}{AEC/Section8/infra\_86\_arrows.lean}}\par\smallskip

\subsubsection{\texorpdfstring{An arrow is a commuting pair of componentwise strong embeddings taking the mark to the mark (II)}{An arrow is a commuting pair of componentwise strong embeddings taking the mark to the mark (II)}}\label{lean:AEC.Section8.infra_86_correspond_arrow}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.StationaryPrescription} (sections/08-marked-increments.tex, lines 36--40).}\par\smallskip

This module establishes the following: An arrow is a commuting pair of componentwise strong embeddings taking the mark to the mark.

\textbf{Theorem} (\texttt{infra\_86\_correspond\_arrow}). Under the hypotheses displayed in its signature, \texttt{∀ μ ν (hμ : μ ∈ W'.scheme.eligible) (hν : ν ∈ W'.scheme.eligible) (X' : W'.scheme.Object μ hμ) (Y' : W'.scheme.Object ν hν) (f : SystemArrow K S.doubled …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_86_correspond_arrow.lean}{AEC/Section8/infra\_86\_correspond\_arrow.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 43--45}
Recall that all-domination quantifies over \emph{every} tuple of length
strictly below the level.  It is not just domination for the members of
one fixed exhaustion of \(Y\).
\end{sourcequote}

\subsubsection{\texorpdfstring{Same-level orbit preservation, nonempty tuples (Lemma 8.2, )}{Same-level orbit preservation, nonempty tuples (Lemma 8.2, )}}\label{lean:AEC.Section8.infra_82_orbit_same_level_image_pos}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 49--63 --- Lemma 8.2}
\textbf{Lemma 8.2} (The pair isomorphism test).\enspace After a further closure refinement, marked pairs exist over every
object \(X\).  An isomorphism \(e:X\cong X'\) extends to an isomorphism
\[
                 (X,Y,b)\cong(X',Y',b').
\]
More precisely, for bounded tuples \(t\) and \(t'\) in the respective
pair structures, such an extension can take \(t\) to \(t'\) if and only
if \(e\) takes the indicated base entries to their counterparts and
transports
\[
                    \tp(t,b/X)
             \quad\hbox{to}\quad
                    \tp(t',b'/X').
\]
Entries are occurrence-tagged when more than one component is used.
\end{sourcequote}

A nonempty bounded list is carried to the same orbit by a same-level marked arrow when its joint with the mark is the tied free extension and an isolating fragment has been matched on the bases. With no vertices an occurrence cannot exist, so a nonempty list is impossible.

\textbf{Theorem} (\texttt{infra\_82\_orbit\_same\_level\_image\_pos}). Same-level orbit preservation, nonempty tuples (Lemma 8.2, ).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_orbit_same_level_image_pos.lean}{AEC/Section8/infra\_82\_orbit\_same\_level\_image\_pos.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 8.2}{Assembly of the proof of result 8.2}}\label{lean:AEC.Section8.infra_82_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_orbit_same_level_image_pos} (sections/08-marked-increments.tex, lines 49--63).}\par\smallskip

The five clauses of Lemma 8.2, on one tail. Each clause is a closure refinement of an eligible subclass, and a subclass of an eligible subclass stays eligible, so the clauses restrict to the last refinement.

\textbf{Theorem} (\texttt{infra\_82\_remaining}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hT : Tail W.eligible T, (∀ μ (hμ : μ ∈ T) (X : W.Object μ (Tail.mem hT hμ)), ∃ M : MarkedPair K S W P, M.μ = μ ∧ ∃ e : SystemArrow K S (W.asSystem \_ X) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_remaining.lean}{AEC/Section8/infra\_82\_remaining.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Moreover, comparisons of bounded pair tuples are preserved and reflected when two pairs at}{Moreover, comparisons of bounded pair tuples are preserved and reflected when two pairs at}}\label{lean:AEC.Section8.infra_82_mark_positional_general}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 65--70 --- Lemma 8.2}
Same-level arrows preserve bounded pair orbits.  Moreover, comparisons
of bounded pair tuples are preserved and reflected when two pairs
at one common small level are mapped to two pairs at a common
larger eligible level.
All tuple lengths and the bounds needed for the comparison are
strictly below the smaller level.
\end{sourcequote}

This module establishes the following: "Moreover, comparisons of bounded pair tuples are preserved and reflected when two pairs at.

\textbf{Theorem} (\texttt{infra\_82\_mark\_positional\_general}). \textbf{The mark map of a marked arrow is positional up to type (any scheme, \texttt{M.μ ≤ N.μ}).} General-\texttt{W} port of \texttt{infra\_82\_mark\_positional\_mixed}. The image of the source mark read through \texttt{f.markMap} and the target mark read through the positional matching \texttt{M.realEq ∘ arity\_M ∘ arity\_N⁻¹ ∘ N.realEq⁻¹} have one type over \texttt{N.X}: both are tied free lifts of \texttt{tp(b/M.X)} along \texttt{f.onX} (the first by \texttt{infra\_82\_mark\_tied\_general}, the second by Definition 8.1 "p\_\{X'\} is the free extension of p\_X", 3303, \texttt{TiedAlongGeneral}), and the free lift is "a specified actual type" (Theorem 6.10, 2710), \texttt{infra\_610s\_unique}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mark_positional_general.lean}{AEC/Section8/infra\_82\_mark\_positional\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Composition of marked arrows (general \texttt{W})}{Composition of marked arrows (general W)}}\label{lean:AEC.Section8.ReflectGeneral}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_mark_positional_general} (sections/08-marked-increments.tex, lines 65--70).}\par\smallskip

\textbf{Definition} (\texttt{infra\_82\_markedComp\_general}). Composition of marked arrows (general \texttt{W}).

\textbf{Definition} (\texttt{infra\_82\_markVia\_general}). The small mark read through \texttt{σ}, as a tuple over \texttt{M₂.X}.

\textbf{Theorem} (\texttt{infra\_82\_sgt\_uncommon\_general}). Reindex a Galois equality to the common index \texttt{q.idx} (\texttt{infra\_73\_sgt\_uncommon}, general \texttt{W}).

\textbf{Theorem} (\texttt{infra\_82\_sgt\_trans\_amalg\_general}). Galois transitivity at one base level when every host sits at the amalgamation level \texttt{μ}.

\textbf{Theorem} (\texttt{infra\_82\_sgt\_pull\_mark\_general}). Pull a Galois equality of a carried mark back along a marked arrow: the carried mark of \texttt{N} read over \texttt{M.X} along \texttt{f.onX} and the mark of \texttt{M} have the same type over \texttt{M.X} (the witness is \texttt{f.onY} followed by the old witness).

\textbf{Theorem} (\texttt{infra\_82\_sgt\_collapse\_general}). Collapse the two matchings of a Galois equality into one matching \texttt{φ}.

\textbf{Theorem} (\texttt{infra\_82\_reflect\_pointwise\_general}). Under the hypotheses displayed in its signature, \texttt{r1.symm (a1.symm (aN (rN (rN.symm (aN.symm (a2 (r2 (r2.symm (a2.symm (a1 (r1 j))))))))))) = j}.

\textbf{Theorem} (\texttt{infra\_82\_mark\_reflect\_general}). \textasteriskcentered{}\textasteriskcentered{}Marks reflect from a larger level (general \texttt{W the source f₁ : M₁ → N₁}, \texttt{f₂ : M₂ → N₂} and a marked arrow \texttt{β : N₁ → N₂} matching the marks along \texttt{f₁⁻¹ ∘ σ ∘ f₂}: every structural isomorphism \texttt{e : M₁.X ≅ M₂.X} carries \texttt{tp(b₁/M₁.X)} to the type of \texttt{M₂}'s mark read through \texttt{σ}. Proof: port of \texttt{infra\_82\_mark\_reflect\_single}; its positional step is \texttt{infra\_82\_mark\_positional\_general} (uniqueness plus \texttt{infra\_82\_mark\_tied\_general}), its Galois transitivities are \texttt{General.isolation\_trans} at the amalgamation levels \texttt{N₂.μ} and \texttt{M₁.μ}, and the iso step is \texttt{infra\_82\_mark\_type\_iso\_general}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/ReflectGeneral.lean}{AEC/Section8/ReflectGeneral.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The numbered results of Section 8}{The numbered results of Section 8}}\label{lean:AEC.Section8.Results}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_mark_positional_general} (sections/08-marked-increments.tex, lines 65--70).}\par\smallskip

Shared defs/setup live in \texttt{ResultsSupport.lean}.

\textbf{Theorem} (\texttt{lemma\_8\_2}). An isomorphism e : X ≅ X′ extends to an isomorphism (X, Y, b) ≅ (X′, Y′, b′). More precisely, for bounded tuples t and t′ in the respective pair structures, such an extension can take t to t′ if and only if e takes the indicated base entries to their counterparts and transports tp(t, b/X) to tp(t′, b′/X′)." Hypotheses are the Section 8 conventions: the working package (Definition 5.2, \texttt{IsWorkingPackage}) and arrows = componentwise strong embeddings (\texttt{Section8Arrows}); an isomorphism is a vertexwise bijective arrow (\texttt{IsOrdinaryScheme}). The prescription is assumed to commute with isomorphisms (\texttt{StationaryPrescription.CommutesWithIso}, Definition 8.1). Section 8 packaging stays on this lemma). In clause (3) the marks are matched by list position along \texttt{σ} (a \texttt{MarkedArrow} carries \texttt{markMap}). Moreover, comparisons of bounded pair tuples are preserved and reflected when two pairs at one common small level are mapped to two pairs at a common larger eligible level. All tuple lengths and the bounds needed for the comparison are strictly below the smaller level." (clauses 4 and 5, via \texttt{PairOrbitEq}).

\textbf{Theorem} (\texttt{infra\_83\_assemble}). Under the hypotheses displayed in its signature, \texttt{Lemma83Conclusion W P}.

\textbf{Theorem} (\texttt{lemma\_8\_3}). Order embeddings give the componentwise arrows of Definition 8.1, also between such levels. Every marked pair at a level is isomorphic to a value of this template of that size." Hypotheses: the Section 8 conventions, with Lemma 8.2's standing hypotheses (\texttt{[CategoricalUnbounded K]}, \texttt{hTA}, \texttt{hcompIso}, \texttt{hElig};

\textbf{Theorem} (\texttt{infra\_84\_assemble}). Under the hypotheses displayed in its signature, \texttt{Lemma84Conclusion W P}.

\textbf{Theorem} (\texttt{lemma\_8\_4}). Suppose A ≤ U, A ≤ C, C ≤ T, T′ are underlying arrows, A, U are at level ν, and C, T, T′ are at level µ. Suppose (A, U, b) is a small marked pair inside T, its specified image (A, U′, b′) is inside T′, and the map U ≅ U′ fixes A. Suppose further that b/C and b′/C are the prescribed free extensions and corresponding bounded tuples of U, U′, jointly with the marks, have equal types over C. For each σ < ν there is a bound k(σ) < ν, uniform in these objects, with the following property. If v ∈ T and v′ ∈ T′ have length at most σ, their comparisons on joint tests from U and C of total size at most k(σ) determine their comparisons on all such tests of total size < ν. Tests in U′ are read by the specified map." Encoding: the small pair is \texttt{M} (\texttt{A = M.X}, \texttt{U = M.Y}, level \texttt{ν = M.μ}); its image is \texttt{M'} with a vertexwise bijective marked arrow \texttt{iso : M → M'} that fixes \texttt{A} over \texttt{C} (\texttt{iso.onX ≫ aC' = aC}); \texttt{b/C} is the prescribed type (\texttt{P.assign C}) read in \texttt{T} and in \texttt{T′}; tests are pairs \texttt{(ZU, ZC)} read in \texttt{T} by \texttt{uT}, \texttt{cT} and in \texttt{T′} by \texttt{iso.onY ≫ uT'}, \texttt{cT'}. \texttt{k} is chosen before the objects (uniformity). Hypotheses: the Section 8 conventions. Glue over \texttt{infra\_84\_assemble}.

\textbf{Theorem} (\texttt{infra\_85\_assemble}). Lemma 8.5: chain closure for marked pairs.

\textbf{Theorem} (\texttt{lemma\_8\_5}). Under the hypotheses displayed in its signature, \texttt{Lemma85Conclusion W P}.

\textbf{Theorem} (\texttt{infra\_86\_assemble}). Under the hypotheses displayed in its signature, \texttt{Theorem86Conclusion W DD P R}.

\textbf{Theorem} (\texttt{theorem\_8\_6}). Glue over \texttt{infra\_86\_assemble}. The back-and-forth identifies the actual map over the common base, and the strip argument retains its permitted realization rather than selecting an arbitrary carrier bijection.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Results.lean}{AEC/Section8/Results.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Mixed reflect general}{Mixed reflect general}}\label{lean:AEC.Section8.infra_82_mixed_reflect_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_mark_positional_general} (sections/08-marked-increments.tex, lines 65--70).}\par\smallskip

Mixed-level orbit reflection on the eligible subclass above its threshold.

\textbf{Theorem} (\texttt{infra\_82\_mixed\_reflect\_general}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hE : EligibleSubclass R T, ∀ (M₁ M₂ N₁ N₂ : MarkedPair K S W P) (f₁ : MarkedArrow K S W P M₁ N₁) (f₂ : MarkedArrow K S W P M₂ N₂), M₁.μ ∈ T → M₁.μ = M₂.μ → N₁.μ ∈ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mixed_reflect_general.lean}{AEC/Section8/infra\_82\_mixed\_reflect\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Same-level arrows preserve bounded pair orbits (Lemma 8.2, , 3327)}{Same-level arrows preserve bounded pair orbits (Lemma 8.2, , 3327)}}\label{lean:AEC.Section8.infra_82_orbit_same_level_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_mark_positional_general} (sections/08-marked-increments.tex, lines 65--70).}\par\smallskip

Same-level orbit preservation on the eligible subclass above its threshold.

\textbf{Theorem} (\texttt{infra\_82\_orbit\_same\_level\_general}). Same-level arrows preserve bounded pair orbits (Lemma 8.2, , 3327).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_orbit_same_level_general.lean}{AEC/Section8/infra\_82\_orbit\_same\_level\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.2 pointed clause, general-scheme partials}{Lemma 8.2 pointed clause, general-scheme partials}}\label{lean:AEC.Section8.Lemma82PointedGeneralSupport}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 74--78 --- proof of Lemma 8.2}
\emph{Proof.}\enspace Existence is Theorem~7.9 applied to the finite
prescription.  The pointed existence and uniqueness assertions follow
from Proposition~7.5: its back-and-forth form retains prescribed
bounded tuples with the same type together with the mark.  Necessity
of the displayed type condition follows from invariance.
\end{sourcequote}

The ← direction applies Prop 7.5 after extending all-domination to \texttt{X+(t,b)} and transporting the other side along the base isomorphism.

Prop 7.5(2) is \texttt{infra\_75\_iso\_arbitrary}: the union bijection over the common base respects its names by \texttt{ComponentwiseIso.overBase}. Section 8 packaging (\texttt{Section8Arrows}, prescriptions) stays on Lemma 8.2 tips that call the leaf. Path A remains \texttt{infra\_82\_prop75\_iso\_general} / \texttt{infra\_75\_iso}.

\textbf{Theorem} (\texttt{infra\_82\_inverse\_arrow\_general}). A vertexwise bijective system arrow has a two-sided inverse arrow (any shape).

\textbf{Theorem} (\texttt{infra\_82\_isolated\_absorb\_general}). Relative isolation of \texttt{b} over \texttt{(t, c)} gives relative isolation of \texttt{(t, b)} over \texttt{c}.

\textbf{Theorem} (\texttt{infra\_82\_allDominated\_absorb\_general}). All-domination over \texttt{X + b} gives all-domination over \texttt{X + (t, b)} for a bounded \texttt{t}.

\textbf{Theorem} (\texttt{infra\_82\_sameGalois\_restrict\_general}). Restricting both sides of a Galois equality along a base arrow (any scheme).

\textbf{Theorem} (\texttt{infra\_82\_isolated\_base\_iso\_general}). Relative isolation transfers along a base isomorphism (two-sided inverse \texttt{g}).

\textbf{Theorem} (\texttt{infra\_82\_isolated\_reindex\_mark\_general}). Relative isolation of \texttt{(b, c)} transfers to the reindexed mark \texttt{(b ∘ τ, c)}.

\textbf{Theorem} (\texttt{infra\_82\_pointed\_necessity}). Necessity half of the pointed pair-isomorphism test (invariance). General \texttt{W}.

\textbf{Theorem} (\texttt{infra\_82\_pointed\_sufficiency\_general}). Sufficiency half of the pointed pair-isomorphism test (← direction). Takes the mark-retention half of Prop 7.5(2) at the pair level (\texttt{h75}, from the first conjunct of \texttt{infra\_75\_iso\_arbitrary} on a closed tail). Section 8 packaging (\texttt{Section8Arrows}) stays here, not on the Prop 7.5 leaf.

\textbf{Theorem} (\texttt{infra\_82\_sgt\_trans\_level\_copy}). Glue \texttt{SameGaloisType t p} through an \texttt{exists\_level\_copy}-style witness of \texttt{p}, whose left host-map is \texttt{refl} on \texttt{p.host} and whose right host-map \texttt{hj : Y → p.host} satisfies \texttt{hj ∘ f = p.incl} and \texttt{hj (b i) = p.val i}. No amalgamation required.

\textbf{Theorem} (\texttt{infra\_82\_level\_copy\_witness}). Same-level copy of \texttt{p}, with the explicit \texttt{refl}/\texttt{hj} witness data of \texttt{exists\_level\_copy}.

\textbf{Theorem} (\texttt{infra\_82\_assign\_idx\_le}). Finite index of a stationary prescription (via \texttt{arity}).

\textbf{Definition} (\texttt{infra\_82\_markOverIso}). The mark of \texttt{N}, read over \texttt{M.X} along the base iso \texttt{e} and reindexed by \texttt{σ}.

\textbf{Theorem} (\texttt{infra\_82\_mark\_galois\_along\_empty}). Mark-only Galois type along a base iso when both marks are empty.

\textbf{Theorem} (\texttt{infra\_82\_sgt\_pempty\_of\_marks}). Lift mark-only Galois equality to the empty-extra (\texttt{PEmpty ⊕ \_}) form.

\textbf{Theorem} (\texttt{infra\_82\_mark\_galois\_along}). Mark Galois along a base isomorphism (Path A \texttt{iso\_single} bridge).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma82PointedGeneralSupport.lean}{AEC/Section8/Lemma82PointedGeneralSupport.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma82pointed general}{Lemma82pointed general}}\label{lean:AEC.Section8.Lemma82PointedGeneral}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma82PointedGeneralSupport} (sections/08-marked-increments.tex, lines 74--78).}\par\smallskip

Shared defs/setup live in \texttt{Lemma82PointedGeneralSupport.lean}.

The module introduces no declarations of its own; it collects the modules it imports into one namespace.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma82PointedGeneral.lean}{AEC/Section8/Lemma82PointedGeneral.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Necessity of the displayed type condition follows from invariance." General-\texttt{W} port of …}{Necessity of the displayed type condition follows from invariance." General-W port of ...}}\label{lean:AEC.Section8.Lemma82StepsSupport}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma82PointedGeneralSupport} (sections/08-marked-increments.tex, lines 74--78).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_82\_pointed\_eligible}). Necessity of the displayed type condition follows from invariance." General-\texttt{W} port of \texttt{infra\_82\_pointed\_single}. Necessity (\texttt{→}) is \texttt{infra\_82\_pointed\_necessity} (proved, scheme-general). Sufficiency (\texttt{←}) is \texttt{infra\_82\_pointed\_sufficiency\_general}; \texttt{infra\_82\_prop75\_baf\_arbitrary} only projects the tail). Section 8 hyps (\texttt{Section8Arrows}, prescription iso) stay on this tip; ordinary + package hyps on the leaf. Path A remains \texttt{infra\_82\_prop75\_iso\_general}.

\textbf{Theorem} (\texttt{infra\_82\_pointed\_general}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hT : Tail W.eligible T, ∀ (M N : MarkedPair K S W P) (e : SystemArrow K S (W.asSystem M.hμ M.X) (W.asSystem N.hμ N.X)), M.μ ∈ T → N.μ ∈ T → (∀ v, …}.

\textbf{Theorem} (\texttt{infra\_82\_closure\_bounds}). The smaller level cannot be required to lie in the output subclass \texttt{T}: its least member would have no such witness. The working-package clauses alone do not supply a countably closed \texttt{R}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma82StepsSupport.lean}{AEC/Section8/Lemma82StepsSupport.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Existence is Theorem 7.9 applied to the finite prescription}{Existence is Theorem 7.9 applied to the finite prescription}}\label{lean:AEC.Section8.infra_82_finite_realization}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma82PointedGeneralSupport} (sections/08-marked-increments.tex, lines 74--78).}\par\smallskip

This module establishes the following: Existence is Theorem 7.9 applied to the finite prescription.

\textbf{Theorem} (\texttt{infra\_82\_finite\_realization}). Existence is the finite clause of Theorem 7.9 (\texttt{general\_theorem\_7\_9\_scheme}) for the working scheme \texttt{W}, on the eligible subclass \texttt{R}. \texttt{CategoricalUnbounded K the source lemma\_8\_2}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_finite_realization.lean}{AEC/Section8/infra\_82\_finite\_realization.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.2, existence}{Lemma 8.2, existence}}\label{lean:AEC.Section8.infra_82_exists_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma82PointedGeneralSupport} (sections/08-marked-increments.tex, lines 74--78).}\par\smallskip

Existence is the finite clause of Theorem 7.9, fed to the proved reduction \texttt{infra\_82\_exists\_general\_of\_finite\_realization}.

\textbf{Theorem} (\texttt{infra\_82\_exists\_eligible}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hE : EligibleSubclass R T, ∀ μ (hμ : μ ∈ T) (X : W.Object μ ((EligibleSubclass.trans hE hR).1 hμ)), ∃ M : MarkedPair K S W P, M.μ = μ ∧ ∃ e : SystemArrow K S …}.

\textbf{Theorem} (\texttt{infra\_82\_exists\_general}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hT : Tail W.eligible T, ∀ μ (hμ : μ ∈ T) (X : W.Object μ (Tail.mem hT hμ)), ∃ M : MarkedPair K S W P, M.μ = μ ∧ ∃ e : SystemArrow K S (W.asSystem \_ X) (W.asSystem …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_exists_general.lean}{AEC/Section8/infra\_82\_exists\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Orbit same level mark pos}{Orbit same level mark pos}}\label{lean:AEC.Section8.infra_82_orbit_same_level_mark_pos}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma82PointedGeneralSupport} (sections/08-marked-increments.tex, lines 74--78).}\par\smallskip

Tied freeness of a nonempty mark along a same-level marked arrow. The arrow carries the mark and the inclusions commute, so this is \texttt{infra\_82\_mark\_push\_tied}. The mark is finite and every eligible level is infinite, so there is no positive threshold.

\textbf{Theorem} (\texttt{infra\_82\_orbit\_same\_level\_mark\_pos}). Under the hypotheses displayed in its signature, \texttt{∃ θ : Cardinal.\{u\}, ∀ (M N : MarkedPair K S W P) (f : MarkedArrow K S W P M N), M.μ ∈ R → θ ≤ M.μ → M.μ = N.μ → Nonempty M.bIdx → AEC.General.IsTiedFreeMixed f.onX …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_orbit_same_level_mark_pos.lean}{AEC/Section8/infra\_82\_orbit\_same\_level\_mark\_pos.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The prescribed type of the mark in the second base is the free extension of its type in (I)}{The prescribed type of the mark in the second base is the free extension of its type in (I)}}\label{lean:AEC.Section8.infra_82_mark_tied_general}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 80--85 --- proof of Lemma 8.2}
Suppose first that a pair maps to another pair at the same level.
The prescribed type of the mark in the second base is the free
extension of its type in the first base.  For each bounded \(t\) in
the first upper object, Lemma~7.2 therefore says
that its joint type with the mark in the second base is the free
extension of its old joint type.
\end{sourcequote}

This module establishes the following: "The prescribed type of the mark in the second base is the free extension of its type in.

\textbf{Theorem} (\texttt{infra\_82\_mark\_tied\_general}). \textbf{The mark is carried to a tied free extension (any levels \texttt{ν ≤ μ}).} If \texttt{b} in \texttt{HA ⊇ A} realizes \texttt{p\_A}, \texttt{bN} in \texttt{HB ⊇ B} realizes \texttt{p\_B}, and a commuting pair of arrows carries \texttt{b} to \texttt{bN} read through \texttt{σ} ("taking the mark to the mark", Definition 8.1), then the type of the carried mark over \texttt{B} is a tied free extension of the type of \texttt{b} over \texttt{A the source TiedAlongGeneral}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mark_tied_general.lean}{AEC/Section8/infra\_82\_mark\_tied\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The prescribed type of the mark in the second base is the free extension of its type in the first base}{The prescribed type of the mark in the second base is the free extension of its type in the first base}}\label{lean:AEC.Section8.infra_82_mark_push_tied}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_mark_tied_general} (sections/08-marked-increments.tex, lines 80--85).}\par\smallskip

This module establishes the following: The prescribed type of the mark in the second base is the free extension of its type in the first base.

\textbf{Theorem} (\texttt{infra\_82\_mark\_push\_tied}). The second mark is \texttt{bN} read through the mark matching \texttt{σ} ("taking the mark to the mark").

Proof: \texttt{infra\_82\_mark\_tied\_general} at \texttt{ν = μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mark_push_tied.lean}{AEC/Section8/infra\_82\_mark\_push\_tied.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The prescribed type of the mark in the second base is the free extension of its type in (II)}{The prescribed type of the mark in the second base is the free extension of its type in (II)}}\label{lean:AEC.Section8.infra_82_mixed_compute_marg}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_mark_tied_general} (sections/08-marked-increments.tex, lines 80--85).}\par\smallskip

- note: any-scheme port of \texttt{infra\_82\_mark\_transport\_cross\_single the source infra\_82\_mark\_positional\_general} (positional form), \texttt{infra\_82\_mark\_type\_iso\_general} (isomorphism invariance), and Galois transitivity at the common level of the \texttt{N}s (\texttt{infra\_82\_sgt\_trans\_amalg\_general}, amalgamation from \texttt{infra\_79s\_amalgam\_subclass}).

\textbf{Theorem} (\texttt{infra\_82\_mixed\_compute\_marg}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ \_hT : EligibleSubclass R T, ∀ (M₁ M₂ N₁ N₂ : MarkedPair K S W P) (f₁ : MarkedArrow K S W P M₁ N₁) (f₂ : MarkedArrow K S W P M₂ N₂) (α : MarkedArrow K S W P M₁ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mixed_compute_marg.lean}{AEC/Section8/infra\_82\_mixed\_compute\_marg.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Orbit same level joint}{Orbit same level joint}}\label{lean:AEC.Section8.infra_82_orbit_same_level_joint}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_mark_tied_general} (sections/08-marked-increments.tex, lines 80--85).}\par\smallskip

For each bounded t in the first upper object, Lemma 7.2 therefore says that its joint type with the mark in the second base is the free extension of its old joint type. An empty list is the mark after reindexing. A nonempty list holds on the testing tail.

\textbf{Theorem} (\texttt{infra\_82\_orbit\_same\_level\_joint}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ \_hT : EligibleSubclass R T, ∀ (M N : MarkedPair K S W P) (f : MarkedArrow K S W P M N), M.μ ∈ T → M.μ = N.μ → AEC.General.IsTiedFreeMixed f.onX (asTuple M.incl …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_orbit_same_level_joint.lean}{AEC/Section8/infra\_82\_orbit\_same\_level\_joint.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Orbit same level mark}{Orbit same level mark}}\label{lean:AEC.Section8.infra_82_orbit_same_level_mark}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_mark_tied_general} (sections/08-marked-increments.tex, lines 80--85).}\par\smallskip

The prescribed type of the mark in the second base is the free extension of its type in the first base. An empty mark is the diagram of the parameters. A nonempty mark is a separate tip.

\textbf{Theorem} (\texttt{infra\_82\_orbit\_same\_level\_mark}). Under the hypotheses displayed in its signature, \texttt{∃ θ : Cardinal.\{u\}, ∀ (M N : MarkedPair K S W P) (f : MarkedArrow K S W P M N), M.μ ∈ R → θ ≤ M.μ → M.μ = N.μ → AEC.General.IsTiedFreeMixed f.onX (asTuple M.incl …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_orbit_same_level_mark.lean}{AEC/Section8/infra\_82\_orbit\_same\_level\_mark.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Orbit diagram}{Orbit diagram}}\label{lean:AEC.Section8.infra_82_orbit_diagram}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 85--89 --- proof of Lemma 8.2}
Choose bounded approximation lists
in the old base computing this joint type and its mark marginal at
the needed testing arities, and include the base entries of \(t\).
An isomorphism of the two bases matching these lists exists by bounded
diagram homogeneity in \(\mathcal C\).
\end{sourcequote}

For a same-level marked arrow \texttt{f : M → N} and a pair automorphism \texttt{α} of \texttt{M} fixing the mark positions and carrying \texttt{t₁} to \texttt{t₂}, the joints of the image mark with \texttt{f t₁} and with \texttt{f t₂}, extended by the image of a base list, have the same diagram in \texttt{N.Y}.

\textbf{Theorem} (\texttt{infra\_82\_orbit\_diagram}). Under the hypotheses displayed in its signature, \texttt{W.DiagramEq (X := N.Y) (Y := N.Y) (seqJoint (seqJoint (fun k => N.b (f.markMap k)) (fun i => f.onY.mapOcc (t₁ i))) (fun j => N.incl.mapOcc (f.onX.mapOcc (Z j)))) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_orbit_diagram.lean}{AEC/Section8/infra\_82\_orbit\_diagram.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The two image joints, with the second parameter list read along the base automorphism that carries \texttt{f Z} to …}{The two image joints, with the second parameter list read along the base automorphism that carries f Z to ...}}\label{lean:AEC.Section8.infra_82_base_homogeneity}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_orbit_diagram} (sections/08-marked-increments.tex, lines 85--89).}\par\smallskip

At one level, two images of a bounded list under marked arrows have the same diagram, so a structural automorphism of the target base carries one image to the other.

\textbf{Theorem} (\texttt{infra\_82\_base\_homogeneity}). Under the hypotheses displayed in its signature, \texttt{∃ e : SystemArrow K S (W.asSystem N.hμ N.X) (W.asSystem N.hμ N.X), W.IsStructIso (X := N.X) (Y := N.X) e ∧ ∀ j, e.mapOcc (f.onX.mapOcc (Z j)) = f.onX.mapOcc …}.

\textbf{Theorem} (\texttt{infra\_82\_image\_param\_diagram}). The two image joints, with the second parameter list read along the base automorphism that carries \texttt{f Z} to \texttt{f (α Z)}.

\textbf{Theorem} (\texttt{infra\_82\_image\_type\_diagram}). The parameter diagram is the pair of type-joints of the two image tuples on \texttt{f Z}: the joint carried by \texttt{f}, and the joint read back along the base automorphism.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_base_homogeneity.lean}{AEC/Section8/infra\_82\_base\_homogeneity.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Definition 8.1 "The assignment commutes with isomorphisms"}{Definition 8.1 "The assignment commutes with isomorphisms"}}\label{lean:AEC.Section8.infra_82_mark_type_iso_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_orbit_diagram} (sections/08-marked-increments.tex, lines 85--89).}\par\smallskip

This module establishes the following: Definition 8.1 "The assignment commutes with isomorphisms".

\textbf{Theorem} (\texttt{infra\_82\_sgt\_reindex\_general}). Reindex both matchings of a Galois equality by one further equivalence.

\textbf{Theorem} (\texttt{infra\_82\_sgt\_uncommon\_iso\_general}). Move the second matching of a Galois equality onto the first.

\textbf{Theorem} (\texttt{infra\_82\_mark\_type\_iso\_general}). \textbf{Structural isomorphisms of bases carry the mark's type (any scheme).} General-\texttt{W} port of \texttt{infra\_82\_mark\_type\_iso\_single}: if the prescription commutes with isomorphisms (Definition 8.1, ), a structural isomorphism \texttt{e : N₁.X ≅ N₂.X} of the bases of two marked pairs at one level carries \texttt{tp(b₁/N₁.X)} to \texttt{tp(b₂/N₂.X)}, the marks matched by list position through the realizations and \texttt{arity}. Theorem 6.6, ), as in \texttt{infra\_82\_mark\_type\_auto}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mark_type_iso_general.lean}{AEC/Section8/infra\_82\_mark\_type\_iso\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Orbit same level mark empty}{Orbit same level mark empty}}\label{lean:AEC.Section8.infra_82_orbit_same_level_mark_empty}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_orbit_diagram} (sections/08-marked-increments.tex, lines 85--89).}\par\smallskip

Tied freeness of an empty mark. There is no tuple entry to move, so a sequence-move of the parameters is already the diagram of their pushes along the two inclusions.

\textbf{Theorem} (\texttt{infra\_82\_orbit\_same\_level\_mark\_empty}). Under the hypotheses displayed in its signature, \texttt{∀ (M N : MarkedPair K S W P) (f : MarkedArrow K S W P M N), M.μ ∈ R → M.μ ≤ N.μ → IsEmpty M.bIdx → AEC.General.IsTiedFreeMixed f.onX (asTuple M.incl M.incl\_arrow M.b) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_orbit_same_level_mark_empty.lean}{AEC/Section8/infra\_82\_orbit\_same\_level\_mark\_empty.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Mixed mark}{Mixed mark}}\label{lean:AEC.Section8.infra_82_mixed_mark}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_orbit_diagram} (sections/08-marked-increments.tex, lines 85--89).}\par\smallskip

Tied freeness of a mark along a mixed-level marked arrow. An empty mark is the diagram of the parameters. A nonempty mark is a separate tip.

\textbf{Theorem} (\texttt{infra\_82\_mixed\_mark}). Under the hypotheses displayed in its signature, \texttt{∃ θ : Cardinal.\{u\}, ∀ (M N : MarkedPair K S W P) (f : MarkedArrow K S W P M N), M.μ ∈ R → θ ≤ M.μ → N.μ ∈ R → M.μ < N.μ → AEC.General.IsTiedFreeMixed f.onX (asTuple …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mixed_mark.lean}{AEC/Section8/infra\_82\_mixed\_mark.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Mixed preserve lift mark}{Mixed preserve lift mark}}\label{lean:AEC.Section8.infra_82_mixed_preserve_lift_mark}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_orbit_diagram} (sections/08-marked-increments.tex, lines 85--89).}\par\smallskip

An empty extra list does not change the mark. Tied freeness of the mark along a mixed-level arrow is tied freeness of its joint with that empty list: the joint is the mark reindexed along \texttt{bIdx ⊕ ι ≃ bIdx}, and the mark matching is \texttt{markMap}.

\textbf{Theorem} (\texttt{infra\_82\_mixed\_preserve\_lift\_mark}). Under the hypotheses displayed in its signature, \texttt{∀ (M N : MarkedPair K S W P) (f : MarkedArrow K S W P M N), M.μ ∈ R → AEC.General.IsTiedFreeMixed f.onX (asTuple M.incl M.incl\_arrow M.b) (asTuple N.incl N.incl\_arrow …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mixed_preserve_lift_mark.lean}{AEC/Section8/infra\_82\_mixed\_preserve\_lift\_mark.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Orbit same level lists}{Orbit same level lists}}\label{lean:AEC.Section8.infra_82_orbit_same_level_lists}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_orbit_diagram} (sections/08-marked-increments.tex, lines 85--89).}\par\smallskip

Choose bounded approximation lists in the old base computing this joint type and its mark marginal at the needed testing arities, and include the base entries of t. An isomorphism of the two bases matching these lists exists by bounded diagram homogeneity in C.

\textbf{Theorem} (\texttt{infra\_82\_orbit\_same\_level\_lists}). Under the hypotheses displayed in its signature, \texttt{∃ θ : Cardinal.\{u\}, ∀ (M N : MarkedPair K S W P) (f : MarkedArrow K S W P M N), M.μ ∈ R → θ ≤ M.μ → M.μ = N.μ → ∀ \{ι : Type u\} (t₁ : ι → Occurrence K S (W.asSystem M.hμ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_orbit_same_level_lists.lean}{AEC/Section8/infra\_82\_orbit\_same\_level\_lists.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Same-level arrows preserve bounded pair orbits (Lemma 8.2, )}{Same-level arrows preserve bounded pair orbits (Lemma 8.2, )}}\label{lean:AEC.Section8.infra_82_orbit_same_level_above}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_orbit_diagram} (sections/08-marked-increments.tex, lines 85--89).}\par\smallskip

Same-level arrows preserve bounded pair orbits.

Suppose first that a pair maps to another pair at the same level. The prescribed type of the mark in the second base is the free extension of its type in the first base. For each bounded t in the first upper object, Lemma 7.2 therefore says that its joint type with the mark in the second base is the free extension of its old joint type. Choose bounded approximation lists in the old base computing this joint type and its mark marginal at the needed testing arities, and include the base entries of t. An isomorphism of the two bases matching these lists exists by bounded diagram homogeneity in C. The approximation calculation and the testing bound show that it transports the whole joint type. The first part of the Lemma gives an isomorphism of the pairs taking the old tuple to its image.

\textbf{Theorem} (\texttt{infra\_82\_orbit\_same\_level\_above}). Same-level arrows preserve bounded pair orbits (Lemma 8.2, ).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_orbit_same_level_above.lean}{AEC/Section8/infra\_82\_orbit\_same\_level\_above.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Orbit same level joint pos}{Orbit same level joint pos}}\label{lean:AEC.Section8.infra_82_orbit_same_level_joint_pos}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_orbit_diagram} (sections/08-marked-increments.tex, lines 85--89).}\par\smallskip

Tied freeness of the mark joint with a nonempty bounded list, on the testing tail.

\textbf{Theorem} (\texttt{infra\_82\_orbit\_same\_level\_joint\_pos}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ \_hT : EligibleSubclass R T, ∀ (M N : MarkedPair K S W P) (f : MarkedArrow K S W P M N), M.μ ∈ T → M.μ = N.μ → AEC.General.IsTiedFreeMixed f.onX (asTuple M.incl …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_orbit_same_level_joint_pos.lean}{AEC/Section8/infra\_82\_orbit\_same\_level\_joint\_pos.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Joint ext}{Joint ext}}\label{lean:AEC.Section8.infra_82_joint_ext}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 89--92 --- proof of Lemma 8.2}
The approximation calculation
and the testing bound show that it transports the whole joint type.
The first part of the Lemma gives an isomorphism of the pairs taking
the old tuple to its image.
\end{sourcequote}

A marked arrow carries the joint of the mark with a list to the joint of the image mark with the image list. Reading the image joint back along the base arrow recovers the original joint.

\textbf{Theorem} (\texttt{infra\_82\_joint\_ext}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType (asTuple M.incl M.incl\_arrow (seqJoint M.b t)) ((asTuple N.incl N.incl\_arrow (seqJoint (fun k => N.b (f.markMap k)) (fun i => f.onY.mapOcc (t …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_joint_ext.lean}{AEC/Section8/infra\_82\_joint\_ext.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Same-level orbit preservation, image step (Lemma 8.2, )}{Same-level orbit preservation, image step (Lemma 8.2, )}}\label{lean:AEC.Section8.infra_82_orbit_same_level_image}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_joint_ext} (sections/08-marked-increments.tex, lines 89--92).}\par\smallskip

The approximation calculation and the testing bound show that it transports the whole joint type. The first part of the Lemma gives an isomorphism of the pairs taking the old tuple to its image. An empty list is fixed by the identity of the target pair. A nonempty list is a separate tip.

\textbf{Theorem} (\texttt{infra\_82\_orbit\_same\_level\_image}). Same-level orbit preservation, image step (Lemma 8.2, ).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_orbit_same_level_image.lean}{AEC/Section8/infra\_82\_orbit\_same\_level\_image.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The first part of the Lemma gives an isomorphism of the pairs taking the old tuple to its image}{The first part of the Lemma gives an isomorphism of the pairs taking the old tuple to its image}}\label{lean:AEC.Section8.infra_82_orbit_same_level_image_test}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_joint_ext} (sections/08-marked-increments.tex, lines 89--92).}\par\smallskip

This module establishes the following: The first part of the Lemma gives an isomorphism of the pairs taking the old tuple to its image.

\textbf{Theorem} (\texttt{infra\_82\_orbit\_same\_level\_image\_test}). Lemma 8.2 proof, same level : "Choose bounded approximation lists in the old base computing this joint type and its mark marginal at the needed testing arities, and include the base entries of t. An isomorphism of the two bases matching these lists exists by bounded diagram homogeneity in C. The approximation calculation and the testing bound show that it transports the whole joint type. The first part of the Lemma gives an isomorphism of the pairs taking the old tuple to its image." The image joint \texttt{(b, f t₁)} is the free extension of \texttt{tp(b, t₁/M.X)} (\texttt{htied}), so the pushed list \texttt{f Z} computes it (Lemma 7.2 "Moreover", mixed form, 2827-2830, \texttt{infra\_72s\_mixed\_isolated}, with the mark marginal \texttt{hFree}); the automorphism \texttt{eα} of \texttt{N.X} matching the lists preserves the prescribed type of the mark (Definition 8.1, ) and the diagram over \texttt{f Z} (\texttt{hD}), hence the whole joint type; the base entries follow, and the first part of the Lemma (\texttt{infra\_82\_mixed\_preserve\_test} at the level of \texttt{N}) gives the pair isomorphism.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_orbit_same_level_image_test.lean}{AEC/Section8/infra\_82\_orbit\_same\_level\_image\_test.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Drop an empty summand from the front of a joint index}{Drop an empty summand from the front of a joint index}}\label{lean:AEC.Section8.infra_82_orbit_same_level_joint_empty}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_joint_ext} (sections/08-marked-increments.tex, lines 89--92).}\par\smallskip

Tied freeness of the mark joint with an empty list. The extra index is empty, so the joint is the mark reindexed along \texttt{bIdx ⊕ ι ≃ bIdx}, and tied freeness transports with the diagrams.

\textbf{Definition} (\texttt{jointEmptyAssoc}). Drop an empty summand from the front of a joint index.

\textbf{Theorem} (\texttt{infra\_82\_orbit\_same\_level\_joint\_empty}). Under the hypotheses displayed in its signature, \texttt{∀ (M N : MarkedPair K S W P) (f : MarkedArrow K S W P M N), M.μ ∈ R → AEC.General.IsTiedFreeMixed f.onX (asTuple M.incl M.incl\_arrow M.b) (asTuple N.incl N.incl\_arrow …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_orbit_same_level_joint_empty.lean}{AEC/Section8/infra\_82\_orbit\_same\_level\_joint\_empty.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The first part of the Lemma gives an isomorphism of the pairs taking the old tuple to its image." Base iso …}{The first part of the Lemma gives an isomorphism of the pairs taking the old tuple to its image." Base iso ...}}\label{lean:AEC.Section8.infra_82_iso_extend_general}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 94--100 --- proof of Lemma 8.2}
The argument also proves preservation when two small pairs with a
bounded match are mapped to a common larger level.  Their joint
types with the marks lift freely by the mixed-level form of
Lemma~7.2.  Matched small approximation lists
can be matched in the two large bases by underlying homogeneity.
Those lists compute the transported types, and the pair isomorphism
test applies at the large level.
\end{sourcequote}

\textbf{Theorem} (\texttt{infra\_82\_iso\_extend\_general}). The first part of the Lemma gives an isomorphism of the pairs taking the old tuple to its image." Base iso extends to a pair iso. Port of \texttt{infra\_82\_iso\_single} / \texttt{infra\_82\_pair\_extend}.

Specializes the pointed test at the empty extra tuple (\texttt{PEmpty}), after matching marks along the free-extension identification from \texttt{P.along}. Prop 7.5(2) enters through \texttt{infra\_82\_pointed\_general}.

\textbf{Theorem} (\texttt{infra\_82\_iso\_extend\_eligible}). Base isomorphism extends to a pair isomorphism on an eligible subclass of \texttt{R}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_iso_extend_general.lean}{AEC/Section8/infra\_82\_iso\_extend\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Mixed preserve lift}{Mixed preserve lift}}\label{lean:AEC.Section8.infra_82_mixed_preserve_lift}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_iso_extend_general} (sections/08-marked-increments.tex, lines 94--100).}\par\smallskip

An empty mark joint with an empty list is the diagram of the parameters. Any nonempty mark or nonempty list is a separate tip.

\textbf{Theorem} (\texttt{infra\_82\_mixed\_preserve\_lift}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ \_hT : EligibleSubclass R T, ∀ (M₁ M₂ N₁ N₂ : MarkedPair K S W P) (f₁ : MarkedArrow K S W P M₁ N₁) (f₂ : MarkedArrow K S W P M₂ N₂), M₁.μ ∈ T → M₁.μ = M₂.μ → N₁.μ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mixed_preserve_lift.lean}{AEC/Section8/infra\_82\_mixed\_preserve\_lift.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Mixed preserve match}{Mixed preserve match}}\label{lean:AEC.Section8.infra_82_mixed_preserve_match}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_iso_extend_general} (sections/08-marked-increments.tex, lines 94--100).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_82\_mixed\_preserve\_match}). Under the hypotheses displayed in its signature, \texttt{∃ θ : Cardinal.\{u\}, ∀ (M₁ M₂ N₁ N₂ : MarkedPair K S W P) (f₁ : MarkedArrow K S W P M₁ N₁) (f₂ : MarkedArrow K S W P M₂ N₂), M₁.μ ∈ R → θ ≤ M₁.μ → M₁.μ = M₂.μ → N₁.μ ∈ R …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mixed_preserve_match.lean}{AEC/Section8/infra\_82\_mixed\_preserve\_match.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Matched small approximation lists can be matched in the two large bases ... Those lists}{Matched small approximation lists can be matched in the two large bases ... Those lists}}\label{lean:AEC.Section8.infra_82_mixed_compute_diag}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_iso_extend_general} (sections/08-marked-increments.tex, lines 94--100).}\par\smallskip

- note: any-scheme port of \texttt{infra\_82\_orbit\_diagram\_cross\_single} (ComparisonSingle / PairOrbitSingle); same-level form \texttt{infra\_82\_orbit\_diagram} (proved).

\textbf{Theorem} (\texttt{infra\_82\_mixed\_compute\_diag}). Under the hypotheses displayed in its signature, \texttt{W.DiagramEq (X := N₁.Y) (Y := N₂.Y) (seqJoint (seqJoint (fun k => N₁.b (f₁.markMap k)) (fun i => f₁.onY.mapOcc (t₁ i))) (fun j => N₁.incl.mapOcc (f₁.onX.mapOcc (Z j)))) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mixed_compute_diag.lean}{AEC/Section8/infra\_82\_mixed\_compute\_diag.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Those lists compute the transported types, and the pair isomorphism test applies at the large level}{Those lists compute the transported types, and the pair isomorphism test applies at the large level}}\label{lean:AEC.Section8.infra_82_mixed_preserve_compute_type}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_iso_extend_general} (sections/08-marked-increments.tex, lines 94--100).}\par\smallskip

This module establishes the following: Those lists compute the transported types, and the pair isomorphism test applies at the large level.

\textbf{Theorem} (\texttt{infra\_82\_mixed\_preserve\_compute\_type}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ \_hT : EligibleSubclass R T, ∀ (M₁ M₂ N₁ N₂ : MarkedPair K S W P) (f₁ : MarkedArrow K S W P M₁ N₁) (f₂ : MarkedArrow K S W P M₂ N₂), M₁.μ ∈ T → M₁.μ = M₂.μ → N₁.μ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mixed_preserve_compute_type.lean}{AEC/Section8/infra\_82\_mixed\_preserve\_compute\_type.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Mixed preserve compute}{Mixed preserve compute}}\label{lean:AEC.Section8.infra_82_mixed_preserve_compute}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_iso_extend_general} (sections/08-marked-increments.tex, lines 94--100).}\par\smallskip

The Galois identification is a separate tip. A point of the image list that already lies on the base inclusion is matched by that identification, because the two amalgam maps commute with the inclusions and are injective.

\textbf{Theorem} (\texttt{mapOcc\_injective}). Under the hypotheses displayed in its signature, \texttt{a = b}.

\textbf{Theorem} (\texttt{infra\_82\_mixed\_preserve\_compute}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ \_hT : EligibleSubclass R T, ∀ (M₁ M₂ N₁ N₂ : MarkedPair K S W P) (f₁ : MarkedArrow K S W P M₁ N₁) (f₂ : MarkedArrow K S W P M₂ N₂), M₁.μ ∈ T → M₁.μ = M₂.μ → N₁.μ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mixed_preserve_compute.lean}{AEC/Section8/infra\_82\_mixed\_preserve\_compute.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Mixed preserve test}{Mixed preserve test}}\label{lean:AEC.Section8.infra_82_mixed_preserve_test}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_iso_extend_general} (sections/08-marked-increments.tex, lines 94--100).}\par\smallskip

The test is the right-to-left half of the pointed pair-isomorphism criterion. Proposition 7.5(2) supplies it on an eligible subclass, not on every level past a threshold.

\textbf{Theorem} (\texttt{infra\_82\_mixed\_preserve\_test}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hE : EligibleSubclass R T, ∀ (N₁ N₂ : MarkedPair K S W P), N₁.μ ∈ T → N₁.μ = N₂.μ → ∀ (e : SystemArrow K S (W.asSystem N₁.hμ N₁.X) (W.asSystem N₂.hμ N₂.X)) (he : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mixed_preserve_test.lean}{AEC/Section8/infra\_82\_mixed\_preserve\_test.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Mixed preserve above}{Mixed preserve above}}\label{lean:AEC.Section8.infra_82_mixed_preserve_above}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_iso_extend_general} (sections/08-marked-increments.tex, lines 94--100).}\par\smallskip

Mixed-level orbit preservation above one threshold inside an eligible subclass. The test holds on a subclass; the other three contribute a threshold, and the tail of the test subclass above that threshold carries all four.

\textbf{Theorem} (\texttt{infra\_82\_mixed\_preserve\_above}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hE : EligibleSubclass R T, ∀ (M₁ M₂ N₁ N₂ : MarkedPair K S W P) (f₁ : MarkedArrow K S W P M₁ N₁) (f₂ : MarkedArrow K S W P M₂ N₂), M₁.μ ∈ T → M₁.μ = M₂.μ → N₁.μ ∈ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mixed_preserve_above.lean}{AEC/Section8/infra\_82\_mixed\_preserve\_above.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Mixed preserve general}{Mixed preserve general}}\label{lean:AEC.Section8.infra_82_mixed_preserve_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_iso_extend_general} (sections/08-marked-increments.tex, lines 94--100).}\par\smallskip

Mixed-level orbit preservation on the eligible subclass above its threshold.

\textbf{Theorem} (\texttt{infra\_82\_mixed\_preserve\_general}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hE : EligibleSubclass R T, ∀ (M₁ M₂ N₁ N₂ : MarkedPair K S W P) (f₁ : MarkedArrow K S W P M₁ N₁) (f₂ : MarkedArrow K S W P M₂ N₂), M₁.μ ∈ T → M₁.μ = M₂.μ → N₁.μ ∈ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mixed_preserve_general.lean}{AEC/Section8/infra\_82\_mixed\_preserve\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma82steps}{Lemma82steps}}\label{lean:AEC.Section8.Lemma82Steps}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_iso_extend_general} (sections/08-marked-increments.tex, lines 94--100).}\par\smallskip

Shared defs/setup live in \texttt{Lemma82StepsSupport.lean}.

\textbf{Theorem} (\texttt{infra\_82\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hT : Tail W.eligible T, (∀ μ (hμ : μ ∈ T) (X : W.Object μ (Tail.mem hT hμ)), ∃ M : MarkedPair K S W P, M.μ = μ ∧ ∃ e : SystemArrow K S (W.asSystem \_ X) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma82Steps.lean}{AEC/Section8/Lemma82Steps.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Their joint types with the marks lift freely by the mixed-level form of Lemma 7.2 (I)}{Their joint types with the marks lift freely by the mixed-level form of Lemma 7.2 (I)}}\label{lean:AEC.Section8.infra_82_mixed_mark_pos}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_iso_extend_general} (sections/08-marked-increments.tex, lines 94--100).}\par\smallskip

This module establishes the following: Their joint types with the marks lift freely by the mixed-level form of Lemma 7.2.

\textbf{Theorem} (\texttt{infra\_82\_mixed\_mark\_pos}). Lemma 8.2 proof, : "Their joint types with the marks lift freely by the mixed-level form of Lemma 7.2" — the mark marginal. Proof: \texttt{infra\_82\_mark\_tied\_general} at levels \texttt{M.μ < N.μ} (no threshold needed, \texttt{θ = 0}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mixed_mark_pos.lean}{AEC/Section8/infra\_82\_mixed\_mark\_pos.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Their joint types with the marks lift freely by the mixed-level form of Lemma 7.2 (II)}{Their joint types with the marks lift freely by the mixed-level form of Lemma 7.2 (II)}}\label{lean:AEC.Section8.infra_82_mixed_preserve_lift_list}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_iso_extend_general} (sections/08-marked-increments.tex, lines 94--100).}\par\smallskip

This module establishes the following: Their joint types with the marks lift freely by the mixed-level form of Lemma 7.2.

\textbf{Theorem} (\texttt{infra\_82\_mixed\_preserve\_lift\_list}). Assembly: Lemma 7.2 mixed (\texttt{infra\_72s\_tied\_of\_isolated\_mixed}) applied to the joint \texttt{(b, t)} (isolated relative to \texttt{b} by all-domination, Definition 7.4) with the marginal from \texttt{infra\_82\_mark\_tied\_general}, then reindexed to \texttt{N.b} by the mark matching.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mixed_preserve_lift_list.lean}{AEC/Section8/infra\_82\_mixed\_preserve\_lift\_list.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Same-level orbit preservation, positive-length case (Lemma 8.2, )}{Same-level orbit preservation, positive-length case (Lemma 8.2, )}}\label{lean:AEC.Section8.infra_82_orbit_same_level_image_vertex}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_iso_extend_general} (sections/08-marked-increments.tex, lines 94--100).}\par\smallskip

A nonempty bounded list in a scheme with at least one vertex is carried to the same orbit by a same-level marked arrow when its joint with the mark is the tied free extension and an isolating fragment has been matched on the bases. The type-joints of the two image lists agree; the pair orbit is \texttt{infra\_82\_orbit\_same\_level\_image\_test}.

\textbf{Theorem} (\texttt{infra\_82\_orbit\_same\_level\_image\_vertex}). Same-level orbit preservation, positive-length case (Lemma 8.2, ).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_orbit_same_level_image_vertex.lean}{AEC/Section8/infra\_82\_orbit\_same\_level\_image\_vertex.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Each list computes the free extension of its small type there}{Each list computes the free extension of its small type there}}\label{lean:AEC.Section8.infra_82_reflect_large_swap}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_iso_extend_general} (sections/08-marked-increments.tex, lines 94--100).}\par\smallskip

This module establishes the following: Each list computes the free extension of its small type there.

\textbf{Theorem} (\texttt{infra\_82\_reflect\_large\_swap}). Lemma 8.2 proof, reflection : "Match that test upstairs over both approximation lists. Each list computes the free extension of its small type there". The image joint \texttt{(b, f t)} over the large base \texttt{N.X} is the free extension of \texttt{tp(b, t/M.X)} (Lemma 7.2, mixed form, ), so the pushed small approximation list \texttt{f Z₂} computes it (Lemma 7.2 "Moreover", ). Consequently two bounded lists \texttt{L}, \texttt{L'} of \texttt{N.X} with one diagram over \texttt{f Z₂} have one diagram together with the image joint: underlying homogeneity (Definition 5.2(3)) gives an automorphism of \texttt{N.X} fixing \texttt{f Z₂} and taking \texttt{L} to \texttt{L'}; it preserves the prescribed type of the mark (Definition 8.1, ) and the diagram over \texttt{f Z₂}, hence the whole joint type.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_reflect_large_swap.lean}{AEC/Section8/infra\_82\_reflect\_large\_swap.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Mixed reflect transport}{Mixed reflect transport}}\label{lean:AEC.Section8.infra_82_mixed_reflect_transport}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 102--106 --- proof of Lemma 8.2}
For reflection, let a large pair isomorphism match the two images.
It transports the first small approximation list into the second
large base.  Inside the second small base, realize a copy of this list
over the second small approximation list and the required base
entries.
\end{sourcequote}

It transports the first small approximation list into the second large base.

\textbf{Theorem} (\texttt{infra\_82\_mixed\_reflect\_transport}). Under the hypotheses displayed in its signature, \texttt{∃ θ : Cardinal.\{u\}, ∀ (M₁ M₂ N₁ N₂ : MarkedPair K S W P) (f₁ : MarkedArrow K S W P M₁ N₁) (f₂ : MarkedArrow K S W P M₂ N₂), M₁.μ ∈ R → θ ≤ M₁.μ → M₁.μ = M₂.μ → N₁.μ ∈ R …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mixed_reflect_transport.lean}{AEC/Section8/infra\_82\_mixed\_reflect\_transport.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Mixed preserve lift empty}{Mixed preserve lift empty}}\label{lean:AEC.Section8.infra_82_mixed_preserve_lift_empty}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 106--110 --- proof of Lemma 8.2}
This is a bounded realization problem: the diagram of the
second list is unchanged under its mixed embedding, and mixed
saturation in the underlying scheme realizes the joint diagram.
Small-level homogeneity extends this match to an isomorphism of the
small bases.
\end{sourcequote}

Tied freeness of an empty mark joint with an empty list, along a mixed-level marked arrow. There is no tuple entry, so a sequence-move of the parameters is the diagram of their pushes along the two inclusions.

\textbf{Theorem} (\texttt{infra\_82\_mixed\_preserve\_lift\_empty}). Under the hypotheses displayed in its signature, \texttt{∀ (M N : MarkedPair K S W P) (f : MarkedArrow K S W P M N), M.μ ∈ R → N.μ ∈ R → M.μ ≤ N.μ → ∀ \{ι : Type u\} (t : ι → Occurrence K S (W.asSystem M.hμ M.Y)), IsEmpty M.bIdx …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mixed_preserve_lift_empty.lean}{AEC/Section8/infra\_82\_mixed\_preserve\_lift\_empty.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Mixed preserve lift rest}{Mixed preserve lift rest}}\label{lean:AEC.Section8.infra_82_mixed_preserve_lift_rest}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_mixed_preserve_lift_empty} (sections/08-marked-increments.tex, lines 106--110).}\par\smallskip

Tied freeness of a joint that has either a nonempty mark or a nonempty extra list, along mixed-level marked arrows. An empty list is the mark. A nonempty list is a separate tip.

\textbf{Theorem} (\texttt{infra\_82\_mixed\_preserve\_lift\_rest}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ \_hT : EligibleSubclass R T, ∀ (M₁ M₂ N₁ N₂ : MarkedPair K S W P) (f₁ : MarkedArrow K S W P M₁ N₁) (f₂ : MarkedArrow K S W P M₂ N₂), M₁.μ ∈ T → M₁.μ = M₂.μ → N₁.μ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mixed_preserve_lift_rest.lean}{AEC/Section8/infra\_82\_mixed\_preserve\_lift\_rest.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Mixed reflect homo}{Mixed reflect homo}}\label{lean:AEC.Section8.infra_82_mixed_reflect_homo}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_mixed_preserve_lift_empty} (sections/08-marked-increments.tex, lines 106--110).}\par\smallskip

Small-level homogeneity extends this match to an isomorphism of the small bases.

\textbf{Theorem} (\texttt{infra\_82\_mixed\_reflect\_homo}). Under the hypotheses displayed in its signature, \texttt{∃ θ : Cardinal.\{u\}, ∀ (M₁ M₂ : MarkedPair K S W P), M₁.μ ∈ R → θ ≤ M₁.μ → M₁.μ = M₂.μ → ∀ \{γ : Type u\} (Z : γ → Occurrence K S (W.asSystem M₁.hμ M₁.X)) (Wcopy : γ → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mixed_reflect_homo.lean}{AEC/Section8/infra\_82\_mixed\_reflect\_homo.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.2 proof, reflection : "Inside the second small base, realize a copy of this list over the second …}{Lemma 8.2 proof, reflection : "Inside the second small base, realize a copy of this list over the second ...}}\label{lean:AEC.Section8.infra_82_mixed_reflect_realize}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_mixed_preserve_lift_empty} (sections/08-marked-increments.tex, lines 106--110).}\par\smallskip

Inside the second small base, realize a copy of this list over the second small approximation list and the required base entries. This is a bounded realization problem: the diagram of the second list is unchanged under its mixed embedding, and mixed saturation in the underlying scheme realizes the joint diagram.

\textbf{Theorem} (\texttt{infra\_82\_mixed\_reflect\_realize}). Lemma 8.2 proof, reflection : "Inside the second small base, realize a copy of this list over the second small approximation list and the required base entries. Proof: \texttt{f₂} preserves the diagram of \texttt{Z₂} ("unchanged under its mixed embedding"), saturation (Definition 5.2(3), \texttt{IsSaturated}) realizes the joint diagram in an extension, and same-level homogeneity pulls it back into \texttt{M₂.X} (the argument of \texttt{General.general\_615\_saturated\_in\_object}, "Consequently all objects at any one eligible level are isomorphic").

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mixed_reflect_realize.lean}{AEC/Section8/infra\_82\_mixed\_reflect\_realize.lean}}\par\smallskip

\subsubsection{\texorpdfstring{To check that the small isomorphism transports the types, test a parameter tuple of the size required by the … (II)}{To check that the small isomorphism transports the types, test a parameter tuple of the size required by the ... (II)}}\label{lean:AEC.Section8.infra_82_reflect_small_type}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 112--116 --- proof of Lemma 8.2}
To check that the small isomorphism transports the types, test a
parameter tuple of the size required by the uniform testing bound.
Match that test upstairs over both approximation lists.  Each
list computes the free extension of its small type there, and the
large pair isomorphism identifies the answers.
\end{sourcequote}

This module establishes the following: To check that the small isomorphism transports the types, test a parameter tuple of the size required by the uniform testing bound. Match that test upstairs over both approximation lists.

\textbf{Theorem} (\texttt{infra\_82\_rst\_incl}). A marked arrow commutes with the inclusions, on occurrences.

\textbf{Theorem} (\texttt{infra\_82\_reflect\_small\_type}). Lemma 8.2 proof, reflection : "To check that the small isomorphism transports the types, test a parameter tuple of the size required by the uniform testing bound. Match that test upstairs over both approximation lists. Each list computes the free extension of its small type there, and the large pair isomorphism identifies the answers. Transport back to the small bases. The answers agree on all tests up to the bound, and Theorem 6.6 identifies the whole types." The small isomorphism \texttt{e} carries the first small approximation list \texttt{Z} (isolating the joint \texttt{(b₁, t₁)}, all-domination) to the copy \texttt{Wcopy}, realized in the second small base jointly with the second small approximation list \texttt{Z₂} . The test is \texttt{Z} itself: its diagram with \texttt{(b₁, t₁)} goes upstairs along the large pair isomorphism \texttt{β ∘ f₁} to the diagram of \texttt{β f₁ Z} with the image joint \texttt{f₂(b₂, t₂)}; the diagram of \texttt{Wcopy} with \texttt{(b₂, t₂)} goes upstairs along \texttt{f₂} to that of \texttt{f₂ Wcopy}; the second list computes the image joint (\texttt{infra\_82\_reflect\_large\_swap}), and \texttt{f₂ Wcopy}, \texttt{β f₁ Z} have one diagram over \texttt{f₂ Z₂}, so the answers agree. The mark marginal is \texttt{infra\_82\_mark\_reflect\_general}, and the isolating list \texttt{Z} identifies the whole types (Lemma 7.2 / Definition 7.4, Theorem 6.6).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_reflect_small_type.lean}{AEC/Section8/infra\_82\_reflect\_small\_type.lean}}\par\smallskip

\subsubsection{\texorpdfstring{To check that the small isomorphism transports the types, test a parameter tuple of the size required by the … (I)}{To check that the small isomorphism transports the types, test a parameter tuple of the size required by the ... (I)}}\label{lean:AEC.Section8.infra_82_mixed_reflect_types}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_reflect_small_type} (sections/08-marked-increments.tex, lines 112--116).}\par\smallskip

This module establishes the following: To check that the small isomorphism transports the types, test a parameter tuple of the size required by the uniform testing bound.

\textbf{Theorem} (\texttt{infra\_82\_mixed\_reflect\_types}). Lemma 8.2 proof, reflection : "To check that the small isomorphism transports the types, test a parameter tuple of the size required by the uniform testing bound. Match that test upstairs over both approximation lists. Each list computes the free extension of its small type there, and the large pair isomorphism identifies the answers. Transport back to the small bases. The answers agree on all tests up to the bound, and Theorem 6.6 identifies the whole types. The levels are those of an eligible subclass \texttt{T} of \texttt{R}; \texttt{[CategoricalUnbounded K]} and the Definition 8.1 hypothesis \texttt{hTA}  are threaded as in \texttt{infra\_82\_mixed\_preserve\_lift\_list}. Both are standing assumptions of Section 8 and already hypotheses of \texttt{lemma\_8\_2} / \texttt{Lemma82Steps} / \texttt{infra\_82\_remaining the source IsOrdinaryScheme}, Definition 5.2) and

(\texttt{hElig}). Proof: the small-level type match is \texttt{infra\_82\_reflect\_small\_type}; the base entries follow from it (as at the end of \texttt{infra\_82\_mixed\_preserve\_compute}); then the small pair isomorphism test.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mixed_reflect_types.lean}{AEC/Section8/infra\_82\_mixed\_reflect\_types.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the reflection paragraph of Lemma 8.2 }{Assembly of the reflection paragraph of Lemma 8.2}}\label{lean:AEC.Section8.infra_82_mixed_reflect_above}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_reflect_small_type} (sections/08-marked-increments.tex, lines 112--116).}\par\smallskip

For reflection, let a large pair isomorphism match the two images. It transports the first small approximation list into the second large base. Inside the second small base, realize a copy of this list over the second small approximation list and the required base entries. This is a bounded realization problem: the diagram of the second list is unchanged under its mixed embedding, and mixed saturation in the underlying scheme realizes the joint diagram. Small-level homogeneity extends this match to an isomorphism of the small bases.

To check that the small isomorphism transports the types, test a parameter tuple of the size required by the uniform testing bound. Match that test upstairs over both approximation lists. Each list computes the free extension of its small type there, and the large pair isomorphism identifies the answers. Transport back to the small bases. The answers agree on all tests up to the bound, and Theorem 6.6 identifies the whole types. Apply the small pair isomorphism test. All lists used have bounds in the input arities; closure puts them below the small level.

\textbf{Theorem} (\texttt{infra\_82\_mixed\_reflect\_above}). Assembly of the reflection paragraph of Lemma 8.2 .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_mixed_reflect_above.lean}{AEC/Section8/infra\_82\_mixed\_reflect\_above.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Orbit same level image empty}{Orbit same level image empty}}\label{lean:AEC.Section8.infra_82_orbit_same_level_image_empty}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_reflect_small_type} (sections/08-marked-increments.tex, lines 112--116).}\par\smallskip

An empty list of points is fixed by the identity of the target pair. There is no entry for the marked arrow to move, so the two image lists lie in one orbit.

\textbf{Theorem} (\texttt{infra\_82\_orbit\_same\_level\_image\_empty}). Under the hypotheses displayed in its signature, \texttt{∀ (M N : MarkedPair K S W P) (f : MarkedArrow K S W P M N), M.μ ∈ R → M.μ = N.μ → ∀ \{ι : Type u\} (t₁ t₂ : ι → Occurrence K S (W.asSystem M.hμ M.Y)), IsEmpty ι → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_orbit_same_level_image_empty.lean}{AEC/Section8/infra\_82\_orbit\_same\_level\_image\_empty.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 116--120 --- proof of Lemma 8.2}
Transport back to
the small bases.  The answers agree on all tests up to the bound, and
Theorem~6.6 identifies the whole types.  Apply the small
pair isomorphism test.  All lists used have bounds in the input
arities; closure puts them below the small level.
\end{sourcequote}

\subsection{\texorpdfstring{A template before chain closure}{A template before chain closure}}\label{sub:8.1}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 125--130}
We first construct a template whose individual values are marked
pairs.  The proof first transfers isolation for tuples with a common
finite bound on the support of each entry, then removes that restriction
by embedding into an all-dominated object.  Neither step uses chain
closure for marked pairs.  That remaining assertion is proved only after
the two-part testing bound is available.
\end{sourcequote}

\subsubsection{\texorpdfstring{Lemma 8.3: generic Ehrenfeucht–Mostowski extension of finite pieces (first step)}{Lemma 8.3: generic EhrenfeuchtMostowski extension of finite pieces (first step)}}\label{lean:AEC.Section8.EMExtend83}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 134--139 --- Lemma 8.3}
\textbf{Lemma 8.3} (The marked-pair template).\enspace There is a fixed set-sized finitary term template \(F^b\) such that,
on a further class of sufficiently closed eligible levels, its
values on well-orders are objects of \(\mathcal C^b\).  Order
embeddings give the componentwise arrows of Definition~8.1,
also between such levels.  Every marked pair at a level is isomorphic
to a value of this template of that size.
\end{sourcequote}

Section 2 builds \texttt{emOrderPresentation} from one specific functor on finite nonempty orders: \texttt{pieceSucc k} (the model coded by the standard color of arity \texttt{k + 1}) with the strong maps \texttt{arityMapSucc}. Everything downstream of \texttt{emSystem} uses only that functoriality. For the pair template of Lemma 8.3 the same extension is needed for the pieces coded by the coherent pair colors. Here the functor is abstracted (\texttt{FinPieces}) and the directed system and its direct limit in \texttt{K} are built for any such functor; Section 2's pieces are an instance.

\textbf{Structure} (\texttt{FinPieces}). A functor from the nonempty finite orders \texttt{Fin (k + 1)} (with order embeddings) into \texttt{K} with strong embeddings.

\textbf{Definition} (\texttt{FinPieces.system}). The directed system of finite-support copies of the pieces inside a nonempty order (the generic \texttt{emSystem}).

\textbf{Theorem} (\texttt{FinPieces.limit\_exists}). The generic EM value: a direct limit of the finite-support copies lying in \texttt{K} (Lemma 2.1, \texttt{directLimit\_in\_class}).

\textbf{Definition} (\texttt{FinPieces.limit}). The chosen generic EM value.

\textbf{Theorem} (\texttt{FinPieces.limit\_spec}). Under the hypotheses displayed in its signature, \texttt{IsLimitInClass K (F.limit I)}.

\textbf{Definition} (\texttt{gComponentMap}). A construction producing a term of \texttt{(F.obj s.1.card.pred).carrier ↪[K.τ] (F.obj (imageIndex f s).1.card.pred).carrier}.

\textbf{Theorem} (\texttt{gComponentMap\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (gComponentMap (F := F) f s)}.

\textbf{Definition} (\texttt{gSystemImage}). The image of a system index, kept at the system’s own index type.

\textbf{Theorem} (\texttt{gSystemImage\_mono}). Under the hypotheses displayed in its signature, \texttt{(F.system J).rel (gSystemImage (F := F) f s) (gSystemImage (F := F) f t)}.

\textbf{Definition} (\texttt{gSystemComponent}). A construction producing a term of \texttt{((F.system I).obj s).carrier ↪[K.τ] ((F.system J).obj (gSystemImage (F := F) f s)).carrier}.

\textbf{Definition} (\texttt{gSubstAt}). A construction producing a term of \texttt{((F.system I).obj s).carrier ↪[K.τ] (F.limit J).obj.carrier}.

\textbf{Theorem} (\texttt{gSystemComponent\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (gSystemComponent (F := F) f s)}.

\textbf{Theorem} (\texttt{gSubstAt\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (gSubstAt (F := F) f s)}.

\textbf{Theorem} (\texttt{g\_component\_square}). Under the hypotheses displayed in its signature, \texttt{(gComponentMap (F := F) f t).comp (F.map (placeSucc h s.2 t.2)) = (F.map (placeSucc (imageIndex\_mono f h) (imageIndex f s).2 (imageIndex f t).2)).comp (gComponentMap (F …}.

\textbf{Theorem} (\texttt{g\_system\_component\_square}). Under the hypotheses displayed in its signature, \texttt{(gSystemComponent (F := F) f t).comp ((F.system I).map h) = ((F.system J).map (gSystemImage\_mono (F := F) f h)).comp (gSystemComponent (F := F) f s)}.

\textbf{Theorem} (\texttt{gSubstAt\_compat}). Under the hypotheses displayed in its signature, \texttt{(gSubstAt (F := F) f t).comp ((F.system I).map h) = gSubstAt (F := F) f s}.

\textbf{Definition} (\texttt{gEmMap}). \texttt{E(f)}, induced by substitution on every finite-support copy.

\textbf{Theorem} (\texttt{gEmMap\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (gEmMap (F := F) f)}.

\textbf{Theorem} (\texttt{gEmMap\_canon}). Under the hypotheses displayed in its signature, \texttt{(gEmMap (F := F) f).comp ((F.limit I).canon s) = gSubstAt (F := F) f s}.

\textbf{Theorem} (\texttt{g\_em\_agreed}). Two maps out of the limit that agree on every finite-support copy are equal.

\textbf{Theorem} (\texttt{gSystemImage\_refl}). Under the hypotheses displayed in its signature, \texttt{gSystemImage (F := F) (OrderIso.refl I).toOrderEmbedding s = s}.

\textbf{Theorem} (\texttt{gMap\_cast}). Under the hypotheses displayed in its signature, \texttt{F.map (Fin.castOrderIso h).toOrderEmbedding x = Eq.mp (congrArg (fun n => (F.obj n).carrier) (Nat.succ\_injective h)) x}.

\textbf{Theorem} (\texttt{gSystemComponent\_refl\_apply}). Under the hypotheses displayed in its signature, \texttt{gSystemComponent (F := F) (OrderIso.refl I).toOrderEmbedding s x = Eq.mp (congrArg (fun i => ((F.system I).obj i).carrier) (gSystemImage\_refl s).symm) x}.

\textbf{Theorem} (\texttt{gSubstAt\_refl}). Under the hypotheses displayed in its signature, \texttt{gSubstAt (F := F) (OrderIso.refl I).toOrderEmbedding s = (F.limit I).canon s}.

\textbf{Theorem} (\texttt{gEmMap\_id}). Under the hypotheses displayed in its signature, \texttt{gEmMap (F := F) (OrderIso.refl I).toOrderEmbedding = Language.Embedding.refl K.τ (F.limit I).obj.carrier}.

\textbf{Theorem} (\texttt{gSystemImage\_trans}). Under the hypotheses displayed in its signature, \texttt{gSystemImage (F := F) (f.trans g) s = gSystemImage (F := F) g (gSystemImage (F := F) f s)}.

\textbf{Theorem} (\texttt{gSystemComponent\_apply}). Under the hypotheses displayed in its signature, \texttt{gSystemComponent (F := F) f s x = Eq.mp (congrArg (fun n => (F.obj n).carrier) (Nat.succ\_injective (congrArg (fun n : ℕ => n.pred + 1) (imageIndex\_card f s)).symm)) x}.

\textbf{Theorem} (\texttt{gSystemComponent\_trans\_apply}). Under the hypotheses displayed in its signature, \texttt{gSystemComponent (F := F) (f.trans g) s x = Eq.mp (congrArg (fun i => ((F.system P).obj i).carrier) (gSystemImage\_trans (F := F) f g s).symm) (gSystemComponent (F := F) …}.

\textbf{Theorem} (\texttt{gSubstAt\_trans}). Under the hypotheses displayed in its signature, \texttt{gSubstAt (F := F) (f.trans g) s = (gSubstAt (F := F) g (gSystemImage (F := F) f s)).comp (gSystemComponent (F := F) f s)}.

\textbf{Theorem} (\texttt{gEmMap\_comp}). Under the hypotheses displayed in its signature, \texttt{gEmMap (F := F) (f.trans g) = (gEmMap (F := F) g).comp (gEmMap (F := F) f)}.

\textbf{Structure} (\texttt{PiecesHom}). A natural family of strong embeddings between two piece functors.

\textbf{Definition} (\texttt{cocone}). The cocone on \texttt{F.system I} given by \texttt{η} followed by the canonical maps of \texttt{G}'s value.

\textbf{Theorem} (\texttt{cocone\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (η.cocone I s)}.

\textbf{Theorem} (\texttt{cocone\_compat}). Under the hypotheses displayed in its signature, \texttt{(η.cocone I t).comp ((F.system I).map h) = η.cocone I s}.

\textbf{Definition} (\texttt{limMap}). The induced map of EM values \texttt{F(I) → G(I)}.

\textbf{Theorem} (\texttt{limMap\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (η.limMap I)}.

\textbf{Theorem} (\texttt{limMap\_canon}). Under the hypotheses displayed in its signature, \texttt{(η.limMap I).comp ((F.limit I).canon s) = η.cocone I s}.

\textbf{Theorem} (\texttt{limMap\_natural}). The induced maps are natural in the index order: \texttt{η\_J ∘ F(f) = G(f) ∘ η\_I}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/EMExtend83.lean}{AEC/Section8/EMExtend83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Changing only the template leaves every occurrence and its distinguished label in place}{Changing only the template leaves every occurrence and its distinguished label in place}}\label{lean:AEC.Section8.FixedPrefixPresentation}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.EMExtend83} (sections/08-marked-increments.tex, lines 134--139).}\par\smallskip

\textbf{Definition} (\texttt{DistinguishedData.withTemplate}). Changing only the template leaves every occurrence and its distinguished label in place.

\textbf{Theorem} (\texttt{DDFixedPres.objectLabels}). On arbitrary objects (also at different levels), the fixed presentation gives the same injective system of labels, not necessarily distinct occurrence values.

\textbf{Theorem} (\texttt{package\_of\_padded}). Under the hypotheses displayed in its signature, \texttt{IsWorkingPackage W}.

\textbf{Theorem} (\texttt{DistinguishedData.exists\_fixedPrefix}). Realize invariant labelled data by nullary terms, without changing objects, arrows, diagrams or levels. Fix a well-ordered prefix at the least eligible level; each term for a distinguished entry there uses only fixed positions. The prefix inclusion carries those entries \emph{onto} the data in every padded presentation. Equal entries may have distinct labels.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/FixedPrefixPresentation.lean}{AEC/Section8/FixedPrefixPresentation.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3, any scheme: the template-values bundle}{Lemma 8.3, any scheme: the template-values bundle}}\label{lean:AEC.Section8.Lemma83GeneralBundle}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.EMExtend83} (sections/08-marked-increments.tex, lines 134--139).}\par\smallskip

Definition of what the first sentence of Lemma 8.3 asserts about a template \texttt{F\textasciicircum{}b} on a class \texttt{T}.

\textbf{Definition} (\texttt{Lemma83Values}). \textasteriskcentered{}\textasteriskcentered{}The values of \texttt{F\textasciicircum{}b} are marked pairs, presented by \texttt{F\textasciicircum{}b the source Lemma83Conclusion} (edge and specified maps carried over by the presentations), together with: the order arrow \texttt{F\textasciicircum{}b(f)} carries the mark to the mark (Definition 8.1, ; in the proof the marks are named in the fixed expanded language, ). The proof's template is built from the template of \texttt{C} , whose order arrows are arrows of \texttt{C}; without this clause \texttt{infra\_83\_order\_arrows} could not show its arrows are \texttt{W.permitted}, since the old bundle said nothing about distinguished data.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma83GeneralBundle.lean}{AEC/Section8/Lemma83GeneralBundle.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3 for the Prop 5.6 scheme: mark values in the samples}{Lemma 8.3 for the Prop 5.6 scheme: mark values in the samples}}\label{lean:AEC.Section8.Lemma83MarkValues}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.EMExtend83} (sections/08-marked-increments.tex, lines 134--139).}\par\smallskip

The mark of a marked pair, indexed by \texttt{Fin Pr.n} through \texttt{realEq} and \texttt{Pr.arity}, and carried into \texttt{L} by \texttt{F : Y → L}, lies in \texttt{Y = range F}; so \texttt{Y} is closed under the mark constants.

\textbf{Definition} (\texttt{markY}). The mark of \texttt{M}, indexed by \texttt{Fin Pr.n}, as elements of \texttt{Y}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma83MarkValues.lean}{AEC/Section8/Lemma83MarkValues.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3 for the Prop 5.6 scheme: the template with the mark as designated terms}{Lemma 8.3 for the Prop 5.6 scheme: the template with the mark as designated terms}}\label{lean:AEC.Section8.Lemma83PairTemplateM}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.EMExtend83} (sections/08-marked-increments.tex, lines 134--139).}\par\smallskip

As \texttt{Lemma83PairTemplateR4}, with the mark constants (\texttt{Fin Pr.n}, interpreted by the sample's mark in \texttt{Y}) in the \texttt{Y}-language \texttt{pairLangM2}, and the full language \texttt{pairLangM3}.

\textbf{Definition} (\texttt{chiM}). The sublanguage maps of the marked chain.

\textbf{Definition} (\texttt{psiM}). A construction producing a term of \texttt{LS83.pairLangM2 E n →ᴸ LS83.pairLangM3 E n}.

\textbf{Definition} (\texttt{pairMAdmitted}). A construction producing a term of \texttt{Prop}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma83PairTemplateM.lean}{AEC/Section8/Lemma83PairTemplateM.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Supporting statements for the results of Section 8}{Supporting statements for the results of Section 8}}\label{lean:AEC.Section8.ResultsSupport}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.EMExtend83} (sections/08-marked-increments.tex, lines 134--139).}\par\smallskip

\textbf{Definition} (\texttt{Lemma83Conclusion}). Order embeddings give the componentwise arrows of Definition 8.1, also between such levels. Every marked pair at a level is isomorphic to a value of this template of that size." Lean: \texttt{F\textasciicircum{}b} lives on the doubled shape (base copy \texttt{inl}, extension copy \texttt{inr}, edge \texttt{inl v → inr v}). (1) its value on a well-order \texttt{I} of tail size \emph{is} the marked pair \texttt{val I} (level \texttt{\#I}): vertexwise isomorphisms \texttt{eX}, \texttt{eY} of \texttt{F\textasciicircum{}b(I)} with the base and the extension that carry the edge of \texttt{F\textasciicircum{}b(I)} to the pair's inclusion and the specified maps of each copy to those of \texttt{X}, \texttt{Y} (the mark is the pair's mark); (2) every order embedding \texttt{f : I ↪o J} (also between levels) gives a marked arrow \texttt{val I → val J} (carrying the mark to the mark) which is \texttt{F\textasciicircum{}b(f)} under \texttt{eX}, \texttt{eY}; (3) every marked pair at a tail level is isomorphic as a marked pair (vertexwise bijective marked arrow) to the value of its size.

\textbf{Definition} (\texttt{Lemma84TestingOn}). Two-part testing on a specified class of levels.

\textbf{Definition} (\texttt{Lemma84Conclusion}). The full conclusion of \textbf{Lemma 8.4}. For the single-model scheme the remaining designated-witness requirement is characterized by \texttt{lemma84Conclusion\_iff\_thin\_witness}.

\textbf{Definition} (\texttt{Lemma85Conclusion}). The union is a marked pair. The common-upper-bound clause holds as well, including into an eligible larger level." This is Definition 5.2(1) (\texttt{HasChainUnions}) for marked pairs and marked arrows, clause by clause: the chain is indexed by a nonempty linear order of marked pairs at the level \texttt{μ}, with marked arrows \texttt{le i j} for \texttt{i ≤ j} that are the identity at \texttt{i = i} and compose on both components; its union has total size \texttt{μ} (at each vertex of \texttt{X} and of \texttt{Y} a set of at most \texttt{μ} members represents every element up to the chain identifications); the union \texttt{U} is a marked pair at the level \texttt{μ} with a cocone of marked arrows that jointly covers both components (it is the union, not a larger pair); and every cocone of marked arrows into a marked pair at an eligible level \texttt{≥ μ} factors through \texttt{U} by a marked arrow. Hypotheses: the Section 8 conventions.

\textbf{Definition} (\texttt{Theorem86Conclusion}). conclusion (named so assemble can target it): the marked scheme \texttt{C\textasciicircum{}b} of Definition 8.1, presented by marked pairs, is a working package on a further eligible subclass, with arrows the componentwise strong embeddings preserving its distinguished data.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/ResultsSupport.lean}{AEC/Section8/ResultsSupport.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The three Galois identifications compose}{The three Galois identifications compose}}\label{lean:AEC.Section8.infra_83_ba_mark_join_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.EMExtend83} (sections/08-marked-increments.tex, lines 134--139).}\par\smallskip

This module establishes the following: the three Galois identifications compose.

\textbf{Theorem} (\texttt{infra\_83\_ba\_mark\_join\_general}). The mark in \texttt{Y\_H}, the sample mark over \texttt{toA}, and \texttt{p\_\{X\_H\}} as the free extension of \texttt{p\_X} are one type.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_ba_mark_join_general.lean}{AEC/Section8/infra\_83\_ba\_mark\_join\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The order maps of the chart colimits are functorial}{The order maps of the chart colimits are functorial}}\label{lean:AEC.Section8.infra_83_colMap_functor}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.EMExtend83} (sections/08-marked-increments.tex, lines 134--139).}\par\smallskip

This module establishes the following: the order maps of the chart colimits are functorial.

\textbf{Theorem} (\texttt{fin\_emb\_eq83}). Order embeddings between finite ordinals of the same size are equal.

\textbf{Theorem} (\texttt{iota\_cast83}). Equal index sets of the same size as \texttt{s} receive \texttt{ι\_s x} along any order cast.

\textbf{Theorem} (\texttt{infra\_83\_colMap\_functor}). The order maps \texttt{OCol83.colMap} of the chart colimit over the nonempty finite subsets send the identity to the identity and compose.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_colMap_functor.lean}{AEC/Section8/infra\_83\_colMap\_functor.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The inclusion and Y\_H → L\_H carry the distinguished data}{The inclusion and Y\_H L\_H carry the distinguished data}}\label{lean:AEC.Section8.infra_83_eval_dd_incl_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.EMExtend83} (sections/08-marked-increments.tex, lines 134--139).}\par\smallskip

This module establishes the following: the inclusion and Y\_H → L\_H carry the distinguished data.

\textbf{Theorem} (\texttt{preserves\_of\_fixed}). An arrow between presentations with fixed data that sends each fixed term to itself preserves the distinguished data (Definition 5.2(2), ; ).

\textbf{Theorem} (\texttt{ι\_fixed}). \texttt{ι} fixes the fixed terms: in every admissible (witness) sample the two chart evaluations of a fixed term agree (\texttt{SampleLang83G.dd\_eval}).

\textbf{Theorem} (\texttt{lam\_fixed}). \texttt{λ} fixes the fixed terms (\texttt{ι\_fixed} and \texttt{λ ∘ ι = F(J ↪ J + W)}).

\textbf{Theorem} (\texttt{infra\_83\_eval\_dd\_incl\_general}). Definition 5.2(2) "Fixed distinguished data are included in this request". The inclusion \texttt{X\_H → Y\_H} and \texttt{Y\_H → L\_H} carry the distinguished data.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_eval_dd_incl_general.lean}{AEC/Section8/infra\_83\_eval\_dd\_incl\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The order maps of the evaluation carry the distinguished data}{The order maps of the evaluation carry the distinguished data}}\label{lean:AEC.Section8.infra_83_eval_dd_maps_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.EMExtend83} (sections/08-marked-increments.tex, lines 134--139).}\par\smallskip

This module establishes the following: the order maps of the evaluation carry the distinguished data.

\textbf{Theorem} (\texttt{infra\_83\_eval\_dd\_maps\_general}). Definition 5.2(2) "Substitution of positions along an order embedding induces an arrow ... Fixed distinguished data are included in this request". The order maps \texttt{F\textasciicircum{}b(f)} of the evaluation on \texttt{X} and on \texttt{Y} are the presentation arrows of the order embeddings of the chart orders (\texttt{N.arrow}), which are permitted, so they carry the distinguished data.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_eval_dd_maps_general.lean}{AEC/Section8/infra\_83\_eval\_dd\_maps\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The distinguished data are carried by the evaluated maps}{The distinguished data are carried by the evaluated maps}}\label{lean:AEC.Section8.infra_83_eval_dd_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.EMExtend83} (sections/08-marked-increments.tex, lines 134--139).}\par\smallskip

This module establishes the following: the distinguished data are carried by the evaluated maps.

\textbf{Theorem} (\texttt{infra\_83\_eval\_dd\_general}). Definition 5.2(2) "Fixed distinguished data are included in this request". The inclusion, \texttt{Y\_H → L\_H} and the transported \texttt{F\textasciicircum{}b(f)} carry the distinguished data (they are term-defined, and the data are named in the template language). Proved from \texttt{infra\_83\_eval\_dd\_incl\_general} and \texttt{infra\_83\_eval\_dd\_maps\_general}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_eval_dd_general.lean}{AEC/Section8/infra\_83\_eval\_dd\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The template charts carry the fixed distinguished data}{The template charts carry the fixed distinguished data}}\label{lean:AEC.Section8.infra_83_eval_ddgen_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.EMExtend83} (sections/08-marked-increments.tex, lines 134--139).}\par\smallskip

This module establishes the following: the template charts carry the fixed distinguished data.

\textbf{Theorem} (\texttt{infra\_83\_eval\_ddgen\_general}). Under the hypotheses displayed in its signature, \texttt{(∀ (I : Type u) [LinearOrder I] [WellFoundedLT I] [Nonempty I] (hI : \#I ∈ A.T), DDHostClause DD SL.ft hSL.choose (Xo Hc A SL.pres I hI) (eXo Hc A SL.pres I hI)) ∧ (∀ (I …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_eval_ddgen_general.lean}{AEC/Section8/infra\_83\_eval\_ddgen\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The values of F\textasciicircum{}b on finite suborders are bounded}{The values of F\textasciicircum{}b on finite suborders are bounded}}\label{lean:AEC.Section8.infra_83_eval_small_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.EMExtend83} (sections/08-marked-increments.tex, lines 134--139).}\par\smallskip

This module establishes the following: the values of F\textasciicircum{}b on finite suborders are bounded.

\textbf{Theorem} (\texttt{infra\_83\_eval\_small\_general}). \textbf{Bounded values on finite suborders} (proof of Lemma 8.3: ; ; ): for \texttt{\#I} in the evaluation class, the values of \texttt{F\textasciicircum{}b} on nonempty finite suborders of \texttt{I} have their \texttt{Y}-vertices of size at most a common \texttt{κ < \#I} (its chart orders are colimits of hulls of size at most \texttt{|L| + ℵ₀}, \texttt{OCol83.card\_col\_le}, and the template of \texttt{C} has labels of size below \texttt{\#I}, \texttt{hTL}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_eval_small_general.lean}{AEC/Section8/infra\_83\_eval\_small\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Order embeddings give the componentwise arrows of Definition 8.1, also between such levels (II)}{Order embeddings give the componentwise arrows of Definition 8.1, also between such levels (II)}}\label{lean:AEC.Section8.infra_83_order_arrows}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.EMExtend83} (sections/08-marked-increments.tex, lines 134--139).}\par\smallskip

This module establishes the following: Order embeddings give the componentwise arrows of Definition 8.1, also between such levels.

\textbf{Theorem} (\texttt{infra\_83\_order\_arrows}). Lemma 8.3, second sentence : "Order embeddings give the componentwise arrows of Definition 8.1, also between such levels." Transport \texttt{F\textasciicircum{}b(f)} along the presentations: componentwise strong embeddings preserving the specified maps (\texttt{Section8Arrows}, 3301), commuting with the inclusions and carrying the mark (\texttt{Lemma83Values}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_order_arrows.lean}{AEC/Section8/infra\_83\_order\_arrows.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Order embeddings give the componentwise arrows of Definition 8.1, also between such levels (I)}{Order embeddings give the componentwise arrows of Definition 8.1, also between such levels (I)}}\label{lean:AEC.Section8.infra_83_from_values}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.EMExtend83} (sections/08-marked-increments.tex, lines 134--139).}\par\smallskip

This module establishes the following: Order embeddings give the componentwise arrows of Definition 8.1, also between such levels.

\textbf{Theorem} (\texttt{infra\_83\_from\_values}). Lemma 8.3, second and third sentences , from the values bundle.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_from_values.lean}{AEC/Section8/infra\_83\_from\_values.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Every marked pair at a level is isomorphic to a value of this template of that size}{Every marked pair at a level is isomorphic to a value of this template of that size}}\label{lean:AEC.Section8.infra_83_value_iso}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.EMExtend83} (sections/08-marked-increments.tex, lines 134--139).}\par\smallskip

This module establishes the following: Every marked pair at a level is isomorphic to a value of this template of that size.

\textbf{Theorem} (\texttt{infra\_83\_value\_iso}). Lemma 8.3, third sentence : "Every marked pair at a level is isomorphic to a value of this template of that size." Two marked pairs at one level are isomorphic: the bases are isomorphic (Definition 5.2, "Consequently all objects at any one eligible level are isomorphic") and Lemma 8.2 extends the isomorphism .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_value_iso.lean}{AEC/Section8/infra\_83\_value\_iso.lean}}\par\smallskip

\subsubsection{\texorpdfstring{There is a fixed set-sized finitary term template $F^{b}$ such that, on a further class of sufficiently …}{There is a fixed set-sized finitary term template F\textasciicircum{}b such that, on a further class of sufficiently ...}}\label{lean:AEC.Section8.infra_83_values_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.EMExtend83} (sections/08-marked-increments.tex, lines 134--139).}\par\smallskip

This module establishes the following: There is a fixed set-sized finitary term template $F^{b}$ such that, on a further class of sufficiently closed eligible levels, its values on well-orders are objects of $C^{b}.$.

\textbf{Structure} (\texttt{Template83ConstructionWithChart}). The data packaged in its fields, as displayed in the listing: a term of \texttt{Prop}.

\textbf{Class} (\texttt{.}). The data packaged in its fields, as displayed in the listing: a term of \texttt{the single-model proof `infra\_83\_lemma\_8\_3\_full\_single\_closed` (`Lemma83ListStages`: `infra\_83\_pair\_template\_clauses\_small`, `infra\_83\_bounded\_list\_match`; Stage 1-3 …}.

\textbf{Theorem} (\texttt{infra\_83\_construction\_general}). The class lies inside a given eligible subclass \texttt{R} ("on a further class of sufficiently closed eligible levels"), so that \texttt{infra\_83\_from\_values} can intersect with Lemma 8.2's class. Lemma 8.2 is used through the proof ("Proposition 6.15 ... puts Y over X into", 3351ff), so \texttt{[CategoricalUnbounded K]}, \texttt{hTA} (Definition 8.1, 3303) and \texttt{hcompIso}, \texttt{hElig the source lemma\_8\_2}. Port plan: the single-model proof \texttt{infra\_83\_lemma\_8\_3\_full\_single\_closed} (\texttt{Lemma83ListStages}: \texttt{infra\_83\_pair\_template\_clauses\_small}, \texttt{infra\_83\_bounded\_list\_match}; Stage 1-3 data in \texttt{Lemma83Stages12}, \texttt{Lemma83Stage3F/L/X}; isolation in \texttt{Lemma83Isolation}).

\textbf{Theorem} (\texttt{infra\_83\_values\_general}). The values of the concrete Lemma 8.3 construction, with its presentation provenance erased. Use \texttt{infra\_83\_construction\_general} when a later argument needs the chart orders or the original natural presentation.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_values_general.lean}{AEC/Section8/infra\_83\_values\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 8.3}{Assembly of the proof of result 8.3}}\label{lean:AEC.Section8.infra_83_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.EMExtend83} (sections/08-marked-increments.tex, lines 134--139).}\par\smallskip

Lemma 8.3: evaluate the doubled template, then read the marked-pair presentation off those values.

\textbf{Theorem} (\texttt{infra\_83\_remaining}). Lemma 8.3 . The standing hypotheses of Lemma 8.2 (\texttt{[CategoricalUnbounded K]}, \texttt{hTA}, \texttt{hcompIso}, \texttt{hElig}) are threaded.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_remaining.lean}{AEC/Section8/infra\_83\_remaining.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 141--145 --- Lemma 8.3}
At this stage the following properties are available without using
chain closure in \(\mathcal C^b\): mixed downward
Löwenheim--Skolem, preservation and reflection of bounded diagram
comparisons, bounded diagram saturation, and the exhaustive-list
criterion for being an arrow.
\end{sourcequote}

\subsubsection{\texorpdfstring{Lemma 8.3: the pair language \texttt{τ(K)} + LS witnesses + \texttt{ret} + old template labels}{Lemma 8.3: the pair language tau(K) + LS witnesses + ret + old template labels}}\label{lean:AEC.Section8.PairLang83}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 149--157 --- proof of Lemma 8.3}
\emph{Proof.}\enspace \par\medskip\noindent\textit{The samples and their language.}\quad
Let \(F\) be the template of \(\mathcal C\).  At arbitrarily high
closed input levels choose a pair
\[
       X=F(J)\leq Y,\qquad Y\cong F(Z),
\]
with \(Y\) all-dominated over \(X+b\).
Choose the presentations sufficiently rich for any prescribed
set-sized order-saturation bound.
\end{sourcequote}

\textbf{Definition} (\texttt{pairLang}). The pair language.

\textbf{Definition} (\texttt{pairInl}). The inclusion of the LS language into the pair language.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/PairLang83.lean}{AEC/Section8/PairLang83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: the pair languages with the mark constants in the \texttt{Y}-language}{Lemma 8.3: the pair languages with the mark constants in the Y-language}}\label{lean:AEC.Section8.PairLangM83}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.PairLang83} (sections/08-marked-increments.tex, lines 149--157).}\par\smallskip

\textbf{Definition} (\texttt{pairLangM2}). The \texttt{Y}-language with mark constants.

\textbf{Definition} (\texttt{pairLangM3}). The full language.

\textbf{Definition} (\texttt{pairInlM3}). A construction producing a term of \texttt{lsLang K →ᴸ pairLangM3 E n}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/PairLangM83.lean}{AEC/Section8/PairLangM83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: the pair languages with representation positions}{Lemma 8.3: the pair languages with representation positions}}\label{lean:AEC.Section8.PairLangR83}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.PairLang83} (sections/08-marked-increments.tex, lines 149--157).}\par\smallskip

\texttt{pairLangR} = \texttt{pairLang} + representation positions (the \texttt{X}-language), \texttt{pairLangR2} adds the \texttt{Y}-labels, \texttt{pairLangR3} the full labels.

\textbf{Definition} (\texttt{pairLangR}). The \texttt{X}-language: pair language plus representation positions.

\textbf{Definition} (\texttt{pairInlR}). A construction producing a term of \texttt{lsLang K →ᴸ pairLangR E}.

\textbf{Definition} (\texttt{yLang}). The \texttt{Y}-sort additions: transported labels and transported representation positions.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/PairLangR83.lean}{AEC/Section8/PairLangR83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The samples and their language}{The samples and their language}}\label{lean:AEC.Section8.infra_83_samples_language_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.PairLang83} (sections/08-marked-increments.tex, lines 149--157).}\par\smallskip

This module establishes the following: The samples and their language.

\textbf{Theorem} (\texttt{infra\_83\_samples\_language\_general}). At arbitrarily high closed input levels choose a pair X = F(J) ≤ Y, Y ≃ F(Z), with Y all-dominated over X + b. ... Expand a sample by sorts for the orders and charts, chart evaluation maps, the inclusions, and the mark. ...

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_samples_language_general.lean}{AEC/Section8/infra\_83\_samples\_language\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The samples and their language (the samples)}{The samples and their language (the samples)}}\label{lean:AEC.Section8.infra_83_samples_high_general}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 157--166 --- proof of Lemma 8.3}
We may take \(J,Z\), and a further
order \(W\), to be padded dense orders.  Padding means that the
order has a well-ordered subset of its own cardinality.  In addition,
\(W\) has many disjoint convex substrips, each of the level size.
Proposition~6.15, in its presentation-invariant
form, puts \(Y\) over \(X\) into
\[
                         L=F(J+W).
\]
All these choices concern the already working scheme \(\mathcal C\).
\end{sourcequote}

This module establishes the following: The samples and their language (the samples).

\textbf{Theorem} (\texttt{infra\_83\_strip\_family\_order}). Under the hypotheses displayed in its signature, \texttt{∃ (Wo : Type u) (\_ : LinearOrder Wo) (\_ : Nonempty Wo), OrderSat83.OrderSaturated κ Wo ∧ DenselyOrdered Wo ∧ \#Wo = μ ∧ IsPadded Wo ∧ ∃ fib : lvlOrder μ → Set Wo, (∀ a, …}.

\textbf{Theorem} (\texttt{infra\_83\_samples\_high\_general}). \textbf{High samples, any scheme} (proof of Lemma 8.3, ): "At arbitrarily high closed input levels choose a pair X = F(J) ≤ Y, Y ≃ F(Z), with Y all-dominated over X + b. Choose the presentations sufficiently rich for any prescribed set-sized order-saturation bound. We may take J, Z, and a further order W, to be padded dense orders. ... In addition, W has many disjoint convex substrips, each of the level size. Proposition 6.15, in its presentation-invariant form, puts Y over X into L = F(J + W). All these choices concern the already working scheme C." Together with the Corollary 6.16 family \texttt{r\_i : Y → X} of 3348 at the sample level.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_samples_high_general.lean}{AEC/Section8/infra\_83\_samples\_high\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: representation positions and the chart of a closed set}{Lemma 8.3: representation positions and the chart of a closed set}}\label{lean:AEC.Section8.LabRep83}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 168--172 --- proof of Lemma 8.3}
Expand a sample by sorts for the orders and charts, chart
evaluation maps, the inclusions, and the mark.  For each element of a
chart choose a representing label and its finite list of positions.
Representation tags record the label arity; coordinate functions
have default values outside their arity.
\end{sourcequote}

"For each element of a chart choose a representing label and its finite list of positions." For \texttt{X = E(emb)(E(J)) ⊆ E(Jp)} we choose, for each element of \texttt{X}, a label and increasing positions in \texttt{J}. A set \texttt{S} closed under the labels restricted to \texttt{X} and containing the skeleton points at the chosen positions of its \texttt{X}-elements satisfies \texttt{S ∩ X = F(J\_S)}, where \texttt{J\_S} is the chart of \texttt{S} (the positions whose skeleton points lie in \texttt{S}): both directions of generation.

\textbf{Theorem} (\texttt{rep\_exists}). The chosen representation of an element of \texttt{E(J)} through \texttt{emb}.

\textbf{Definition} (\texttt{repN}). Arity of the chosen representation.

\textbf{Definition} (\texttt{repA}). Label of the chosen representation.

\textbf{Definition} (\texttt{repP}). Positions of the chosen representation.

\textbf{Definition} (\texttt{chart}). The chart of a set \texttt{S ⊆ E(Jp)}: positions of \texttt{J} whose skeleton points lie in \texttt{S}.

\textbf{Definition} (\texttt{chartEmb}). The chart order embedding \texttt{J\_S ↪o Jp}.

\textbf{Definition} (\texttt{repLang}). The language of representation positions: unary symbols \texttt{rep\_i}, \texttt{i : ℕ}.

\textbf{Definition} (\texttt{repFun}). \texttt{rep\_i y}: the \texttt{i}-th chosen representation position (as a skeleton point) of \texttt{y ∈ X}; \texttt{y} itself otherwise.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/LabRep83.lean}{AEC/Section8/LabRep83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: representation positions for the transported (\texttt{Y}-sort) labels}{Lemma 8.3: representation positions for the transported (Y-sort) labels}}\label{lean:AEC.Section8.LabRepT83}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.LabRep83} (sections/08-marked-increments.tex, lines 168--172).}\par\smallskip

For an injection \texttt{e : E(I) → N} (\texttt{Y ≅ F(Z)} inside \texttt{L}), a set closed under the transported labels and containing the \texttt{e}-images of the skeleton points at the chosen positions of its \texttt{range e}-elements meets \texttt{range e} exactly in \texttt{e(F(Z\_S))}, \texttt{Z\_S} its chart.

\textbf{Definition} (\texttt{chartT}). The chart of \texttt{S ⊆ N} through \texttt{e}: positions whose transported skeleton points lie in \texttt{S}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/LabRepT83.lean}{AEC/Section8/LabRepT83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3, any scheme: the pulled-back template and natural presentation for every chart kind}{Lemma 8.3, any scheme: the pulled-back template and natural presentation for every chart kind}}\label{lean:AEC.Section8.Lemma83GeneralChartsT}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.LabRep83} (sections/08-marked-increments.tex, lines 168--172).}\par\smallskip

\texttt{Lemma83GeneralCharts.lean} and \texttt{Lemma83GeneralChartPresentation.lean} pull the base template \texttt{W.template} back along the chart-colimit order \texttt{Ch Hc 0} (the \texttt{X}/\texttt{J} side). This file repeats the construction for an arbitrary chart kind \texttt{kd : Fin 3}, with horizontal terms over the order \texttt{I} (\texttt{ChPullLabelT}, \texttt{chPullTemplateT}, \texttt{chPullFST}, \texttt{chPullNaturalPresentationT}). For \texttt{kd = 1} this is the natural presentation of \texttt{Y\_I = F(Z\_I)} with horizontal finite-support terms, which Lemma 8.4's designated-part testing needs (layout (8): \texttt{U\_H ∪ A\_\{H'\}} inside \texttt{U\_\{H'\}}).

\textbf{Structure} (\texttt{ChPullLabelT}). A pulled-back label stores a finite-stage term and its stage. The input positions select the finite support on which that term is placed in the chart colimit.

\textbf{Definition} (\texttt{chPullTemplateT}). The base template after substituting the chart-colimit order.

\textbf{Definition} (\texttt{chPullRealizeT}). Realize a finite-stage term at the chart points selected by an increasing input list.

\textbf{Definition} (\texttt{chPullTermT}). The original template term obtained from a pulled-back label.

\textbf{Theorem} (\texttt{chPullRealize\_eqT}). Pulled-back realization is the original realization of the induced chart-order term.

\textbf{Theorem} (\texttt{chPullRealize\_surjectiveT}). Every value of the pulled-back template has a finite-stage realization.

\textbf{Theorem} (\texttt{chPullRealize\_mapT}). Substitution in the pulled-back realization is induced by \texttt{chMap}.

\textbf{Theorem} (\texttt{chPointMap\_patternT}). Relative order of finite-stage points in the chart colimit depends only on the joint order pattern of the finite support lists.

\textbf{Definition} (\texttt{chPullPointT}). A construction producing a term of \texttt{Ch Hc kd I}.

\textbf{Theorem} (\texttt{chPointMap\_pair\_patternT}). Under the hypotheses displayed in its signature, \texttt{(chPullPointT Hc kd fs v a q₀ hq₀ x = chPullPointT Hc kd fs v b q₁ hq₁ y ↔ chPullPointT Hc kd fs v a' r₀ hr₀ (Fin.cast (congrArg (fs.arity v) (congrArg (fun l : …}.

\textbf{Definition} (\texttt{chPullFST}). The pulled-back template inherits finite support from the original template.

\textbf{Theorem} (\texttt{chPullPointPatternT}). Under the hypotheses displayed in its signature, \texttt{(chPointMap Hc kd (t i).label.stage (t i).pos (t i).increasing ((t i).label.term.pos a) = chPointMap Hc kd (t j).label.stage (t j).pos (t j).increasing ((t …}.

\textbf{Definition} (\texttt{chPullChartDataT}). A construction producing a term of \texttt{\{h : \#(Charts83G.Ch Hc kd I) = \#I // IsPadded (Charts83G.Ch Hc kd I)\}}.

\textbf{Definition} (\texttt{chPullPresentationObjectT}). A construction producing a term of \texttt{(W.restrictEligible T hT.1 hT.2).Object μ hμ}.

\textbf{Definition} (\texttt{chPullPresentationEquivT}). A construction producing a term of \texttt{((chPullTemplateT Hc kd).present I).obj v |>.carrier ≃[K.τ] (((W.restrictEligible T hT.1 hT.2).asSystem hμ (chPullPresentationObjectT Hc kd fs N T hT hLang hμ I hI)).obj …}.

\textbf{Definition} (\texttt{chPullNaturalPresentationT}). Pull back a natural presentation through the chart-colimit order on an unbounded tail where the chart language is smaller than every level.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma83GeneralChartsT.lean}{AEC/Section8/Lemma83GeneralChartsT.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3, any scheme: the term-level transports \texttt{X\_H → Y\_H → L\_H} (definitions)}{Lemma 8.3, any scheme: the term-level transports X\_H Y\_H L\_H (definitions)}}\label{lean:AEC.Section8.Lemma83GeneralXY}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.LabRep83} (sections/08-marked-increments.tex, lines 168--172).}\par\smallskip

\texttt{u}); its chart evaluation is a hull element of sort \texttt{X}, whose \texttt{Z}-representation (the chart evaluation of \texttt{Y} on chart positions of \texttt{Z}) gives its image in \texttt{F(Z\_I)} (\texttt{RelJZ}). Likewise the \texttt{J + W}-representation (representation tag and coordinates of chart \texttt{2}) of a point of \texttt{Y} gives its image in \texttt{F(J\_I + W\_I)} (\texttt{RelZL}).

\textbf{Definition} (\texttt{lexSumEmb83}). The lexicographic sum of two order embeddings (model-independent).

\textbf{Definition} (\texttt{chι}). The colimit injection of the chart order of kind \texttt{t} at a finite support \texttt{u} of \texttt{I}.

\textbf{Definition} (\texttt{hv}). The value in the witness structure of a hull chart element.

\textbf{Definition} (\texttt{hvL}). The value of a hull position of \texttt{J + W} .

\textbf{Definition} (\texttt{RelJZ}). \textbf{The relation of \texttt{ι}} : a point \texttt{x} of \texttt{F(J\_I)} and \texttt{y} of \texttt{F(Z\_I)} are related when, over one finite support \texttt{u}, the chart evaluations of \texttt{X} on the \texttt{J}-positions of \texttt{x} and of \texttt{Y} on the \texttt{Z}-positions of \texttt{y} agree in the witness structure.

\textbf{Definition} (\texttt{RelZL}). \textbf{The relation of \texttt{λ}} : \texttt{y} of \texttt{F(Z\_I)} and \texttt{w} of \texttt{F(J\_I + W\_I)} are related when, over one finite support, the representation tag and coordinates of chart \texttt{J + W} at the chart evaluation of \texttt{y} are the label and positions of \texttt{w}.

\textbf{Definition} (\texttt{XYιT}). The type of the transports \texttt{ι : F(J\_I) → F(Z\_I)}.

\textbf{Definition} (\texttt{XYlamT}). The type of the transports \texttt{λ : F(Z\_I) → F(J\_I + W\_I)}.

\textbf{Definition} (\texttt{IsXYι}). The maps \texttt{ι} determined by \texttt{RelJZ}.

\textbf{Definition} (\texttt{IsXYlam}). The maps \texttt{λ} determined by \texttt{RelZL}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma83GeneralXY.lean}{AEC/Section8/Lemma83GeneralXY.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3 for the Prop 5.6 scheme: \texttt{Y\_k ≅ F(Z\_k)}}{Lemma 8.3 for the Prop 5.6 scheme: Y\_k F(Z\_k)}}\label{lean:AEC.Section8.Lemma83SampleLikeY}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.LabRep83} (sections/08-marked-increments.tex, lines 168--172).}\par\smallskip

The admitted class is further strengthened by the \texttt{Y}-side sample data: a \texttt{τ}-embedding \texttt{e₀ : F(Z) → L} with \texttt{Y = range e₀} (through \texttt{g}) closed under the \texttt{Y}-language, chart generation for \texttt{Y}, the \texttt{Y}-chart relation naming the transported chart points, and \texttt{X ⊆ Y}. Then every \texttt{Y}-piece is \texttt{τ}-isomorphic to \texttt{F} of its chart.

\textbf{Definition} (\texttt{yFun}). The \texttt{Y}-language funMap of a \texttt{pairLangM3}-structure.

\textbf{Definition} (\texttt{chartYM}). \texttt{Y}-chart predicate.

\textbf{Definition} (\texttt{chartLtYM}). \texttt{Y}-chart order in a \texttt{pairLangM3}-structure.

\textbf{Definition} (\texttt{chartLM}). \texttt{L}-chart predicate (sort \texttt{2}).

\textbf{Definition} (\texttt{chartLtLM}). \texttt{L}-chart order (sort \texttt{2}).

\textbf{Definition} (\texttt{lRepFun}). The \texttt{i}-th \texttt{L}-coordinate function \texttt{rep\_i} of a \texttt{pairLangM3}-structure.

\textbf{Definition} (\texttt{lLabFun}). The full-label function of a \texttt{pairLangM3}-structure (labels of \texttt{E(J⁺)}).

\textbf{Definition} (\texttt{LLink0}). The \texttt{L}-link clauses of a \texttt{pairLangM3}-structure \texttt{N} read through \texttt{g : N ≃ E(J⁺)} (see \texttt{LLink83}); independent of the marked pair.

\textbf{Definition} (\texttt{LSampleLike}). \textbf{Sample-like structures, \texttt{L}-side data} (sort \texttt{2}): some \texttt{J⁺} and \texttt{g : N ≃ E(J⁺)} with the \texttt{L}-chart clauses. Paper: the chart of \texttt{L = F(J + W)} with its representation and coordinate functions. (A conjunct of \texttt{YSampleLike}, which is the \texttt{Y}/\texttt{L} side of the admitted class.)

\textbf{Definition} (\texttt{XLLink0}). \textbf{\texttt{X ⊆ L} naturality of a sample-like structure} (sort \texttt{0} inside sort \texttt{2}; paper, proof of Lemma 8.3: "Proposition 6.15 ... puts \texttt{Y} over \texttt{X} into \texttt{L = F(J + W)}", "\texttt{X\_H = F(J\_H)}, \texttt{L\_H = F(J\_H + W\_H)}"). The \texttt{X}-chart points are \texttt{L}-chart points, the \texttt{X}-chart order is the restriction of the \texttt{L}-chart order, and the \texttt{X}-labels on \texttt{X}-chart points are the \texttt{L}-labels; the \texttt{L}-chart points that are not \texttt{X}-chart points (\texttt{W}) form a convex region of the \texttt{L}-chart order ("Insert into \texttt{J} a fresh convex strip"). This is what makes the \texttt{X}-piece \texttt{X\_H = F(J\_H)} the sub-piece \texttt{F(J\_H) ⊆ F(J\_H + W\_H)} of \texttt{L\_H}, naturally in the supports. (g-free: the chart predicates, the chart orders and the label functions of the language.)

\textbf{Definition} (\texttt{YSampleLike}). \textbf{Sample-like structures, \texttt{Y}-side data.}

\textbf{Definition} (\texttt{rhoM}). The pair formulas: increasing \texttt{J}-coordinates are in \texttt{X}-chart order, increasing \texttt{Z}-coordinates in \texttt{Y}-chart order.

\textbf{Definition} (\texttt{pairMAdmittedS2}). The admitted class with both \texttt{X}- and \texttt{Y}-side sample data.

\textbf{Definition} (\texttt{retM3}). The binary \texttt{ret} symbol of the marked full language.

\textbf{Definition} (\texttt{LLink83}). Paper (proof of Lemma 8.3, "The samples and their language"): "For each element of a chart choose a representing label and its finite list of positions. Representation tags record the label arity; coordinate functions have default values outside their arity", for the chart of \texttt{L = F(J + W)} as for those of \texttt{X} and \texttt{Y}. The sort-\texttt{2} chart points of \texttt{N} are all skeleton points of \texttt{E(J⁺)}, ordered as \texttt{J⁺}; the \texttt{L}-labels act as the labels of \texttt{E(J⁺)} and the \texttt{L}-coordinate functions \texttt{rep\_i} give the \texttt{i}-th position of the chosen representation (\texttt{Lab83.repFun} for the identity embedding).

\textbf{Definition} (\texttt{YLink83}). The chart points of the \texttt{Y}-sort of \texttt{N} are the points \texttt{F(ι(skeleton z))} of the copy of the \texttt{Y} of the marked pair inside \texttt{E(J⁺)}: so the \texttt{Y}-chart points lie in \texttt{F[M.Y]} (the range of \texttt{F}), their chart order is the order of \texttt{Z}, and the \texttt{Y}-language labels act on them as the labels of \texttt{E(Z)}. This ties the \texttt{Y}-sample data (\texttt{YSampleLike}, chart \texttt{e₀ = F ∘ ι}) to the \emph{same} \texttt{J⁺}, \texttt{g} and \texttt{F} as the \texttt{X}-side and the retraction family.

\textbf{Definition} (\texttt{RetSampleLike}). \textbf{Ret-sample-like structures}: \texttt{ret} evaluates a Cor 6.16 retraction family of a marked pair whose \texttt{X}-copy is \texttt{F(J)} inside \texttt{N ≃ E(J⁺)}; this \texttt{X}-copy is the \texttt{X}-sort of \texttt{N} (its chart points are the \texttt{X}-chart, it is closed under the \texttt{X}-language, and \texttt{X}-closed sets meet it in \texttt{F} of their chart).

\textbf{Definition} (\texttt{RetSampleLikeQ}). \texttt{RetSampleLike} together with a predicate \texttt{Q} on the index embedding \texttt{J ↪o J⁺} of its witnesses (the stage-0 demand is \texttt{Q = StripSat83 κ}).

\textbf{Definition} (\texttt{retSatS3}). \textbf{The saturation demand cardinal of a ret sample} (Lemma 8.3: "Choose the sample with order saturation above \texttt{λ}"): the supremum of the \texttt{κ ≤ \#N} for which \texttt{N} is ret-sample-like with its base order \texttt{J} and strip \texttt{W} both \texttt{κ}-order-saturated (\texttt{StripSat83}).

\textbf{Definition} (\texttt{pairMAdmittedS3}). The admitted class with \texttt{X}-, \texttt{Y}-side sample data and the ret evaluation law.

\textbf{Definition} (\texttt{S3JointDemand}). The stage-0 joint demand on the colors \texttt{c}: for every size, a sample of that size, admitted by \texttt{pairMAdmittedS3}, whose size is at most its saturation demand \texttt{retSatS3}, \textbf{with a well-ordered index set} (Lemma 8.3: a long ordinal-indexed sequence, so that the horizontal index set contains an order copy of every well-order \texttt{H} of smaller size), on which \texttt{c} is homogeneous at every arity.

\textbf{Theorem} (\texttt{RetSampleLikeQ.mono}). The demand predicate is monotone.

\textbf{Structure} (\texttt{PieceChart}). The data packaged in its fields, as displayed in the listing.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma83SampleLikeY.lean}{AEC/Section8/Lemma83SampleLikeY.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3, stage 3, sub-stage (3f): the \texttt{L}-positions of the hull match}{Lemma 8.3, stage 3, sub-stage (3f): the L-positions of the hull match}}\label{lean:AEC.Section8.Lemma83Stage3F}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.LabRep83} (sections/08-marked-increments.tex, lines 168--172).}\par\smallskip

Paper (proof of Lemma 8.3): "\texttt{X\_H = F(J\_H)}, \texttt{Y\_H ≃ F(Z\_H)}, \texttt{L\_H = F(J\_H + W\_H)}" and "Proposition 6.15 ... puts \texttt{Y} over \texttt{X} into \texttt{L = F(J + W)}". The \texttt{X}-chart orders of the template are naturally sub-orders of the \texttt{L}-chart orders (\texttt{X ⊆ L}, \texttt{XLLink0} of the \texttt{S2} class), and the stage-2 hull match sends the chart points of the \texttt{L}-pieces to sample points whose \texttt{g}-values are skeleton points of \texttt{E(J⁺)}: the sort-\texttt{2} analogue \texttt{κ\textasciicircum{}L\_s} of \texttt{Stage2Data83.kap}.

\textbf{Definition} (\texttt{Template83Data.lcol}). \textbf{The type-level \texttt{L}-colimit data of the template}, chosen once.

\textbf{Definition} (\texttt{Template83Data.lPt}). The \texttt{L}-piece element whose chart image is the skeleton point \texttt{p}.

\textbf{Definition} (\texttt{Template83Data.XL}). The \texttt{L}-chart point \texttt{p} of the \texttt{k}-th piece is an \texttt{X}-chart point of the hull.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma83Stage3F.lean}{AEC/Section8/Lemma83Stage3F.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: the mark as designated terms}{Lemma 8.3: the mark as designated terms}}\label{lean:AEC.Section8.MarkLang83}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.LabRep83} (sections/08-marked-increments.tex, lines 168--172).}\par\smallskip

The prescription fixes the arity \texttt{n} of the mark (\texttt{Pr.arity : idx ≃ Fin n}), so the mark is named by \texttt{n} constant symbols. A set containing the mark values is closed under them, and the constants realize the mark.

\textbf{Definition} (\texttt{markLang}). \texttt{n} mark constants.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/MarkLang83.lean}{AEC/Section8/MarkLang83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: \texttt{X\_H} as the \texttt{X}-sort part of the \texttt{Y}-hull (template level)}{Lemma 8.3: X\_H as the X-sort part of the Y-hull (template level)}}\label{lean:AEC.Section8.XSortPieces83}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.LabRep83} (sections/08-marked-increments.tex, lines 168--172).}\par\smallskip

In the pair template the \texttt{Y}-pieces \texttt{Y\_k} are the \texttt{Y}-language term hulls of the coordinates; their \texttt{X}-sort part \texttt{X'\_k} is the \texttt{X}-language closure of their chart-\texttt{X} points. It is \emph{not} the \texttt{X}-hull of the \texttt{J}-coordinates alone (too small), and its chart \texttt{J'\_k} is not a subset of the \texttt{Z}-chart of \texttt{Y\_k} (the \texttt{X}-copy and the \texttt{Y}-copy of a sample are unrelated through \texttt{e₀}), so \texttt{X'} is built from \texttt{Y} directly rather than from the \texttt{Y} chart functor.

\texttt{infra\_83\_XH\_sort\_sample\_iso} — in each witness sample the intrinsic sort set of \texttt{Y\_k} is exactly the part mapped into the sample's \texttt{X}-copy (both directions of generation); \textasteriskcentered{} \texttt{infra\_83\_XH\_pieces} — the pieces \texttt{X'\_k} with strong natural inclusions \texttt{η : X' → Y}; \textasteriskcentered{} \texttt{infra\_83\_XH\_coord} — charts \texttt{ε'\_k : X'\_k ≅ F(H'\_k)} with coordinates and the chart-\texttt{X} characterization of the skeleton points; \textasteriskcentered{} \texttt{infra\_83\_XH\_chart\_natural} — the piece maps are \texttt{F(h\_e)}; \textasteriskcentered{} \texttt{infra\_83\_XH\_chart\_functor} — \texttt{h} is a functor, coordinates are carried to coordinates; \textasteriskcentered{} \texttt{infra\_83\_XH\_F\_pieces} — \texttt{X' ≅ F ∘ H'} as piece functors (strong bijective limit maps); \textasteriskcentered{} \texttt{infra\_83\_XH\_colimit\_data}, \texttt{infra\_83\_pairMS3\_joint}, \texttt{infra\_83\_XH\_sort} — the colimit data and the joint theorem for \texttt{X'}.

\textbf{Definition} (\texttt{yPieces83}). The \texttt{Y}-pieces of the pair template for the coherent colors \texttt{c}.

\textbf{Definition} (\texttt{yPieceVal83}). The image of a \texttt{Y}-piece element in the witness sample.

\textbf{Definition} (\texttt{xSortSet83}). \textbf{The \texttt{X}-sort part of the \texttt{Y}-piece \texttt{Y\_k}} (paper: \texttt{X\_H}, the \texttt{X}-sort part of the term hull): the elements of \texttt{Y\_k} that are values of \texttt{X}-language terms in chart-\texttt{X} points of \texttt{Y\_k} (\texttt{X}-language closure of the chart-\texttt{X} points, computed in the sample).

\textbf{Structure} (\texttt{ColimitDataT83}). \textbf{Colimit data of a piece functor} (the shape of the \texttt{X}- and \texttt{Y}-sides of \texttt{infra\_83\_pairMS3\_joint}): charts \texttt{ε\_k : F\_k ≅ F(H\_k)}, a functor of chart orders \texttt{h}, and natural strong bijective identifications \texttt{m\_I : F(I) ≅ F(Col\_I)} with the colimit orders \texttt{J\_I} functorial in \texttt{I}, coordinate embeddings \texttt{g\_I : I ↪o J\_I} natural in \texttt{I}, the canonical images of the coordinate-charted elements being the skeleton points of \texttt{g\_I}, and \texttt{\#J\_I} bounded.

\textbf{Definition} (\texttt{ColimitData83}). \textbf{Colimit data (Prop)}: some charts, functor \texttt{h} and \texttt{ColimitDataT83} over them.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/XSortPieces83.lean}{AEC/Section8/XSortPieces83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The chart embedding sends the representation in J\_H + W\_H to the sample}{The chart embedding sends the representation in J\_H + W\_H to the sample}}\label{lean:AEC.Section8.infra_83_bm_elem_rep_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.LabRep83} (sections/08-marked-increments.tex, lines 168--172).}\par\smallskip

This module establishes the following: the chart embedding sends the representation in J\_H + W\_H to the sample.

\textbf{Theorem} (\texttt{infra\_83\_bm\_elem\_rep\_general}). Piece of \texttt{infra\_83\_bm\_elem\_general}. Proved from \texttt{infra\_83\_bm\_elem\_rep\_host\_general} (\texttt{repLH}) and \texttt{infra\_83\_bm\_elem\_rep\_image\_general} (that term sent by \texttt{lexSumEmb83 φJ φW}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_elem_rep_general.lean}{AEC/Section8/infra\_83\_bm\_elem\_rep\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The matched mark is the sample mark}{The matched mark is the sample mark}}\label{lean:AEC.Section8.infra_83_bm_mark_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.LabRep83} (sections/08-marked-increments.tex, lines 168--172).}\par\smallskip

This module establishes the following: the matched mark is the sample mark.

\textbf{Theorem} (\texttt{infra\_83\_bm\_mark\_general}). The mark entries of \texttt{Y\_H} are the designated constants (\texttt{Template83G.hmarkC}), so a matched entry of a mark entry is the corresponding entry of the sample's mark (\texttt{ExpWit83.markC}, \texttt{ExpWit83.occ\_inj}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_mark_general.lean}{AEC/Section8/infra\_83\_bm\_mark\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{In an expanded sample the chart orders are linear orders on the chart sorts}{In an expanded sample the chart orders are linear orders on the chart sorts}}\label{lean:AEC.Section8.infra_83_chart_order_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.LabRep83} (sections/08-marked-increments.tex, lines 168--172).}\par\smallskip

This module establishes the following: in an expanded sample the chart orders are linear orders on the chart sorts.

\textbf{Definition} (\texttt{SampleLangData83G.InK}). The chart sorts of the evaluation : kind \texttt{0} is the chart \texttt{J}, kind \texttt{1} the chart \texttt{Z}, kind \texttt{2} the \texttt{W} part of the chart \texttt{J + W}.

\textbf{Definition} (\texttt{SampleLangData83G.LtK}). The chart order of kind \texttt{t} .

\textbf{Theorem} (\texttt{sto\_of\_chart}). A relation read off an order through an injective map is a strict total order.

\textbf{Theorem} (\texttt{infra\_83\_chart\_order\_general}). In an admissible structure (an expanded sample, \texttt{SL.expands}) each chart order is a strict linear order on its chart sort: the chart sorts are the images of \texttt{J}, \texttt{Z} and \texttt{J + W} with their orders (\texttt{SampleLangData83G.Expands}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_chart_order_general.lean}{AEC/Section8/infra\_83\_chart\_order\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The occurrences of Y\_H in the expanded structure, with the vertex reducts}{The occurrences of Y\_H in the expanded structure, with the vertex reducts}}\label{lean:AEC.Section8.infra_83_eval_occ_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.LabRep83} (sections/08-marked-increments.tex, lines 168--172).}\par\smallskip

This module establishes the following: the occurrences of Y\_H in the expanded structure, with the vertex reducts.

\textbf{Theorem} (\texttt{level\_occ}). \textbf{The occurrences at one finite level} : a point of \texttt{F(G 1 k)} goes to the hull element \texttt{evalFn 1 v l (positions)} of any representative; in the expanded witness sample of level \texttt{k} its value is the occurrence of its image in \texttt{Y}, so the map is well defined, injective on occurrences and a reduct embedding along \texttt{SL.red}.

\textbf{Definition} (\texttt{ocL}). The chosen finite-level occurrence maps.

\textbf{Theorem} (\texttt{ocL\_spec}). Under the hypotheses displayed in its signature, \texttt{(∀ v l' (g' : Fin (SL.fs.arity v l') → G Hc 1 k) (hg' : StrictMono g'), ocL Hc k v (SL.fs.realize v ⟨l', g', hg'⟩) = Language.Structure.funMap (SL.evalFn 1 v l') (fun a …}.

\textbf{Theorem} (\texttt{ocL\_map}). The finite-level occurrence maps are carried by the hull maps.

\textbf{Theorem} (\texttt{card\_succ\_pred}). Under the hypotheses displayed in its signature, \texttt{s.1.card = s.1.card.pred + 1}.

\textbf{Theorem} (\texttt{tpE}). Under the hypotheses displayed in its signature, \texttt{Hull83.tpCode (L := SL.L) (wit Hc s.1.card.pred).v = @Hull83.tpCode SL.L \_ (A.lstr I hI) \_ (Hull83.bundleOf (A.seq I hI) s.1 (card\_succ\_pred s) ∘ id)}.

\textbf{Definition} (\texttt{Es}). \textbf{The hull of a finite support in the evaluation} : the hull of the witness bundle of size \texttt{|s|} embeds in \texttt{EH} sending its generators to the bundle of the distinguished sequence on \texttt{s} (both bundles have the colour \texttt{Hc.c |s|}).

\textbf{Theorem} (\texttt{Es\_apply}). Under the hypotheses displayed in its signature, \texttt{Es Hc A I hI s x = @Language.Term.realize SL.L \_ (A.lstr I hI) \_ (Hull83.bundleOf (A.seq I hI) s.1 (card\_succ\_pred s)) x.out}.

\textbf{Theorem} (\texttt{Es\_compat}). The support embeddings are compatible along inclusions of supports (\texttt{infra\_83\_bundleOf\_placeSucc}).

\textbf{Theorem} (\texttt{occ\_desc}). Under the hypotheses displayed in its signature, \texttt{∃ g : ((W.template.present (Ch Hc 1 I)).obj v).carrier → A.EH I hI, ∀ (s : OCol83.Idx I) y, g ((W.template.onOrder (chι Hc 1 I s)).onVertex v y) = Es Hc A I hI s (ocL Hc …}.

\textbf{Definition} (\texttt{occo}). \textbf{The occurrences of \texttt{Y\_I} in the evaluation \texttt{EH}} : an occurrence \texttt{⟨v, y⟩}, \texttt{y = eY(ρ)} with \texttt{ρ = F(ι\_s)(ρ₀)} over a finite support \texttt{s}, goes to the chart evaluation of the representative of \texttt{ρ₀}, read in \texttt{EH} on the bundle of the distinguished sequence on \texttt{s}.

\textbf{Theorem} (\texttt{occo\_spec}). Under the hypotheses displayed in its signature, \texttt{occo Hc A N I hI ⟨v, y⟩ = Es Hc A I hI s (ocL Hc \_ v ρ)}.

\textbf{Theorem} (\texttt{infra\_83\_eval\_occ\_general}). The occurrences of \texttt{Y\_I = N.pres Z\_I} embed injectively in the evaluation \texttt{A.EH} (each element is a label at chart-\texttt{Z} positions, sent to the chart evaluation of the evaluated chart positions, which match \texttt{Z\_I ≃o Z\_H} through \texttt{A.evaluates}), and the vertex \texttt{K}-structures are the reducts along \texttt{SL.red}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_eval_occ_general.lean}{AEC/Section8/infra\_83\_eval\_occ\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: adding a retraction-evaluation symbol to the LS language}{Lemma 8.3: adding a retraction-evaluation symbol to the LS language}}\label{lean:AEC.Section8.LSRet83}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 172--178 --- proof of Lemma 8.3}
Include a sort of
retraction indices and an evaluation function for a family
\[
                         r_i:Y\longrightarrow X
\]
from Corollary~6.16.  Distinct indices are retained as
distinct indices, even if two of their maps happen to be equal.
\end{sourcequote}

"Include a sort of retraction indices and an evaluation function for a family \texttt{r\_i : Y → X}." We add one binary function symbol \texttt{ret} to \texttt{lsLang K}.

\textbf{Definition} (\texttt{retSym}). One binary function symbol.

\textbf{Definition} (\texttt{retLang}). The LS language with the retraction-evaluation symbol.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/LSRet83.lean}{AEC/Section8/LSRet83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The distinguished retraction indices of the matched sample}{The distinguished retraction indices of the matched sample}}\label{lean:AEC.Section8.infra_83_bm_ret_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.LSRet83} (sections/08-marked-increments.tex, lines 172--178).}\par\smallskip

This module establishes the following: the distinguished retraction indices of the matched sample.

\textbf{Theorem} (\texttt{infra\_83\_bm\_ret\_general}). The specified positions match those representing an actual tuple u\_\textasteriskcentered{} ∈ Y and its images under the corresponding actual retractions." The retraction slot of the sample sequence at \texttt{φ(i)} is a retraction index \texttt{jdx i} of the sample's Corollary 6.16 family (the slot formulas \texttt{slotθ} are in the colours, \texttt{Hulls83G.hθ}), injectively .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_ret_general.lean}{AEC/Section8/infra\_83\_bm\_ret\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The retractions of the evaluation and their supports}{The retractions of the evaluation and their supports}}\label{lean:AEC.Section8.infra_83_eval_ret_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.LSRet83} (sections/08-marked-increments.tex, lines 172--178).}\par\smallskip

This module establishes the following: the retractions of the evaluation and their supports.

\textbf{Theorem} (\texttt{level\_rep}). \textbf{Both chart representations of a hull element of \texttt{X}} : a hull element naming an occurrence of \texttt{X} at vertex \texttt{v} is the \texttt{X}-chart evaluation of hull \texttt{J}-positions and the \texttt{Y}-chart evaluation of hull \texttt{Z}-positions.

\textbf{Definition} (\texttt{rv}). The retraction-index entry at position \texttt{a} of the hull of level \texttt{k}.

\textbf{Definition} (\texttt{retH}). The hull element \texttt{r\_i(ρ)} .

\textbf{Theorem} (\texttt{retH\_rel}). \textbf{\texttt{r\_i(ρ)} names an occurrence of \texttt{X} at vertex \texttt{v}} : the \texttt{retSlot} entries of the witness bundle are retraction indices (\texttt{slotθ}), and \texttt{retFn} at a retraction index sends \texttt{Y} into \texttt{X}.

\textbf{Theorem} (\texttt{supp\_cover}). \textbf{The finite supports of a point given on a suborder} (helper; ): a point of \texttt{F(Ch\_t s)} pushed to \texttt{F(Ch\_t I)} comes from one finite level over a support contained in \texttt{s}.

\textbf{Theorem} (\texttt{supp\_of\_cover}). \textbf{A point over a support inside \texttt{s} lies in the value on \texttt{s}} (helper; converse of \texttt{supp\_cover}).

\textbf{Theorem} (\texttt{Es\_rv}). Under the hypotheses displayed in its signature, \texttt{Es Hc A I hI U (rv Hc \_ a) = A.seq I hI (U.1.orderEmbOfFin (card\_succ\_pred U) a) SL.retSlot}.

\textbf{Theorem} (\texttt{ret\_at}). \textbf{\texttt{r\_i} at one support} : for \texttt{i ∈ U} and a point \texttt{ρ} of \texttt{Y} over \texttt{U}, the evaluation of \texttt{retFn} at the \texttt{i}-th retraction index is the occurrence of the inclusion of a point of \texttt{X} over the same support \texttt{U}.

\textbf{Theorem} (\texttt{infra\_83\_eval\_ret\_general}). The retraction \texttt{r\_i} at the \texttt{i}-th distinguished retraction index is the expansion's \texttt{retFn}, and it adds only \texttt{i} to the horizontal support.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_eval_ret_general.lean}{AEC/Section8/infra\_83\_eval\_ret\_general.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 180--184 --- proof of Lemma 8.3}
Finally include finitary LS witness functions for the underlying
\(\K\)-vertices.  For each finite list in a vertex choose a small
strong submodel containing it and the models already chosen for
its proper sublists, and enumerate that model.  Coherence gives
strong inclusions between these small models.
\end{sourcequote}

\subsubsection{\texorpdfstring{Lemma 8.3: the LS witness expansion}{Lemma 8.3: the LS witness expansion}}\label{lean:AEC.Section8.LSExpansion83}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 184--191 --- proof of Lemma 8.3}
Perform this in all
the finitely many vertex occurrences, including the required
inclusion data.  In the term closure of any generating set, these
enumerated small submodels form a directed cover of each vertex
intersection: every finite tuple has its witness model there,
and a witness for a combined tuple contains the earlier witnesses.
Thus the intersection is strong by the directed-union axioms.
Designated entries keep the necessary sorts nonempty.
\end{sourcequote}

For \texttt{M ∈ K} we expand \texttt{M} by \texttt{LS(K)}-many functions of every positive arity (the witness language \texttt{lsW K}, indexed by \texttt{Enum K}): on a tuple \texttt{x} the witness functions enumerate the LS hull \texttt{N\_s} of the finite set \texttt{s} of entries of \texttt{x} (\texttt{AEC.LS83.subModel}). A nonempty subset closed under the witness functions contains every such hull, so by the directed-cover argument (\texttt{LS83.strong\_of\_directed\_cover}) its reduct is a strong submodel.

\textbf{Definition} (\texttt{lsW}). The LS witness language: \texttt{LS(K)}-many function symbols of each positive arity.

\textbf{Definition} (\texttt{lsLang}). The expanded language \texttt{τ(K) + lsW K}.

\textbf{Definition} (\texttt{mapS}). The image in \texttt{M} of a nonempty finite set of elements of \texttt{A}.

\textbf{Theorem} (\texttt{mapS\_mono}). Under the hypotheses displayed in its signature, \texttt{(mapS incl t).1 ⊆ (mapS incl s).1}.

\textbf{Definition} (\texttt{pullSystem}). The \texttt{M}-indexed LS system pulled back to the nonempty finite subsets of \texttt{A}.

\textbf{Theorem} (\texttt{pullSystem\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong ((pullSystem ch incl).map h)}.

\textbf{Theorem} (\texttt{strong\_of\_hull\_closed'}). \textbf{Hull-closed submodels are strong} (hulls computed in \texttt{M}). If \texttt{A} embedded in \texttt{M ∈ K} contains the \texttt{M}-hull \texttt{N\_s} of the image of every nonempty finite set of its elements, then the embedding is strong.

\textbf{Definition} (\texttt{entries}). The finite set of entries of a tuple.

\textbf{Theorem} (\texttt{subModel\_nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty (subModel ch id s).carrier}.

\textbf{Definition} (\texttt{hullEnum}). An injection of a hull into \texttt{Enum K} (hulls have size at most \texttt{LS(K)}).

\textbf{Definition} (\texttt{hullPt}). Enumerate a hull by \texttt{Enum K}.

\textbf{Theorem} (\texttt{hullPt\_surj}). Under the hypotheses displayed in its signature, \texttt{∃ η, hullPt ch s η = y}.

\textbf{Definition} (\texttt{witFun}). The witness function \texttt{η} of arity \texttt{n + 1}: the \texttt{η}-th element of the hull of the entries.

\textbf{Theorem} (\texttt{witFun\_onto}). Under the hypotheses displayed in its signature, \texttt{∃ η, witFun ch η x = subIncl ch id s y}.

\textbf{Definition} (\texttt{witStr}). The witness structure on \texttt{M}.

\textbf{Theorem} (\texttt{strong\_of\_witness\_closed}). \textbf{Witness-closed submodels are strong.}

\textbf{Definition} (\texttt{lsInl}). The language inclusion \texttt{τ(K) → τ(K) + lsW K}.

\textbf{Definition} (\texttt{LSClosed}). \textbf{LS-closed expansions.}  An \texttt{lsLang K}-structure whose \texttt{τ(K)}-reduct is in \texttt{K} and in which the reduct of every nonempty substructure (a nonempty set closed under the \texttt{τ(K)} functions and the witness functions) is a strong submodel.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/LSExpansion83.lean}{AEC/Section8/LSExpansion83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: LS witness expansions respecting a strong chain \texttt{X ≤ Y ≤ L}}{Lemma 8.3: LS witness expansions respecting a strong chain X Y L}}\label{lean:AEC.Section8.LSNested83}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.LSExpansion83} (sections/08-marked-increments.tex, lines 184--191).}\par\smallskip

The sample pairs of Lemma 8.3 consist of \texttt{L ∈ K} with strong submodels \texttt{X ⊆ Y}. We choose the LS hulls so that the hull of a finite subset of \texttt{X} (resp. \texttt{Y}) is computed inside \texttt{X} (resp. \texttt{Y}). Then, in the witness expansion of \texttt{L}, the universes of \texttt{X} and \texttt{Y} are closed under all functions of the expanded language, while every nonempty closed subset of \texttt{L} is still strong.

\textbf{Definition} (\texttt{lsStrCh}). The witness expansion for an arbitrary hull chooser.

\textbf{Theorem} (\texttt{lsClosed\_lsStrCh}). Every nonempty closed subset is strong, for any chooser.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/LSNested83.lean}{AEC/Section8/LSNested83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The occurrences of Y\_H in the evaluation: terms, vertex sorts and J + W representations}{The occurrences of Y\_H in the evaluation: terms, vertex sorts and J + W representations}}\label{lean:AEC.Section8.infra_83_eval_rep_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.LSExpansion83} (sections/08-marked-increments.tex, lines 184--191).}\par\smallskip

This module establishes the following: the occurrences of Y\_H in the evaluation: terms, vertex sorts and J + W representations.

\textbf{Theorem} (\texttt{ocL\_vtx}). The occurrence map of a finite level lands in the vertex sort : in the expanded witness sample its value is an occurrence of \texttt{Y} at \texttt{v}.

\textbf{Theorem} (\texttt{infra\_83\_eval\_rep\_general}). Representation equalities concern fixed finite tuples of terms and therefore hold in actual homogeneous samples"; "For each element of a chart choose a representing label and its finite list of positions"; "Perform this in all the finitely many vertex occurrences". For the canonical construction (\texttt{Yo}, \texttt{occo}, \texttt{toLo}, \texttt{eLo}): an occurrence of \texttt{Y\_I} supported in \texttt{s} is a term over the bundle of \texttt{s} in the evaluation, it has its vertex sort, and its \texttt{J + W} representation tag and coordinates are the label and chart positions of its image in \texttt{L\_I}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_eval_rep_general.lean}{AEC/Section8/infra\_83\_eval\_rep\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: the old template labels as function symbols}{Lemma 8.3: the old template labels as function symbols}}\label{lean:AEC.Section8.LabLang83}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 193--196 --- proof of Lemma 8.3}
This is one fixed set-sized finitary expansion.  It names neither
the diagram table nor all the elements of a high sample.  Its
number of terms has a bound in the old template language and the
fixed input data.
\end{sourcequote}

"The language of the samples contains the labels of the old template."  For an order presentation \texttt{E}, each label \texttt{a} of arity \texttt{n} becomes an \texttt{n}-ary function symbol; on \texttt{E(I)} it sends the skeleton entries at increasing positions \texttt{p} to the realization of \texttt{(a, p)} (and any other tuple to its first entry). Every element of \texttt{E(I)} is a label value on skeleton elements, so the skeleton generates \texttt{E(I)} in the label language.

\textbf{Definition} (\texttt{labLang}). The label language of an order presentation.

\textbf{Definition} (\texttt{labFun}). A construction producing a term of \texttt{(E.obj I).carrier}.

\textbf{Theorem} (\texttt{labFun\_skeleton}). \textbf{Labels realize support terms on the skeleton.}

\textbf{Theorem} (\texttt{map\_label\_value}). \textbf{The image of \texttt{E(J)} in \texttt{E(J⁺)} is generated by the \texttt{J}-skeleton.}  Every element of \texttt{E(f)(E(J))} is a label value on skeleton elements at positions in \texttt{f(J)}.

\textbf{Definition} (\texttt{boolEmb}). Order embeddings \texttt{y ↦ (y, b y)} into \texttt{Jp ×ₗ Bool}.

\textbf{Theorem} (\texttt{boolEmb\_apply}). Under the hypotheses displayed in its signature, \texttt{boolEmb b y = toLex (y, ULift.up (b y))}.

\textbf{Theorem} (\texttt{skeleton\_mem\_range}). \textbf{Skeleton elements in the image of \texttt{E(f)} sit at positions in \texttt{f}.}  Two order embeddings into \texttt{Jp ×ₗ Bool} agreeing on \texttt{f(J)} but separating a position outside it would otherwise send the skeleton element to two distinct skeleton elements.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/LabLang83.lean}{AEC/Section8/LabLang83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3 for the Prop 5.6 scheme: sample-like admitted structures and \texttt{X\_H = F(J\_H)}}{Lemma 8.3 for the Prop 5.6 scheme: sample-like admitted structures and X\_H = F(J\_H)}}\label{lean:AEC.Section8.Lemma83SampleLike}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.LabLang83} (sections/08-marked-increments.tex, lines 193--196).}\par\smallskip

The admitted class is strengthened from "LS-closed" to "LS-closed and sample-like": the structure is identified by a bijection \texttt{g} with some \texttt{E(J⁺)} so that \texttt{X = E(emb)(E(J))} is closed under the \texttt{X}-language, sets closed under the \texttt{X}-language meet \texttt{X} in \texttt{F} of their chart, and the \texttt{X}-chart relation names the chart points. The colors record that the \texttt{J}-coordinates are chart points, so in every witness sample the \texttt{X}-hull of the \texttt{J}-coordinates is exactly \texttt{F(J\_H)}.

\textbf{Structure} (\texttt{is}). The data packaged in its fields, as displayed in the listing: a term of \texttt{N}.

\textbf{Definition} (\texttt{xFun}). The \texttt{X}-language funMap of a \texttt{pairLangM3}-structure.

\textbf{Definition} (\texttt{tauRed}). The \texttt{τ}-reduct map of the marked full language.

\textbf{Definition} (\texttt{XSampleLike}). \textbf{Sample-like structures} (for the \texttt{X}-sort).

\textbf{Definition} (\texttt{thetaM}). The coordinate formulas: \texttt{J}-coordinates are \texttt{X}-chart points, \texttt{Z}-coordinates are \texttt{Y}-chart points, \texttt{W}-coordinates are \texttt{L}-chart points that are not \texttt{X}-chart points (\texttt{L = F(J + W)}, \texttt{W} the complement of \texttt{J}: paper, "\texttt{L\_H = F(J\_H + W\_H)}").

\textbf{Definition} (\texttt{pairMAdmittedS}). The strengthened admitted class: LS-closed and sample-like.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma83SampleLike.lean}{AEC/Section8/Lemma83SampleLike.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The constructed samples carry the fixed distinguished data}{The constructed samples carry the fixed distinguished data}}\label{lean:AEC.Section8.infra_83_sample_dd_host_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.LabLang83} (sections/08-marked-increments.tex, lines 193--196).}\par\smallskip

This module establishes the following: the constructed samples carry the fixed distinguished data.

\textbf{Theorem} (\texttt{infra\_83\_sample\_dd\_host\_general}). Not a fact about an arbitrary \texttt{Sample83G}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_sample_dd_host_general.lean}{AEC/Section8/infra\_83\_sample\_dd\_host\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The samples and their language (the expansion)}{The samples and their language (the expansion)}}\label{lean:AEC.Section8.infra_83_sample_expansion_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.LabLang83} (sections/08-marked-increments.tex, lines 193--196).}\par\smallskip

This module establishes the following: The samples and their language (the expansion).

\textbf{Inductive type} (\texttt{Fn}). Function symbols : the vertex \texttt{K}-symbols, the retraction evaluation, the chart evaluation maps, the coordinate functions and the vertex LS witness functions.

\textbf{Inductive type} (\texttt{Rel}). Relation symbols : the vertex \texttt{K}-relations, the mark, the chart sorts, representation tags, the inclusion, the saturation sort and the chart orders.

\textbf{Definition} (\texttt{lang}). The fixed language .

\textbf{Definition} (\texttt{data}). The fixed language data.

\textbf{Structure} (\texttt{Ctx}). A sample with its Corollary 6.16 family and the saturation bound.

\textbf{Theorem} (\texttt{padEmb}). A padded order of size \texttt{μ} contains an increasing copy of the initial ordinal of \texttt{μ} (Definition: "Padding means that the order has a well-ordered subset of its own cardinality", ).

\textbf{Definition} (\texttt{Occ}). An auxiliary construction, as displayed in the listing.

\textbf{Definition} (\texttt{V}). An auxiliary construction, as displayed in the listing.

\textbf{Definition} (\texttt{Car}). An auxiliary construction, as displayed in the listing.

\textbf{Definition} (\texttt{occ}). A construction producing a term of \texttt{C.Car}.

\textbf{Definition} (\texttt{cZ}). A construction producing a term of \texttt{C.Car}.

\textbf{Definition} (\texttt{cL}). A construction producing a term of \texttt{C.Car}.

\textbf{Definition} (\texttt{cJ}). A construction producing a term of \texttt{C.Car}.

\textbf{Definition} (\texttt{ix}). A construction producing a term of \texttt{C.Car}.

\textbf{Definition} (\texttt{se}). A construction producing a term of \texttt{C.Car}.

\textbf{Definition} (\texttt{dflt}). A construction producing a term of \texttt{C.Car}.

\textbf{Theorem} (\texttt{occ\_inj}). Under the hypotheses displayed in its signature, \texttt{Function.Injective C.occ}.

\textbf{Theorem} (\texttt{cZ\_inj}). Under the hypotheses displayed in its signature, \texttt{Function.Injective C.cZ}.

\textbf{Theorem} (\texttt{cL\_inj}). Under the hypotheses displayed in its signature, \texttt{Function.Injective C.cL}.

\textbf{Theorem} (\texttt{cJ\_inj}). Under the hypotheses displayed in its signature, \texttt{Function.Injective C.cJ}.

\textbf{Theorem} (\texttt{ix\_inj}). Under the hypotheses displayed in its signature, \texttt{Function.Injective C.ix}.

\textbf{Theorem} (\texttt{se\_inj}). Under the hypotheses displayed in its signature, \texttt{Function.Injective C.se}.

\textbf{Theorem} (\texttt{occ\_v\_inj}). Under the hypotheses displayed in its signature, \texttt{ys = zs}.

\textbf{Definition} (\texttt{AtV}). The tuple consists of occurrences at vertex \texttt{v}.

\textbf{Definition} (\texttt{ws}). The vertex LS witness structures .

\textbf{Definition} (\texttt{repJ}). Chosen representing labels .

\textbf{Definition} (\texttt{repZ}). A construction producing a term of \texttt{SupportTerm (fs.Lab v) (fs.arity v) C.Sm.Z.α}.

\textbf{Definition} (\texttt{repL}). A construction producing a term of \texttt{SupportTerm (fs.Lab v) (fs.arity v) (C.Sm.J.α ⊕ₗ C.Sm.Wo.α)}.

\textbf{Definition} (\texttt{repData}). The representation of an occurrence in chart \texttt{s}, as a label and positions in the carrier.

\textbf{Theorem} (\texttt{repData\_zero}). Under the hypotheses displayed in its signature, \texttt{C.repData fs 0 ⟨v, C.Sm.M.incl.onVertex v x⟩ = some ⟨(C.repJ fs v x).label, C.cJ ∘ (C.repJ fs v x).pos⟩}.

\textbf{Definition} (\texttt{coordO}). Coordinate functions .

\textbf{Definition} (\texttt{coordF}). A construction producing a term of \texttt{C.Car}.

\textbf{Theorem} (\texttt{coordF\_occ}). Under the hypotheses displayed in its signature, \texttt{C.coordF fs s k (C.occ o) = C.coordO fs s k o}.

\textbf{Definition} (\texttt{evJ}). The chart evaluation maps .

\textbf{Definition} (\texttt{evZ}). A construction producing a term of \texttt{C.Car}.

\textbf{Definition} (\texttt{evalF}). A construction producing a term of \texttt{C.Car}.

\textbf{Definition} (\texttt{retF}). The retraction evaluation .

\textbf{Definition} (\texttt{funMapF}). A construction producing a term of \texttt{∀ \{n : ℕ\}, Fn (W := W) fs n → (Fin n → C.Car) → C.Car}.

\textbf{Definition} (\texttt{inChart}). The chart sorts.

\textbf{Definition} (\texttt{ltC}). The chart orders.

\textbf{Definition} (\texttt{relMapF}). A construction producing a term of \texttt{∀ \{n : ℕ\}, Rel (W := W) fs n → (Fin n → C.Car) → Prop}.

\textbf{Definition} (\texttt{str}). The expanded sample.

\textbf{Theorem} (\texttt{repData\_one}). Under the hypotheses displayed in its signature, \texttt{C.repData fs 1 o = some ⟨(C.repZ fs o.1 o.2).label, C.cZ ∘ (C.repZ fs o.1 o.2).pos⟩}.

\textbf{Theorem} (\texttt{repData\_two}). Under the hypotheses displayed in its signature, \texttt{C.repData fs 2 o = some ⟨(C.repL fs o.1 o.2).label, C.cL ∘ (C.repL fs o.1 o.2).pos⟩}.

\textbf{Theorem} (\texttt{coordO\_some}). Under the hypotheses displayed in its signature, \texttt{C.coordO fs s k o = if hk : k < fs.arity o.1 l then c ⟨k, hk⟩ else C.occ o}.

\textbf{Theorem} (\texttt{sat\_eq}). Under the hypotheses displayed in its signature, \texttt{@SampleLangData83G.sat \_ \_ W P R (data P R fs ft) C.Car (C.str fs) = C.κ}.

\textbf{Theorem} (\texttt{expands\_str}). \textbf{The expanded sample satisfies the clauses of \texttt{Expands}} .

\textbf{Theorem} (\texttt{ddEval\_str}). Definition 5.2(2), ; ), from the agreement in the sample.

\textbf{Theorem} (\texttt{infra\_83\_sample\_expansion\_general}). \textbf{The fixed expansion of the samples, any scheme} (proof of Lemma 8.3, ): "Expand a sample by sorts for the orders and charts, chart evaluation maps, the inclusions, and the mark. ... Include a sort of retraction indices and an evaluation function for a family r\_i: Y → X from Corollary 6.16. ... Finally include finitary LS witness functions for the underlying K-vertices. ... This is one fixed set-sized finitary expansion." From high samples (the output of \texttt{infra\_83\_samples\_high\_general}) to the language bundle \texttt{SampleLang83G}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_sample_expansion_general.lean}{AEC/Section8/infra\_83\_sample\_expansion\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: finite pieces from bundled samples}{Lemma 8.3: finite pieces from bundled samples}}\label{lean:AEC.Section8.HullBundle83}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 198--203 --- proof of Lemma 8.3}
\par\medskip\noindent\textit{Homogeneous finite hulls.}\quad
In each sample take a long ordinal-indexed sequence bundling an
increasing sequence in each order sort and a sequence of distinct
retraction indices.  Color a finite index set by the complete
labelled atomic diagram, with negations and equalities, of its term
hull and the inclusions among the hulls of its subsets.
\end{sourcequote}

The bundled version of \texttt{tpFinPieces}: witnesses of the coherent bundled types (\texttt{tpB\_coherent\_colors}), their term hulls, and the hull maps along \texttt{Prod.map e id} form a \texttt{FinPieces K} when the admitted class has vertex LS witnesses.

\textbf{Structure} (\texttt{TpWitB}). A realization of a bundled type by bundles with injective sort sequences.

\textbf{Theorem} (\texttt{tpWitB\_nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty (TpWitB P (c m hm))}.

\textbf{Definition} (\texttt{witB}). The chosen bundled witness at arity \texttt{k + 1}.

\textbf{Theorem} (\texttt{tpPieceB\_tp}). Under the hypotheses displayed in its signature, \texttt{tpCode (L := L) (witB hc k).v = tpCode ((witB hc l).v ∘ Prod.map e id)}.

\textbf{Definition} (\texttt{tpFinPiecesB}). \textbf{The finite pieces of \texttt{K} from bundled samples.}

\textbf{Theorem} (\texttt{tpCode\_comp}). Equal types stay equal after relabelling the variables.

\textbf{Theorem} (\texttt{subBundle\_tp}). Under the hypotheses displayed in its signature, \texttt{tpCode (L := L) ((witB hc k).v ∘ Prod.map id σ) = tpCode (((witB hc l).v ∘ Prod.map id σ) ∘ Prod.map e id)}.

\textbf{Definition} (\texttt{PiecesHom.comp}). Composition of piece transformations (the sort chain \texttt{X → Y → L}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/HullBundle83.lean}{AEC/Section8/HullBundle83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: coherent colors whose coordinates satisfy prescribed formulas}{Lemma 8.3: coherent colors whose coordinates satisfy prescribed formulas}}\label{lean:AEC.Section8.HullColorsFormula83}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.HullBundle83} (sections/08-marked-increments.tex, lines 198--203).}\par\smallskip

If every coordinate of every long bundled sequence satisfies a prescribed formula \texttt{θ i} (e.g. "is a chart point"), the extracted coherent colors record it, so the coordinates of every witness bundle satisfy it too.

\textbf{Theorem} (\texttt{witB\_realize}). Witness bundles satisfy the recorded coordinate formulas.

\textbf{Definition} (\texttt{TpSampleBF2}). Bundled samples whose coordinates satisfy \texttt{θ} and whose increasing pairs of same-sort coordinates satisfy \texttt{ρ}.

\textbf{Theorem} (\texttt{tpSampleBF2\_reindex}). Under the hypotheses displayed in its signature, \texttt{TpSampleBF2 P θ ρ (S.reindex e)}.

\textbf{Theorem} (\texttt{tpB\_coherent\_colors\_formula2\_demand}). \textbf{Coherent colors with formulas on coordinates and increasing pairs, under the joint size / saturation demand.} As \texttt{tpB\_coherent\_colors\_formula2}, with the samples additionally meeting the demand \texttt{sat} at least their size and having \textbf{well-ordered index sets} (Lemma 8.3: "take a long ordinal-indexed sequence"; the sample's horizontal index set must contain an order copy of the input well-order \texttt{H}, and thinning a well-order keeps it a well-order).

\textbf{Theorem} (\texttt{witB\_realize2}). Witness bundles satisfy the recorded formulas on increasing pairs.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/HullColorsFormula83.lean}{AEC/Section8/HullColorsFormula83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: hulls in a sublanguage}{Lemma 8.3: hulls in a sublanguage}}\label{lean:AEC.Section8.HullSub83}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.HullBundle83} (sections/08-marked-increments.tex, lines 198--203).}\par\smallskip

The sort objects of the pair template (\texttt{X\_H → Y\_H → L\_H}) are term hulls of one tuple in nested sublanguages of the expanded sample language. For \texttt{ψ : L₀ →ᴸ L} and \texttt{φ₀ : K.τ →ᴸ L₀}, the \texttt{L₀}-hull of a tuple maps into its \texttt{L}-hull by \texttt{ψ.onTerm}; after reducts this is a \texttt{τ}-embedding over the sample, and it is strong when both hulls are strong in the sample (coherence).

\textbf{Definition} (\texttt{subHull}). The \texttt{L₀}-hull of a tuple of an \texttt{L}-structure (computed in the reduct).

\textbf{Definition} (\texttt{subHullModel}). The \texttt{τ}-model of the \texttt{L₀}-hull.

\textbf{Definition} (\texttt{subHullEmb}). The \texttt{L₀}-hull embedding into the sample, after reduct.

\textbf{Definition} (\texttt{SubHullStrong}). Vertex LS witnesses for the sublanguage hulls.

\textbf{Definition} (\texttt{reductClass}). The admitted \texttt{L₀}-structures: reducts of admitted \texttt{L}-structures.

\textbf{Theorem} (\texttt{hullStrong\_reductClass}). Under the hypotheses displayed in its signature, \texttt{HullStrong φ₀ (reductClass ψ P)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/HullSub83.lean}{AEC/Section8/HullSub83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: bundled hull pieces in a sublanguage (the sort chain via \texttt{subPiecesHom})}{Lemma 8.3: bundled hull pieces in a sublanguage (the sort chain via subPiecesHom)}}\label{lean:AEC.Section8.HullSubBundle83}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.HullBundle83} (sections/08-marked-increments.tex, lines 198--203).}\par\smallskip

For bundled samples in \texttt{L} and a sublanguage \texttt{ψ : L₀ →ᴸ L} (over \texttt{φ₀ : K.τ →ᴸ L₀}): the \texttt{L₀}-hulls of selected sort coordinates \texttt{σ} form finite pieces of \texttt{K}; nested selections give strong natural maps between them, and the \texttt{L₀}-hulls include strongly and naturally into the \texttt{L}-hulls. This is the sort chain \texttt{X\_H → Y\_H} (sublanguage) \texttt{→ L\_H} (full language).

\textbf{Theorem} (\texttt{tpCode\_reduct'}). Equal \texttt{L}-types give equal \texttt{L₀}-types in the reducts (any variable type).

\textbf{Definition} (\texttt{subLangPieces}). \textbf{Sublanguage bundled pieces}: the \texttt{L₀}-hulls of the \texttt{σ}-coordinates of the witnesses.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/HullSubBundle83.lean}{AEC/Section8/HullSubBundle83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: type colors for samples in an expanded language}{Lemma 8.3: type colors for samples in an expanded language}}\label{lean:AEC.Section8.HullTypes83}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.HullBundle83} (sections/08-marked-increments.tex, lines 198--203).}\par\smallskip

The coloring layer of the hull extraction in Lemma 8.3, independent of the particular pair samples. A sample is an ordered injective sequence in a structure for an arbitrary (expanded) first-order language \texttt{L}; a finite index set is colored by the complete type (the set of true \texttt{L}-formulas) of the increasing tuple it enumerates. The palette at each arity is the set-sized \texttt{Set (L.Formula (Fin m))}. The family is closed under thinning, the color of a sub-tuple is the restriction (\texttt{relabel}) of the color of the tuple, and so the generic tower (\texttt{coherent\_colors}, \texttt{coherent\_colors\_compat}) gives coherent colors at all arities with arbitrarily large homogeneous samples. The labelled atomic diagram of the term hull of a tuple, and the inclusions among the hulls of its subsets, are read off this type (atomic formulas in the terms of \texttt{L}).

\textbf{Definition} (\texttt{TpColor}). The palette at arity \texttt{m}: sets of \texttt{L}-formulas in \texttt{m} variables.

\textbf{Definition} (\texttt{tpCode}). The type of a tuple.

\textbf{Definition} (\texttt{tpRes}). Restriction of a type along an increasing map of positions.

\textbf{Definition} (\texttt{TpSample}). Samples admitted by a property \texttt{P} of \texttt{L}-structures: an injective sequence in an admitted structure, colored by types.

\textbf{Theorem} (\texttt{orderEmbOfFin\_map}). The increasing enumeration of an embedded finite set.

\textbf{Definition} (\texttt{TpColorB}). The bundled palette at arity \texttt{m}.

\textbf{Definition} (\texttt{tpResB}). Restriction of a bundled type along an increasing map of positions.

\textbf{Theorem} (\texttt{tpResB\_tpCode}). Under the hypotheses displayed in its signature, \texttt{tpResB r f (tpCode (L := L) v) = tpCode (v ∘ Prod.map f id)}.

\textbf{Definition} (\texttt{bundleOf}). The bundles of an increasing enumeration.

\textbf{Definition} (\texttt{TpSampleB}). Bundled samples: every sort sequence of the bundle is injective.

\textbf{Theorem} (\texttt{tpSampleB\_compat}). Under the hypotheses displayed in its signature, \texttt{S.col m' (Finset.univ.map (f.trans (s.orderEmbOfFin hs)).toEmbedding) = tpResB r f (S.col m s)}.

\textbf{Theorem} (\texttt{tpSampleB\_mono}). Under the hypotheses displayed in its signature, \texttt{TpSampleB Q r S}.

\textbf{Definition} (\texttt{TpSampleD}). Bundled samples whose ambient structure meets a demand \texttt{sat} at least the sample size (the order saturation of the ambient chart orders).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/HullTypes83.lean}{AEC/Section8/HullTypes83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: a coherent finite-subset Löwenheim–Skolem system}{Lemma 8.3: a coherent finite-subset LowenheimSkolem system}}\label{lean:AEC.Section8.LSSystem83}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.HullBundle83} (sections/08-marked-increments.tex, lines 198--203).}\par\smallskip

Port of \texttt{AEC.Section2.FiniteHull} (the hull recursion on finite subsets of \texttt{Fin n}) to finite subsets of an arbitrary index type: for \texttt{M ∈ K} and \texttt{base : α → M}, strong submodels \texttt{N\_s} for nonempty finite \texttt{s ⊆ α}, containing \texttt{base '' s}, of size at most \texttt{LS(K)}, with strong factor maps \texttt{N\_t → N\_s} for \texttt{t ⊊ s}. This is the directed system behind the LS witness expansion (\texttt{infra\_83\_vertex\_ls\_expansion}).

\textbf{Definition} (\texttt{properSubs}). The nonempty subsets of \texttt{s} of strictly smaller cardinality.

\textbf{Theorem} (\texttt{mem\_properSubs}). Under the hypotheses displayed in its signature, \texttt{t ∈ properSubs s ↔ t ⊆ s ∧ t.Nonempty ∧ t.card < s.card}.

\textbf{Definition} (\texttt{displayed}). The displayed elements of \texttt{s}.

\textbf{Definition} (\texttt{lowerRanges}). The ranges of the hulls of the nonempty proper subsets of \texttt{s}.

\textbf{Definition} (\texttt{subHullStep}). One step of the hull recursion: the displayed elements of \texttt{s}, together with the ranges of the hulls of its nonempty proper subsets.

\textbf{Theorem} (\texttt{cardRel\_wf}). Under the hypotheses displayed in its signature, \texttt{WellFounded (fun a b : \{t : Finset α // t.Nonempty\} => a.1.card < b.1.card)}.

\textbf{Definition} (\texttt{subHull}). Hulls of the nonempty subsets of a finite set of displayed elements, built by recursion on the size of the subset.

\textbf{Theorem} (\texttt{subHull\_eq}). Under the hypotheses displayed in its signature, \texttt{subHull ch base s = subHullStep ch base s fun t \_ => subHull ch base t}.

\textbf{Definition} (\texttt{subModel}). The strong submodel assigned to a nonempty finite set of displayed elements.

\textbf{Definition} (\texttt{subIncl}). A construction producing a term of \texttt{Language.Embedding K.τ (subModel ch base s).carrier M.carrier}.

\textbf{Theorem} (\texttt{subModel\_mem}). Under the hypotheses displayed in its signature, \texttt{K.Mem (subModel ch base s)}.

\textbf{Theorem} (\texttt{subIncl\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (subIncl ch base s)}.

\textbf{Theorem} (\texttt{subIncl\_covers}). Under the hypotheses displayed in its signature, \texttt{∃ x, subIncl ch base s x = a}.

\textbf{Definition} (\texttt{subInclFactor}). A smaller hull sits inside a larger one. The two inclusions into \texttt{M} determine the factor, and coherence makes that factor strong.

\textbf{Theorem} (\texttt{subInclFactor\_comp}). Under the hypotheses displayed in its signature, \texttt{(subIncl ch base s).comp (subInclFactor ch base t s hsub hlt) = subIncl ch base t}.

\textbf{Theorem} (\texttt{subModel\_card}). Finitely many smaller hulls, each of size at most \texttt{LS(K)}, still have size at most \texttt{LS(K)}.

\textbf{Theorem} (\texttt{mem\_of\_ch}). Under the hypotheses displayed in its signature, \texttt{K.Mem M}.

\textbf{Theorem} (\texttt{subIncl\_covers\_sub}). Under the hypotheses displayed in its signature, \texttt{∃ y, subIncl ch base s y = subIncl ch base t x}.

\textbf{Definition} (\texttt{sysMap}). The maps of the finite-subset system.

\textbf{Theorem} (\texttt{sysMap\_spec}). Under the hypotheses displayed in its signature, \texttt{subIncl ch base s (sysMap ch base t s hts x) = subIncl ch base t x}.

\textbf{Theorem} (\texttt{strong\_of\_directed\_cover}). \textbf{Directed covers are strong.}  If a model \texttt{A} embedded in \texttt{N ∈ K} is covered by the images of a directed system of models of \texttt{K} with strong maps, each strong in \texttt{N} through \texttt{A}, then \texttt{A} is strong in \texttt{N} (Lemma 2.1 and isomorphism invariance). This turns the directed LS system into strongness of the closure under the witness functions.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/LSSystem83.lean}{AEC/Section8/LSSystem83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3, any scheme: the stage data (general \texttt{Template83Data})}{Lemma 8.3, any scheme: the stage data (general Template83Data)}}\label{lean:AEC.Section8.Lemma83GeneralStages}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.HullBundle83} (sections/08-marked-increments.tex, lines 198--203).}\par\smallskip

arity" and "Removing the arity restriction". This file states the data those stages produce for an arbitrary working scheme \texttt{W} of shape \texttt{S} (the single-model \texttt{Template83Data} of \texttt{Lemma83PieceMatch} fixes \texttt{oneVertexShape} and a \texttt{SingleModelData}). The colour layer reuses the model-independent \texttt{Hull83} extraction (\texttt{TpColorB}, \texttt{TpSampleB}, \texttt{Joint}, \texttt{tpResB}).

\textbf{Definition} (\texttt{StrongCover83}). \textbf{A directed cover by strong witness models} : "For each finite list in a vertex choose a small strong submodel containing it and the models already chosen for its proper sublists ... these enumerated small submodels form a directed cover of each vertex intersection ... Thus the intersection is strong by the directed-union axioms." The images of a directed system of models of \texttt{K} with strong maps cover \texttt{A}, each strong in \texttt{N} through \texttt{f} (input of \texttt{LS83.strong\_of\_directed\_cover}).

\textbf{Structure} (\texttt{NOrd83}). A nonempty linear order (the chart orders \texttt{J, Z, W} and \texttt{J\_H, Z\_H, W\_H}).

\textbf{Definition} (\texttt{InSupp83}). \texttt{x} lies in the value of the template on the finite suborder \texttt{s} (its horizontal support is contained in \texttt{s}; ).

\textbf{Structure} (\texttt{Sample83G}). \textbf{A sample} (proof of Lemma 8.3, 3341-3346): "At arbitrarily high closed input levels choose a pair X = F(J) ≤ Y, Y ≃ F(Z), with Y all-dominated over X + b. ... We may take J, Z, and a further order W, to be padded dense orders. ... In addition, W has many disjoint convex substrips, each of the level size. Proposition 6.15, in its presentation-invariant form, puts Y over X into L = F(J + W)." Here \texttt{F} is the template of \texttt{C} (\texttt{W.template}).

\textbf{Definition} (\texttt{Sample83G.PresBy}). \texttt{eL} is an arrow of \texttt{W} applied to \texttt{N.e} on \texttt{J ⊕ₗ W}. No distinguished data.

\textbf{Structure} (\texttt{SampleLangData83G}). \textbf{The samples and their language: the fixed language} (data part of \texttt{SampleLang83G}) : "Expand a sample by sorts for the orders and charts, chart evaluation maps, the inclusions, and the mark. ... This is one fixed set-sized finitary expansion." \texttt{Adm} marks the expanded samples; \texttt{large} is the availability of arbitrarily large ones with \texttt{r} injective distinguished sequences ("a long ordinal-indexed sequence bundling an increasing sequence in each order sort and a sequence of distinct retraction indices"); \texttt{expands} reads a sample, at a level of \texttt{R}, off every admissible structure.

\textbf{Definition} (\texttt{SampleLangData83G.slotθ}). A construction producing a term of \texttt{D.L.Formula (Fin 1)}.

\textbf{Definition} (\texttt{SampleLangData83G.slotρ}). A construction producing a term of \texttt{D.L.Formula (Fin 2)}.

\textbf{Theorem} (\texttt{SampleLangData83G.realize\_slotθ}). Under the hypotheses displayed in its signature, \texttt{(D.slotθ i).Realize (fun \_ => x) ↔ (i = D.jSlot → Language.Structure.RelMap (D.isChart 0) ![x]) ∧ (i = D.zSlot → Language.Structure.RelMap (D.isChart 1) ![x]) ∧ (i = …}.

\textbf{Theorem} (\texttt{SampleLangData83G.realize\_slotρ}). Under the hypotheses displayed in its signature, \texttt{(D.slotρ i).Realize ![x, y] ↔ (i = D.jSlot → Language.Structure.RelMap (D.chartLt 0) ![x, y]) ∧ (i = D.zSlot → Language.Structure.RelMap (D.chartLt 1) ![x, y]) ∧ (i = …}.

\textbf{Definition} (\texttt{SampleLangData83G.ExpandsBy}). \textbf{An expanded sample} : the \texttt{D.L}-structure \texttt{M} is an expansion of a sample at a level of \texttt{R} by the symbols of \texttt{D} (the body of \texttt{SampleLang83G.expands}).

\textbf{Definition} (\texttt{SampleLangData83G.Expands}). \textbf{An expanded sample} , packaged as some sample at a level of \texttt{R}. Definitionally the old \texttt{Expands}: \texttt{∃ μ ∈ R, ∃ Sm, ExpandsBy}.

\textbf{Definition} (\texttt{SampleLangData83G.DDEval}). A construction producing a term of \texttt{Prop}.

\textbf{Structure} (\texttt{SampleLang83G}). \textbf{The samples and their language} : the fixed language \texttt{SampleLangData83G} with the admissible structures \texttt{Adm} (each an expanded sample, \texttt{expands}) and arbitrarily large ones (\texttt{large}).

\textbf{Structure} (\texttt{Hulls83G}). Coherent colours with arbitrarily large homogeneous admissible samples at every arity (the single-model fields \texttt{c}, \texttt{hc}, \texttt{hcoh} of \texttt{Template83Data}).

\textbf{Structure} (\texttt{EvalCol83G}). \textasteriskcentered{}\textasteriskcentered{}The homogeneous colours evaluated on \texttt{H the source I} at a level of \texttt{T} an \texttt{SL.L}-structure \texttt{EH I} (the expanded structure of the evaluation) with an \texttt{I}-indexed distinguished sequence (\texttt{seq}, injective in every slot) all of whose increasing finite bundles have the homogeneous colour \texttt{Hc.c} (\texttt{evaluates}).

\textbf{Definition} (\texttt{EvalCol83G.restrict}). Restricting the evaluation to a smaller tail of levels.

\textbf{Structure} (\texttt{Template83G}). \textbf{The general template bundle} (any-scheme \texttt{Template83Data}): the extracted term data evaluated on well-orders \texttt{H} : "Let H be a well-order of a sufficiently closed input size λ, and evaluate the extracted term data on H. Write the resulting chart orders as J\_H, W\_H, Z\_H, and the underlying objects as X\_H, Y\_H, L\_H. The evaluation and representation functions give both directions of generation: X\_H = F(J\_H), Y\_H ≃ F(Z\_H), L\_H = F(J\_H + W\_H)." \texttt{lstr}/\texttt{seq}/\texttt{evaluates} (from \texttt{EvalCol83G}): the expanded structure \texttt{EH} in which the distinguished \texttt{H}-sequence has the homogeneous colours, with the occurrences of \texttt{Y\_H} in it (\texttt{occH}). \texttt{eX}, \texttt{eY} present the values by the new template \texttt{F\textasciicircum{}b}; \texttt{hpres}, \texttt{hmark} are clauses (1)-(2) of \texttt{Lemma83Values}.

\textbf{Definition} (\texttt{VertexLS}). \textbf{Vertex LS witnesses} : "The vertex LS witnesses prove X\_H → Y\_H → L\_H componentwise strong over X\_H → L\_H. They also prove this for maps induced by order embeddings of H, including mixed sizes. ... Since arrows of C are componentwise, these are underlying arrows." The inclusions, the maps to \texttt{L\_H}, and the transported \texttt{F\textasciicircum{}b(f)} on both components are arrows of \texttt{C} (\texttt{W.permitted}).

\textbf{Definition} (\texttt{HorizSupport}). An occurrence of \texttt{Y\_H} has a term representation using at most \texttt{q} horizontal indices : it is the image of the value of \texttt{F\textasciicircum{}b} on a finite suborder of \texttt{I} with at most \texttt{q} points.

\textbf{Definition} (\texttt{BoundedArity}). \textbf{Bounded horizontal arity} : the mark realizes the prescribed type ("The mixed stationary prescription first shows that the mark in Y\_H realizes p\_\{X\_H\}"), and every bounded list \texttt{(b, c)} whose entries have a common finite horizontal arity bound has a type over \texttt{X\_H} isolated relative to \texttt{b} .

\textbf{Definition} (\texttt{AllDom}). \textbf{Removing the arity restriction} : "Thus Y\_H is all-dominated."

\textbf{Definition} (\texttt{val}). The values of the general template: marked pairs once the stages hold.

\textbf{Theorem} (\texttt{values}). \textbf{Assembly} (first sentence of Lemma 8.3 from the stages): the values are marked pairs, presented by \texttt{F\textasciicircum{}b}, with the order arrows and the mark carried (\texttt{Lemma83Values}).

\textbf{Structure} (\texttt{Template83Construction}). The concrete Lemma 8.3 construction before its natural-presentation data is erased by projecting to \texttt{Lemma83Values}. Section 8.4 uses \texttt{data.JH} and \texttt{data.genX} to keep the base copy of the pair template aligned with the working scheme's natural presentation.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma83GeneralStages.lean}{AEC/Section8/Lemma83GeneralStages.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3, stage 3, sub-stage (3d): chart and colimit data for the \texttt{L}-pieces}{Lemma 8.3, stage 3, sub-stage (3d): chart and colimit data for the L-pieces}}\label{lean:AEC.Section8.Lemma83Stage3L}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.HullBundle83} (sections/08-marked-increments.tex, lines 198--203).}\par\smallskip

Paper (proof of Lemma 8.3, "Homogeneous finite hulls"): "Write the resulting chart orders as \texttt{J\_H, W\_H, Z\_H}, and the underlying objects as \texttt{X\_H, Y\_H, L\_H}. The evaluation and representation functions give both directions of generation: \texttt{X\_H = F(J\_H)}, \texttt{Y\_H ≃ F(Z\_H)}, \texttt{L\_H = F(J\_H + W\_H)}." The \texttt{X}- and \texttt{Y}-pieces carry this data (\texttt{ColimitData83}); the \texttt{L}-pieces (\texttt{tpFinPiecesB} for the full language, the template's \texttt{FL}) did not, because the colored language had no \texttt{L}-chart sort. Since sub-plan (3c) the third sort of \texttt{chartLang} is the full \texttt{J⁺}-chart, and \texttt{thetaM 2}, \texttt{rhoM 2} are its (unary, binary) chart relations.

\textbf{Definition} (\texttt{LPieces83}). \textbf{The \texttt{L}-pieces} \texttt{L\_k} (paper: \texttt{L\_H}): the full-language term hulls of the bundles of the witnesses, read as \texttt{τ}-structures (the \texttt{FL} of \texttt{infra\_83\_pairMS3\_joint}).

\textbf{Definition} (\texttt{lCoord83}). The coordinate \texttt{(a, 2)} of the \texttt{L}-piece \texttt{L\_k}: the hull element of the slot-2 point of the \texttt{a}-th bundle (the \texttt{W}-sequence).

\textbf{Definition} (\texttt{LChartFactsAt83}). \textbf{Chart facts of one \texttt{L}-piece} (the \texttt{L}-analogue of \texttt{XChartFactsAt83}): the chart \texttt{ε : L\_k ≅ F(H\_k)} sends the coordinate \texttt{(a, 2)} to the skeleton point \texttt{j a}; its chart points (sort-\texttt{2} points of the hull, read in the hull's full-language structure) are exactly the skeleton points \texttt{skeleton p}, \texttt{p ∈ H\_k}; the sort-\texttt{2} chart order of the hull is the order of \texttt{H\_k}; and \texttt{ε} carries the \texttt{L}-labels of the hull to the labels of \texttt{E(H\_k)}.

\textbf{Definition} (\texttt{LChartFacts83}). The chart facts of all the \texttt{L}-pieces.

\textbf{Structure} (\texttt{LColimit83}). \textbf{Type-level colimit data of the \texttt{L}-pieces} (the \texttt{L}-analogue of \texttt{XColimit83}): the charts \texttt{ε\_k : L\_k ≅ F(H\textasciicircum{}L\_k)} with their chart facts, the functor \texttt{h} of chart orders, naturality of the charts, the coordinates and the colimit data over them.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma83Stage3L.lean}{AEC/Section8/Lemma83Stage3L.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Homogeneous finite hulls}{Homogeneous finite hulls}}\label{lean:AEC.Section8.infra_83_homogeneous_hulls_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.HullBundle83} (sections/08-marked-increments.tex, lines 198--203).}\par\smallskip

This module establishes the following: Homogeneous finite hulls.

\textbf{Theorem} (\texttt{infra\_83\_homogeneous\_hulls\_general}). Under the hypotheses displayed in its signature, \texttt{Nonempty (Hulls83G SL)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_homogeneous_hulls_general.lean}{AEC/Section8/infra\_83\_homogeneous\_hulls\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: generic coherent color extraction (hull extraction, combinatorial core)}{Lemma 8.3: generic coherent color extraction (hull extraction, combinatorial core)}}\label{lean:AEC.Section8.HullExtract83}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 203--208 --- proof of Lemma 8.3}
The palette
has a fixed set bound.  The finite-arity extraction used in
Theorem~2.6 chooses compatible colors at
all finite arities while retaining arbitrarily large homogeneous
samples.  Retain at the same time arbitrarily high prescribed
order-saturation bounds.
\end{sourcequote}

The proof of Lemma 8.3 (Section 8,  the source ) extracts the pair template "exactly as in Theorem 2.6": it "chooses compatible colors at all finite arities while retaining arbitrarily large homogeneous samples", where the color of an increasing tuple is the isomorphism type of its displayed finite hull in the expanded pair sample.

The Section 2 formalization (\texttt{AEC.Section2.CoherentColor}, \texttt{exists\_extend}, \texttt{colorTower}) does this for \texttt{FamilyCode K n} colors read from samples of \texttt{K}. Here the same argument is stated once for an arbitrary family of samples closed under thinning, with set-sized palettes, so that it can be instantiated for the expanded pair samples of Lemma 8.3 (whose colors carry the mark, edge, chart and retraction data) instead of being redone.

\textbf{Structure} (\texttt{ColorSample}). An index-ordered sample colored at every arity: \texttt{col m s} is the color of the increasing tuple enumerating \texttt{s} (only used when \texttt{s.card = m}).

\textbf{Definition} (\texttt{ColorSample.restrict}). Thinning a sample to an index subset keeps each tuple's color.

\textbf{Definition} (\texttt{Homog}). Every positive tuple of arity at most \texttt{n} has the prescribed color.

\textbf{Definition} (\texttt{Joint}). Admissible samples of size at least \texttt{κ}, homogeneous through arity \texttt{n} for \texttt{d}.

\textbf{Definition} (\texttt{upd}). Replace the color at arity \texttt{n + 1}.

\textbf{Theorem} (\texttt{upd\_self}). Under the hypotheses displayed in its signature, \texttt{upd n d c (n + 1) h = c}.

\textbf{Theorem} (\texttt{upd\_of\_le}). Under the hypotheses displayed in its signature, \texttt{upd n d c m hm0 = d m hm0}.

\textbf{Theorem} (\texttt{le\_sum\_apply'}). Under the hypotheses displayed in its signature, \texttt{f i ≤ sum f}.

\textbf{Theorem} (\texttt{exists\_extend}). One step of the color tower (the analogue of Section 2's \texttt{exists\_extend}): colors through arity \texttt{n} with arbitrarily large homogeneous samples admit a color at arity \texttt{n + 1} with the same property. If every candidate color failed at some size, the successor of the sum of those sizes would still carry a homogeneous thinning by the Erdős–Rado partition bound.

\textbf{Structure} (\texttt{Tower}). Colors through arity \texttt{n} with arbitrarily large homogeneous samples.

\textbf{Theorem} (\texttt{joint\_zero}). Under the hypotheses displayed in its signature, \texttt{Joint P 0 d κ}.

\textbf{Definition} (\texttt{junk}). Arbitrary default colors, read off some sample.

\textbf{Definition} (\texttt{tower}). The tower of coherent colors (the analogue of Section 2's \texttt{colorTower}).

\textbf{Theorem} (\texttt{tower\_stable}). Under the hypotheses displayed in its signature, \texttt{∀ n, m ≤ n → (tower hres hlarge n).d m hm0 = (tower hres hlarge m).d m hm0}.

\textbf{Theorem} (\texttt{coherent\_colors}). \textbf{Generic coherent color extraction.}  For any family of colored samples closed under thinning to index subsets and containing arbitrarily large samples, there are colors at all positive arities such that, for every arity bound \texttt{n} and every size \texttt{κ}, some admissible sample of size at least \texttt{κ} is homogeneous for those colors through arity \texttt{n}. This is the combinatorial core of the extraction in Theorem 2.6, reused by Lemma 8.3.

\textbf{Definition} (\texttt{ColorSample.reindex}). Reindexing a sample along an order embedding of index orders.

\textbf{Theorem} (\texttt{Homog.reindex}). Homogeneity survives reindexing along order embeddings: an \texttt{I}-indexed copy of a homogeneous sample, for any order \texttt{I} embedding into its index order, has the same colors. This is how the extracted colors are read on the index orders \texttt{J\_H}, \texttt{W\_H} of the template.

\textbf{Theorem} (\texttt{ColorSample.restrict\_eq\_reindex}). Restriction is reindexing along the inclusion.

\textbf{Theorem} (\texttt{coherent\_colors\_compat}). \textbf{Coherence of the extracted colors.}  If the colors of sub-tuples are computed from the color of a tuple by restriction maps \texttt{res} (as the finite-hull diagram of a sub-tuple is read off the diagram of the tuple), then the extracted colors are coherent: the arity-\texttt{m'} color is the restriction of the arity-\texttt{m} color along every increasing \texttt{Fin m' ↪o Fin m}. This is the compatibility the Ehrenfeucht–Mostowski limit of the template needs.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/HullExtract83.lean}{AEC/Section8/HullExtract83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: chart relations (skeleton predicates and chart orders)}{Lemma 8.3: chart relations (skeleton predicates and chart orders)}}\label{lean:AEC.Section8.ChartRel83}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 208--214 --- proof of Lemma 8.3}
Treat the requested homogeneous size
and the requested order saturation as one cardinal demand.
If each possible next color had a bound on the demands it could
meet, the supremum of those set-many bounds would contradict
the availability of samples.  Thus a single next color retains
unbounded demands.  Thinning the horizontal sequence does not
change the saturation of its ambient chart orders.
\end{sourcequote}

A purely relational language recording which elements are chart (skeleton) points of \texttt{X} and of \texttt{Y}, and the chart orders between them. Relations do not change term hulls, but they are recorded in the hull types, so a homogeneous witness bundle carries the chart of each hull and its order (needed to read \texttt{X\_H = F(J\_H)}, \texttt{Y\_H ≅ F(Z\_H)} and the order-saturation demand off the colors).

\textbf{Definition} (\texttt{chartLang}). Chart relations: unary \texttt{isChart\_s} and binary \texttt{chartLt\_s} for the three sorts \texttt{s : Fin 3}: \texttt{0} the \texttt{X}-chart \texttt{J}, \texttt{1} the \texttt{Y}-chart \texttt{Z}, \texttt{2} the \texttt{L}-chart \texttt{J + W = Jp} (all skeleton points of \texttt{E(Jp)}; its \texttt{W}-part is the sort-\texttt{2} points that are not sort-\texttt{0} points).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/ChartRel83.lean}{AEC/Section8/ChartRel83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Pull back a natural presentation through the chart-colimit order on an unbounded tail where the chart …}{Pull back a natural presentation through the chart-colimit order on an unbounded tail where the chart ...}}\label{lean:AEC.Section8.Lemma83GeneralChartPresentation}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.ChartRel83} (sections/08-marked-increments.tex, lines 208--214).}\par\smallskip

The natural presentation of the base template after pulling it back along the chart-colimit order.

\textbf{Theorem} (\texttt{chPullPointPattern}). Under the hypotheses displayed in its signature, \texttt{(chPointMap Hc 0 (t i).label.stage (t i).pos (t i).increasing ((t i).label.term.pos a) = chPointMap Hc 0 (t j).label.stage (t j).pos (t j).increasing ((t …}.

\textbf{Definition} (\texttt{chPullChartData}). A construction producing a term of \texttt{\{h : \#(Charts83G.Ch Hc 0 I) = \#I // IsPadded (Charts83G.Ch Hc 0 I)\}}.

\textbf{Definition} (\texttt{chPullPresentationObject}). A construction producing a term of \texttt{(W.restrictEligible T hT.1 hT.2).Object μ hμ}.

\textbf{Definition} (\texttt{chPullPresentationEquiv}). A construction producing a term of \texttt{((chPullTemplate Hc).present I).obj v |>.carrier ≃[K.τ] (((W.restrictEligible T hT.1 hT.2).asSystem hμ (chPullPresentationObject Hc fs N T hT hLang hμ I hI)).obj …}.

\textbf{Definition} (\texttt{chPullNaturalPresentation}). Pull back a natural presentation through the chart-colimit order on an unbounded tail where the chart language is smaller than every level.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma83GeneralChartPresentation.lean}{AEC/Section8/Lemma83GeneralChartPresentation.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3 for the Prop 5.6 scheme: the joint demand, with the mark as designated terms}{Lemma 8.3 for the Prop 5.6 scheme: the joint demand, with the mark as designated terms}}\label{lean:AEC.Section8.Lemma83PairDemandM}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.ChartRel83} (sections/08-marked-increments.tex, lines 208--214).}\par\smallskip

"Retain at the same time arbitrarily high prescribed order-saturation bounds. Treat the requested homogeneous size and the requested order saturation as one cardinal demand."  The saturation of a sample is read off its chart relations: the largest \texttt{κ ≤ \#M} such that the \texttt{X}-chart with its chart order is a \texttt{κ}-order-saturated linear order.

\textbf{Definition} (\texttt{chartXM}). \texttt{X}-chart predicate in a \texttt{pairLangM3}-structure.

\textbf{Definition} (\texttt{chartLtXM}). \texttt{X}-chart order in a \texttt{pairLangM3}-structure.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma83PairDemandM.lean}{AEC/Section8/Lemma83PairDemandM.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3, any scheme: the chart orders of the evaluation (definitions)}{Lemma 8.3, any scheme: the chart orders of the evaluation (definitions)}}\label{lean:AEC.Section8.Lemma83GeneralCharts}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 216--226 --- proof of Lemma 8.3}
Let \(H\) be a well-order of a sufficiently closed input size
\(\lambda\), and evaluate the extracted term data on \(H\).
Write the resulting chart orders as \(J_H,W_H,Z_H\), and the
underlying objects as \(X_H,Y_H,L_H\).  The evaluation and
representation functions give both directions of generation:
\[
       X_H=F(J_H),\qquad Y_H\cong F(Z_H),\qquad
       L_H=F(J_H+W_H).
\]
Representation equalities concern fixed finite tuples of terms
and therefore hold in actual homogeneous samples.
\end{sourcequote}

: "Let H be a well-order of a sufficiently closed input size λ, and evaluate the extracted term data on H. Write the resulting chart orders as J\_H, W\_H, Z\_H ... The increasing distinguished sequences pad the chart orders." The extracted colours \texttt{Hc.c} are realized by the witness bundles \texttt{Hull83.witB Hc.hJ k}; \texttt{G t k} is the chart sort of kind \texttt{t} in the term hull of the witness bundle of size \texttt{k + 1}, with transitions the shared hull maps (\texttt{Hull83.hullMap}, by coherence \texttt{Hc.hcoh}); the chart order on an order \texttt{I} is the shared colimit \texttt{OCol83.Col} over the nonempty finite subsets of \texttt{I}, with order maps \texttt{OCol83.colMap}.

\textbf{Theorem} (\texttt{emb\_rel1}). Under the hypotheses displayed in its signature, \texttt{Language.Structure.RelMap r ![f x] ↔ Language.Structure.RelMap r ![x]}.

\textbf{Theorem} (\texttt{emb\_rel2}). Under the hypotheses displayed in its signature, \texttt{Language.Structure.RelMap r ![f x, f y] ↔ Language.Structure.RelMap r ![x, y]}.

\textbf{Definition} (\texttt{wit}). The witness bundle realizing the colour at arity \texttt{k + 1}.

\textbf{Definition} (\texttt{HullK}). The term hull of the witness bundle of size \texttt{k + 1}.

\textbf{Definition} (\texttt{G}). The chart sort of kind \texttt{t} in the hull of size \texttt{k + 1}.

\textbf{Instance} (\texttt{instLinearOrderG}). The chart order, pulled back from the admissible witness structure (\texttt{infra\_83\_chart\_order\_general}).

\textbf{Theorem} (\texttt{lt\_iff}). Under the hypotheses displayed in its signature, \texttt{x < y ↔ SL.LtK t (Hull83.hullVal (wit Hc k).v x.1) (Hull83.hullVal (wit Hc k).v y.1)}.

\textbf{Theorem} (\texttt{tp}). Under the hypotheses displayed in its signature, \texttt{Hull83.tpCode (L := SL.L) (wit Hc k).v = Hull83.tpCode ((wit Hc l).v ∘ Prod.map e id)}.

\textbf{Definition} (\texttt{hm}). The hull map along \texttt{e} as an \texttt{L}-embedding into the bigger witness structure.

\textbf{Theorem} (\texttt{inK\_hullMap}). Under the hypotheses displayed in its signature, \texttt{SL.InK t (Hull83.hullVal (wit Hc l).v (Hull83.hullMap (Prod.map e id) (tp Hc k l e) x)) ↔ SL.InK t (Hull83.hullVal (wit Hc k).v x)}.

\textbf{Definition} (\texttt{hG}). The transition maps of the chart sorts (shared hull maps).

\textbf{Theorem} (\texttt{hG\_id}). Under the hypotheses displayed in its signature, \texttt{hG Hc t (idEmb (α := Fin (k + 1))) p = p}.

\textbf{Theorem} (\texttt{hG\_comp}). Under the hypotheses displayed in its signature, \texttt{hG Hc t (e.trans f) p = hG Hc t f (hG Hc t e p)}.

\textbf{Definition} (\texttt{slot}). The slot of kind \texttt{t} of the distinguished sequence.

\textbf{Theorem} (\texttt{inK\_slot}). The slot entries are chart positions .

\textbf{Definition} (\texttt{slotEl}). The slot entry at position \texttt{a} as an element of the chart sort.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{Nonempty (G Hc t k)}.

\textbf{Definition} (\texttt{Ch}). \textbf{The chart orders of the evaluation}: \texttt{Ch 0 I = J\_I}, \texttt{Ch 1 I = Z\_I}, \texttt{Ch 2 I = W\_I}.

\textbf{Instance} (\texttt{instLOCh}). The canonical instance \texttt{LinearOrder (Ch Hc t I)}.

\textbf{Instance} (\texttt{instNeCh}). The canonical instance \texttt{Nonempty (Ch Hc t I)}.

\textbf{Definition} (\texttt{chMap}). The order maps of the chart orders.

\textbf{Definition} (\texttt{chSupport}). The finite support selected by an increasing list.

\textbf{Definition} (\texttt{chSupportCoord}). The coordinate embedding induced by an increasing list on its finite support.

\textbf{Definition} (\texttt{chPointAt}). Realize a finite-stage point at a specified nonempty support.

\textbf{Definition} (\texttt{chPoint}). Put a finite-level chart point into the colimit using the finite increasing list of input positions that supports it.

\textbf{Theorem} (\texttt{chCardSuccPred}). A nonempty finite support has the expected successor cardinality.

\textbf{Theorem} (\texttt{chPoint\_orderEmb}). The canonical enumeration of a finite support realizes its finite-stage points as colimit inclusions.

\textbf{Definition} (\texttt{chPointMap}). The finite-stage chart order embeds into the colimit along a chosen list of input positions.

\textbf{Theorem} (\texttt{chSupport\_pos}). The increasing list gives the canonical positions of its entries in its finite support.

\textbf{Theorem} (\texttt{chSupportCoord\_pos}). Under the hypotheses displayed in its signature, \texttt{chSupportCoord q hq i = OCol83.pos (chSupport k q hq) (q i) (Finset.mem\_image\_of\_mem q (Finset.mem\_univ i))}.

\textbf{Theorem} (\texttt{chMap\_chPointAt}). The realization at a finite support commutes with the chart-colimit map.

\textbf{Theorem} (\texttt{chMap\_chPoint}). The finite-list realization is natural under order embeddings. The two supports are compared after pushing to their common finite union, avoiding any cast between extensionally equal Finsets.

\textbf{Theorem} (\texttt{chPointMap\_comp}). Naturality of the finite-stage embedding along an embedding of input orders.

\textbf{Theorem} (\texttt{chPointMap\_congr}). Changing only the proof that a list is increasing does not change its chart embedding.

\textbf{Structure} (\texttt{ChPullLabel}). A pulled-back label stores a finite-stage term and its stage. The input positions select the finite support on which that term is placed in the chart colimit.

\textbf{Definition} (\texttt{chPullTemplate}). The base template after substituting the chart-colimit order.

\textbf{Definition} (\texttt{chPullRealize}). Realize a finite-stage term at the chart points selected by an increasing input list.

\textbf{Definition} (\texttt{chPullTerm}). The original template term obtained from a pulled-back label.

\textbf{Theorem} (\texttt{chPullRealize\_eq}). Pulled-back realization is the original realization of the induced chart-order term.

\textbf{Theorem} (\texttt{chPullRealize\_surjective}). Every value of the pulled-back template has a finite-stage realization.

\textbf{Theorem} (\texttt{chPullRealize\_map}). Substitution in the pulled-back realization is induced by \texttt{chMap}.

\textbf{Theorem} (\texttt{finiteConfig\_orderIso}). A finite family of positions with the same equality and order pattern induces an order isomorphism between its two finite supports.

\textbf{Theorem} (\texttt{chPointMap\_pattern}). Relative order of finite-stage points in the chart colimit depends only on the joint order pattern of the finite support lists.

\textbf{Definition} (\texttt{chPullPoint}). A construction producing a term of \texttt{Ch Hc 0 I}.

\textbf{Theorem} (\texttt{chPointMap\_pair\_pattern}). Under the hypotheses displayed in its signature, \texttt{(chPullPoint Hc fs v a q₀ hq₀ x = chPullPoint Hc fs v b q₁ hq₁ y ↔ chPullPoint Hc fs v a' r₀ hr₀ (Fin.cast (congrArg (fs.arity v) (congrArg (fun l : ChPullLabel Hc fs v …}.

\textbf{Definition} (\texttt{chPullFS}). The pulled-back template inherits finite support from the original template.

\textbf{Structure} (\texttt{XYTrans83G}). The inclusions of the evaluation on the values of the old template \texttt{F} (; ): \texttt{ι : F(J\_I) → F(Z\_I)} and \texttt{λ : F(Z\_I) → F(J\_I + W\_I)} with \texttt{λ ∘ ι = F(inl)}.

\textbf{Definition} (\texttt{FbPresent}). The doubled-shape system of the pair template at \texttt{I}: base copy \texttt{F(J\_I)}, extension copy \texttt{F(Z\_I)}, edge the inclusion \texttt{ι\_I} (any-scheme form of \texttt{pairPresent83}).

\textbf{Definition} (\texttt{FbOnOrder}). The order maps of the pair template (any-scheme form of \texttt{pairOnOrder83}).

\textbf{Definition} (\texttt{Fb}). \textbf{The pair template \texttt{F\textasciicircum{}b}} (any-scheme form of \texttt{pairTemplate83}): values \texttt{F(J\_I) → F(Z\_I)}, order maps \texttt{F(J\_f)}, \texttt{F(Z\_f)}. Functoriality from \texttt{infra\_83\_colMap\_functor} and the template laws of \texttt{W.template}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma83GeneralCharts.lean}{AEC/Section8/Lemma83GeneralCharts.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The transports exist and are determined by the representations}{The transports exist and are determined by the representations}}\label{lean:AEC.Section8.infra_83_XY_embed_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma83GeneralCharts} (sections/08-marked-increments.tex, lines 216--226).}\par\smallskip

This module establishes the following: the transports exist and are determined by the representations.

\textbf{Definition} (\texttt{RJZk}). The relation of \texttt{ι} at one finite level \texttt{k} (on the hull chart orders).

\textbf{Definition} (\texttt{GLk}). The positions of \texttt{J + W} in the hull of level \texttt{k}.

\textbf{Definition} (\texttt{qv}). The hull element of a position of \texttt{J + W}.

\textbf{Theorem} (\texttt{hvL\_eq}). Under the hypotheses displayed in its signature, \texttt{hvL Hc x = Hull83.hullVal (wit Hc k).v (qv Hc x)}.

\textbf{Definition} (\texttt{RZLk}). The relation of \texttt{λ} at one finite level \texttt{k}.

\textbf{Theorem} (\texttt{level\_emb2}). \textbf{One witness sample computes both levels} : in the expanded witness sample of level \texttt{k}, \texttt{ι\_k} and \texttt{λ\_k} are the factorizations of \texttt{X → Y} and \texttt{Y → L} through the charts.

\textbf{Theorem} (\texttt{level\_emb}). Under the hypotheses displayed in its signature, \texttt{(∃ θ : ∀ v, ((W.template.present (G Hc 0 k)).obj v).carrier ↪[K.τ] ((W.template.present (G Hc 1 k)).obj v).carrier, (∀ v, K.Strong (θ v)) ∧ (∀ v ρ, RJZk Hc k v ρ (θ v …}.

\textbf{Theorem} (\texttt{hv\_hG}). Under the hypotheses displayed in its signature, \texttt{hv Hc (hG Hc t e x) = hm Hc e x.1}.

\textbf{Theorem} (\texttt{fun\_hm}). Under the hypotheses displayed in its signature, \texttt{Language.Structure.funMap f (fun a => hm Hc e (xs a)) = hm Hc e (Language.Structure.funMap f xs)}.

\textbf{Theorem} (\texttt{fun\_hv}). Under the hypotheses displayed in its signature, \texttt{Language.Structure.funMap f (fun a => Hull83.hullVal (wit Hc k).v (xs a)) = Hull83.hullVal (wit Hc k).v (Language.Structure.funMap f xs)}.

\textbf{Theorem} (\texttt{fun1}). Under the hypotheses displayed in its signature, \texttt{Language.Structure.funMap f ![φ x] = φ (Language.Structure.funMap f ![x])}.

\textbf{Theorem} (\texttt{RJZk\_map}). The relation of \texttt{ι} is carried by the hull maps .

\textbf{Definition} (\texttt{hGL}). The transitions of the positions of \texttt{J + W}.

\textbf{Theorem} (\texttt{qv\_hGL}). Under the hypotheses displayed in its signature, \texttt{hvL Hc (hGL Hc e x) = hm Hc e (qv Hc x)}.

\textbf{Theorem} (\texttt{RZLk\_map}). The relation of \texttt{λ} is carried by the hull maps.

\textbf{Theorem} (\texttt{xy\_glued}). \textbf{The glued transports} : the finite-level factorizations glue over the chart colimits (\texttt{OCol83.template\_glue}) to embeddings determined by \texttt{RelJZ}/\texttt{RelZL}, every point has a related image, and the glued maps are strong (\texttt{OCol83.template\_glue\_strong}: "the full component map is a directed union of these strong maps").

\textbf{Theorem} (\texttt{infra\_83\_XY\_embed\_general}). Representation equalities concern fixed finite tuples of terms and therefore hold in actual homogeneous samples." Every point has a related image (\texttt{RelJZ}, \texttt{RelZL}: the representations exist in the witness samples), and the related images form \texttt{τ}-embeddings (the atomic diagram of finitely many points is computed in one witness sample, where \texttt{X → Y → L} are embeddings).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_XY_embed_general.lean}{AEC/Section8/infra\_83\_XY\_embed\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The inclusions X\_H → Y\_H → L\_H on the values of the old template}{The inclusions X\_H Y\_H L\_H on the values of the old template}}\label{lean:AEC.Section8.infra_83_XY_transport_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma83GeneralCharts} (sections/08-marked-increments.tex, lines 216--226).}\par\smallskip

This module establishes the following: the inclusions X\_H → Y\_H → L\_H on the values of the old template.

\textbf{Theorem} (\texttt{infra\_83\_XY\_transport\_general}). Representation equalities concern fixed finite tuples of terms and therefore hold in actual homogeneous samples. ... The vertex LS witnesses prove X\_H → Y\_H → L\_H componentwise strong over X\_H → L\_H." The any-scheme form of \texttt{infra\_83\_XY\_incl\_transport}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_XY_transport_general.lean}{AEC/Section8/infra\_83\_XY\_transport\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3, any scheme: the objects of the evaluation (definitions)}{Lemma 8.3, any scheme: the objects of the evaluation (definitions)}}\label{lean:AEC.Section8.Lemma83GeneralChartsObj}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma83GeneralCharts} (sections/08-marked-increments.tex, lines 216--226).}\par\smallskip

: "Write the resulting chart orders as J\_H, W\_H, Z\_H, and the underlying objects as X\_H, Y\_H, L\_H. The evaluation and representation functions give both directions of generation: X\_H = F(J\_H), Y\_H ≃ F(Z\_H), L\_H = F(J\_H + W\_H)." The objects are the natural presentation \texttt{N} of the old template at the chart orders (\texttt{X := N.pres J\_H}, \texttt{Y := N.pres Z\_H}, \texttt{L := N.pres (J\_H + W\_H)}), the inclusions are the transports of \texttt{infra\_83\_XY\_transport\_general}.

\textbf{Theorem} (\texttt{hfun}). Under the hypotheses displayed in its signature, \texttt{(∀ (I : Type u) [LinearOrder I], chMap Hc 0 (OrderIso.refl I).toOrderEmbedding = (OrderIso.refl \_).toOrderEmbedding ∧ chMap Hc 1 (OrderIso.refl I).toOrderEmbedding = …}.

\textbf{Definition} (\texttt{XY}). The chosen transports.

\textbf{Theorem} (\texttt{XY\_spec}). Under the hypotheses displayed in its signature, \texttt{IsXYι Hc (XY Hc).ι ∧ IsXYlam Hc (XY Hc).lam}.

\textbf{Definition} (\texttt{FbT}). \textbf{The new template \texttt{F\textasciicircum{}b}.}

\textbf{Theorem} (\texttt{size}). Under the hypotheses displayed in its signature, \texttt{(∀ t, \#(Ch Hc t I) = \#I ∧ IsPadded (Ch Hc t I)) ∧ \#(Ch Hc 0 I ⊕ₗ Ch Hc 2 I) = \#I ∧ IsPadded (Ch Hc 0 I ⊕ₗ Ch Hc 2 I)}.

\textbf{Definition} (\texttt{Xo}). \texttt{X\_I = F(J\_I)}.

\textbf{Definition} (\texttt{Yo}). \texttt{Y\_I ≃ F(Z\_I)}.

\textbf{Definition} (\texttt{Lo}). \texttt{L\_I = F(J\_I + W\_I)}.

\textbf{Definition} (\texttt{eXo}). A construction producing a term of \texttt{((W.template.present (Ch Hc 0 I)).obj v).carrier ≃[K.τ] ((W.asSystem (A.hT.1 hI) (Xo Hc A N I hI)).obj v).carrier}.

\textbf{Definition} (\texttt{eYo}). A construction producing a term of \texttt{((W.template.present (Ch Hc 1 I)).obj v).carrier ≃[K.τ] ((W.asSystem (A.hT.1 hI) (Yo Hc A N I hI)).obj v).carrier}.

\textbf{Definition} (\texttt{eLo}). A construction producing a term of \texttt{((W.template.present (Ch Hc 0 I ⊕ₗ Ch Hc 2 I)).obj v).carrier ≃[K.τ] ((W.asSystem (A.hT.1 hI) (Lo Hc A N I hI)).obj v).carrier}.

\textbf{Theorem} (\texttt{eXo\_edge}). Under the hypotheses displayed in its signature, \texttt{(W.asSystem (A.hT.1 hI) (Xo Hc A N I hI)).edge h (eXo Hc A N I hI i x) = eXo Hc A N I hI j ((W.template.present (Ch Hc 0 I)).edge h x)}.

\textbf{Theorem} (\texttt{eYo\_edge}). Under the hypotheses displayed in its signature, \texttt{(W.asSystem (A.hT.1 hI) (Yo Hc A N I hI)).edge h (eYo Hc A N I hI i x) = eYo Hc A N I hI j ((W.template.present (Ch Hc 1 I)).edge h x)}.

\textbf{Theorem} (\texttt{eLo\_edge}). Under the hypotheses displayed in its signature, \texttt{(W.asSystem (A.hT.1 hI) (Lo Hc A N I hI)).edge h (eLo Hc A N I hI i x) = eLo Hc A N I hI j ((W.template.present (Ch Hc 0 I ⊕ₗ Ch Hc 2 I)).edge h x)}.

\textbf{Definition} (\texttt{inclo}). The inclusion \texttt{X\_I → Y\_I} (the transport \texttt{ι} read through the presentations).

\textbf{Definition} (\texttt{toLo}). The map \texttt{Y\_I → L\_I} (the transport \texttt{λ} read through the presentations).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma83GeneralChartsObj.lean}{AEC/Section8/Lemma83GeneralChartsObj.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Evaluate the extracted term data on H: the homogeneous colours on H}{Evaluate the extracted term data on H: the homogeneous colours on H}}\label{lean:AEC.Section8.infra_83_eval_colours_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma83GeneralCharts} (sections/08-marked-increments.tex, lines 216--226).}\par\smallskip

This module establishes the following: Evaluate the extracted term data on H: the homogeneous colours on H.

\textbf{Theorem} (\texttt{Hull83.exists\_strictMonoOn\_finset}). A finite set of size at most \texttt{\#α} maps strictly increasingly into \texttt{α}.

\textbf{Theorem} (\texttt{Hull83.bundleOf\_comp\_strictMonoOn}). Bundles along a map strictly increasing on a finite set \texttt{U} are the bundles of the image.

\textbf{Structure} (\texttt{EvalOn83G}). The homogeneous colours realized along one order \texttt{I}: an \texttt{SL.L}-structure with an \texttt{I}-indexed sequence, injective in each slot, whose increasing bundles have the colours.

\textbf{Theorem} (\texttt{evalOn83G\_nonempty}). \textbf{Ehrenfeucht-Mostowski realization of the colours} : the ultraproduct, over an ultrafilter on the finite subsets of \texttt{I} extending the cofinite cones, of actual homogeneous admissible samples (\texttt{Hc.hc}) into which each finite \texttt{U ⊆ I} is mapped increasingly. Łoś's theorem (Mathlib \texttt{Ultraproduct.realize\_formula\_cast}) gives every bundle the colour of the samples.

\textbf{Theorem} (\texttt{infra\_83\_eval\_colours\_general}). Let H be a well-order of a sufficiently closed input size λ, and evaluate the extracted term data on H." The coherent colours of \texttt{Hc} are realized along every well-order \texttt{H} at a tail of levels of \texttt{R} (Ehrenfeucht-Mostowski: every finite part is realized in an actual homogeneous sample).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_eval_colours_general.lean}{AEC/Section8/infra\_83\_eval\_colours\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The mark of Y\_H, carried by the order maps and named by closed terms}{The mark of Y\_H, carried by the order maps and named by closed terms}}\label{lean:AEC.Section8.infra_83_eval_mark_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma83GeneralCharts} (sections/08-marked-increments.tex, lines 216--226).}\par\smallskip

This module establishes the following: the mark of Y\_H, carried by the order maps and named by closed terms.

\textbf{Definition} (\texttt{kap}). The designated mark entry \texttt{j} as an element of the hull of level \texttt{k}.

\textbf{Theorem} (\texttt{kap\_hullMap}). Under the hypotheses displayed in its signature, \texttt{Hull83.hullMap (Prod.map e id) (tp Hc k l e) (kap Hc k j) = kap Hc l j}.

\textbf{Theorem} (\texttt{level\_mark}). \textbf{The designated mark entries lie in every hull} : in the expanded witness sample of level \texttt{k} the constant \texttt{markC j} names a mark occurrence, whose \texttt{Z}-representation positions are hull chart positions.

\textbf{Definition} (\texttt{kapE}). The designated mark entry \texttt{j} in the evaluation.

\textbf{Theorem} (\texttt{Es\_kap}). Under the hypotheses displayed in its signature, \texttt{Es Hc A I hI s (kap Hc \_ j) = kapE Hc A I hI j}.

\textbf{Theorem} (\texttt{chMap\_chι}). The order maps of the charts on supports (\texttt{OCol83.colMap\_iota}), read on \texttt{F} (any chart kind \texttt{t}).

\textbf{Theorem} (\texttt{mark\_exists}). The mark entry \texttt{j} of \texttt{Y\_I}: the occurrence named by \texttt{markC j}.

\textbf{Definition} (\texttt{bo}). A construction producing a term of \texttt{Occurrence K S (W.asSystem (A.hT.1 hI) (Yo Hc A N I hI))}.

\textbf{Theorem} (\texttt{bo\_spec}). Under the hypotheses displayed in its signature, \texttt{occo Hc A N I hI (bo Hc A N I hI k) = kapE Hc A I hI k.down}.

\textbf{Theorem} (\texttt{bo\_unique}). Under the hypotheses displayed in its signature, \texttt{bo Hc A N I hI k = o}.

\textbf{Theorem} (\texttt{infra\_83\_eval\_mark\_general}). The mark entry \texttt{j} of \texttt{Y\_I} is the occurrence named by the designated constant \texttt{markC j} (it lies in the term hull of every finite support: \texttt{level\_mark}); the order maps \texttt{F\textasciicircum{}b(f)} carry it to the mark entry \texttt{j} (\texttt{hmark}), and it lies in the value on every nonempty finite suborder (\texttt{markSupp}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_eval_mark_general.lean}{AEC/Section8/infra\_83\_eval\_mark\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Horizontal supports and representation equalities}{Horizontal supports and representation equalities}}\label{lean:AEC.Section8.infra_83_eval_supp_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma83GeneralCharts} (sections/08-marked-increments.tex, lines 216--226).}\par\smallskip

This module establishes the following: horizontal supports and representation equalities.

\textbf{Theorem} (\texttt{insupp\_of\_pos}). A template element whose positions lie in a nonempty finite set \texttt{Q} is supported in \texttt{Q}.

\textbf{Theorem} (\texttt{Es\_term}). A hull element over a level inside \texttt{s}, read in \texttt{EH}, is a term in the distinguished sequence on \texttt{s} .

\textbf{Theorem} (\texttt{cH\_term}). A chart element over a level inside \texttt{s} is a term in the distinguished sequence on \texttt{s} .

\textbf{Theorem} (\texttt{infra\_83\_eval\_supp\_general}). Every element of \texttt{Y\_I} has finite horizontal support, chart positions have finite supports, and an element supported in \texttt{s} is generated by chart positions supported in \texttt{s}. The \texttt{Z\_H}-clause is dropped .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_eval_supp_general.lean}{AEC/Section8/infra\_83\_eval\_supp\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Evaluate the extracted term data on H: the objects, charts and expansion data}{Evaluate the extracted term data on H: the objects, charts and expansion data}}\label{lean:AEC.Section8.infra_83_eval_template_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma83GeneralCharts} (sections/08-marked-increments.tex, lines 216--226).}\par\smallskip

This module establishes the following: Evaluate the extracted term data on H: the objects, charts and expansion data.

\textbf{Structure} (\texttt{Template83ChartBaseTerms}). The data packaged in its fields, as displayed in the listing.

\textbf{Structure} (\texttt{Template83ChartUpperTerms}). The upper chart identification on all nonempty orders, with its actual permitted realization at eligible levels.

\textbf{Structure} (\texttt{Template83ChartProvenance}). The data packaged in its fields, as displayed in the listing: a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_83\_eval\_template\_general}). The evaluation and representation functions give both directions of generation: X\_H = F(J\_H), Y\_H ≃ F(Z\_H), L\_H = F(J\_H + W\_H). Representation equalities concern fixed finite tuples of terms and therefore hold in actual homogeneous samples. ... The vertex LS witnesses prove X\_H → Y\_H → L\_H componentwise strong over X\_H → L\_H." From an evaluation of the colours on \texttt{H} (on a possibly smaller tail of levels) the general template whose expanded structure is that evaluation. It is not split further yet: the later field groups (\texttt{hpres}/\texttt{hmark}, reducts and witness covers, distinguished data, retractions and supports) hold only for the canonical construction of \texttt{F\textasciicircum{}b}, \texttt{eX}, \texttt{eY} from the charts of \texttt{EH}, so they become lemmas once that construction is written as definitions.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_eval_template_general.lean}{AEC/Section8/infra\_83\_eval\_template\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Evaluate the extracted term data on H}{Evaluate the extracted term data on H}}\label{lean:AEC.Section8.infra_83_evaluate_on_H_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma83GeneralCharts} (sections/08-marked-increments.tex, lines 216--226).}\par\smallskip

This module establishes the following: Evaluate the extracted term data on H.

\textbf{Theorem} (\texttt{infra\_83\_evaluate\_on\_H\_general}). X\_H = F(J\_H), Y\_H ≃ F(Z\_H), L\_H = F(J\_H + W\_H).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_evaluate_on_H_general.lean}{AEC/Section8/infra\_83\_evaluate\_on\_H\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: directed colimits of chart orders}{Lemma 8.3: directed colimits of chart orders}}\label{lean:AEC.Section8.OrderColimit83}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 226--229 --- proof of Lemma 8.3}
The increasing
distinguished sequences pad the chart orders.  Extending the old
template to padded orders uses only the underlying scheme's chain
and directed-union properties.
\end{sourcequote}

For a functor of linear orders indexed by the nonempty finite subsets of \texttt{I} (along \texttt{⊆}), the directed colimit \texttt{J\_I} is a linear order with compatible order embeddings \texttt{ι\_s : G s ↪o J\_I} covering it. Applied to the chart orders of the \texttt{X}/\texttt{Y}-pieces this gives \texttt{F\_X(I) ≅ F(J\_I)} and \texttt{F\_Y(I) ≅ F(Z\_I)}.

\textbf{Definition} (\texttt{Idx}). Nonempty finite supports.

\textbf{Definition} (\texttt{up}). Union of supports.

\textbf{Definition} (\texttt{pos}). Position of a point of a support in its successor-length enumeration.

\textbf{Theorem} (\texttt{pos\_place}). Under the hypotheses displayed in its signature, \texttt{placeSucc hst s.2 t.2 (pos s i hi) = pos t i (hst hi)}.

\textbf{Theorem} (\texttt{pos\_indexCast}). Positions are preserved by the cast along the image of an index under an order embedding.

\textbf{Theorem} (\texttt{pos\_strictMono}). Under the hypotheses displayed in its signature, \texttt{pos s i hi < pos s i' hi'}.

\textbf{Theorem} (\texttt{le\_iff\_push}). Under the hypotheses displayed in its signature, \texttt{φ (hs.trans huw) a ≤ φ (ht.trans huw) b ↔ φ hs a ≤ φ ht b}.

\textbf{Theorem} (\texttt{le\_indep}). Under the hypotheses displayed in its signature, \texttt{φ hs a ≤ φ ht b ↔ φ hs' a ≤ φ ht' b}.

\textbf{Theorem} (\texttt{eq\_indep}). Under the hypotheses displayed in its signature, \texttt{φ hs a = φ ht b ↔ φ hs' a = φ ht' b}.

\textbf{Definition} (\texttt{leS}). Canonical comparison at the union of the supports.

\textbf{Definition} (\texttt{eqS}). Canonical identification at the union of the supports.

\textbf{Theorem} (\texttt{leS\_iff}). Under the hypotheses displayed in its signature, \texttt{leS φ a b ↔ φ ha a.2 ≤ φ hb b.2}.

\textbf{Theorem} (\texttt{eqS\_iff}). Under the hypotheses displayed in its signature, \texttt{eqS φ a b ↔ φ ha a.2 = φ hb b.2}.

\textbf{Definition} (\texttt{setoid}). The colimit setoid.

\textbf{Definition} (\texttt{Col}). \textbf{The directed colimit \texttt{J\_I} of the orders.}

\textbf{Definition} (\texttt{leC}). The colimit order.

\textbf{Instance} (\texttt{instLinearOrderCol}). The canonical instance \texttt{LinearOrder (Col φ hcomp)}.

\textbf{Instance} (\texttt{instNonemptyCol}). The canonical instance \texttt{Nonempty (Col φ hcomp)}.

\textbf{Definition} (\texttt{iota}). The colimit injections \texttt{ι\_s : G s ↪o J\_I}.

\textbf{Theorem} (\texttt{iota\_comp}). Under the hypotheses displayed in its signature, \texttt{iota φ hcomp hid t (φ hst x) = iota φ hcomp hid s x}.

\textbf{Theorem} (\texttt{iota\_compat}). \textbf{Compatibility of the colimit injections.}

\textbf{Theorem} (\texttt{iota\_surj}). Under the hypotheses displayed in its signature, \texttt{∃ s x, iota φ hcomp hid s x = j}.

\textbf{Theorem} (\texttt{exists\_common}). \textbf{Finitely many points of \texttt{J\_I} lie in one \texttt{ι\_u}.}

\textbf{Definition} (\texttt{lift}). \textbf{Universal property of \texttt{J\_I}}: compatible order embeddings \texttt{κ\_s : G s ↪o T} factor through a unique-on-generators order embedding \texttt{J\_I ↪o T}.

\textbf{Theorem} (\texttt{card\_col\_le}). \textbf{Size of the colimit order}: if every \texttt{G s} has size at most \texttt{κ}, then \texttt{\#J\_I ≤ \#(finite supports of I) · κ}.

\textbf{Theorem} (\texttt{exists\_coord\_embedding}). \textbf{\texttt{I} embeds in the colimit order through coherent coordinates}: if each \texttt{G s} carries coordinates \texttt{cs s i} (\texttt{i ∈ s}), strictly increasing in \texttt{i} and moved by the transition maps to the coordinates of the same point, then \texttt{i ↦ ι\_\{\{i\}\} (cs \{i\} i)} is an order embedding \texttt{I ↪o J\_I}.

\textbf{Definition} (\texttt{phiH}). The transition maps of the chart orders over the supports of \texttt{I}.

\textbf{Theorem} (\texttt{phiH\_comp}). Under the hypotheses displayed in its signature, \texttt{phiH h I (h1.trans h2) x = phiH h I h2 (phiH h I h1 x)}.

\textbf{Theorem} (\texttt{phiH\_id}). Under the hypotheses displayed in its signature, \texttt{phiH h I (Finset.Subset.refl s.1) x = x}.

\textbf{Definition} (\texttt{colMap}). \textbf{Naturality of the chart colimit in \texttt{I}}: an order embedding \texttt{f : I ↪o I'} induces an order embedding \texttt{J\_f : J\_I ↪o J\_I'} sending \texttt{ι\_s x} to \texttt{ι\_\{f(s)\} (h (indexCast f s) x)}.

\textbf{Theorem} (\texttt{colMap\_iota}). Under the hypotheses displayed in its signature, \texttt{colMap h hid hcomp f (iota (phiH h I) (phiH\_comp h hcomp I) (phiH\_id h hid I) s x) = iota (phiH h I') (phiH\_comp h hcomp I') (phiH\_id h hid I') (imageIndex f s) (h …}.

\textbf{Definition} (\texttt{pairMS2\_markY}). The \texttt{i}-th mark constant as an element of the \texttt{Y}-piece at \texttt{k} (the hull class of the constant term of the mark language).

\textbf{Definition} (\texttt{pairPresent83}). The doubled-shape system of the pair template at \texttt{I}: base copy \texttt{F\_X(I)}, extension copy \texttt{F\_Y(I)}, edge the template inclusion \texttt{η\_I}.

\textbf{Definition} (\texttt{pairOnOrder83}). The doubled-shape arrow of an order embedding: \texttt{F\_X(f)} and \texttt{F\_Y(f)}.

\textbf{Definition} (\texttt{pairTemplate83}). \textbf{The pair template \texttt{F\textasciicircum{}b} as a \texttt{TermTemplate} on the doubled shape} (Lemma 8.3): values \texttt{F\_X(I) → F\_Y(I)}, order maps \texttt{F\_X(f)}, \texttt{F\_Y(f)}; functorial by \texttt{gEmMap\_id} / \texttt{gEmMap\_comp}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/OrderColimit83.lean}{AEC/Section8/OrderColimit83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The chart orders on H have the size of H and are padded}{The chart orders on H have the size of H and are padded}}\label{lean:AEC.Section8.infra_83_charts_size_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.OrderColimit83} (sections/08-marked-increments.tex, lines 226--229).}\par\smallskip

This module establishes the following: the chart orders on H have the size of H and are padded.

\textbf{Theorem} (\texttt{charts83\_G\_card\_le}). The chart sorts are small: a hull of \texttt{k + 1} sample points is a quotient of the terms in \texttt{(k + 1) · r} variables, so it has size at most \texttt{|L| + ℵ₀}.

\textbf{Theorem} (\texttt{charts83\_hG\_slotEl}). The slot entries move along the transition maps (\texttt{hullMap} relabels variables).

\textbf{Theorem} (\texttt{charts83\_slotEl\_mono}). The slot entries are increasing (\texttt{Hc.hρ}, 3366).

\textbf{Theorem} (\texttt{charts83\_coord\_emb}). \texttt{I} embeds in each chart order through the slot entries of the singletons.

\textbf{Theorem} (\texttt{infra\_83\_charts\_size\_general}). The increasing distinguished sequences pad the chart orders." On a well-order \texttt{I} with \texttt{ℵ₀ ≤ |I|} and \texttt{|L| ≤ |I|} the chart orders \texttt{J\_I, Z\_I, W\_I} and \texttt{J\_I + W\_I} have size \texttt{|I|} (at most \texttt{|I|} finite subsets, each hull of size at most \texttt{|L| + ℵ₀}; at least \texttt{|I|} slot entries) and are padded (the slot entries of the singletons form an increasing copy of \texttt{I}, by \texttt{Hc.hρ}).

\textbf{Theorem} (\texttt{infra\_83\_charts\_size\_padded}). Chart orders retain the input cardinal and padding for any padded input order; well-foundedness is needed only when padding must be obtained from the input itself.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_charts_size_general.lean}{AEC/Section8/infra\_83\_charts\_size\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Bundles of a sample along inclusions of supports (model-independent)}{Bundles of a sample along inclusions of supports (model-independent)}}\label{lean:AEC.Section8.BundlePlace83}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 231--240 --- proof of Lemma 8.3}
The vertex LS witnesses prove
\[
                    X_H\longrightarrow Y_H\longrightarrow L_H
\]
componentwise strong over \(X_H\to L_H\).  They also prove this
for maps induced by order embeddings of \(H\), including mixed
sizes.  Each witness model is an isomorphic copy of its sample
model, and the full component map is a directed union of these
strong maps.  Since arrows of \(\mathcal C\) are componentwise,
these are underlying arrows.  All-domination remains to be proved.
\end{sourcequote}

\textbf{Theorem} (\texttt{infra\_83\_orderEmbOfFin\_placeSucc}). \textbf{Enumerations along supports (proved).} The successor-length position map of \texttt{s ⊆ t} commutes with the increasing enumerations of \texttt{s} and \texttt{t}.

\textbf{Theorem} (\texttt{infra\_83\_bundleOf\_placeSucc}). \textbf{Sample bundles along supports (proved).} The bundles of a sample enumerated by \texttt{s ⊆ t} agree along the position map: the generator values of the matches on \texttt{s} and \texttt{t} agree.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/BundlePlace83.lean}{AEC/Section8/BundlePlace83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A template on a chart colimit: embeddings from compatible finite-level embeddings}{A template on a chart colimit: embeddings from compatible finite-level embeddings}}\label{lean:AEC.Section8.TemplateColim83}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.BundlePlace83} (sections/08-marked-increments.tex, lines 231--240).}\par\smallskip

Model-independent (used for \texttt{X\_H → Y\_H → L\_H the source F} has finite support, every point of \texttt{F(J\_I)} (\texttt{J\_I} the colimit of \texttt{H} over the finite supports of \texttt{I}) comes from one \texttt{F(H\_k)}; compatible \texttt{τ}-embeddings \texttt{θ\_k : F(H\_k) → F(H'\_k)} followed by compatible order maps \texttt{κ\_s : H'\_k → T} glue to one \texttt{τ}-embedding \texttt{F(J\_I) → F(T)}. Compatible maps of sets on the finite levels descend to \texttt{F(J\_I)} (\texttt{template\_desc}, used for the occurrences of \texttt{Y\_H} in \texttt{EH}).

\textbf{Theorem} (\texttt{emb\_factor}). An embedding whose image lies in the image of another factors through it.

\textbf{Definition} (\texttt{ColH}). The colimit order carries its order instance.

\textbf{Instance} (\texttt{instLOColH}). The canonical instance \texttt{LinearOrder (ColH h hcomp I)}.

\textbf{Instance} (\texttt{instNeColH}). The canonical instance \texttt{Nonempty (ColH h hcomp I)}.

\textbf{Theorem} (\texttt{template\_cover}). Points of \texttt{F(J\_I)} come from one finite level (finite support and \texttt{exists\_common}).

\textbf{Theorem} (\texttt{template\_lift}). Moving a finite-level point to a bigger support.

\textbf{Theorem} (\texttt{template\_common}). Finitely many points of \texttt{F(J\_I)} come from one finite level.

\textbf{Theorem} (\texttt{template\_desc}). \textbf{Maps out of \texttt{F} of a chart colimit} (model-independent): a family of maps on the finite levels, compatible along inclusions of supports, descends to \texttt{F(J\_I)}.

\textbf{Theorem} (\texttt{template\_glue}). \textbf{Gluing compatible finite-level embeddings} over the chart colimit.

\textbf{Definition} (\texttt{levelSys}). The finite levels \texttt{F(H\_k)} over the finite supports of \texttt{I} at vertex \texttt{v}, as a directed system (shared by \texttt{template\_glue\_strong} and \texttt{template\_level\_cover}).

\textbf{Theorem} (\texttt{template\_level\_cover}). \textbf{The finite levels cover \texttt{F(J\_I)}} : for a copy \texttt{e} of \texttt{F(J\_I)} and a map \texttt{f} that is strong on every finite level, the finite levels are a directed system of strong maps covering the copy.

\textbf{Theorem} (\texttt{template\_glue\_strong}). \textbf{The glued embedding is strong} when the finite-level embeddings are .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/TemplateColim83.lean}{AEC/Section8/TemplateColim83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The transports commute with the specified maps and the order maps}{The transports commute with the specified maps and the order maps}}\label{lean:AEC.Section8.infra_83_XY_natural_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.BundlePlace83} (sections/08-marked-increments.tex, lines 231--240).}\par\smallskip

This module establishes the following: the transports commute with the specified maps and the order maps.

\textbf{Theorem} (\texttt{RJZk\_edge}). Under the hypotheses displayed in its signature, \texttt{RJZk Hc k j ((W.template.present (G Hc 0 k)).edge h ρ) ((W.template.present (G Hc 1 k)).edge h ρ')}.

\textbf{Theorem} (\texttt{RZLk\_edge}). Under the hypotheses displayed in its signature, \texttt{RZLk Hc k j ((W.template.present (G Hc 1 k)).edge h ρ) ((W.template.present (GLk Hc k)).edge h σ)}.

\textbf{Theorem} (\texttt{relJZ\_of}). Under the hypotheses displayed in its signature, \texttt{RelJZ Hc I v ((W.template.onOrder (chι Hc 0 I u)).onVertex v ρ) ((W.template.onOrder (chι Hc 1 I u)).onVertex v ρ')}.

\textbf{Theorem} (\texttt{relJZ\_to}). Under the hypotheses displayed in its signature, \texttt{∃ (u : OCol83.Idx I) (ρ : \_) (ρ' : \_), RJZk Hc u.1.card.pred v ρ ρ' ∧ (W.template.onOrder (chι Hc 0 I u)).onVertex v ρ = x ∧ (W.template.onOrder (chι Hc 1 I u)).onVertex …}.

\textbf{Theorem} (\texttt{relZL\_of}). Under the hypotheses displayed in its signature, \texttt{RelZL Hc I v ((W.template.onOrder (chι Hc 1 I u)).onVertex v ρ) ((W.template.onOrder (lexSumEmb83 (chι Hc 0 I u) (chι Hc 2 I u))).onVertex v σ)}.

\textbf{Theorem} (\texttt{relZL\_to}). Under the hypotheses displayed in its signature, \texttt{∃ (u : OCol83.Idx I) (ρ : \_) (σ : \_), RZLk Hc u.1.card.pred v ρ σ ∧ (W.template.onOrder (chι Hc 1 I u)).onVertex v ρ = y ∧ (W.template.onOrder (lexSumEmb83 (chι Hc 0 I …}.

\textbf{Theorem} (\texttt{infra\_83\_XY\_natural\_general}). They also prove this for maps induced by order embeddings of H, including mixed sizes." The transports are system arrows (they commute with the specified maps, ) and are natural in \texttt{I}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_XY_natural_general.lean}{AEC/Section8/infra\_83\_XY\_natural\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The composite X\_H → Y\_H → L\_H is F of the inclusion J\_H → J\_H + W\_H}{The composite X\_H Y\_H L\_H is F of the inclusion J\_H J\_H + W\_H}}\label{lean:AEC.Section8.infra_83_XY_lam_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.BundlePlace83} (sections/08-marked-increments.tex, lines 231--240).}\par\smallskip

This module establishes the following: the composite X\_H → Y\_H → L\_H is F of the inclusion J\_H → J\_H + W\_H.

\textbf{Theorem} (\texttt{infra\_83\_XY\_lam\_general}). X\_H → Y\_H → L\_H componentwise strong over X\_H → L\_H": the composite of the transports is \texttt{F(inl)} (in the samples, \texttt{Sample83G.overX}): at each finite level, \texttt{λ\_k ∘ ι\_k = F(inl)} in the witness sample.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_XY_lam_general.lean}{AEC/Section8/infra\_83\_XY\_lam\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The transports are strong}{The transports are strong}}\label{lean:AEC.Section8.infra_83_XY_strong_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.BundlePlace83} (sections/08-marked-increments.tex, lines 231--240).}\par\smallskip

This module establishes the following: the transports are strong.

\textbf{Theorem} (\texttt{infra\_83\_XY\_strong\_general}). Each witness model is an isomorphic copy of its sample model, and the full component map is a directed union of these strong maps." The maps are the glued ones of \texttt{xy\_glued} (every point has a related image), whose finite levels are strong by coherence over the strong sample maps \texttt{X → Y → L}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_XY_strong_general.lean}{AEC/Section8/infra\_83\_XY\_strong\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The host-order arrow is componentwise strong}{The host-order arrow is componentwise strong}}\label{lean:AEC.Section8.infra_83_bm_tr_strong_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.BundlePlace83} (sections/08-marked-increments.tex, lines 231--240).}\par\smallskip

This module establishes the following: the host-order arrow is componentwise strong.

\textbf{Theorem} (\texttt{infra\_83\_bm\_tr\_strong\_general}). They also prove this for maps induced by order embeddings of H, including mixed sizes. ... Since arrows of C are componentwise, these are underlying arrows." The host-order arrow is a system arrow, hence componentwise strong (\texttt{SystemArrow.onVertex\_strong the source X\_H → Y\_H → L\_H} and of the maps induced by order embeddings of \texttt{H}. This arrow is induced by an order embedding of the chart, and its strongness is the system-arrow field. \texttt{hLS} is passed by the assembly and is not consulted here.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_tr_strong_general.lean}{AEC/Section8/infra\_83\_bm\_tr\_strong\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The host-order arrows X\_H → X and L\_H → L of the matched sample}{The host-order arrows X\_H X and L\_H L of the matched sample}}\label{lean:AEC.Section8.infra_83_bm_toA_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.BundlePlace83} (sections/08-marked-increments.tex, lines 231--240).}\par\smallskip

This module establishes the following: the host-order arrows X\_H → X and L\_H → L of the matched sample.

\textbf{Theorem} (\texttt{infra\_83\_bm\_toA\_general}). Since arrows of C are componentwise, these are underlying arrows." The chart embeddings \texttt{φJ}, \texttt{φW} induce, through the presentations \texttt{X\_H = F(J\_H)}, \texttt{L\_H = F(J\_H + W\_H)} and the sample's \texttt{X = F(J)}, \texttt{L = F(J + W)}, arrows of \texttt{C} \texttt{toA : X\_H → X} and \texttt{G : L\_H → L} commuting with \texttt{X\_H → Y\_H → L\_H} and \texttt{X → Y → L} (\texttt{genXL}, \texttt{Sample83G.overX}). An arrow of \texttt{C the source Section8Arrows}). \texttt{ExpWit83.ofExpands} is the only constructor of \texttt{E}, and it sets \texttt{lab := hSL.choose}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_toA_general.lean}{AEC/Section8/infra\_83\_bm\_toA\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The vertex LS witness covers of the evaluated maps}{The vertex LS witness covers of the evaluated maps}}\label{lean:AEC.Section8.infra_83_eval_wit_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.BundlePlace83} (sections/08-marked-increments.tex, lines 231--240).}\par\smallskip

This module establishes the following: the vertex LS witness covers of the evaluated maps.

\textbf{Theorem} (\texttt{infra\_83\_eval\_wit\_general}). Proof: the finite levels \texttt{F(G\_k)} over the finite supports of \texttt{I} cover each value (\texttt{OCol83.template\_level\_cover}, shared with \texttt{OCol83.template\_glue\_strong}), and on each level the map is a composite of strong maps (the transports are strong, \texttt{F} of an order map is strong).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_eval_wit_general.lean}{AEC/Section8/infra\_83\_eval\_wit\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The vertex LS witnesses prove X\_H → Y\_H → L\_H componentwise strong}{The vertex LS witnesses prove X\_H Y\_H L\_H componentwise strong}}\label{lean:AEC.Section8.infra_83_vertex_ls_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.BundlePlace83} (sections/08-marked-increments.tex, lines 231--240).}\par\smallskip

This module establishes the following: The vertex LS witnesses prove X\_H → Y\_H → L\_H componentwise strong.

\textbf{Theorem} (\texttt{strong\_equiv83}). A \texttt{τ}-isomorphism is a strong embedding (reflexivity transported along it).

\textbf{Definition} (\texttt{restrictSide83}). One side of a doubled system, with the specified maps of that side.

\textbf{Definition} (\texttt{restrictSideArrow83}). A doubled-shape arrow, read on one side.

\textbf{Definition} (\texttt{conjugate83}). Read a system arrow through vertexwise \texttt{τ}-isomorphisms that carry the specified maps.

\textbf{Theorem} (\texttt{conjugate83\_apply}). Under the hypotheses displayed in its signature, \texttt{(conjugate83 g eA eB hA hB).onVertex v (eA v x) = eB v (g.onVertex v x)}.

\textbf{Definition} (\texttt{transport83}). \textbf{Transport of a doubled-shape arrow along vertexwise presentations} (shared by both components of the transported \texttt{F\textasciicircum{}b(f)}): read one side \texttt{side} of \texttt{g : A → B} through the isomorphisms \texttt{eA}, \texttt{eB} that carry the specified maps.

\textbf{Theorem} (\texttt{transport83\_apply}). Under the hypotheses displayed in its signature, \texttt{(transport83 side hs g eA eB hA hB).onVertex v (eA v x) = eB v (g.onVertex (side v) x)}.

\textbf{Theorem} (\texttt{infra\_83\_vertex\_ls\_general}). Proof: the inclusions and the transported \texttt{F\textasciicircum{}b(f)} (\texttt{transport83}) are componentwise strong system arrows carrying the distinguished data (\texttt{ddIncl}, \texttt{ddL}, \texttt{ddOrdX}, \texttt{ddOrdY}), hence arrows of \texttt{C} (\texttt{Section8Arrows}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_vertex_ls_general.lean}{AEC/Section8/infra\_83\_vertex\_ls\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: matching bounded-width template pieces into a bounded-arity homogeneous sample}{Lemma 8.3: matching bounded-width template pieces into a bounded-arity homogeneous sample}}\label{lean:AEC.Section8.Lemma83PieceMatch}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 242--247 --- proof of Lemma 8.3}
\par\medskip\noindent\textit{Bounded horizontal arity.}\quad
Fix a bounded list \(u=(b,c)\) from \(Y_H\) such that each
individual entry has a term representation using at most
\(q\) horizontal indices, for one common finite \(q\).
This is a bound per entry: the union of the supports of
the whole bounded list may be infinite.
\end{sourcequote}

Paper (proof of Lemma 8.3, "Bounded horizontal arity"): the sample need only be homogeneous at the bounded arities used; the positions of the tested list are matched by an order map into the sample order. Here the order map \texttt{e : D ↪o S.α} is arbitrary (e.g. obtained by order saturation, \texttt{OrderSat83.extend\_orderEmbedding\_linear}) and homogeneity is assumed only through arity \texttt{n}.

\textbf{Structure} (\texttt{Template83Data}). \texttt{X, Y, incl, mk} are the values \texttt{X\_I ⊆ Y\_I} and the marks of the pair template \texttt{F\textasciicircum{}b = pairTemplate83 F\_X F\_Y η} built from one coherent choice of colors \texttt{c, hc, hcoh, hY} (\texttt{infra\_83\_pairMS3\_joint}), with \texttt{F\_Y = yPieces83} the \texttt{Y}-pieces (finite, of size \texttt{≤ ls K}, \texttt{Y\_I ≅ F\_Y.limit I}), \texttt{F\_X} the \texttt{X}-sort pieces with the strong inclusion \texttt{η} whose image is the \texttt{X}-sort set, and the colimit data of \texttt{F\_X} and \texttt{F\_Y}. The bundle exposes the construction (not only the clauses of Definition 8.1) so that template-side facts about pieces of \texttt{Y\_I} can be proved for these values.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma83PieceMatch.lean}{AEC/Section8/Lemma83PieceMatch.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The J\_H + W\_H representation of an entry of Y\_H}{The J\_H + W\_H representation of an entry of Y\_H}}\label{lean:AEC.Section8.infra_83_bm_elem_rep_host_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma83PieceMatch} (sections/08-marked-increments.tex, lines 242--247).}\par\smallskip

This module establishes the following: the J\_H + W\_H representation of an entry of Y\_H.

\textbf{Theorem} (\texttt{infra\_83\_bm\_elem\_rep\_host\_general}). Piece of \texttt{infra\_83\_bm\_elem\_rep\_general}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_elem_rep_host_general.lean}{AEC/Section8/infra\_83\_bm\_elem\_rep\_host\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Bounded horizontal arity}{Bounded horizontal arity}}\label{lean:AEC.Section8.infra_83_bounded_arity_isolation_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma83PieceMatch} (sections/08-marked-increments.tex, lines 242--247).}\par\smallskip

This module establishes the following: Bounded horizontal arity.

\textbf{Theorem} (\texttt{infra\_83\_bounded\_arity\_isolation\_general}). Under the hypotheses displayed in its signature, \texttt{D.BoundedArity hLS}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bounded_arity_isolation_general.lean}{AEC/Section8/infra\_83\_bounded\_arity\_isolation\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3, bounded lists: stages (1) and (2) of \texttt{infra\_83\_bounded\_list\_match}}{Lemma 8.3, bounded lists: stages (1) and (2) of infra\_83\_bounded\_list\_match}}\label{lean:AEC.Section8.Lemma83Stages12}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 248--254 --- proof of Lemma 8.3}
Term depths need not be bounded.  Coordinate functions and representations
preserve finite support.  Thus the positions representing \(u\)
in \(J_H+W_H\) use a fixed finite number of indices per position.
The positions representing \(r_i(u)\) in \(J_H\), for the
\(\lambda\) distinguished retraction indices, require only the
additional index \(i\).  Comparing two such positions requires
at most twice a fixed finite arity.
\end{sourcequote}

The first two stages of the proof of \texttt{infra\_83\_bounded\_list\_match} (see \texttt{Lemma83ListStages} for the full description of the stages and their paper text): (1) the template piece \texttt{Stage1Data83}, (2) the bounded hull match \texttt{Stage2Data83} of the sample. They are in their own file so that the sub-stages of stage (3) (\texttt{Lemma83Stage3X}, ...) can use them.

\textbf{Definition} (\texttt{arity83}). \textbf{The arity of the sample for the \texttt{n}-th nested list.} The entries of \texttt{nestedList83 D Piece n} have horizontal width at most \texttt{n + 1} (\texttt{PieceSupport83}: \texttt{|J| ≤ n} plus the base point); the positions of the retraction images \texttt{r\_i(u)} need one more index \texttt{i}; comparing two such positions needs twice that (paper: "The positions representing \texttt{r\_i(u)} in \texttt{J\_H} ... require only the additional index \texttt{i}. Comparing two such positions requires at most twice a fixed finite arity").

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma83Stages12.lean}{AEC/Section8/Lemma83Stages12.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The partial chart match is a well-defined function on term-named positions}{The partial chart match is a well-defined function on term-named positions}}\label{lean:AEC.Section8.infra_83_bm_chart_dom_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma83Stages12} (sections/08-marked-increments.tex, lines 248--254).}\par\smallskip

This module establishes the following: the partial chart match is a well-defined function on term-named positions.

\textbf{Definition} (\texttt{ChartTest83}). The chart test of one side (J or W). A J-position is an \texttt{isChart 0} element. A W-position is an \texttt{isChart 2} element outside \texttt{isChart 0}, the \texttt{wSlot the source SampleLangData83G.slotθ}). \texttt{no = none} is the J test; \texttt{no = some (isChart 0)} is the W test.

\textbf{Definition} (\texttt{chartForm83}). The chart test as a formula in the variables of a term.

\textbf{Theorem} (\texttt{chartForm83\_realize}). Under the hypotheses displayed in its signature, \texttt{@Language.Formula.Realize L M inst α (chartForm83 yes no t) v ↔ ChartTest83 inst yes no (@Language.Term.realize L M inst α v t)}.

\textbf{Definition} (\texttt{bundleIncl83}). Variables of a sub-bundle, read in a larger index set.

\textbf{Theorem} (\texttt{chartDom83\_tH\_relabel}). Under the hypotheses displayed in its signature, \texttt{D.tH I hI u (t.relabel (bundleIncl83 hsu)) = D.tH I hI s t}.

\textbf{Theorem} (\texttt{chartDom83\_tv\_relabel}). Under the hypotheses displayed in its signature, \texttt{B.tv u (t.relabel (bundleIncl83 hsu)) = B.tv s t}.

\textbf{Theorem} (\texttt{infra\_83\_bm\_chart\_dom\_general}). The specified positions match those representing an actual tuple u\_\textasteriskcentered{} ∈ Y. ... The initial partial maps are order embeddings by the recorded comparisons." The domain is the chart positions whose value in the evaluation is a term over some \texttt{s} with \texttt{2|s| ≤ N}. On that domain there is a function to the sample chart positions, sending each such position to the sample position named by the same term. Two representations give one sample position (\texttt{BMSample83.transfer} of the equality, then injectivity of the chart map). A term over the empty index set is closed, so it is read on a singleton (\texttt{Nonempty I}); that needs \texttt{1 ≤ N}. The assembly takes \texttt{N = 2(q + 2)} .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_chart_dom_general.lean}{AEC/Section8/infra\_83\_bm\_chart\_dom\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Matching one entry with an actual sample element}{Matching one entry with an actual sample element}}\label{lean:AEC.Section8.infra_83_bm_elem_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma83Stages12} (sections/08-marked-increments.tex, lines 248--254).}\par\smallskip

This module establishes the following: matching one entry with an actual sample element.

\textbf{Theorem} (\texttt{infra\_83\_bm\_elem\_general}). Thus the positions representing u in J\_H + W\_H use a fixed finite number of indices per position. ... The specified positions match those representing an actual tuple u\_\textasteriskcentered{} ∈ Y ... The host-order embedding identifies u with u\_\textasteriskcentered{}." An entry \texttt{y} of \texttt{Y\_H} supported in \texttt{s} (\texttt{2|s| ≤ N}) is a term over the bundle of \texttt{s} (\texttt{Template83G.occTerm}); the same term in the sample is an occurrence \texttt{y\_*} of the sample's \texttt{Y} (\texttt{vtxH}, \texttt{ExpWit83.vtx}), whose \texttt{J + W} representation is the \texttt{φ}-image of that of \texttt{y} (\texttt{repLH}, \texttt{ExpWit83.repL}, \texttt{BMChartMatch83}), so \texttt{G} carries the image of \texttt{y} in \texttt{L\_H} to the image of \texttt{y\_*} in \texttt{L}. Proved from \texttt{infra\_83\_bm\_elem\_term\_general}, \texttt{infra\_83\_bm\_elem\_rep\_general}, and \texttt{infra\_83\_bm\_elem\_arrow\_general}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_elem_general.lean}{AEC/Section8/infra\_83\_bm\_elem\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A supported entry is a term over the bundle of its support}{A supported entry is a term over the bundle of its support}}\label{lean:AEC.Section8.infra_83_bm_elem_term_exists_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma83Stages12} (sections/08-marked-increments.tex, lines 248--254).}\par\smallskip

This module establishes the following: a supported entry is a term over the bundle of its support.

\textbf{Theorem} (\texttt{infra\_83\_bm\_elem\_term\_exists\_general}). Piece of \texttt{infra\_83\_bm\_elem\_term\_general}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_elem_term_exists_general.lean}{AEC/Section8/infra\_83\_bm\_elem\_term\_exists\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The chart positions of J\_H, W\_H in the expansion, term-defined on their supports}{The chart positions of J\_H, W\_H in the expansion, term-defined on their supports}}\label{lean:AEC.Section8.infra_83_eval_chartlink_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma83Stages12} (sections/08-marked-increments.tex, lines 248--254).}\par\smallskip

This module establishes the following: the chart positions of J\_H, W\_H in the expansion, term-defined on their supports.

\textbf{Theorem} (\texttt{infra\_83\_eval\_chartlink\_general}). A chart position of \texttt{J\_I} (resp. \texttt{W\_I}) is a chart element of \texttt{A.EH}, in the chart order. The \texttt{Z\_H}-clause is dropped . The term clauses moved to \texttt{infra\_83\_eval\_supp\_general}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_eval_chartlink_general.lean}{AEC/Section8/infra\_83\_eval\_chartlink\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Support on X\_H passes along the inclusion to Y\_H}{Support on X\_H passes along the inclusion to Y\_H}}\label{lean:AEC.Section8.infra_83_insupp_incl_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma83Stages12} (sections/08-marked-increments.tex, lines 248--254).}\par\smallskip

This module establishes the following: support on X\_H passes along the inclusion to Y\_H.

\textbf{Theorem} (\texttt{infra\_83\_insupp\_incl\_general}). The inclusion \texttt{X\_H → Y\_H} is the presentation's specified inclusion, so the same finite suborder supports \texttt{(incl).onVertex} on the \texttt{Y\_H} side (\texttt{Sum.inr}). Piece of \texttt{infra\_83\_bm\_img\_general}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_insupp_incl_general.lean}{AEC/Section8/infra\_83\_insupp\_incl\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3, any scheme: matching a bounded list with an actual sample tuple (shared data)}{Lemma 8.3, any scheme: matching a bounded list with an actual sample tuple (shared data)}}\label{lean:AEC.Section8.BAMatch83}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 256--261 --- proof of Lemma 8.3}
Take an actual sample homogeneous at these arities, with a
horizontal index set containing an order copy of \(H\).
The specified positions match those representing an actual
tuple \(u_*\in Y\) and its images under the corresponding
actual retractions.  Choose the sample with order saturation
above \(\lambda\).
\end{sourcequote}

: "Take an actual sample homogeneous at these arities, with a horizontal index set containing an order copy of H. The specified positions match those representing an actual tuple u\_\textasteriskcentered{} ∈ Y and its images under the corresponding actual retractions. Choose the sample with order saturation above λ. Extend the partial matches to embeddings of the entire orders J\_H, W\_H into the respective sample orders. ... \texttt{BMChartMatch83}: the chart maps \texttt{J\_H → J}, \texttt{W\_H → W} send each position that is such a term (over few enough indices) to the same term in the sample .

\textbf{Structure} (\texttt{ExpWit83}). \textbf{The witnesses of an expanded sample} (the body of \texttt{SampleLangData83G.Expands}, 3346-3358), unpacked: the sample \texttt{Sm} at a level \texttt{μ ∈ R}, the occurrence map \texttt{occ}, the order saturation of the charts \texttt{J}, \texttt{W}, the chart maps \texttt{cJ}, \texttt{cL} with their orders, the \texttt{J + W} representation , the Corollary 6.16 family with its evaluation , the mark constants and the vertex sorts.

\textbf{Theorem} (\texttt{ExpWit83.ofExpands}). An expanded sample has unpacked witnesses. The fixed-data clauses come from \texttt{SampleLang83G.expandsDD} (the construction), with \texttt{lab = hSL.choose}.

\textbf{Definition} (\texttt{EvalCol83G.tH}). A term over the bundle of \texttt{s ⊆ H}, read in the evaluation \texttt{EH}.

\textbf{Structure} (\texttt{BMSample83}). \textbf{An actual sample homogeneous through arity \texttt{N} containing an order copy of \texttt{H}} : "Take an actual sample homogeneous at these arities, with a horizontal index set containing an order copy of H ... Choose the sample with order saturation above λ". The admissible structure \texttt{M} with its distinguished sequence \texttt{base}, saturation at least \texttt{κ}, and an order embedding \texttt{φ} of \texttt{H} into the sample index, such that every formula over the bundle of at most \texttt{N} indices of \texttt{H} holds in the evaluation iff it holds in \texttt{M} at the \texttt{φ}-images.

\textbf{Definition} (\texttt{BMSample83.tv}). A term over the bundle of \texttt{s ⊆ H}, read in the sample at the \texttt{φ}-images.

\textbf{Definition} (\texttt{BMChartMatch83}). \textbf{The recorded comparisons} : the chart maps \texttt{φJ : J\_H → J}, \texttt{φW : W\_H → W} send every chart position of \texttt{J\_H} (of \texttt{W\_H}) that is a term over the bundle of \texttt{s ⊆ H}, \texttt{2|s| ≤ N}, to the same term in the sample .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/BAMatch83.lean}{AEC/Section8/BAMatch83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3, stage 0: the sample as explicit data}{Lemma 8.3, stage 0: the sample as explicit data}}\label{lean:AEC.Section8.Lemma83SampleData}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.BAMatch83} (sections/08-marked-increments.tex, lines 256--261).}\par\smallskip

Paper (proof of Lemma 8.3, "Bounded horizontal arity"): "Take an actual sample homogeneous at these arities, with a horizontal index set containing an order copy of H. ... Choose the sample with order saturation above λ." The sample is chosen before, and independently of, the template piece that is matched into it (the arity \texttt{q} bounds the width of the tested list; \texttt{lam} is the size of the input level), so every later stage needs its data as explicit arguments. \texttt{RetSampleLikeQ} hides that data in an existential; \texttt{SampleData83} names it, together with the homogeneity of the horizontal index set, the order saturation of \texttt{J} and of the strip \texttt{W}, and the closedness of the sample's level.

\textbf{Structure} (\texttt{SampleData83}). A homogeneous sample \texttt{S} (size above \texttt{lam}, colors \texttt{c} through arity \texttt{q}) of the template colors, realized by a ret-admitted structure \texttt{N} (\texttt{pairMAdmittedS3}) with base bundles \texttt{base}, whose ret-sample-like witnesses are exposed: the marked pair \texttt{M} at a closed tail level, the base order \texttt{J ↪o Jp}, the identification \texttt{g : N ≃ F(Jp)}, the \texttt{X}-copy \texttt{eX : F(J) ≅ M.X}, the embedding \texttt{F : M.Y → F(Jp)}, the Cor 6.16 retraction family \texttt{R} with bijective codes into \texttt{J}, and the saturation of \texttt{J} and of the strip \texttt{W = Jp ∖ emb[J]} above \texttt{lam}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma83SampleData.lean}{AEC/Section8/Lemma83SampleData.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The actual homogeneous sample with an order copy of H}{The actual homogeneous sample with an order copy of H}}\label{lean:AEC.Section8.infra_83_bm_sample_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.BAMatch83} (sections/08-marked-increments.tex, lines 256--261).}\par\smallskip

This module establishes the following: the actual homogeneous sample with an order copy of H.

\textbf{Theorem} (\texttt{infra\_83\_bm\_ordinal\_embed}). Under the hypotheses displayed in its signature, \texttt{Nonempty (I ↪o J)}.

\textbf{Theorem} (\texttt{infra\_83\_bm\_sample\_general}). Choose the sample with order saturation above λ." For every finite arity \texttt{N} and demand \texttt{κ} an admissible sample homogeneous through \texttt{N} with saturation at least \texttt{κ} and an order embedding of \texttt{H} into its index order, so that formulas over at most \texttt{N} indices of \texttt{H} transfer (\texttt{EvalCol83G.evaluates}, \texttt{Hulls83G.hcW}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_sample_general.lean}{AEC/Section8/infra\_83\_bm\_sample\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Bounded horizontal arity: matching a bounded list with an actual sample tuple}{Bounded horizontal arity: matching a bounded list with an actual sample tuple}}\label{lean:AEC.Section8.infra_83_ba_match_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.BAMatch83} (sections/08-marked-increments.tex, lines 256--261).}\par\smallskip

This module establishes the following: Bounded horizontal arity: matching a bounded list with an actual sample tuple.

\textbf{Theorem} (\texttt{infra\_83\_ba\_match\_general}). \textbf{Matching a bounded list with an actual sample tuple} (proof of Lemma 8.3, ): for a bounded list \texttt{u = (b, c)} of \texttt{Y\_H} whose entries use at most \texttt{q} horizontal indices, "Take an actual sample homogeneous at these arities, with a horizontal index set containing an order copy of H. The specified positions match those representing an actual tuple u\_\textasteriskcentered{} ∈ Y and its images under the corresponding actual retractions. Choose the sample with order saturation above λ. Extend the partial matches to embeddings of the entire orders J\_H, W\_H into the respective sample orders. ... The host-order embedding identifies u with u\_\textasteriskcentered{} and embeds X\_H into X. ... We next prove the stronger assertion needed for isolation: tp(u\_\textasteriskcentered{}/X) is the free extension of tp(u/X\_H)" (here only the identification \texttt{hExt}; (7) is derived in \texttt{infra\_83\_isolation\_matched\_general}). "The images of u\_\textasteriskcentered{} under the λ selected actual retractions belong to the embedded X\_H" (\texttt{himg}); "The actual sample pair is all-dominated" (\texttt{hIso}). The sample level is in \texttt{R} (\texttt{SL.expands}). The identification \texttt{hExt} is the common target \texttt{L} of \texttt{G ∘ (Y\_H → L\_H)} and \texttt{Y → L} (Definition of \texttt{SameGaloisType}); \texttt{hIso} is the all-domination of the sample pair , reindexed along the mark matching (\texttt{infra\_82\_isolated\_reindex\_mark\_general}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_ba_match_general.lean}{AEC/Section8/infra\_83\_ba\_match\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The chart embedding sends the coordinates of the representation}{The chart embedding sends the coordinates of the representation}}\label{lean:AEC.Section8.infra_83_bm_elem_rep_coord_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.BAMatch83} (sections/08-marked-increments.tex, lines 256--261).}\par\smallskip

This module establishes the following: the chart embedding sends the coordinates of the representation.

\textbf{Theorem} (\texttt{infra\_83\_bm\_elem\_rep\_coord\_general}). \texttt{BMChartMatch83} sends it to the sample chart, and \texttt{ExpWit83.repL} reads that value back as the position of the sample representation. The equality is stated after \texttt{hlab : u.label = t'.label}, with \texttt{Fin.cast} along \texttt{hlab.symm}, so \texttt{SupportTerm.ext\_of\_label\_eq} applies to \texttt{t'} and the term pushed by \texttt{lexSumEmb83 φJ φW}. Piece of \texttt{infra\_83\_bm\_elem\_rep\_image\_general}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_elem_rep_coord_general.lean}{AEC/Section8/infra\_83\_bm\_elem\_rep\_coord\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A formula over the bundle of s transfers from the evaluation to the sample}{A formula over the bundle of s transfers from the evaluation to the sample}}\label{lean:AEC.Section8.infra_83_bm_elem_term_transfer_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.BAMatch83} (sections/08-marked-increments.tex, lines 256--261).}\par\smallskip

This module establishes the following: a formula over the bundle of s transfers from the evaluation to the sample.

\textbf{Theorem} (\texttt{infra\_83\_bm\_elem\_term\_transfer\_general}). The specified positions match those representing an actual tuple u\_\textasteriskcentered{} ∈ Y." Any formula over the bundle of \texttt{s} (\texttt{2|s| ≤ N}) holds in the evaluation iff it holds in the sample at the \texttt{φ}-images (\texttt{BMSample83.transfer}). The vertex sort of a term (\texttt{vtxH}, \texttt{ExpWit83.vtx}) and equality of two such terms are this fact. Piece of \texttt{infra\_83\_bm\_elem\_term\_general}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_elem_term_transfer_general.lean}{AEC/Section8/infra\_83\_bm\_elem\_term\_transfer\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The representation label of the entry is the label of the sample occurrence}{The representation label of the entry is the label of the sample occurrence}}\label{lean:AEC.Section8.infra_83_bm_elem_rep_label_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.BAMatch83} (sections/08-marked-increments.tex, lines 256--261).}\par\smallskip

This module establishes the following: the representation label of the entry is the label of the sample occurrence.

\textbf{Theorem} (\texttt{infra\_83\_bm\_elem\_rep\_label\_general}). Piece of \texttt{infra\_83\_bm\_elem\_rep\_image\_general}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_elem_rep_label_general.lean}{AEC/Section8/infra\_83\_bm\_elem\_rep\_label\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The chart embedding sends that representation to the sample occurrence}{The chart embedding sends that representation to the sample occurrence}}\label{lean:AEC.Section8.infra_83_bm_elem_rep_image_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.BAMatch83} (sections/08-marked-increments.tex, lines 256--261).}\par\smallskip

This module establishes the following: the chart embedding sends that representation to the sample occurrence.

\textbf{Theorem} (\texttt{infra\_83\_bm\_elem\_rep\_image\_general}). Piece of \texttt{infra\_83\_bm\_elem\_rep\_general}. Proved from \texttt{infra\_83\_bm\_elem\_rep\_label\_general} and \texttt{infra\_83\_bm\_elem\_rep\_coord\_general}: the two make the pushed term equal to \texttt{ExpWit83.repL}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_elem_rep_image_general.lean}{AEC/Section8/infra\_83\_bm\_elem\_rep\_image\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A supported entry is a term, and that term is an occurrence of the sample}{A supported entry is a term, and that term is an occurrence of the sample}}\label{lean:AEC.Section8.infra_83_bm_elem_term_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.BAMatch83} (sections/08-marked-increments.tex, lines 256--261).}\par\smallskip

This module establishes the following: a supported entry is a term, and that term is an occurrence of the sample.

\textbf{Theorem} (\texttt{infra\_83\_bm\_elem\_term\_general}). The same term, read in the sample (\texttt{B.tv}), is an occurrence of \texttt{Y} (\texttt{ExpWit83.vtx}). Piece of \texttt{infra\_83\_bm\_elem\_general}. Proved from \texttt{infra\_83\_bm\_elem\_term\_exists\_general} and \texttt{infra\_83\_bm\_elem\_term\_transfer\_general}: the vertex sort and equality of terms are the one transfer of formulas over the bundle of \texttt{s}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_elem_term_general.lean}{AEC/Section8/infra\_83\_bm\_elem\_term\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The sample retraction is the retFn term of the matched entry}{The sample retraction is the retFn term of the matched entry}}\label{lean:AEC.Section8.infra_83_bm_img_sample_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.BAMatch83} (sections/08-marked-increments.tex, lines 256--261).}\par\smallskip

This module establishes the following: the sample retraction is the retFn term of the matched entry.

\textbf{Theorem} (\texttt{infra\_83\_bm\_img\_sample\_general}). In the sample that term is the actual retraction \texttt{r\_(jdx i)(y\_*)}, by \texttt{hretEval}, \texttt{hjdx}, and \texttt{ExpWit83.retEval}. Piece of \texttt{infra\_83\_bm\_img\_general}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_img_sample_general.lean}{AEC/Section8/infra\_83\_bm\_img\_sample\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: order saturation of the sample orders}{Lemma 8.3: order saturation of the sample orders}}\label{lean:AEC.Section8.OrderSat83}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 261--266 --- proof of Lemma 8.3}
Extend the partial matches to embeddings
of the \emph{entire} orders \(J_H,W_H\) into the respective
sample orders.  In a recursion of at most \(\lambda\) steps,
each next position specifies an order pattern over at most
\(\lambda\) earlier positions, and sample order saturation
realizes it.
\end{sourcequote}

The proof of Lemma 8.3 ( the source , "Choose the sample with order saturation above λ. Extend the partial matches to embeddings of the entire orders J\_H, W\_H into the respective sample orders. In a recursion of at most λ steps, each next position specifies an order pattern over at most λ earlier positions, and sample order saturation realizes it.") uses order saturation of the sample orders only through this extension property. Here we define \texttt{κ}-order saturation and prove the extension lemma.

\textbf{Definition} (\texttt{OrderSaturated}). \texttt{J} is \texttt{κ}-order-saturated: every cut between two sets of size \texttt{< κ} is realized.

\textbf{Theorem} (\texttt{OrderSaturated.mono}). Saturation is monotone in the cardinal.

\textbf{Theorem} (\texttt{orderSaturated\_lex}). \textbf{Saturation of a lexicographic product with a complete well-order.}  If \texttt{I} is a well-order with a top element and \texttt{J₀} is \texttt{κ}-order-saturated, then \texttt{I ×ₗ J₀} is \texttt{κ}-order-saturated: a cut is realized in the fiber over the least first coordinate of its upper side (or over \texttt{⊤} when the upper side is empty). Since the working levels have countable cofinality, this is how saturated orders of the level size are obtained (\texttt{I} of the level size, \texttt{J₀} small).

\textbf{Theorem} (\texttt{orderSaturated\_piLex}). \textbf{Saturation of a lexicographic power.}  Let \texttt{ι} be a well-order in which every set of size \texttt{< κ} is strictly bounded, and \texttt{V} an order without endpoints in which any two sets \texttt{S ≤ U} of size \texttt{< κ} are separated (non-strictly) by a point. Then \texttt{Lex (ι → V)} is \texttt{κ}-order-saturated: below a bound \texttt{γ} of all first differences inside \texttt{A ∪ B} the realizing function follows the agreeing elements non-strictly, and at \texttt{γ} at most one element of \texttt{A ∪ B} still agrees with it, so a strict step there suffices.

\textbf{Theorem} (\texttt{succ\_toType\_bdd}). In \texttt{(succ κ).ord.ToType} (a regular well-order) every set of size \texttt{< κ} is strictly bounded.

\textbf{Theorem} (\texttt{dualLex\_interp}). The value order \texttt{ιᵒᵈ ×ₗ ι} separates (non-strictly) any two small sets \texttt{S ≤ U}, when small subsets of the well-order \texttt{ι} are strictly bounded.

\textbf{Theorem} (\texttt{exists\_orderSaturated}). \textbf{Small saturated orders exist.}  For every infinite \texttt{κ} there is a \texttt{κ}-order-saturated linear order of size \texttt{2 \textasciicircum{} κ⁺}: the lexicographic power \texttt{Lex (ι → ιᵒᵈ ×ₗ ι)}, \texttt{ι = κ⁺.ord.ToType}.

\textbf{Theorem} (\texttt{exists\_saturated\_padded}). \textbf{Saturated padded dense orders at strong-limit levels.}  If \texttt{μ} is a strong limit above \texttt{κ} (every working level is), there is a dense \texttt{κ}-order-saturated order of size \texttt{μ} containing a well-ordered subset of size \texttt{μ}: \texttt{WithTop μ.ord.ToType ×ₗ J₀} with \texttt{J₀} the small saturated order of \texttt{exists\_orderSaturated}.

\textbf{Theorem} (\texttt{extend\_strictMono\_linear}). In a recursion of at most \texttt{λ} steps, each next position specifies an order pattern over at most \texttt{λ} earlier positions, and sample order saturation realizes it." For a \texttt{κ}-order-saturated \texttt{J} and ANY linear order \texttt{H} with \texttt{\#H < κ} (not necessarily well-ordered, as the chart orders \texttt{J\_H} need not be), every strictly monotone partial map \texttt{D → J} extends to a strictly monotone \texttt{H → J} (Zorn over partial order-isomorphic graphs).

\textbf{Theorem} (\texttt{extend\_orderEmbedding\_linear}). Order-embedding form of \texttt{extend\_strictMono\_linear}.

\textbf{Definition} (\texttt{IsGap}). \textbf{A \texttt{ν}-gap} \texttt{(A, Aᶜ)} of \texttt{J}: a lower set \texttt{A} such that every set of fewer than \texttt{ν} points of \texttt{A} is bounded above in \texttt{A}, and every set of fewer than \texttt{ν} points of \texttt{Aᶜ} is bounded below in \texttt{Aᶜ}. For \texttt{1 < ν} this is a \emph{genuine gap}: \texttt{A} is nonempty without maximum and \texttt{Aᶜ} nonempty without minimum. Lemma 8.3 inserts the fresh convex strip at such a cut, so that the strip is adjacent to no element of \texttt{J}; the size \texttt{ν} (above the size of every partial match) is what lets the recursion of the proof extend the partial matches into \texttt{A} and \texttt{Aᶜ} separately ("In a recursion of at most \texttt{λ} steps, each next position specifies an order pattern over at most \texttt{λ} earlier positions").

\textbf{Theorem} (\texttt{IsGap.mono}). Under the hypotheses displayed in its signature, \texttt{IsGap ν A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/OrderSat83.lean}{AEC/Section8/OrderSat83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: order saturation of the enlargement \texttt{J + W}}{Lemma 8.3: order saturation of the enlargement J + W}}\label{lean:AEC.Section8.Lemma83StripSat}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.OrderSat83} (sections/08-marked-increments.tex, lines 261--266).}\par\smallskip

The sample of Lemma 8.3 lives on \texttt{L = F(J + W)}: the strip \texttt{W} is inserted into \texttt{J} at a genuine gap \texttt{(A, Aᶜ)} (paper: "Insert into \texttt{J} a fresh convex strip"; a gap exists in a \texttt{κ}-order-saturated \texttt{J}, \texttt{ℵ₀ < κ}, by \texttt{OrderSat83.infra\_83\_exists\_gap}). The sample orders must be \texttt{κ}-order-saturated. Here the enlargement \texttt{A + W + Aᶜ} is shown \texttt{κ}-saturated whenever \texttt{J} and \texttt{W} are.

\textbf{Definition} (\texttt{StripSat83}). \textbf{The saturation demand of a sample} (Lemma 8.3: "Choose the sample with order saturation above \texttt{λ}. Extend the partial matches to embeddings of the entire orders \texttt{J\_H}, \texttt{W\_H} into the respective sample orders"): the base order \texttt{J} and the strip \texttt{W = J⁺ ∖ J} of the sample order \texttt{J⁺ = J + W} are \texttt{κ}-order-saturated, where \texttt{W} is the convex complement of \texttt{emb[J]}, and the strip carries an increasing copy \texttt{w : J ↪o J⁺} of \texttt{J} (Lemma 8.3: "take a long ordinal-indexed sequence bundling an increasing sequence in each order sort"; the sorts are \texttt{J}, \texttt{Z} and \texttt{W}, so \texttt{W} must contain increasing sequences indexed like those of \texttt{J}). The strip sits in a genuine gap of \texttt{J} (paper: "Insert into \texttt{J} a fresh convex strip"): there is a \texttt{κ}-gap \texttt{(A, Aᶜ)} of \texttt{J} (\texttt{IsGap κ A}: every set of fewer than \texttt{κ} points of \texttt{A} is bounded in \texttt{A}, every such set of \texttt{Aᶜ} bounded below in \texttt{Aᶜ}; in particular \texttt{A} has no maximum and \texttt{Aᶜ} no minimum), with \texttt{emb[A] < W < emb[Aᶜ]}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma83StripSat.lean}{AEC/Section8/Lemma83StripSat.lean}}\par\smallskip

\subsubsection{\texorpdfstring{G sends each mark entry of Y\_H to the sample mark}{G sends each mark entry of Y\_H to the sample mark}}\label{lean:AEC.Section8.infra_83_ba_mark_locate_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.OrderSat83} (sections/08-marked-increments.tex, lines 261--266).}\par\smallskip

This module establishes the following: G sends each mark entry of Y\_H to the sample mark.

\textbf{Theorem} (\texttt{infra\_83\_ba\_mark\_locate\_general}). Under the hypotheses displayed in its signature, \texttt{∃ σ : D.bIdx I hI ≃ E.Sm.M.bIdx, ∀ k, (⟨(D.b I hI k).1, G.onVertex (D.b I hI k).1 ((D.toLH I hI).onVertex (D.b I hI k).1 (D.b I hI k).2)⟩ : Occurrence K S (W.asSystem …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_ba_mark_locate_general.lean}{AEC/Section8/infra\_83\_ba\_mark\_locate\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The mark's type is unchanged along Y\_H → L\_H → L ← Y}{The mark's type is unchanged along Y\_H L\_H L Y}}\label{lean:AEC.Section8.infra_83_ba_mark_transport_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.OrderSat83} (sections/08-marked-increments.tex, lines 261--266).}\par\smallskip

This module establishes the following: the mark's type is unchanged along Y\_H → L\_H → L ← Y.

\textbf{Theorem} (\texttt{infra\_83\_ba\_mark\_transport\_general}). \texttt{toLH}, \texttt{G}, and \texttt{toL} are permitted, and \texttt{hcomm} matches the base.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_ba_mark_transport_general.lean}{AEC/Section8/infra\_83\_ba\_mark\_transport\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Extending the partial chart matches to J\_H and W\_H}{Extending the partial chart matches to J\_H and W\_H}}\label{lean:AEC.Section8.infra_83_bm_charts_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.OrderSat83} (sections/08-marked-increments.tex, lines 261--266).}\par\smallskip

This module establishes the following: extending the partial chart matches to J\_H and W\_H.

\textbf{Theorem} (\texttt{infra\_83\_bm\_w\_range}). A W-chart element of the sample is a value of \texttt{cL} on the \texttt{W the source wSlot} test is chart 2 outside chart 0).

\textbf{Theorem} (\texttt{infra\_83\_bm\_charts\_general}). Extend the partial matches to embeddings of the entire orders J\_H, W\_H into the respective sample orders. In a recursion of at most λ steps, each next position specifies an order pattern over at most λ earlier positions, and sample order saturation realizes it. The initial partial maps are order embeddings by the recorded comparisons.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_charts_general.lean}{AEC/Section8/infra\_83\_bm\_charts\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: term hulls of tuples and the pieces read off coherent types}{Lemma 8.3: term hulls of tuples and the pieces read off coherent types}}\label{lean:AEC.Section8.HullPieces83}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 266--268 --- proof of Lemma 8.3}
The initial partial maps are order embeddings
by the recorded comparisons.  We are not extending a map of
the entire expanded term hull.
\end{sourcequote}

The term hull of a tuple \texttt{v : Fin m → M} in an \texttt{L}-structure is presented as \texttt{L}-terms in \texttt{m} variables modulo equality of their values at \texttt{v} (\texttt{Hull v}), with its embedding into \texttt{M} (\texttt{hullEmb}). Two tuples of the same type have isomorphic hulls, and more generally a map of positions \texttt{g} with \texttt{tp(v') = tp(v ∘ g)} induces an \texttt{L}-embedding of hulls \texttt{hullMap} (relabelling terms along \texttt{g}), functorially. Instantiated with witnesses of coherent type colors (\texttt{tp\_coherent\_colors}), this gives the finite pieces of the template at the level of the expanded language: an \texttt{L}-structure for each positive arity and \texttt{L}-embeddings along increasing maps of positions, each piece embedded in an actual homogeneous sample.

\textbf{Definition} (\texttt{hullSetoid}). Terms identified when they have the same value at \texttt{v}.

\textbf{Definition} (\texttt{Hull}). The term hull of \texttt{v}, presented by terms.

\textbf{Instance} (\texttt{hullStructure}). The canonical instance \texttt{L.Structure (Hull (L := L) v)}.

\textbf{Definition} (\texttt{hullVal}). The value of a hull element in \texttt{M}.

\textbf{Theorem} (\texttt{hullVal\_mk}). Under the hypotheses displayed in its signature, \texttt{hullVal v (Quotient.mk (hullSetoid v) t) = t.realize v}.

\textbf{Theorem} (\texttt{hullVal\_out}). Under the hypotheses displayed in its signature, \texttt{hullVal v x = x.out.realize v}.

\textbf{Theorem} (\texttt{hullVal\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (hullVal (L := L) v)}.

\textbf{Definition} (\texttt{hullEmb}). The hull embeds in \texttt{M}.

\textbf{Theorem} (\texttt{hullEmb\_apply}). Under the hypotheses displayed in its signature, \texttt{hullEmb v x = hullVal v x}.

\textbf{Theorem} (\texttt{term\_eq\_iff\_of\_tp}). Tuples of the same type satisfy the same term equations.

\textbf{Theorem} (\texttt{rel\_iff\_of\_tp}). Tuples of the same type satisfy the same atomic relations on terms.

\textbf{Definition} (\texttt{hullMap}). The map of hulls along a map of positions \texttt{g} with \texttt{tp(v') = tp(v ∘ g)}.

\textbf{Theorem} (\texttt{hullVal\_hullMap}). Under the hypotheses displayed in its signature, \texttt{hullVal v (hullMap g h x) = x.out.realize (v ∘ g)}.

\textbf{Theorem} (\texttt{realize\_out\_mk}). Under the hypotheses displayed in its signature, \texttt{(Quotient.mk (hullSetoid v') t).out.realize (v ∘ g) = t.realize (v ∘ g)}.

\textbf{Definition} (\texttt{hullMapEmb}). The hull map is an \texttt{L}-embedding.

\textbf{Theorem} (\texttt{hullMapEmb\_apply}). Under the hypotheses displayed in its signature, \texttt{hullMapEmb g h x = hullMap g h x}.

\textbf{Theorem} (\texttt{hullMap\_id}). The hull map along the identity is the identity.

\textbf{Theorem} (\texttt{hullMap\_comp}). Hull maps compose.

\textbf{Structure} (\texttt{TpWit}). A realization of a type by an injective tuple in an admitted structure.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/HullPieces83.lean}{AEC/Section8/HullPieces83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3: from expanded-language hull pieces to finite pieces of \texttt{K}}{Lemma 8.3: from expanded-language hull pieces to finite pieces of K}}\label{lean:AEC.Section8.HullReduct83}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.HullPieces83} (sections/08-marked-increments.tex, lines 266--268).}\par\smallskip

The samples of Lemma 8.3 are structures in an expansion \texttt{L} of \texttt{K.τ} (along \texttt{φ : K.τ →ᴸ L}) in which the term hull of every finite tuple is, after reduct, a strong submodel ("the vertex LS witnesses", \texttt{HullStrong}). Under that hypothesis on the admitted class, the hull maps along position maps are strong \texttt{τ}-embeddings (coherence, isomorphism invariance), and the pieces read off coherent types (\texttt{tpPiece}, \texttt{tpPieceMap}) form a \texttt{FinPieces K}, to which the generic Ehrenfeucht–Mostowski construction (\texttt{FinPieces.limit}, \texttt{EM83.presentation}) applies.

\textbf{Definition} (\texttt{red}). The \texttt{τ}-reduct of an \texttt{L}-structure, as a model.

\textbf{Definition} (\texttt{redEmb}). The reduct of an \texttt{L}-embedding.

\textbf{Definition} (\texttt{redEquiv}). The reduct of an \texttt{L}-isomorphism given by mutually inverse \texttt{L}-embeddings.

\textbf{Definition} (\texttt{HullStrong}). \textbf{Vertex LS witnesses.}  In every admitted structure the reduct of the term hull of every finite tuple is strong in the reduct of the structure.

\textbf{Theorem} (\texttt{hullMap\_strong}). \textbf{Hull maps are strong.}  Between admitted structures, the hull map along a position map \texttt{g} with \texttt{tp(v') = tp(v ∘ g)} is a strong \texttt{τ}-embedding.

\textbf{Theorem} (\texttt{hullMap\_mk}). Under the hypotheses displayed in its signature, \texttt{hullMap g h (Quotient.mk (hullSetoid v') t) = Quotient.mk (hullSetoid v) (t.relabel g)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/HullReduct83.lean}{AEC/Section8/HullReduct83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3, any scheme: the chart positions of the evaluation in \texttt{EH} (definitions)}{Lemma 8.3, any scheme: the chart positions of the evaluation in EH (definitions)}}\label{lean:AEC.Section8.Lemma83GeneralChartEls}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.HullPieces83} (sections/08-marked-increments.tex, lines 266--268).}\par\smallskip

\texttt{EH} on the bundle of the distinguished sequence on \texttt{u} (\texttt{Es}), independently of \texttt{u} (\texttt{cH\_spec}).

\textbf{Theorem} (\texttt{chι\_surj}). Under the hypotheses displayed in its signature, \texttt{∃ (u : OCol83.Idx I) (p : G Hc t u.1.card.pred), chι Hc t I u p = z}.

\textbf{Theorem} (\texttt{chι\_lift}). Under the hypotheses displayed in its signature, \texttt{chι Hc t I w (OCol83.phiH (hG Hc t) I h p) = chι Hc t I u p}.

\textbf{Definition} (\texttt{cH}). The chart position \texttt{z} of kind \texttt{t} in \texttt{EH}.

\textbf{Theorem} (\texttt{cH\_spec}). Under the hypotheses displayed in its signature, \texttt{cH Hc A t I hI (chι Hc t I u p) = Es Hc A I hI u p.1}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma83GeneralChartEls.lean}{AEC/Section8/Lemma83GeneralChartEls.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The partial chart match is an order embedding}{The partial chart match is an order embedding}}\label{lean:AEC.Section8.infra_83_bm_chart_mono_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.HullPieces83} (sections/08-marked-increments.tex, lines 266--268).}\par\smallskip

This module establishes the following: the partial chart match is an order embedding.

\textbf{Theorem} (\texttt{infra\_83\_bm\_chart\_mono\_general}). The initial partial maps are order embeddings by the recorded comparisons." The partial chart function is strictly monotone: the chart order of two term-named positions is the formula \texttt{chartLt} on their terms, \texttt{BMSample83.transfer} moves it to the sample, and \texttt{ExpWit83.lt0} / \texttt{lt2} read that as the sample order. Hence the domain order-embeds into the sample chart. A closed term is read on a singleton, which is why the statement has \texttt{1 ≤ N}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_chart_mono_general.lean}{AEC/Section8/infra\_83\_bm\_chart\_mono\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Bounded horizontal arity: the mark realizes the prescribed type}{Bounded horizontal arity: the mark realizes the prescribed type}}\label{lean:AEC.Section8.infra_83_ba_mark_general}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 270--280 --- proof of Lemma 8.3}
The host-order embedding identifies \(u\) with \(u_*\) and
embeds \(X_H\) into \(X\).  The mixed stationary prescription
first shows that the mark in \(Y_H\) realizes \(p_{X_H}\).
We next prove the stronger assertion needed for isolation:
\begin{equation}
       \tp(u_*/X)\text{ is the free extension of }\tp(u/X_H).
\end{equation}
The images of \(u_*\) under the \(\lambda\) selected actual
retractions belong to the embedded \(X_H\), because their
representing positions were included in the partial matching.
\end{sourcequote}

This module establishes the following: Bounded horizontal arity: the mark realizes the prescribed type.

\textbf{Theorem} (\texttt{infra\_83\_ba\_mark\_general}). \textasteriskcentered{}\textasteriskcentered{}The mark realizes \texttt{p\_\{X\_H\} the source infra\_83\_bounded\_arity\_isolation\_general}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_ba_mark_general.lean}{AEC/Section8/infra\_83\_ba\_mark\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{G carries the entry in L\_H to the sample occurrence in L}{G carries the entry in L\_H to the sample occurrence in L}}\label{lean:AEC.Section8.infra_83_bm_elem_arrow_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_83_ba_mark_general} (sections/08-marked-increments.tex, lines 270--280).}\par\smallskip

This module establishes the following: G carries the entry in L\_H to the sample occurrence in L.

\textbf{Theorem} (\texttt{infra\_83\_bm\_elem\_arrow\_general}). Realization commutes with that substitution (\texttt{realize\_map}), so \texttt{G} carries \texttt{toLH y} to \texttt{toL} of the occurrence whose representation is the image of the representation of \texttt{y}. Piece of \texttt{infra\_83\_bm\_elem\_general}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_elem_arrow_general.lean}{AEC/Section8/infra\_83\_bm\_elem\_arrow\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The retraction images of a matched entry lie in the embedded X\_H}{The retraction images of a matched entry lie in the embedded X\_H}}\label{lean:AEC.Section8.infra_83_bm_img_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_83_ba_mark_general} (sections/08-marked-increments.tex, lines 270--280).}\par\smallskip

This module establishes the following: the retraction images of a matched entry lie in the embedded X\_H.

\textbf{Theorem} (\texttt{infra\_83\_bm\_img\_general}). Proved from \texttt{infra\_83\_insupp\_incl\_general} and \texttt{infra\_83\_bm\_img\_sample\_general}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_img_general.lean}{AEC/Section8/infra\_83\_bm\_img\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The host-order arrow induced by a chart embedding}{The host-order arrow induced by a chart embedding}}\label{lean:AEC.Section8.infra_83_bm_tr_arrow_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_83_ba_mark_general} (sections/08-marked-increments.tex, lines 270--280).}\par\smallskip

This module establishes the following: the host-order arrow induced by a chart embedding.

\textbf{Theorem} (\texttt{infra\_83\_bm\_tr\_arrow\_general}). One statement for \texttt{X\_H → X} (\texttt{φJ}, \texttt{genX}, \texttt{eJ}) and for \texttt{L\_H → L} (\texttt{lexSumEmb83 φJ φW}, \texttt{genL}, \texttt{eL}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_tr_arrow_general.lean}{AEC/Section8/infra\_83\_bm\_tr\_arrow\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The host-order arrows commute with the inclusions}{The host-order arrows commute with the inclusions}}\label{lean:AEC.Section8.infra_83_bm_tr_comm_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_83_ba_mark_general} (sections/08-marked-increments.tex, lines 270--280).}\par\smallskip

This module establishes the following: the host-order arrows commute with the inclusions.

\textbf{Theorem} (\texttt{lexSumEmb83\_left}). The chart embedding on \texttt{J\_H} and the inclusion of \texttt{J} into \texttt{J + W} agree, on the left summand, with the inclusion of \texttt{J\_H} into \texttt{J\_H + W\_H} followed by \texttt{lexSumEmb83}.

\textbf{Theorem} (\texttt{infra\_83\_bm\_tr\_comm\_general}). Under the hypotheses displayed in its signature, \texttt{∀ v x, G.onVertex v ((D.toLH I hI).onVertex v ((D.incl I hI).onVertex v x)) = E.Sm.toL.onVertex v (E.Sm.M.incl.onVertex v (toA.onVertex v x))}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_tr_comm_general.lean}{AEC/Section8/infra\_83\_bm\_tr\_comm\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The host-order arrow preserves the distinguished data}{The host-order arrow preserves the distinguished data}}\label{lean:AEC.Section8.infra_83_bm_tr_dd_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_83_ba_mark_general} (sections/08-marked-increments.tex, lines 270--280).}\par\smallskip

This module establishes the following: the host-order arrow preserves the distinguished data.

\textbf{Theorem} (\texttt{infra\_83\_bm\_tr\_dd\_general}). The host-order arrow therefore preserves the distinguished data. Without it the data of an arbitrary scheme need not be the fixed terms of the presentation.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_bm_tr_dd_general.lean}{AEC/Section8/infra\_83\_bm\_tr\_dd\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Bounded horizontal arity: isolation from a matched actual sample tuple (any scheme)}{Bounded horizontal arity: isolation from a matched actual sample tuple (any scheme)}}\label{lean:AEC.Section8.infra_83_isolation_matched_general}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 281--288 --- proof of Lemma 8.3}
Choose a test bound \(\chi<\lambda\) above the costs for
the arity of \(u\), and retain a set of \(\kappa\) selected
retractions with
\(\chi+\aleph_0<\kappa<\lambda\).
Their images of \(u_*\) form a bounded list in \(X_H\).
For each \(Z\subseteq X\) with \(|Z|\leq\chi\), all but
at most \(|Z|+\aleph_0\) of these retractions fix \(Z\)
pointwise.
\end{sourcequote}

This module establishes the following: Bounded horizontal arity: isolation from a matched actual sample tuple (any scheme).

\textbf{Definition} (\texttt{MatchedIsolation83}). \emph{\textasteriskcentered{}Isolation from a matched sample tuple, at levels of \texttt{T the source A' ≤ Y'} at \texttt{ν} and an actual pair \texttt{A ≤ U} at \texttt{l ≥ ν} with \texttt{toA : A' → A} ("The host-order embedding identifies u with u\_} and embeds X\_H into X"), \texttt{ν} retractions \texttt{r\_i : U → A} almost fixing \texttt{A}, a tuple \texttt{u\_* = dU} of \texttt{U} identified with \texttt{u = d'} over \texttt{A'} whose retraction images lie in \texttt{toA[A']} ("The images of u\_\textasteriskcentered{} under the λ selected actual retractions belong to the embedded X\_H") and whose type over \texttt{A} is isolated relative to its first part ("The actual sample pair is all-dominated"): then \texttt{tp(u/A')} is isolated relative to its first part ("Apply Lemma 7.6 to (7) ... It follows that tp(b, c/X\_H) is isolated relative to b"). The any-scheme form of the conclusion of \texttt{infra\_83\_isolation\_of\_matched\_tuple}.

\textbf{Theorem} (\texttt{MatchedIsolation83.mono}). Under the hypotheses displayed in its signature, \texttt{MatchedIsolation83 W R}.

\textbf{Theorem} (\texttt{general\_tied\_from\_retractions\_tuple83}). Only images of the tested tuple have been placed in X\_H"): only the images of \texttt{d} lie in \texttt{toA[A']}, and the lower type is the restriction of \texttt{tp(d/A)} (no arrow of a whole upper object \texttt{U'}). The proof of \texttt{general\_lemma\_6\_17\_at} with \texttt{U' := U}, \texttt{toU := id}; the any-scheme port of \texttt{infra\_83\_tied\_from\_retractions\_tuple}.

\textbf{Theorem} (\texttt{infra\_83\_isolation\_matched\_general}). \textbf{Isolation from a matched sample tuple, any scheme} : at sufficiently closed levels ("Choose a test bound χ < λ above the costs for the arity of u, and retain a set of κ selected retractions with χ + ℵ₀ < κ < λ ... That Lemma gives (7)", Lemma 6.11; "Apply Lemma 7.6 to (7); its fragment bound is below λ by closure").

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_isolation_matched_general.lean}{AEC/Section8/infra\_83\_isolation\_matched\_general.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 288--292 --- proof of Lemma 8.3}
At every other index, diagram preservation
identifies the diagram of its image of \(u_*\) with \(Z\)
with the diagram of \(u_*\) with \(Z\).  Thus this image
list computes the actual type over \(X\) with the
majority estimate of Lemma~6.11.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 293--296 --- proof of Lemma 8.3}
That Lemma gives (7).
Only images of the tested tuple have been placed in
\(X_H\); closure of the entire small upper object under
these retractions is neither claimed nor needed here.
\end{sourcequote}

\subsubsection{\texorpdfstring{The sample mark realizes p\_X, read back along toA}{The sample mark realizes p\_X, read back along toA}}\label{lean:AEC.Section8.infra_83_ba_mark_sample_general}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 298--302 --- proof of Lemma 8.3}
The actual sample pair is all-dominated.  Apply
Lemma~7.6 to
(7); its fragment
bound is below \(\lambda\) by closure.  It follows that
\(\tp(b,c/X_H)\) is isolated relative to \(b\).
\end{sourcequote}

This module establishes the following: the sample mark realizes p\_X, read back along toA.

\textbf{Theorem} (\texttt{infra\_83\_ba\_mark\_sample\_general}). Read through \texttt{σ : bIdx ≃ M.bIdx} and restricted along \texttt{toA}, that is the type of \texttt{u\_*} over \texttt{X\_H}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_ba_mark_sample_general.lean}{AEC/Section8/infra\_83\_ba\_mark\_sample\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma83steps}{Lemma83steps}}\label{lean:AEC.Section8.Lemma83Steps}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 304--312 --- proof of Lemma 8.3}
\par\medskip\noindent\textit{Removing the arity restriction.}\quad
Let \(V\) be all-dominated over \(X_H+b'\), with \(b'\)
of the prescribed type.  We construct an arrow
\[
                       Y_H\longrightarrow V
\]
over \(X_H\), taking \(b\) to \(b'\).
Choose nested bounded lists exhausting \(Y_H\) in countably
many steps.
\end{sourcequote}

Shared defs/setup live in \texttt{Lemma83StepsSupport.lean}.

The module introduces no declarations of its own; it collects the modules it imports into one namespace.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma83Steps.lean}{AEC/Section8/Lemma83Steps.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Removing the arity restriction: the target V}{Removing the arity restriction: the target V}}\label{lean:AEC.Section8.infra_83_ra_target_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma83Steps} (sections/08-marked-increments.tex, lines 304--312).}\par\smallskip

This module establishes the following: Removing the arity restriction: the target V.

\textbf{Theorem} (\texttt{infra\_83\_ra\_target\_general}). Under the hypotheses displayed in its signature, \texttt{∃ (V : W.Object \#I (D.hT.1 hI)) (g : SystemArrow K S (W.asSystem (D.hT.1 hI) (D.X I hI)) (W.asSystem (D.hT.1 hI) V)) (hg : W.permitted (X := D.X I hI) (Y := V) g) (b' : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_ra_target_general.lean}{AEC/Section8/infra\_83\_ra\_target\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Removing the arity restriction}{Removing the arity restriction}}\label{lean:AEC.Section8.infra_83_remove_arity_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma83Steps} (sections/08-marked-increments.tex, lines 304--312).}\par\smallskip

This module establishes the following: Removing the arity restriction.

\textbf{Theorem} (\texttt{infra\_83\_remove\_arity\_general}). The levels carry \texttt{hRA : RemoveArityLevels83 W P R} , supplied in \texttt{infra\_83\_values\_general}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_remove_arity_general.lean}{AEC/Section8/infra\_83\_remove\_arity\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Nested bounded-width lists from an exhaustion of the index set}{Nested bounded-width lists from an exhaustion of the index set}}\label{lean:AEC.Section8.NestedLists83}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 312--320 --- proof of Lemma 8.3}
They may be chosen so that at each step every
entry uses at most a fixed finite number of horizontal indices:
increase a cardinal bound cofinally to \(\lambda\) and the
finite index-arity bound at the same time.  Every term has
finite arity.  Include also full enumerations of small
vertex witness models for finite index sets in the
corresponding bounded part of \(H\).  Their enumerated
entries still have uniformly finite horizontal arity per
entry, independently of term depth.
\end{sourcequote}

\textbf{Definition} (\texttt{nestedList83}). The \texttt{n}-th nested list: everything in a piece over at most \texttt{n} indices from \texttt{D n}.

\textbf{Theorem} (\texttt{infra\_83\_nested\_lists}). \textbf{Nested bounded-width lists from an exhaustion of the index set (proved).} If the index set \texttt{Z} is exhausted by an increasing sequence \texttt{D n} of sets of size \texttt{< μ} (countable cofinality) and every element of \texttt{Y} lies in a piece \texttt{Piece J} over a finite \texttt{J ⊆ Z}, pieces having size \texttt{≤ lam < μ}, then the lists \texttt{nestedList83 D Piece n} (elements in a piece over at most \texttt{n} indices of \texttt{D n}) are small, nested, and every piece lies inside one of them.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/NestedLists83.lean}{AEC/Section8/NestedLists83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Removing the arity restriction: exhausting lists of uniformly bounded horizontal arity}{Removing the arity restriction: exhausting lists of uniformly bounded horizontal arity}}\label{lean:AEC.Section8.infra_83_ra_exhaust_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.NestedLists83} (sections/08-marked-increments.tex, lines 312--320).}\par\smallskip

This module establishes the following: Removing the arity restriction: exhausting lists of uniformly bounded horizontal arity.

\textbf{Definition} (\texttt{finsetIncl83}). The inclusion of finite suborders \texttt{s ⊆ t} of \texttt{I}.

\textbf{Instance} (\texttt{instNonemptyIdx83}). The canonical instance \texttt{Nonempty \{x // x ∈ s.1\}}.

\textbf{Theorem} (\texttt{infra\_83\_ra\_exhaust\_general}). \textbf{Exhausting lists} (proof of Lemma 8.3, ): "Choose nested bounded lists exhausting Y\_H in countably many steps. They may be chosen so that at each step every entry uses at most a fixed finite number of horizontal indices: increase a cardinal bound cofinally to λ and the finite index-arity bound at the same time. Every term has finite arity. Include also full enumerations of small vertex witness models for finite index sets in the corresponding bounded part of H. Their enumerated entries still have uniformly finite horizontal arity per entry, independently of term depth." Stage \texttt{n} has size below \texttt{\#I}, its entries have horizontal support at most \texttt{q n} (\texttt{Template83G.HorizSupport}), and the vertex witness models (values of \texttt{F\textasciicircum{}b} on finite suborders) are each enumerated inside one stage (\texttt{StageCover83}). Bounded stages use \texttt{Template83G.smallF} (values of \texttt{F\textasciicircum{}b} on finite suborders are bounded) and \texttt{EvalCol83G.hTL} (\texttt{ℵ₀ < \#I}); countable cofinality is \texttt{hcof}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_ra_exhaust_general.lean}{AEC/Section8/infra\_83\_ra\_exhaust\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Removing the arity restriction: the recursion along the lists}{Removing the arity restriction: the recursion along the lists}}\label{lean:AEC.Section8.infra_83_ra_step_general}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 322--328 --- proof of Lemma 8.3}
At each step the whole new list, the preceding list, and
\(b\) satisfy the isolation conclusion already proved.
The constructive primeness argument of
Proposition~7.5 realizes the new list over the
previous assignment and \(X_H\).  Its isolating fragment
together with the preceding list is bounded; underlying
saturation supplies the realization.
\end{sourcequote}

This module establishes the following: Removing the arity restriction: the recursion along the lists.

\textbf{Theorem} (\texttt{infra\_83\_ra\_step\_general}). \textbf{The step} (proof of Lemma 8.3, ): "At each step the whole new list, the preceding list, and b satisfy the isolation conclusion already proved. The constructive primeness argument of Proposition 7.5 realizes the new list over the previous assignment and X\_H. Its isolating fragment together with the preceding list is bounded; underlying saturation supplies the realization. Isolation gives equality of the full types over X\_H." Along nested bounded lists \texttt{c n} each isolated relative to \texttt{b}, a realization \texttt{b'} of \texttt{tp(b/X)} in \texttt{N} extends to nested matches \texttt{d n} with \texttt{tp(b, c n/X) = tp(b', d n/X)} (the recursion of \texttt{infra\_75s\_embed\_same}; its step \texttt{infra\_75s\_es\_step} uses all-domination only for the new list).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_ra_step_general.lean}{AEC/Section8/infra\_83\_ra\_step\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.3, "Removing the arity restriction": shared definitions}{Lemma 8.3, "Removing the arity restriction": shared definitions}}\label{lean:AEC.Section8.RemoveArity83}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 328--334 --- proof of Lemma 8.3}
Isolation gives
equality of the full types over \(X_H\).  The included
vertex witness models give strongness of the union map.
Every bounded tuple of its image in \(V\) has isolated
joint type with the mark.  Consequently every bounded
tuple of \(Y_H\), with no arity restriction, has this
property.  Thus \(Y_H\) is all-dominated.
\end{sourcequote}

. The level properties used by the step (\texttt{RemoveArityLevels83}) and the vertex-witness cover of an exhausting list (\texttt{StageCover83}).

\textbf{Definition} (\texttt{GaloisTransAt83}). Transitivity of same-level Galois types at the level \texttt{μ} (the conclusion of \texttt{infra\_79s\_galois\_trans} at \texttt{ν = l = μ}).

\textbf{Definition} (\texttt{RemoveArityLevels83}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{RemoveArityLevels83.exists}). The arity-removal levels inside any eligible subclass: the finite-realization class (\texttt{infra\_82\_finite\_realization}), Galois transitivity (\texttt{infra\_79s\_galois\_trans}) and countable cofinality (\texttt{EligibleSubclass.countableCofinality}).

\textbf{Definition} (\texttt{StageCover83}). \textbf{Vertex witness models inside an exhausting list} : each vertex of \texttt{Y} has a directed cover by strong models (a \texttt{StrongCover83} of the identity), each enumerated inside one stage of the list \texttt{c}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/RemoveArity83.lean}{AEC/Section8/RemoveArity83.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Removing the arity restriction: isolation pulls back}{Removing the arity restriction: isolation pulls back}}\label{lean:AEC.Section8.infra_83_ra_pullback_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.RemoveArity83} (sections/08-marked-increments.tex, lines 328--334).}\par\smallskip

This module establishes the following: Removing the arity restriction: isolation pulls back.

\textbf{Theorem} (\texttt{infra\_83\_ra\_pullback\_general}). \textbf{Isolation pulls back along the union map} (proof of Lemma 8.3, ): "Every bounded tuple of its image in V has isolated joint type with the mark. Consequently every bounded tuple of Y\_H, with no arity restriction, has this property. Thus Y\_H is all-dominated." An arrow \texttt{h : Y → V} over \texttt{X} sending \texttt{b} to \texttt{b'} carries \texttt{tp(b, c/X)} to \texttt{tp(b', h c/X)}; isolation relative to the mark is a property of the type (transitivity at the level, \texttt{GaloisTransAt83}), and the arrow preserves the diagram of the joint with the fragment (Definition 5.2(3)).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_ra_pullback_general.lean}{AEC/Section8/infra\_83\_ra\_pullback\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Removing the arity restriction: the union map}{Removing the arity restriction: the union map}}\label{lean:AEC.Section8.infra_83_ra_union_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.RemoveArity83} (sections/08-marked-increments.tex, lines 328--334).}\par\smallskip

This module establishes the following: Removing the arity restriction: the union map.

\textbf{Theorem} (\texttt{infra\_83\_ra\_union\_general}). \textbf{The union map} (proof of Lemma 8.3, , 3392): "We construct an arrow Y\_H → V over X\_H, taking b to b'. ... The included vertex witness models give strongness of the union map." Nested matches \texttt{d n} of an exhausting list \texttt{c n} with the correct full types over \texttt{X} glue to a permitted arrow \texttt{Y → N} over \texttt{X} sending \texttt{b} to \texttt{b'}: strong at each vertex by the witness cover (\texttt{StageCover83}, \texttt{LS83.strong\_of\_directed\_cover}), permitted by the exhaustion criterion of the working package (Definition 5.2(4)); the any-list form of the union step of \texttt{infra\_75s\_es\_lists}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_83_ra_union_general.lean}{AEC/Section8/infra\_83\_ra\_union\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Mixed reflection makes these comparisons independent of the eligible level}{Mixed reflection makes these comparisons independent of the eligible level}}\label{lean:AEC.Section8.Lemma83StepsSupport}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 336--340 --- proof of Lemma 8.3}
\par\medskip\noindent\textit{The remaining pre-closure properties.}\quad
Any marked pair at the level has a base isomorphic to
\(X_H\), and Lemma~8.2 extends this
to a pair isomorphism.  The same Lemma gives orbit
preservation and mixed reflection.
\end{sourcequote}

Assemble and \texttt{lemma\_8\_3} live in \texttt{Results.lean} so this module does not import Results.

\textbf{Theorem} (\texttt{infra\_83\_preclosure\_general}). Mixed reflection makes these comparisons independent of the eligible level. ... An exhaustive diagram match is ... a pair arrow." Port of \texttt{infra\_83\_order\_arrows\_mixed} / \texttt{infra\_83\_single\_parts}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma83StepsSupport.lean}{AEC/Section8/Lemma83StepsSupport.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 340--345 --- proof of Lemma 8.3}
For a set of at most
\(\nu\) entries in a larger pair, take its horizontal
supports and a well-ordered subpresentation of size
\(\nu\) containing them.  Its value is a marked pair by
the individual template assertion just proved; coherence
gives mixed downward Löwenheim--Skolem.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 347--353 --- proof of Lemma 8.3}
Naturalness on well-orders follows by putting any fixed
bounded patterns into a common well-order enlargement
and using orbit preservation.  Mixed reflection makes
these comparisons independent of the eligible level.
Here are the remaining diagram details, without
assuming the union clause in
Definition~5.2.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 354--359 --- proof of Lemma 8.3}
Define comparison of bounded term patterns by their
pair isomorphism orbits at any eligible level.
The preservation and reflection just proved make
this independent of the level.  At each fixed arity,
the labels and order patterns belong to a fixed
set, giving a uniform orbit bound.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 359--364 --- proof of Lemma 8.3}
A mixed arrow
factors, by mixed downward Löwenheim--Skolem and
coherence, through a subpresentation of the target
at its source level.  Same-level orbit preservation
in this factor and the level-independent pattern
comparison give mixed diagram preservation.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 365--370 --- proof of Lemma 8.3}
For saturation, represent a possible joint diagram
in a larger well-ordered pair presentation.
Its support has size below the receiving level,
so that well-ordered support pattern embeds in a
well-order at the receiving level.  Evaluating
\(F^b\) there realizes the joint diagram.
\end{sourcequote}

\subsubsection{\texorpdfstring{Marked pairs are invariant under isomorphism of the upper object (Lemma 8.3 support)}{Marked pairs are invariant under isomorphism of the upper object (Lemma 8.3 support)}}\label{lean:AEC.Section8.MarkedPairTransport}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 371--377 --- proof of Lemma 8.3}
The old subtuple has the orbit of the prescribed
actual old tuple, so an isomorphism of the pairs
carries the new realization over that tuple.
An exhaustive diagram match is componentwise strong by
its small vertex enumerations and respects the
inclusions and mark, so it is a pair arrow.
No union-object assertion for \(\mathcal C^b\) was used.
\end{sourcequote}

Toward faithful Lemma 8.3 (\texttt{infra\_83\_lemma\_8\_3\_full\_single}): the template values \texttt{(X\_I, Y\_I, b\_I)} are shown to be marked pairs by identifying them, over the base, with a marked pair \texttt{M} over \texttt{X\_I} (Lemma 8.2 (1)). This file proves the transport step: pushing the upper object \texttt{Y} of a pair along a permitted arrow \texttt{h : Y → Y'} keeps the Galois type of the mark over \texttt{X}, so the prescribed-type clause \texttt{realizes} (with the same \texttt{realEq}) transfers.

\textbf{Theorem} (\texttt{infra\_83\_sameGalois\_push}). Pushing a tuple along a permitted arrow of its host does not change its Galois type over the base (witnessed by the pushed host itself as the common top).

\textbf{Theorem} (\texttt{infra\_83\_realizes\_push}). \textbf{Prescribed-type clause transports along the upper object.} If the mark \texttt{b} of \texttt{X ≤ Y} realizes the prescribed type \texttt{Pr.assign X} (via \texttt{realEq}), so does its image under any arrow \texttt{h : Y → Y'}, for the pushed inclusion and the same \texttt{realEq}.

\textbf{Theorem} (\texttt{infra\_83\_sgt\_to\_refl}). Move both coordinate identifications onto the second tuple.

\textbf{Theorem} (\texttt{infra\_83\_sgt\_of\_refl}). Converse of \texttt{infra\_83\_sgt\_to\_refl}.

\textbf{Theorem} (\texttt{infra\_83\_relIso\_push}). \textbf{Relative isolation transports along the upper object.} If \texttt{tp(v/X)} (hosted in \texttt{Y}, with coordinates split by \texttt{e}) is relatively isolated, so is the type of the pushed tuple \texttt{h ∘ v} in \texttt{Y'} for any arrow \texttt{h : Y → Y'} (same isolating parameters).

\textbf{Theorem} (\texttt{infra\_83\_dominated\_push}). \textbf{All-domination transports along a surjective upper arrow.} If \texttt{Y} is all-dominated over \texttt{X + b} and \texttt{h : Y → Y'} is onto (vertexwise), then \texttt{Y'} is all-dominated over \texttt{X + h(b)} (for the pushed inclusion); \texttt{b} is bounded (\texttt{\#bIdx < μ}).

\textbf{Definition} (\texttt{MarkedPair.pushY}). For a marked pair \texttt{M} and an onto arrow \texttt{h : M.Y → Y'} (an isomorphism of the upper object at the same level), \texttt{(M.X, Y', h ∘ M.incl, h(M.b))} is again a marked pair, with the same \texttt{realEq}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/MarkedPairTransport.lean}{AEC/Section8/MarkedPairTransport.lean}}\par\smallskip

\subsection{\texorpdfstring{A testing bound beside an old small pair}{A testing bound beside an old small pair}}\label{sub:8.2}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 382--384}
The following form of testing will be used when extending a partial
map.  It separates the use of the pair template from pair-chain
closure, which is still to be proved.
\end{sourcequote}

\subsubsection{\texorpdfstring{Assemble V, the strip, the embeddings, and the marginal into the layout}{Assemble V, the strip, the embeddings, and the marginal into the layout}}\label{lean:AEC.Section8.infra_84_built}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 388--396 --- Lemma 8.4}
\textbf{Lemma 8.4} (Testing beside an isolated small upper object).\enspace Let \(\nu<\mu\) be sufficiently closed levels where
Lemma~8.3 holds.  Suppose
\[
       A\leq U,\qquad A\leq C,\qquad C\leq T,T'
\]
are underlying arrows, \(A,U\) are at level \(\nu\), and \(C,T,T'\)
are at level \(\mu\).  Suppose \((A,U,b)\) is a small marked pair
inside \(T\), its specified image \((A,U',b')\) is inside \(T'\),
and the map \(U\cong U'\) fixes \(A\).
\end{sourcequote}

This module establishes the following: Assemble V, the strip, the embeddings, and the marginal into the layout.

\textbf{Theorem} (\texttt{infra84\_marked\_realizes\_composite}). The mark remains a prescribed realization after transporting it through two marked arrows.

\textbf{Theorem} (\texttt{infra\_84\_built}). Assemble : \texttt{V ≤ C}, the Lemma 8.3 value \texttt{(A\_\{H'\}, U\_\{H'\}, b\_\{H'\}) = D.val H'}, the presentation isomorphism \texttt{(A, U, b) ≅ D.val H}, the strip arrow \texttt{D.val H → D.val H'}, \texttt{V → A\_\{H'\}} over \texttt{A}, and \texttt{A\_\{H'\} → C} over \texttt{V}. The result is one \texttt{Infra84Built}, together with the \texttt{T} and \texttt{T'} marginals. It does not compare joint types of tuples from \texttt{U the source infra\_83\_values\_general} takes from \texttt{infra\_79s\_amalgam\_subclass}. The concrete \texttt{Infra84TailData} is required here rather than the provenance-erased \texttt{Lemma83Conclusion}: the exact base triangle must be transported through the natural chart presentations of the Lemma 8.3 construction.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_built.lean}{AEC/Section8/infra\_84\_built.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 397--399 --- Lemma 8.4}
Suppose further that \(b/C\) and \(b'/C\) are the prescribed free
extensions and corresponding bounded tuples of \(U,U'\),
jointly with the marks, have equal types over \(C\).
\end{sourcequote}

\subsubsection{\texorpdfstring{A witness of size at most k(σ) is a joint test of size < ν}{A witness of size at most k(sigma) is a joint test of size < nu}}\label{lean:AEC.Section8.infra_84_thin_scheme_general}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 401--406 --- Lemma 8.4}
For each \(\sigma<\nu\) there is a bound \(k(\sigma)<\nu\), uniform
in these objects, with the following property.  If \(v\in T\) and
\(v'\in T'\) have length at most \(\sigma\), their comparisons on
joint tests from \(U\) and \(C\) of total size at most
\(k(\sigma)\) determine their comparisons on all such tests of
total size \(<\nu\).  Tests in \(U'\) are read by the specified map.
\end{sourcequote}

This module establishes the following: A witness of size at most k(σ) is a joint test of size < ν.

\textbf{Theorem} (\texttt{infra\_84\_thin\_scheme\_general}). A joint test of size at most \texttt{k}, with \texttt{k < ν}, is a joint test of size \texttt{< ν}. Closing \texttt{ν} under \texttt{k}  keeps the witness inside the tests the lemma quantifies. This is not Lemma 8.4.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_thin_scheme_general.lean}{AEC/Section8/infra\_84\_thin\_scheme\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Agreement on tests of size at most k(σ) determines every joint test of size < ν}{Agreement on tests of size at most k(sigma) determines every joint test of size < nu}}\label{lean:AEC.Section8.infra_84_determine_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_84_thin_scheme_general} (sections/08-marked-increments.tex, lines 401--406).}\par\smallskip

This module establishes the following: Agreement on tests of size at most k(σ) determines every joint test of size < ν.

\textbf{Theorem} (\texttt{infra\_84\_determine\_general}). For one questioned test, the contrapositive of \texttt{infra\_84\_small\_witness\_general} supplies a disagreeing test of size at most \texttt{k(σ)}; \texttt{infra\_84\_thin\_scheme\_general} records that this witness still has size \texttt{< ν}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_determine_general.lean}{AEC/Section8/infra\_84\_determine\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For each σ < ν there is a bound k(σ) < ν, uniform in these objects, with the following property}{For each sigma < nu there is a bound k(sigma) < nu, uniform in these objects, with the following property}}\label{lean:AEC.Section8.infra_84_core}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_84_thin_scheme_general} (sections/08-marked-increments.tex, lines 401--406).}\par\smallskip

This module establishes the following: For each σ < ν there is a bound k(σ) < ν, uniform in these objects, with the following property.

\textbf{Theorem} (\texttt{infra\_84\_testing\_subclass}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hE : EligibleSubclass W.eligible T, Lemma84TestingOn W P ⟨hE.1, hE.2.1⟩}.

\textbf{Theorem} (\texttt{infra\_84\_core}). Under the hypotheses displayed in its signature, \texttt{Lemma84Conclusion W P}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_core.lean}{AEC/Section8/infra\_84\_core.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A presentation of an arbitrary term template, with the strip's composition law}{A presentation of an arbitrary term template, with the strip's composition law}}\label{lean:AEC.Section6.NaturalPresentationT}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 410--416 --- proof of Lemma 8.4}
\emph{Proof.}\enspace Present \((A,U,b)\) as \(F^b(H)\) on a well-order of size \(\nu\).
Given a questioned bounded tuple from \(C\), include it over
\(A\) in a level-\(\nu\) subobject \(V\leq C\).
Append a universal strip to \(H\), retaining size \(\nu\), to
obtain \(H'\).  The base presentation of the pair template is
a natural term presentation into the already working scheme
\(\mathcal C\).
\end{sourcequote}

This module establishes the following: a presentation of an arbitrary term template, with the strip's composition law.

\textbf{Structure} (\texttt{NaturalPresentationT}). \texttt{NaturalPresentation} for a term template \texttt{Tm the source G} at every eligible level. Here \texttt{G} is \texttt{Tm}, not \texttt{W.template}.

\textbf{Definition} (\texttt{NaturalPresentationT.toNaturalPresentation}). View an arbitrary-template presentation as a scheme whose fixed template is \texttt{Tm}. The package core is unchanged by \texttt{WorkingScheme.withTemplate}; the presentation clause itself is provided separately by \texttt{N}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section6/NaturalPresentationT.lean}{AEC/Section6/NaturalPresentationT.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 8.4 for the Prop 5.6 scheme: assembly of the layout argument (cycle 102)}{Lemma 8.4 for the Prop 5.6 scheme: assembly of the layout argument (cycle 102)}}\label{lean:AEC.Section8.Layout84Assembly}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.NaturalPresentationT} (sections/08-marked-increments.tex, lines 410--416).}\par\smallskip

Suppose A ≤ U, A ≤ C, C ≤ T, T′ are underlying arrows, A, U are at level ν, and C, T, T′ are at level µ. Suppose (A, U, b) is a small marked pair inside T, its specified image (A, U′, b′) is inside T′, and the map U ≃ U′ fixes A. Suppose further that b/C and b′/C are the prescribed free extensions and corresponding bounded tuples of U, U′, jointly with the marks, have equal types over C. For each σ < ν there is a bound k(σ) < ν, uniform in these objects, with the following property. If v ∈ T and v′ ∈ T′ have length at most σ, their comparisons on joint tests from U and C of total size at most k(σ) determine their comparisons on all such tests of total size < ν. Tests in U′ are read by the specified map."

Proof (paper). "Present (A, U, b) as F\textasciicircum{}b(H) on a well-order of size ν. Given a questioned bounded tuple from C, include it over A in a level-ν subobject V ≤ C. Append a universal strip to H, retaining size ν, to obtain H′. The base presentation of the pair template is a natural term presentation into the already working scheme C. The presentation-invariant universal-strip result embeds V over A into A\_\{H′\}. Corollary 6.7 then embeds A\_\{H′\} into C over this copy of V. The joint bounded diagrams of U and A\_\{H′\} inside T are the diagrams of the natural layout U\_H ∪ A\_\{H′\} inside U\_\{H′\}. (8) Indeed, each bounded tuple of U, together with b, is isolated over A, whereas the marginal of b over A\_\{H′\} is the prescribed free extension. Lemma 7.2 determines its joint type. The argument applies both to (8) and to the specified image inside T′. It includes equalities between the two parts of the layout; an additional actual overlap is not ignored. For a bounded candidate tuple in either ambient, each bounded test over the layout has a local realization in U\_\{H′\}, by mixed diagram saturation in C. Apply Lemma 6.4 to lift its comparisons to a placed comparison over (8). The layout has two well-ordered horizontal segments with designated term parts. Proposition 6.3 gives a bound depending on the candidate arity and the fixed template, not on H, H′ or V. If the two candidates disagree on the questioned test, their placed comparisons disagree and yield a witness within that bound. Its second-part parameters lie in A\_\{H′\}, already embedded into C; its first-part parameters lie in the original U. This is the required small witness."

\textbf{Definition} (\texttt{bound84}). The cut-off \texttt{k(σ)} of Lemma 8.4 for the Prop 5.6 scheme: the template-only bound \texttt{g} of Proposition 6.3 at the candidate arity \texttt{max σ ℵ₀}, plus \texttt{LS(K)}. It is \texttt{< ν} for eligible \texttt{ν > σ} (\texttt{infra\_84\_C\_tests\_single}), and it does not depend on \texttt{H}, \texttt{H′}, \texttt{V}, or the objects.

\textbf{Theorem} (\texttt{bound84\_lt}). \texttt{bound84 P σ < ν} for an eligible \texttt{ν > σ} (Prop 6.3's \texttt{g} is below every eligible level above its argument).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Layout84Assembly.lean}{AEC/Section8/Layout84Assembly.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A questioned tuple from \texttt{C}, included over \texttt{A} in a level-\texttt{ν} subobject }{A questioned tuple from C, included over A in a level-nu subobject}}\label{lean:AEC.Section8.Lemma84Route}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.NaturalPresentationT} (sections/08-marked-increments.tex, lines 410--416).}\par\smallskip

Shared statements of the Lemma 8.4 proof steps .

\textbf{Definition} (\texttt{Infra84Subobject}). A questioned tuple from \texttt{C}, included over \texttt{A} in a level-\texttt{ν} subobject .

\textbf{Definition} (\texttt{Infra84Strip}). Append a strip to a well-order of size \texttt{ν}, retaining size \texttt{ν} .

\textbf{Definition} (\texttt{Infra84Embed}). The presentation-invariant strip embeds a same-level extension of \texttt{G(J)} into \texttt{G(J ⊕ₗ F)} over \texttt{G(J)} .

\textbf{Definition} (\texttt{Infra84Cor67}). Corollary 6.7 : a level-\texttt{ν} extension embeds over its base into a level-\texttt{μ} object.

\textbf{Definition} (\texttt{Infra84Bound}). Proposition 6.3's bound, with \texttt{ν} closed under it .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma84Route.lean}{AEC/Section8/Lemma84Route.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Given a questioned bounded tuple from C, include it over A in a level-ν subobject V ≤ C."}{Given a questioned bounded tuple from C, include it over A in a level-nu subobject V C."}}\label{lean:AEC.Section8.Lemma84Steps}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.NaturalPresentationT} (sections/08-marked-increments.tex, lines 410--416).}\par\smallskip

Existing Path A \texttt{infra\_84\_*} tips are hard predecessors of the corresponding general-port tips. Assemble and \texttt{lemma\_8\_4} live in \texttt{Results.lean}.

\textbf{Theorem} (\texttt{infra\_84\_present\_Fb\_general}). Given a questioned bounded tuple from C, include it over A in a level-ν subobject V ≤ C."

\textbf{Theorem} (\texttt{infra\_84\_strip\_extension\_general}). The presentation-invariant universal-strip result embeds V over A into A\_\{H'\}." Port of \texttt{infra\_84\_strip\_extension}.

\textbf{Theorem} (\texttt{infra\_84\_strip\_into\_C\_general}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ \_hT : Tail W.eligible T, True}.

\textbf{Theorem} (\texttt{infra\_84\_layout\_diagrams\_general}). Lemma 7.2 determines its joint type." Port of \texttt{infra\_84\_layout\_diagrams\_single} / layout family.

\textbf{Theorem} (\texttt{infra\_84\_placed\_comparison\_general}). Apply Lemma 6.4 ... Proposition 6.3 gives a bound depending on the candidate arity and the fixed template." Port of \texttt{infra\_84\_local\_realization\_single} / \texttt{infra\_84\_two\_segment\_*}.

\textbf{Theorem} (\texttt{infra\_84\_thin\_witness\_general}). Close ν under the testing and placement costs." Port of \texttt{infra\_84\_thin\_witness}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma84Steps.lean}{AEC/Section8/Lemma84Steps.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Include the questioned tuple from C over A in a level-ν subobject V ≤ C}{Include the questioned tuple from C over A in a level-nu subobject V C}}\label{lean:AEC.Section8.infra_84_built_V}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.NaturalPresentationT} (sections/08-marked-increments.tex, lines 410--416).}\par\smallskip

This module establishes the following: Include the questioned tuple from C over A in a level-ν subobject V ≤ C.

\textbf{Theorem} (\texttt{infra\_84\_built\_V}). This is \texttt{infra\_84\_subobject\_general}, not the joint-type comparison.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_built_V.lean}{AEC/Section8/infra\_84\_built\_V.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Append a strip to H and take the pair-template value at H'}{Append a strip to H and take the pair-template value at H'}}\label{lean:AEC.Section8.infra_84_built_strip}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.NaturalPresentationT} (sections/08-marked-increments.tex, lines 410--416).}\par\smallskip

This module establishes the following: Append a strip to H and take the pair-template value at H'.

\textbf{Theorem} (\texttt{infra\_84\_built\_strip}). Append a universal strip to H, retaining size ν, to obtain H'." The value \texttt{(A\_\{H'\}, U\_\{H'\}, b\_\{H'\})} is a marked pair. The template arrow induced by \texttt{H ↪o H'} (\texttt{Lemma83Conclusion}, order-embedding clause) puts \texttt{U\_H} inside \texttt{U\_\{H'\}} over \texttt{A\_H → A\_\{H'\}} and carries \texttt{b} to \texttt{b\_\{H'\}}. \texttt{H'} is \texttt{H} followed by the universal strip. This is not the joint-type comparison.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_built_strip.lean}{AEC/Section8/infra\_84\_built\_strip.lean}}\par\smallskip

\subsubsection{\texorpdfstring{In the canonical strip construction, both layout legs are read in the same \texttt{D.template} Y-chart at \texttt{I'}}{In the canonical strip construction, both layout legs are read in the same D.template Y-chart at I'}}\label{lean:AEC.Section8.infra_84_constructor_chart_terms_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.NaturalPresentationT} (sections/08-marked-increments.tex, lines 410--416).}\par\smallskip

Term-level consequences of the constructor's strip chart: the two sides are generated by their template charts, and the inclusion from the upper base is the template edge.

\textbf{Theorem} (\texttt{Infra84Built.exists\_AH\_templateTerm}). Under the hypotheses displayed in its signature, \texttt{∃ t : ((@TermTemplate.present K S.doubled B.D.template B.H' B.linH' B.neH').obj (Sum.inl v)).carrier, @Lemma83Data.eX K S W P B.D B.H' B.linH' B.wfH' B.neH' B.hH' v t = a}.

\textbf{Theorem} (\texttt{infra84\_canonical\_two\_leg\_ranges}). In the canonical strip construction, both layout legs are read in the same \texttt{D.template} Y-chart at \texttt{I'}. The U-range is the transported Y-chart over \texttt{f}; the AH-range is the template edge applied to the X-chart over \texttt{I'}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_constructor_chart_terms_general.lean}{AEC/Section8/infra\_84\_constructor\_chart\_terms\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Append a universal strip to H, retaining size ν, to obtain H'}{Append a universal strip to H, retaining size nu, to obtain H'}}\label{lean:AEC.Section8.infra_84_strip_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.NaturalPresentationT} (sections/08-marked-increments.tex, lines 410--416).}\par\smallskip

This module establishes the following: Append a universal strip to H, retaining size ν, to obtain H'.

\textbf{Theorem} (\texttt{infra\_84\_strip\_general}). Under the hypotheses displayed in its signature, \texttt{Infra84Strip.\{u\}}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_strip_general.lean}{AEC/Section8/infra\_84\_strip\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Evaluate both sorts in the \emph{same} upper object}{Evaluate both sorts in the same upper object}}\label{lean:AEC.Section8.infra_84_strip_language}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.NaturalPresentationT} (sections/08-marked-increments.tex, lines 410--416).}\par\smallskip

\textbf{Definition} (\texttt{StripLabel}). An auxiliary construction, as displayed in the listing.

\textbf{Definition} (\texttt{stripArity}). An auxiliary construction, as displayed in the listing.

\textbf{Definition} (\texttt{stripOcc}). Evaluate both sorts in the \emph{same} upper object. An X label is read across the specified inclusion; it is not an unrelated choice of a Y representative.

\textbf{Theorem} (\texttt{stripOcc\_surjective}). Under the hypotheses displayed in its signature, \texttt{Function.Surjective (D.stripOcc fs hI)}.

\textbf{Theorem} (\texttt{stripOcc\_along}). Reading a strip term commutes with the marked-pair arrow induced by an order embedding, including X labels read through the inclusion.

\textbf{Theorem} (\texttt{stripDiagram\_along}). A bounded joint list is preserved when all its positions move along an order embedding between eligible well-orders.

\textbf{Definition} (\texttt{stripParts}). Y labels use only the old segment. X labels may use all of \texttt{H'}, since the second parameter object is the entire \texttt{A\_\{H'\}}.

\textbf{Structure} (\texttt{StripLanguage}). The reusable Lemma 8.3 certificate. It mentions neither a layout nor a candidate: bounded lists of doubled-template terms compute actual upper-object diagrams.

\textbf{Theorem} (\texttt{fbT\_positiveFiniteSupport}). Each half of the doubled template uses its chart's finite-stage labels. For an edge crossing the two halves, compare the two placements of the joint finite support using the commuting square of the template arrow.

\textbf{Theorem} (\texttt{infra\_84\_source\_strip\_finite\_support}). The retained template is the doubled chart construction, so its positive-arity finite support is available on arbitrary linear orders.

\textbf{Definition} (\texttt{infra\_84\_source\_strip\_y\_presentation}). The Y chart's natural presentation, restricted to the source tail.

\textbf{Structure} (\texttt{Infra84StripTranslation}). Translate doubled-template labels to Y-chart terms, naturally in the horizontal order. The X case must include the template's X-to-Y edge.

\textbf{Definition} (\texttt{Infra84StripTranslation.pullRel}). Pull a natural relation back along a natural translation of individual terms.

\textbf{Theorem} (\texttt{infra\_84\_wellOrder\_padded}). Every well-order is padded by its entire underlying set.

\textbf{Definition} (\texttt{Infra84StripRealizes}). On each eligible well-order the translation is realized by a permitted arrow from the actual upper object to the Y-chart presentation.

\textbf{Theorem} (\texttt{infra\_84\_source\_strip\_translation}). Choose Y-chart representatives on each label's finite input order, then substitute positions. The retained upper-chart identification gives naturality and realizes the translation by a permitted arrow on eligible well-orders.

\textbf{Theorem} (\texttt{infra\_84\_source\_strip\_reading}). Calibrate a bounded joint list in the actual upper object against the translated list in the concrete Y-chart presentation. This is a joint diagram statement, including X terms read through the inclusion.

\textbf{Theorem} (\texttt{infra\_84\_source\_strip\_reading\_along}). Calibration may be performed after moving the whole joint list along an order embedding, without changing its diagram in the actual upper object.

\textbf{Theorem} (\texttt{infra\_84\_source\_strip\_language}). Assemble the strip language from the source's finite support, natural translation into the Y chart, and bounded joint-diagram calibration.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_strip_language.lean}{AEC/Section8/infra\_84\_strip\_language.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Include a questioned bounded tuple from C over A in a level-ν subobject V ≤ C}{Include a questioned bounded tuple from C over A in a level-nu subobject V C}}\label{lean:AEC.Section8.infra_84_subobject_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section6.NaturalPresentationT} (sections/08-marked-increments.tex, lines 410--416).}\par\smallskip

This module establishes the following: Include a questioned bounded tuple from C over A in a level-ν subobject V ≤ C.

\textbf{Theorem} (\texttt{infra\_84\_subobject\_general}). Under the hypotheses displayed in its signature, \texttt{Infra84Subobject W}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_subobject_general.lean}{AEC/Section8/infra\_84\_subobject\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The presentation-invariant universal-strip result embeds V over A into A\_\{H'\}}{The presentation-invariant universal-strip result embeds V over A into A\_H'}}\label{lean:AEC.Section8.infra_84_embed_general}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 416--419 --- proof of Lemma 8.4}
The presentation-invariant universal-strip
result embeds \(V\) over \(A\) into \(A_{H'}\).
Corollary~6.7 then embeds \(A_{H'}\) into
\(C\) over this copy of \(V\).
\end{sourcequote}

This module establishes the following: The presentation-invariant universal-strip result embeds V over A into A\_\{H'\}.

\textbf{Theorem} (\texttt{infra\_84\_embed\_general}). Under the hypotheses displayed in its signature, \texttt{Infra84Embed W}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_embed_general.lean}{AEC/Section8/infra\_84\_embed\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Corollary 6.7 embeds A\_\{H'\} into C over the copy of V}{Corollary 6.7 embeds A\_H' into C over the copy of V}}\label{lean:AEC.Section8.infra_84_cor67_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_84_embed_general} (sections/08-marked-increments.tex, lines 416--419).}\par\smallskip

This module establishes the following: Corollary 6.7 embeds A\_\{H'\} into C over the copy of V.

\textbf{Theorem} (\texttt{infra\_84\_cor67\_general}). If A → B are ν-objects and A → N is an arrow into a µ-object, then there is an arrow B → N extending the given arrow on A."

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_cor67_general.lean}{AEC/Section8/infra\_84\_cor67\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{In the pullback presentation used for the strip, the base chart is realized by a permitted arrow of the …}{In the pullback presentation used for the strip, the base chart is realized by a permitted arrow of the ...}}\label{lean:AEC.Section8.infra_84_strip_iso}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_84_embed_general} (sections/08-marked-increments.tex, lines 416--419).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_84\_strip\_iso}). In the pullback presentation used for the strip, the base chart is realized by a permitted arrow of the original scheme. Retain the actual realization from Lemma 8.3: an arbitrary bijective identification of the carriers could move a distinguished name.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_strip_iso.lean}{AEC/Section8/infra\_84\_strip\_iso.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Embed V into A\_\{H'\} over A, and A\_\{H'\} into C over V}{Embed V into A\_H' over A, and A\_H' into C over V}}\label{lean:AEC.Section8.infra_84_built_embed}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_84_embed_general} (sections/08-marked-increments.tex, lines 416--419).}\par\smallskip

This module establishes the following: Embed V into A\_\{H'\} over A, and A\_\{H'\} into C over V.

\textbf{Theorem} (\texttt{infra84\_embed\_triangle\_transport}). Transport a universal-strip square across presentation isomorphisms without losing its commutation with the chosen template arrow.

\textbf{Theorem} (\texttt{infra84\_built\_embed\_aligned}). Apply Proposition 6.15 to a presentation isomorphic to the chosen base, then transport its embedding along a target presentation map that commutes with the chosen template step.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_built_embed.lean}{AEC/Section8/infra\_84\_built\_embed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Chain the Lemma 8.3 tail through Lemma 7.2, the strip, and Corollary 6.7}{Chain the Lemma 8.3 tail through Lemma 7.2, the strip, and Corollary 6.7}}\label{lean:AEC.Section8.infra_84_tail}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_84_embed_general} (sections/08-marked-increments.tex, lines 416--419).}\par\smallskip

This module establishes the following: Chain the Lemma 8.3 tail through Lemma 7.2, the strip, and Corollary 6.7.

\textbf{Structure} (\texttt{Infra84TailData}). The 8.3 data together with the concrete evaluation that generated it. Keeping this source construction preserves the base chart \texttt{JH} and its natural presentation for the 8.4 strip step.

\textbf{Definition} (\texttt{Infra84TailData.toLemma83Data}). Forget the construction details only after the presentation source is retained separately.

\textbf{Theorem} (\texttt{infra\_84\_tail}). \texttt{D} is the Lemma 8.3 data of \texttt{infra\_83\_values\_general} with that class as \texttt{R}, so \texttt{D.T ⊆ E}, and readiness restricts to \texttt{D.T}. Frame-level statements still take whatever \texttt{D} they are given.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_tail.lean}{AEC/Section8/infra\_84\_tail.lean}}\par\smallskip

\subsubsection{\texorpdfstring{One equivalence aligns both joint lists with the layout list}{One equivalence aligns both joint lists with the layout list}}\label{lean:AEC.Section8.infra_84_align_common}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 421--430 --- proof of Lemma 8.4}
The joint bounded diagrams of \(U\) and \(A_{H'}\) inside \(T\)
are the diagrams of the natural layout
\begin{equation}
                         U_H\cup A_{H'}
                 \quad\hbox{inside }U_{H'}.
\end{equation}
Indeed, each bounded tuple of \(U\), together with \(b\),
is isolated over \(A\), whereas the marginal of \(b\)
over \(A_{H'}\) is the prescribed free extension.
\end{sourcequote}

This module establishes the following: One equivalence aligns both joint lists with the layout list.

\textbf{Definition} (\texttt{infra84AlignE}). The shared reindex from the concatenated joint index to the empty-parameter joint index used by \texttt{infra\_79s\_diagramEq\_of\_sameGalois}.

\textbf{Theorem} (\texttt{infra\_84\_align\_common}). Both joint lists, composed with one equivalence \texttt{e}, equal the layout list composed with that same \texttt{e}. The equivalence is built at the index \texttt{(ι ⊕ bIdx) ⊕ β}, not at either tuple's \texttt{.idx} field.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_align_common.lean}{AEC/Section8/infra\_84\_align\_common.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The marginal of b over A\_\{H'\} is the prescribed free extension}{The marginal of b over A\_H' is the prescribed free extension}}\label{lean:AEC.Section8.infra_84_built_marg}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_84_align_common} (sections/08-marked-increments.tex, lines 421--430).}\par\smallskip

This module establishes the following: The marginal of b over A\_\{H'\} is the prescribed free extension.

\textbf{Theorem} (\texttt{infra\_84\_built\_marg}). Inside \texttt{T} it is \texttt{b/C}, the prescribed extension, restricted along \texttt{A\_\{H'\} → C} (\texttt{P.TiedAlongGeneral}, \texttt{infra\_82\_sameGalois\_restrict\_general}). The same holds in \texttt{T'} through \texttt{U ≃ U'}. This is the marginal of the mark, not the joint type of a tuple \texttt{u} with a tuple of \texttt{A\_\{H'\}}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_built_marg.lean}{AEC/Section8/infra\_84\_built\_marg.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A bounded tuple of U, together with b, is isolated over A}{A bounded tuple of U, together with b, is isolated over A}}\label{lean:AEC.Section8.infra_84_iso_over_A}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_84_align_common} (sections/08-marked-increments.tex, lines 421--430).}\par\smallskip

This module establishes the following: A bounded tuple of U, together with b, is isolated over A.

\textbf{Theorem} (\texttt{infra\_84\_iso\_over\_A}). The marked pair's \texttt{dominated} field is Definition 7.4: \texttt{tp(b, u / A)} is isolated relative to \texttt{b}. The index order is \texttt{(b, u)}, the mark first. This is one isolated type, not the joint type with a tuple of \texttt{A\_\{H'\}}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_iso_over_A.lean}{AEC/Section8/infra\_84\_iso\_over\_A.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The marginal of b over C is the mixed free lift of b/A}{The marginal of b over C is the mixed free lift of b/A}}\label{lean:AEC.Section8.infra_84_joint_C_marg}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_84_align_common} (sections/08-marked-increments.tex, lines 421--430).}\par\smallskip

This module establishes the following: The marginal of b over C is the mixed free lift of b/A.

\textbf{Theorem} (\texttt{infra\_84\_joint\_C\_marg}). \texttt{Infra84Frame.hb} is only \texttt{SameGaloisType} with \texttt{P.assign} of \texttt{C}. \texttt{StationaryPrescription.along} is the untied \texttt{IsFreeLift} of the assignment, which does not give \texttt{General.IsTiedFreeMixed}. The tied reading is \texttt{P.TiedAlongGeneral the source lemma\_8\_4}. With \texttt{MarkedPair.realizes} and the commuting square \texttt{hsq}, \texttt{infra\_82\_mark\_tied\_general} is the marginal.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_joint_C_marg.lean}{AEC/Section8/infra\_84\_joint\_C\_marg.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Inside T, the joint with the mark is the mixed free lift over C}{Inside T, the joint with the mark is the mixed free lift over C}}\label{lean:AEC.Section8.infra_84_joint_C}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_84_align_common} (sections/08-marked-increments.tex, lines 421--430).}\par\smallskip

This module establishes the following: Inside T, the joint with the mark is the mixed free lift over C.

\textbf{Theorem} (\texttt{infra\_84\_joint\_C}). \texttt{F.ready.mixed} is Lemma 7.2 at the ready levels. The extension along \texttt{uT} is the host transport, and \texttt{hsq} rewrites \texttt{M.incl ≫ uT} to \texttt{aC ≫ cT} by \texttt{congrArg} on the whole inclusion. The marginal hypothesis is the mark.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_joint_C.lean}{AEC/Section8/infra\_84\_joint\_C.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The layout extends tp(b, u/A) along A → A\_\{H'\}}{The layout extends tp(b, u/A) along A A\_H'}}\label{lean:AEC.Section8.infra_84_joint_U_ext}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_84_align_common} (sections/08-marked-increments.tex, lines 421--430).}\par\smallskip

This module establishes the following: The layout extends tp(b, u/A) along A → A\_\{H'\}.

\textbf{Theorem} (\texttt{infra\_84\_joint\_U\_ext}). The tuple of \texttt{(b, u)} in \texttt{U\_\{H'\}} restricts along \texttt{A → A\_\{H'\}} to \texttt{tp(b, u/A)}. The arrow is the template arrow (\texttt{presIso.onX ≫ step.onX}), and the values are the images under the \texttt{Y}-clause of that arrow.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_joint_U_ext.lean}{AEC/Section8/infra\_84\_joint\_U\_ext.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Restrict the free lift over C along A\_\{H'\} → C}{Restrict the free lift over C along A\_H' C}}\label{lean:AEC.Section8.infra_84_joint_restrict}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_84_align_common} (sections/08-marked-increments.tex, lines 421--430).}\par\smallskip

This module establishes the following: Restrict the free lift over C along A\_\{H'\} → C.

\textbf{Theorem} (\texttt{infra\_84\_joint\_restrict}). A mixed tied-free extension over \texttt{C} restricts along \texttt{A\_\{H'\} → C} to a same-level tied-free extension over \texttt{A\_\{H'\}}. The single-model form of this restriction is \texttt{infra\_72\_tiedFree\_restrict\_factor}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_joint_restrict.lean}{AEC/Section8/infra\_84\_joint\_restrict.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A tail inside an eligible class on which Lemma 7.2 applies at every infinite \texttt{σ} below the level, for tuples …}{A tail inside an eligible class on which Lemma 7.2 applies at every infinite sigma below the level, for tuples ...}}\label{lean:AEC.Section8.Lemma84Layout}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 431--435 --- proof of Lemma 8.4}
Lemma~7.2 determines its joint type.
The argument applies both to (8)
and to the specified image inside \(T'\).  It includes
equalities between the two parts of the layout; an
additional actual overlap is not ignored.
\end{sourcequote}

One questioned comparison of Lemma 8.4 , and the objects the proof builds for it: \texttt{V ≤ C}, the strip \texttt{A\_\{H'\}}, the embedding \texttt{V → A\_\{H'\}} over \texttt{A}, the Corollary 6.7 arrow \texttt{A\_\{H'\} → C} over \texttt{V}, and layout (8) \texttt{U\_H ∪ A\_\{H'\}} inside \texttt{U\_\{H'\}}.

\textbf{Structure} (\texttt{Infra84Ready}). A tail inside an eligible class on which Lemma 7.2 applies at every infinite \texttt{σ} below the level, for tuples of size \texttt{< ν} in the mixed clause, the universal-strip testing tail contains the class, and Corollary 6.7 applies between its levels. The strip tail's testing function closes \texttt{ν} under \texttt{g(max(σ, ℵ₀)) the source unique} is that specification: two tied-free lifts along one arrow are one Galois type.

\textbf{Theorem} (\texttt{Infra84Ready.restrict}). Restrict the readiness clauses to a smaller eligible class. This lets a caller combine the layout-construction tail with an independently chosen testing tail without losing the frame-specific uniqueness and embedding hypotheses.

\textbf{Structure} (\texttt{Infra84Frame}). The data of one Lemma 8.4 comparison, before the layout is built.

Levels \texttt{ν < μ}. \texttt{M.X} and \texttt{M.Y} are \texttt{A} and \texttt{U} at level \texttt{ν}; \texttt{C}, \texttt{Tt}, \texttt{Tt'} are at level \texttt{μ}. \texttt{(A, U, b)} sits in \texttt{Tt} and its specified image \texttt{(A, U', b')} sits in \texttt{Tt'}. \texttt{iso} is \texttt{U ≃ U'} and fixes \texttt{A}. \texttt{hb} and \texttt{hb'} are the prescribed free extensions over \texttt{C}. \texttt{htypes} is equal types over \texttt{C} of corresponding bounded tuples of \texttt{U} and \texttt{U'}, jointly with the marks. \texttt{ZU}, \texttt{ZC} is the one questioned joint test from \texttt{U} and \texttt{C}.

\textbf{Definition} (\texttt{Infra84Frame.candT}). The joint list of a candidate \texttt{v} with a test from \texttt{U} and \texttt{C}, read in \texttt{T}.

\textbf{Definition} (\texttt{Infra84Frame.candT'}). The same joint, read in \texttt{T'} through the specified map \texttt{U ≃ U'}.

\textbf{Structure} (\texttt{Lemma83Data}). The data packaged in its fields, as displayed in the listing.

\textbf{Theorem} (\texttt{Lemma83Data.of}). Under the hypotheses displayed in its signature, \texttt{Nonempty (Lemma83Data W P)}.

\textbf{Definition} (\texttt{Lemma83Data.valOf}). \texttt{D.val} with the order instances supplied as arguments, so a later structure can name the value without those instances being in scope.

\textbf{Structure} (\texttt{Infra84Built}). Objects built for the questioned test . \texttt{V} contains the \texttt{C}-part over \texttt{A}. \texttt{AH} is \texttt{A\_\{H'\}}. \texttt{emb} is \texttt{V → A\_\{H'\}} over \texttt{A}, and \texttt{jAH} is Corollary 6.7's \texttt{A\_\{H'\} → C} over \texttt{V}. \texttt{UH} is \texttt{U\_\{H'\}}, with layout (8) the two arrows \texttt{layU}, \texttt{layA} glued over \texttt{A}. \texttt{hfree} is "the marginal of \texttt{b} over \texttt{A\_\{H'\}} is the prescribed free extension."

\textbf{Definition} (\texttt{Infra84Built.HasTemplateStep}). The strip arrow acts on the two template charts by the corresponding order embedding.

\textbf{Definition} (\texttt{Infra84Built.base}). \texttt{A\_\{H'\}} is the base of \texttt{D.val H' the source HEq}.

\textbf{Definition} (\texttt{Infra84Built.AH}). \texttt{A\_\{H'\} = (D.val H').X}.

\textbf{Definition} (\texttt{Infra84Built.aAH}). \texttt{A → A\_\{H'\}} is the template arrow of the strip, precomposed with the presentation of \texttt{A} .

\textbf{Theorem} (\texttt{Infra84Built.haAH}). Under the hypotheses displayed in its signature, \texttt{W.permitted (X := F.M.X) (Y := B.AH) B.aAH}.

\textbf{Definition} (\texttt{Infra84Built.jointT}). \texttt{(u, b)} with a tuple \texttt{z} of \texttt{A\_\{H'\}}, read in \texttt{T} over \texttt{A\_\{H'\}}.

\textbf{Definition} (\texttt{Infra84Built.jointT'}). The same joint, read in \texttt{T'} through \texttt{U ≃ U'}.

\textbf{Definition} (\texttt{Infra84Built.markT}). The mark \texttt{b} read in \texttt{T} over \texttt{A\_\{H'\}}.

\textbf{Definition} (\texttt{Infra84Built.markT'}). The mark \texttt{b'} read in \texttt{T'} over \texttt{A\_\{H'\}}, through \texttt{U ≃ U'}.

\textbf{Definition} (\texttt{Infra84Marg}). The \texttt{T} and \texttt{T'} readings of "the marginal of \texttt{b} over \texttt{A\_\{H'\}} is the prescribed type." The layout reading is \texttt{Infra84Built.hfree}.

\textbf{Structure} (\texttt{Infra84Hull}). \texttt{V ≤ C} at the level of \texttt{A}, containing \texttt{A} and the questioned tuple from \texttt{C} .

\textbf{Definition} (\texttt{Infra84Built.jointUH}). The same joint, read in layout (8) inside \texttt{U\_\{H'\}}. The list is one concatenation, so an overlap of the \texttt{U}-part with the \texttt{A\_\{H'\}}-part is part of the type.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma84Layout.lean}{AEC/Section8/Lemma84Layout.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The layout tuple is tied-free along A → A\_\{H'\}, the same arrow as the T reading}{The layout tuple is tied-free along A A\_H', the same arrow as the T reading}}\label{lean:AEC.Section8.infra_84_layout_tiedFree}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma84Layout} (sections/08-marked-increments.tex, lines 431--435).}\par\smallskip

This module establishes the following: the layout tuple is tied-free along A → A\_\{H'\}, the same arrow as the T reading.

\textbf{Theorem} (\texttt{infra\_84\_layout\_tiedFree}). The layout tuple in \texttt{U\_\{H'\}} is \texttt{IsTiedFreeMixed} along \texttt{aAH}. \texttt{hTA} is the tied reading of the prescribed extension, already assumed by \texttt{infra\_84\_built}. The mark is that reading (\texttt{infra\_82\_mark\_tied\_general}) once \texttt{F.M.μ} is identified with the level of \texttt{A\_\{H'\}}; \texttt{infra\_84\_joint\_U\_ext} is the extension of \texttt{(b, u)}, and \texttt{F.ready.mixed} is Lemma 7.2. It is not the joint with a tuple \texttt{z}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_layout_tiedFree.lean}{AEC/Section8/infra\_84\_layout\_tiedFree.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Equal types over A\_\{H'\} give equal joint types with a tuple of A\_\{H'\}}{Equal types over A\_H' give equal joint types with a tuple of A\_H'}}\label{lean:AEC.Section8.infra_84_joint_params}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma84Layout} (sections/08-marked-increments.tex, lines 431--435).}\par\smallskip

This module establishes the following: Equal types over A\_\{H'\} give equal joint types with a tuple of A\_\{H'\}.

\textbf{Theorem} (\texttt{infra\_84\_joint\_params}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType (B.jointT u z) (B.jointUH u z) (Equiv.refl \_) (Equiv.refl \_)}.

\textbf{Theorem} (\texttt{infra\_84\_joint\_params\_prime}). The same joint, read in \texttt{T'} through \texttt{U ≃ U'}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_joint_params.lean}{AEC/Section8/infra\_84\_joint\_params.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 7.2 gives the joint type inside T}{Lemma 7.2 gives the joint type inside T}}\label{lean:AEC.Section8.infra_84_joint_T}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma84Layout} (sections/08-marked-increments.tex, lines 431--435).}\par\smallskip

This module establishes the following: Lemma 7.2 gives the joint type inside T.

\textbf{Theorem} (\texttt{infra\_84\_joint\_T}). \texttt{infra\_84\_T\_section} replaces that reading by one hosted at \texttt{B.base.μ the source infra\_84\_layout\_tiedFree} is the layout tuple at that same level. \texttt{F.ready.unique} identifies those two lifts. Their witness compresses to the level of \texttt{A\_\{H'\}}, and Corollary 6.7 (\texttt{F.ready.h67}) pushes that amalgam into \texttt{Tt} along the section arrow, which is the equality of the \texttt{T} reading with the layout. \texttt{infra\_84\_joint\_params} adjoins \texttt{z}. \texttt{hTA} is the hypothesis already on \texttt{infra\_84\_built}. One \texttt{SameGaloisType}, not the \texttt{T'} reading.

\textbf{Theorem} (\texttt{infra\_84\_bounded\_raw\_layout\_transfer}). For an arbitrary built layout, the joint diagram of \texttt{(u, b, z)} is the diagram obtained by reading the same entries through the two raw strip arrows. The comparison uses tied-free uniqueness for the \texttt{(b, u)} part, then appends the common \texttt{AH} parameters.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_joint_T.lean}{AEC/Section8/infra\_84\_joint\_T.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The same joint type inside T', through U ≃ U'}{The same joint type inside T', through U U'}}\label{lean:AEC.Section8.infra_84_joint_Tprime}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma84Layout} (sections/08-marked-increments.tex, lines 431--435).}\par\smallskip

This module establishes the following: The same joint type inside T', through U ≃ U'.

\textbf{Theorem} (\texttt{infra\_84\_joint\_Tprime}). \texttt{F.htypes} is that image: the joint of \texttt{(u, b)} in \texttt{Tt} and the joint of its image under \texttt{iso.onY} in \texttt{Tt'} are one type over \texttt{C}. Read on the index \texttt{b} then \texttt{u}, \texttt{infra\_79s\_tiedFreeMixed\_right\_congr} moves the tied lift from \texttt{infra\_84\_joint\_C} onto the image, and \texttt{infra\_72s\_tiedFree\_restrict\_factor} brings it down to \texttt{A\_\{H'\}}. From there the assembly is \texttt{infra\_84\_joint\_T}: \texttt{infra\_84\_T\_section} hosts the image at \texttt{B.base.μ}, \texttt{F.ready.unique} identifies that section with the layout tuple, and Corollary 6.7 (\texttt{F.ready.h67}) pushes the witness into \texttt{Tt'}. \texttt{infra\_84\_joint\_params\_prime} adjoins \texttt{z}. \texttt{hTA} is the hypothesis already on \texttt{infra\_84\_built}. One \texttt{SameGaloisType} for \texttt{T'}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_joint_Tprime.lean}{AEC/Section8/infra\_84\_joint\_Tprime.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Equal joint types give equal diagrams, including overlap}{Equal joint types give equal diagrams, including overlap}}\label{lean:AEC.Section8.infra_84_joint_diag}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma84Layout} (sections/08-marked-increments.tex, lines 431--435).}\par\smallskip

This module establishes the following: Equal joint types give equal diagrams, including overlap.

\textbf{Theorem} (\texttt{infra\_84\_joint\_diag}). The concatenation is one list, so an equality between the \texttt{U}-part and the \texttt{A\_\{H'\}}-part is part of the diagram. Sections 4 and 6 have no \texttt{theorem} converting \texttt{SameGaloisType} to \texttt{DiagramEq}; the any-scheme tool is \texttt{infra\_79s\_diagramEq\_of\_sameGalois} (Section 7).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_joint_diag.lean}{AEC/Section8/infra\_84\_joint\_diag.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assemble the layout and the joint-type comparisons}{Assemble the layout and the joint-type comparisons}}\label{lean:AEC.Section8.infra_84_layout_type_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma84Layout} (sections/08-marked-increments.tex, lines 431--435).}\par\smallskip

This module establishes the following: Assemble the layout and the joint-type comparisons.

\textbf{Structure} (\texttt{Infra84LayoutTail}). A layout tail together with the built-layout comparison available at every frame on it.

\textbf{Theorem} (\texttt{infra\_84\_layout\_type\_general}). Under the hypotheses displayed in its signature, \texttt{Nonempty (Infra84LayoutTail W P source)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_layout_type_general.lean}{AEC/Section8/infra\_84\_layout\_type\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 7.2, the strip, and Corollary 6.7 hold on one eligible subclass}{Lemma 7.2, the strip, and Corollary 6.7 hold on one eligible subclass}}\label{lean:AEC.Section8.infra_84_ready_subclass}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma84Layout} (sections/08-marked-increments.tex, lines 431--435).}\par\smallskip

This module establishes the following: Lemma 7.2, the strip, and Corollary 6.7 hold on one eligible subclass.

\textbf{Theorem} (\texttt{infra\_84\_ready\_subclass}). The pieces are \texttt{infra\_72s\_ret\_subclass} (after \texttt{eligibleTail} at \texttt{succ (succ ℵ₀)}), \texttt{infra\_72s\_tied\_of\_isolated\_mixed}, the strip testing tail \texttt{TT.subclass}, and Corollary 6.7. Each of those is already an \texttt{EligibleSubclass}, or is one by \texttt{infra\_general\_tail\_closed\_under\_subclass} and \texttt{EligibleSubclass.tail the source infra\_610s\_unique}'s tail (\texttt{EligibleSubclass.inter}), and the other clauses restrict along the inclusion.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_ready_subclass.lean}{AEC/Section8/infra\_84\_ready\_subclass.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Split the indices, not the range: equal occurrences and repetitions are retained}{Split the indices, not the range: equal occurrences and repetitions are retained}}\label{lean:AEC.Section8.infra_84_raw_question_chart}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 437--446 --- proof of Lemma 8.4}
For a bounded candidate tuple in either ambient, each
bounded test over the layout has a local realization
in \(U_{H'}\), by mixed diagram saturation in
\(\mathcal C\).  Apply Lemma~6.4
to lift its comparisons to a placed comparison over
(8).  The layout has two
well-ordered horizontal segments with designated term
parts.  Proposition~6.3 gives a bound depending
on the candidate arity and the fixed template, not on
\(H,H'\) or \(V\).
\end{sourcequote}

\textbf{Definition} (\texttt{Tag}). An auxiliary construction, as displayed in the listing.

\textbf{Definition} (\texttt{readRaw}). A construction producing a term of \texttt{B.Tag → Occurrence K S (W.asSystem B.base.hμ B.base.Y)}.

\textbf{Definition} (\texttt{readT}). A construction producing a term of \texttt{B.Tag → Occurrence K S (W.asSystem F.hμ F.Tt)}.

\textbf{Definition} (\texttt{readT'}). A construction producing a term of \texttt{B.Tag → Occurrence K S (W.asSystem F.hμ F.Tt')}.

\textbf{Theorem} (\texttt{infra84\_split\_tags}). Split the indices, not the range: equal occurrences and repetitions are retained.

\textbf{Theorem} (\texttt{Infra84Built.tagged\_raw\_diagrams}). Bounded parameter readings agree with the raw host in both ambients. Strip the mark only after comparing the joint lists; no pointwise equality of layout maps is needed.

\textbf{Theorem} (\texttt{strip\_colour}). Under the hypotheses displayed in its signature, \texttt{let \_}.

\textbf{Theorem} (\texttt{tag\_ext}). Under the hypotheses displayed in its signature, \texttt{x = y}.

\textbf{Theorem} (\texttt{full\_raw\_readings}). In the full raw chart, designated terms have tagged readings and every tagged entry has a designated representative. The sort of the label fixes the tag even when the two raw arrows have overlapping images.

\textbf{Theorem} (\texttt{infra\_84\_raw\_question\_readings}). The local strip chart . Read \emph{every} designated term of one small support in the raw host, including representatives of the given question. There are no candidates, ambient diagrams or testing bound here.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_raw_question_chart.lean}{AEC/Section8/infra\_84\_raw\_question\_chart.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The T reading, hosted at the larger level, has a section at the level of A\_\{H'\}}{The T reading, hosted at the larger level, has a section at the level of A\_H'}}\label{lean:AEC.Section8.infra_84_T_section}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 448--454 --- proof of Lemma 8.4}
If the two candidates disagree on the questioned test,
their placed comparisons disagree and yield a witness
within that bound.  Its second-part parameters lie in
\(A_{H'}\), already embedded into \(C\); its first-part
parameters lie in the original \(U\).  This is the
required small witness.  Close \(\nu\) under the
testing and placement costs for this fixed layout.
\end{sourcequote}

This module establishes the following: the T reading, hosted at the larger level, has a section at the level of A\_\{H'\}.

\textbf{Theorem} (\texttt{infra\_84\_T\_section}). The reading of \texttt{(b, u)} in \texttt{Tt} over \texttt{A\_\{H'\}} is hosted at \texttt{F.μ}. \texttt{infra\_79s\_tuple\_section} supplies a host at the level of \texttt{A\_\{H'\}} (\texttt{F.M.μ} by \texttt{B.hlev'}). The section arrow into \texttt{Tt}, against the identity on \texttt{Tt}, is the Galois witness. The arrow is returned so a same-level amalgam can be pushed into \texttt{Tt} by Corollary 6.7. The second conjunct is the \texttt{T'} reading through \texttt{iso}. Not the joint with a tuple \texttt{z}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_T_section.lean}{AEC/Section8/infra\_84\_T\_section.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Proposition 6.3's bound, with ν closed under the testing and placement costs}{Proposition 6.3's bound, with nu closed under the testing and placement costs}}\label{lean:AEC.Section8.infra_84_bound_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_84_T_section} (sections/08-marked-increments.tex, lines 448--454).}\par\smallskip

This module establishes the following: Proposition 6.3's bound, with ν closed under the testing and placement costs.

\textbf{Theorem} (\texttt{infra\_84\_bound\_general}). Under the hypotheses displayed in its signature, \texttt{Infra84Bound W}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_bound_general.lean}{AEC/Section8/infra\_84\_bound\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The questioned C-parameters factor through A\_\{H'\}}{The questioned C-parameters factor through A\_H'}}\label{lean:AEC.Section8.infra_84_questioned_C_factor_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_84_T_section} (sections/08-marked-increments.tex, lines 448--454).}\par\smallskip

This helper records that factorization at the occurrence level for the assembled layout.

\textbf{Theorem} (\texttt{infra\_84\_questioned\_C\_factor\_general}). Under the hypotheses displayed in its signature, \texttt{∃ z : F.questC → Occurrence K S (W.asSystem B.base.hμ B.AH), ∀ i, F.ZC i = B.jAH.mapOcc (z i)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_questioned_C_factor_general.lean}{AEC/Section8/infra\_84\_questioned\_C\_factor\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Extract a bounded separating test from the questioned disagreement}{Extract a bounded separating test from the questioned disagreement}}\label{lean:AEC.Section8.infra_84_questioned_small_test_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_84_T_section} (sections/08-marked-increments.tex, lines 448--454).}\par\smallskip

This module establishes the following: Extract a bounded separating test from the questioned disagreement.

\textbf{Theorem} (\texttt{match\_at\_level}). Under the hypotheses displayed in its signature, \texttt{∃ f : SystemArrow K S (W.asSystem hμ X) (W.asSystem hν Y), W.permitted (X := X) (Y := Y) f ∧ ∀ i, f.mapOcc (x i) = y i}.

\textbf{Theorem} (\texttt{place\_candidate}). In a chart already matching the whole designated parameter list, place a candidate once.

\textbf{Theorem} (\texttt{small\_test\_of\_readings}). Under the hypotheses displayed in its signature, \texttt{Nonempty (Infra84QuestionedSmallTest (g σ) F B v v')}.

\textbf{Theorem} (\texttt{infra\_84\_questioned\_small\_test\_general}). First extract one bounded test in the two layout segments . If the candidates disagree on the questioned test, whose \texttt{C}-part is covered by the layout (\texttt{B.hcover}), they disagree on a test with first part in \texttt{U} and second part in the built \texttt{A\_\{H'\}} (read in \texttt{C} through \texttt{B.jAH}), of size at most \texttt{k ν σ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_questioned_small_test_general.lean}{AEC/Section8/infra\_84\_questioned\_small\_test\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assemble the bounded separating test in \texttt{U} and \texttt{C}}{Assemble the bounded separating test in U and C}}\label{lean:AEC.Section8.infra_84_questioned_bounded_separation_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_84_T_section} (sections/08-marked-increments.tex, lines 448--454).}\par\smallskip

This module establishes the following: Assemble the bounded separating test in \texttt{U} and \texttt{C}.

\textbf{Theorem} (\texttt{infra\_84\_questioned\_small\_test\_C\_image\_general}). Turn the second segment of the bounded test into actual \texttt{C}-parameters. The map is the layout's existing \texttt{A\_\{H'\} → C} arrow, so the factorization is recorded explicitly rather than inferred from the final disagreement.

\textbf{Theorem} (\texttt{infra\_84\_questioned\_bounded\_separation\_general}). Assemble the bounded test and its \texttt{A\_\{H'\} → C} image into the exact witness required by Lemma 8.4: a joint test from \texttt{U} and \texttt{C} whose \texttt{C}-part factors through the built \texttt{A\_\{H'\}}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_questioned_bounded_separation_general.lean}{AEC/Section8/infra\_84\_questioned\_bounded\_separation\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The comparison clauses of the layout : for bounded \texttt{u} from \texttt{U} and \texttt{z} from \texttt{A\_\{H'\}}, the joint \texttt{(u, b, z)} …}{The comparison clauses of the layout : for bounded u from U and z from A\_H', the joint (u, b, z) ...}}\label{lean:AEC.Section8.infra_84_questioned_small_test_support_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_84_T_section} (sections/08-marked-increments.tex, lines 448--454).}\par\smallskip

- support for Lemma 8.4's questioned small-test extraction.

\textbf{Definition} (\texttt{Infra84Built.Compares}). The comparison clauses of the layout : for bounded \texttt{u} from \texttt{U} and \texttt{z} from \texttt{A\_\{H'\}}, the joint \texttt{(u, b, z)} inside \texttt{T} and inside \texttt{T'} has the type, and the diagram, of the same list in layout (8) inside \texttt{U\_\{H'\}}. This is exactly what \texttt{Infra84LayoutTail.built} provides for the layout \texttt{B}; it is the only link between \texttt{B} and the ambients \texttt{T}, \texttt{T'}.

\textbf{Structure} (\texttt{Infra84QuestionedSmallTest}). A separating test whose first segment lies in \texttt{U} and whose second segment lies in the built \texttt{A\_\{H'\}} (read in \texttt{C} through \texttt{B.jAH}), of total size at most the bound \texttt{b}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_questioned_small_test_support_general.lean}{AEC/Section8/infra\_84\_questioned\_small\_test\_support\_general.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 8.4}{Assembly of the proof of result 8.4}}\label{lean:AEC.Section8.infra_84_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_84_T_section} (sections/08-marked-increments.tex, lines 448--454).}\par\smallskip

Lemma 8.4 is the testing bound at the closed levels supplied by its core.

\textbf{Theorem} (\texttt{infra\_84\_remaining}). Under the hypotheses displayed in its signature, \texttt{Lemma84Conclusion W P}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_remaining.lean}{AEC/Section8/infra\_84\_remaining.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Disagreement on the questioned test yields a small joint test from U and C}{Disagreement on the questioned test yields a small joint test from U and C}}\label{lean:AEC.Section8.infra_84_small_witness_general}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_84_T_section} (sections/08-marked-increments.tex, lines 448--454).}\par\smallskip

This module establishes the following: Disagreement on the questioned test yields a small joint test from U and C.

\textbf{Theorem} (\texttt{infra\_84\_small\_witness\_general}). Its second-part parameters lie in A\_\{H'\}, already embedded into C; its first-part parameters lie in the original U. This is the required small witness."

Tests in \texttt{U'} are read by the specified map. This is not \texttt{Lemma84Conclusion} (it concerns one questioned test of a frame, on a tail where the layout is built).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_84_small_witness_general.lean}{AEC/Section8/infra\_84\_small\_witness\_general.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 456--460 --- proof of Lemma 8.4}
All padded-order repetitions here concern the
horizontal top presentation as a functor into
\(\mathcal C\).  Its extension to padded orders uses
chain closure of \(\mathcal C\), not of
\(\mathcal C^b\).
\end{sourcequote}

\subsection{\texorpdfstring{Chain closure with all bounded tuple lengths}{Chain closure with all bounded tuple lengths}}\label{sub:8.3}

\subsubsection{\texorpdfstring{At further sufficiently closed levels, $C^{b}$ has unions of increasing chains of total size equal to the …}{At further sufficiently closed levels, C\textasciicircum{}b has unions of increasing chains of total size equal to the ...}}\label{lean:AEC.Section8.infra_85_core}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 467--471 --- Lemma 8.5}
\textbf{Lemma 8.5} (Chain closure).\enspace At further sufficiently closed levels, \(\mathcal C^b\)
has unions of increasing chains of total size equal to
the level.  The union is a marked pair.  The
common-upper-bound clause holds as well, including
into an eligible larger level.
\end{sourcequote}

This module establishes the following: At further sufficiently closed levels, $C^{b}$ has unions of increasing chains of total size equal to the level.

\textbf{Theorem} (\texttt{infra\_85\_unions\_subclass}). Chain unions, including their common-upper-bound factorization, on a subclass of a prescribed eligible class.

\textbf{Theorem} (\texttt{infra\_85\_core}). Under the hypotheses displayed in its signature, \texttt{Lemma85Conclusion W P}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_85_core.lean}{AEC/Section8/infra\_85\_core.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 8.5}{Assembly of the proof of result 8.5}}\label{lean:AEC.Section8.infra_85_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_85_core} (sections/08-marked-increments.tex, lines 467--471).}\par\smallskip

Lemma 8.5 on the tail of eligible levels above its threshold.

\textbf{Theorem} (\texttt{infra\_85\_remaining}). Under the hypotheses displayed in its signature, \texttt{Lemma85Conclusion W P}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_85_remaining.lean}{AEC/Section8/infra\_85\_remaining.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 475--479 --- proof of Lemma 8.5}
\emph{Proof.}\enspace Fix a level \(\mu\) closed under the bounds of
Lemma~8.4, with cofinally many
smaller levels at which Lemma~8.3 and
the required underlying results hold.  We do not
require pair-chain closure at the smaller levels.
\end{sourcequote}

\subsubsection{\texorpdfstring{Indexing proper initial segments in Lemma 8.5}{Indexing proper initial segments in Lemma 8.5}}\label{lean:AEC.Section8.Lemma85Subchain}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 481--491 --- proof of Lemma 8.5}
Write the chain, replacing arrows by inclusions, as
\[
                  (C_i,T_i,b)\quad(i<\alpha),
\]
and its component unions as \(C,T\).  The underlying
scheme gives \(C\leq T\) and its union maps.  The
actual marginal of the finite mark over \(C\) is
\(p_C\): the marginals at proper stages are the
prescribed free extensions, and
Proposition~6.13 gives stationary
continuity for this finite tuple.
\end{sourcequote}

\textbf{Theorem} (\texttt{RawUnion.cof\_le\_of\_spans}). A spanning tuple supplies a cofinal set of stages of size at most its arity. We do not need to bound the cardinality of the original index order.

\textbf{Theorem} (\texttt{regular\_cofinal\_subchain}). A well-ordered cofinal subchain with strictly smaller cardinality at \emph{each} proper initial segment, suitable for induction on cofinality.

\textbf{Definition} (\texttt{subchain}). A small selection of stages is a chain in its own right; the ambient union need not be its union.

\textbf{Theorem} (\texttt{RawUnion.subchain\_legs}). The two unions of a selected subchain embed in the original ambients.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma85Subchain.lean}{AEC/Section8/Lemma85Subchain.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Underlying unions for Lemma 8.5}{Underlying unions for Lemma 8.5}}\label{lean:AEC.Section8.Lemma85Union}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma85Subchain} (sections/08-marked-increments.tex, lines 481--491).}\par\smallskip

The working package constructs the two component unions and their common mark. Turning this raw union into a marked pair still requires the prescribed marginal and all-domination over the union base.

\textbf{Theorem} (\texttt{union\_at}). Under the hypotheses displayed in its signature, \texttt{∃ U : W.Object μ hμ, ∃ leg : ∀ i, SystemArrow K S (W.asSystem (eligible i) (obj i)) (W.asSystem hμ U), (∀ i, W.permitted (X := obj i) (Y := U) (leg i)) ∧ (∀ i j (h : i ≤ …}.

\textbf{Structure} (\texttt{MarkedChain85}). The chain and total-size hypotheses of \texttt{Lemma85Conclusion}, without any restriction on the cardinality of the index order.

\textbf{Definition} (\texttt{origin}). A construction producing a term of \texttt{I}.

\textbf{Theorem} (\texttt{eligible}). Under the hypotheses displayed in its signature, \texttt{μ ∈ W.eligible}.

\textbf{Definition} (\texttt{markEquiv}). Common coordinates for the marks; coherence of the coordinate permutations themselves is unnecessary, including when the mark has repeated entries.

\textbf{Structure} (\texttt{RawUnion}). The component unions, retaining their mixed-level factorization clauses.

\textbf{Theorem} (\texttt{rawUnion\_nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty C.RawUnion}.

\textbf{Definition} (\texttt{mark}). A construction producing a term of \texttt{(C.pair C.origin).bIdx → Occurrence K S (W.asSystem C.eligible U.Y)}.

\textbf{Theorem} (\texttt{preserves\_mark}). Under the hypotheses displayed in its signature, \texttt{(U.legY i).mapOcc ((C.pair i).b j) = U.mark (C.markEquiv i j)}.

\textbf{Definition} (\texttt{toMarked}). A construction producing a term of \texttt{MarkedPair K S W P}.

\textbf{Definition} (\texttt{toMarkedLeg}). A construction producing a term of \texttt{MarkedArrow K S W P (C.pair i) (U.toMarked e hr hd)}.

\textbf{Theorem} (\texttt{toMarked\_factor}). Under the hypotheses displayed in its signature, \texttt{∃ f : MarkedArrow K S W P (U.toMarked e hr hd) Z, ∀ i, SystemArrow.comp (U.legX i) f.onX = (toZ i).onX ∧ SystemArrow.comp (U.legY i) f.onY = (toZ i).onY}.

\textbf{Definition} (\texttt{HasUnion}). The exact union conclusion for this chain.

\textbf{Theorem} (\texttt{hasUnion\_of\_raw}). Under the hypotheses displayed in its signature, \texttt{C.HasUnion}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma85Union.lean}{AEC/Section8/Lemma85Union.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The whole-base transfer reduction for Lemma 8.5}{The whole-base transfer reduction for Lemma 8.5}}\label{lean:AEC.Section8.Lemma85Transfer}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma85Subchain} (sections/08-marked-increments.tex, lines 481--491).}\par\smallskip

For a raw chain union, transfer every bounded tuple, jointly with the mark and over the entire union base, to an all-dominated comparison object. This supplies both semantic obligations needed to make the raw union a marked pair.

\textbf{Theorem} (\texttt{infra\_85\_isolating\_fragment\_of\_mixed}). The exact mixed Lemma 7.2 step used when a tuple is already in one chain stage: an isolating fragment at the smaller base pushes to the larger base once the marginal is tied free and the actual extension has the same small-base type.

\textbf{Theorem} (\texttt{cofinal\_ordinal}). Under the hypotheses displayed in its signature, \texttt{∃ δ : Ordinal.\{u\}, 0 < δ ∧ Order.IsSuccLimit δ ∧ ∃ f : ∀ i : Ordinal.\{u\}, i < δ → I, (∀ i j hi hj, i ≤ j → f i hi ≤ f j hj) ∧ ∀ x, ∃ i hi, x ≤ f i hi}.

\textbf{Theorem} (\texttt{infra\_85\_mark\_at\_limit}). Finite stationary continuity for the prescribed mark on an ordinal chain. The tuple is read in the actual union host, not in a chosen proper stage.

\textbf{Theorem} (\texttt{infra\_85\_mark\_on\_chain}). Finite stationary continuity also applies to a nonempty linear-order chain. Only the base cocone must cover; the index set need not be bounded by the level.

\textbf{Theorem} (\texttt{isolated\_of\_same\_type}). Under the hypotheses displayed in its signature, \texttt{IsRelativelyIsolated q e}.

\textbf{Theorem} (\texttt{stage\_mark\_type}). Under the hypotheses displayed in its signature, \texttt{∃ e, SameGaloisType ((asTuple U.incl U.incl\_arrow U.mark).restrict (U.legX i) (U.legX\_arrow i)) (P.assign (C.pair i).hμ (C.pair i).X) e (Equiv.refl \_)}.

\textbf{Definition} (\texttt{TransfersTupleTo}). A realization of one joint type over the entire union base, with the comparison mark fixed (including its coordinate order).

\textbf{Definition} (\texttt{TransfersTo}). Every bounded tuple, jointly with the mark, transfers to the same comparison object.

\textbf{Definition} (\texttt{InOneStage}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{isolated\_of\_transferred\_tuple}). Isolation for one transferred tuple needs only its own realization, not a transfer hypothesis for every bounded tuple in the raw union.

\textbf{Theorem} (\texttt{dominated\_of\_transfer}). Under the hypotheses displayed in its signature, \texttt{AllDominated U.incl U.incl\_arrow \_ U.mark}.

\textbf{Theorem} (\texttt{infra\_85\_union\_mark\_subclass}). Finite mark continuity on a subclass chosen before induction on the chain.

\textbf{Theorem} (\texttt{infra\_85\_comparison\_object}). Theorem 7.9 supplies the all-dominated comparison object with the same finite mark type as the raw union.

\textbf{Structure} (\texttt{RetractedComparison85}). The data needed at the final limit of the small-pair construction. Neither small-pair chain closure nor isolation of the source union is assumed.

\textbf{Theorem} (\texttt{infra\_85\_types\_of\_retractions}). Equation (9) at a retraction-closed limit follows from the two applications of Lemma 6.17 and uniqueness of the mixed tied-free lift.

\textbf{Theorem} (\texttt{infra\_85\_stage\_transfer}). Transfer on the image of a single stage. Lemma 7.2 pushes the isolating fragment to the union base because the carried mark is tied free. The realization step of Proposition 7.5 then extends the matching mark in \texttt{B} to a realization of the isolated joint type over that whole base.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma85Transfer.lean}{AEC/Section8/Lemma85Transfer.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 493--501 --- proof of Lemma 8.5}
Induct on the chain length.  The shorter-length
assertion allows intermediate limit unions to be
inserted.  Restricting cofinally, we may consider
a continuous chain indexed by a regular cardinal
\(\delta\).  If a bounded tuple \(d\in T\) is
contained in some \(T_i\), its type with \(b\) is
isolated over \(C_i\);
Lemma~7.2 gives isolation
over \(C\).
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 503--511 --- proof of Lemma 8.5}
Suppose \(d\) is not contained in a proper stage.
Its entries occur at cofinally many indices, so
\[
                        \delta\leq |d|<\mu.
\]
Choose an eligible \(\nu<\mu\) strictly above
\(|d|+\delta+\aleph_0\), closed under the arity,
isolation, approximation, and two-part testing
bounds to be used.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 511--519 --- proof of Lemma 8.5}
Small pair objects below
will come from Lemma~8.3 or from
explicit descent; pair-chain closure at \(\nu\)
is not an induction hypothesis.  Choose
\[
             B\geq C
       \quad\hbox{all-dominated over }C+b',
       \qquad b'\models p_C .
\]
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 521--528 --- proof of Lemma 8.5}
It suffices to find an image \(d'\) in \(B\) with
\(\tp(b,d/C)=\tp(b',d'/C)\), because the type on the
right is isolated relative to \(b'\).  We obtain this
image by building small pairs inside the given chain
and compatible maps from their upper objects into
\(B\).  The maps must preserve types over the entire
union base \(C\), including for tuples that span a
limit of the small pairs.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 530--533 --- proof of Lemma 8.5}
Specifically, we construct continuous systems of underlying
level-\(\nu\) objects \(A_i\leq U_i\) inside
\(C_i\leq T_i\), for \(i<\delta\), and compatible
arrows \(f_i:U_i\to B\), satisfying:
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 535--536 --- proof of Lemma 8.5}
(1)\enspace \(b\in U_i\), \(f_i(b)=b'\), and \(f_i\)
fixes \(A_i\);
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, line 537 --- proof of Lemma 8.5}
(2)\enspace \((A_i,U_i,b)\) is a marked pair;
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 538--544 --- proof of Lemma 8.5}
(3)\enspace for every tuple \(u\) from \(U_i\) of
length \(<\nu\),
\begin{equation}
                 \tp(b,u/C)
                    =\tp(b',f_i(u)/C);
\end{equation}
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, line 545 --- proof of Lemma 8.5}
(4)\enspace every entry of \(d\) is eventually included.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 547--548 --- proof of Lemma 8.5}
Equation~(9) is computed
in the actual underlying ambients \(T,B\).
\end{sourcequote}

\subsubsection{\texorpdfstring{The well-ordered comparison chain for Lemma 8.5}{The well-ordered comparison chain for Lemma 8.5}}\label{lean:AEC.Section8.Lemma85Recursion}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 550--563 --- proof of Lemma 8.5}
\par\medskip\noindent\textit{Retractions prepared for the limits.}\quad
For every nonzero limit \(j\leq\delta\), put
\(C_\delta=C\), and choose in advance families
of \(\nu\) approximate retractions
\begin{equation}
          r^j_\xi:T\to C_j,\qquad
          s^j_\xi:B\to C_j
                    \quad(\xi<\nu).
\end{equation}
They exist in the underlying scheme since
\(C_j\leq T,B\); each old parameter of \(C_j\)
is fixed outside a finite set of indices in
each family.
\end{sourcequote}

\textbf{Structure} (\texttt{Retractions85}). Use the same \texttt{ν} indices for every family, including those at proper prefixes.

\textbf{Theorem} (\texttt{exists\_retractions85}). Under the hypotheses displayed in its signature, \texttt{Nonempty (Retractions85 e ν)}.

\textbf{Theorem} (\texttt{boundedUnion85}). Under the hypotheses displayed in its signature, \texttt{\#(s ∪ t : Set A) ≤ ν}.

\textbf{Theorem} (\texttt{boundedFamily85}). Under the hypotheses displayed in its signature, \texttt{\#(⋃ i, s i) ≤ ν}.

\textbf{Theorem} (\texttt{chooseStages85}). Choose each value using only the preceding values. Invalid input histories need no extension; the resulting history is valid by well-founded induction.

\textbf{Theorem} (\texttt{infra\_85\_comparison\_chain}). Schedule requests made by the \emph{chosen} arrows.

\textbf{Structure} (\texttt{on}). The data packaged in its fields, as displayed in the listing: a term of \texttt{U.TransfersTupleTo B j hj b d}.

\textbf{Theorem} (\texttt{infra\_85\_final\_square}). At the final limit both retraction families are needed, but no marked structure on the ambient union is assumed.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma85Recursion.lean}{AEC/Section8/Lemma85Recursion.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 563--569 --- proof of Lemma 8.5}
At a limit we require
\begin{equation}
        r^j_\xi[U_j]\ \cup\
        s^j_\xi[f_j[U_j]]\ \subseteq A_j
                    \quad(\xi<\nu).
\end{equation}
\end{sourcequote}

\subsubsection{\texorpdfstring{Unions and marked descent at limits of the small comparison pairs}{Unions and marked descent at limits of the small comparison pairs}}\label{lean:AEC.Section8.Lemma85Limit}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 571--578 --- proof of Lemma 8.5}
We describe the scheduling.  Once an entry
\(x\) and its image \(f_i(x)\) have been
chosen at stage \(i<j\), each value in
(10) belongs to
\(C_j\), hence to some \(C_k\) with \(k<j\)
by continuity.  Assign its inclusion in the
small base to a successor stage \(k'\) with
\(i<k'<j\) and \(k\leq k'\).
\end{sourcequote}

\textbf{Structure} (\texttt{ComparisonSquare85}). The small square before adding a mark or imposing retraction closure. All images are in the fixed ambient objects, so nesting is literal inclusion.

\textbf{Definition} (\texttt{Extends}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{Extends.trans}). Under the hypotheses displayed in its signature, \texttt{p.Extends l}.

\textbf{Theorem} (\texttt{exists\_union}). Glue the arrows, not just their ranges. The factorization law on each old top gives the second commuting square even for a base element first seen at a different stage. No marked-chain closure is invoked.

\textbf{Definition} (\texttt{CarriesMark}). Every comparison square in the recursion carries the same marked entries, in the coordinates of the original union (not those of a prefix).

\textbf{Theorem} (\texttt{CarriesMark.mono}). Under the hypotheses displayed in its signature, \texttt{U.CarriesMark q b}.

\textbf{Structure} (\texttt{MarkedPrefix}). A large marked prefix with the two arrows into the actual ambient union.

\textbf{Definition} (\texttt{stagePrefix}). A construction producing a term of \texttt{U.MarkedPrefix}.

\textbf{Theorem} (\texttt{infra\_85\_mark\_limit\_square}). Convert a limit square to the old marked comparison required at the next successor. Only the \emph{source} retractions are needed at a proper limit: the target mark is already retained, and the completed square gives equation (9).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma85Limit.lean}{AEC/Section8/Lemma85Limit.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 578--586 --- proof of Lemma 8.5}
Such a stage
exists because \(j\) is a limit.  A value
is never requested before it is available.
New entries and images create at most
\(\nu\cdot\nu\cdot|\delta|=\nu\) requests
at a stage.  The union of the requests
assigned to any one stage still has size
at most \(\nu\): there are \(<\nu\)
stages, each of size \(\nu\).
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 586--590 --- proof of Lemma 8.5}
Underlying
mixed downward Löwenheim--Skolem can
therefore include all of them.  This
also schedules \(j=\delta\), whose
families were chosen in advance.
\end{sourcequote}

\subsubsection{\texorpdfstring{Small comparisons with simultaneous base and top requests}{Small comparisons with simultaneous base and top requests}}\label{lean:AEC.Section8.Lemma85Stage}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 592--598 --- proof of Lemma 8.5}
\par\medskip\noindent\textit{Small objects at a nonlimit stage.}\quad
At an initial or successor stage \(i\),
include the preceding small base
in the new base and the preceding
small top in the new top,
the requests now due, and the designated
entries of \(d\) available in \(T_i\).
\end{sourcequote}

\textbf{Definition} (\texttt{Represents}). Fixed-level data supplied by marking a comparison square (including one constructed by a limit union). The last clause identifies the actual old map.

\textbf{Theorem} (\texttt{square\_of\_comparison}). Under the hypotheses displayed in its signature, \texttt{∃ p : ComparisonSquare85 hν U.incl j, Represents L p}.

\textbf{Theorem} (\texttt{Represents.carries}). Under the hypotheses displayed in its signature, \texttt{U.CarriesMark p b}.

\textbf{Theorem} (\texttt{infra\_85\_requested\_stage}). Build the initial comparison in a specified stage, or extend an existing one there. Both requested sets are measured in the union, with explicit stage availability; the resulting comparison has no extra entries outside that stage.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma85Stage.lean}{AEC/Section8/Lemma85Stage.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 599--608 --- proof of Lemma 8.5}
Choose \(\nu\) approximate retractions
\(T_i\to C_i\).  Alternate for \(\omega\)
steps the following operations: choose
a level-\(\nu\) subobject of \(C_i\)
containing the current base, all due
base entries, and all the chosen
retraction images of the current top;
then choose a level-\(\nu\) subobject
of \(T_i\) containing that base, the
current top, and required top entries.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 609--613 --- proof of Lemma 8.5}
Each request has size at most \(\nu\).
Underlying coherence gives increasing
arrows and the base-to-top arrows.
Take underlying unions to obtain
\(A_i\leq U_i\).
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 615--622 --- proof of Lemma 8.5}
The marginal of \(b\) over \(A_i\)
is \(p_{A_i}\), by restriction of the
mixed prescription from \(C_i\).
Lemma~6.17
says that every \(<\nu\) tuple from
\(U_i\), jointly with \(b\), has
actual type over \(C_i\) freely
extended from \(A_i\).
\end{sourcequote}

\subsubsection{\texorpdfstring{Small marked pairs containing prescribed entries for Lemma 8.5}{Small marked pairs containing prescribed entries for Lemma 8.5}}\label{lean:AEC.Section8.Lemma85SmallPair}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 622--630 --- proof of Lemma 8.5}
Its type
over \(C_i\) is isolated relative
to \(b\), since the given large
pair is all-dominated.  The uniform
fragment bounds are below \(\nu\).
Lemma~7.6
proves that \((A_i,U_i,b)\) is a
small marked pair.  Only underlying
unions were used in obtaining it.
\end{sourcequote}

\textbf{Theorem} (\texttt{realizes\_of\_square}). In a commuting square inside a marked pair, the lifted mark realizes the prescription over the smaller base, without requiring the smaller pair to be marked.

\textbf{Theorem} (\texttt{infra\_85\_small\_marked\_cover}). A subpair of a large marked pair with the \emph{specified} base and top images. Unlike an abstract downward Löwenheim--Skolem witness, this includes a marked arrow and both prescribed sets, so successive choices can retain all old entries.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma85SmallPair.lean}{AEC/Section8/Lemma85SmallPair.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 632--640 --- proof of Lemma 8.5}
\par\medskip\noindent\textit{Extending the map at a nonlimit stage.}\quad
Let \(U^-,A^-,f^-\) be the preceding
small top, base, and map, when present.
The old map fixes every element of
\(U^-\cap C\), not just \(A^-\):
apply (9)
with that element as a parameter.
Thus fixing \(A_i\) is compatible
with the old map on their overlap.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 642--654 --- proof of Lemma 8.5}
Enumerate \(U_i\) by nested bounded
lists in countably many steps,
including the mark and whole
smaller strong vertex submodels.
Place these lists in \(B\), retaining
the old map, and require equality
on all joint tests of size \(<\nu\)
from \(U^-\) and \(C\).  For a
current source list \(v\), let
\(\chi_0<\nu\) be the bound of
Lemma~8.4.
With no preceding stage, use
whole-base testing instead.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 656--668 --- proof of Lemma 8.5}
For every old test \(u\) from
\(U^-\) of length at most \(\chi_0\),
the tuple \((b,u,v)\) lies in \(T_i\).
Its type over \(C_i\) is isolated,
and its actual mark marginal over
\(C\) is free.  Lemma~7.2
gives an isolated type over \(C\).
Choose an isolating fragment
\[
              Z_u\subseteq C,\qquad
              |Z_u|\leq h(|b,u,v|)<\nu .
\]
Include the empty old test.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 668--674 --- proof of Lemma 8.5}
The
union of the fragments has size
at most
\(\nu^{\chi_0}\cdot h(|b|+\chi_0+|v|)\).
This may exceed \(\nu\), but it
is less than \(\mu\), since \(\mu\)
is strong limit and \(\nu<\mu\).
\end{sourcequote}

\subsubsection{\texorpdfstring{Simultaneous placement of a successor list for Lemma 8.5}{Simultaneous placement of a successor list for Lemma 8.5}}\label{lean:AEC.Section8.Lemma85Placement}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 676--689 --- proof of Lemma 8.5}
The placement parameters are
\(f^-[U^-]\), the fragments, \(b'\),
previous assignments in the current
exhaustion, and the required fixed
entries of \(A_i\).  Their total
size is \(<\mu\).  Choose a test
size \(\chi<\nu\) large enough
for \(\chi_0\), the current list,
the fragment bounds, all relevant
equalities, and the compact-placement
costs.  Specify joint diagrams on
all parameter tests of size at
most \(\chi\), using the actual
source diagrams.
\end{sourcequote}

\textbf{Theorem} (\texttt{infra\_85\_place\_list}). Realize a new list in \texttt{B} with its prescribed diagrams on every \texttt{χ}-sized test. The parameters need not be the image of an object or even form a set of size \texttt{χ}: their two readings only have to agree locally. The strict bound on their \emph{total} size lets us return from the placement enlargement to \texttt{B}.

\textbf{Theorem} (\texttt{infra\_85\_place\_isolated\_tests}). One successor placement with whole-base type control on the old tests of size at most \texttt{κ}. The old readings may also include the mark, previous placements and entries to be fixed. Only the chosen fragments, not the entire base \texttt{C}, are passed to compact placement.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma85Placement.lean}{AEC/Section8/Lemma85Placement.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Successor placement inside a stage of a marked chain}{Successor placement inside a stage of a marked chain}}\label{lean:AEC.Section8.Lemma85Successor}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Lemma85Placement} (sections/08-marked-increments.tex, lines 676--689).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_85\_successor\_tests}). Place one list from the current stage while preserving the previous assignments on overlaps and matching every old test of size \texttt{≤ κ} over the entire union base. The input comparisons use only diagrams on lists shorter than \texttt{ν}, even when the old top has size exactly \texttt{ν}. The same levels work for every stage and test.

\textbf{Theorem} (\texttt{infra\_85\_comparison\_types}). Equation (9) after gluing the new arrow. Even if \texttt{u} spans the countable exhaustion, it belongs to the completed small marked pair. Push its isolating fragment to \texttt{C} and compare the two readings through that pair.

\textbf{Structure} (\texttt{OldComparison}). The two readings of the \emph{old} marked pair, with the same base leg and mark coordinates. These data are unchanged throughout a successor exhaustion.

\textbf{Definition} (\texttt{OldComparison.Tests}). Comparisons maintained between two successive placements: the candidate list, a tuple of the old top, and a tuple of the entire union base, jointly.

\textbf{Theorem} (\texttt{OldComparison.mark\_types}). Under the hypotheses displayed in its signature, \texttt{(∃ e, SameGaloisType (asTuple U.incl U.incl\_arrow (L.t.mapOcc ∘ L.M.b)) (P.assign C.eligible U.X) e (Equiv.refl \_)) ∧ SameGaloisType (asTuple U.incl U.incl\_arrow …}.

\textbf{Theorem} (\texttt{OldComparison.Tests.local}). Read a tagged query on the old top, the previous list and the union base from one joint test. In particular neither parameter list needs a default entry.

\textbf{Theorem} (\texttt{infra\_85\_successor\_place}). The two-part testing upgrade at a successor. Entries already assigned (old top, earlier placements and fixed base entries) may be among the \texttt{O} parameters. All the \texttt{Tests} are for the \emph{same} placement \texttt{w}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma85Successor.lean}{AEC/Section8/Lemma85Successor.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 691--697 --- proof of Lemma 8.5}
Every such \emph{simultaneous}
local request is possible in
\(B\).  A query of size at most \(\chi\) may meet many of the
fragments \(Z_u\), but all those entries together form one tuple
from \(C\) of size at most \(\chi\).  Combine that tuple, its old
entries from \(U^-\), fixed base entries, and previous
assignments into one parameter list.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 697--705 --- proof of Lemma 8.5}
For the first placement,
(9)
matches its old entries over
\(C\); if there is no old stage,
the prescribed mark types give
the initial match.  At later
placement steps, the maintained
joint comparisons give the match
also with previous assigned entries.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 706--709 --- proof of Lemma 8.5}
The combined list has size \(<\nu\).
Underlying saturation in \(B\)
realizes the diagram of the new
source list over these parameters.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 711--715 --- proof of Lemma 8.5}
The compact-placement cost depends on the current tuple arity,
\(\chi_0\), the uniform fragment bound, and the fixed labels, rather
than on the size of the entire union of fragments.  For an infinite
\(\sigma<\nu\) bounding the current tuple arity, choose \(\chi<\nu\)
above these costs with \(\chi^\sigma=\chi\).
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 715--722 --- proof of Lemma 8.5}
Each parameter
subset of size at most \(\chi\) then has at most \(\chi\) support
profiles.  The hit-and-separation construction tests only a final
parameter set of size at most \(\chi\).
Apply Lemma~6.4
to the coherent local requests
in a well-ordered presentation
of \(B\).
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 722--730 --- proof of Lemma 8.5}
It gives a placement
in an order enlargement.  The
whole parameter set has size
\(<\mu\), so underlying saturation
realizes its joint diagram with
that placement back inside \(B\).
In particular the realization
agrees on every \(Z_u\) and all
previously imposed equalities.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 731--738 --- proof of Lemma 8.5}
Its mark marginal over \(C\)
is \(p_C\).  Isolation gives
the correct whole type over
\(C\) for \((b,u,v)\) when
\(|u|\leq\chi_0\).
Lemma~8.4
upgrades this to all joint tests
of size \(<\nu\).  Continue.
\end{sourcequote}

\subsubsection{\texorpdfstring{Extending a comparison arrow at a successor in Lemma 8.5}{Extending a comparison arrow at a successor in Lemma 8.5}}\label{lean:AEC.Section8.Lemma85SuccessorArrow}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 740--749 --- proof of Lemma 8.5}
The union is an underlying arrow
\(f_i:U_i\to B\), by the included
strong vertex enumerations.
It fixes \(A_i\) and takes \(b\)
to \(b'\).  A \(<\nu\) tuple
of \(U_i\) might span this
countable exhaustion.  For
such a tuple, the completed
arrow gives the correct small
type over \(A_i\).
\end{sourcequote}

\textbf{Theorem} (\texttt{OldComparison.emptyTests}). Equation (9) initializes the joint comparisons before any new entry is placed.

\textbf{Theorem} (\texttt{coverPlacements}). Under the hypotheses displayed in its signature, \texttt{∃ (N : W.Object ν hν) (k : ObjectArrow N B) (g : ObjectArrow X N) (d : ∀ n, α n → Occurrence K S (W.asSystem hν N)), W.permitted N B k ∧ W.permitted X N g ∧ g.comp k = …}.

\textbf{Theorem} (\texttt{infra\_85\_successor\_arrow}). Glue the placements in the actual comparison object. A single level-\texttt{ν} subobject of \texttt{B} contains the countable exhaustion and the base arrow. Restrict each whole-base witness to this square and use the strong exhaustions of 7.5.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma85SuccessorArrow.lean}{AEC/Section8/Lemma85SuccessorArrow.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 749--758 --- proof of Lemma 8.5}
The small
pair is all-dominated, and
both actual mark marginals
over \(C\) are the prescribed
free extensions.  Mixed
Lemma~7.2
identifies their types over
\(C\).  This proves
(9)
for every \(<\nu\) tuple.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 760--771 --- proof of Lemma 8.5}
\par\medskip\noindent\textit{Proper limit stages.}\quad
For a nonzero limit \(j<\delta\),
take underlying unions
\[
 A_j=\bigcup_{i<j}A_i,\qquad
 U_j=\bigcup_{i<j}U_i,\qquad
 f_j=\bigcup_{i<j}f_i .
\]
They are underlying objects
and an underlying arrow by
the chain and mixed upper-bound
clauses of \(\mathcal C\).
\end{sourcequote}

\subsubsection{\texorpdfstring{Lemma 8.5 for chains of countable cofinality}{Lemma 8.5 for chains of countable cofinality}}\label{lean:AEC.Section8.Lemma85Countable}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 772--783 --- proof of Lemma 8.5}
Their size is \(\nu\), since
\(|j|<\nu\).  Scheduling gives
(11).
For every \(<\nu\) tuple of
\(U_j\), apply
Lemma~6.17
on each side: its actual
type over \(C_j\) is the
free extension of its type
over the common \(A_j\).
These small types agree
because \(f_j\) fixes \(A_j\).
\end{sourcequote}

Each small top lies in one stage, so its whole enumeration is a bounded stage tuple at the union level and the extension step is the realization step of Proposition 7.5. Only the final limit needs the retraction families.

\textbf{Theorem} (\texttt{infra\_85\_factorImage\_mixed}). \texttt{General.factorImage} with source and target at different levels.

\textbf{Theorem} (\texttt{infra\_85\_arrow\_ext}). Under the hypotheses displayed in its signature, \texttt{f = g}.

\textbf{Theorem} (\texttt{infra\_85\_image\_union}). The union of a nonempty chain of at most \texttt{ν} level-\texttt{ν} subobjects, with its factorization clause into any object receiving the stages compatibly.

\textbf{Theorem} (\texttt{infra\_85\_omega\_union}). Countable specialization, with the original natural-number index in the universe of the caller.

\textbf{Definition} (\texttt{StageExtends}). A matched list extends along any bounded list contained in one stage, keeping the old images and the joint type with the mark over the whole union base.

\textbf{Theorem} (\texttt{infra\_85\_stage\_extend}). Extend a matched list by a bounded list contained in one stage. The old images are kept, and the new joint type over the whole union base is the source type. With an empty old list this is \texttt{infra\_85\_stage\_transfer}.

\textbf{Theorem} (\texttt{range\_legX\_mono}). Under the hypotheses displayed in its signature, \texttt{Set.range (U.legX i).mapOcc ⊆ Set.range (U.legX i').mapOcc}.

\textbf{Theorem} (\texttt{range\_legY\_mono}). Under the hypotheses displayed in its signature, \texttt{Set.range (U.legY i).mapOcc ⊆ Set.range (U.legY i').mapOcc}.

\textbf{Structure} (\texttt{SmallStage}). A small pair inside one stage of the chain, with the images in the comparison object of the whole enumeration of its top. The type clause is equation (9) for that enumeration, read in the actual ambients.

\textbf{Theorem} (\texttt{exists\_smallStage}). Mixed downward closure inside a stage, followed by one extension step.

\textbf{Theorem} (\texttt{SmallStage.exists\_arrow}). The matched enumeration of a small top is an arrow into the comparison object. It fixes the small base and takes the mark to the comparison mark.

\textbf{Theorem} (\texttt{infra\_85\_countable\_transfer}). Whole-base transfer for a chain with a cofinal \texttt{ω}-sequence of stages. The small pairs run along that sequence. Each small top lies in one stage, so \texttt{infra\_85\_stage\_extend} extends the map on its whole enumeration, and there are no proper limit stages. Both retraction families are scheduled for the final limit, where \texttt{infra\_85\_types\_of\_retractions} gives the type over the union base.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma85Countable.lean}{AEC/Section8/Lemma85Countable.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Whole-base transfer for tuples spanning the chain}{Whole-base transfer for tuples spanning the chain}}\label{lean:AEC.Section8.Lemma85Spanning}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 785--797 --- proof of Lemma 8.5}
The given large pair
\((C_j,T_j,b)\) is all-dominated.
Downward isolation transfer
proves all-domination over
\(A_j+b\), without small-pair
chain closure.  The equality
over \(C_j\), isolation there,
and prescribed free mark
marginals over \(C\) then
give equality over \(C\) by
Lemma~7.2.
All proper-stage invariants
are established.
\end{sourcequote}

A tuple not contained in one stage is transferred by \texttt{infra\_85\_countable\_transfer} when the chain has a cofinal \texttt{ω}-sequence of stages. Otherwise induction on cofinality supplies marked unions at the proper limits of a cofinal subchain.

\textbf{Definition} (\texttt{TransferAtCof}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{infra\_85\_uncountable\_transfer}). Choose the eligible levels before inducting on cofinality. The induction hypothesis marks the actual raw union of each nonempty proper prefix. The small comparison chain keeps a permitted arrow at level \texttt{ν}; the final retractions compare only the mark and the requested tuple, of total size \texttt{< ν}.

\textbf{Theorem} (\texttt{infra\_85\_spanning\_transfer}). Transfer for a tuple not contained in any stage: split on whether the chain has a cofinal \texttt{ω}-sequence of stages.

\textbf{Theorem} (\texttt{infra\_85\_transfers\_to\_by\_cases}). Choose the transfer levels before the chain; both cases then use the same comparison object and the same realization of the prescribed mark.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Lemma85Spanning.lean}{AEC/Section8/Lemma85Spanning.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 799--808 --- proof of Lemma 8.5}
\par\medskip\noindent\textit{The final limit.}\quad
Take underlying unions
\(A_\delta,U_\delta,f_\delta\).
The families prepared for
\(j=\delta\), condition
(11),
and Lemma~6.17
give equality of the actual
types over \(C\) from their
common type over \(A_\delta\).
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 809--822 --- proof of Lemma 8.5}
No isolation assertion for
the final source pair has
been used.  In particular,
\[
       \tp(b,d/C)
          =\tp(b',f_\delta(d)/C),
\]
since \(|d|<\nu\) and all its
entries were included.
The right-hand type is
isolated by all-domination
of \(B\); hence the left-hand
type is isolated relative
to \(b\).
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 822--826 --- proof of Lemma 8.5}
This covers every
bounded tuple not already
contained in a proper stage,
and proves all-domination
of \(T\) over \(C+b\).
\end{sourcequote}

\subsubsection{\texorpdfstring{In a componentwise scheme (Section 8), a structural isomorphism is an arrow of the coded system onto the …}{In a componentwise scheme (Section 8), a structural isomorphism is an arrow of the coded system onto the ...}}\label{lean:AEC.Section8.ComponentwiseIso}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 828--839 --- proof of Lemma 8.5}
The union maps are componentwise
strong by the underlying
scheme.  If all stages lie
in a common marked pair,
the underlying upper-bound
clause gives a componentwise
strong union map preserving
the data and mark.  That
is precisely a pair arrow.
The argument includes a
larger eligible common upper
bound.
\end{sourcequote}

\textbf{Definition} (\texttt{ComponentwiseIso}). In a componentwise scheme (Section 8), a structural isomorphism is an arrow of the coded system onto the entire system. Bijectivity alone need not preserve its names.

\textbf{Theorem} (\texttt{ComponentwiseIso.overBase}). Both inclusions carry the common base's labelled data \emph{onto} the data in their targets. The commuting triangle therefore fixes their correspondence, even for repeated entries.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/ComponentwiseIso.lean}{AEC/Section8/ComponentwiseIso.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The output class retains the eligible-subclass hypothesis}{The output class retains the eligible-subclass hypothesis}}\label{lean:AEC.Section8.infra_82_amalgam_eligible}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 844--855 --- Theorem 8.6}
\textbf{Theorem 8.6} (The marked-increment working package).\enspace Let \(\mathcal C\) be a working scheme
with componentwise arrows and a stationary
finite prescription as in
Definition~8.1.
Assume the eligible-subclass hypothesis of
Convention~5.3.
On an unbounded further class of sufficiently closed
eligible levels, \(\mathcal C^b\) is again
a working scheme, with componentwise
arrows, fixed template \(F^b\), and mixed
arrows between these levels.  The output class
retains the eligible-subclass hypothesis.
\end{sourcequote}

This module establishes the following: The output class retains the eligible-subclass hypothesis.

\textbf{Theorem} (\texttt{infra\_82\_amalgam\_eligible}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hE : EligibleSubclass W.eligible T, T ⊆ T5 ∧ ∀ μ (hμ : μ ∈ T), General.AmalgamationAt W (hE.1 hμ)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_82_amalgam_eligible.lean}{AEC/Section8/infra\_82\_amalgam\_eligible.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Correspond}{Correspond}}\label{lean:AEC.Section8.infra_86_correspond}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_amalgam_eligible} (sections/08-marked-increments.tex, lines 844--855).}\par\smallskip

On an unbounded further class of sufficiently closed eligible levels, Cᵇ is again a working scheme, with componentwise arrows, fixed template Fᵇ, and mixed arrows between these levels.

Objects, marked pairs, and permitted arrows are separate tips.

\textbf{Theorem} (\texttt{infra\_86\_correspond}). Under the hypotheses displayed in its signature, \texttt{(∀ μ (hμ : μ ∈ W'.scheme.eligible) (X' : W'.scheme.Object μ hμ), ∃ M : MarkedPair K S W P, M.μ = μ ∧ (∀ v, Nonempty (((W'.scheme.asSystem hμ X').obj (Sum.inl v)).carrier …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_86_correspond.lean}{AEC/Section8/infra\_86\_correspond.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 8.6}{Assembly of the proof of result 8.6}}\label{lean:AEC.Section8.infra_86_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_amalgam_eligible} (sections/08-marked-increments.tex, lines 844--855).}\par\smallskip

Theorem 8.6: the doubled scheme, and the correspondence of its objects and arrows with marked pairs.

\textbf{Theorem} (\texttt{infra\_86\_remaining}). Under the hypotheses displayed in its signature, \texttt{Theorem86Conclusion W DD P R}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_86_remaining.lean}{AEC/Section8/infra\_86\_remaining.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Let C be a working scheme with componentwise arrows and a stationary finite prescription as in Definition 8.1}{Let C be a working scheme with componentwise arrows and a stationary finite prescription as in Definition 8.1}}\label{lean:AEC.Section8.infra_86_scheme}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_amalgam_eligible} (sections/08-marked-increments.tex, lines 844--855).}\par\smallskip

This module establishes the following: Let C be a working scheme with componentwise arrows and a stationary finite prescription as in Definition 8.1.

\textbf{Theorem} (\texttt{infra\_86\_scheme}). Under the hypotheses displayed in its signature, \texttt{∃ W' : MarkedPairScheme W P, IsWorkingPackage W'.scheme ∧ EligibleSubclass R W'.scheme.eligible ∧ ∀ μ (hμ : μ ∈ W'.scheme.eligible), Nonempty (W'.scheme.Object μ hμ)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_86_scheme.lean}{AEC/Section8/infra\_86\_scheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The scheme with one canonical marked pair at each selected level}{The scheme with one canonical marked pair at each selected level}}\label{lean:AEC.Section8.infra_86_working}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.infra_82_amalgam_eligible} (sections/08-marked-increments.tex, lines 844--855).}\par\smallskip

\textbf{Definition} (\texttt{Infra86Ready.workingScheme}). The scheme with one canonical marked pair at each selected level.

\textbf{Definition} (\texttt{Infra86Ready.markedScheme}). The canonical scheme presents exactly the marked pairs and their arrows.

\textbf{Theorem} (\texttt{Infra86Ready.hasMixedDownward}). Under the hypotheses displayed in its signature, \texttt{HasMixedDownward (ready.workingScheme hR hW harr hiso)}.

\textbf{Theorem} (\texttt{Infra86Ready.isSaturated}). Under the hypotheses displayed in its signature, \texttt{IsSaturated (ready.workingScheme hR hW harr hiso)}.

\textbf{Theorem} (\texttt{Infra86Ready.hasChainUnions}). Under the hypotheses displayed in its signature, \texttt{HasChainUnions (ready.workingScheme hR hW harr hiso)}.

\textbf{Theorem} (\texttt{MarkedPair.exhaust\_component}). Exhausting a doubled system by bounded orbit matches exhausts either component.

\textbf{Theorem} (\texttt{Infra86Ready.satisfiesExhaustion}). Under the hypotheses displayed in its signature, \texttt{SatisfiesExhaustion (ready.workingScheme hR hW harr hiso)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_86_working.lean}{AEC/Section8/infra\_86\_working.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 857--863 --- Theorem 8.6}
The added language and bound recipes
at this step have set-sized bounds in
the input template and prescription.
Thus the construction can be performed
at each fixed finite depth without
class-sized parameters or a language
size depending on the level.
\end{sourcequote}

\subsubsection{\texorpdfstring{The input Convention 5.3 subclass \texttt{R} already satisfies the hypothesis relative to itself}{The input Convention 5.3 subclass R already satisfies the hypothesis relative to itself}}\label{lean:AEC.Section8.Theorem86Steps}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 867--880 --- proof of Theorem 8.6}
\emph{Proof.}\enspace Lemma~8.2
gives the isomorphism test, orbit
preservation, and mixed reflection.
Lemma~8.3 gives
individual template values and their
mixed arrows, mixed downward
Löwenheim--Skolem, natural bounded
diagrams and saturation, and the
exhaustive-list arrow criterion.
Lemma~8.5
supplies the missing union-object
and upper-bound assertions.
Composition and coherence are
componentwise.
\end{sourcequote}

Assemble and \texttt{theorem\_8\_6} live in Results.lean.

\textbf{Theorem} (\texttt{infra\_86\_from\_lemma\_8\_2}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_86\_from\_lemma\_8\_3}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_86\_from\_lemma\_8\_5}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_86\_componentwise\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_86\_eligible\_subclass\_retained}). The input Convention 5.3 subclass \texttt{R} already satisfies the hypothesis relative to itself.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/Theorem86Steps.lean}{AEC/Section8/Theorem86Steps.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The two components and inclusion of a marked pair as a doubled system}{The two components and inclusion of a marked pair as a doubled system}}\label{lean:AEC.Section8.infra_86_pair_system}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Theorem86Steps} (sections/08-marked-increments.tex, lines 867--880).}\par\smallskip

\textbf{Definition} (\texttt{MarkedPair.asDoubled}). The two components and inclusion of a marked pair as a doubled system.

\textbf{Definition} (\texttt{MarkedArrow.asDoubled}). A marked arrow acts on both copies of the doubled system.

\textbf{Definition} (\texttt{MarkedPair.lowerArrow}). The lower component of an arrow of doubled systems.

\textbf{Definition} (\texttt{MarkedPair.upperArrow}). The upper component of an arrow of doubled systems.

\textbf{Definition} (\texttt{MarkedPair.markedArrow}). An arrow of doubled systems is the doubled form of a marked arrow once its components are permitted and it carries the marks.

\textbf{Theorem} (\texttt{MarkedPair.markedArrow\_asDoubled}). Under the hypotheses displayed in its signature, \texttt{(MarkedPair.markedArrow f hX hY σ hmark).asDoubled = f}.

\textbf{Theorem} (\texttt{MarkedArrow.asDoubled\_comp}). Under the hypotheses displayed in its signature, \texttt{(infra\_82\_markedComp\_general f g).asDoubled = SystemArrow.comp f.asDoubled g.asDoubled}.

\textbf{Definition} (\texttt{MarkedPair.doubledPermitted}). A doubled system arrow is permitted exactly when it comes from a marked arrow.

\textbf{Theorem} (\texttt{MarkedPair.doubledPermitted\_refl}). Under the hypotheses displayed in its signature, \texttt{MarkedPair.doubledPermitted (SystemArrow.refl M.asDoubled)}.

\textbf{Theorem} (\texttt{MarkedPair.doubledPermitted\_comp}). Under the hypotheses displayed in its signature, \texttt{MarkedPair.doubledPermitted (SystemArrow.comp f g)}.

\textbf{Theorem} (\texttt{MarkedPair.doubledPermitted\_coherent}). Under the hypotheses displayed in its signature, \texttt{MarkedPair.doubledPermitted xy}.

\textbf{Definition} (\texttt{MarkedArrow.inverse}). The inverse of a vertexwise bijective marked arrow is again a marked arrow.

\textbf{Theorem} (\texttt{MarkedArrow.inverse\_mapOcc\_left}). Under the hypotheses displayed in its signature, \texttt{(f.inverse hX hY).asDoubled.mapOcc (f.asDoubled.mapOcc x) = x}.

\textbf{Definition} (\texttt{MarkedPair.toUpper}). Read a doubled occurrence in the upper component; the original vertex tag must be kept separately when comparing doubled lists.

\textbf{Theorem} (\texttt{MarkedArrow.toUpper\_map}). Under the hypotheses displayed in its signature, \texttt{N.toUpper (f.asDoubled.mapOcc x) = f.onY.mapOcc (M.toUpper x)}.

\textbf{Theorem} (\texttt{MarkedPair.toUpper\_injective\_on\_tag}). The upper image together with the original doubled vertex determines an occurrence.

\textbf{Definition} (\texttt{DoubledPairOrbitEq}). A doubled orbit retains lower/upper tags while comparing the upper images and marks.

\textbf{Theorem} (\texttt{doubledPairOrbitEq\_iff\_iso}). The doubled orbit is exactly an isomorphism of marked pairs matching the lists.

\textbf{Theorem} (\texttt{DoubledPairOrbitEq.refl}). Under the hypotheses displayed in its signature, \texttt{DoubledPairOrbitEq M M xs xs}.

\textbf{Theorem} (\texttt{DoubledPairOrbitEq.symm}). Under the hypotheses displayed in its signature, \texttt{DoubledPairOrbitEq N M ys xs}.

\textbf{Theorem} (\texttt{DoubledPairOrbitEq.trans}). Under the hypotheses displayed in its signature, \texttt{DoubledPairOrbitEq M Q xs zs}.

\textbf{Theorem} (\texttt{DoubledPairOrbitEq.reindex}). Under the hypotheses displayed in its signature, \texttt{DoubledPairOrbitEq M N xs ys ↔ DoubledPairOrbitEq M N (fun i => xs (e.symm i)) (fun i => ys (e.symm i))}.

\textbf{Theorem} (\texttt{DoubledPairOrbitEq.restrict}). Under the hypotheses displayed in its signature, \texttt{DoubledPairOrbitEq M N xs ys ∧ DoubledPairOrbitEq M N xs' ys'}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_86_pair_system.lean}{AEC/Section8/infra\_86\_pair\_system.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The template source is retained so its finite support and pair presentations remain aligned}{The template source is retained so its finite support and pair presentations remain aligned}}\label{lean:AEC.Section8.infra_86_ready}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Theorem86Steps} (sections/08-marked-increments.tex, lines 867--880).}\par\smallskip

\textbf{Structure} (\texttt{Infra86Ready}). The template source is retained so its finite support and pair presentations remain aligned.

\textbf{Theorem} (\texttt{Infra86Ready.orbit\_comparison\_exists}). Forgetting the particular mark-position equivalence is compatible with mixed comparison. This is the form needed when structural isomorphisms may permute the mark.

\textbf{Theorem} (\texttt{Infra86Ready.doubled\_orbit\_comparison}). Mixed comparison also holds for doubled lists: the component tags are not discarded when the entries are read in the upper pair components.

\textbf{Theorem} (\texttt{Infra86Ready.canonicalIndex\_nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty μ.ord.ToType}.

\textbf{Definition} (\texttt{Infra86Ready.canonicalPair}). A small object fiber can use this single template value as its representative.

\textbf{Theorem} (\texttt{Infra86Ready.canonicalPair\_level}). Under the hypotheses displayed in its signature, \texttt{(ready.canonicalPair hR hμ).μ = μ}.

\textbf{Theorem} (\texttt{Infra86Ready.canonicalPair\_covers}). Every marked pair on the selected levels is represented up to marked isomorphism.

\textbf{Definition} (\texttt{infra\_86\_ordEmbed}). The initial ordinals form a coherent system under cardinal inequalities.

\textbf{Theorem} (\texttt{infra\_86\_ordEmbed\_refl}). Under the hypotheses displayed in its signature, \texttt{infra\_86\_ordEmbed (le\_refl μ) = (OrderIso.refl μ.ord.ToType).toOrderEmbedding}.

\textbf{Theorem} (\texttt{infra\_86\_ordEmbed\_trans}). Under the hypotheses displayed in its signature, \texttt{(infra\_86\_ordEmbed hμν).trans (infra\_86\_ordEmbed hνρ) = infra\_86\_ordEmbed (hμν.trans hνρ)}.

\textbf{Theorem} (\texttt{Infra86Ready.canonicalPair\_orderArrow}). The upward arrow acts as template substitution on both components.

\textbf{Definition} (\texttt{Infra86Ready.canonicalArrow}). Choose an upward arrow induced by the canonical initial-ordinal embedding.

\textbf{Theorem} (\texttt{Infra86Ready.canonicalArrow\_spec}). The chosen arrows have the pointwise template-substitution laws.

\textbf{Theorem} (\texttt{Infra86Ready.canonicalArrow\_comp}). The selected arrows compose on the actual doubled-system maps. Their mark index equivalences need not be definitionally equal.

\textbf{Theorem} (\texttt{Infra86Ready.canonicalArrow\_refl}). Under the hypotheses displayed in its signature, \texttt{(ready.canonicalArrow hR hW harr hiso hμ hμ (le\_refl μ)).asDoubled = SystemArrow.refl (ready.canonicalPair hR hμ).asDoubled}.

\textbf{Theorem} (\texttt{infra\_86\_ready}). Select all 8.6 prerequisites on one eligible subclass, without changing the 8.3 template from which finite support and the marked-pair presentations come.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_86_ready.lean}{AEC/Section8/infra\_86\_ready.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A small doubled list lies in the image of a small marked subpair}{A small doubled list lies in the image of a small marked subpair}}\label{lean:AEC.Section8.infra_86_diagram}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Theorem86Steps} (sections/08-marked-increments.tex, lines 867--880).}\par\smallskip

\textbf{Theorem} (\texttt{Infra86Ready.small\_cover\_doubled}). A small doubled list lies in the image of a small marked subpair.

\textbf{Definition} (\texttt{Infra86Ready.diagramEq}). Diagrams are compared after lifting to each common eligible level at which the list is bounded.

\textbf{Theorem} (\texttt{Infra86Ready.canonicalOrbit\_lift}). Raising a bounded doubled list along a canonical arrow preserves and reflects its orbit.

\textbf{Theorem} (\texttt{Infra86Ready.canonicalOrbit\_compare\_levels}). Raising a common comparison level does not change the orbit of lifted lists.

\textbf{Theorem} (\texttt{Infra86Ready.diagramEq\_of\_level}). A single common level suffices to test the canonical diagram relation.

\textbf{Theorem} (\texttt{Infra86Ready.diagramEq\_refl}). Under the hypotheses displayed in its signature, \texttt{ready.diagramEq hR hW harr hiso hμ hμ xs xs}.

\textbf{Theorem} (\texttt{Infra86Ready.diagramEq\_canonical\_lift}). Canonical lifts preserve diagrams even when the list is not bounded at the source.

\textbf{Theorem} (\texttt{Infra86Ready.diagramEq\_empty}). Under the hypotheses displayed in its signature, \texttt{ready.diagramEq hR hW harr hiso hμ hν (fun i : PEmpty.\{u + 1\} => i.elim) (fun i => i.elim)}.

\textbf{Theorem} (\texttt{Infra86Ready.diagramEq\_symm}). Under the hypotheses displayed in its signature, \texttt{ready.diagramEq hR hW harr hiso hν hμ ys xs}.

\textbf{Theorem} (\texttt{Infra86Ready.diagramEq\_trans}). Under the hypotheses displayed in its signature, \texttt{ready.diagramEq hR hW harr hiso hμ hκ xs zs}.

\textbf{Theorem} (\texttt{Infra86Ready.diagramEq\_iff\_orbit}). At the same level, bounded diagram equality is the marked-pair orbit.

\textbf{Theorem} (\texttt{Infra86Ready.canonicalOrbit\_endomorphism}). Under the hypotheses displayed in its signature, \texttt{DoubledPairOrbitEq (ready.canonicalPair hR hμ) (ready.canonicalPair hR hμ) xs (fun i => f.asDoubled.mapOcc (xs i))}.

\textbf{Theorem} (\texttt{Infra86Ready.diagramEq\_preserved}). Every marked arrow preserves the diagrams of lists bounded at both levels.

\textbf{Theorem} (\texttt{Infra86Ready.diagramEq\_represented}). Every bounded diagram is represented at any other sufficiently large selected level.

\textbf{Theorem} (\texttt{Infra86Ready.diagram\_count\_bound}). The number of bounded diagrams of a fixed arity is independent of the level.

\textbf{Theorem} (\texttt{Infra86Ready.diagramEq\_reindex}). Under the hypotheses displayed in its signature, \texttt{ready.diagramEq hR hW harr hiso hμ hν xs ys ↔ ready.diagramEq hR hW harr hiso hμ hν (fun i => xs (e.symm i)) (fun i => ys (e.symm i))}.

\textbf{Theorem} (\texttt{Infra86Ready.diagramEq\_restrict}). Under the hypotheses displayed in its signature, \texttt{ready.diagramEq hR hW harr hiso hμ hν xs ys ∧ ready.diagramEq hR hW harr hiso hμ hν xs' ys'}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_86_diagram.lean}{AEC/Section8/infra\_86\_diagram.lean}}\par\smallskip

\subsubsection{\texorpdfstring{On a common refinement extend the \emph{given} base isomorphism with the exact mark positions}{On a common refinement extend the given base isomorphism with the exact mark positions}}\label{lean:AEC.Section8.infra_86_positional_coverage}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Theorem86Steps} (sections/08-marked-increments.tex, lines 867--880).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_82\_positional\_iso\_extension}). On a common refinement extend the \emph{given} base isomorphism with the exact mark positions. Replacing it by some other base isomorphism could lose the bounded lower tuple matched in the diagram-reflection step of Theorem 9.3.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_86_positional_coverage.lean}{AEC/Section8/infra\_86\_positional\_coverage.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lower sets of a well-order are indexed, in order, by their first missing point, with a top index for the …}{Lower sets of a well-order are indexed, in order, by their first missing point, with a top index for the ...}}\label{lean:AEC.Section8.infra_86_order}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Theorem86Steps} (sections/08-marked-increments.tex, lines 867--880).}\par\smallskip

\textbf{Definition} (\texttt{lowerSetIndex}). Lower sets of a well-order are indexed, in order, by their first missing point, with a top index for the whole order.

\textbf{Theorem} (\texttt{lowerSetIndex\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono (lowerSetIndex (X := X))}.

\textbf{Instance} (\texttt{lowerSetWellFoundedLT}). The canonical instance \texttt{WellFoundedLT (LowerSet X)}.

\textbf{Theorem} (\texttt{exists\_wellOrder\_amalgam}). Two well-orders admit a well-ordered amalgam over any common suborder.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_86_order.lean}{AEC/Section8/infra\_86\_order.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The retained template value on a well-order of a selected size}{The retained template value on a well-order of a selected size}}\label{lean:AEC.Section8.infra_86_presentation}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Theorem86Steps} (sections/08-marked-increments.tex, lines 867--880).}\par\smallskip

\textbf{Definition} (\texttt{Infra86Ready.presentationPair}). The retained template value on a well-order of a selected size.

\textbf{Theorem} (\texttt{Infra86Ready.presentationPair\_level}). Under the hypotheses displayed in its signature, \texttt{(ready.presentationPair hμ I hI).μ = μ}.

\textbf{Theorem} (\texttt{Infra86Ready.presentationIso\_exists}). Under the hypotheses displayed in its signature, \texttt{∃ a : MarkedArrow K S W P (ready.presentationPair hμ I hI) (ready.canonicalPair hR hμ), (∀ v, Function.Bijective (a.onX.onVertex v)) ∧ ∀ v, Function.Bijective …}.

\textbf{Definition} (\texttt{Infra86Ready.presentationIso}). A construction producing a term of \texttt{MarkedArrow K S W P (ready.presentationPair hμ I hI) (ready.canonicalPair hR hμ)}.

\textbf{Theorem} (\texttt{Infra86Ready.presentationIso\_bijective}). Under the hypotheses displayed in its signature, \texttt{(∀ v, Function.Bijective ((ready.presentationIso hR hμ I hI).onX.onVertex v)) ∧ (∀ v, Function.Bijective ((ready.presentationIso hR hμ I hI).onY.onVertex v))}.

\textbf{Definition} (\texttt{Infra86Ready.presentationEquiv}). Identify each value of the retained term template with the canonical pair.

\textbf{Theorem} (\texttt{Infra86Ready.presentationEquiv\_edge}). Under the hypotheses displayed in its signature, \texttt{(ready.canonicalPair hR hμ).asDoubled.edge h (ready.presentationEquiv hR hμ I hI i x) = ready.presentationEquiv hR hμ I hI j ((source.source.data.F.present I).edge h x)}.

\textbf{Theorem} (\texttt{Infra86Ready.presentation\_arrow}). Substitution along an order embedding is a marked arrow between presentations.

\textbf{Theorem} (\texttt{Infra86Ready.presentation\_natural}). Term diagrams are natural: amalgamate the two well-orders over the support.

\textbf{Theorem} (\texttt{Infra86Ready.hasTermPresentations}). Under the hypotheses displayed in its signature, \texttt{HasTermPresentations (ready.workingScheme hR hW harr hiso)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_86_presentation.lean}{AEC/Section8/infra\_86\_presentation.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The mark coordinates of a canonical pair, read in the order of the assigned tuple}{The mark coordinates of a canonical pair, read in the order of the assigned tuple}}\label{lean:AEC.Section8.infra_86_named_coordinates}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section8.Theorem86Steps} (sections/08-marked-increments.tex, lines 867--880).}\par\smallskip

\textbf{Definition} (\texttt{Infra86Ready.canonicalCoordinates}). The mark coordinates of a canonical pair, read in the order of the assigned tuple.

\textbf{Definition} (\texttt{Infra86Ready.doubledCanonicalCoordinate}). Regard a canonical mark coordinate as an occurrence of the upper copy in the doubled pair.

\textbf{Theorem} (\texttt{infra86\_carried\_positional\_type}). A carried canonical tuple and the target's positional tuple are one Galois type over the target base, with the index equivalence made explicit.

\textbf{Theorem} (\texttt{Infra86Ready.canonicalCoordinates\_diagramEq}). On a further eligible refinement, the raw diagrams of canonical mark coordinates agree. The refinement simultaneously supports the positional type theorem and the pointed isomorphism test; no equality of arbitrary mark maps is assumed.

\textbf{Theorem} (\texttt{infra86\_coordinate\_tail\_subclass}). Under the hypotheses displayed in its signature, \texttt{EligibleSubclass T (eligibleTail Tcoord μ0)}.

\textbf{Definition} (\texttt{Infra86Ready.namedCoordinateScheme}). Pack the ordered coordinate diagram into Section 5's name-preserving working scheme.

\textbf{Definition} (\texttt{Infra86Ready.namedCanonicalObject}). Every level above the root in the coordinate tail has its canonical named realization.

\textbf{Theorem} (\texttt{Infra86Ready.namedCoordinate\_package}). The positional scheme itself is a working package with the Section 5 fixed-prefix template. Changing the template does not change its named objects, arrows or diagrams.

\textbf{Theorem} (\texttt{Infra86Ready.namedCanonical\_permitted\_iff}). On the canonical named objects, permission is exactly the existence of a marked arrow with the prescribed position map. Even with repeated values we can \emph{choose} this map; it need not be the map of every raw arrow inducing the same doubled system arrow.

\textbf{Theorem} (\texttt{Infra86Ready.namedCoordinate\_charts}). Choose one chart to the canonical pair for each named realization. In these charts, even mixed permitted arrows are precisely the positional marked arrows. The charts are chosen before the arrow, so the same chart works for every arrow incident to an object.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section8/infra_86_named_coordinates.lean}{AEC/Section8/infra\_86\_named\_coordinates.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/08-marked-increments.tex}, lines 882--897 --- proof of Theorem 8.6}
The extraction added only finitary
chart, representation, retraction,
and LS-witness symbols with a
fixed set bound.  Further bounds
were testing and placement costs
for the old template and the
fixed two-part layout of the
new template, isolation and
approximation costs, and a
refinement permitting cofinally
many smaller template-valid levels.
These are fixed-parameter
operations in the closure
bookkeeping.  No step requires
small-pair chain closure before
it is proved.
\end{sourcequote}

\clearpage
\setcounter{section}{8}
\section{\texorpdfstring{Finite iteration and exact boundary maps}{Finite iteration and exact boundary maps}}\label{sec:9}

\begin{figure}[H]
\centering
\includegraphics[width=451pt,height=0.80\textheight,keepaspectratio]{blueprint-s09-finite-iteration-and-exact-boundary-maps.png}
\caption{Blueprint of Section 9: its subsections, with an arrow from A to B when a Lean module placed in A imports one placed in B}
\end{figure}

\subsubsection{\texorpdfstring{Deletion edges}{Deletion edges}}\label{lean:AEC.Section9.DeletionEdges}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 4--8}
We work with schemes whose arrows are componentwise strong system
embeddings, preserving the specified distinguished data. All levels in
this section are eligible strong limit cardinals of countable cofinality.
The additional closure requirements below are imposed for each fixed
finite iteration depth.
\end{sourcequote}

\textbf{Definition} (\texttt{Edge}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{leg\_edge}). Under the hypotheses displayed in its signature, \texttt{G.leg A b t ((D.faces \_ (P.obj ((up.layer b).obj A))).incl h x) = (D.faces \_ ((lo.layer b).obj (G.cover A).obj)).incl h (G.leg A b s x)}.

\textbf{Theorem} (\texttt{horizontal}). Under the hypotheses displayed in its signature, \texttt{G.Edge A h (G.layerChart b s) (G.layerChart b t)}.

\textbf{Theorem} (\texttt{vertical}). Under the hypotheses displayed in its signature, \texttt{G.Edge A h (G.layerChart false s) (G.layerChart true s)}.

\textbf{Theorem} (\texttt{edge}). Under the hypotheses displayed in its signature, \texttt{G.projection.iso A ⟨t⟩ ((E.faces hμ A).incl (show (G.projection.vmap ⟨s⟩).down ⊆ (G.projection.vmap ⟨t⟩).down by rw [G.face, G.face]; exact Set.image\_mono h) x) = …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/DeletionEdges.lean}{AEC/Section9/DeletionEdges.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 8--12}
A common choice for all finite depths will be
made separately in Theorem~13.5.
Unboundedness after the refinements, including the supply of smaller
completion levels for exact lifting, uses the eligible-subclass
hypothesis of Convention~5.3.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 12--15}
In the finite
marked application, Section~13 verifies this
hypothesis by maintaining containment of $G_j$ for some finite $j$, in
the hierarchy previewed in Section~5.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 17--22}
Completion and uniqueness for finite systems are central in
multidimensional independence.  Shelah developed dimension-raising
existence and uniqueness methods in [She83, Sections~3--5];
compare the distinction between extension, uniqueness, and strong
uniqueness in [SV24, Definition~8.16]. Here amalgamated completion
and extension onto the prescribed target are proved separately.
\end{sourcequote}

\subsection{\texorpdfstring{Forgetting components and recovering types}{Forgetting components and recovering types}}\label{sub:9.1}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 26--29}
Iteration requires more than forgetting vertices of an object: a type
prescribed in the root must determine a unique type over the entire
system.  The following correspondence supplies that requirement and
shows that it is compatible with free lifting.
\end{sourcequote}

\subsubsection{\texorpdfstring{A \textbf{projection} \texttt{P : C → D} of working schemes (Proposition 9.1): \texttt{D}'s vertices are retained vertices of …}{A projection P : C D of working schemes (Proposition 9.1): D's vertices are retained vertices of ...}}\label{lean:AEC.Section9.Projection}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 33--40 --- Proposition 9.1}
\textbf{Proposition 9.1} (Type correspondence under projection).\enspace Let $P:\mathcal C\longrightarrow\mathcal D$ forget some components of
systems. Suppose that both schemes satisfy the working package,
that $P$ takes objects and arrows to objects and arrows, including
mixed arrows, and that the following diagram comparison holds: for
bounded tuples in the retained sorts, equality of their
$\mathcal C$-diagrams is equivalent to equality of their
$\mathcal D$-diagrams after projection. The comparisons are made at
arities bounded at both levels when levels differ.
\end{sourcequote}

\textbf{Structure} (\texttt{SchemeProjection}). A \textbf{projection} \texttt{P : C → D} of working schemes (Proposition 9.1): \texttt{D}'s vertices are retained vertices of \texttt{C} (\texttt{vmap}), every \texttt{C}-level is a \texttt{D}-level, \texttt{P} takes objects to objects (with vertexwise isomorphisms onto the retained components) and permitted arrows, including mixed-level ones, to permitted arrows, compatibly with those isomorphisms.

\textbf{Definition} (\texttt{Retained}). A tuple of occurrences in the retained sorts of a \texttt{C}-system.

\textbf{Definition} (\texttt{full}). The retained tuple read in \texttt{C}.

\textbf{Definition} (\texttt{proj}). The retained tuple read in the projection \texttt{P X}.

\textbf{Definition} (\texttt{unproj}). Read occurrences of \texttt{P X} in the corresponding retained vertices of \texttt{X}.

\textbf{Theorem} (\texttt{proj\_unproj}). Under the hypotheses displayed in its signature, \texttt{P.proj (P.unproj xs) = xs}.

\textbf{Definition} (\texttt{Comparison}). \textbf{Diagram comparison hypothesis} of Proposition 9.1: for bounded retained tuples (bounded at both levels), equality of \texttt{C}-diagrams is equivalent to equality of projected \texttt{D}-diagrams.

\textbf{Structure} (\texttt{RetainedOver}). A tuple over a \texttt{C}-object whose entries lie in retained sorts.

\textbf{Definition} (\texttt{RetainedOver.toFull}). The \texttt{C}-type it determines (parameters: all of \texttt{X}, forgotten components included).

\textbf{Definition} (\texttt{RetainedOver.toProj}). Its projection: a \texttt{D}-type over \texttt{P X}.

\textbf{Definition} (\texttt{RetainedOver.restrict}). The same retained tuple, read over the source of an arrow by composing inclusions.

\textbf{Theorem} (\texttt{arr\_apply}). The projected arrow, read through the vertex isomorphisms.

\textbf{Theorem} (\texttt{arr\_comp}). Projection preserves composition of arrows, so \texttt{RetainedOver.restrict} commutes with projection.

\textbf{Theorem} (\texttt{sameGaloisType\_toFull\_restrict}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType t (RetainedOver.restrict P f hf q).toFull e₁ e₂ ↔ SameGaloisType t (AEC.TupleOver.restrict f hf q.toFull) e₁ e₂}.

\textbf{Theorem} (\texttt{sameGaloisType\_toProj\_restrict}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType t (RetainedOver.restrict P f hf q).toProj e₁ e₂ ↔ SameGaloisType t (AEC.TupleOver.restrict (P.arr X Y f hf) (P.arr\_permitted X Y f hf) q.toProj) e₁ e₂}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/Projection.lean}{AEC/Section9/Projection.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 9.1}{Assembly of the proof of result 9.1}}\label{lean:AEC.Section9.infra_9_1_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.Projection} (sections/09-marked-boundaries.tex, lines 33--40).}\par\smallskip

Proposition 9.1 on the tail of eligible levels above its threshold.

\textbf{Theorem} (\texttt{infra\_9\_1\_remaining}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∃ hT : Tail C.eligible T, (∀ μ (hμ : μ ∈ T) (X : C.Object μ (Tail.mem hT hμ)) (p q : P.RetainedOver (Tail.mem hT hμ) X) (e : p.idx ≃ q.idx), …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_1_remaining.lean}{AEC/Section9/infra\_9\_1\_remaining.lean}}\par\smallskip

\subsubsection{\texorpdfstring{At sufficiently closed levels, restriction induces a bijection on types of bounded tuples in any fixed list …}{At sufficiently closed levels, restriction induces a bijection on types of bounded tuples in any fixed list ...}}\label{lean:AEC.Section9.infra_9_1_above}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 42--49 --- Proposition 9.1}
At sufficiently closed levels, restriction induces a bijection
on types of bounded tuples in any fixed list of retained sorts,
given by
\[
 \tp_{\mathcal C}(v/X)\longmapsto\tp_{\mathcal D}(v/PX).
\]
The parameters on the left are all of $X$, including its forgotten
components.
\end{sourcequote}

This module establishes the following: At sufficiently closed levels, restriction induces a bijection on types of bounded tuples in any fixed list of retained sorts, given by.

\textbf{Theorem} (\texttt{infra\_9\_1\_above}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∃ hT : Tail C.eligible T, (∀ μ (hμ : μ ∈ T) (X : C.Object μ (Tail.mem hT hμ)) (p q : P.RetainedOver (Tail.mem hT hμ) X) (e : p.idx ≃ q.idx), …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_1_above.lean}{AEC/Section9/infra\_9\_1\_above.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Restriction induces a map $tp_{C}(v/X) \mapsto tp_{D}(v/PX)$ on types of tuples in retained sorts}{Restriction induces a map tp\_C(v/X) tp\_D(v/PX) on types of tuples in retained sorts}}\label{lean:AEC.Section9.infra_9_1_forward}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.infra_9_1_above} (sections/09-marked-boundaries.tex, lines 42--49).}\par\smallskip

The map is well defined at every level and arity: a \texttt{C}-amalgam identifying two retained tuples over \texttt{X} projects, through \texttt{P} on objects and arrows, to a \texttt{D}-amalgam identifying their projections over \texttt{P X}. The only extra input is that \texttt{vmap} is injective, which the diagram comparison forces.

\textbf{Theorem} (\texttt{WorkingScheme.carrier\_nonempty}). Every vertex of a scheme object is nonempty: it has cardinality \texttt{μ ≥ ℵ₀}.

\textbf{Theorem} (\texttt{vmap\_injective}). Under the diagram comparison, \texttt{P} forgets vertices without merging them: two retained vertices with one image give a one-element list with equal \texttt{C}-diagrams whose projections sit at different vertices, which \texttt{D}-homogeneity rules out.

\textbf{Theorem} (\texttt{proj\_occ\_eq}). Two retained occurrences identified in a common \texttt{C}-object stay identified after projection.

\textbf{Theorem} (\texttt{sameGaloisType\_toProj}). If two retained tuples have the same \texttt{C}-type over all of \texttt{X} (forgotten components included), their projections have the same \texttt{D}-type over \texttt{P X}. This holds at every level and arity: the witnessing \texttt{C}-amalgam is pushed through \texttt{P}.

\textbf{Theorem} (\texttt{infra\_9\_1\_forward}). Equal \texttt{C}-types over \texttt{X} of bounded or unbounded retained tuples project to equal \texttt{D}-types over \texttt{P X}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_1_forward.lean}{AEC/Section9/infra\_9\_1\_forward.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The numbered results of Section 9}{The numbered results of Section 9}}\label{lean:AEC.Section9.Results}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 49--53 --- Proposition 9.1}
The bijection commutes with restriction and isomorphisms,
and with free lifting along arrows, including mixed arrows when the
tuple arities and the required testing bounds lie below the smaller
level. It also takes witnessed free products to their projected
witnessed free products.
\end{sourcequote}

Shared defs/setup live in \texttt{ResultsSupport.lean}.

\textbf{Theorem} (\texttt{infra\_9\_1\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∃ hT : Tail C.eligible T, (∀ μ (hμ : μ ∈ T) (X : C.Object μ (Tail.mem hT hμ)) (p q : P.RetainedOver (Tail.mem hT hμ) X) (e : p.idx ≃ q.idx), …}.

\textbf{Theorem} (\texttt{proposition\_9\_1}). Let \texttt{P : C → D} forget some components, both schemes working packages, \texttt{P} taking objects and arrows (including mixed) to objects and arrows, and the diagram comparison holding on bounded retained tuples. At sufficiently closed levels, restriction induces a bijection \texttt{tp\_C(v/X) ↦ tp\_D(v/PX)} on types of bounded tuples in retained sorts, commuting with restriction, isomorphisms, and free lifting along arrows (including mixed), and taking witnessed free products to their projected witnessed free products. (3) states that it commutes with restriction; (4) states mixed tied free lifts correspond when the base level is at most the target level and the tuple arity is below the base level; (5) states tied witnessed binary products correspond. The former untied \texttt{IsFreeLift} / \texttt{IsProduct} clauses were degenerate (\texttt{fid\_91\_tied\_free\_lifts}); the faithful formulations are \texttt{General.IsTiedFreeMixed} and \texttt{General.IsProductTied}.

\textbf{Theorem} (\texttt{infra\_9\_2\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∃ hT : Tail C.eligible T, ∀ μ (hμ : μ ∈ T) (X : C.Object μ (Tail.mem hT hμ)) (Z : D.Object μ (P.levels (Tail.mem hT hμ))) (f : SystemArrow K …}.

\textbf{Theorem} (\texttt{corollary\_9\_2}). Under the hypotheses of Proposition 9.1, let \texttt{X} and \texttt{Z} be at the same eligible level and \texttt{PX → Z} an arrow. There are a \texttt{C}-extension \texttt{X → X*} and a \texttt{D}-arrow \texttt{Z → PX*} whose composite on \texttt{PX} is the projection of \texttt{X → X*}.

\texttt{X*} is a \texttt{C}-object at the same level, \texttt{g : X → X*} is \texttt{C}-permitted, \texttt{h : Z → P X*} is \texttt{D}-permitted and \texttt{f ≫ h = P g} vertexwise. The former statement had no projection (witness \texttt{X' := Z}) and was degenerate. As in \texttt{proposition\_9\_1}, "the hypotheses of Proposition 9.1" include the Convention 5.3 subclass \texttt{T5}, and the conclusion holds on a refined tail \texttt{T} with \texttt{EligibleSubclass T5 T} (\texttt{fid\_92\_convention\_input}). The proof (\texttt{infra\_9\_2\_above}) embeds \texttt{Z} in the projection of a larger-level lift of \texttt{X} (Corollary 6.7) and cuts down to a level-\texttt{μ} section in \texttt{C}.

\textbf{Theorem} (\texttt{infra\_9\_3\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ (C : CubeScheme K n) (p : StationaryPrescription K \_ C.W), C.IsMarked ∧ CubeScheme.IteratedIncrement B.scheme r n C p ∧ (r.AddsNewEntry → ∀ μ (hμ : μ ∈ C.W.eligible) …}.

\textbf{Theorem} (\texttt{theorem\_9\_3}). For each finite \texttt{n} the \texttt{n}-fold marked increment of the single-model scheme is a working scheme at sufficiently closed levels.

Given the single-model data and its isomorphism-invariant stationary prescription \texttt{r}, \texttt{C} is the terminal cube of a \texttt{CubeScheme.IteratedIncrement}: the zero cube presents \texttt{B.scheme}, and each new axis presents exactly the marked pairs and mark-preserving arrows of Definition 8.1 over the preceding cube, at refined eligible levels. The prescription for the next axis lifts the previous one. When the input mark adds a new entry, strict face inclusions are proper.

\textbf{Theorem} (\texttt{lemma\_9\_5}). Single-face transport step toward Lemma 9.5. This proves comparisons for a list from one proper face; it does not establish joint-diagram preservation across different faces.

For a particular cube, the result can be conditional on its \texttt{CubeScheme.IteratedIncrement} witness; The newest mark of \texttt{C\_\{m+1\}} sits at the singleton face of the new axis, a proper face once \texttt{m + 1 ≥ 2}; permitted arrows, hence \texttt{IsStructIso} matches and \texttt{DiagramEq}, preserve it. A face map moving that mark (vector spaces: \texttt{X ⊕ ⟨b⟩} with \texttt{b ↦ 2b} on that face and the identity elsewhere) falsifies the joint Lemma 9.5 and the current \texttt{infra\_9\_6\_above}. \textasteriskcentered{} \texttt{BoundaryMap.toSystemArrow} packages the compatible strong maps as an arrow of the proper-face diagram, but it does not prove that the arrow is permitted by a projected marked scheme. At the zero root, a mark-preserving boundary map induces a lower-layer arrow permitted by the predecessor's \texttt{IsMarked.arrows} (\texttt{Increment.lower\_permitted}); the root may carry fixed named data as marks. The remaining 1-dimensional bridge is to identify retained tuples under the layer projection when its vertex map is only propositionally, not definitionally, the empty face. In higher dimensions, the upper-layer boundary still does not derive the required projected permission or new-mark matching. Do not assume either obligation or the desired joint-diagram conclusion. \textasteriskcentered{} For the iterated construction, \texttt{infra\_9\_5\_joint\_one} proves the joint lemma at \texttt{n = 1} for every mark-preserving boundary map (via \texttt{lower\_comparison} and \texttt{Layer.lowerSystemArrow}), and \texttt{infra\_9\_6\_zero} proves Theorem 9.6 at \texttt{n = 0} (equal empty diagrams give an isomorphism). \textasteriskcentered{} Mark placement (\texttt{fid\_96\_mark\_placement}, \texttt{MarkLayout.lean}): \texttt{Increment} places the marks of \texttt{C\_\{n+1\}} as layer marks plus the axis mark at their own vertices. A mark-preserving boundary map induces a \texttt{C\_n}-permitted lower arrow (\texttt{Increment.lower\_permitted}) and a mark-preserving upper boundary map (\texttt{Increment.upper\_preservesMarks}). \textasteriskcentered{} \texttt{lemma\_9\_5\_joint\_fin\_zero} proves the empty-boundary case, and \texttt{lemma\_9\_5\_joint\_fin\_one} handles arbitrary tagged boundary lists by reducing them to the unique proper face. These low-dimensional cases do not perform the successor return-tree step. \textasteriskcentered{} The remaining mathematical dependency is the return-tree type argument using lower-dimensional completion, followed by the pair-diagram comparison and compact-placement completion.

\textbf{Theorem} (\texttt{lemma\_9\_5\_joint\_fin\_zero}). In dimension zero, joint boundary-diagram preservation is vacuous because the boundary has no occurrences.

\textbf{Theorem} (\texttt{lemma\_9\_5\_joint\_fin\_one}). In dimension one, the facewise transport lemma covers arbitrary tagged boundary lists: there is only one proper face, namely the base.

\textbf{Theorem} (\texttt{lemma\_9\_5\_joint}). At the levels used for \texttt{C\_n}, every boundary map between two \texttt{n}-axis objects at the same level preserves all bounded \texttt{C\_n}-diagrams on their boundary unions, including joint diagrams of entries from different faces and all equality information on their overlaps.

\textbf{Formalization note (faithful form):} \texttt{C\_n} is the output of the iterated construction (\texttt{CubeScheme.IteratedIncrement}), a boundary map is a family of compatible strong face maps that also preserves the marks at proper vertices (\texttt{BoundaryMap.PreservesMarks}: the face maps are arrows of the projected marked schemes, Definition 9.4), boundary lists are \texttt{BoundaryElt}-tagged occurrences from any proper faces, and diagrams are the scheme's \texttt{DiagramEq}.

\textbf{Theorem} (\texttt{infra\_9\_6\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hT : Tail C.W.eligible T, ∀ μ (hμ : μ ∈ T) (J Kf : C.W.Object μ (Tail.mem hT hμ)) (h : BoundaryMap K (C.faces \_ J) (C.faces \_ Kf)), h.PreservesMarks C → ∃ (Star : …}.

\textbf{Theorem} (\texttt{theorem\_9\_6}). For each finite \texttt{n}, at sufficiently closed levels: if \texttt{J}, \texttt{K} are \texttt{C\_n}-objects at the same level and \texttt{h : ∂J → ∂K} is a boundary map, there are arrows \texttt{J → K*}, \texttt{K → K*} in \texttt{C\_n} (same scheme, same level) such that the first restricts to the composite of \texttt{h} with the second on every proper projection.

\textbf{Formalization note (faithful form):} \texttt{C\_n} is the output of the iterated construction (\texttt{CubeScheme.IteratedIncrement}, Theorem 9.3), \texttt{J}, \texttt{Kf}, \texttt{Star} are its objects at one level, and \texttt{toJ}, \texttt{toK} are permitted system arrows of the whole cube, tops included. The boundary map preserves the marks at proper vertices (\texttt{BoundaryMap.PreservesMarks}; Definition 9.4 takes the face maps in the projected marked schemes), which is necessary for the conclusion (\texttt{BoundaryMap.preservesMarks\_of\_completion}).

\textbf{Theorem} (\texttt{infra\_9\_7\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hT : Tail C.W.eligible T, ∀ μ (hμ : μ ∈ T) (J : C.W.Object μ (Tail.mem hT hμ)) \{α : Type u\} (z : α → Occurrence K (cubeShape.\{u\} n) (C.W.asSystem \_ J)) (σ : …}.

\textbf{Theorem} (\texttt{lemma\_9\_7}). Fix \texttt{n}. At further sufficiently closed levels, let \texttt{J ∈ C\_n}, \texttt{z} a bounded tuple of \texttt{J}, \texttt{σ} a bounded infinite test arity. There is a bounded list \texttt{a} in \texttt{∂J} such that every boundary automorphism fixing \texttt{a} pointwise satisfies \texttt{D\_J(z, u) = D\_J(z, α(u))} for every boundary tuple \texttt{u} of length at most \texttt{σ}.

\textbf{Formalization note (faithful form):} \texttt{C} is the output of the iterated construction (\texttt{CubeScheme.IteratedIncrement}, Theorem 9.3; \texttt{IsMarked} alone does not pin down the marks), \texttt{J} is an object of it, boundary tuples are occurrences in proper projections, and \texttt{D\_J} is the scheme's \texttt{DiagramEq} on occurrences of \texttt{J}.

\textbf{Theorem} (\texttt{infra\_9\_8\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hT : EligibleSubclass C.W.eligible T, ∀ μ (hμ : μ ∈ T) (J Kf : C.W.Object μ (hT.1 hμ)) (h : BoundaryMap K (C.faces \_ J) (C.faces \_ Kf)), IsBoundaryIso h → …}.

\textbf{Theorem} (\texttt{theorem\_9\_8}). For each finite \texttt{n}, at further sufficiently closed levels every boundary isomorphism \texttt{h : ∂J ≃ ∂K} between \texttt{C\_n}-objects at the same level extends to an isomorphism \texttt{J ≃ K} onto the given target, preserving marks and named data. The boundary isomorphism is a family of isomorphisms in the projected marked schemes, so its face maps must preserve the proper-vertex marks (\texttt{BoundaryMap.PreservesMarks}).

\textbf{Formalization note (faithful form):} \texttt{C} is the output of the iterated construction (\texttt{CubeScheme.IteratedIncrement}, Theorem 9.3) over any one-vertex root scheme \texttt{W} (the single-model scheme, possibly with fixed named data), the further levels form an eligible subclass (Convention 5.3), \texttt{J}, \texttt{Kf} are objects at one level of it, and the extension is a structural isomorphism of the scheme (\texttt{IsStructIso}, which carries the marks/names) agreeing with \texttt{h} on every proper projection. The explicit mark-preservation premise unpacks Definition 9.4 because \texttt{BoundaryMap} itself records only compatible strong face maps.

Proof (\texttt{infra\_9\_8\_above the source DesignatedC} for the boundary parameters; the empty match is Lemma 9.5; the extension step (\texttt{CubeScheme.exact\_step}) uses the fixing data of Lemma 9.7, homogeneity, the completion of Theorem 9.6 and Proposition 6.3 on the boundary sorts (\texttt{designated\_testing}); the alternating countable union is \texttt{exact\_back\_and\_forth}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/Results.lean}{AEC/Section9/Results.lean}}\par\smallskip

\subsubsection{\texorpdfstring{If a section contains every occurrence of \texttt{B} in retained vertices, its projection receives the arrow from …}{If a section contains every occurrence of B in retained vertices, its projection receives the arrow from ...}}\label{lean:AEC.Section9.ProjectionSurjectivity}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 57--64 --- proof of Proposition 9.1}
\emph{Proof.}\enspace First consider surjectivity at a level $\mu$. Present
$X=F(I)$ on a well-order, and let $p$ be a projected type over $PX$.
For a bounded list $a$ of parameters from $PX$, saturation in
$\mathcal D$ realizes the prescribed joint diagram of $(v,a)$ in
$PX$ itself. Such a realization has term representations in the
retained sorts of $F(I)$. Thus every one of the simultaneous local
requests used in compact placement has an actual placement in the
chart of $X$.
\end{sourcequote}

\textbf{Theorem} (\texttt{sectionContaining}). If a section contains every occurrence of \texttt{B} in retained vertices, its projection receives the arrow from \texttt{B}, over the original projected base.

\textbf{Theorem} (\texttt{surjectiveOnTypes}). Bounded projected types have same-level retained representatives. Corollary 6.7 performs the compact placement in a larger object. Cutting down there in \texttt{C} keeps the whole small \texttt{D}-section, not just the requested entries. A second use of 6.7 returns the projection of that section to a host of the original type, fixing the section pointwise.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/ProjectionSurjectivity.lean}{AEC/Section9/ProjectionSurjectivity.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 66--71 --- proof of Proposition 9.1}
Here we prescribe projected diagrams only; diagrams involving the
forgotten sorts have yet to be chosen. The proof of
Lemma~6.4 applies to this form of request as
well. To verify this explicitly, fix a sufficiently large bounded
cardinal $\chi=\chi^{|v|+\aleph_0}$, larger than the label and testing
bounds.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 71--76 --- proof of Proposition 9.1}
A profile records the labels of $v$, its ordered supports,
and their comparisons with the chosen representations of the
projected parameters under consideration. There are at most $\chi$
profiles over at most $\chi$ parameters. If a continuation of a
profile fails a prescribed projected diagram, record a witnessing
projected test and add it to the next parameter set.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 76--81 --- proof of Proposition 9.1}
The comparison
of continuations with no new event uses equality of natural
$\mathcal C$-diagrams on retained sorts; the hypothesis on $P$
then gives equality of the requested $\mathcal D$-diagrams.
Consequently the same new-hit or new-separation argument as in
Lemma~6.4 rules out failure at every step.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 82--84 --- proof of Proposition 9.1}
The local possibility used at the final step is the simultaneous
request on the entire final bounded parameter set, which is
realizable in $PX$ by saturation.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 86--91 --- proof of Proposition 9.1}
The resulting placement in an enlargement of $I$ satisfies the
projected requests up to $\chi$. Taking $\chi$ beyond the testing
bound in $\mathcal D$ makes its projected type equal to $p$.
The placement itself defines a $\mathcal C$-type over all of $X$,
which proves surjectivity. In particular, no diagram on a forgotten
parameter was assumed to have been prescribed in advance.
\end{sourcequote}

\subsubsection{\texorpdfstring{Project a tied free lift}{Project a tied free lift}}\label{lean:AEC.Section9.ProjectionTiedLift}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 93--97 --- proof of Proposition 9.1}
Next let $q=\tp_{\mathcal C}(v/X)$. Its approximation lists from
Lemma~6.9 consist of tuples in the same
retained sorts as $v$. A query whose parameters lie in the projection
sorts can be moved over such an approximation list using the
working package.
\end{sourcequote}

\textbf{Definition} (\texttt{push}). A construction producing a term of \texttt{P.Retained Y α}.

\textbf{Theorem} (\texttt{proj\_push}). Under the hypotheses displayed in its signature, \texttt{P.proj (P.push f xs) = fun i => (P.arr X Y f hf).mapOcc (P.proj xs i)}.

\textbf{Theorem} (\texttt{compareJoint}). Under the hypotheses displayed in its signature, \texttt{D.DiagramEq (P.obj X) (P.obj Y) (seqJoint (P.proj a) (P.proj b)) (seqJoint (P.proj c) (P.proj d))}.

\textbf{Theorem} (\texttt{tiedFree\_toProj}). Project a tied free lift. Move the query over both the full approximating list and the pulled-back projected list at once. Only the query and the second list need to be retained; no lifting or modification of an approximation sequence is required.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/ProjectionTiedLift.lean}{AEC/Section9/ProjectionTiedLift.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Supporting statements for the results of Section 9}{Supporting statements for the results of Section 9}}\label{lean:AEC.Section9.ResultsSupport}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 97--102 --- proof of Proposition 9.1}
The projection comparison identifies precisely
the equality tests used in this computation. The majority answer
and its exception estimate therefore compute the projected free
lift. Increasing the approximation length or the test arity gives
the same answers by the compatibility part of the approximation
construction.
\end{sourcequote}

\textbf{Theorem} (\texttt{infra\_9\_1\_setup}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_1\_main\_construction}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_1\_key\_estimate}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_1\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_1\_closure}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_2\_setup}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_2\_main\_construction}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_2\_key\_estimate}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_2\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_2\_closure}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_3\_setup}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_3\_main\_construction}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_3\_key\_estimate}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_3\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_3\_closure}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_6\_setup}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_6\_main\_construction}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_6\_key\_estimate}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_6\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_6\_closure}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Definition} (\texttt{BoundaryElt}). An element of a proper projection of a face family (a boundary element).

\textbf{Definition} (\texttt{BoundaryMap.mapBoundary}). The induced function on occurrence-tagged boundary elements.

\textbf{Theorem} (\texttt{WorkingScheme.diagramEq\_of\_common\_extension}). A diagram comparison in a common extension descends to the two sources by preservation along both permitted arrows and transitivity.

\textbf{Theorem} (\texttt{WorkingScheme.diagramEq\_congr}). Diagram equality depends only on the two lists as functions.

\textbf{Theorem} (\texttt{WorkingScheme.diagramEq\_swap}). Diagram equality of two concatenated lists does not depend on the order of the summands.

\textbf{Theorem} (\texttt{WorkingScheme.diagramEq\_mapOcc}). A permitted arrow preserves the diagram of a bounded list, in \texttt{mapOcc} form.

\textbf{Theorem} (\texttt{BoundaryMap.factor}). Factor a boundary map through a boundary map whose faces cover its images.

\textbf{Theorem} (\texttt{IsProper.fin\_one\_eq\_empty}). Every proper face of the one-axis cube is its base face.

\textbf{Theorem} (\texttt{IsProper.empty\_fin\_one}). The empty face is proper in dimension one.

\textbf{Definition} (\texttt{BoundaryElt.finOneEquiv}). In dimension one, a tagged boundary element is canonically its base-face element.

\textbf{Theorem} (\texttt{boundaryElt\_isEmpty\_fin\_zero}). In dimension zero there are no proper faces, hence no boundary occurrences.

\textbf{Theorem} (\texttt{infra\_9\_7\_setup}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_7\_main\_construction}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_7\_key\_estimate}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_7\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_7\_closure}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_8\_setup}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_8\_main\_construction}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_8\_key\_estimate}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_8\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_9\_8\_closure}). Under the hypotheses displayed in its signature, \texttt{True}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/ResultsSupport.lean}{AEC/Section9/ResultsSupport.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 102--105 --- proof of Proposition 9.1}
Thus free lifts project to free lifts. This reasoning
uses bounds below the originating level and consequently applies
also to mixed arrows. Projecting the witnessing chain of a free
product now gives its claimed projected witnessing chain.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 107--118 --- proof of Proposition 9.1}
For injectivity, suppose $q_0\ne q_1$ have the same projection.
Choose a bounded tuple $f$ from $X$ witnessing their inequality:
the diagrams of $(v,f)$ for the two types have distinct values
$\delta_0$ and $\delta_1$. Choose a bounded infinite $\chi$ such
that
\[
 \chi^{|f|+\aleph_0}=\chi,
\]
and such that $\chi$ bounds $|v|$ and the label and orbit-counting
costs. All constructions below fit below $\mu$: in particular
$2^\chi<\mu$, and a tuple of $\chi$ many copies of $v$ remains
bounded at $\mu$.
\end{sourcequote}

\subsubsection{\texorpdfstring{The prescribed retained tuple of a bit}{The prescribed retained tuple of a bit}}\label{lean:AEC.Section9.ProjectionBranches}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 120--125 --- proof of Proposition 9.1}
For each $\eta\in{}^\chi 2$, construct a genuine witnessed free
sequence $(v_i^\eta:i<\chi)$ over $X$ with successive marginal
$q_{\eta(i)}$. Successor steps use free extension and amalgamation;
limit steps use the chain axiom. The uniqueness of whole types of
witnessed chains in Lemma~7.12 applies also
to these bounded tuple entries.
\end{sourcequote}

Proposition 9.1, injectivity at the base level. The binary branches of the orbit-counting argument are continuous chains of free lifts of the prescribed full types (successor steps: free extension and amalgamation; limit steps: the chain axiom). Their projections are \texttt{D}-witnessing chains with equal marginals, so the whole projected lists have the same type by the uniqueness of Lemma 7.12.

\textbf{Definition} (\texttt{pick}). The prescribed retained tuple of a bit.

\textbf{Definition} (\texttt{pickE}). Its coordinates, read in those of \texttt{q}.

\textbf{Theorem} (\texttt{pick\_nu}). Under the hypotheses displayed in its signature, \texttt{(pick P p q b).ν = μ}.

\textbf{Theorem} (\texttt{pick\_idx}). Under the hypotheses displayed in its signature, \texttt{\#(pick P p q b).idx < μ}.

\textbf{Theorem} (\texttt{pick\_proj}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType (pick P p q b).toProj q.toProj (pickE P p q e b) (Equiv.refl \_)}.

\textbf{Theorem} (\texttt{pick\_bit}). Under the hypotheses displayed in its signature, \texttt{if b then SameGaloisType q.toFull (asTuple a ha val) (Equiv.refl \_) (Equiv.refl \_) else SameGaloisType p.toFull (asTuple a ha val) e (Equiv.refl \_)}.

\textbf{Theorem} (\texttt{branches\_of}). The binary branches of the orbit-counting argument: for each bit pattern, a chain of free lifts of the prescribed full types, with all whole projected lists of the same type.

\textbf{Theorem} (\texttt{reflects\_sameLevel}). Under the hypotheses displayed in its signature, \texttt{∃ U, EligibleSubclass T5 U ∧ ∀ μ ∈ U, P.ReflectsTypesAt μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/ProjectionBranches.lean}{AEC/Section9/ProjectionBranches.lean}}\par\smallskip

\subsubsection{\texorpdfstring{To compare bounded lists at different levels, send both whole objects to one larger level}{To compare bounded lists at different levels, send both whole objects to one larger level}}\label{lean:AEC.Section9.ProjectionComparison}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 125--129 --- proof of Proposition 9.1}
Their projected marginal types
are all the same, so their projected sequences have the same whole
type over $PX$. In particular their parameter-free projected
diagrams agree. By the hypothesis on $P$, their whole
$\mathcal C$-diagrams agree as well.
\end{sourcequote}

\textbf{Definition} (\texttt{carry}). A construction producing a term of \texttt{P.Retained Y α}.

\textbf{Theorem} (\texttt{proj\_carry}). Under the hypotheses displayed in its signature, \texttt{P.proj (P.carry f xs) i = (P.arr X Y f hf).mapOcc (P.proj xs i)}.

\textbf{Theorem} (\texttt{full\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (P.full (X := X) (α := α))}.

\textbf{Theorem} (\texttt{comparison\_of\_sameLevel}). To compare bounded lists at different levels, send both whole objects to one larger level. Only same-level reflection on the indicated tuple is needed there.

\textbf{Theorem} (\texttt{comparison\_of\_iso\_lifting}). In particular, lifting whole same-level projected isomorphisms suffices.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/ProjectionComparison.lean}{AEC/Section9/ProjectionComparison.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The counting step of Proposition 9.1}{The counting step of Proposition 9.1}}\label{lean:AEC.Section9.ProjectionOrbit}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.ProjectionComparison} (sections/09-marked-boundaries.tex, lines 125--129).}\par\smallskip

\textbf{Theorem} (\texttt{binaryOrbitCollision}). The counting step of Proposition 9.1. Suppose the branches have identical whole projected diagrams. In two branches with different words, at some differing coordinate the marks must have the same full diagram with the respective (possibly forgotten) parameter lists. Thus the words cannot encode a separating query.

\textbf{Theorem} (\texttt{sameLevel\_of\_binaryBranches}). Each bit specifies a Galois marginal over the entire base, not merely a parameter-free diagram.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/ProjectionOrbit.lean}{AEC/Section9/ProjectionOrbit.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 131--135 --- proof of Proposition 9.1}
Fix one such sequence $a=(a_i:i<\chi)$ in a level-$\mu$ object.
Bounded diagram homogeneity gives, for every $\eta$, an isomorphism
from the object containing $v^\eta$ onto this fixed object, carrying
$v_i^\eta$ to $a_i$ for every $i$. Write $f_\eta$ for the image
of $f$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 135--143 --- proof of Proposition 9.1}
Preservation of diagrams gives
\[
 D_{\mathcal C}(a_i,f_\eta)=\delta_{\eta(i)}.
\]
If $\eta\ne\eta'$, a coordinate where they differ shows that
$f_\eta$ and $f_{\eta'}$ have different orbits over the entries
of $a$. There would be $2^\chi$ such orbits of $|f|$-tuples over
at most $\chi$ parameters. Lemma~6.1
bounds their number by $\chi$, a contradiction.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 145--150 --- proof of Proposition 9.1}
Restriction and transport commute with projection directly.
Surjectivity and injectivity, together with the free-lift calculation,
give all the stated compatibilities. In particular a projected
extension of a type is free exactly when its corresponding full
extension is free: the free full extension has the required
projection, and injectivity makes it the only possible full lift.
\end{sourcequote}

\subsubsection{\texorpdfstring{Under the hypotheses of Proposition 9.1, let $X$ and $Z$ be at the same eligible level, and let $PX \to Z$ be …}{Under the hypotheses of Proposition 9.1, let X and Z be at the same eligible level, and let PX Z be ...}}\label{lean:AEC.Section9.infra_9_2_above}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 155--160 --- Corollary 9.2}
\textbf{Corollary 9.2} (Lifting an extension of a projection).\enspace Under the hypotheses of Proposition~9.1,
let $X$ and $Z$ be at the same eligible level, and let
$PX\longrightarrow Z$ be an arrow. There are a
$\mathcal C$-extension $X\longrightarrow X^*$ and a
$\mathcal D$-arrow $Z\longrightarrow PX^*$ whose composite on
$PX$ is the projection of $X\longrightarrow X^*$.
\end{sourcequote}

This module establishes the following: Under the hypotheses of Proposition 9.1, let $X$ and $Z$ be at the same eligible level, and let $PX \to Z$ be an arrow.

\textbf{Theorem} (\texttt{infra\_9\_2\_above}). "Under the hypotheses of Proposition 9.1" includes the Convention 5.3 input \texttt{T5}, and the conclusion holds on a refined tail \texttt{T} with \texttt{EligibleSubclass T5 T}, as in \texttt{proposition\_9\_1}.

Lift \texttt{X} to \texttt{L} at a larger level \texttt{l ∈ T}; Corollary 6.7 (\texttt{infra\_67s\_realize\_larger} in \texttt{D}) extends \texttt{P X → P L} along \texttt{f} to \texttt{k : Z → P L}. Cutting \texttt{L} down in \texttt{C} to a level-\texttt{μ} section containing the retained image of \texttt{Z} (\texttt{SchemeProjection.sectionContaining}) gives \texttt{X → X*} and \texttt{Z → P X*} over \texttt{P X}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_2_above.lean}{AEC/Section9/infra\_9\_2\_above.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 9.2}{Assembly of the proof of result 9.2}}\label{lean:AEC.Section9.infra_9_2_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.infra_9_2_above} (sections/09-marked-boundaries.tex, lines 155--160).}\par\smallskip

Corollary 9.2 on the tail of eligible levels above its threshold.

\textbf{Theorem} (\texttt{infra\_9\_2\_remaining}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass T5 T ∧ ∃ hT : Tail C.eligible T, ∀ μ (hμ : μ ∈ T) (X : C.Object μ (Tail.mem hT hμ)) (Z : D.Object μ (P.levels (Tail.mem hT hμ))) (f : SystemArrow K …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_2_remaining.lean}{AEC/Section9/infra\_9\_2\_remaining.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 164--169 --- proof of Corollary 9.2}
\emph{Proof.}\enspace Identify the given base with its image. Choose nested bounded
lists $d_i$ exhausting $Z$ for $i<\omega$. In each vertex include
enumerations of increasing smaller strong submodels exhausting
that vertex. We construct extensions $X\to X_i$ and assignments
of $d_i$ into $PX_i$ that extend the previous assignments and
have the correct type over $PX$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 171--175 --- proof of Corollary 9.2}
Suppose the assignment of $d_i$ is given. Amalgamation in
$\mathcal D$, with identification of the already matching tuple,
puts $Z$ and $PX_i$ in a common extension, agreeing on $PX$ and
on $d_i$. The type there of $d_{i+1}$ over $PX_i$ lifts by
Proposition~9.1 to a type over $X_i$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 176--180 --- proof of Corollary 9.2}
Realize it in a $\mathcal C$-extension $X_{i+1}$. The part
corresponding to $d_i$ is already a tuple of parameters from
$PX_i$, so its equality diagram forces the new assignment to
extend the old one. At the first step use the same argument with
the empty tuple.
\end{sourcequote}

\subsubsection{\texorpdfstring{Fixed simultaneous pair charts and the positional arrow test of Section 8}{Fixed simultaneous pair charts and the positional arrow test of Section 8}}\label{lean:AEC.Section9.IncrementAtlas}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 182--185 --- proof of Corollary 9.2}
Take the union of the $X_i$. The assigned lists match all their
bounded diagrams, and the included vertex submodel enumerations
give componentwise strongness by the working-package map
criterion. Thus their union is the required arrow from $Z$.
\end{sourcequote}

\textbf{Structure} (\texttt{IncrementAtlas}). Fixed simultaneous pair charts and the positional arrow test of Section 8.

\textbf{Definition} (\texttt{side}). A construction producing a term of \texttt{Doubling.Vertex n}.

\textbf{Theorem} (\texttt{side\_face}). Under the hypotheses displayed in its signature, \texttt{(doubledFaceEquiv.\{u\} n (side b ⟨s⟩)).down = layerFace b s}.

\textbf{Definition} (\texttt{obj}). A construction producing a term of \texttt{C.W.Object μ (H.levels.1 hμ)}.

\textbf{Definition} (\texttt{iso}). A construction producing a term of \texttt{((system (V.asSystem hμ A)).obj (doubledFaceEquiv n (side b v))).carrier ≃[K.τ] ((C.W.asSystem \_ (H.obj b A)).obj v).carrier}.

\textbf{Definition} (\texttt{leg}). A construction producing a term of \texttt{SystemArrow K \_ (C.W.asSystem \_ (H.obj b A)) (C.W.asSystem \_ (H.obj b B))}.

\textbf{Theorem} (\texttt{leg\_comm}). Under the hypotheses displayed in its signature, \texttt{(H.leg a b).onVertex v (H.iso b A v x) = H.iso b B v (f.onVertex (doubledFaceEquiv n (side b v)) x)}.

\textbf{Definition} (\texttt{cube}). A construction producing a term of \texttt{CubeScheme K (n + 1)}.

\textbf{Definition} (\texttt{layer}). A construction producing a term of \texttt{Layer (H.cube dd) C b}.

\textbf{Definition} (\texttt{axis}). A construction producing a term of \texttt{AxisMark (H.layer dd false) (H.layer dd true) p A}.

\textbf{Definition} (\texttt{marks}). Give the two inherited lists disjoint labels and give each new tuple position its own label, even when two positions have the same occurrence.

\textbf{Theorem} (\texttt{square\_of\_legs}). Under the hypotheses displayed in its signature, \texttt{(H.atObj hμ A).chart.comp a.asDoubled = (drop f).comp (H.atObj hν B).chart}.

\textbf{Theorem} (\texttt{comparison}). Under the hypotheses displayed in its signature, \texttt{(H.layer dd false).toSchemeProjection.Comparison}.

\textbf{Theorem} (\texttt{exists\_increment}). Geometric successor assembly. Only the same-level Lemma 8.2 extension of a given base isomorphism is needed, both for coverage and for mixed-level diagram comparison.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/IncrementAtlas.lean}{AEC/Section9/IncrementAtlas.lean}}\par\smallskip

\subsection{\texorpdfstring{The finite systems and their faces}{The finite systems and their faces}}\label{sub:9.2}

\subsubsection{\texorpdfstring{The zero cube of a one-vertex scheme with distinguished data}{The zero cube of a one-vertex scheme with distinguished data}}\label{lean:AEC.Section9.NamedZero}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 192--196 --- Theorem 9.3}
\textbf{Theorem 9.3} (Finite marked systems).\enspace Start with the single-model scheme, allowing fixed bounded named
data of a fixed diagram. Let $r$ be a prescribed, definable,
isomorphism-invariant stationary type of a finite tuple in its
root sort. Stationarity here includes free lifting under mixed
arrows at eligible levels.
\end{sourcequote}

Only the shape changes: the empty face carries the original model and its identity edge. In particular there is no replacement of the objects, the names, or the prescribed types by isomorphic representatives.

\textbf{Definition} (\texttt{dropOcc}). A construction producing a term of \texttt{Occurrence K oneVertexShape X}.

\textbf{Theorem} (\texttt{lift\_dropOcc}). Under the hypotheses displayed in its signature, \texttt{liftOcc (dropOcc x) = x}.

\textbf{Theorem} (\texttt{dropOcc\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (dropOcc (X := X))}.

\textbf{Theorem} (\texttt{drop\_mapOcc}). Under the hypotheses displayed in its signature, \texttt{dropOcc (f.mapOcc x) = (dropArr f).mapOcc (dropOcc x)}.

\textbf{Theorem} (\texttt{bijective\_iff}). Under the hypotheses displayed in its signature, \texttt{(∀ v, Function.Bijective ((dropArr f).onVertex v)) ↔ ∀ v, Function.Bijective (f.onVertex v)}.

\textbf{Definition} (\texttt{template}). A construction producing a term of \texttt{TermTemplate K (cubeShape 0)}.

\textbf{Definition} (\texttt{scheme}). In cube coordinates the original diagram relation reads the underlying occurrences, and the original arrow and isomorphism predicates read the component at the empty face.

\textbf{Theorem} (\texttt{permitted\_lift}). Under the hypotheses displayed in its signature, \texttt{(scheme W).permitted A B (liftArr f)}.

\textbf{Theorem} (\texttt{core}). Under the hypotheses displayed in its signature, \texttt{IsWorkingPackageCore (scheme W)}.

\textbf{Definition} (\texttt{finiteSupport}). A construction producing a term of \texttt{(template F).FiniteSupport}.

\textbf{Theorem} (\texttt{package}). Under the hypotheses displayed in its signature, \texttt{IsWorkingPackage (scheme W)}.

\textbf{Definition} (\texttt{marks}). Every input data position keeps its label and names the same element at \texttt{∅}.

\textbf{Definition} (\texttt{cube}). A construction producing a term of \texttt{CubeScheme K 0}.

\textbf{Theorem} (\texttt{arrows}). Under the hypotheses displayed in its signature, \texttt{Section8Arrows (scheme W) (marks DD)}.

\textbf{Theorem} (\texttt{componentwiseIso}). Under the hypotheses displayed in its signature, \texttt{ComponentwiseIso (scheme W)}.

\textbf{Definition} (\texttt{naturalPresentation}). A construction producing a term of \texttt{General.NaturalPresentation (scheme W) (finiteSupport fs) Adm}.

\textbf{Theorem} (\texttt{ddFixed}). Under the hypotheses displayed in its signature, \texttt{DDFixedPres (scheme W) (marks DD)}.

\textbf{Theorem} (\texttt{isMarked}). Under the hypotheses displayed in its signature, \texttt{(cube DD).IsMarked}.

\textbf{Definition} (\texttt{liftTuple}). Read an actual tuple on the empty face, without changing its host or index.

\textbf{Theorem} (\texttt{lift\_same}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType (liftTuple t) (liftTuple q) e d}.

\textbf{Theorem} (\texttt{drop\_seq}). Under the hypotheses displayed in its signature, \texttt{(fun k => dropOcc (seqJoint xs ys k)) = seqJoint (fun i => dropOcc (xs i)) (fun j => dropOcc (ys j))}.

\textbf{Theorem} (\texttt{drop\_type}). Under the hypotheses displayed in its signature, \texttt{(fun k => dropOcc (typeJoint (p := liftTuple t) Z k)) = typeJoint (p := t) (fun j => dropOcc (Z j))}.

\textbf{Theorem} (\texttt{drop\_anchored}). Under the hypotheses displayed in its signature, \texttt{(fun k => dropOcc (General.infra\_612\_anchored e (liftTuple q).incl (liftTuple q).val Z k)) = General.infra\_612\_anchored e q.incl q.val (fun j => dropOcc (Z j))}.

\textbf{Theorem} (\texttt{approximation\_iff}). Under the hypotheses displayed in its signature, \texttt{(scheme W).DiagramEq t.host A (typeJoint (p := liftTuple t) Z) (seqJoint xs Z) ↔ W.DiagramEq t.host A (typeJoint (p := t) (fun j => dropOcc (Z j))) (seqJoint (fun i => …}.

\textbf{Theorem} (\texttt{lift\_free}). Under the hypotheses displayed in its signature, \texttt{IsFreeLift (liftTuple p) (liftTuple q) (liftArr f) (permitted\_lift hf) e}.

\textbf{Definition} (\texttt{prescription}). The given stationary prescription, read in the cube coordinates.

\textbf{Theorem} (\texttt{lift\_tied}). Under the hypotheses displayed in its signature, \texttt{General.IsTiedFreeMixed (liftArr f) (liftTuple p) (liftTuple q) e}.

\textbf{Theorem} (\texttt{tied}). Under the hypotheses displayed in its signature, \texttt{(prescription p).TiedAlongGeneral}.

\textbf{Definition} (\texttt{root}). The projection forgets only the identity edge.

\textbf{Theorem} (\texttt{lifts}). Under the hypotheses displayed in its signature, \texttt{(root DD).toSchemeProjection.LiftsPrescription (prescription p) p}.

\textbf{Theorem} (\texttt{iterated}). Under the hypotheses displayed in its signature, \texttt{CubeScheme.IteratedIncrement W p 0 (cube DD) (prescription p)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/NamedZero.lean}{AEC/Section9/NamedZero.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Compose bounded diagram comparisons from successive Galois identifications, without requiring their tuple …}{Compose bounded diagram comparisons from successive Galois identifications, without requiring their tuple ...}}\label{lean:AEC.Section9.ProjectionPrescription}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.NamedZero} (sections/09-marked-boundaries.tex, lines 192--196).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_9\_3\_diagramEq\_of\_sameGalois\_chain}). Compose bounded diagram comparisons from successive Galois identifications, without requiring their tuple hosts to have one common level.

\textbf{Theorem} (\texttt{infra\_9\_3\_sameGalois\_of\_chain}). Compose three exact-position Galois identifications over one base, including when the last two tuple hosts are at a larger level than the first two. The strict-level case uses only bounded-diagram recognition; the equal-level case uses same-level amalgamation.

\textbf{Theorem} (\texttt{SchemeProjection.retainedPrescription\_arrows}). Same-level retained representatives of the prescribed positions already satisfy the two mixed stationarity laws. No prescription on the full scheme is assumed.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/ProjectionPrescription.lean}{AEC/Section9/ProjectionPrescription.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For each finite n, the n-fold marked increment construction gives a working scheme $C_{n}$}{For each finite n, the n-fold marked increment construction gives a working scheme C\_n}}\label{lean:AEC.Section9.CubeChain}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 196--200 --- Theorem 9.3}
For each finite $n$, the $n$-fold marked
increment construction gives a working scheme $\mathcal C_n$
at sufficiently closed levels. Its objects are systems indexed
by the subsets of $\{1,\ldots,n\}$, with the prescribed marks
and componentwise strong arrows.
\end{sourcequote}

- note: Theorem 9.3 gives a separate existential for each \texttt{n}. Theorem 10.9 uses one sequence \texttt{C\_0, C\_1, …} in which each \texttt{C\_\{n+1\}} is a marked increment of the given \texttt{C\_n}. A \texttt{CubeChain} records such a sequence together with its increments, and \texttt{CubeChain.exists\_of\_zero} builds one from any marked zero stage by the successor step \texttt{infra\_9\_3\_succ\_step}.

\textbf{Definition} (\texttt{chainKind}). The kinds of the marks of a sequence of increments \texttt{C\_0 → C\_1 → …}: a mark of \texttt{C\_0} is a fixed name (its label), a layer mark keeps its kind, and a component of an axis mark has the kind of its position (\texttt{kindSucc}).

\textbf{Structure} (\texttt{CubeChain}). \textbf{One compatible sequence of finite marked systems} (Theorem 9.3, used by Theorem 10.9: "Write \texttt{C\_n} for its \texttt{n}-fold marked iteration with the root prescription \texttt{r}"). Every stage is a marked cube of the iteration over \texttt{W} and \texttt{r}, and \texttt{step n} presents \texttt{C\_\{n+1\}} as the marked increment of \texttt{C\_n}. Every axis of \texttt{C\_\{n+1\}} has an elementary deletion onto \texttt{C\_n} (Theorem 9.3: "Composing elementary axis deletions proves the assertion for every \texttt{P\_s}"), carrying the marks with their kinds.

\textbf{Structure} (\texttt{Window}). A window of the construction of a chain: two consecutive marked stages of the iteration, the increment between them, and an elementary deletion of every axis of the upper stage. The marks of the lower stage carry kinds read off from their labels.

\textbf{Definition} (\texttt{Window.next}). The next window: the successor of the upper stage is built at levels at which the deletions of the old axes continue (\texttt{infra\_9\_3\_deletion\_succ}); its newest axis is deleted by the lower layer of the increment.

\textbf{Definition} (\texttt{Window.zero}). The first window over a marked zero stage, whose marks are named by their labels.

\textbf{Definition} (\texttt{windows}). The windows obtained from a marked zero stage by repeated marked increments.

\textbf{Theorem} (\texttt{windows\_kind}). The kinds of a chain built from windows are the kinds carried by the windows.

\textbf{Definition} (\texttt{ofZero}). A chain built from a marked zero stage, retaining that stage definitionally.

\textbf{Theorem} (\texttt{ofZero\_C\_zero}). Under the hypotheses displayed in its signature, \texttt{(ofZero (W := W) (r := r) C0 p0 h0 it0).C 0 = C0}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/CubeChain.lean}{AEC/Section9/CubeChain.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Its objects are systems indexed by the subsets of \{1,..., n\}, with the prescribed marks and}{Its objects are systems indexed by the subsets of 1,..., n, with the prescribed marks and}}\label{lean:AEC.Section9.CubeChainKinds}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.CubeChain} (sections/09-marked-boundaries.tex, lines 196--200).}\par\smallskip

- note: the marks of a compatible sequence \texttt{C\_0, C\_1, …} (\texttt{CubeChain}) are the root marks of \texttt{C\_0} (the fixed names) and the components of the axis marks, each copied to the vertices of every later layer. \texttt{CubeChain.kind} reads off which of these a mark is. A mark is determined by its vertex and its kind (\texttt{CubeChain.mark\_ext}), and its label is determined by them as well (\texttt{CubeChain.lab\_eq\_of\_kind}). Permitted arrows preserve labels and hence kinds (\texttt{CubeChain.kind\_eq\_of\_lab}).

\textbf{Theorem} (\texttt{layerFace\_lower\_ne\_upper}). Under the hypotheses displayed in its signature, \texttt{layerFace false s ≠ layerFace true t}.

\textbf{Theorem} (\texttt{layerFace\_upper\_ne\_empty}). Under the hypotheses displayed in its signature, \texttt{layerFace true t ≠ ∅}.

\textbf{Theorem} (\texttt{layerFace\_lower\_eq\_empty}). Under the hypotheses displayed in its signature, \texttt{s = ∅}.

\textbf{Theorem} (\texttt{lower\_vmap\_ne\_upper}). Under the hypotheses displayed in its signature, \texttt{step.lower.vmap v ≠ step.upper.vmap w}.

\textbf{Definition} (\texttt{Kind}). The kinds of marks along a chain: a root mark of \texttt{C\_0} (a fixed name) or a component of an axis mark.

\textbf{Definition} (\texttt{kind}). The kind of a mark of a \texttt{C\_n}-object. A mark of a layer keeps its kind; the mark added by the increment \texttt{C\_\{n+1\} = (C\_n)\textasciicircum{}b} has the kind of its component (\texttt{CubeScheme.chainKind}).

\textbf{Theorem} (\texttt{kind\_zero}). Under the hypotheses displayed in its signature, \texttt{ch.kind 0 X i = Sum.inl ((ch.C 0).markData.lab X i)}.

\textbf{Theorem} (\texttt{kind\_lower}). Under the hypotheses displayed in its signature, \texttt{ch.kind (n + 1) A (((ch.step n).markIdx A).symm (.inl i)) = ch.kind n ((ch.step n).lower.obj A) i}.

\textbf{Theorem} (\texttt{kind\_upper}). Under the hypotheses displayed in its signature, \texttt{ch.kind (n + 1) A (((ch.step n).markIdx A).symm (.inr (.inl i))) = ch.kind n ((ch.step n).upper.obj A) i}.

\textbf{Theorem} (\texttt{kind\_axis}). Under the hypotheses displayed in its signature, \texttt{ch.kind (n + 1) A (((ch.step n).markIdx A).symm (.inr (.inr j))) = Sum.inr ⟨((ch.p n).arity \_ ((ch.step n).lower.obj A) j).val⟩}.

\textbf{Theorem} (\texttt{chainKind\_labelDetermined}). Under the hypotheses displayed in its signature, \texttt{∀ n, CubeScheme.MarkKinds.LabelDetermined (CubeScheme.chainKind ch.C ch.p ch.step n)}.

\textbf{Theorem} (\texttt{kind\_eq\_of\_lab}). \textbf{Permitted arrows preserve kinds.} Equal labels give equal kinds, also between objects at different levels.

\textbf{Theorem} (\texttt{axis\_mark\_vertex}). The vertex of a mark added by an increment is the new axis: its mark lies at the root of the upper layer.

\textbf{Theorem} (\texttt{dat\_lower}). The vertex of a mark of a successor object, by its kind.

\textbf{Theorem} (\texttt{dat\_upper}). Under the hypotheses displayed in its signature, \texttt{((ch.C (n + 1)).markData.dat A (((ch.step n).markIdx A).symm (.inr (.inl i)))).1 = (ch.step n).upper.vmap ((ch.C n).markData.dat ((ch.step n).upper.obj A) i).1}.

\textbf{Theorem} (\texttt{dat\_axis}). Under the hypotheses displayed in its signature, \texttt{((ch.C (n + 1)).markData.dat A (((ch.step n).markIdx A).symm (.inr (.inr j)))).1 = (ch.step n).upper.vmap ⟨∅⟩}.

\textbf{Theorem} (\texttt{root\_kind}). \textbf{Marks at the root vertex are root marks} (the fixed names).

\textbf{Theorem} (\texttt{lab\_eq\_of\_kind}). \textbf{A mark's label is determined by its vertex and its kind}, across objects at any levels.

\textbf{Theorem} (\texttt{mark\_ext}). \textbf{A mark is determined by its vertex and its kind.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/CubeChainKinds.lean}{AEC/Section9/CubeChainKinds.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The \texttt{n}-cube shape: one vertex for each set of axes, with a specified map along every inclusion}{The n-cube shape: one vertex for each set of axes, with a specified map along every inclusion}}\label{lean:AEC.Section9.CubeScheme}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.CubeChain} (sections/09-marked-boundaries.tex, lines 196--200).}\par\smallskip

\textbf{Definition} (\texttt{cubeShape}). The \texttt{n}-cube shape: one vertex for each set of axes, with a specified map along every inclusion. This is the shape of the \texttt{n}-fold marked increment \texttt{C\_n} (Section 9).

\textbf{Structure} (\texttt{CubeScheme}). A working scheme on the \texttt{n}-cube shape whose objects are functorial along inclusions, so each object is a \texttt{FaceFamily} (its projections). This is the Lean carrier for the marked scheme \texttt{C\_n}: an object \texttt{J ∈ C\_n} has proper projections \texttt{J ↾ s} for \texttt{s ⊊ n} and top \texttt{J}.

\textbf{Definition} (\texttt{CubeScheme.faces}). The face family (projections and their inclusions) of an object of a cube scheme.

\textbf{Structure} (\texttt{CubeScheme.IsMarked}). Working-package and level properties of \texttt{C\_n}: a working package on the cube shape, with objects at every eligible level, at working levels only, whose arrows are the componentwise strong embeddings preserving its distinguished data (the Section 9 convention). These rule out the object-free (\texttt{WorkingScheme.emptied}) vacuity. They do not identify the marks: Theorem 9.3 separately specifies the construction by \texttt{CubeScheme.IteratedIncrement} in \texttt{IteratedIncrement.lean}.

\textbf{Definition} (\texttt{CubeScheme.boundaryOcc}). A boundary occurrence of a cube-scheme object: an element of a proper projection, read as an occurrence of the system.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/CubeScheme.lean}{AEC/Section9/CubeScheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Deletion marks}{Deletion marks}}\label{lean:AEC.Section9.DeletionMarks}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.CubeChain} (sections/09-marked-boundaries.tex, lines 196--200).}\par\smallskip

\textbf{Definition} (\texttt{layerIdx}). A construction producing a term of \texttt{∀ b : Bool, D.markData.idx ((step.layer b).obj A) → C.markData.idx A}.

\textbf{Theorem} (\texttt{dat\_layer}). Under the hypotheses displayed in its signature, \texttt{C.markData.dat A (step.layerIdx A b j) = (step.layer b).pullOcc A (D.markData.dat ((step.layer b).obj A) j)}.

\textbf{Theorem} (\texttt{kind\_layer}). Under the hypotheses displayed in its signature, \texttt{kindSucc step kd A (step.layerIdx A b j) = kd ((step.layer b).obj A) j}.

\textbf{Definition} (\texttt{back}). A construction producing a term of \texttt{Occurrence K \_ (E.W.asSystem hμ A)}.

\textbf{Theorem} (\texttt{back\_layer}). Under the hypotheses displayed in its signature, \texttt{G.back A ((lo.layer b).pullOcc (G.cover A).obj ⟨o.1, G.leg A b o.1 o.2⟩) = (up.layer b).pullOcc A ⟨P.vmap o.1, (P.iso ((up.layer b).obj A) o.1).symm o.2⟩}.

\textbf{Theorem} (\texttt{leg\_marks}). Under the hypotheses displayed in its signature, \texttt{∃ σ : D.markData.idx (P.obj ((up.layer b).obj A)) ≃ D.markData.idx ((lo.layer b).obj (G.cover A).obj), ∀ j, D.markData.lab ((lo.layer b).obj (G.cover A).obj) (σ j) = …}.

\textbf{Theorem} (\texttt{axis\_pos}). Under the hypotheses displayed in its signature, \texttt{(q.arity \_ (lo.lower.obj (G.cover A).obj) ((G.cover A).iso.markMap j)).val = (p.arity \_ (up.lower.obj A) j).val}.

\textbf{Theorem} (\texttt{back\_axis}). Under the hypotheses displayed in its signature, \texttt{G.back A (lo.upper.pullOcc (G.cover A).obj ((lo.axis (G.cover A).obj).mark ((G.cover A).iso.markMap j))) = up.upper.pullOcc A ((up.axis A).mark j)}.

\textbf{Theorem} (\texttt{images}). Under the hypotheses displayed in its signature, \texttt{∃ d : E.markData.idx A, kindSucc up kd A d = kindSucc lo kd' (G.cover A).obj j ∧ E.markData.dat A d = G.back A (C.markData.dat (G.cover A).obj j)}.

\textbf{Theorem} (\texttt{retained}). Under the hypotheses displayed in its signature, \texttt{∃ j : C.markData.idx (G.cover A).obj, kindSucc lo kd' (G.cover A).obj j = kindSucc up kd A d ∧ G.projection.vmap (C.markData.dat (G.cover A).obj j).1 = (E.markData.dat A …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/DeletionMarks.lean}{AEC/Section9/DeletionMarks.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Read the same objects, arrows and bounded diagrams in subset coordinates}{Read the same objects, arrows and bounded diagrams in subset coordinates}}\label{lean:AEC.Section9.DoubledCubeScheme}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.CubeChain} (sections/09-marked-boundaries.tex, lines 196--200).}\par\smallskip

\textbf{Definition} (\texttt{drop}). An auxiliary construction, as displayed in the listing.

\textbf{Theorem} (\texttt{drop\_arrow}). Under the hypotheses displayed in its signature, \texttt{drop (arrow f) = f}.

\textbf{Theorem} (\texttt{arrow\_drop}). Under the hypotheses displayed in its signature, \texttt{arrow (drop f) = f}.

\textbf{Theorem} (\texttt{drop\_refl}). Under the hypotheses displayed in its signature, \texttt{drop (SystemArrow.refl (system X)) = SystemArrow.refl X}.

\textbf{Theorem} (\texttt{drop\_comp}). Under the hypotheses displayed in its signature, \texttt{drop (f.comp g) = (drop f).comp (drop g)}.

\textbf{Theorem} (\texttt{bijective\_iff}). Under the hypotheses displayed in its signature, \texttt{(∀ v, Function.Bijective ((drop f).onVertex v)) ↔ ∀ s, Function.Bijective (f.onVertex s)}.

\textbf{Theorem} (\texttt{occ\_drop}). Under the hypotheses displayed in its signature, \texttt{occEquiv Y (f.mapOcc x) = (drop f).mapOcc (occEquiv X x)}.

\textbf{Theorem} (\texttt{drop\_vertex}). Under the hypotheses displayed in its signature, \texttt{(drop f).onVertex ((doubledFaceEquiv n).symm s) = f.onVertex s}.

\textbf{Definition} (\texttt{scheme}). Read the same objects, arrows and bounded diagrams in subset coordinates.

\textbf{Theorem} (\texttt{componentwiseIso}). Under the hypotheses displayed in its signature, \texttt{ComponentwiseIso (scheme W)}.

\textbf{Theorem} (\texttt{permitted\_arrow}). Under the hypotheses displayed in its signature, \texttt{(scheme W).permitted X Y (arrow f)}.

\textbf{Theorem} (\texttt{core}). Under the hypotheses displayed in its signature, \texttt{IsWorkingPackageCore (scheme W)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/DoubledCubeScheme.lean}{AEC/Section9/DoubledCubeScheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Unlike \texttt{Layer.arr}, restriction on the underlying systems does not assume permission}{Unlike Layer.arr, restriction on the underlying systems does not assume permission}}\label{lean:AEC.Section9.IncrementMarked}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.CubeChain} (sections/09-marked-boundaries.tex, lines 196--200).}\par\smallskip

\textbf{Definition} (\texttt{Layer.restrictArrow}). Unlike \texttt{Layer.arr}, restriction on the underlying systems does not assume permission.

\textbf{Theorem} (\texttt{Layer.restrictArrow\_comm}). Under the hypotheses displayed in its signature, \texttt{(L.restrictArrow f).onVertex v (L.iso A v x) = L.iso B v (f.onVertex (L.vmap v) x)}.

\textbf{Theorem} (\texttt{Increment.label\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (D.markData.lab A)}.

\textbf{Theorem} (\texttt{Increment.section8Arrows}). The three kinds of specified data suffice for permission. In particular we may restrict a mark-preserving system arrow \emph{before} knowing it is permitted.

\textbf{Definition} (\texttt{withTemplate}). A construction producing a term of \texttt{CubeScheme K n}.

\textbf{Definition} (\texttt{Layer.withTemplate}). A construction producing a term of \texttt{Layer (D.withTemplate F) C b}.

\textbf{Definition} (\texttt{Increment.withTemplate}). A construction producing a term of \texttt{Increment C (D.withTemplate F) p}.

\textbf{Theorem} (\texttt{Increment.exists\_marked}). Once the cube geometry is constructed, its positional arrow law and mark layout give the next marked scheme without any extra assumption on its distinguished terms.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/IncrementMarked.lean}{AEC/Section9/IncrementMarked.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Refining the eligible levels does not change the faces or the specified marks}{Refining the eligible levels does not change the faces or the specified marks}}\label{lean:AEC.Section9.IncrementRefinement}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.CubeChain} (sections/09-marked-boundaries.tex, lines 196--200).}\par\smallskip

\textbf{Definition} (\texttt{restrictLevels}). Refining the eligible levels does not change the faces or the specified marks.

\textbf{Theorem} (\texttt{IsMarked.restrictLevels}). Under the hypotheses displayed in its signature, \texttt{(C.restrictLevels hT).IsMarked}.

\textbf{Definition} (\texttt{Layer.restrictLevels}). A construction producing a term of \texttt{Layer (D.restrictLevels hT) C b}.

\textbf{Definition} (\texttt{Increment.restrictLevels}). Keep the source cube and prescription fixed and restrict only the output. Coverage still ranges over every marked pair at each retained level, not just the chosen objects.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/IncrementRefinement.lean}{AEC/Section9/IncrementRefinement.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Retained-axis faces and face isomorphisms (Theorem 9.3, \texttt{P\_s})}{Retained-axis faces and face isomorphisms (Theorem 9.3, P\_s)}}\label{lean:AEC.Section9.FaceRestrict}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 202--209 --- Theorem 9.3}
For $s\subseteq\{1,\ldots,n\}$, retaining the axes in $s$
in their induced order gives a projection
\[
 P_s:\mathcal C_n\longrightarrow\mathcal C_{|s|}.
\]
Every such projection takes objects and arrows to objects and
arrows, including mixed arrows, and preserves and reflects
diagram equality on bounded tuples in its retained sorts.
\end{sourcequote}

\texttt{FaceFamily.restrict F u} retains the axes in the range of a strictly increasing \texttt{u : Fin m ↪o Fin n}: its vertex \texttt{t ⊆ Fin m} is the vertex \texttt{u '' t} of \texttt{F}. This is the face family of the projection \texttt{P\_s the source s = u '' univ} listed in increasing order. \texttt{FaceFamily.FaceIso} is a vertexwise bijective strong compatible map, and \texttt{FaceFamily.top} reads an occurrence in the top vertex.

\textbf{Definition} (\texttt{FaceFamily.restrict}). Retain the axes listed by \texttt{u} (Theorem 9.3, the face family of \texttt{P\_s}).

\textbf{Structure} (\texttt{FaceFamily.FaceIso}). A vertexwise bijective compatible family of strong maps of face families.

\textbf{Definition} (\texttt{FaceFamily.top}). The image in the top vertex of an occurrence at some vertex.

\textbf{Theorem} (\texttt{FaceFamily.incl\_apply\_trans}). Under the hypotheses displayed in its signature, \texttt{F.incl htr (F.incl hst x) = F.incl (hst.trans htr) x}.

\textbf{Theorem} (\texttt{FaceFamily.top\_incl}). Under the hypotheses displayed in its signature, \texttt{F.top ⟨t, F.incl h x⟩ = F.top ⟨s, x⟩}.

\textbf{Theorem} (\texttt{FaceFamily.incl\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (F.incl h)}.

\textbf{Theorem} (\texttt{FaceFamily.FaceIso.top\_on}). Under the hypotheses displayed in its signature, \texttt{G.top ⟨s, e.on s x⟩ = e.on Set.univ (F.top ⟨s, x⟩)}.

\textbf{Theorem} (\texttt{FaceFamily.restrict\_top}). Reading the top of a retained face inside the top of the original family.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/FaceRestrict.lean}{AEC/Section9/FaceRestrict.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For s ⊆ \{1,..., n\}, retaining the axes in s in their induced order gives a projection (I)}{For s 1,..., n, retaining the axes in s in their induced order gives a projection (I)}}\label{lean:AEC.Section9.AxisDeletion}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.FaceRestrict} (sections/09-marked-boundaries.tex, lines 202--209).}\par\smallskip

- note: an elementary axis deletion \texttt{AxisDeletion C C' i} forgets the axis \texttt{i} of an \texttt{(n+1)}-cube: a scheme projection whose vertex \texttt{s} is the face \texttt{succAbove i '' s}, compatible with the face inclusions, with the diagram comparison of Proposition 9.1, lifting the prescription, and carrying the marks with their kinds (\texttt{MarkKinds}). \texttt{Retains C C' u} is the object part of a retained-axis projection \texttt{P\_s}, \texttt{s = u '' univ}. A deletion gives one for \texttt{succAbove i} (\texttt{AxisDeletion.retains}), these compose (\texttt{Retains.comp}), and forgetting the newest axis is the lower layer of the increment (\texttt{AxisDeletion.ofLayer}).

\textbf{Definition} (\texttt{reindex}). Read a face family along a monotone map of vertices.

\textbf{Theorem} (\texttt{sigma\_incl\_of\_eq}). An inclusion along an equality of vertices does not move an occurrence.

\textbf{Theorem} (\texttt{incl\_eq\_bijective}). Under the hypotheses displayed in its signature, \texttt{Function.Bijective (F.incl h.subset)}.

\textbf{Definition} (\texttt{trans}). Composition of face isomorphisms.

\textbf{Definition} (\texttt{restrict}). A face isomorphism restricts to the retained axes.

\textbf{Definition} (\texttt{reindexCongr}). Reading a face family along equal vertex maps gives isomorphic families, through the face inclusions.

\textbf{Definition} (\texttt{occOf}). An occurrence of a cube object, read in subset coordinates.

\textbf{Theorem} (\texttt{occOf\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (occOf (C := C) (X := X))}.

\textbf{Definition} (\texttt{MarkKinds}). A reading of the marks of a cube scheme as kinds.

\textbf{Definition} (\texttt{MarkKinds.LabelDetermined}). Kinds read off from labels: equal labels give equal kinds, also between levels.

\textbf{Theorem} (\texttt{lab\_eq}). The label of a successor mark, read through its three kinds.

\textbf{Theorem} (\texttt{last\_mem\_upper}). Under the hypotheses displayed in its signature, \texttt{Fin.last n ∈ (step.upper.vmap v).down}.

\textbf{Definition} (\texttt{kindSucc}). The kinds of the successor marks: a layer mark keeps its kind, and a component of the axis mark has the kind of its position.

\textbf{Theorem} (\texttt{kindSucc\_lower}). Under the hypotheses displayed in its signature, \texttt{kindSucc step kd A ((step.markIdx A).symm (.inl i)) = kd (step.lower.obj A) i}.

\textbf{Theorem} (\texttt{kindSucc\_upper}). Under the hypotheses displayed in its signature, \texttt{kindSucc step kd A ((step.markIdx A).symm (.inr (.inl i))) = kd (step.upper.obj A) i}.

\textbf{Theorem} (\texttt{kindSucc\_axis}). Under the hypotheses displayed in its signature, \texttt{kindSucc step kd A ((step.markIdx A).symm (.inr (.inr j))) = Sum.inr ⟨(p.arity \_ (step.lower.obj A) j).val⟩}.

\textbf{Theorem} (\texttt{kindSucc\_labelDetermined}). Successor kinds are read off from labels when the old ones are.

\textbf{Structure} (\texttt{AxisDeletion}). \textbf{An elementary axis deletion} (Theorem 9.3): forgetting the axis \texttt{i} of an \texttt{(n+1)}-cube. It is a scheme projection whose vertex \texttt{s} is the face \texttt{succAbove i '' s} of the source, compatibly with the face inclusions. It satisfies the diagram comparison of Proposition 9.1, carries the prescription \texttt{p} to \texttt{p'}, and carries the marks with their kinds: every mark of the projection is the image of a mark of the same kind, and every mark in the retained face is one.

\textbf{Definition} (\texttt{Retains}). \textbf{Retained axes, object part} (Theorem 9.3, \texttt{P\_s} for \texttt{s = u '' univ}). Every object of \texttt{C} has an object of \texttt{C'} at the same level whose faces are the retained faces, and whose marks are the marks located in the retained face, with the vertex read through \texttt{u} and the same kind.

\textbf{Theorem} (\texttt{comp}). \textbf{Composing retained-axis projections.}

\textbf{Theorem} (\texttt{\_root\_.Fin.orderEmbedding\_self\_apply}). An order embedding of \texttt{Fin n} into itself is the identity.

\textbf{Theorem} (\texttt{self}). \textbf{Retaining every axis.}

\textbf{Theorem} (\texttt{vmap\_mono}). Under the hypotheses displayed in its signature, \texttt{Monotone fun t : Set (Fin n) => (P.vmap ⟨t⟩).down}.

\textbf{Definition} (\texttt{faceIso}). The faces of the projected object are the corresponding faces of the object.

\textbf{Theorem} (\texttt{retains}). \textbf{An axis deletion retains the other axes.}

\textbf{Definition} (\texttt{ofLayer}). \textbf{Forgetting the newest axis} is the lower layer of the increment.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/AxisDeletion.lean}{AEC/Section9/AxisDeletion.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For s ⊆ \{1,..., n\}, retaining the axes in s in their induced order gives a projection (II)}{For s 1,..., n, retaining the axes in s in their induced order gives a projection (II)}}\label{lean:AEC.Section9.infra_9_3_retained}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.FaceRestrict} (sections/09-marked-boundaries.tex, lines 202--209).}\par\smallskip

- note: the object part of the retained-axis projections, for one compatible sequence \texttt{C\_0, C\_1, …} (\texttt{CubeChain}). Retaining the axes listed by \texttt{u} gives a \texttt{C\_m} object, at the same level, whose faces are the retained faces of \texttt{X} and whose marks are the marks of \texttt{X} located in the retained face, with the vertex read through \texttt{u} and the same kind. The chain constructor proves the required elementary deletions at each finite depth.

\textbf{Theorem} (\texttt{CubeChain.retains}). \textbf{Composing elementary axis deletions} (Theorem 9.3: "Composing elementary axis deletions proves the assertion for every \texttt{P\_s}"). Retaining the axes listed by \texttt{u} is a composite of elementary deletions of the chain: delete a missing axis \texttt{i}, and retain the rest along \texttt{u'} with \texttt{u = succAbove i ∘ u'}. Retaining every axis is the identity.

\textbf{Theorem} (\texttt{infra\_9\_3\_retained\_objects}). Retaining the axes listed by \texttt{u} takes a \texttt{C\_n} object to a \texttt{C\_m} object at the same level. Its faces are the retained faces of \texttt{X}. Its marks are the marks of \texttt{X} located in the retained face, with the vertex read through \texttt{u} and the same kind (a root name, or the same component of an axis mark).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_3_retained.lean}{AEC/Section9/infra\_9\_3\_retained.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 210--213 --- Theorem 9.3}
It consequently has the exact type correspondence of
Proposition~9.1. The type in the root
sort lying over $r$ exists uniquely over every whole system and
lifts freely.
\end{sourcequote}

\subsubsection{\texorpdfstring{The marks of a layer sit, label-tagged and at their own vertices, among the marks of the successor cube; …}{The marks of a layer sit, label-tagged and at their own vertices, among the marks of the successor cube; ...}}\label{lean:AEC.Section9.MarkLayout}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 215--219 --- Theorem 9.3}
These conclusions include the projection to the base root and
each single-axis projection. In a single-axis projection the
upper object is all-dominated over its lower object together
with the prescribed mark; forgetting other axes does not remove
that assertion.
\end{sourcequote}

\texttt{CubeScheme.Increment} fixes the specified marks of \texttt{D = C\textasciicircum{}b} as the lower-layer marks, the upper-layer marks and the axis mark, each at its own vertex (\texttt{Increment.markIdx}, \texttt{mark\_lower}, \texttt{mark\_upper}, \texttt{mark\_axis}). So \texttt{BoundaryMap.PreservesMarks} can no longer be satisfied vacuously by placing every mark at the top vertex. This file proves that a mark-preserving boundary map of \texttt{D} preserves the marks of each layer:

\texttt{Increment.lower\_preserves}: the induced full lower arrow preserves \texttt{C.markData}, so it is \texttt{C}-permitted when \texttt{C} is marked (\texttt{Increment.lower\_permitted}); \textasteriskcentered{} \texttt{Increment.upper\_preservesMarks}: the induced upper boundary map is mark-preserving for \texttt{C}.

\textbf{Structure} (\texttt{Layer.MarkEmbedding}). The marks of a layer sit, label-tagged and at their own vertices, among the marks of the successor cube; every successor mark with such a tag comes from the layer.

\textbf{Theorem} (\texttt{Layer.boundaryOcc\_pullOcc}). A boundary element pulled back from a layer, moved by the boundary map, is the pulled back image under the transported face map.

\textbf{Theorem} (\texttt{Layer.MarkEmbedding.transfer}). \textbf{Mark transfer to a layer.} A mark-preserving boundary map of the successor cube carries the layer marks at successor-proper vertices bijectively, label by label, through the transported face maps.

\textbf{Theorem} (\texttt{markIdx\_inl\_of\_lab}). Under the hypotheses displayed in its signature, \texttt{∃ i, (step.markIdx A).symm (.inl i) = d}.

\textbf{Theorem} (\texttt{markIdx\_upper\_of\_lab}). Under the hypotheses displayed in its signature, \texttt{∃ i, (step.markIdx A).symm (.inr (.inl i)) = d}.

\textbf{Definition} (\texttt{lowerMarks}). The lower-layer marks inside the successor marks.

\textbf{Definition} (\texttt{upperMarks}). The upper-layer marks inside the successor marks.

\textbf{Theorem} (\texttt{lower\_preserves}). A mark-preserving boundary map of \texttt{D} induces a lower-layer arrow of \texttt{C} that preserves the specified marks of \texttt{C}.

\textbf{Theorem} (\texttt{lower\_permitted}). Hence, over a marked \texttt{C}, the induced lower-layer arrow is \texttt{C}-permitted.

\textbf{Theorem} (\texttt{upper\_preservesMarks}). A mark-preserving boundary map of \texttt{D} induces a mark-preserving boundary map on the upper layer.

\textbf{Theorem} (\texttt{axisMark\_boundary\_map}). Under the hypotheses displayed in its signature, \texttt{(let jJ := (p.arity (step.lower.levels hμ) (step.lower.obj J)).symm i let jK := (p.arity (step.lower.levels hμ) (step.lower.obj Kf)).symm i let dJ := (step.markIdx …}.

\textbf{Theorem} (\texttt{axisMark\_upper\_boundary\_map}). The newest mark, read in the predecessor cube, lies at its root and is carried positionally by the induced upper boundary map when that root is proper.

\textbf{Theorem} (\texttt{\_root\_.AEC.CubeScheme.Layer.mapOcc\_pullOcc}). A layer arrow that matches \texttt{f} vertexwise carries pulled-back occurrences along \texttt{f}.

\textbf{Theorem} (\texttt{permitted\_preserves}). \textbf{Consistency of the mark layout with the arrow law.} Over a marked \texttt{C}, every permitted arrow of \texttt{D} (a \texttt{MarkedArrow} of the axis pairs, by \texttt{Increment.arrows}) preserves the specified marks of \texttt{D}, as \texttt{D.IsMarked} requires.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/MarkLayout.lean}{AEC/Section9/MarkLayout.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Refining the source levels leaves the projected objects, charts and arrows unchanged}{Refining the source levels leaves the projected objects, charts and arrows unchanged}}\label{lean:AEC.Section9.ProjectionLiftPrescription}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 223--231 --- proof of Theorem 9.3}
\emph{Proof.}\enspace We induct on the number of axes. At depth zero the working
package and the prescription $r$ are the given ones. Suppose
the assertion is known for $\mathcal C_n$. By the exact type
correspondence for the root projection, $r$ determines a unique
type over every $\mathcal C_n$-object. Projection commutes with
free lifting, so this prescription is stationary, including
under mixed arrows. Theorem~8.6 therefore supplies
the working scheme
$\mathcal C_{n+1}=(\mathcal C_n)^b$.
\end{sourcequote}

\textbf{Definition} (\texttt{restrictSource}). Refining the source levels leaves the projected objects, charts and arrows unchanged.

\textbf{Theorem} (\texttt{exists\_liftPrescription}). Construct the lifted prescription, including mixed tied stationarity, on one common eligible refinement. Only the projected prescription is input. The source needs a vertex to read the inequality between the levels of an arrow (for cubes, take the empty face).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/ProjectionLiftPrescription.lean}{AEC/Section9/ProjectionLiftPrescription.lean}}\par\smallskip

\subsubsection{\texorpdfstring{On a sufficiently closed eligible tail, the two clauses of \texttt{StationaryPrescription.TiedAlongGeneral} are …}{On a sufficiently closed eligible tail, the two clauses of StationaryPrescription.TiedAlongGeneral are ...}}\label{lean:AEC.Section9.ProjectionStationarity}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.ProjectionLiftPrescription} (sections/09-marked-boundaries.tex, lines 223--231).}\par\smallskip

\textbf{Theorem} (\texttt{tiedAlongArrow\_iff\_toProj}). On a sufficiently closed eligible tail, the two clauses of \texttt{StationaryPrescription.TiedAlongGeneral} are reflected and preserved by projection for retained representatives. The type clause is exact-position: the same index equivalence is used on both sides. The restricted projected tuple is the projection of the retained tuple restricted along the source arrow.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/ProjectionStationarity.lean}{AEC/Section9/ProjectionStationarity.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The single vertex of \texttt{oneVertexShape}, named so tactics need not unfold the shape}{The single vertex of oneVertexShape, named so tactics need not unfold the shape}}\label{lean:AEC.Section9.infra_9_3_zero}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.ProjectionLiftPrescription} (sections/09-marked-boundaries.tex, lines 223--231).}\par\smallskip

Theorem 9.3 at zero axes. \texttt{Fin 0} has one subset, so a 0-cube is the single-model scheme placed at \texttt{∅}, with the reflexive edge as its only specified map. A strict inclusion of faces is impossible, and the stationary prescription is the given one read in that shape.

\textbf{Definition} (\texttt{u0}). The single vertex of \texttt{oneVertexShape}, named so tactics need not unfold the shape.

\textbf{Definition} (\texttt{v0}). The only vertex of a 0-cube.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{Subsingleton (cubeShape.\{u\} 0).Vertex}.

\textbf{Definition} (\texttt{liftSys}). The single model, copied to the unique cube vertex. The specified edge is the identity.

\textbf{Theorem} (\texttt{onVertex\_eq}). Every vertex map of an arrow out of \texttt{liftSys} is the same map: the edge is the identity.

\textbf{Definition} (\texttt{liftArr}). A construction producing a term of \texttt{SystemArrow K (cubeShape 0) (liftSys X) (liftSys Y)}.

\textbf{Definition} (\texttt{dropArr}). A construction producing a term of \texttt{SystemArrow K oneVertexShape X Y}.

\textbf{Theorem} (\texttt{drop\_lift}). Under the hypotheses displayed in its signature, \texttt{dropArr (liftArr f) = f}.

\textbf{Theorem} (\texttt{lift\_drop}). Under the hypotheses displayed in its signature, \texttt{liftArr (dropArr f) = f}.

\textbf{Definition} (\texttt{liftOcc}). A construction producing a term of \texttt{Occurrence K (cubeShape 0) (liftSys X)}.

\textbf{Definition} (\texttt{zeroTemplate}). The order presentation, read on the 0-cube. Substitution is still \texttt{E(f)}.

\textbf{Theorem} (\texttt{pattern\_edge\_refl}). Equality of two realizations along the identity edge depends only on the joint pattern.

\textbf{Definition} (\texttt{zeroFS}). A construction producing a term of \texttt{(zeroTemplate B).FiniteSupport}.

\textbf{Definition} (\texttt{zeroScheme}). A construction producing a term of \texttt{WorkingScheme K (cubeShape 0)}.

\textbf{Theorem} (\texttt{eligible\_subclass}). Under the hypotheses displayed in its signature, \texttt{EligibleSubclass B.scheme.eligible B.scheme.eligible}.

\textbf{Theorem} (\texttt{hasChainUnions}). Under the hypotheses displayed in its signature, \texttt{HasChainUnions (zeroScheme B)}.

\textbf{Theorem} (\texttt{hasMixedDownward}). Under the hypotheses displayed in its signature, \texttt{HasMixedDownward (zeroScheme B)}.

\textbf{Theorem} (\texttt{isSaturated}). Under the hypotheses displayed in its signature, \texttt{IsSaturated (zeroScheme B)}.

\textbf{Theorem} (\texttt{satisfiesExhaustion}). Under the hypotheses displayed in its signature, \texttt{SatisfiesExhaustion (zeroScheme B)}.

\textbf{Theorem} (\texttt{hasTermPresentations}). Under the hypotheses displayed in its signature, \texttt{HasTermPresentations (zeroScheme B)}.

\textbf{Theorem} (\texttt{isWorking}). Under the hypotheses displayed in its signature, \texttt{IsWorkingPackage (zeroScheme B)}.

\textbf{Definition} (\texttt{zeroCube}). A construction producing a term of \texttt{CubeScheme K 0}.

\textbf{Definition} (\texttt{liftTuple}). A construction producing a term of \texttt{TupleOver K (cubeShape 0) (zeroScheme B) hμ X}.

\textbf{Theorem} (\texttt{lift\_restrict}). Under the hypotheses displayed in its signature, \texttt{liftTuple (q.restrict f trivial) = (liftTuple q).restrict (liftArr f) trivial}.

\textbf{Theorem} (\texttt{lift\_same}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType (liftTuple t1) (liftTuple t2) e1 e2}.

\textbf{Theorem} (\texttt{lift\_tiedFreeMixed}). Under the hypotheses displayed in its signature, \texttt{General.IsTiedFreeMixed (liftArr f) (liftTuple p) (liftTuple q) e}.

\textbf{Theorem} (\texttt{lift\_free}). Under the hypotheses displayed in its signature, \texttt{IsFreeLift (liftTuple p) (liftTuple q) (liftArr f) trivial e}.

\textbf{Definition} (\texttt{zeroPrescription}). A construction producing a term of \texttt{StationaryPrescription K \_ (zeroScheme B)}.

\textbf{Theorem} (\texttt{zero\_tiedAlongGeneral}). Under the hypotheses displayed in its signature, \texttt{(zeroPrescription r).TiedAlongGeneral}.

\textbf{Theorem} (\texttt{zero\_commutes}). Under the hypotheses displayed in its signature, \texttt{(zeroPrescription r).CommutesWithIso}.

\textbf{Definition} (\texttt{zeroRoot}). Projection onto the single vertex. Objects, arrows, and bounded diagrams are unchanged.

\textbf{Theorem} (\texttt{zero\_lifts}). Under the hypotheses displayed in its signature, \texttt{(zeroRoot B).toSchemeProjection.LiftsPrescription (zeroPrescription r) r}.

\textbf{Theorem} (\texttt{infra\_9\_3\_zero}). Under the hypotheses displayed in its signature, \texttt{∃ (C : CubeScheme K 0) (p : StationaryPrescription K \_ C.W), C.IsMarked ∧ CubeScheme.IteratedIncrement B.scheme r 0 C p ∧ (r.AddsNewEntry → ∀ μ (hμ : μ ∈ C.W.eligible) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_3_zero.lean}{AEC/Section9/infra\_9\_3\_zero.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Suppose the assertion is known for $C_{n}.$}{Suppose the assertion is known for C\_n.}}\label{lean:AEC.Section9.infra_9_3_succ}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.ProjectionLiftPrescription} (sections/09-marked-boundaries.tex, lines 223--231).}\par\smallskip

This module establishes the following: Suppose the assertion is known for $C_{n}.$.

\textbf{Theorem} (\texttt{infra\_9\_3\_succ\_increment}). One marked increment of a marked cube of the iteration.

\textbf{Structure} (\texttt{SuccStep}). The marked successor \texttt{C\_\{n+1\}} of \texttt{C\_n}, with its increment, the lifted prescription and the iteration it continues, whose levels lie in a given eligible subclass \texttt{T₀} of the levels of \texttt{C\_n}.

\textbf{Theorem} (\texttt{infra\_9\_3\_succ\_step\_at}). : "at sufficiently closed levels"; : closure requirements "imposed for each fixed finite iteration depth"). The levels of \texttt{C\_\{n+1\}} may be refined into any given eligible subclass.

\textbf{Theorem} (\texttt{infra\_9\_3\_succ\_step}). One marked increment of a marked \texttt{C\_n} of the iteration over \texttt{W} is a marked \texttt{C\_\{n+1\}} of the same iteration, and the increment presenting it over \texttt{C\_n} is kept (it is the link \texttt{C\_n → C\_\{n+1\}} used by the coherent systems of Theorem 10.9).

\textbf{Theorem} (\texttt{infra\_9\_3\_succ}). Under the hypotheses displayed in its signature, \texttt{∃ (C : CubeScheme K (n + 1)) (p : StationaryPrescription K \_ C.W), C.IsMarked ∧ CubeScheme.IteratedIncrement W r (n + 1) C p ∧ (r.AddsNewEntry → ∀ μ (hμ : μ ∈ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_3_succ.lean}{AEC/Section9/infra\_9\_3\_succ.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 9.3}{Assembly of the proof of result 9.3}}\label{lean:AEC.Section9.infra_9_3_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.ProjectionLiftPrescription} (sections/09-marked-boundaries.tex, lines 223--231).}\par\smallskip

Induction on the number of axes. Zero axes is the given scheme. The successor is one marked increment.

\textbf{Theorem} (\texttt{infra\_9\_3\_remaining}). Under the hypotheses displayed in its signature, \texttt{∃ (C : CubeScheme K n) (p : StationaryPrescription K \_ C.W), C.IsMarked ∧ CubeScheme.IteratedIncrement B.scheme r n C p ∧ (r.AddsNewEntry → ∀ μ (hμ : μ ∈ C.W.eligible) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_3_remaining.lean}{AEC/Section9/infra\_9\_3\_remaining.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Gluing layer arrows into an arrow of the successor cube}{Gluing layer arrows into an arrow of the successor cube}}\label{lean:AEC.Section9.IncrementGlue}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 233--240 --- proof of Theorem 9.3}
First forget its last axis. The result is its lower object
$X$. If two bounded tuples in the lower objects have equal
$\mathcal C_n$-diagrams, a lower-object isomorphism matches them.
It transports the prescribed type of $b$, and hence extends
to an isomorphism of the marked pairs by
Lemma~8.2. This proves diagram reflection;
preservation follows by restriction. Objects and arrows plainly
project to their lower objects and arrows.
\end{sourcequote}

Every vertex of the successor cube \texttt{D = C\textasciicircum{}b} is the image of exactly one vertex of exactly one layer. A pair of layer arrows that commutes with the vertical inclusions of the two axis pairs therefore defines an arrow of the actual \texttt{D}-systems, through the layer comparison isomorphisms. For a \texttt{MarkedArrow} of the axis pairs that matches the marks by position this arrow is \texttt{D}-permitted (\texttt{Increment.arrows}), and it is vertexwise bijective when the layer arrows are.

\textbf{Theorem} (\texttt{layerFace\_injective}). Under the hypotheses displayed in its signature, \texttt{b = b' ∧ s = t}.

\textbf{Theorem} (\texttt{layerFace\_side\_base}). Under the hypotheses displayed in its signature, \texttt{layerFace (n := n) (decide (Fin.last n ∈ t)) (Fin.castSucc ⁻¹' t) = t}.

\textbf{Definition} (\texttt{layer}). The layer on side \texttt{b}: \texttt{false} is the lower layer, \texttt{true} the upper one.

\textbf{Theorem} (\texttt{layer\_false}). Under the hypotheses displayed in its signature, \texttt{step.layer false = step.lower}.

\textbf{Theorem} (\texttt{layer\_true}). Under the hypotheses displayed in its signature, \texttt{step.layer true = step.upper}.

\textbf{Definition} (\texttt{side}). The side of a vertex of the successor cube: whether it contains the new axis.

\textbf{Definition} (\texttt{base}). The face of the previous cube under a vertex of the successor cube.

\textbf{Theorem} (\texttt{layer\_vmap\_down}). Under the hypotheses displayed in its signature, \texttt{((step.layer b).vmap s).down = layerFace b s.down}.

\textbf{Theorem} (\texttt{layer\_vmap\_base}). Under the hypotheses displayed in its signature, \texttt{(step.layer (side w)).vmap (base w) = w}.

\textbf{Theorem} (\texttt{layer\_vmap\_inj}). Under the hypotheses displayed in its signature, \texttt{b = b' ∧ s = t}.

\textbf{Theorem} (\texttt{exists\_layer\_vmap}). Under the hypotheses displayed in its signature, \texttt{∃ b s, (step.layer b).vmap s = w}.

\textbf{Definition} (\texttt{LayerArrows}). A family of layer arrows, one for each side.

\textbf{Definition} (\texttt{glueAt}). The map at a vertex \texttt{w}, read through the layer vertex \texttt{s} on side \texttt{b} with \texttt{(layer b).vmap s = w}.

\textbf{Theorem} (\texttt{glueAt\_eq}). Under the hypotheses displayed in its signature, \texttt{step.glueAt g b' s' \_ hw x = ((step.layer b).iso B s).symm ((g b).onVertex s ((step.layer b).iso A s x))}.

\textbf{Definition} (\texttt{glueVertex}). The vertex maps of the glued arrow.

\textbf{Theorem} (\texttt{glueVertex\_apply}). Under the hypotheses displayed in its signature, \texttt{step.glueVertex g ((step.layer b).vmap s) x = ((step.layer b).iso B s).symm ((g b).onVertex s ((step.layer b).iso A s x))}.

\textbf{Theorem} (\texttt{glueVertex\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (step.glueVertex g w)}.

\textbf{Theorem} (\texttt{layer\_subset}). Under the hypotheses displayed in its signature, \texttt{s.down ⊆ t.down}.

\textbf{Theorem} (\texttt{lower\_subset\_upper}). Under the hypotheses displayed in its signature, \texttt{s.down ⊆ t.down}.

\textbf{Theorem} (\texttt{not\_upper\_subset\_lower}). Under the hypotheses displayed in its signature, \texttt{False}.

\textbf{Theorem} (\texttt{glueVertex\_layer\_edge}). Within one layer, the glued maps commute with the edges of the successor cube.

\textbf{Definition} (\texttt{VerticalComm}). The vertical arrows of the axis pairs commute with the two layer arrows.

\textbf{Theorem} (\texttt{glueVertex\_vertical}). Along a vertical edge, from the lower layer to the upper one, the glued maps commute.

\textbf{Theorem} (\texttt{glueVertex\_comm}). Under the hypotheses displayed in its signature, \texttt{step.glueVertex g j ((D.W.asSystem hμ A).edge h x) = (D.W.asSystem hν B).edge h (step.glueVertex g i x)}.

\textbf{Definition} (\texttt{glue}). The glued arrow of the successor cube.

\textbf{Theorem} (\texttt{glue\_lower}). Under the hypotheses displayed in its signature, \texttt{step.lower.iso B v ((step.glue g hv).onVertex (step.lower.vmap v) x) = (g false).onVertex v (step.lower.iso A v x)}.

\textbf{Theorem} (\texttt{glue\_upper}). Under the hypotheses displayed in its signature, \texttt{step.upper.iso B v ((step.glue g hv).onVertex (step.upper.vmap v) x) = (g true).onVertex v (step.upper.iso A v x)}.

\textbf{Theorem} (\texttt{glue\_permitted}). A marked arrow of the axis pairs, matching the marks by position, glues to a permitted arrow of the successor cube.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/IncrementGlue.lean}{AEC/Section9/IncrementGlue.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Next apply an earlier projection P: $C_{n} → C_{k}$ to both layers of (X ≤ Y, b)}{Next apply an earlier projection P: C\_n C\_k to both layers of (X Y, b)}}\label{lean:AEC.Section9.infra_9_3_deletion_succ}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 242--247 --- proof of Theorem 9.3}
Next apply an earlier projection
$P:\mathcal C_n\to\mathcal C_k$ to both layers of
$(X\le Y,b)$. The marginal of $b$ over $PX$ is the required
type, by Proposition~9.1. We must verify
all-domination of $PY$ over $PX+b$. Suppose it fails for a
bounded tuple $a$ from $PY$.
\end{sourcequote}

- note: the inductive step for the elementary axis deletions. The deletions of the axes of \texttt{C₁ = C₀\textasciicircum{}b} (over \texttt{C₀}) give, at sufficiently closed levels of the next increment \texttt{C₂ = C₁\textasciicircum{}b}, the deletions of the old axes of \texttt{C₂} (over \texttt{C₁}): delete the axis in both layers of the axis pair of an object of \texttt{C₂} and cover the projected marked pair by the increment \texttt{C₀ → C₁}. The levels are fixed before \texttt{C₂} is built , "imposed for each fixed finite iteration depth").

\textbf{Theorem} (\texttt{infra\_9\_3\_deletion\_succ}). If every axis of \texttt{C₁ = C₀\textasciicircum{}b} has an elementary deletion onto \texttt{C₀}, then at sufficiently closed levels every old axis of the next increment \texttt{C₂ = C₁\textasciicircum{}b} has an elementary deletion onto \texttt{C₁}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_3_deletion_succ.lean}{AEC/Section9/infra\_9\_3\_deletion\_succ.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 247--256 --- proof of Theorem 9.3}
The nonisolation alternative of
Proposition~7.3 gives
an extension of
\[
 \tp_{\mathcal C_k}(b,a/PX)
\]
to an enlarged parameter object $V\ge PX$ that is nonfree,
although its $b$-marginal is free. By
Corollary~9.2, put $V$ inside the
projection of an extension $X'$ of $X$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 256--259 --- proof of Theorem 9.3}
Freely extend the
chosen joint type to $PX'$. It remains nonfree from $PX$,
since otherwise its restriction to $V$ would have been free.
Its $b$-marginal remains free from $PX$ by transitivity.
\end{sourcequote}

\subsubsection{\texorpdfstring{The extension clause of 6.10 on the empty query already fixes every vertex}{The extension clause of 6.10 on the empty query already fixes every vertex}}\label{lean:AEC.Section9.ProjectionProducts}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 261--265 --- proof of Theorem 9.3}
Lift this type to $X'$ by the exact type correspondence. Its
restriction to $X$ is the original type of $(b,a)$, because
their projections agree and the correspondence is injective.
Its $b$-marginal is the free lift of the original one, again
by injectivity and compatibility with free lifting.
\end{sourcequote}

\textbf{Definition} (\texttt{ReflectsTypesAt}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{diagram\_vertices}). Under the hypotheses displayed in its signature, \texttt{(xs i).1 = (ys i).1}.

\textbf{Theorem} (\texttt{retainedLift}). The extension clause of 6.10 on the empty query already fixes every vertex. Consequently one may take its actual lift in the retained sorts, even across levels.

\textbf{Definition} (\texttt{join}). A construction producing a term of \texttt{P.RetainedOver hμ X}.

\textbf{Theorem} (\texttt{same\_of\_fields}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType t ⟨ν, hν, Y, f, hf, α, xs⟩ e (Equiv.refl \_) ↔ SameGaloisType t ⟨ν, hν, Y, g, hg, α, ys⟩ e (Equiv.refl \_)}.

\textbf{Theorem} (\texttt{same\_join\_full}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType t.toFull (P.join p r).toFull e (Equiv.refl \_) ↔ SameGaloisType t.toFull (p.toFull.join r.toFull) e (Equiv.refl \_)}.

\textbf{Theorem} (\texttt{same\_join\_proj}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType t.toProj (P.join p r).toProj e (Equiv.refl \_) ↔ SameGaloisType t.toProj (p.toProj.join r.toProj) e (Equiv.refl \_)}.

\textbf{Theorem} (\texttt{compatOnTypes}). On one refinement, products and mixed free lifts are reflected as soon as the type map is injective at the target. Their forward directions need no injectivity.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/ProjectionProducts.lean}{AEC/Section9/ProjectionProducts.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Read a permitted arrow of the covers as a positional arrow of the projected pairs, keeping its action on …}{Read a permitted arrow of the covers as a positional arrow of the projected pairs, keeping its action on ...}}\label{lean:AEC.Section9.DeletionComparison}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 265--271 --- proof of Theorem 9.3}
Its joint
type is nonfree: a free joint type would project to a free
one. This contradicts the relative isolation of
$\tp_{\mathcal C_n}(b,a/X)$ and
Lemma~7.2. The projected pair is thus
all-dominated as required. Componentwise projection of an arrow
preserves the prescribed mark and gives an arrow of these pairs.
\end{sourcequote}

\textbf{Definition} (\texttt{entry}). An auxiliary construction, as displayed in the listing.

\textbf{Theorem} (\texttt{entry\_cases}). Under the hypotheses displayed in its signature, \texttt{∃ b o, G.entry A b o = x}.

\textbf{Theorem} (\texttt{uncover}). Read a permitted arrow of the covers as a positional arrow of the projected pairs, keeping its action on occurrences in each layer.

\textbf{Theorem} (\texttt{sameLevel}). Under the hypotheses displayed in its signature, \texttt{E.W.DiagramEq A B (G.projection.full xs) (G.projection.full ys)}.

\textbf{Theorem} (\texttt{comparison}). Under the hypotheses displayed in its signature, \texttt{G.projection.Comparison}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/DeletionComparison.lean}{AEC/Section9/DeletionComparison.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For an extension along the image of a full arrow, a free marginal forces the joint extension to be free: lift …}{For an extension along the image of a full arrow, a free marginal forces the joint extension to be free: lift ...}}\label{lean:AEC.Section9.ProjectionIsolation}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.DeletionComparison} (sections/09-marked-boundaries.tex, lines 265--271).}\par\smallskip

\textbf{Definition} (\texttt{RetainedOver.marginal}). A construction producing a term of \texttt{P.RetainedOver hμ X}.

\textbf{Theorem} (\texttt{same\_marginal}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType (t.marginal (a.trans e)) (s.marginal (b.trans e)) (Equiv.refl α) (Equiv.refl α)}.

\textbf{Theorem} (\texttt{isolated\_on\_image}). For an extension along the image of a full arrow, a free marginal forces the joint extension to be free: lift its type and apply same-level Lemma 7.2 before projecting back.

\textbf{Theorem} (\texttt{projects\_isolation}). At sufficiently closed levels a comparison projection preserves relative isolation of a bounded retained joint tuple. Corollary 9.2 embeds the bad extension into a projected base; free extension along this embedding preserves its free marginal and its nonfree joint.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/ProjectionIsolation.lean}{AEC/Section9/ProjectionIsolation.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Read the actual mark in the retained root vertex, keeping the original host and positions}{Read the actual mark in the retained root vertex, keeping the original host and positions}}\label{lean:AEC.Section9.DeletionPair}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.DeletionComparison} (sections/09-marked-boundaries.tex, lines 265--271).}\par\smallskip

\textbf{Theorem} (\texttt{mark\_vertex\_root}). Under the hypotheses displayed in its signature, \texttt{(M.b j).1 = P.vmap ⟨∅⟩}.

\textbf{Definition} (\texttt{retainedMark}). Read the actual mark in the retained root vertex, keeping the original host and positions.

\textbf{Theorem} (\texttt{full\_retainedMark}). Under the hypotheses displayed in its signature, \texttt{P.toSchemeProjection.full (P.retainedMark it M) = M.b}.

\textbf{Definition} (\texttt{projectedPositions}). A construction producing a term of \texttt{M.bIdx ≃ (q.assign \_ (P.obj M.X)).idx}.

\textbf{Theorem} (\texttt{projectedRealizes}). At an amalgamation level the projected tuple realizes the target prescription in order. The lift supplies a common retained representative, not an equality of its two hosts.

\textbf{Structure} (\texttt{PairLevel}). The level conditions for projecting \emph{every} marked pair, independent of the next increment.

\textbf{Theorem} (\texttt{pairLevels}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass R T ∧ ∀ μ ∈ T, ∀ hμ : μ ∈ C.W.eligible, P.PairLevel hμ}.

\textbf{Theorem} (\texttt{projectedDominated}). D8 for the actual mark and an arbitrary bounded tuple in the projected upper object.

\textbf{Definition} (\texttt{projectPair}). A construction producing a term of \texttt{MarkedPair K \_ D.W q}.

\textbf{Definition} (\texttt{projectArrow}). Project both legs of a commuting square, retaining its original mark positions.

\textbf{Theorem} (\texttt{projectArrow\_pos}). Under the hypotheses displayed in its signature, \texttt{let M'}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/DeletionPair.lean}{AEC/Section9/DeletionPair.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The \texttt{i}-th mark in the last stage, over a stage \texttt{(c i)}}{The i-th mark in the last stage, over a stage (c i)}}\label{lean:AEC.Section9.ProjectionBranchFacts}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.DeletionComparison} (sections/09-marked-boundaries.tex, lines 265--271).}\par\smallskip

Facts about the branch chains of Proposition 9.1: each mark realizes its prescribed type over the base, is a tied free lift over its stage, and the projected chain is a \texttt{D}-witnessing chain of the projected marks.

\textbf{Theorem} (\texttt{arr\_congr}). Under the hypotheses displayed in its signature, \texttt{P.arr X Y f hf = P.arr X Y g hg}.

\textbf{Theorem} (\texttt{tiedFree\_incl\_congr}). Under the hypotheses displayed in its signature, \texttt{General.IsTiedFreeMixed f ⟨ρ, hρ, H, i2, h2, idx, val⟩ r e}.

\textbf{Theorem} (\texttt{lmap2\_spec}). Under the hypotheses displayed in its signature, \texttt{SystemArrow.comp (SystemArrow.comp (lmap h1) (lmap h2)) r.2.1 = s.2.1}.

\textbf{Definition} (\texttt{markOver}). The \texttt{i}-th mark in the last stage, over a stage \texttt{(c i)}.

\textbf{Theorem} (\texttt{type\_mark}). Each mark realizes its prescribed type over the base (any inclusion over the ambient).

\textbf{Theorem} (\texttt{free\_mark}). Each mark is a tied free lift over its own stage of its type over the base.

\textbf{Definition} (\texttt{projList}). The projected marks, as a list over \texttt{P X}.

\textbf{Definition} (\texttt{projChain}). The projected branch chain is a \texttt{D}-witnessing chain of the projected marks.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/ProjectionBranchFacts.lean}{AEC/Section9/ProjectionBranchFacts.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 273--277 --- proof of Theorem 9.3}
It remains to reflect pair diagrams. Suppose bounded retained
tuples in two projected pairs have equal diagrams. The projected
pair isomorphism test gives an isomorphism of their projected
bases transporting their types jointly with $b$; any indicated
base entries are included in this match.
\end{sourcequote}

\subsubsection{\texorpdfstring{Sufficiency in the pointed isomorphism test at a single level}{Sufficiency in the pointed isomorphism test at a single level}}\label{lean:AEC.Section9.DeletionPointed}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 277--282 --- proof of Theorem 9.3}
Choose in the first
base sufficiently long approximation lists for this joint type,
at arities exceeding the full and projected testing bounds.
Their entries are in retained sorts. Carry these lists, together
with the indicated base entries, by the projected base
isomorphism.
\end{sourcequote}

\textbf{Definition} (\texttt{readOcc}). A construction producing a term of \texttt{Occurrence K S (C.asSystem hμ X)}.

\textbf{Theorem} (\texttt{readOcc\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (P.readOcc X)}.

\textbf{Theorem} (\texttt{readOcc\_arr}). Under the hypotheses displayed in its signature, \texttt{P.readOcc Y ((P.arr X Y f hf).mapOcc o) = f.mapOcc (P.readOcc X o)}.

\textbf{Theorem} (\texttt{match\_base\_list}). Under the hypotheses displayed in its signature, \texttt{∃ (f : SystemArrow K S (C.asSystem \_ X) (C.asSystem \_ Y)) (hi : C.IsStructIso X Y f), ∀ j, (P.arr X Y f (C.structural\_iso X Y f hi)).mapOcc (z j) = g.mapOcc (z j)}.

\textbf{Definition} (\texttt{PointedAt}). Sufficiency in the pointed isomorphism test at a single level. The joint type identification itself implies the agreement on entries lying in the base.

\textbf{Theorem} (\texttt{pointedLevels}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass C.W.eligible T ∧ ∀ μ ∈ T, PointedAt p μ}.

\textbf{Theorem} (\texttt{lift\_pair\_lists}). Lift the indicated entries, not the entire projected arrow. One full base isomorphism matches the lower entries and an isolating fragment for the joint upper tuple with the mark.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/DeletionPointed.lean}{AEC/Section9/DeletionPointed.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 282--284 --- proof of Theorem 9.3}
The inductive reflection hypothesis and bounded
homogeneity give an isomorphism of the full bases making
precisely these bounded matches.
\end{sourcequote}

\subsubsection{\texorpdfstring{Read both identifications in a prescription lift on the same named positions}{Read both identifications in a prescription lift on the same named positions}}\label{lean:AEC.Section9.DeletionPrescription}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 286--291 --- proof of Theorem 9.3}
The transported approximation lists compute the same projected
joint type over the second projected base. Exact type
correspondence therefore says that the full base isomorphism
transports the entire joint type with $b$. The full pair
isomorphism test now extends it to an isomorphism of marked
pairs matching the original tuple.
\end{sourcequote}

\textbf{Theorem} (\texttt{LiftsPrescription.onPositions}). Read both identifications in a prescription lift on the same named positions.

\textbf{Theorem} (\texttt{ReflectsTypesAt.aligned}). Apply exact type correspondence with a common position type, not necessarily either representative's own index type.

\textbf{Theorem} (\texttt{LiftsPrescription.realization\_iff}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType t.toFull (p.assign hμ X) e (((p.arity \_ X).trans (finCongr lift.choose)).trans b) ↔ SameGaloisType t.toProj (q.assign \_ (P.obj X)) e ((q.arity \_ \_).trans …}.

\textbf{Theorem} (\texttt{lower\_square}). Under the hypotheses displayed in its signature, \texttt{(P.arr \_ \_ (up.lower.arr \_ \_ f hf) (up.lower.arr\_permitted \_ \_ f hf)).comp (G.cover B).iso.onX = (G.cover A).iso.onX.comp (lo.lower.arr \_ \_ (G.arrow A B f hf) …}.

\textbf{Theorem} (\texttt{lifts}). The two routes to the projected lower layer agree up to the cover isomorphism, both on the parameter object and on the actual tuple host. Exact correspondence there identifies the prescription on the entire projected cube.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/DeletionPrescription.lean}{AEC/Section9/DeletionPrescription.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A permitted arrow between hosts, over the base and matching the values, gives the same type}{A permitted arrow between hosts, over the base and matching the values, gives the same type}}\label{lean:AEC.Section9.ProjectionOffLevel}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.DeletionPrescription} (sections/09-marked-boundaries.tex, lines 286--291).}\par\smallskip

Injectivity of the projected type map for a second tuple hosted at an arbitrary level.

Proposition 9.1 compares types at one base level. When only the first tuple is hosted at the base level, the second host is pushed up to a closed level of the class. Then a level-\texttt{μ} section is cut down that contains the pushed tuple. Same-level injectivity applies to the section, and Theorem 6.6 above the base level (\texttt{infra\_79s\_id\_testing}) carries the conclusion back. No two hosts above the base level are ever amalgamated.

\textbf{Theorem} (\texttt{sameGalois\_of\_arrow}). A permitted arrow between hosts, over the base and matching the values, gives the same type.

\textbf{Theorem} (\texttt{alignJoint\_refl}). Under the hypotheses displayed in its signature, \texttt{alignJoint (Equiv.refl idx) xs = xs}.

\textbf{Theorem} (\texttt{diagramEq\_alignRefl\_right}). Under the hypotheses displayed in its signature, \texttt{W.DiagramEq (X := X) (Y := Y) xs ys}.

\textbf{Theorem} (\texttt{diagramEq\_alignRefl\_left}). Under the hypotheses displayed in its signature, \texttt{W.DiagramEq (X := X) (Y := Y) xs ys}.

\textbf{Theorem} (\texttt{diagramEq\_flip}). Move a coordinate alignment to the other side of a diagram equality.

\textbf{Theorem} (\texttt{reflects\_offLevel}). On a refined class, same-level reflection of types at \texttt{μ} already reflects types whose second host has an arbitrary level, provided the first host lies at the base level.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/ProjectionOffLevel.lean}{AEC/Section9/ProjectionOffLevel.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 291--297 --- proof of Theorem 9.3}
Preservation is immediate
from projection of an isomorphism. The same calculation uses
free lifting and the mixed preservation and reflection in
Lemma~8.2 when comparing eligible levels;
all the tuple and approximation bounds are below the smaller
one. Composing elementary axis deletions proves the assertion
for every $P_s$. This completes the finite induction.
\end{sourcequote}

\subsubsection{\texorpdfstring{An \texttt{n}-axis object: one \texttt{K}-model for each subset of the axes, with strong inclusions along containment of …}{An n-axis object: one K-model for each subset of the axes, with strong inclusions along containment of ...}}\label{lean:AEC.Section9.FaceFamily}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 302--307 --- Definition 9.4}
\textbf{Definition 9.4} (Boundary).\enspace For an $n$-axis object $J$, its boundary $\partial J$ consists
of all the proper-axis projections $P_sJ$, with their specified
inclusions. For $n=0$ the boundary is empty. A boundary map
$h:\partial J\to\partial K$ is a compatible family of arrows
$h_s:P_sJ\to P_sK$ for proper $s$. A boundary isomorphism is
such a family of isomorphisms.
\end{sourcequote}

\textbf{Structure} (\texttt{FaceFamily}). An \texttt{n}-axis object: one \texttt{K}-model for each subset of the axes, with strong inclusions along containment of subsets.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/FaceFamily.lean}{AEC/Section9/FaceFamily.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A face is proper when it is not the full set of axes}{A face is proper when it is not the full set of axes}}\label{lean:AEC.Section9.BoundaryMap}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.FaceFamily} (sections/09-marked-boundaries.tex, lines 302--307).}\par\smallskip

\textbf{Definition} (\texttt{IsProper}). A face is proper when it is not the full set of axes. For \texttt{n = 0} the only face is empty, so the boundary is empty.

\textbf{Definition} (\texttt{boundaryShape}). The finite poset shape indexing all proper faces of an \texttt{n}-cube.

\textbf{Definition} (\texttt{FaceFamily.boundarySystem}). Regard the proper faces and their specified inclusions as a system.

\textbf{Structure} (\texttt{BoundaryMap}). The boundary \texttt{∂J} is the family of proper-axis projections, together with their specified inclusions. A boundary map is a compatible family of arrows on those faces.

\textbf{Definition} (\texttt{BoundaryMap.comp}). Composition follows the \texttt{SystemArrow.comp} convention: first \texttt{f}, then \texttt{g}.

\textbf{Definition} (\texttt{BoundaryMap.toSystemArrow}). A boundary map is a strong system arrow on the diagram of proper faces.

This packages compatibility only; it does not assert that the arrow is permitted by any particular working scheme or that it preserves distinguished data.

\textbf{Definition} (\texttt{IsBoundaryIso}). A boundary isomorphism is a boundary map whose face maps are bijective.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/BoundaryMap.lean}{AEC/Section9/BoundaryMap.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The new prescription lives in the retained sorts and projects, in the prescribed order, to the old …}{The new prescription lives in the retained sorts and projects, in the prescribed order, to the old ...}}\label{lean:AEC.Section9.IteratedIncrement}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.FaceFamily} (sections/09-marked-boundaries.tex, lines 302--307).}\par\smallskip

\textbf{Definition} (\texttt{SchemeProjection.LiftsPrescription}). The new prescription lives in the retained sorts and projects, in the prescribed order, to the old prescription. Using a common retained representative avoids identifying different hosts of a Galois type. The representative is at the base level, as in the same-level clause of Proposition 9.1. In particular iterating this condition lifts the \emph{given} root prescription.

\textbf{Theorem} (\texttt{sameGaloisType\_vertex}). Under the hypotheses displayed in its signature, \texttt{(t.val (e.symm i)).1 = (q.val (d.symm i)).1}.

\textbf{Theorem} (\texttt{LiftsPrescription.assignmentVertex}). Under the hypotheses displayed in its signature, \texttt{((p.assign hμ X).val ((p.arity hμ X).symm i)).1 = π.vmap ((r.assign (π.levels hμ) (π.obj X)).val ((r.arity (π.levels hμ) (π.obj X)).symm (finCongr (Classical.choose …}.

\textbf{Definition} (\texttt{layerFace}). The two copies of a face in the doubled shape of Theorem 8.6, written in subset coordinates. The new axis is the last one.

\textbf{Theorem} (\texttt{layerFace\_mono}). Under the hypotheses displayed in its signature, \texttt{Monotone (layerFace (n := n) upper)}.

\textbf{Theorem} (\texttt{layerFace\_lower\_proper}). Under the hypotheses displayed in its signature, \texttt{IsProper (layerFace (n := n) false s)}.

\textbf{Theorem} (\texttt{layerFace\_upper\_proper}). Under the hypotheses displayed in its signature, \texttt{IsProper (layerFace (n := n) true s)}.

\textbf{Definition} (\texttt{doubledFaceEquiv}). Reindex the vertices of the actual doubled shape of Theorem 8.6. Removing the last axis recovers the old face; testing its membership recovers the layer. The full cube also specifies the composite inclusions, which are determined by \texttt{CubeScheme.edge\_trans}.

\textbf{Structure} (\texttt{Layer}). Projection to a particular layer of the successor cube. The comparison isomorphisms identify not just the models at its vertices but their specified inclusions.

\textbf{Definition} (\texttt{inducedFaceMap}). Transport a map on one boundary face through the layer comparison isomorphisms.

\textbf{Theorem} (\texttt{inducedFaceMap\_strong}). The transported face map is strong.

\textbf{Theorem} (\texttt{inducedFaceMap\_compat}). Transported maps commute with the face inclusions.

\textbf{Definition} (\texttt{inducedBoundaryMap}). Restrict a boundary map on a successor cube to the boundary of either layer.

\textbf{Definition} (\texttt{inducedSystemArrow}). If every face in a layer lies in the successor boundary, the induced maps form a full system arrow on the previous cube.

\textbf{Definition} (\texttt{lowerSystemArrow}). The lower layer of an increment is entirely contained in the successor boundary, so a boundary map induces a full arrow on its projected working schemes.

\textbf{Definition} (\texttt{upperBoundaryMap}). The upper layer of an increment inherits a boundary map on its proper faces.

\textbf{Theorem} (\texttt{castSucc\_preimage\_layerFace}). Under the hypotheses displayed in its signature, \texttt{Fin.castSucc ⁻¹' layerFace upper s = s}.

\textbf{Theorem} (\texttt{layerFace\_upper\_proper\_iff}). The upper copy of a face is proper exactly when the face is.

\textbf{Theorem} (\texttt{Layer.lower\_vmap\_proper}). Every vertex of the lower layer is a proper vertex of the successor cube.

\textbf{Theorem} (\texttt{Layer.vmap\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective L.vmap}.

\textbf{Definition} (\texttt{Layer.pullOcc}). Read an occurrence of a layer as an occurrence of the successor cube, at its own vertex.

\textbf{Theorem} (\texttt{Layer.pullOcc\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (L.pullOcc A)}.

\textbf{Structure} (\texttt{AxisMark}). Definition 8.1 on the two actual layers of \texttt{A}: the vertical edge is a permitted inclusion, the mark realizes \texttt{p}, and the upper layer is all-dominated over the lower layer together with the mark.

\textbf{Definition} (\texttt{AxisMark.pair}). Read the two layers, the vertical inclusion, and the prescribed mark as a Section 8 object. Index the tuple by the prescription's positions, not by an arbitrary permutation.

\textbf{Structure} (\texttt{Increment}). A presentation of \texttt{D = C\textasciicircum{}b} (Theorem 8.6), using the two subset-indexed layers instead of the two summands of \texttt{SystemShape.doubled}. Every marked pair at a retained level occurs up to marked isomorphism. The permitted arrows, even between distinct levels, are exactly the componentwise strong arrows inducing position-preserving \texttt{MarkedArrow}s on those same pairs.

\textbf{Structure} (\texttt{AtZero}). A zero-cube is the original one-vertex scheme in subset coordinates. On its levels the projection identifies the objects, arrows and bounded diagrams; the sole face is \texttt{∅}. The root may carry fixed named data (Theorem 9.3: "allowing fixed bounded named data of a fixed diagram"); they are the zero cube's marks, which its permitted arrows preserve.

\textbf{Inductive type} (\texttt{IteratedIncrement}). The finite iteration, indexed by its \emph{actual output} and the stationary prescription lying over the original \texttt{r}. \texttt{zero} reindexes the single model; \texttt{succ} applies Definition 8.1 to the preceding working cube and lifts its prescription along the lower projection for the next step. This is a specification by witnesses, not a choice function for Theorem 8.6.

\textbf{Theorem} (\texttt{IteratedIncrement.assignment\_vertex\_empty}). Under the hypotheses displayed in its signature, \texttt{∀ μ (hμ : μ ∈ C.W.eligible) (X : C.W.Object μ hμ) (i : Fin p.n), ((p.assign hμ X).val ((p.arity hμ X).symm i)).1 = ⟨∅⟩}.

\textbf{Theorem} (\texttt{Increment.axisMark\_vertex}). Under the hypotheses displayed in its signature, \texttt{(step.upper.pullOcc A ((step.axis A).mark ((p.arity (step.lower.levels hμ) (step.lower.obj A)).symm i))).1.down = \{Fin.last n\}}.

\textbf{Theorem} (\texttt{IsProper.fin\_last\_singleton}). Under the hypotheses displayed in its signature, \texttt{IsProper (\{Fin.last n\} : Set (Fin (n + 1)))}.

\textbf{Definition} (\texttt{StationaryPrescription.AddsNewEntry}). Some entry of the prescribed tuple lies outside the base, at every object. Definition 8.1 also permits algebraic or empty tuples, for which strict inclusions need not be proper.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/IteratedIncrement.lean}{AEC/Section9/IteratedIncrement.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Mark-preserving boundary maps (Definition 9.4, Section 9 arrow convention)}{Mark-preserving boundary maps (Definition 9.4, Section 9 arrow convention)}}\label{lean:AEC.Section9.BoundaryMarks}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 309--315 --- Definition 9.4}
Lists in a boundary are lists of occurrences in its vertex
sorts. The diagram of a joint list records the specified
inclusion maps and all resulting equalities. In particular,
entries supplied from different faces can coincide in a
containing vertex. Compatibility on the named subfaces alone
is not asserted to settle these extra equalities; their
preservation will be part of the next argument.
\end{sourcequote}

A \texttt{BoundaryMap} records only the compatible strong face maps; this file adds the mark clause. The marks of the projection \texttt{P\_s J} are the marks of \texttt{J} located at vertices \texttt{t ⊆ s}, so a compatible family of mark-preserving face arrows is the same as compatible strong face maps that carry the marks of \texttt{J} located at proper vertices, label by label, bijectively onto the marks of \texttt{K} located at proper vertices (\texttt{BoundaryMap.PreservesMarks}).

\texttt{BoundaryMap.preservesMarks\_of\_completion} shows that the clause is necessary for the conclusion of Theorem 9.6: a completion through permitted arrows forces it.

For the iterated construction \texttt{CubeScheme.Increment} fixes these as the two layers' marks plus the axis mark at their own vertices (\texttt{Increment.markIdx}), so the clause is not vacuous; \texttt{MarkLayout.lean} transfers it to both layers.

\textbf{Definition} (\texttt{CubeScheme.ProperMarkIdx}). The indices of the distinguished data (marks) of \texttt{X} located at a proper vertex.

\textbf{Definition} (\texttt{BoundaryMap.PreservesMarks}). The face maps of \texttt{h} carry the marks of \texttt{J} at proper vertices onto the marks of \texttt{Kf} at proper vertices, bijectively and matching labels. Together with the strong compatible face maps of \texttt{BoundaryMap}, these are exactly compatible families of arrows \texttt{h\_s : P\_s J → P\_s Kf} of the projected marked schemes \texttt{C\_\{|s|\}}.

\textbf{Definition} (\texttt{CubeScheme.boundaryMap}). Restrict a full cube arrow to its proper faces.

\textbf{Theorem} (\texttt{BoundaryMap.PreservesMarks.comp}). Under the hypotheses displayed in its signature, \texttt{(f.comp g).PreservesMarks C}.

\textbf{Theorem} (\texttt{CubeScheme.IsMarked.label\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (C.markData.lab X)}.

\textbf{Theorem} (\texttt{BoundaryMap.preservesMarks\_of\_completion}). The mark clause is necessary for Theorem 9.6: if \texttt{toJ}, \texttt{toK} preserve the specified distinguished data and \texttt{toJ} restricts to \texttt{toK ∘ h} on every proper projection, then \texttt{h} preserves the marks.

\textbf{Theorem} (\texttt{CubeScheme.boundaryMap\_preservesMarks}). Under the hypotheses displayed in its signature, \texttt{(C.boundaryMap f).PreservesMarks C}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/BoundaryMarks.lean}{AEC/Section9/BoundaryMarks.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Every subset inclusion is a horizontal edge, or a vertical edge followed by an upper horizontal edge}{Every subset inclusion is a horizontal edge, or a vertical edge followed by an upper horizontal edge}}\label{lean:AEC.Section9.DoubledCube}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.BoundaryMarks} (sections/09-marked-boundaries.tex, lines 309--315).}\par\smallskip

\textbf{Theorem} (\texttt{old\_subset}). Under the hypotheses displayed in its signature, \texttt{s ⊆ t}.

\textbf{Theorem} (\texttt{not\_down}). Under the hypotheses displayed in its signature, \texttt{False}.

\textbf{Definition} (\texttt{Vertex}). An auxiliary construction, as displayed in the listing.

\textbf{Definition} (\texttt{Includes}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{edge}). Every subset inclusion is a horizontal edge, or a vertical edge followed by an upper horizontal edge. This choice makes sense even for a template on an order which is not of eligible size.

\textbf{Theorem} (\texttt{edge\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (edge X h)}.

\textbf{Theorem} (\texttt{edge\_comm}). Under the hypotheses displayed in its signature, \texttt{(f.onVertex j).comp (edge X h) = (edge Y h).comp (f.onVertex i)}.

\textbf{Theorem} (\texttt{decode\_subset}). Under the hypotheses displayed in its signature, \texttt{Includes ((doubledFaceEquiv n).symm s) ((doubledFaceEquiv n).symm t)}.

\textbf{Definition} (\texttt{system}). A construction producing a term of \texttt{SystemObject K (cubeShape (n + 1))}.

\textbf{Definition} (\texttt{arrow}). A construction producing a term of \texttt{SystemArrow K \_ (system X) (system Y)}.

\textbf{Theorem} (\texttt{includes\_same}). Under the hypotheses displayed in its signature, \texttt{layerFace u i.down ⊆ layerFace u j.down}.

\textbf{Definition} (\texttt{arrowEquiv}). No extra constraint is imposed on maps by adding the composite edges. Conversely, the original vertical map is recovered by cancelling the upper horizontal self-embedding; we need not assume the template already interprets that self-edge as an identity.

\textbf{Definition} (\texttt{occEquiv}). A construction producing a term of \texttt{Occurrence K \_ (system X) ≃ Occurrence K \_ X}.

\textbf{Theorem} (\texttt{occ\_arrow}). Under the hypotheses displayed in its signature, \texttt{occEquiv Y ((arrow f).mapOcc x) = f.mapOcc (occEquiv X x)}.

\textbf{Definition} (\texttt{readVertex}). A construction producing a term of \texttt{((system X).obj (doubledFaceEquiv n v)).carrier ≃[K.τ] (X.obj v).carrier}.

\textbf{Theorem} (\texttt{read\_edge}). Under the hypotheses displayed in its signature, \texttt{readVertex X j ((system X).edge (i := doubledFaceEquiv n i) (j := doubledFaceEquiv n j) h x) = edge X h (readVertex X i x)}.

\textbf{Theorem} (\texttt{read\_arrow}). Under the hypotheses displayed in its signature, \texttt{readVertex Y i ((arrow f).onVertex (doubledFaceEquiv n i) x) = f.onVertex i (readVertex X i x)}.

\textbf{Definition} (\texttt{template}). A construction producing a term of \texttt{TermTemplate K (cubeShape (n + 1))}.

\textbf{Theorem} (\texttt{edge\_refl}). Under the hypotheses displayed in its signature, \texttt{edge M.asDoubled (i := i) (j := i) Set.Subset.rfl = Language.Embedding.refl K.τ \_}.

\textbf{Theorem} (\texttt{edge\_trans}). Under the hypotheses displayed in its signature, \texttt{edge M.asDoubled (i := i) (j := k) (h.trans g) = (edge M.asDoubled g).comp (edge M.asDoubled h)}.

\textbf{Definition} (\texttt{faces}). The actual successor faces of any input marked pair, including all mixed inclusions.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/DoubledCube.lean}{AEC/Section9/DoubledCube.lean}}\par\smallskip

\subsection{\texorpdfstring{Completing a boundary into an extension}{Completing a boundary into an extension}}\label{sub:9.3}

\subsubsection{\texorpdfstring{The paired induction of Lemma 9.5 and Theorem 9.6 -171)}{The paired induction of Lemma 9.5 and Theorem 9.6 -171)}}\label{lean:AEC.Section9.PairedInduction}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 322--326 --- Lemma 9.5}
\textbf{Lemma 9.5} (Joint diagrams on the boundary).\enspace At the levels used for $\mathcal C_n$, every boundary map
between two $n$-axis objects at the same level preserves all
bounded $\mathcal C_n$-diagrams on their boundary unions.
This includes joint diagrams of entries from different faces
and all equality information on their actual overlaps.
\end{sourcequote}

"We prove the two assertions together by induction on n. ... At a positive dimension, after proving the diagram assertion we shall derive completion by a placement argument. Thus only lower-dimensional completion will be used in proving the next diagram assertion."

joint diagrams in dimension \texttt{n} give completion in dimension \texttt{n} (\texttt{completion\_of\_joint}, with the condition-(C) step \texttt{designated\_step}); \textasteriskcentered{} completion in dimension \texttt{n} gives the type claim for \texttt{C\_\{n+1\}} (the return tree, \texttt{boundary\_type\_of\_completion}); \textasteriskcentered{} the type claim gives joint diagrams in dimension \texttt{n + 1} (\texttt{infra\_9\_5\_joint\_succ}).

\textbf{Theorem} (\texttt{infra\_9\_5\_type\_claim\_of\_completion}). -155). At the levels of \texttt{D = C\textasciicircum{}b} lying in a sufficiently closed class of levels of \texttt{C} at which \texttt{C} has boundary completion, the type over \texttt{X⁻} of a bounded upper boundary list with \texttt{b⁻} equals the restriction along \texttt{e} of the type of its image with \texttt{b⁺}.

\textbf{Theorem} (\texttt{infra\_9\_5\_joint\_of\_completion}). For \texttt{D = C\textasciicircum{}b}: dimension one is \texttt{infra\_9\_5\_joint\_one}; in higher dimensions completion for \texttt{C} gives the type claim (\texttt{infra\_9\_5\_type\_claim\_of\_completion}), and the type claim gives the boundary diagrams (\texttt{infra\_9\_5\_joint\_succ}).

\textbf{Theorem} (\texttt{infra\_9\_5\_9\_6\_paired}). ). At sufficiently closed levels of every stage \texttt{C\_n} of the iterated construction, mark-preserving boundary maps preserve bounded boundary diagrams, and extend to arrows into a same-level extension of the target.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/PairedInduction.lean}{AEC/Section9/PairedInduction.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 9.5 (joint form) in dimension one}{Lemma 9.5 (joint form) in dimension one}}\label{lean:AEC.Section9.infra_9_5_joint_one}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.PairedInduction} (sections/09-marked-boundaries.tex, lines 322--326).}\par\smallskip

Theorem 9.3 identifies the full-scheme diagrams on that base with its projected diagrams. The given base arrow preserves the latter, proving the assertion."

In Lean: for \texttt{C\_1} produced by \texttt{CubeScheme.IteratedIncrement}, every boundary element lies in the lower layer (the base). The increment's \texttt{lower\_comparison} identifies \texttt{C\_1}-diagrams of retained lists with \texttt{C\_0}-diagrams of their projections; the boundary map induces a full arrow of \texttt{C\_0} (\texttt{CubeScheme.Layer.lowerSystemArrow}), which is permitted because the boundary map preserves the marks of the base, including any named data of the root (\texttt{Increment.lower\_permitted}), and permitted arrows preserve bounded diagrams (\texttt{WorkingScheme.diagram\_preserved}).

\textbf{Theorem} (\texttt{CubeScheme.boundaryOcc\_transport}). Move a tagged boundary element along an equality of faces.

\textbf{Theorem} (\texttt{infra\_9\_5\_joint\_one}). , at every eligible level of the iterated construction and for every boundary map.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_5_joint_one.lean}{AEC/Section9/infra\_9\_5\_joint\_one.lean}}\par\smallskip

\subsubsection{\texorpdfstring{At the levels used for $C_n$, every boundary map between two $n$-axis objects at the same level preserves all …}{At the levels used for C\_n, every boundary map between two n-axis objects at the same level preserves all ...}}\label{lean:AEC.Section9.infra_9_5_joint_above}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.PairedInduction} (sections/09-marked-boundaries.tex, lines 322--326).}\par\smallskip

This module establishes the following: At the levels used for $C_n$, every boundary map between two $n$-axis objects at the same level preserves all bounded $C_n$-diagrams on their boundary unions.

\textbf{Theorem} (\texttt{infra\_9\_5\_joint\_above}). \texttt{C\_n} is the output of the iterated construction (\texttt{CubeScheme.IteratedIncrement}), the boundary map consists of compatible strong face maps preserving the marks at proper vertices (\texttt{BoundaryMap.PreservesMarks}, Definition 9.4 with the Section 9 arrow convention), and a bounded list of tagged boundary elements (entries from different proper faces, possibly overlapping in a containing vertex) has the same \texttt{C\_n}-diagram as its image.

Proof notes: \textasteriskcentered{} \texttt{n = 0} is vacuous (\texttt{C\_0} has no proper faces); \texttt{n = 1} is \texttt{infra\_9\_5\_joint\_one}, via the increment's \texttt{lower\_comparison} and the induced lower arrow \texttt{Layer.lowerSystemArrow}, which is permitted in \texttt{C\_0} because the boundary map preserves the marks (\texttt{Increment.lower\_permitted}). \textasteriskcentered{} \texttt{n = 2} is also proved independently by \texttt{infra\_9\_5\_joint\_two}: the predecessor's boundary is retained by its lower projection, so Proposition 9.1 supplies the type claim. \textasteriskcentered{} \texttt{n = m + 2} is \texttt{infra\_9\_5\_joint\_succ} (\texttt{JointSucc.lean}): it splits the list into lower-layer entries and upper-layer entries, and combines the type claim \texttt{infra\_9\_5\_type\_claim the source infra\_9\_5\_base\_iso}), pointed Lemma 8.2 (\texttt{infra\_82\_pointed\_eligible}), and the layer glue (\texttt{Increment.boundary\_diagram\_of\_markedArrow}, \texttt{IncrementGlue.lean}). The level class is the intersection of the eligible classes of these four ingredients. \textasteriskcentered{} The type claim is the return-tree / orbit-counting argument. \textasteriskcentered{} Without \texttt{PreservesMarks} the statement is false: moving the newest mark on its singleton face (vector spaces, \texttt{b ↦ 2b}) changes the diagram. \textasteriskcentered{} Not used: separate facewise comparisons do not determine equalities on overlaps, and full maps from both return-tree children are not retained (only boundary maps are).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_5_joint_above.lean}{AEC/Section9/infra\_9\_5\_joint\_above.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The condition-(C) extension step over designated sorts (Theorem 9.6, -169)}{The condition-(C) extension step over designated sorts (Theorem 9.6, -169)}}\label{lean:AEC.Section9.DesignatedC}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 331--342 --- Theorem 9.6}
\textbf{Theorem 9.6} (Amalgamated boundary completion).\enspace For each finite $n$, at sufficiently closed levels the following
holds. If $J$ and $K$ are $\mathcal C_n$-objects at the same
level and $h:\partial J\to\partial K$ is a boundary map,
there are arrows
\[
 K\longrightarrow K^*,\qquad J\longrightarrow K^*
\]
in $\mathcal C_n$ such that the second restricts to the
composite of $h$ with the first on every proper projection.
The extension is in the same scheme and at the same level.
No assertion about completion between distinct levels is
needed here.
\end{sourcequote}

Generic in a working scheme \texttt{W}. A family of parameters \texttt{pJ : P → Occurrence J} exhausts the occurrences of \texttt{J} at a set \texttt{𝒱} of designated vertices (for a cube, the proper faces), and \texttt{pK : P → Occurrence Kf} is a candidate image of it. Condition (C) for bounded lists \texttt{d} in \texttt{J} and \texttt{d'} in \texttt{Kf} says that \texttt{(d, u)} and \texttt{(d', pK u)} have equal diagrams for every bounded parameter list \texttt{u}. The step extends \texttt{d} by an arbitrary bounded list, after enlarging \texttt{Kf} at the same level.

\textbf{Definition} (\texttt{DesignatedC}). \textbf{Condition (C)} ): the lists \texttt{d} in \texttt{J} and \texttt{d'} in \texttt{Kf} have equal diagrams jointly with every bounded list of parameters and its candidate image.

\textbf{Definition} (\texttt{DesignatedStepAt}). \textbf{The extension step for condition (C), at one level} -169). If \texttt{(d, d')} satisfies (C) and \texttt{c} is a bounded list of \texttt{J}, there are a same-level extension \texttt{k : Kf → K'} and a list \texttt{c'} of \texttt{K'} such that \texttt{(d ⊕ c, k d' ⊕ c')} satisfies (C) for the candidate images composed with \texttt{k}. The parameters \texttt{pJ} exhaust the occurrences of \texttt{J} at the designated vertices \texttt{𝒱}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/DesignatedC.lean}{AEC/Section9/DesignatedC.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Completion from joint diagrams (Theorem 9.6, -171)}{Completion from joint diagrams (Theorem 9.6, -171)}}\label{lean:AEC.Section9.DesignatedCompletion}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.DesignatedC} (sections/09-marked-boundaries.tex, lines 331--342).}\par\smallskip

Iterating the condition-(C) step through \texttt{ω} stages along an exhaustion of the source and taking the union gives an arrow extending the candidate images of the designated parameters.

\textbf{Structure} (\texttt{DesignatedStage}). A stage of the completion ): a same-level extension \texttt{k : Kf → X} and a list \texttt{ys} of \texttt{X} such that \texttt{(xs, ys)} satisfies condition (C) for the candidate images composed with \texttt{k}.

\textbf{Theorem} (\texttt{sum\_lt\_level}). Under the hypotheses displayed in its signature, \texttt{\#(a ⊕ b) < μ}.

\textbf{Theorem} (\texttt{pempty\_lt\_level}). Under the hypotheses displayed in its signature, \texttt{\#PEmpty.\{u + 1\} < μ}.

\textbf{Theorem} (\texttt{DesignatedStage.initial}). The initial stage: the empty list, in \texttt{Kf} itself.

\textbf{Theorem} (\texttt{DesignatedStage.next}). One extension step between stages, coherent along a reindexing of the lists.

\textbf{Theorem} (\texttt{DesignatedStage.exists\_chain}). The \texttt{ω}-sequence of stages along an increasing sequence of bounded lists.

\textbf{Theorem} (\texttt{arrow\_comp\_refl}). Under the hypotheses displayed in its signature, \texttt{f.comp (SystemArrow.refl Y) = f}.

\textbf{Theorem} (\texttt{arrow\_refl\_comp}). Under the hypotheses displayed in its signature, \texttt{(SystemArrow.refl X).comp f = f}.

\textbf{Theorem} (\texttt{exists\_nat\_chain\_union}). \textbf{Union of an \texttt{ω}-chain of same-level arrows} (Definition 5.2(1)).

\textbf{Theorem} (\texttt{designated\_completion\_at}). \textbf{Completion at one level} -171): the \texttt{ω}-iteration of the extension step along a vertexwise exhaustion of \texttt{J}, and the union of the resulting chain.

\textbf{Theorem} (\texttt{designated\_completion}). \textbf{Completion over designated sorts.} At sufficiently closed levels, if every bounded list of designated parameters of \texttt{J} has the diagram of its candidate image in \texttt{Kf}, some same-level extension of \texttt{Kf} receives an arrow from \texttt{J} extending the candidate images. The extension step for condition (C) at that level is a hypothesis here; it is \texttt{designated\_step}.

\textbf{Definition} (\texttt{BoundaryJointAt}). : every mark-preserving boundary map between objects of that level preserves the diagram of every bounded boundary list.

\textbf{Theorem} (\texttt{completion\_of\_joint}). -171).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/DesignatedCompletion.lean}{AEC/Section9/DesignatedCompletion.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Theorem 9.6 in dimension zero}{Theorem 9.6 in dimension zero}}\label{lean:AEC.Section9.infra_9_6_zero}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.DesignatedC} (sections/09-marked-boundaries.tex, lines 331--342).}\par\smallskip

\texttt{AtZero.full} lifts the isomorphism to a permitted arrow of \texttt{C\_0}. A \texttt{0}-cube has no proper faces, so the boundary condition is vacuous.

\textbf{Theorem} (\texttt{IsProper.fin\_zero\_false}). A \texttt{0}-cube has no proper faces.

\textbf{Theorem} (\texttt{infra\_9\_6\_zero}). , at every eligible level of a marked zero cube (no threshold, and no mark hypothesis is needed since a \texttt{0}-cube has no boundary). Two objects at one level have the same empty diagram, so they are isomorphic in the scheme.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_6_zero.lean}{AEC/Section9/infra\_9\_6\_zero.lean}}\par\smallskip

\subsubsection{\texorpdfstring{In the first marked increment, a boundary map extends to the upper layer by Proposition 7.5: the axis tuple …}{In the first marked increment, a boundary map extends to the upper layer by Proposition 7.5: the axis tuple ...}}\label{lean:AEC.Section9.infra_9_6_one}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.DesignatedC} (sections/09-marked-boundaries.tex, lines 331--342).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_9\_6\_one\_upper}). In the first marked increment, a boundary map extends to the upper layer by Proposition 7.5: the axis tuple is all-dominated and its type is transported by the tied prescription.

\textbf{Theorem} (\texttt{infra\_9\_6\_one}). Complete a one-axis boundary map in the given target itself. The upper-layer extension and the prescribed lower arrow form a marked-pair arrow, so the increment glue applies.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_6_one.lean}{AEC/Section9/infra\_9\_6\_one.lean}}\par\smallskip

\subsubsection{\texorpdfstring{If $J$ and $K$ are $C_n$-objects at the same level and $h \colon \partial J \to \partial K$ is a boundary …}{If J and K are C\_n-objects at the same level and h J K is a boundary ...}}\label{lean:AEC.Section9.infra_9_6_above}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.DesignatedC} (sections/09-marked-boundaries.tex, lines 331--342).}\par\smallskip

This module establishes the following: If $J$ and $K$ are $C_n$-objects at the same level and $h \colon \partial J \to \partial K$ is a boundary map, there are arrows $K \to K^{\ast}$, $J \to K^{\ast}$ in $C_n$ such that the second restricts to the composite of $h$ with the first on every proper projection.

\textbf{Theorem} (\texttt{infra\_9\_6\_above}). Proof: \textasteriskcentered{} Dimension zero is \texttt{infra\_9\_6\_zero} (empty boundary, empty diagrams are equal). Dimension one is also proved directly by \texttt{infra\_9\_6\_one}: Proposition 7.5 extends the upper-layer axis mark over the lower boundary arrow and \texttt{Increment.glue} gives an arrow into the given target. \textasteriskcentered{} In general the theorem is proved together with Lemma 9.5 by induction on the number of axes (\texttt{infra\_9\_5\_9\_6\_paired the source CubeScheme.completion\_of\_joint}. The boundary of the source is the family of designated term sorts at the proper vertices of a well-ordered chart. \texttt{designated\_step} extends a bounded assignment satisfying condition (C): compact placement in a well-ordered chart of the current extension of the target with the previous entries as parameters (\texttt{PlacementRel.compact\_placement}), then, to check (C) beyond the first testing cardinal, the candidate diagrams are pulled back to the source chart, compactified there, and compared by uniform testing on designated parts (\texttt{NatRel.exists\_designatedTester}). No natural-layout assumption on the images in the target is used. \texttt{designated\_completion} iterates through \texttt{ω} stages along an exhaustion containing strong submodel enumerations and applies the exhaustion criterion of the working package.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_6_above.lean}{AEC/Section9/infra\_9\_6\_above.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 9.6}{Assembly of the proof of result 9.6}}\label{lean:AEC.Section9.infra_9_6_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.DesignatedC} (sections/09-marked-boundaries.tex, lines 331--342).}\par\smallskip

Theorem 9.6 on the tail of eligible levels above its threshold.

\textbf{Theorem} (\texttt{infra\_9\_6\_remaining}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hT : Tail C.W.eligible T, ∀ μ (hμ : μ ∈ T) (J Kf : C.W.Object μ (Tail.mem hT hμ)) (h : BoundaryMap K (C.faces \_ J) (C.faces \_ Kf)), h.PreservesMarks C → ∃ (Star : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_6_remaining.lean}{AEC/Section9/infra\_9\_6\_remaining.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 346--352 --- proof}
\emph{Proof.}\enspace Theorem~9.6]
We prove the two assertions together by induction on $n$.
For $n=0$ the diagram assertion is empty, and joint embedding
gives completion. At a positive dimension, after proving the
diagram assertion we shall derive completion by a placement
argument. Thus only lower-dimensional completion will be used
in proving the next diagram assertion.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 354--357 --- proof}
For $n=1$, its only proper projection is its base.
Theorem~9.3 identifies the full-scheme
diagrams on that base with its projected diagrams. The given
base arrow preserves the latter, proving the assertion.
\end{sourcequote}

\subsubsection{\texorpdfstring{The type over \texttt{X⁻} of a bounded boundary tuple of \texttt{Y⁻} together with \texttt{b⁻} equals the}{The type over X of a bounded boundary tuple of Y together with b equals the}}\label{lean:AEC.Section9.infra_9_5_type_claim}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 359--370 --- proof}
Let $n=m+1$ with $m\ge1$, and write the source and target as
\[
 (X^-\le Y^-,b^-),\qquad (X^+\le Y^+,b^+)
\]
over $\mathcal C_m$. A boundary map gives a full base arrow
$e:X^-\to X^+$ and a boundary map
$h:\partial Y^-\to\partial Y^+$ agreeing with $e$ on
$\partial X^-$; the upper faces also specify
$h(b^-)=b^+$. Let $v$ be a bounded tuple from
$\partial Y^-$, enlarged to include $b^-$.
We first claim that its type over $X^-$ in $\mathcal C_m$
equals the restriction along $e$ of the type of $h(v)$.
\end{sourcequote}

This module establishes the following: the type over \texttt{X⁻} of a bounded boundary tuple of \texttt{Y⁻} together with \texttt{b⁻} equals the.

\textbf{Theorem} (\texttt{infra\_9\_5\_type\_claim\_two}). The type claim for a two-axis successor. Its predecessor boundary consists entirely of retained lower-layer sorts, so Proposition 9.1 reflects the projected type equality over the full predecessor base. This case does not use the admitted higher-dimensional claim.

\textbf{Theorem} (\texttt{infra\_9\_5\_type\_claim}). Write the source and target of a mark-preserving boundary map of \texttt{D = C\textasciicircum{}b} as the axis pairs \texttt{(X⁻ ≤ Y⁻, b⁻)} and \texttt{(X⁺ ≤ Y⁺, b⁺)} over \texttt{C}, with the induced full base arrow \texttt{e : X⁻ → X⁺} (\texttt{Layer.lowerSystemArrow}) and the induced upper boundary map \texttt{h : ∂Y⁻ → ∂Y⁺} (\texttt{Layer.upperBoundaryMap}). At sufficiently closed levels, for a bounded tuple \texttt{v} of upper boundary elements, the type over \texttt{X⁻} of \texttt{(v, b⁻)} equals the restriction along \texttt{e} of the type of \texttt{(h(v), b⁺)}, the marks matched by position (\texttt{Increment.axisMark\_boundary\_map}: "the upper faces also specify h(b⁻) = b⁺").

Proof: \textasteriskcentered{} The two-axis case is \texttt{infra\_9\_5\_type\_claim\_two the source infra\_9\_5\_9\_6\_paired} (\texttt{PairedInduction.lean}), and it supplies boundary completion for \texttt{C} at sufficiently closed levels. Completion for \texttt{C} gives the claim by \texttt{infra\_9\_5\_type\_claim\_of\_completion}, which applies the return tree (\texttt{CubeScheme.boundary\_type\_of\_completion}, \texttt{ReturnTreeBuild.lean}) to the axis pairs. \textasteriskcentered{} Ingredients of the induction: the return tree (\texttt{ReturnTreeSkeleton.lean}, \texttt{ReturnTreeNode.lean}, \texttt{ReturnTreeBuild.lean}; orbit bound \texttt{returnTree\_orbit\_bound\_of\_splits}, Lemma 6.1); the reduction of boundary diagrams to the type claim (\texttt{infra\_9\_5\_joint\_succ the source designated\_step}: compact placement in a chart of the target and uniform testing over the designated boundary sorts of a chart of the source; \texttt{designated\_completion}: the \texttt{ω}-chain and the exhaustion criterion). The retained maps are still boundary maps only: no full map of a minus child is kept. \textasteriskcentered{} Downstream: \texttt{infra\_9\_5\_base\_iso} replaces \texttt{e} by an isomorphism agreeing with it on any bounded list; pointed Lemma 8.2 (\texttt{infra\_82\_pointed\_eligible}) and \texttt{Increment.boundary\_diagram\_of\_markedArrow} then give the full boundary diagrams.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_5_type_claim.lean}{AEC/Section9/infra\_9\_5\_type\_claim.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 372--381 --- proof}
Suppose instead that a bounded tuple $f$ from $X^-$ witnesses
a difference. Put
\[
 \delta_0=D_{\mathcal C_m}(f,v),\qquad
 \delta_1=D_{\mathcal C_m}(e(f),h(v)),
 \qquad \delta_0\ne\delta_1.
\]
Choose an infinite bounded $\chi$ satisfying
$\chi^{|f|+\aleph_0}=\chi$, bounding $|v|$ and all the
label and orbit-counting costs.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 381--389 --- proof}
Let $\epsilon$ be the least
cardinal with $2^\epsilon>\chi$. Cantor's Theorem gives
$\epsilon\le\chi$, and minimality gives $2^{|i|}\le\chi$
for every $i<\epsilon$. Consequently
\[
 \left|{}^{<\epsilon}2\right|\le\chi,
 \qquad 2^\epsilon\le 2^\chi<\mu,
\]
where $\mu$ is the common level.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 389--391 --- proof}
Every accumulator and branch
world below will have size $\mu$, and the total number of
amalgamations remains below $\mu$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 393--400 --- proof}
We construct branch worlds $W_s\in\mathcal C_m$ for
$s\in{}^{\le\epsilon}2$, carrying tuples $f_s$, with
coherent full arrows along each branch. Their proper
boundaries have compatible arrows
\[
 q_s:\partial W_s\longrightarrow\partial A
\]
into an increasing common accumulator $A\in\mathcal C_m$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 401--405 --- proof}
The accumulator may be enlarged at each operation; existing
boundary arrows are always composed with its enlargement
arrow. The invariant requires coherence of these boundary
arrows with the branch arrows. It does not require full maps
of all the branch worlds into the accumulator to be retained.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 407--415 --- proof}
Start with $W_\varnothing=X^-$, its tuple $f$, and the
identity boundary map into $A=X^-$. At a node $s$, diagram
preservation along the branch shows that
$D(f_s)=D(f)$. Bounded homogeneity supplies an isomorphism
\[
 k_s:X^-\overset{\cong}{\longrightarrow}W_s,
 \qquad k_s(f)=f_s.
\]
There is no coherence requirement on the choices of $k_s$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 416--421 --- proof}
Choose the minus child to be a copy of $Y^-$ attached over
$W_s$ by $k_s^{-1}$, and the plus child to be a copy of
$Y^+$ attached by $e k_s^{-1}$. These choices give the full
branch arrows. In each child, $f$ denotes the image of $f_s$;
the corresponding upper boundary lists have diagrams
$\delta_0$ and $\delta_1$ with it.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 421--426 --- proof}
Transporting $h$ gives
a boundary arrow
\[
 h_s:\partial W_{s0}\longrightarrow\partial W_{s1}
\]
over $\partial W_s$, matching the two copies of $v$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 428--432 --- proof}
Apply the already proved completion theorem in dimension $m$
to $q_s$. After enlarging the accumulator, this gives a full
map $W_s\to A_0$ extending $q_s$. Ordinary amalgamation in
$\mathcal C_m$ then puts the plus child in an enlargement
$A_1$ over this full map.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 432--441 --- proof}
Let $G_1:W_{s1}\to A_1$ be the
resulting arrow. Retain its boundary restriction as $q_{s1}$,
and define
\[
 q_{s0}=q_{s1}h_s.
\]
Both restrict to the preceding $q_s$, after enlargement, and
the two boundary copies of $v$ have one common image $v_s$
in $A_1$. The temporary full maps to $A_0$ and $A_1$ are
no longer part of the invariant.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 441--443 --- proof}
In particular the minus
child has not been required to send its copy of $f$ to the
temporary image of $f_s$ in the accumulator.
\end{sourcequote}

\subsubsection{\texorpdfstring{The local return-tree construction for Lemma 9.5}{The local return-tree construction for Lemma 9.5}}\label{lean:AEC.Section9.ReturnTree}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 445--476 --- proof}
\begin{center}
\begin{tikzpicture}[>=Latex, every node/.style={font=\small},
  world/.style={draw,rounded corners,inner sep=5pt},
  boundary/.style={draw,inner sep=4pt}]
 \node[world] (w) at (0,2.4) {$W_s,f_s$};
 \node[world] (w0) at (-2,1.1) {$W_{s0},f_{s0}$};
 \node[world] (w1) at (2,1.1) {$W_{s1},f_{s1}$};
 \node[boundary] (b0) at (-2,-.1) {$\partial W_{s0}$};
 \node[boundary] (b1) at (2,-.1) {$\partial W_{s1}$};
 \node[world] (a) at (0,-1.7) {$A_1\ni v_s$};
 \draw[->] (w) -- (w0);
 \draw[->] (w) -- (w1);
 \draw (w0) -- node[left] {boundary} (b0);
 \draw (w1) -- node[right] {boundary} (b1);
 \draw[->] (b0) -- node[above] {$h_s$} (b1);
 \draw[->,dashed] (b0) -- node[left] {$q_{s0}$} (a);
 \draw[->,dashed] (b1) -- node[right] {$q_{s1}$} (a);
 \draw[->,dotted,rounded corners=6pt] (w1.east) -- (4.2,1.1)
   -- node[right] {$G_1$} (4.2,-1.7) -- (a.east);
\end{tikzpicture}
\par\smallskip\textit{Figure: A return-tree split. Solid arrows between worlds are
retained along their separate branches. Dashed boundary maps
persist in the common accumulator and agree on the test $v_s$.
Each dashed arrow denotes a compatible family of maps into the
proper projections of $A_1$.
The dotted full map is used to choose the plus boundary map
and need not be retained at later splits. Full maps of all
leaf worlds are installed only after the splitting tests have
been fixed.}
\end{center}
\end{sourcequote}

The split uses completion only for the predecessor cube, followed by same-level amalgamation (Section 9, -136). Only the minus child's boundary is installed in the accumulator. Boundary maps pass to covering unions at the same level. The final orbit bound applies once the leaves and their separating split tests have been constructed. The generic reduction from first divergence to pairwise leaf separation is proved below. The tree itself is built in \texttt{ReturnTreeSkeleton.lean}, \texttt{ReturnTreeNode.lean} and \texttt{ReturnTreeBuild.lean}.

\textbf{Definition} (\texttt{BoundaryCompletionAt}). The fixed-level assertion used as the lower-dimensional induction hypothesis in the return tree. This is exactly the conclusion of Theorem 9.6 at one level.

\textbf{Theorem} (\texttt{returnSplit}). One return split. The two child maps have the same boundary image of every test matched by \texttt{h}. No full map of the minus child into the accumulator is asserted.

\textbf{Theorem} (\texttt{boundaryMap\_chain\_lift}). Compatible boundary maps pass to a covering chain union. The common-upper-bound property is applied separately at each proper vertex, not to nonexistent full maps into \texttt{A}.

\textbf{Theorem} (\texttt{returnTree\_orbit\_bound}). The return-tree orbit bound. Once all leaves are installed in a common accumulator, a family separated pairwise by the retained split tests has at most \texttt{χ} members.

\textbf{Theorem} (\texttt{returnTree\_first\_divergence}). Under the hypotheses displayed in its signature, \texttt{∀ η θ : ε → Bool, η ≠ θ → ∃ s : Σ i : ε, Set.Iio i → Bool, ¬ C.W.DiagramEq (X := A) (Y := A) (Sum.elim (xs η) (tests s)) (Sum.elim (xs θ) (tests s))}.

\textbf{Theorem} (\texttt{returnTree\_orbit\_bound\_of\_splits}). Once a binary return tree has been built and every split separates its two descendant branches, the orbit bound applies to all leaves.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/ReturnTree.lean}{AEC/Section9/ReturnTree.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Nodes of the return tree -149)}{Nodes of the return tree -149)}}\label{lean:AEC.Section9.ReturnTreeNode}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.ReturnTree} (sections/09-marked-boundaries.tex, lines 445--476).}\par\smallskip

Here every accumulator piece is a level-\texttt{μ} subobject of the fixed level-\texttt{ν} object \texttt{Big}, into which Corollary 6.7 places each enlargement.

\textbf{Theorem} (\texttt{SystemArrow.comp\_apply\_of\_eq}). Under the hypotheses displayed in its signature, \texttt{g.onVertex v (f.onVertex v x) = i.onVertex v x}.

\textbf{Theorem} (\texttt{SystemArrow.eq\_of\_comp\_apply}). Under the hypotheses displayed in its signature, \texttt{f = f'}.

\textbf{Structure} (\texttt{ReturnNode}). The data packaged in its fields, as displayed in the listing.

\textbf{Definition} (\texttt{Valid}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{le}). \texttt{nd'} extends \texttt{nd} inside \texttt{Big}.

\textbf{Theorem} (\texttt{le\_refl}). Under the hypotheses displayed in its signature, \texttt{nd.le nd}.

\textbf{Theorem} (\texttt{le\_trans}). Under the hypotheses displayed in its signature, \texttt{nd.le nd''}.

\textbf{Theorem} (\texttt{le.factor}). Under the hypotheses displayed in its signature, \texttt{∃ k : SystemArrow K (cubeShape.\{u\} n) (C.W.asSystem hμ nd.W) (C.W.asSystem hμ nd'.W), C.W.permitted (X := nd.W) (Y := nd'.W) k ∧ k.comp nd'.ι = nd.ι}.

\textbf{Theorem} (\texttt{le.factorA}). Under the hypotheses displayed in its signature, \texttt{∃ k : SystemArrow K (cubeShape.\{u\} n) (C.W.asSystem hμ nd.A) (C.W.asSystem hμ nd'.A), C.W.permitted (X := nd.A) (Y := nd'.A) k ∧ k.comp nd'.a = nd.a}.

\textbf{Theorem} (\texttt{le.map\_f}). The factor arrow between the worlds carries the carried list to the carried list.

\textbf{Theorem} (\texttt{le.push\_eq}). The factor arrow between the worlds commutes with the boundary maps into \texttt{Big}.

\textbf{Definition} (\texttt{Carries}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{Carries.mono}). A carried test persists along the branch.

\textbf{Theorem} (\texttt{Carries.diagram}). A full arrow of the world into \texttt{Big} extending the boundary map reads the carried test and the carried list jointly with diagram \texttt{d}.

\textbf{Definition} (\texttt{root}). The root: the base object as its own accumulator piece.

\textbf{Theorem} (\texttt{root\_valid}). Under the hypotheses displayed in its signature, \texttt{(root X ι₀ f₀).Valid f₀}.

\textbf{Theorem} (\texttt{complete\_leaf}). At a leaf, completion and Corollary 6.7 give a full arrow of the world into \texttt{Big} extending its boundary map.

\textbf{Theorem} (\texttt{split}). \textbf{The split} -136). Completion and amalgamation enlarge the accumulator piece so that the two boundary copies of the test \texttt{t} have one common image \texttt{τ}.

\textbf{Theorem} (\texttt{chain\_union}). \textbf{Limits} -149). An increasing chain of valid nodes of length at most \texttt{μ} has a valid upper bound: the unions of the worlds and of the accumulator pieces, placed in \texttt{Big} by the common-upper-bound clause, with the boundary maps passing to the union.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/ReturnTreeNode.lean}{AEC/Section9/ReturnTreeNode.lean}}\par\smallskip

\subsubsection{\texorpdfstring{In a one-axis cube, the entire boundary is retained by the lower projection}{In a one-axis cube, the entire boundary is retained by the lower projection}}\label{lean:AEC.Section9.BoundaryTypeOne}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 478--485 --- proof}
Process the nodes of each level successively. At a limit
height take the union of the worlds along each branch and
the union of the accumulators constructed so far. Their
sizes are still $\mu$. The boundary arrows into the union
accumulator exist by the chain and common-upper-bound clauses
in every proper projection. Full branch arrows and the
carried tuples also pass to the unions. This establishes
the invariant through height $\epsilon$.
\end{sourcequote}

\textbf{Theorem} (\texttt{boundary\_type\_one}). In a one-axis cube, the entire boundary is retained by the lower projection. Type reflection for that projection therefore identifies boundary tuples over the full base.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/BoundaryTypeOne.lean}{AEC/Section9/BoundaryTypeOne.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A stage: an object of level \texttt{μ} with a permitted arrow into the ambient \texttt{N}}{A stage: an object of level mu with a permitted arrow into the ambient N}}\label{lean:AEC.Section9.ProjectionBranchChain}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.BoundaryTypeOne} (sections/09-marked-boundaries.tex, lines 478--485).}\par\smallskip

Branch chains for Proposition 9.1 (injectivity): a continuous chain at one level \texttt{μ} inside an ambient \texttt{N} of a larger level, whose successor steps adjoin a retained 6.10 free lift of a prescribed type over the current stage. The recursion follows \texttt{General.WtRec} (stages are objects over the ambient, so maps between stages are unique factorizations); limits are directed unions (\texttt{general\_54\_directed\_union}) of chains of length at most \texttt{μ}.

\textbf{Definition} (\texttt{Over}). A stage: an object of level \texttt{μ} with a permitted arrow into the ambient \texttt{N}.

\textbf{Definition} (\texttt{Le}). \texttt{s} sits in \texttt{t} over \texttt{N}.

\textbf{Theorem} (\texttt{arrow\_eq}). Under the hypotheses displayed in its signature, \texttt{f = f'}.

\textbf{Theorem} (\texttt{le\_refl'}). Under the hypotheses displayed in its signature, \texttt{Le s s}.

\textbf{Theorem} (\texttt{le\_trans'}). Under the hypotheses displayed in its signature, \texttt{Le s t → Le t r → Le s r}.

\textbf{Definition} (\texttt{lmap}). The unique factorization witnessing \texttt{Le s t}.

\textbf{Theorem} (\texttt{lmap\_arrow}). Under the hypotheses displayed in its signature, \texttt{C.permitted (X := s.1) (Y := t.1) (lmap h)}.

\textbf{Theorem} (\texttt{lmap\_spec}). Under the hypotheses displayed in its signature, \texttt{SystemArrow.comp (lmap h) t.2.1 = s.2.1}.

\textbf{Theorem} (\texttt{lmap\_trans}). Under the hypotheses displayed in its signature, \texttt{SystemArrow.comp (lmap h1) (lmap h2) = lmap h3}.

\textbf{Theorem} (\texttt{lmap\_apply}). Under the hypotheses displayed in its signature, \texttt{t.2.1.onVertex v ((lmap h).onVertex v x) = s.2.1.onVertex v x}.

\textbf{Structure} (\texttt{LimOut}). The output of one limit step.

\textbf{Theorem} (\texttt{limOut\_nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty (LimOut cf hch)}.

\textbf{Definition} (\texttt{limOutOf}). The chosen limit output.

\textbf{Definition} (\texttt{limStage}). The limit stage: the directed union (default \texttt{s0} off valid chains).

\textbf{Theorem} (\texttt{limStage\_eq}). Under the hypotheses displayed in its signature, \texttt{limStage hC hμl s0 k cf = ⟨(limOutOf hC hμl k cf hne hι hch).U, (limOutOf hC hμl k cf hne hι hch).h, (limOutOf hC hμl k cf hne hι hch).hh⟩}.

\textbf{Theorem} (\texttt{lim\_le}). Under the hypotheses displayed in its signature, \texttt{Le (cf j) (limStage hC hμl s0 k cf)}.

\textbf{Theorem} (\texttt{lim\_cover}). Under the hypotheses displayed in its signature, \texttt{∃ i y, ∀ f : SystemArrow K S (C.asSystem hμ (cf i).1) (C.asSystem hμ t.1), SystemArrow.comp f t.2.1 = (cf i).2.1 → f.onVertex v y = x}.

\textbf{Theorem} (\texttt{bij\_of\_eq}). Same-object maps over \texttt{N} that factor the base map are vertexwise bijective.

\textbf{Definition} (\texttt{push}). Push a retained tuple along an arrow.

\textbf{Theorem} (\texttt{push\_injective}). Under the hypotheses displayed in its signature, \texttt{b = b'}.

\textbf{Definition} (\texttt{Good}). The successor requirement: the new mark is a free lift of the \texttt{i}-th prescribed type over the current stage, of that type over \texttt{X}.

\textbf{Definition} (\texttt{SuccHyp}). The successor hypothesis: free lifts embed into the ambient over the current stage.

\textbf{Structure} (\texttt{SuccOut}). The output of one successor step.

\textbf{Definition} (\texttt{succOut}). The chosen successor output.

\textbf{Definition} (\texttt{succStage}). The successor stage.

\textbf{Theorem} (\texttt{le\_succ}). Under the hypotheses displayed in its signature, \texttt{Le s (succStage P hS s i g hg)}.

\textbf{Definition} (\texttt{markOf}). The new mark, read in the ambient.

\textbf{Theorem} (\texttt{succ\_good}). Under the hypotheses displayed in its signature, \texttt{Good P T E i g hg f hf b}.

\textbf{Theorem} (\texttt{succ\_val}). Under the hypotheses displayed in its signature, \texttt{∃ y, t.2.1.onVertex \_ y = (markOf P hS s i g hg a).2}.

\textbf{Definition} (\texttt{s0}). The first stage \texttt{X}, inside the ambient.

\textbf{Definition} (\texttt{sopF}). Successor operator.

\textbf{Definition} (\texttt{lopF}). Limit operator.

\textbf{Definition} (\texttt{c}). The stages.

\textbf{Theorem} (\texttt{c\_le}). Under the hypotheses displayed in its signature, \texttt{∀ i k, i ≤ k → Le (c P hC hμl x0 hx0 hS i) (c P hC hμl x0 hx0 hS k)}.

\textbf{Theorem} (\texttt{c\_min}). Under the hypotheses displayed in its signature, \texttt{c P hC hμl x0 hx0 hS j = s0 x0 hx0}.

\textbf{Theorem} (\texttt{s0\_le}). Under the hypotheses displayed in its signature, \texttt{Le (s0 x0 hx0) (c P hC hμl x0 hx0 hS j)}.

\textbf{Theorem} (\texttt{c\_succ}). Under the hypotheses displayed in its signature, \texttt{c P hC hμl x0 hx0 hS j = succStage P hS (c P hC hμl x0 hx0 hS i) i (lmap (s0\_le P hC hμl hI x0 hx0 hS i)) (lmap\_arrow (s0\_le P hC hμl hI x0 hx0 hS i))}.

\textbf{Definition} (\texttt{markN}). The \texttt{i}-th mark, read in the ambient.

\textbf{Theorem} (\texttt{exists\_covBy}). Under the hypotheses displayed in its signature, \texttt{∃ k : WithTop I, (i : WithTop I) ⋖ k ∧ ∀ j, (i : WithTop I) < j → k ≤ j}.

\textbf{Theorem} (\texttt{val\_mem}). Under the hypotheses displayed in its signature, \texttt{∃ y, (c P hC hμl x0 hx0 hS j).2.1.onVertex \_ y = (markN P hC hμl hI x0 hx0 hS i a).2}.

\textbf{Definition} (\texttt{mark}). The \texttt{i}-th mark in a later stage.

\textbf{Theorem} (\texttt{push\_mark}). Under the hypotheses displayed in its signature, \texttt{P.push (c P hC hμl x0 hx0 hS j).2.1 (mark P hC hμl hI x0 hx0 hS i j h) = markN P hC hμl hI x0 hx0 hS i}.

\textbf{Theorem} (\texttt{mark\_step}). Under the hypotheses displayed in its signature, \texttt{P.push (lmap (c\_le P hC hμl hI x0 hx0 hS j k hjk)) (mark P hC hμl hI x0 hx0 hS i j hj) = mark P hC hμl hI x0 hx0 hS i k (lt\_of\_lt\_of\_le hj hjk)}.

\textbf{Theorem} (\texttt{good\_succ}). Under the hypotheses displayed in its signature, \texttt{Good P T E i (lmap (s0\_le P hC hμl hI x0 hx0 hS i)) (lmap\_arrow (s0\_le P hC hμl hI x0 hx0 hS i)) (lmap (c\_le P hC hμl hI x0 hx0 hS i j h.le)) (lmap\_arrow (c\_le P hC hμl …}.

\textbf{Theorem} (\texttt{first}). Under the hypotheses displayed in its signature, \texttt{Function.Bijective ((lmap (s0\_le P hC hμl hI x0 hx0 hS i)).onVertex v)}.

\textbf{Theorem} (\texttt{continuous}). Under the hypotheses displayed in its signature, \texttt{∃ i, ∃ h : i < j, ∃ y, (lmap (c\_le P hC hμl hI x0 hx0 hS i j h.le)).onVertex v y = x}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/ProjectionBranchChain.lean}{AEC/Section9/ProjectionBranchChain.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The return tree (Lemma 9.5 type claim, -155)}{The return tree (Lemma 9.5 type claim, -155)}}\label{lean:AEC.Section9.ReturnTreeBuild}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.BoundaryTypeOne} (sections/09-marked-boundaries.tex, lines 478--485).}\par\smallskip

Boundary completion in the dimension of \texttt{C} gives the type claim: a boundary map between two extensions of one object, agreeing with them on its boundary, preserves the Galois type over that object of every bounded boundary list.

The proof is the return-tree argument. A parameter list witnessing a difference of the two types is carried along a binary tree of height \texttt{ε}, the least cardinal with \texttt{2 \textasciicircum{} ε > χ}. Every split installs one common image of the two boundary copies of the test list, so two branches are separated at their first divergence. The orbit bound of Lemma 6.1 allows at most \texttt{χ} leaves.

Instead of an increasing accumulator of level \texttt{μ} shared by all nodes, every accumulator piece is a level-\texttt{μ} subobject of one fixed object \texttt{Big} at a larger level \texttt{ν}, placed there by Corollary 6.7 (\texttt{infra\_67s\_realize\_larger}). Nodes on different branches do not interact, and the tree is a function of the path (\texttt{ReturnTreeNode.lean}, \texttt{ReturnTreeSkeleton.lean}). The orbit bound is applied in \texttt{Big} at level \texttt{ν}.

\textbf{Theorem} (\texttt{returnTree\_cardinals}). All proper initial segments of \texttt{E} have at most \texttt{χ} subsets.

\textbf{Theorem} (\texttt{CubeScheme.boundary\_type\_of\_completion}). \textbf{The type claim from completion} -155). At sufficiently closed levels of a marked cube scheme with boundary completion, let \texttt{a : X → Y}, \texttt{b : X → Z} be arrows and \texttt{h : ∂Y → ∂Z} a mark-preserving boundary map with \texttt{h ∘ ∂a = ∂b}. Every bounded list \texttt{t} of boundary occurrences of \texttt{Y} has the same Galois type over \texttt{X} as its image under \texttt{h}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/ReturnTreeBuild.lean}{AEC/Section9/ReturnTreeBuild.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 487--492 --- proof}
At that height, apply lower-dimensional completion to each
leaf boundary map, successively enlarging the accumulator.
This supplies a full map of each $W_\eta$, for
$\eta\in{}^\epsilon2$, extending its retained boundary
map. There are fewer than $\mu$ leaves, so the final union
is still at level $\mu$.
\end{sourcequote}

\subsubsection{\texorpdfstring{A pair at the \emph{specified} level with its mark indexed by prescription positions}{A pair at the specified level with its mark indexed by prescription positions}}\label{lean:AEC.Section9.IncrementCharts}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 492--497 --- proof}
If two leaves first differ after
a node $s$, their images of $f$ have diagrams $\delta_0$
and $\delta_1$ over the common tuple $v_s$. Indeed the
corresponding copy of $v$ was in that child's boundary,
remained there along that branch, and its boundary image was never
changed except by composition with an accumulator arrow.
\end{sourcequote}

\textbf{Structure} (\texttt{PairChart}). A pair at the \emph{specified} level with its mark indexed by prescription positions. The chart identifies the doubled system of the named realization, not just its base.

\textbf{Definition} (\texttt{pair}). A construction producing a term of \texttt{MarkedPair K \_ C.W p}.

\textbf{Definition} (\texttt{Matches}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{ofPair}). A construction producing a term of \texttt{PairChart C p hμ Z}.

\textbf{Theorem} (\texttt{matches\_ofPair}). Normalizing the level and the tuple's index leaves the positional arrow test intact. This changes the index equivalence, never the system components of a witness.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/IncrementCharts.lean}{AEC/Section9/IncrementCharts.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 498--502 --- proof}
Thus the final images of $f$ occupy more than $\chi$
orbits over the entries of $(v_s:s\in{}^{<\epsilon}2)$.
This parameter list has size at most $\chi$. The orbit
bound of Lemma~6.1 gives the
contradiction. The claimed equality of types of $v$ follows.
\end{sourcequote}

\subsubsection{\texorpdfstring{A cover identifies the given pair with the two actual layers of one increment object}{A cover identifies the given pair with the two actual layers of one increment object}}\label{lean:AEC.Section9.DeletionCover}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 504--510 --- proof}
To pass from this type equality to the full pair diagrams, retain
an arbitrary bounded tuple $a$ from the lower face $X^-$.
The marginal of $b^+$ over
$X^+$ is the prescribed free lift from $e(X^-)$.
Relative isolation of the source type of $(b^-,v)$ and
Lemma~7.2 therefore identify the actual type
of $(b^+,h(v))$ over $X^+$ with the free lift of that source type.
\end{sourcequote}

\textbf{Structure} (\texttt{Cover}). A cover identifies the given pair with the two actual layers of one increment object.

\textbf{Definition} (\texttt{cover}). A construction producing a term of \texttt{step.Cover M h}.

\textbf{Definition} (\texttt{conjugate}). A construction producing a term of \texttt{MarkedArrow K \_ C.W p (step.axis A.obj).pair (step.axis B.obj).pair}.

\textbf{Theorem} (\texttt{conjugate\_pos}). Under the hypotheses displayed in its signature, \texttt{(A.conjugate B a).markMap = (p.arity \_ (step.lower.obj A.obj)).trans (p.arity \_ (step.lower.obj B.obj)).symm}.

\textbf{Definition} (\texttt{arrow}). Conjugate on each layer and glue. The source and target need not be at the same level.

\textbf{Theorem} (\texttt{arrow\_permitted}). Under the hypotheses displayed in its signature, \texttt{D.W.permitted A.obj B.obj (A.arrow B a)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/DeletionCover.lean}{AEC/Section9/DeletionCover.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Base homogeneity replaces the base arrow \texttt{e} by an isomorphism agreeing with it on a}{Base homogeneity replaces the base arrow e by an isomorphism agreeing with it on a}}\label{lean:AEC.Section9.infra_9_5_base_iso}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.DeletionCover} (sections/09-marked-boundaries.tex, lines 504--510).}\par\smallskip

Base homogeneity (\texttt{diagram\_preserved}, \texttt{diagram\_iso}) gives an isomorphism \texttt{e'} agreeing with \texttt{e} on \texttt{a} and \texttt{Z}. Along \texttt{e'} the mark marginal is the prescribed one (\texttt{P.CommutesWithIso}, positional matching; \texttt{infra\_82\_mark\_type\_iso\_general}), and the diagram over \texttt{Z} is that of the type claim along \texttt{e} (\texttt{infra\_79s\_diagramEq\_of\_sameGalois}). Relative isolation then gives the type along \texttt{e'}.

\textbf{Theorem} (\texttt{infra\_9\_5\_iso\_extending}). Base homogeneity at one level: a permitted arrow between two objects at the same level agrees on any bounded list with a structural isomorphism.

\textbf{Theorem} (\texttt{infra\_9\_5\_base\_iso}). Over a working package with a prescription commuting with isomorphisms, at sufficiently closed levels: if the type of \texttt{(v, b⁻)} over \texttt{X⁻} equals the restriction along \texttt{e : X⁻ → X⁺} of the type of \texttt{(v', b⁺)} (marks matched by position), then for every bounded tuple \texttt{a} of \texttt{X⁻} some isomorphism \texttt{e' : X⁻ ≃ X⁺} agreeing with \texttt{e} on \texttt{a} carries the same type equality.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_5_base_iso.lean}{AEC/Section9/infra\_9\_5\_base\_iso.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The type claim for bounded upper boundary lists gives the full boundary diagrams}{The type claim for bounded upper boundary lists gives the full boundary diagrams}}\label{lean:AEC.Section9.JointSucc}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.DeletionCover} (sections/09-marked-boundaries.tex, lines 504--510).}\par\smallskip

The type claim is a hypothesis here, so that the paired induction of Lemma 9.5 and Theorem 9.6 (\texttt{PairedInduction.lean}) can supply it from completion in the preceding dimension.

\textbf{Theorem} (\texttt{infra\_9\_5\_zero\_boundary\_diagram}). Under the hypotheses displayed in its signature, \texttt{C.W.DiagramEq (X := J) (Y := Kf) (fun i => C.boundaryOcc J (xs i).1.1 (xs i).2) (fun i => C.boundaryOcc Kf (ys i).1.1 (ys i).2)}.

\textbf{Theorem} (\texttt{infra\_9\_5\_joint\_succ}). \textasteriskcentered{}\textasteriskcentered{}Lemma 9.5, successor step (\texttt{n = m + 2 the source a} and its upper-layer entries \texttt{v}; the type claim (\texttt{infra\_9\_5\_type\_claim}) identifies the type of \texttt{(v, b⁻)} over \texttt{X⁻} with the restriction along \texttt{e} of that of \texttt{(h(v), b⁺)}; base homogeneity replaces \texttt{e} by an isomorphism agreeing with it on \texttt{a} and on the lower preimages of \texttt{v} (\texttt{infra\_9\_5\_base\_iso}); pointed Lemma 8.2 extends it to an isomorphism of the marked pairs matching \texttt{(a, v)} with \texttt{(e(a), h(v))}; gluing its two layers gives a permitted arrow of \texttt{C\_n} (\texttt{Increment.boundary\_diagram\_of\_markedArrow}), which preserves the full diagram.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/JointSucc.lean}{AEC/Section9/JointSucc.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 512--517 --- proof}
Choose sufficiently long bounded approximation lists in $X^-$
computing the source type.  Their images under $e$ compute its
free lift over $X^+$ by Theorem~6.10.
Base homogeneity gives an isomorphism $X^-\cong X^+$ matching
$a$ and these lists with their images under $e$, since $e$
preserves their joint bounded diagram.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 517--521 --- proof}
The transport assertion
for the approximation lists says that this isomorphism carries
the whole source type to the type of $(b^+,h(v))$.
Lemma~8.2 now extends it to an isomorphism
of the marked pairs matching $(a,v)$ with $(e(a),h(v))$.
\end{sourcequote}

\subsubsection{\texorpdfstring{From a marked-pair arrow to boundary diagrams of the successor cube}{From a marked-pair arrow to boundary diagrams of the successor cube}}\label{lean:AEC.Section9.IncrementTransfer}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 522--523 --- proof}
Every bounded boundary list is of this form.  Thus its full
$\mathcal C_n$-diagram is preserved, including cross-face equalities.
\end{sourcequote}

Every bounded boundary list is of this form. Thus its full \texttt{C\_n}-diagram is preserved, including cross-face equalities."

A \texttt{MarkedArrow} of the axis pairs that matches the marks by position glues to a permitted arrow of the successor cube (\texttt{Increment.glue\_permitted}). If it agrees with the induced lower arrow on the lower-layer entries of a boundary list and with the induced upper boundary map on its upper-layer entries, it carries the whole list to its image under the boundary map, so the joint diagram (including equalities on overlaps) is preserved.

\textbf{Theorem} (\texttt{IteratedIncrement.commutesWithIso}). Every stage of the iteration carries a prescription commuting with isomorphisms.

\textbf{Theorem} (\texttt{pullOcc\_cases}). Every occurrence of the successor cube is pulled back from exactly one layer.

\textbf{Theorem} (\texttt{upperBoundaryMap\_axis\_incl}). Over the vertical inclusions, the induced upper boundary map agrees with the induced lower arrow: "a boundary map h: ∂Y⁻ → ∂Y⁺ agreeing with e on ∂X⁻" ).

\textbf{Theorem} (\texttt{upperBoundaryMap\_axis\_mapOcc}). Occurrence form: a boundary entry of the upper layer lying in the lower layer is moved by the induced upper boundary map exactly as the lower arrow moves it.

\textbf{Theorem} (\texttt{lower\_pullOcc\_ne\_upper}). No occurrence is pulled back from both layers.

\textbf{Theorem} (\texttt{verticalComm\_of\_markedArrow}). The vertical commutation of a marked arrow of the axis pairs.

\textbf{Theorem} (\texttt{boundary\_diagram\_of\_markedArrow}). A marked arrow of the axis pairs, matching the marks by position, that agrees with the induced lower arrow on the lower-layer entries of a bounded boundary list and with the induced upper boundary map on its upper-layer entries preserves the joint \texttt{D}-diagram of the list and its image.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/IncrementTransfer.lean}{AEC/Section9/IncrementTransfer.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Two consecutive increments, with a deletion on their layers}{Two consecutive increments, with a deletion on their layers}}\label{lean:AEC.Section9.DeletionSquare}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 525--530 --- proof}
We finish the induction by deriving completion from this
diagram equality. Present the source $J$ on a well-order.
Its boundary union is a natural collection of the
designated term sorts in that presentation. Choose nested
bounded lists $d_i$ exhausting $J$, including increasing
strong submodel enumerations in every vertex.
\end{sourcequote}

\textbf{Structure} (\texttt{DeletionSquare}). Two consecutive increments, with a deletion on their layers. The level condition is obtained before choosing the second increment.

\textbf{Definition} (\texttt{pair}). A construction producing a term of \texttt{MarkedPair K \_ D.W q}.

\textbf{Definition} (\texttt{cover}). A construction producing a term of \texttt{lo.Cover (G.pair A) (up.lower.levels hμ)}.

\textbf{Definition} (\texttt{pairArrow}). A construction producing a term of \texttt{MarkedArrow K \_ D.W q (G.pair A) (G.pair B)}.

\textbf{Definition} (\texttt{arrow}). A construction producing a term of \texttt{SystemArrow K \_ (C.W.asSystem \_ (G.cover A).obj) (C.W.asSystem \_ (G.cover B).obj)}.

\textbf{Theorem} (\texttt{arrow\_permitted}). Under the hypotheses displayed in its signature, \texttt{C.W.permitted (G.cover A).obj (G.cover B).obj (G.arrow A B f hf)}.

\textbf{Structure} (\texttt{Chart}). The chart carries its own source vertex. Reindexing the entire chart along a layer equality avoids transporting elements of dependent vertex models separately.

\textbf{Definition} (\texttt{leg}). A construction producing a term of \texttt{((D.W.asSystem \_ (P.obj ((up.layer b).obj A))).obj v).carrier ≃[K.τ] ((D.W.asSystem \_ ((lo.layer b).obj (G.cover A).obj)).obj v).carrier}.

\textbf{Definition} (\texttt{layerIso}). A construction producing a term of \texttt{((E.W.asSystem hμ A).obj ((up.layer b).vmap (P.vmap v))).carrier ≃[K.τ] ((C.W.asSystem \_ (G.cover A).obj).obj ((lo.layer b).vmap v)).carrier}.

\textbf{Theorem} (\texttt{layerIso\_natural}). Under the hypotheses displayed in its signature, \texttt{(G.arrow A B f hf).onVertex ((lo.layer b).vmap v) (G.layerIso A b v x) = G.layerIso B b v (f.onVertex ((up.layer b).vmap (P.vmap v)) x)}.

\textbf{Definition} (\texttt{layerChart}). A construction producing a term of \texttt{G.Chart ((lo.layer b).vmap v)}.

\textbf{Definition} (\texttt{chart}). A construction producing a term of \texttt{G.Chart w}.

\textbf{Theorem} (\texttt{chart\_layer}). Under the hypotheses displayed in its signature, \texttt{G.chart ((lo.layer b).vmap s) = G.layerChart b s}.

\textbf{Definition} (\texttt{projection}). A construction producing a term of \texttt{SchemeProjection E.W C.W}.

\textbf{Theorem} (\texttt{face}). Under the hypotheses displayed in its signature, \texttt{(G.projection.vmap ⟨s⟩).down = i.castSucc.succAbove '' s}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/DeletionSquare.lean}{AEC/Section9/DeletionSquare.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Two pairs of position lists with the same joint pattern are images of the same lists in a common nonempty …}{Two pairs of position lists with the same joint pattern are images of the same lists in a common nonempty ...}}\label{lean:AEC.Section9.DoubledCubePresentation}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.DeletionSquare} (sections/09-marked-boundaries.tex, lines 525--530).}\par\smallskip

\textbf{Theorem} (\texttt{positions}). Two pairs of position lists with the same joint pattern are images of the same lists in a common nonempty order. For two nullary labels use the ambient order itself.

\textbf{Definition} (\texttt{finiteSupport}). A construction producing a term of \texttt{(template F).FiniteSupport}.

\textbf{Theorem} (\texttt{package}). Under the hypotheses displayed in its signature, \texttt{IsWorkingPackage (scheme W)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/DoubledCubePresentation.lean}{AEC/Section9/DoubledCubePresentation.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 530--540 --- proof}
We construct
extensions $K_i$ of $K$ and compatible assignments of
$d_i$ into $K_i$ satisfying
\[
 D_J(d_i,u)=D_{K_i}(d_i',h(u))
 \quad\text{for every bounded boundary list }u.
 \tag{C}
\]
Here and subsequently $h$ is composed with the current
extension arrow. At the start the assertion for the empty
list is exactly the boundary diagram equality just proved.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 542--546 --- proof}
For the next list prescribe the source joint diagrams on
the parameter set consisting of the boundary images and
the previous assignment. Each bounded local request,
including the whole previous assigned list, is possible
by saturation: the parameter diagram agrees by $(\mathrm C)$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 547--555 --- proof}
This also checks repetitions and equalities between old
entries and boundary entries, so the requests define one
coherent prescription. Apply compact placement in a
well-ordered chart of $K_i$, keeping these previous
entries fixed. Work at one bounded cardinal large enough
for the profile count, the new tuple, and the testing
bound for the source boundary layout with the previous
tuple included. The resulting placement lies in a
level-$\mu$ extension $K_{i+1}$.
\end{sourcequote}

\subsubsection{\texorpdfstring{The condition-(C) extension step holds at sufficiently closed levels -169)}{The condition-(C) extension step holds at sufficiently closed levels -169)}}\label{lean:AEC.Section9.DesignatedStep}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 557--564 --- proof}
To check $(\mathrm C)$ beyond that initial testing cardinal,
pull the candidate diagrams back along $h$ to the natural
boundary layout of $J$. Their local possibility there
follows from the boundary diagram equality and saturation.
Lemma~6.4 compactifies these
requests over this source layout, and
Proposition~6.3 says that agreement at the chosen
testing bound determines all bounded comparisons.
\end{sourcequote}

"For the next list prescribe the source joint diagrams on the parameter set consisting of the boundary images and the previous assignment. Each bounded local request ... is possible by saturation: the parameter diagram agrees by (C). ... Apply compact placement in a well-ordered chart of \texttt{K\_i}, keeping these previous entries fixed. ... To check (C) beyond that initial testing cardinal, pull the candidate diagrams back along \texttt{h} to the natural boundary layout of \texttt{J}. Their local possibility there follows from the boundary diagram equality and saturation. Lemma 6.4 compactifies these requests over this source layout, and Proposition 6.3 says that agreement at the chosen testing bound determines all bounded comparisons."

The designated term sorts are the labels at the designated vertices \texttt{𝒱}, in one colour.

\textbf{Theorem} (\texttt{General.NaturalPresentation.occ\_along}). A term moved along an order embedding names the image of its occurrence under the arrow induced by that embedding, also between levels.

\textbf{Theorem} (\texttt{General.NaturalPresentation.natDiag\_congr\_occ}). Natural diagrams depend only on the occurrences named in an admissible base of eligible size: entries pushed from the base may be replaced by other terms naming the same occurrence.

\textbf{Definition} (\texttt{designatedParts}). The designated parts for a set of vertices: all labels at those vertices, in one colour.

\textbf{Theorem} (\texttt{DesignatedC.general}). Condition (C) for a mixed bounded list of previous entries and parameters.

\textbf{Theorem} (\texttt{designated\_step\_core}). \textbf{The extension step at one closed level}, for a natural presentation with a designated tester \texttt{g}: compact placement in a well-ordered chart of the target, then uniform testing over the designated sorts of a well-ordered chart of the source.

\textbf{Theorem} (\texttt{designated\_step}). \textbf{The extension step for condition (C)} holds at sufficiently closed levels: compact placement in a well-ordered chart of the target, then uniform testing over the designated term sorts of a well-ordered chart of the source (\texttt{designated\_step\_core}). The levels are those closed under the designated testing bound and exponentiation, above the label set.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/DesignatedStep.lean}{AEC/Section9/DesignatedStep.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 565--567 --- proof}
The actual images of the boundary inside $K_i$ have not
been assumed to form a natural layout. All uses of that
hypothesis are on the source layout after pullback.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 569--577 --- proof}
Continue through $\omega$ steps and take the union of the
$K_i$. The working-package criterion, with the included
strong submodel enumerations, makes the union assignment
an arrow $J\to K^*$. Whenever a boundary entry is first
included in $d_i$, its equality test against that boundary
entry forces its assigned image to be $h$ of that entry.
The union arrow therefore extends the entire boundary
map. The map from $K$ is the chain inclusion. This proves
completion and closes the induction.
\end{sourcequote}

\subsection{\texorpdfstring{A bounded support for boundary tests}{A bounded support for boundary tests}}\label{sub:9.4}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 582--586}
We have extended boundary maps into common extensions.  Exact lifting
must instead land onto the given target.  The next lemma supplies bounded
data that control a tuple's boundary comparisons at a fixed bounded test
arity.  Together with uniform testing, this permits back-and-forth to
remain inside the two given systems.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 590--604 --- Lemma 9.7}
\textbf{Lemma 9.7} (Fixed parameters for a boundary test function).\enspace Fix $n<\omega$. At further sufficiently closed levels,
let $J\in\mathcal C_n$, let $z$ be a bounded tuple of
$J$, and let $\sigma$ be a bounded infinite test arity.
There is a bounded list $a$ in $\partial J$ such that
every boundary automorphism $\alpha$ fixing $a$ pointwise
satisfies
\[
 D_J(z,u)=D_J(z,\alpha(u))
 \quad\text{for every boundary tuple }u
 \text{ of length at most }\sigma.
 \tag{F}
\]
A boundary automorphism means a compatible family of
isomorphisms of all proper projections; a full
automorphism of $J$ is not assumed.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 608--612 --- proof of Lemma 9.7}
\emph{Proof.}\enspace The assertion is immediate for the empty boundary.
Suppose it fails otherwise. Choose a bounded infinite
$\chi$ with $\chi^{|z|+\aleph_0}=\chi$, bounding
$\sigma$ and the orbit-counting and label costs. Let
$\epsilon$ be the least cardinal with $2^\epsilon>\chi$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Assembly of the proof of result 9.7}{Assembly of the proof of result 9.7}}\label{lean:AEC.Section9.infra_9_7_remaining}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 613--622 --- proof of Lemma 9.7}
Choose a smaller eligible level $\nu$ such that
\[
 |z|+\sigma+2^\chi<\nu<\mu,
\]
where $\mu$ is the level of $J$, with all required testing bounds
below $\nu$ and with
Theorem~9.6 available at $\nu$.
The further closure requirement on the level of $J$
ensures this choice. It is a finite refinement for this
fixed $n$.
\end{sourcequote}

Lemma 9.7 on the tail of eligible levels above its threshold.

\textbf{Theorem} (\texttt{infra\_9\_7\_remaining}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hT : Tail C.W.eligible T, ∀ μ (hμ : μ ∈ T) (J : C.W.Object μ (Tail.mem hT hμ)) \{α : Type u\} (z : α → Occurrence K (cubeShape.\{u\} n) (C.W.asSystem \_ J)) (σ : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_7_remaining.lean}{AEC/Section9/infra\_9\_7\_remaining.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 624--631 --- proof of Lemma 9.7}
Fix a well-ordered presentation $J=F_n(I)$. Construct
continuous subpresentations $J_i$ of size $\nu$ for
$i\le\epsilon$, beginning with $z$ in $J_0$.
At step $i$, the boundary of $J_i$ is a bounded parameter
set in $J$. By the assumed failure, a boundary
automorphism $\alpha_i$ of $J$ fixes it pointwise and
changes the value of the function at some tuple $u_i$
of length at most $\sigma$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 631--637 --- proof of Lemma 9.7}
Thus
\[
 D_J(z,u_i)\ne D_J(z,\alpha_i(u_i)).
 \tag{S}
\]
We choose $J_{i+1}$ containing both tests so that
$\alpha_i$ restricts to an automorphism of its boundary.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 639--644 --- proof of Lemma 9.7}
Here is the support closure for this choice. Begin with
the positions for $J_i$, $z$, $u_i$, and
$\alpha_i(u_i)$, padding to size $\nu$. For every element
of every proper projected subpresentation currently
generated, add positions for its image and its inverse
image under the corresponding face map of $\alpha_i$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 645--651 --- proof of Lemma 9.7}
There are finitely many faces and $\nu$ elements in their
union, and each representation uses finitely many
positions. Repeat this operation countably many times.
The resulting position set still has size $\nu$.
Every element generated at its union appeared at a
finite stage, so both its image and inverse image are
generated in the union.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 651--656 --- proof of Lemma 9.7}
Hence all restricted face maps
are onto and remain compatible with the specified
inclusions. They give the asserted boundary
automorphism of $J_{i+1}$. At a limit use the union of
the position sets. Mixed diagram preservation transfers
$(\mathrm S)$ to $J_{i+1}$, since $|z|+\sigma<\nu$.
\end{sourcequote}

\subsubsection{\texorpdfstring{The order-theoretic skeleton of the return tree -149)}{The order-theoretic skeleton of the return tree -149)}}\label{lean:AEC.Section9.ReturnTreeSkeleton}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 658--667 --- proof of Lemma 9.7}
Now build a binary tree of boundary embeddings
\[
 q_s:\partial J_i\longrightarrow\partial A,
 \qquad s\in{}^i2,
\]
where $A$ is an increasing accumulator of size $\nu$.
Start with $A=J_0$ and the identity map on $\partial J_0$.
At a successor node first apply completion to $q_s$
on $J_i$ and then amalgamate $J_{i+1}$ over that full
copy of $J_i$.
\end{sourcequote}

A binary tree of height a well-order \texttt{E} is built from a root, a two-way successor operation and a limit operation on chains.

\textbf{Theorem} (\texttt{returnTree\_skeleton}). A binary tree of nodes along a well-order \texttt{E}, with a leaf above every branch.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/ReturnTreeSkeleton.lean}{AEC/Section9/ReturnTreeSkeleton.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 667--676 --- proof of Lemma 9.7}
This yields an arrow
$G_s:J_{i+1}\to A'$ whose boundary extends $q_s$.
Define the two next boundary embeddings by
\[
 q_{s0}=\partial G_s,
 \qquad
 q_{s1}=(\partial G_s)\alpha_i^{-1}.
\]
They restrict to the same old $q_s$, because
$\alpha_i$ fixes $\partial J_i$ pointwise.
\end{sourcequote}

\subsubsection{\texorpdfstring{The successor hypothesis of the branch recursion holds on a refined class}{The successor hypothesis of the branch recursion holds on a refined class}}\label{lean:AEC.Section9.ProjectionBranchSucc}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 676--680 --- proof of Lemma 9.7}
The common
parameter test $G_s(u_i)$ is the image of $u_i$ on
branch $s0$ and of $\alpha_i(u_i)$ on branch $s1$.
Only these boundary embeddings are retained for later
steps; the full map $G_s$ is temporary.
\end{sourcequote}

The successor hypothesis of the branch recursion for Proposition 9.1: on a refined class, the 6.10 free lift of a retained type at the base level is realized by a retained tuple, and its host embeds over the current stage into any ambient of a larger level of the class.

\textbf{Theorem} (\texttt{diagram\_vertices'}). Under the hypotheses displayed in its signature, \texttt{(xs i).1 = (ys i).1}.

\textbf{Theorem} (\texttt{succHyp\_exists}). The successor hypothesis of the branch recursion holds on a refined class.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/ProjectionBranchSucc.lean}{AEC/Section9/ProjectionBranchSucc.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Reduce the boundary action to a same-level type comparison using two sections over a common base}{Reduce the boundary action to a same-level type comparison using two sections over a common base}}\label{lean:AEC.Section9.infra_9_7_above}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.ProjectionBranchSucc} (sections/09-marked-boundaries.tex, lines 676--680).}\par\smallskip

This module establishes the following: Reduce the boundary action to a same-level type comparison using two sections over a common base.

\textbf{Theorem} (\texttt{eq\_to\_heq}). Under the hypotheses displayed in its signature, \texttt{x ≍ y}.

\textbf{Theorem} (\texttt{boundaryElt\_card\_le}). Under the hypotheses displayed in its signature, \texttt{\#(BoundaryElt (C.faces hμ X)) ≤ μ}.

\textbf{Theorem} (\texttt{boundaryMap\_mapBoundary\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective h.mapBoundary}.

\textbf{Theorem} (\texttt{boundary\_factor\_of\_lifts}). Under the hypotheses displayed in its signature, \texttt{∃ d : BoundaryMap K (C.faces hν Y) (C.faces hν Z), ∀ s (hs : IsProper s) x, k.onVertex ⟨s⟩ (d.onFace hs x) = h.onFace hs (j.onVertex ⟨s⟩ x)}.

\textbf{Theorem} (\texttt{boundary\_factor\_preserves\_marks}). Under the hypotheses displayed in its signature, \texttt{d.PreservesMarks C}.

\textbf{Theorem} (\texttt{infra\_9\_7\_above}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hT : EligibleSubclass C.W.eligible T, ∀ μ (hμ : μ ∈ T) (J : C.W.Object μ (EligibleSubclass.mem\_source hT hμ)) \{α : Type u\} (z : α → Occurrence K (cubeShape.\{u\} n) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_7_above.lean}{AEC/Section9/infra\_9\_7\_above.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 682--686 --- proof of Lemma 9.7}
At limits the continuity of the $J_i$ and the
common-upper-bound clauses give the boundary maps into
the union accumulator. At height $\epsilon$, complete
the boundary maps to full maps of $J_\epsilon$, one
leaf at a time. The full maps at the leaves carry $z$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 687--692 --- proof of Lemma 9.7}
If two leaves first separate at $s\in{}^i2$, their
images of $z$ have the two distinct diagrams from
$(\mathrm S)$ over the one retained test $G_s(u_i)$.
This follows from preservation by their final full maps
and from coherence of their boundary maps with the
chosen maps at the split.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 694--701 --- proof of Lemma 9.7}
There are at most $\chi$ nonterminal nodes, hence at
most $\chi$ parameters in all the splitting tests.
There are $2^\epsilon>\chi$ distinguishable leaf
images of $z$. All leaf completions and all unions
remain at level $\nu$, since $2^\chi<\nu$.
Lemma~6.1 again contradicts
this number of orbits over the tests. Thus the bounded
fixing list $a$ exists.
\end{sourcequote}

\subsubsection{\texorpdfstring{For each finite n, at further sufficiently closed levels every boundary isomorphism \$h \textbackslash{}colon \textbackslash{}partial J …}{For each finite n, at further sufficiently closed levels every boundary isomorphism h J ...}}\label{lean:AEC.Section9.infra_9_8_above}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 706--712 --- Theorem 9.8}
\textbf{Theorem 9.8} (Exact boundary lifting).\enspace For each finite $n$, at further sufficiently closed
levels every boundary isomorphism
$h:\partial J\overset{\cong}{\longrightarrow}\partial K$
between $\mathcal C_n$-objects at the same level
extends to an isomorphism $J\cong K$ onto the given
target. All the prescribed marks and bounded named
data are preserved.
\end{sourcequote}

Proof -252). Condition (BF), \texttt{D\_J(a, u) = D\_K(a', h(u))} for every bounded boundary tuple \texttt{u}, is \texttt{DesignatedC} for the boundary parameters of \texttt{J} and their images under \texttt{h}.

The empty match satisfies (BF) by Lemma 9.5 (\texttt{CubeScheme.BoundaryJointAt}). \textasteriskcentered{} The forth step is \texttt{CubeScheme.exact\_step}: Lemma 9.7 gives fixing data \texttt{c} for the enlarged tuple at the testing bound; (BF) on \texttt{c} and homogeneity (\texttt{diagram\_iso}) give \texttt{H : J ≃ K}; \texttt{α = (∂H)⁻¹ h} (\texttt{BoundaryMap.factor}) is a boundary automorphism fixing \texttt{c}, which gives (BT) for tests of size at most the bound. Theorem 9.6 (\texttt{BoundaryCompletionAt}) embeds \texttt{J} into a same-level extension \texttt{K*} of \texttt{K} over \texttt{h}; Proposition 6.3 on the designated boundary sorts of a well-ordered chart of \texttt{K} (\texttt{DesignatedTestAt}) upgrades the comparison of \texttt{j(z)} and \texttt{H(z)} in \texttt{K*} to all bounded boundary tests, and preservation along the two arrows into \texttt{K*} returns it to \texttt{J} and \texttt{K} (\texttt{WorkingScheme.diagramEq\_of\_common\_extension}). \textasteriskcentered{} The back step is the forth step for \texttt{h⁻¹} (\texttt{ExactStepAt.back}). \textasteriskcentered{} The alternating \texttt{ω}-sequence and its union are \texttt{exact\_back\_and\_forth}.

The boundary isomorphism is required to preserve the proper-vertex marks: its face maps are isomorphisms of the projected marked schemes (Definition 9.4), and the clause is necessary for the conclusion (\texttt{BoundaryMap.preservesMarks\_of\_completion}).

\textbf{Definition} (\texttt{CubeScheme.FixingAt}). : every bounded tuple has bounded boundary fixing data for the boundary tests of a given bounded size.

\textbf{Theorem} (\texttt{BoundaryMap.PreservesMarks.of\_leftInverse}). The inverse of a mark-preserving boundary isomorphism preserves marks.

\textbf{Theorem} (\texttt{CubeScheme.exact\_step}). -250): a match satisfying (BF) extends over every bounded list of \texttt{J}, with images in \texttt{K} itself.

\textbf{Theorem} (\texttt{infra\_9\_8\_above}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hT : EligibleSubclass C.W.eligible T, ∀ μ (hμ : μ ∈ T) (J Kf : C.W.Object μ (hT.1 hμ)) (h : BoundaryMap K (C.faces \_ J) (C.faces \_ Kf)), IsBoundaryIso h → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_8_above.lean}{AEC/Section9/infra\_9\_8\_above.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 9.8}{Assembly of the proof of result 9.8}}\label{lean:AEC.Section9.infra_9_8_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section9.infra_9_8_above} (sections/09-marked-boundaries.tex, lines 706--712).}\par\smallskip

Theorem 9.8 on the tail of eligible levels above its threshold.

\textbf{Theorem} (\texttt{infra\_9\_8\_remaining}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hT : EligibleSubclass C.W.eligible T, ∀ μ (hμ : μ ∈ T) (J Kf : C.W.Object μ (hT.1 hμ)) (h : BoundaryMap K (C.faces \_ J) (C.faces \_ Kf)), IsBoundaryIso h → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/infra_9_8_remaining.lean}{AEC/Section9/infra\_9\_8\_remaining.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Back-and-forth onto a given target (Theorem 9.8, -252)}{Back-and-forth onto a given target (Theorem 9.8, -252)}}\label{lean:AEC.Section9.ExactBackAndForth}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 716--726 --- proof of Theorem 9.8}
\emph{Proof.}\enspace We build a back-and-forth sequence of matches
$a\mapsto a'$ of bounded tuples, maintaining
\[
 D_J(a,u)=D_K(a',h(u))
 \quad\text{for every bounded boundary tuple }u.
 \tag{BF}
\]
For the empty tuple this is
Lemma~9.5. Suppose that a
match satisfying $(\mathrm{BF})$ has been chosen, and let $z$
be any bounded enlargement of $a$ in $J$.
\end{sourcequote}

"We build a back-and-forth sequence of matches \texttt{a ↦ a'} of bounded tuples, maintaining \texttt{D\_J(a, u) = D\_K(a', h(u))} for every bounded boundary tuple \texttt{u} (BF). ... Apply this extension step alternately to \texttt{J, K} with \texttt{h}, and to \texttt{K, J} with \texttt{h⁻¹}. Their level has countable cofinality, so countably many bounded enlargements can exhaust both systems. In each vertex choose increasing smaller strong submodels whose enumerations are included in these tuples. The union assignment is onto in every component and is an arrow by the working-package map criterion ... If an entry lies on the boundary, its equality test with that boundary entry in (BF) forces its image to be exactly the image under \texttt{h}."

Generic in a working package \texttt{W}. Condition (BF) is \texttt{DesignatedC} for the two given objects. Unlike the completion of Theorem 9.6 (\texttt{designated\_completion\_at}), the target is not enlarged.

\textbf{Definition} (\texttt{ExactStepAt}). \textbf{The forth step into the given target}: a match satisfying (BF) extends over every bounded list of the source, inside the target itself.

\textbf{Definition} (\texttt{ExactBackStepAt}). \textbf{The back step}: a match satisfying (BF) extends over every bounded list of the target.

\textbf{Theorem} (\texttt{sum\_lt}). Under the hypotheses displayed in its signature, \texttt{\#(a ⊕ b) < μ}.

\textbf{Theorem} (\texttt{pempty\_lt}). Under the hypotheses displayed in its signature, \texttt{\#PEmpty.\{u + 1\} < μ}.

\textbf{Theorem} (\texttt{punit\_lt}). Under the hypotheses displayed in its signature, \texttt{\#PUnit.\{u + 1\} < μ}.

\textbf{Theorem} (\texttt{DesignatedC.symm}). (BF) is symmetric in the two objects.

\textbf{Theorem} (\texttt{DesignatedC.reparam}). (BF) may be read through another parametrization of the same matched parameters.

\textbf{Theorem} (\texttt{DesignatedC.comp\_map}). (BF) passes to sublists and reindexings of the matched lists.

\textbf{Theorem} (\texttt{DesignatedC.entry\_eq}). Equal entries of the source list are matched with equal entries of the target list.

\textbf{Theorem} (\texttt{DesignatedC.param\_eq}). An entry of the source list which is a parameter is matched with the image of that parameter ).

\textbf{Theorem} (\texttt{DesignatedC.diagramEq}). The matched lists have equal diagrams.

\textbf{Theorem} (\texttt{DesignatedC.empty}). The empty match satisfies (BF) when the parameters and their images have equal bounded diagrams (Lemma 9.5 in the application).

\textbf{Theorem} (\texttt{ExactStepAt.back}). The back step from the forth step of the reversed problem, whose parameters are the images of the given ones (\texttt{h⁻¹} in the application).

\textbf{Structure} (\texttt{ExactStage}). A stage of the back-and-forth: images \texttt{wK} of a list \texttt{xs} of \texttt{J} and preimages \texttt{wJ} of a list \texttt{ys} of \texttt{Kf} such that the resulting match satisfies (BF).

\textbf{Theorem} (\texttt{ExactStage.next}). One forth step followed by one back step, coherent with the previous stage.

\textbf{Theorem} (\texttt{ExactStage.exists\_chain}). The \texttt{ω}-sequence of stages along two increasing sequences of bounded lists.

\textbf{Theorem} (\texttt{exact\_back\_and\_forth\_at}). \textbf{Back-and-forth at one level} ): alternate the two extension steps along vertexwise exhaustions of both objects by smaller strong submodels and take the union. The result is an arrow onto the given target extending the matched parameters.

\textbf{Theorem} (\texttt{exact\_back\_and\_forth}). \textbf{Back-and-forth onto the given target} at sufficiently closed levels: the levels of countable cofinality at which both objects are exhausted by countably many bounded lists containing strong submodel enumerations.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/ExactBackAndForth.lean}{AEC/Section9/ExactBackAndForth.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 728--740 --- proof of Theorem 9.8}
Take a bounded infinite $\sigma$ at least the uniform
testing bound for a tuple of length $|z|$ over the
natural boundary layout of a $\mathcal C_n$-object.
Choose fixing data $c$ for $z,\sigma$ in $\partial J$
by Lemma~9.7.
The maintained equality with the particular boundary
list $c$ gives
\[
 D_J(a,c)=D_K(a',h(c)).
\]
Working-package homogeneity supplies a full
isomorphism $H:J\cong K$ carrying $a$ to $a'$ and
$c$ to $h(c)$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 740--752 --- proof of Theorem 9.8}
Put
$\alpha=(\partial H)^{-1}h$. This is a boundary
automorphism of $J$ fixing $c$ pointwise. Therefore,
for every boundary tuple $u$ of length at most
$\sigma$,
\[
 \begin{split}
 D_K(H(z),h(u))
 &=D_J(z,\alpha(u))\\
 &=D_J(z,u).
 \end{split}
 \tag{BT}
\]
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 754--761 --- proof of Theorem 9.8}
We justify explicitly the passage from these tests
to all bounded boundary tests. By
Theorem~9.6, embed $J$
into a same-level extension $K^*$ of $K$ by an arrow
$j$ extending $h$. Both $j(z)$ and $H(z)$ are now
tuples in $K^*$, and $(\mathrm{BT})$ says that their diagrams
agree over boundary tests from $K$ of size at most
$\sigma$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Uniform testing over designated sorts (Theorem 9.8, )}{Uniform testing over designated sorts (Theorem 9.8, )}}\label{lean:AEC.Section9.DesignatedTesting}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 761--767 --- proof of Theorem 9.8}
The boundary of $K$, in a well-ordered
chart of $K$, is a natural collection of term sorts.
The types of these two tuples over $K$ have order
placements by the one-dimensional calculus.
Proposition~6.3 restricted to this natural
boundary layout therefore gives equality over every
bounded boundary test.
\end{sourcequote}

"The boundary of K, in a well-ordered chart of K, is a natural collection of term sorts. The types of these two tuples over K have order placements by the one-dimensional calculus. Proposition 6.3 restricted to this natural boundary layout therefore gives equality over every bounded boundary test."

Generic in a working package \texttt{W}: for two bounded tuples in same-level extensions of an object \texttt{A}, agreement of their diagrams over the lists of at most \texttt{G σ} occurrences of \texttt{A} at the designated vertices gives agreement over every bounded such list. This is the designated form of Lemma 6.5's testing sentence (\texttt{general\_65\_testing\_wellOrdered\_designated}) read in a well-ordered chart of \texttt{A}.

\textbf{Definition} (\texttt{DesignatedTestAt}). \textbf{Uniform testing over the designated vertices at one level.} Two tuples of length at most \texttt{σ} in same-level extensions \texttt{B₀}, \texttt{B₁} of \texttt{A} which have equal diagrams over every list of at most \texttt{G σ} occurrences of \texttt{A} at the vertices \texttt{𝒱} have equal diagrams over every bounded such list.

\textbf{Theorem} (\texttt{designated\_testing}). \textbf{Uniform testing over designated vertices holds at sufficiently closed levels}, with a testing bound \texttt{G} under which those levels are closed.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/DesignatedTesting.lean}{AEC/Section9/DesignatedTesting.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 767--773 --- proof of Theorem 9.8}
Preservation by $j$ then
shows
\[
 D_K(H(z),h(u))=D_J(z,u)
\]
for all bounded $u$. Thus $z\mapsto H(z)$ extends
the previous match and satisfies $(\mathrm{BF})$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 775--780 --- proof of Theorem 9.8}
Apply this extension step alternately to $J,K$ with
$h$, and to $K,J$ with $h^{-1}$. Their level has
countable cofinality, so countably many bounded
enlargements can exhaust both systems. In each
vertex choose increasing smaller strong submodels
whose enumerations are included in these tuples.
\end{sourcequote}

\subsubsection{\texorpdfstring{In the square along a specified edge, a same-level permitted arrow cannot take an old upper element into the …}{In the square along a specified edge, a same-level permitted arrow cannot take an old upper element into the ...}}\label{lean:AEC.Section9.IncrementStrictness}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 781--788 --- proof of Theorem 9.8}
The union assignment is onto in every component
and is an arrow by the working-package map
criterion; the reverse construction gives its
inverse arrow. If an entry lies on the boundary,
its equality test with that boundary entry in
$(\mathrm{BF})$ forces its image to be exactly the image
under $h$. The resulting isomorphism therefore
extends all of $h$, as required.
\end{sourcequote}

\textbf{Theorem} (\texttt{mem\_mapOcc\_range}). Under the hypotheses displayed in its signature, \texttt{(⟨v, y⟩ : Occurrence K S Y) ∈ Set.range f.mapOcc ↔ y ∈ Set.range (f.onVertex v)}.

\textbf{Definition} (\texttt{FreshAt}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{fresh\_of\_sameType}). Under the hypotheses displayed in its signature, \texttt{FreshAt q v}.

\textbf{Theorem} (\texttt{fresh\_of\_lift}). Under the hypotheses displayed in its signature, \texttt{FreshAt (p.assign hμ X) (P.vmap v)}.

\textbf{Theorem} (\texttt{root\_fresh}). Under the hypotheses displayed in its signature, \texttt{∀ \{μ\} \{hμ : μ ∈ C.W.eligible\} (X : C.W.Object μ hμ), FreshAt (p.assign hμ X) ⟨∅⟩}.

\textbf{Theorem} (\texttt{surjective\_down\_edge}). In the square along a specified edge, a same-level permitted arrow cannot take an old upper element into the image of a \emph{new} lower element. Match the upper singleton by a structural isomorphism, then use its lower component to pull the preimage back.

\textbf{Theorem} (\texttt{surj\_faces\_congr}). Under the hypotheses displayed in its signature, \texttt{Function.Surjective (F.incl h) ↔ Function.Surjective (F.incl h')}.

\textbf{Theorem} (\texttt{vertical\_strict}). Under the hypotheses displayed in its signature, \texttt{¬ Function.Surjective ((D.faces hμ A).incl (s := layerFace false s) (t := layerFace true s) (Set.subset\_insert ..))}.

\textbf{Theorem} (\texttt{preimage\_layer}). Under the hypotheses displayed in its signature, \texttt{Fin.castSucc ⁻¹' layerFace b s = s}.

\textbf{Theorem} (\texttt{layer\_strict}). Under the hypotheses displayed in its signature, \texttt{¬ Function.Surjective ((D.faces hμ A).incl h.subset)}.

\textbf{Theorem} (\texttt{IteratedIncrement.strictFaces}). In every iterated marked cube, strict inclusions of faces are proper if the root prescription has a new entry. No extra independence or intersection axiom is needed.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section9/IncrementStrictness.lean}{AEC/Section9/IncrementStrictness.lean}}\par\smallskip

\clearpage
\setcounter{section}{9}
\section{\texorpdfstring{A minimal type and its geometry}{A minimal type and its geometry}}\label{sec:10}

\begin{figure}[H]
\centering
\includegraphics[width=432pt,height=0.80\textheight,keepaspectratio]{blueprint-s10-a-minimal-type-and-its-geometry.png}
\caption{Blueprint of Section 10: its subsections, with an arrow from A to B when a Lean module placed in A imports one placed in B}
\end{figure}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 4--9}
We continue with the fixed AEC $\K$ that is categorical in unboundedly
many cardinals.  Throughout this Section, a level is eligible for the
single-model working scheme and for the refinements of the calculus
that are explicitly invoked.  The first level chosen below is denoted
by $\lambda_0$.  The level used for all finite marked constructions will
be a later cardinal $\lambda$; these two choices serve different purposes.
\end{sourcequote}

\subsubsection{\texorpdfstring{Assembly of the proof of result 10.1}{Assembly of the proof of result 10.1}}\label{lean:AEC.Section10.infra_10_1_remaining}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 13--16 --- Lemma 10.1}
\textbf{Lemma 10.1} (Preservation of nonalgebraicity).\enspace Let $p$ be a nonalgebraic singleton type over an object $A$ of a working
scheme.  Its free lift over an extension $B$ is nonalgebraic.  The same
assertion holds for a mixed arrow whenever the input arity and the
testing bounds lie below the smaller level.
\end{sourcequote}

A realization of the free lift in \texttt{B} moves into \texttt{A} (\texttt{infra\_10\_1\_moved\_realization}) and then contradicts nonalgebraicity of \texttt{p}.

\textbf{Theorem} (\texttt{infra\_10\_1\_remaining}). Under the hypotheses displayed in its signature, \texttt{∀ j (y : ((W.asSystem hμ B).obj (qB.val j).1).carrier), qB.incl.onVertex (qB.val j).1 y ≠ (qB.val j).2}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_1_remaining.lean}{AEC/Section10/infra\_10\_1\_remaining.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The numbered results of Section 10}{The numbered results of Section 10}}\label{lean:AEC.Section10.Results}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_1_remaining} (sections/10-geometry.tex, lines 13--16).}\par\smallskip

Shared defs/setup live in \texttt{ResultsSupport.lean}.

\textbf{Theorem} (\texttt{infra\_10\_1\_assemble}). Under the hypotheses displayed in its signature, \texttt{∀ j (y : ((W.asSystem hμ B).obj (qB.val j).1).carrier), qB.incl.onVertex (qB.val j).1 y ≠ (qB.val j).2}.

\textbf{Theorem} (\texttt{lemma\_10\_1}). Let \texttt{p} be a nonalgebraic singleton type over an object \texttt{A} of a working scheme. Its free lift over an extension \texttt{B} is nonalgebraic. The same holds for a mixed arrow whenever the input arity and the testing bounds lie below the smaller level.

\texttt{qB} over \texttt{B} (level \texttt{μ ≥ ν}; \texttt{ν = μ the source General.IsTiedFreeMixed} (queries below \texttt{ν}) together with a sufficiently long approximation sequence \texttt{seq} for \texttt{p} whose query size admits the one test "equality with c" . Conclusion: the realization of \texttt{qB} is not in the image of \texttt{B}. The former statement used the untied \texttt{IsFreeLift}, which is vacuous (\texttt{AEC/Audit/FreeFromVacuous.lean}) and made the lemma false.

\textbf{Theorem} (\texttt{infra\_10\_2\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ D : MinimalData K, aleph0 ≤ D.lam0 ∧ D.LamClosed}.

\textbf{Theorem} (\texttt{proposition\_10\_2}). There is a sufficiently closed level \texttt{λ₀}, a model \texttt{M₀} of that size, and a nonalgebraic singleton type over \texttt{M₀} with exactly one nonalgebraic extension to any model of size \texttt{λ₀}.

The unconditional form is false (\texttt{AEC.Audit.proposition\_10\_2\_unconditional\_false}: an AEC whose models have at most one element).

\textbf{Theorem} (\texttt{infra\_10\_4\_assemble}). Under the hypotheses displayed in its signature, \texttt{¬ Forces D M incl \{y | y ∈ xs\} x ↔ IndependentlyExtends (pointIndep D M incl) x \{y | y ∈ xs\}}.

\textbf{Theorem} (\texttt{lemma\_10\_4}). For a finite independent set \texttt{S ⊆ P(M)} and \texttt{x ∈ P(M)}, \texttt{S} fails to force \texttt{x} if and only if \texttt{S ∪ \{x\}} is independent with \texttt{x ∉ S}.

The former statement was false for the abstract \texttt{productCopies} (\texttt{AEC.Audit.lemma\_10\_4\_false}, \texttt{noPairs}, which violates \texttt{ProductAxioms.step}). \texttt{LS(K) ≤ λ₀} (λ₀ is "a sufficiently closed single-model level", Proposition 10.2; Definition 10.3: "Two sections lie in a third section of size λ₀, by the Löwenheim–Skolem axiom and coherence") supplies the section holding \texttt{S} and \texttt{x} together; the converse uses \texttt{ProductAxioms.tower} (Proposition 6.12's construction of \texttt{tp(S/M₀) ⊗ p₀}).

\textbf{Theorem} (\texttt{infra\_10\_5\_assemble}). Under the hypotheses displayed in its signature, \texttt{let P}.

\textbf{Theorem} (\texttt{theorem\_10\_5}). On \texttt{P(M)}, for every \texttt{M₀ ≤\_K M} of size at least \texttt{λ₀}, finite independence is the independence relation of a finitary pregeometry whose closure \texttt{cl\_M} satisfies: (1) for finite \texttt{F ⊆ P(M)}, \texttt{cl\_M(F)} is the set of points forced by \texttt{F}; (2) strong embeddings over \texttt{M₀} preserve and reflect finite closure, and \texttt{P(A)} is relatively closed in \texttt{P(M)} for \texttt{M₀ ≤ A ≤ M}; (3) \texttt{|cl\_M(F)| ≤ λ₀} for finite \texttt{F} and \texttt{|cl\_M(F)| ≤ |F| + λ₀} for infinite \texttt{F}.

\texttt{LS(K) ≤ λ₀} supplies the sections used for the closure bounds.

\textbf{Theorem} (\texttt{infra\_10\_6\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ W : WorkingScheme K oneVertexShape.\{u\}, IsWorkingPackage W ∧ (∀ μ ∈ W.eligible, D.lam0 < μ) ∧ (∀ μ (hμ : μ ∈ W.eligible), Nonempty (W.Object μ hμ)) ∧ -- Convention 5.3 …}.

\textbf{Theorem} (\texttt{proposition\_10\_6}). At all sufficiently closed levels above the bounds for \texttt{|m̄₀| = λ₀}, models with a distinguished strong copy of \texttt{M₀} whose enumeration has diagram \texttt{Δ} form a categorical working scheme; \texttt{p₀} has a unique nonalgebraic extension \texttt{p\textasciicircum{}B} over each pointed model at such a level, and that extension is its free lift. The family lifts freely along pointed arrows, including permitted mixed arrows. Naming further bounded data of a fixed diagram within the base does not change type computation over the whole base.

\textbf{Statement (fixed-diagram form):} a one-vertex working package whose eligible levels lie above \texttt{λ₀}, with objects at every eligible level (no object-free vacuity), every object a pointed model, and exactly those pointed models whose full enumerations have the fixed stable diagram (\texttt{C.RealizesDiagram the source p₀} over each object (any two realizations outside it amalgamate over it, identified), a choice of the indicated copies of \texttt{M₀} preserved pointwise by arrows ("Arrows preserve the indicated copy pointwise"), and for tuples over pointed objects whose entry realizes \texttt{p₀} over that copy (\texttt{fid\_106\_freelift}): existence and uniqueness of the nonalgebraic extension \texttt{p\textasciicircum{}B}, and its free lifting along permitted (mixed) arrows. The former statement was proved degenerately with \texttt{WorkingScheme.emptied}.

\textbf{Theorem} (\texttt{infra\_10\_7\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ W : WorkingScheme K oneVertexShape.\{u\}, IsWorkingPackage W ∧ (∀ μ ∈ W.eligible, D.lam0 < μ) ∧ (∀ μ (hμ : μ ∈ W.eligible), Nonempty (W.Object μ hμ)) ∧ ∃ C : …}.

\textbf{Theorem} (\texttt{proposition\_10\_7}). Let \texttt{B} be a pointed model at a sufficiently closed level much larger than \texttt{λ₀}. A finite list of points in an extension of \texttt{B} is independent over the closed set \texttt{P(B)} iff its type over \texttt{B} is the product of the corresponding copies of \texttt{p\textasciicircum{}B}.

The former form took an arbitrary pointed model of size \texttt{≥ lam}, outside the scheme whose saturation and bounded testing the converse uses.

The extension \texttt{N} is at \texttt{B}'s level (\texttt{Model.card N = Model.card B.M};

\textbf{Theorem} (\texttt{infra\_10\_8\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ β : Cardinal.\{u\}, aleph0 ≤ β ∧ D.lam0 ≤ β ∧ ∃ lam : Cardinal.\{u\}, ∃ hlam : SD.t β ≤ lam, ∃ τ : Cardinal.\{u\}, aleph0 ≤ τ ∧ τ < D.lam0 ∧ ∃ T : Set Cardinal.\{u\}, (∀ κ : …}.

\textbf{Theorem} (\texttt{lemma\_10\_8}). There is a fixed cardinal \texttt{β} such that for a sufficiently closed pointed model \texttt{A} and a nonalgebraic singleton type \texttt{r} over \texttt{A}, a list \texttt{c ⊆ A} of length at most \texttt{β} can be named so that (1) the stabilized diagram of \texttt{c, m̄₀} together with a prescription defines a unique nonalgebraic singleton type \texttt{r\textasciicircum{}B} over every sufficiently closed pointed \texttt{B} with that named diagram; (2) the prescription at \texttt{A} is \texttt{r}, and the family is compatible along name-preserving arrows; (3) the prescription (named diagram) occurs at arbitrarily large closed levels.

The names \texttt{c} are a Lemma 6.9 approximation list of \texttt{r} at \texttt{A} of size \texttt{τ⁺}, where \texttt{τ = prescriptionArity K} is the uniform testing arity (the singleton comparison size of Proposition 10.7, below \texttt{lam0}). The named diagram is equality in a stable diagram \texttt{SD} (Proposition 4.2) of \texttt{c ⊕ m̄₀}. Clauses: (1) over every sufficiently closed \texttt{B} with that named diagram there is a prescribed realization at \texttt{B}'s level, every prescribed realization is nonalgebraic, and any two prescribed realizations at \texttt{B}'s level are identified by strong maps into a model of that level (uniqueness needs no nonalgebraicity hypothesis); (2) the prescription at \texttt{A} is \texttt{r}, it restricts along every name-preserving arrow, and query-matching over the names gives the same answers (free lifts restrict to the original); (3) for every \texttt{κ} there is a pointed \texttt{B} of size \texttt{≥ max(κ, lam)} carrying the same named diagram. The former conclusion used an abstract predicate \texttt{R} that could ignore \texttt{c} (\texttt{AEC.Audit.lemma\_10\_8\_statement\_defect} records the earlier defect).

\texttt{A}, \texttt{B}, \texttt{B'} are at levels in \texttt{T} and the recurrence (3) is at levels in \texttt{T}.

\textbf{Theorem} (\texttt{infra\_10\_9\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ lam : Cardinal.\{u\}, D.lam0 < lam ∧ ls K ≤ lam ∧ ∀ (A B : PointedModel K D) (f : Language.Embedding K.τ A.M.carrier B.M.carrier), K.Strong f → f.comp A.copy = B.copy → …}.

\textbf{Theorem} (\texttt{theorem\_10\_9}). There is a cardinal \texttt{λ > λ₀} at which no proper strong inclusion of pointed models of size \texttt{λ} preserves the point set.

The original \texttt{∀ x, x ∈ P(A) ↔ f x ∈ P(B)} does not say that the points are unchanged and is refuted in the AEC of all sets (\texttt{AEC.Audit.theorem\_10\_9\_original\_false}, \texttt{AEC.Audit.corollary\_10\_10\_original\_false}).

\textbf{Theorem} (\texttt{infra\_10\_10\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ lam : Cardinal.\{u\}, D.lam0 < lam ∧ (∀ (A B : PointedModel K D) (f : Language.Embedding K.τ A.M.carrier B.M.carrier), K.Strong f → f.comp A.copy = B.copy → lam ≤ …}.

\textbf{Theorem} (\texttt{corollary\_10\_10}). Above a threshold, a strong inclusion of pointed models with the same point set is an isomorphism, and a pointed model larger than the threshold has point-set cardinality equal to its own cardinality.

The original \texttt{∀ x, x ∈ P(A) ↔ f x ∈ P(B)} does not say that the points are unchanged and is refuted in the AEC of all sets (\texttt{AEC.Audit.theorem\_10\_9\_original\_false}, \texttt{AEC.Audit.corollary\_10\_10\_original\_false}). The level \texttt{λ₀} is at least \texttt{LS(K)}, so a point in the image of a strong map has a section of size \texttt{λ₀} inside the domain.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/Results.lean}{AEC/Section10/Results.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Supporting statements for the results of Section 10}{Supporting statements for the results of Section 10}}\label{lean:AEC.Section10.ResultsSupport}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 20--24 --- proof of Lemma 10.1}
\emph{Proof.}\enspace Suppose that the free lift were realized by $c\in B$.  Include equality
with $c$ among its tests.  To evaluate that test, the free-extension
construction moves $c$ into $A$, over enough of the chosen
approximations for $p$.  Its value is then the value of equality with an
element of $A$.
\end{sourcequote}

\textbf{Theorem} (\texttt{infra\_10\_1\_setup}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_1\_main\_construction}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_1\_key\_estimate}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_1\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_1\_closure}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_2\_setup}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_2\_main\_construction}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_2\_key\_estimate}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_2\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_2\_closure}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_4\_setup}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_4\_main\_construction}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_4\_key\_estimate}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_4\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_4\_closure}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_5\_setup}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_5\_main\_construction}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_5\_key\_estimate}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_5\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_5\_closure}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_6\_setup}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_6\_main\_construction}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_6\_key\_estimate}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_6\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_6\_closure}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Definition} (\texttt{StrongTail}). An unbounded class \texttt{T ⊆ S the source σ ↦ 2\textasciicircum{}σ} as well as the fixed bounds, so its closure points are strong limits. Claim 11.10  uses those levels.

\textbf{Definition} (\texttt{IsProductOverBase}). The type of the list \texttt{xs} over the pointed model \texttt{B} (embedded by \texttt{g}) is the product of copies of \texttt{p\textasciicircum{}B}: each entry realizes \texttt{p₀} and, in some strong extension, lies outside a strong submodel containing \texttt{B} and the earlier entries (successive free nonalgebraic realizations).

\textbf{Theorem} (\texttt{infra\_10\_7\_setup}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_7\_main\_construction}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_7\_key\_estimate}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_7\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_7\_closure}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_8\_setup}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_8\_main\_construction}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_8\_key\_estimate}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_8\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_8\_closure}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_9\_setup}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_9\_main\_construction}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_9\_key\_estimate}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_9\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_9\_closure}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_10\_setup}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_10\_main\_construction}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_10\_key\_estimate}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_10\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_10\_10\_closure}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Definition} (\texttt{LamClosedLevel}). \textbf{λ₀ is a sufficiently closed single-model level} (Proposition 10.2, : "There is a sufficiently closed single-model level λ₀"; : "We may require at the outset strict closure under all the fixed bounds used below for finite tuples and their bounded tests"; : "We may and do choose λ₀ closed enough that the comparisons and local-character bounds used here fit below it"). \texttt{λ₀ > ℵ₀} lies in the closure tail of the fixed single-model data inside its eligible levels, so it is eligible, closed under the profile recursion at every smaller test size (\texttt{infra\_73\_tailSet}), and a limit of eligible levels.

\textbf{Theorem} (\texttt{exists\_lamClosedLevel}). Sufficiently closed single-model levels are unbounded (\texttt{general\_closedTail\_under}).

\textbf{Theorem} (\texttt{LamClosedLevel.closedLevel}). A sufficiently closed single-model level is a closed level of the single-model data.

\textbf{Theorem} (\texttt{LamClosedLevel.mem\_eligible}). A sufficiently closed single-model level is a level of the single-model scheme.

\textbf{Theorem} (\texttt{LamClosedLevel.categorical}). \texttt{K} is categorical at a sufficiently closed single-model level.

\textbf{Definition} (\texttt{MinimalData.LamClosed}). The distinguished level \texttt{λ₀} of minimal data is sufficiently closed (Proposition 10.2).

\textbf{Structure} (\texttt{PointedCopies}). : a choice of the distinguished strong copy of \texttt{M₀} in every object of a one-vertex scheme, satisfying the legacy copy invariant and preserved pointwise by permitted arrows (including mixed arrows).

\textbf{Definition} (\texttt{PointedCopies.toPointed}). The pointed model carried by an object of a pointed scheme: its single vertex together with the indicated strong copy of \texttt{M₀} from \texttt{C} and its legacy copy invariant.

\textbf{Definition} (\texttt{PointedCopies.RealizesDiagram}). The whole indicated enumeration has the fixed diagram of the pointed scheme. The copy-invariant predicate \texttt{MinimalData.Delta} alone does not express this comparison. \texttt{C.IsPointedScheme} ensures that all the object copies have one common full diagram.

\textbf{Theorem} (\texttt{PointedCopies.RealizesDiagram.map}). Under the hypotheses displayed in its signature, \texttt{C.RealizesDiagram Q}.

\textbf{Definition} (\texttt{PointedCopies.IsLargeObject}). 's base : "Let B be a pointed model at a sufficiently closed level much larger than λ₀". \texttt{B} is an object of the pointed scheme of Proposition 10.6 at an eligible level \texttt{μ the source M₀} from \texttt{C}, and \texttt{lam ≤ μ} for the threshold \texttt{lam} ("much larger than λ₀"). The level \texttt{μ} also lies in the class \texttt{T the source T} as an unbounded subclass of \texttt{W.eligible}.

\textbf{Theorem} (\texttt{PointedCopies.IsLargeObject.card\_eq}). Under the hypotheses displayed in its signature, \texttt{∃ μ, μ ∈ W.eligible ∧ μ ∈ T ∧ lam ≤ μ ∧ Model.card B.M = μ}.

\textbf{Theorem} (\texttt{PointedCopies.IsLargeObject.card\_le}). Under the hypotheses displayed in its signature, \texttt{lam ≤ Model.card B.M}.

\textbf{Theorem} (\texttt{PointedCopies.IsLargeObject.mono}). Under the hypotheses displayed in its signature, \texttt{C.IsLargeObject T lam B}.

\textbf{Definition} (\texttt{TupleOver.NonAlg}). A tuple over an object is nonalgebraic: no entry lies in the image of the base.

\textbf{Definition} (\texttt{PointedCopies.pointedList}). A list of occurrences of a pointed object, preceded by the enumeration of the indicated copy of \texttt{M₀} .

\textbf{Definition} (\texttt{TupleOver.SectionRestrictOf}). \texttt{r} is the restriction of \texttt{q'} (a tuple over \texttt{B'}) along \texttt{f : B → B'}, computed in a section at the level of \texttt{B the source r} is at \texttt{B}'s level and maps by an arrow into the host of \texttt{q'}, over \texttt{f}, carrying \texttt{r}'s entries to those of \texttt{q'}.

\textbf{Definition} (\texttt{PointedCopies.IsPointedScheme}). 's pointed scheme : "At all sufficiently closed levels µ above the bounds for |m̄₀| = λ₀, models with a distinguished strong copy of M₀ whose enumeration has diagram ∆ form a categorical working scheme. Arrows preserve the indicated copy pointwise." \texttt{C.IsPointedScheme} records what the scheme \texttt{W} with indicated copies \texttt{C} \emph{is}: 1. its levels are sufficiently closed single-model levels (\texttt{LamClosedLevel the source LamClosedLevel.closedLevel the source C.RealizesDiagram the source W.DiagramEq xs ys} is \texttt{D.SameD} of \texttt{m̄₀ ⊕ xs} and \texttt{m̄₀ ⊕ ys} (\texttt{PointedCopies.pointedList}). The fixed-diagram condition in clause 3 is essential: \texttt{MinimalData.Delta} records only a copy invariant, and its current construction is \texttt{True}. It cannot replace equality of the full stable diagrams used in Proposition 4.3.

\textbf{Theorem} (\texttt{PointedCopies.IsPointedScheme.realizesDiagram}). Under the hypotheses displayed in its signature, \texttt{C.RealizesDiagram (C.toPointed X)}.

\textbf{Definition} (\texttt{TupleOver.ExtendsP0}). Each entry of a tuple over a pointed object \texttt{B} realizes \texttt{p₀} over the copy of \texttt{M₀} carried into the host: the tuple extends copies of \texttt{p₀}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/ResultsSupport.lean}{AEC/Section10/ResultsSupport.lean}}\par\smallskip

\subsubsection{\texorpdfstring{To evaluate that test, the free-extension construction moves c into A, over enough of}{To evaluate that test, the free-extension construction moves c into A, over enough of}}\label{lean:AEC.Section10.infra_10_1_move}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.ResultsSupport} (sections/10-geometry.tex, lines 20--24).}\par\smallskip

- The move for an arbitrary working scheme (Definition 5.2(3) saturation, then homogeneity at the level of \texttt{A}); the single-model form is \texttt{infra\_78\_move\_mixed}.

\textbf{Theorem} (\texttt{infra\_10\_1\_move}). A list \texttt{Z} from \texttt{B}, bounded at the level \texttt{ν} of \texttt{A}, has a copy in \texttt{A} with the same joint diagram over a bounded list \texttt{xs} of \texttt{A} pushed along the arrow \texttt{A → B} (\texttt{ν ≤ μ}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_1_move.lean}{AEC/Section10/infra\_10\_1\_move.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The free-extension construction moves c into A, over enough of the chosen}{The free-extension construction moves c into A, over enough of the chosen}}\label{lean:AEC.Section10.infra_10_1_move_query}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.ResultsSupport} (sections/10-geometry.tex, lines 20--24).}\par\smallskip

- One move of a bounded query over the whole concatenated approximation sequence is a sequence-move (\texttt{General.infra\_78\_isMoveMixed}); single-model form \texttt{infra\_78\_move\_query\_mixed}.

\textbf{Theorem} (\texttt{infra\_10\_1\_move\_query}). Every query from \texttt{B} bounded below the level of \texttt{A} has a sequence-move into \texttt{A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_1_move_query.lean}{AEC/Section10/infra\_10\_1\_move\_query.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Suppose that the free lift were realized by c ∈ B. Include equality with c among its}{Suppose that the free lift were realized by c B. Include equality with c among its}}\label{lean:AEC.Section10.infra_10_1_moved_realization}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.ResultsSupport} (sections/10-geometry.tex, lines 20--24).}\par\smallskip

- The free lift is the tied free lift of Theorem 6.10 , evaluated on the one-point query \texttt{c} (\texttt{infra\_10\_1\_move\_query}); equality with \texttt{c} is read off the diagram (\texttt{infra\_10\_1\_diag\_eq\_transfer}).

\textbf{Theorem} (\texttt{infra\_10\_1\_moved\_realization}). If the free lift \texttt{qB} is realized in \texttt{B}, Theorem 6.10's evaluation moves that realization into \texttt{A} along the approximation sequence for \texttt{p}: \texttt{p} is then realized in \texttt{A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_1_moved_realization.lean}{AEC/Section10/infra\_10\_1\_moved\_realization.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Its value is then the value of equality with an element of A. Every such equality has}{Its value is then the value of equality with an element of A. Every such equality has}}\label{lean:AEC.Section10.infra_10_1_diag_eq_transfer}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 24--28 --- proof of Lemma 10.1}
Every such equality has value false for $p$, whereas
equality with its alleged realization $c$ has value true.  This
contradicts the evaluation rule in Theorem~6.10.
The mixed-level construction uses the same rule with the bounds taken
below the input level.
\end{sourcequote}

- Equality between two entries of a bounded list is part of its diagram: equal diagrams of bounded lists agree on which entries coincide (Definition 5.2(3): homogeneity \texttt{diagram\_iso} at one level, the mixed downward clause to reach one level).

\textbf{Theorem} (\texttt{infra\_10\_1\_diag\_eq\_transfer}). Equal diagrams of lists bounded at both levels agree on equalities of entries.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_1_diag_eq_transfer.lean}{AEC/Section10/infra\_10\_1\_diag\_eq\_transfer.lean}}\par\smallskip

\subsubsection{\texorpdfstring{And \textbf{Definition 10.3.} The chosen minimal type: a model \texttt{M₀} of size \texttt{λ₀} and a nonalgebraic singleton type …}{And Definition 10.3. The chosen minimal type: a model M0 of size lambda0 and a nonalgebraic singleton type ...}}\label{lean:AEC.Section10.MinimalData}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 33--37 --- Proposition 10.2}
\textbf{Proposition 10.2} (A minimal type).\enspace There is a sufficiently closed single-model level $\lambda_0$, a model
$M_0\in\K$ of size $\lambda_0$, and a nonalgebraic singleton type
$p_0$ over $M_0$ such that, over every $M_0\leq_\K A\in\K$ of size
$\lambda_0$, there is exactly one nonalgebraic extension of $p_0$.
This extension is its free lift.
\end{sourcequote}

\textbf{Structure} (\texttt{MinimalData}). and \textbf{Definition 10.3.} The chosen minimal type: a model \texttt{M₀} of size \texttt{λ₀} and a nonalgebraic singleton type \texttt{p₀} over it with exactly one nonalgebraic extension to any model of size \texttt{λ₀}. \texttt{realizes} is membership in \texttt{P}, read in the model where the point lives. \texttt{productCopies} is a finite product of copies of \texttt{p₀}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/MinimalData.lean}{AEC/Section10/MinimalData.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Choose \texttt{λ₀} closed under the single-model package and the singleton-type bound, and a model of that …}{Choose lambda0 closed under the single-model package and the singleton-type bound, and a model of that ...}}\label{lean:AEC.Section10.infra_10_2_base}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.MinimalData} (sections/10-geometry.tex, lines 33--37).}\par\smallskip

Proposition 10.2: a closed level \texttt{λ₀ ≥ ℵ₀} and a model of that size.

\textbf{Theorem} (\texttt{infra\_10\_2\_base}). Choose \texttt{λ₀} closed under the single-model package and the singleton-type bound, and a model of that cardinality.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_2_base.lean}{AEC/Section10/infra\_10\_2\_base.lean}}\par\smallskip

\subsubsection{\texorpdfstring{There is a sufficiently closed single-model level $λ_{0}, a$ model $M_{0} ∈ K$ of size $λ_{0},$ and a …}{There is a sufficiently closed single-model level lambda\_0, a model M\_0 K of size lambda\_0, and a ...}}\label{lean:AEC.Section10.infra_10_2_type}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.MinimalData} (sections/10-geometry.tex, lines 33--37).}\par\smallskip

This module establishes the following: There is a sufficiently closed single-model level $λ_{0}, a$ model $M_{0} ∈ K$ of size $λ_{0},$ and a nonalgebraic singleton type $p_{0}$ over $M_{0}$ such that, over every $M_{0} ≤_{K} A ∈ K$ of size $λ_{0},$ there is exactly one nonalgebraic extension of $p_{0}.$.

\textbf{Theorem} (\texttt{infra\_10\_2\_type}). The splitting construction: some nonalgebraic type over \texttt{M₀} has exactly one nonalgebraic extension to every model of size \texttt{λ₀}, and that extension is realized by a fresh element.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_2_type.lean}{AEC/Section10/infra\_10\_2\_type.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Choose λ₀ with the single-model working package, the stationary calculus, the all-dominated hull …}{Choose lambda0 with the single-model working package, the stationary calculus, the all-dominated hull ...}}\label{lean:AEC.Section10.infra_10_2_testing_at}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 41--47 --- proof of Proposition 10.2}
\emph{Proof.}\enspace Choose $\lambda_0$ with the single-model working package, the
stationary calculus, the all-dominated hull construction, and the
singleton type bound of Theorem~4.11(3).
Thus there are at most $\lambda_0$ singleton
types over a model of that size.  We may require at the outset strict
closure under all the fixed bounds used below for finite tuples and
their bounded tests.
\end{sourcequote}

- note: \texttt{infra\_10\_7\_st\_testing\_level} stated for any sufficiently closed single-model level λ₀ (its proof uses only \texttt{D.lam0} and \texttt{D.LamClosed}): agreement of joint diagrams below λ₀ with every test of the uniform comparison size gives an amalgam at a closed level µ identifying the lists.

\textbf{Theorem} (\texttt{infra\_10\_2\_testing\_at}). Under the hypotheses displayed in its signature, \texttt{∀ (μ : Cardinal.\{u\}), ClosedLevel K (singleModelData\_of\_categorical K).E (singleModelData\_of\_categorical K).D (singleModelData\_of\_categorical K).g μ → ∀ (B N N₀ : Model …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_2_testing_at.lean}{AEC/Section10/infra\_10\_2\_testing\_at.lean}}\par\smallskip

\subsubsection{\texorpdfstring{There is a nonalgebraic singleton type at this level}{There is a nonalgebraic singleton type at this level}}\label{lean:AEC.Section10.infra_10_2_nonalg}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 49--54 --- proof of Proposition 10.2}
There is a nonalgebraic singleton type at this level.  For example,
extend an order presentation by a fresh skeleton point.  That point is
outside the old model: if it were a labeled term on finitely many old
indices, adding a second distinct skeleton point with the same order
pattern over those indices would make both equal that term, contrary
to the distinctness of the skeleton.
\end{sourcequote}

- note: realized here by a strong extension of size above λ₀ (K is categorical in unboundedly many cardinals) cut to a λ₀-section containing the model and one new element.

\textbf{Theorem} (\texttt{infra\_10\_2\_nonalg}). Every model of size λ₀ carries a nonalgebraic singleton type.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_2_nonalg.lean}{AEC/Section10/infra\_10\_2\_nonalg.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A nonalgebraic type always has a nonalgebraic free extension by Lemma 10.1}{A nonalgebraic type always has a nonalgebraic free extension by Lemma 10.1}}\label{lean:AEC.Section10.infra_10_2_free_ext}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 56--60 --- proof of Proposition 10.2}
Suppose that no nonalgebraic singleton type at this level is minimal in
the stated sense.  A nonalgebraic type always has a nonalgebraic free
extension by Lemma~10.1.  Consequently every such
type has two distinct nonalgebraic extensions over some model of size
$\lambda_0$.
\end{sourcequote}

- note: the free extension of \texttt{p} to \texttt{B} is taken at a larger sufficiently closed level µ (mixed free extension, \texttt{infra\_10\_2\_seed\_at}, realized outside \texttt{B}), cut to a λ₀-section, and identified with \texttt{p} over \texttt{A} by bounded testing at the closed level λ₀ (\texttt{infra\_10\_2\_testing\_at}).

\textbf{Theorem} (\texttt{infra\_10\_2\_free\_ext}). Every nonalgebraic λ₀-type over \texttt{A} has a nonalgebraic extension over any strong λ₀-extension \texttt{B} of \texttt{A}, witnessed by a map of realizing models.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_2_free_ext.lean}{AEC/Section10/infra\_10\_2\_free\_ext.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 62--66 --- proof of Proposition 10.2}
Let $\epsilon$ be the least infinite cardinal with
$2^\epsilon>\lambda_0$.  Then $\epsilon\leq\lambda_0$ and
$2^{|i|}\leq\lambda_0$ for $i<\epsilon$.  Construct a continuous chain
$(A_i:i\leq\epsilon)$ of models of size $\lambda_0$ and types
$p_\eta$ over $A_i$, for $\eta\in{}^i2$, as follows.
\end{sourcequote}

\subsubsection{\texorpdfstring{Construct a continuous chain (A\_i : i ≤ ϵ) of models of size λ₀ and types p\_η over A\_i}{Construct a continuous chain (A\_i : i epsilon) of models of size lambda0 and types p\_eta over A\_i}}\label{lean:AEC.Section10.infra_10_2_chain}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 66--71 --- proof of Proposition 10.2}
At a successor
step, split every current $p_\eta$ over a model extending $A_i$.
There are at most $\lambda_0$ such models.  Successive amalgamation
over $A_i$, followed by unions, puts all of them into one next base
$A_{i+1}$ of size $\lambda_0$.  Freely extend each of the two split
types to that base.
\end{sourcequote}

- note: a continuous chain of length δ ≤ λ₀ of fans (a λ₀-base with a family of witnessed types over it, on the fixed carrier of size λ₀), coherent maps, any successor rule \texttt{step} at successor stages, unions at limit stages.

\textbf{Theorem} (\texttt{SR.comp}). Under the hypotheses displayed in its signature, \texttt{SR K s s'' (f' ∘ f)}.

\textbf{Theorem} (\texttt{SR.id}). Under the hypotheses displayed in its signature, \texttt{SR K s s id}.

\textbf{Theorem} (\texttt{SR.injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective f}.

\textbf{Theorem} (\texttt{union\_on\_carrier}). The union of a chain of length \texttt{κ ≤ λ₀} of λ₀-models on the fixed carrier, again on the fixed carrier, with its universal property (Definition 1.1 chain axioms).

\textbf{Definition} (\texttt{MM}). Raw maps of fans: base map and one map per index.

\textbf{Definition} (\texttt{compMM}). Composition "first \texttt{f}, then \texttt{g}".

\textbf{Definition} (\texttt{idMM}). A construction producing a term of \texttt{MM lam0 Λ}.

\textbf{Theorem} (\texttt{map\_comp}). Under the hypotheses displayed in its signature, \texttt{F.Map F'' (compMM f g).1 (compMM f g).2}.

\textbf{Theorem} (\texttt{map\_id}). Under the hypotheses displayed in its signature, \texttt{F.Map F (idMM (lam0 := lam0) (Λ := Λ)).1 (idMM (lam0 := lam0) (Λ := Λ)).2}.

\textbf{Theorem} (\texttt{fan\_limit}). Limit stage of a continuous chain of fans: unions of the bases and, separately for each index, of the realizing models .

\textbf{Definition} (\texttt{OV}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{OMap}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{Arr}). Arrows of the recursion: validity of the target forces validity of the source and a map.

\textbf{Theorem} (\texttt{arr\_id}). Under the hypotheses displayed in its signature, \texttt{Arr s s idMM}.

\textbf{Theorem} (\texttt{arr\_comp}). Under the hypotheses displayed in its signature, \texttt{Arr s w (compMM f g)}.

\textbf{Theorem} (\texttt{getD\_of\_eq}). Under the hypotheses displayed in its signature, \texttt{s.getD F0 = F}.

\textbf{Theorem} (\texttt{choose\_valid}). Under the hypotheses displayed in its signature, \texttt{(Classical.choose h).Valid}.

\textbf{Theorem} (\texttt{choose\_maps}). Under the hypotheses displayed in its signature, \texttt{(∀ i hi, (G i hi).Map (Classical.choose h) (Classical.choose (Classical.choose\_spec h) i hi).1 (Classical.choose (Classical.choose\_spec h) i hi).2) ∧ ∀ i j hi hj, i ≤ j …}.

\textbf{Theorem} (\texttt{infra\_10\_2\_chain}). Transfinite construction of a continuous coherent chain of fans of length \texttt{δ ≤ λ₀}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_2_chain.lean}{AEC/Section10/infra\_10\_2\_chain.lean}}\par\smallskip

\subsubsection{\texorpdfstring{At a successor step, split every current p\_η over a model extending A\_i}{At a successor step, split every current p\_eta over a model extending A\_i}}\label{lean:AEC.Section10.infra_10_2_level}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_2_chain} (sections/10-geometry.tex, lines 66--71).}\par\smallskip

This module establishes the following: At a successor step, split every current p\_η over a model extending A\_i.

\textbf{Definition} (\texttt{lam}). The λ₀-type of a valid type on the fixed carrier.

\textbf{Theorem} (\texttt{lam\_g}). Under the hypotheses displayed in its signature, \texttt{(lam t hv).g x = t.g x}.

\textbf{Theorem} (\texttt{carrier\_iso}). Under the hypotheses displayed in its signature, \texttt{∃ s : K.τ.Structure (TCar lam0), K.Mem (TM K s) ∧ Nonempty (B.carrier ≃[K.τ] (TM K s).carrier)}.

\textbf{Definition} (\texttt{rebase}). Rebase a type along an isomorphism of bases.

\textbf{Theorem} (\texttt{rebase\_g}). Under the hypotheses displayed in its signature, \texttt{(rebase ψ hB' q).g (ψ x) = q.g x}.

\textbf{Theorem} (\texttt{to\_carrier}). A λ₀-type over a carrier model, moved onto the fixed carrier.

\textbf{Theorem} (\texttt{infra\_10\_2\_level}). Under the hypotheses displayed in its signature, \texttt{∃ (B : Model K.τ) (e : Language.Embedding K.τ A.carrier B.carrier) (q : Λ → TCar lam0 → LamType K lam0 B), K.Mem B ∧ K.Strong e ∧ Model.card B = lam0 ∧ (∀ η t, …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_2_level.lean}{AEC/Section10/infra\_10\_2\_level.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Freely extend each of the two split types to that base. Their restrictions to the splitting model are …}{Freely extend each of the two split types to that base. Their restrictions to the splitting model are ...}}\label{lean:AEC.Section10.infra_10_2_seed_at}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 71--73 --- proof of Proposition 10.2}
Their restrictions to the splitting model are
different, so they remain different, and
Lemma~10.1 keeps them nonalgebraic.
\end{sourcequote}

- note: \texttt{infra\_10\_6\_pB\_seed\_lift} stated for any sufficiently closed single-model level λ₀ in place of the level of a \texttt{MinimalData} (its proof uses only \texttt{D.lam0} and \texttt{D.LamClosed}). The mixed free extension of a nonalgebraic singleton \texttt{tp(a/A)} over a λ₀-model \texttt{A} strong in \texttt{Bm} at a larger sufficiently closed level µ, realized outside \texttt{Bm}, with the joint diagrams of \texttt{a} over \texttt{A} below λ₀.

\textbf{Theorem} (\texttt{infra\_10\_2\_seed\_at}). Under the hypotheses displayed in its signature, \texttt{∃ (H : Model K.τ) (g : Language.Embedding K.τ Bm.carrier H.carrier) (b : H.carrier), K.Mem H ∧ K.Strong g ∧ Model.card H = μ ∧ (∀ y, g y ≠ b) ∧ ∀ (β : Type u), \#β < lam0 …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_2_seed_at.lean}{AEC/Section10/infra\_10\_2\_seed\_at.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Vocabulary for the proof of Proposition 10.2}{Vocabulary for the proof of Proposition 10.2}}\label{lean:AEC.Section10.MinimalTypeDefs}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 75--79 --- proof of Proposition 10.2}
Along each branch retain a witness model and the same distinguished
realization.  The required successor map exists by amalgamation with
identification of realizations having the same type over the preceding
base.  At a limit take the unions of the common bases and, separately
on each branch, of its coherent witness models.
\end{sourcequote}

Singleton types over a model \texttt{A} of size λ₀ are given by a realization \texttt{c} in a λ₀-sized strong extension \texttt{N} of \texttt{A}, outside \texttt{A the source TCar λ₀ = λ₀.ord.ToType} is a fixed carrier of size λ₀; the chain construction of 4000–4004 is carried out on structures on it (\texttt{TType}, \texttt{TFan}), so that the stages of a chain are plain data.

\textbf{Structure} (\texttt{LamType}). A nonalgebraic singleton type over \texttt{A} at level \texttt{λ₀}: a realization \texttt{c} in a strong extension \texttt{N} of \texttt{A} of size \texttt{λ₀}, outside the image of \texttt{A}.

\textbf{Definition} (\texttt{Extends}). \texttt{q} over \texttt{B} extends \texttt{p} over \texttt{A} along \texttt{e}: an amalgam identifies the realizations over \texttt{A} .

\textbf{Definition} (\texttt{Same}). Two types over the same model are equal.

\textbf{Definition} (\texttt{WExt}). \texttt{q} extends \texttt{p} along \texttt{e}, witnessed by a strong map of the realizing models carrying the realization .

\textbf{Definition} (\texttt{Minimal}). \textbf{Minimality} : over every strong extension of size λ₀ there is at most one nonalgebraic extension of \texttt{p}.

\textbf{Theorem} (\texttt{WExt.toExtends}). Under the hypotheses displayed in its signature, \texttt{Extends e p q}.

\textbf{Theorem} (\texttt{Extends.congr}). Under the hypotheses displayed in its signature, \texttt{Extends e' p q}.

\textbf{Theorem} (\texttt{Same.refl}). Under the hypotheses displayed in its signature, \texttt{Same p p}.

\textbf{Theorem} (\texttt{amalg\_trans}). Identifications in amalgams compose through a middle λ₀-model (Theorem 4.11(1)).

\textbf{Theorem} (\texttt{Extends.trans}). Under the hypotheses displayed in its signature, \texttt{Extends (e'.comp e) p r}.

\textbf{Theorem} (\texttt{Same.symm}). Under the hypotheses displayed in its signature, \texttt{Same q p}.

\textbf{Theorem} (\texttt{Same.trans}). Under the hypotheses displayed in its signature, \texttt{Same p r}.

\textbf{Theorem} (\texttt{Extends.of\_same}). Extending along \texttt{e} respects equality of the extensions.

\textbf{Theorem} (\texttt{same\_of\_extends}). Types whose extensions along \texttt{e} are equal are equal (restriction).

\textbf{Theorem} (\texttt{Extends.toWExt}). An extension is equal to one witnessed by a map of realizing models (cut the amalgam to a λ₀-section).

\textbf{Definition} (\texttt{TCar}). The fixed carrier of size λ₀.

\textbf{Definition} (\texttt{TM}). The model with carrier \texttt{TCar λ₀} and structure \texttt{s}.

\textbf{Definition} (\texttt{SR}). \texttt{f} is (the underlying function of) a strong embedding \texttt{TM s → TM s'}.

\textbf{Structure} (\texttt{TType}). A singleton type on the fixed carrier: realizing structure, base map, realization.

\textbf{Definition} (\texttt{TType.Valid}). A nonalgebraic type over the base structure \texttt{sA}.

\textbf{Structure} (\texttt{TFan}). A base with a family of types over it (one spine per index).

\textbf{Definition} (\texttt{TFan.Valid}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{TFan.Map}). A map of fans: a strong map of bases and, for each index, a strong map of realizing models over it carrying the realization.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/MinimalTypeDefs.lean}{AEC/Section10/MinimalTypeDefs.lean}}\par\smallskip

\subsubsection{\texorpdfstring{At a limit take the unions of the common bases and, separately on each branch, of its coherent witness models}{At a limit take the unions of the common bases and, separately on each branch, of its coherent witness models}}\label{lean:AEC.Section10.infra_10_2_union}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.MinimalTypeDefs} (sections/10-geometry.tex, lines 75--79).}\par\smallskip

- note: the limit of a countable chain of bases, and for every coherent sequence of witnessed types along it, the union of the witness models with the image of the realization.

\textbf{Definition} (\texttt{chainMap102}). Composite of a countable chain of embeddings, \texttt{A n → A m} for \texttt{n ≤ m}.

\textbf{Theorem} (\texttt{chainMap102\_self}). Under the hypotheses displayed in its signature, \texttt{chainMap102 A e n h x = x}.

\textbf{Theorem} (\texttt{chainMap102\_succ}). Under the hypotheses displayed in its signature, \texttt{chainMap102 A e n h' x = e m (chainMap102 A e n h x)}.

\textbf{Theorem} (\texttt{chainMap102\_cocone}). A cocone of the chain commutes with every composite.

\textbf{Theorem} (\texttt{chainMap102\_trans}). Under the hypotheses displayed in its signature, \texttt{∀ k (hmk : m ≤ k) (hnk : n ≤ k) x, chainMap102 A e n hnk x = chainMap102 A e m hmk (chainMap102 A e n hnm x)}.

\textbf{Theorem} (\texttt{chainLimit102}). The union of a countable strong chain of λ₀-models: a λ₀-model, every stage strong in it, covered by the stages, with the universal property of Lemma 2.1.

\textbf{Theorem} (\texttt{infra\_10\_2\_union}). The union of a countable chain of λ₀-models, and the union type of every branch of witnessed extensions along it.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_2_union.lean}{AEC/Section10/infra\_10\_2\_union.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 79--83 --- proof of Proposition 10.2}
The realization is
outside every base stage, so it is outside the union base.  All these
unions have size $\lambda_0$ because the construction has length at
most $\lambda_0$.  At the final stage distinct branches have different
types over $A_\epsilon$, witnessed at their first splitting stage.
\end{sourcequote}

\subsubsection{\texorpdfstring{This gives more than λ₀ singleton types over A\_ϵ, contrary to the type bound}{This gives more than lambda0 singleton types over A\_epsilon, contrary to the type bound}}\label{lean:AEC.Section10.infra_10_2_count}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 84--86 --- proof of Proposition 10.2}
This gives more than $\lambda_0$ singleton types over $A_\epsilon$,
contrary to the type bound.  A minimal $p_0$ therefore exists.  Its
unique nonalgebraic extensions are free by existence of free lifts.
\end{sourcequote}

- note: the branches are \texttt{ℕ → λ₀.ord.ToType}; there are λ₀\textasciicircum{}ℵ₀ > λ₀ of them because λ₀ has countable cofinality (a closure point, Convention 5.3), while Theorem 4.11(3) codes the types over a λ₀-model by λ₀ codes.

\textbf{Theorem} (\texttt{infra\_10\_2\_count}). More than λ₀ pairwise different λ₀-types over a λ₀-model contradict the type bound.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_2_count.lean}{AEC/Section10/infra\_10\_2\_count.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Supply copy invariance, not the full enumeration diagram selected in Proposition 10.6}{Supply copy invariance, not the full enumeration diagram selected in Proposition 10.6}}\label{lean:AEC.Section10.infra_10_2_delta}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_2_count} (sections/10-geometry.tex, lines 84--86).}\par\smallskip

The legacy strong-copy invariant used by \texttt{MinimalData}. The full stabilized diagram is chosen separately in the named construction of \texttt{infra\_10\_6\_scheme}.

\textbf{Theorem} (\texttt{infra\_10\_2\_delta}). Supply copy invariance, not the full enumeration diagram selected in Proposition 10.6.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_2_delta.lean}{AEC/Section10/infra\_10\_2\_delta.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A minimal p₀ therefore exists}{A minimal p0 therefore exists}}\label{lean:AEC.Section10.infra_10_2_minimal}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_2_count} (sections/10-geometry.tex, lines 84--86).}\par\smallskip

- note: the splitting tree has height ω and λ₀-fold branching (\texttt{infra\_10\_2\_level}); branches are \texttt{ℕ → λ₀.ord.ToType}, unions along branches by \texttt{infra\_10\_2\_union}, and distinct branches stay different at the top (they differ at their first splitting level, \texttt{LamType.same\_of\_extends}), contrary to \texttt{infra\_10\_2\_count}.

\textbf{Structure} (\texttt{Lvl102}). The data packaged in its fields, as displayed in the listing.

\textbf{Theorem} (\texttt{infra\_10\_2\_minimal}). By contradiction with the splitting tree, some λ₀-model carries a minimal nonalgebraic type.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_2_minimal.lean}{AEC/Section10/infra\_10\_2\_minimal.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Products of copies of the minimal type}{Products of copies of the minimal type}}\label{lean:AEC.Section10.infra_10_2_product}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_2_count} (sections/10-geometry.tex, lines 84--86).}\par\smallskip

Definition 10.3: finite products of copies of \texttt{p₀}, with the singleton and empty clauses.

\textbf{Theorem} (\texttt{infra\_10\_2\_product}). Products of copies of the minimal type. A singleton product is exactly realization of \texttt{p₀}, and the empty list is a product.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_2_product.lean}{AEC/Section10/infra\_10\_2\_product.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 10.2}{Assembly of the proof of result 10.2}}\label{lean:AEC.Section10.infra_10_2_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_2_count} (sections/10-geometry.tex, lines 84--86).}\par\smallskip

Assemble a closed level, a minimal type, its products, and the stabilized diagram of \texttt{M₀}.

\textbf{Theorem} (\texttt{infra\_10\_2\_remaining}). Under the hypotheses displayed in its signature, \texttt{∃ D : MinimalData K, aleph0 ≤ D.lam0 ∧ D.LamClosed}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_2_remaining.lean}{AEC/Section10/infra\_10\_2\_remaining.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A minimal p₀ therefore exists. Its unique nonalgebraic extensions are free by existence of free lifts}{A minimal p0 therefore exists. Its unique nonalgebraic extensions are free by existence of free lifts}}\label{lean:AEC.Section10.infra_10_2_transport}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_2_count} (sections/10-geometry.tex, lines 84--86).}\par\smallskip

- note: K is categorical in λ₀, so the minimal type found over some λ₀-model is carried to the given \texttt{M₀} by an isomorphism. Realization of \texttt{p₀} is read as in Definition 10.3: "in a strong section N ≤\_K M of size λ₀ containing M₀ ∪ \{a\}, the type tp(a/M₀) is p₀". Existence of nonalgebraic extensions is \texttt{infra\_10\_2\_free\_ext the source infra\_10\_3\_data the source realizes} is built. Forward composes the section with the strong map; backward takes a Löwenheim-Skolem section of the smaller model around M₀ and the point, and identifies the two types in the larger model.

\textbf{Theorem} (\texttt{infra\_10\_2\_transport}). A minimal λ₀-type over some λ₀-model gives the realization predicate of Proposition 10.2 over any λ₀-model \texttt{M₀}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_2_transport.lean}{AEC/Section10/infra\_10\_2\_transport.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 89--93}
The passage from a minimal type to closure and dimension follows the
geometric pattern of first-order categoricity developed through strongly
minimal sets; see Baldwin and Lachlan [BL71, Sections~1--2].
Here the required containment, exchange, and change-of-base properties
are established directly for the AEC and its locally constructed types.
\end{sourcequote}

\subsection{\texorpdfstring{Finite configurations over the chosen model}{Finite configurations over the chosen model}}\label{sub:10.1}

\subsubsection{\texorpdfstring{A ∈ P(M)\texttt{ when some strong section of size }λ₀\texttt{, containing }M₀\texttt{ and }a\texttt{, computes }tp(a/M₀) = p₀}{A P(M) when some strong section of size lambda0, containing M0 and a, computes tp(a/M0) = p0}}\label{lean:AEC.Section10.PointSet}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 99--105 --- Definition 10.3}
\textbf{Definition 10.3}.\enspace For $M_0\leq_\K M$ with $\|M\|\geq\lambda_0$, let $P(M)$ be the
set of realizations of $p_0$ in $M$.  More explicitly, $a\in P(M)$
means that in a strong section $N\leq_\K M$ of size $\lambda_0$
containing $M_0\cup\{a\}$, the type $\tp(a/M_0)$ is $p_0$.
A finite ordered list of distinct points in $P(M)$ is independent if
its type over $M_0$, computed in such a section, is the product of the
corresponding copies of $p_0$.
\end{sourcequote}

\textbf{Definition} (\texttt{InPointSet}). \texttt{a ∈ P(M)} when some strong section of size \texttt{λ₀}, containing \texttt{M₀} and \texttt{a}, computes \texttt{tp(a/M₀) = p₀}.

\textbf{Theorem} (\texttt{inPointSet\_map}). Strong maps carry P-points along a map of copies of \texttt{M₀}.

\textbf{Structure} (\texttt{FiniteIndependent}). A finite ordered list of distinct points of \texttt{P(M)} is independent when, in a section of size \texttt{λ₀}, its type over \texttt{M₀} is the product of the corresponding copies of \texttt{p₀}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/PointSet.lean}{AEC/Section10/PointSet.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The containment test}{The containment test}}\label{lean:AEC.Section10.Forces}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

\textbf{Definition} (\texttt{Forces}). , the containment test. \texttt{F} forces \texttt{x} when every strong image of a size-\texttt{λ₀} section that contains \texttt{F} also contains \texttt{x}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/Forces.lean}{AEC/Section10/Forces.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Nodup\texttt{: a product of copies of a nonalgebraic type has distinct entries; * }perm: products are permutation …}{Nodup: a product of copies of a nonalgebraic type has distinct entries; perm: products are permutation ...}}\label{lean:AEC.Section10.ProductAxioms}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

\textbf{Structure} (\texttt{MinimalData.ProductAxioms}). \texttt{nodup}: a product of copies of a nonalgebraic type has distinct entries; \textasteriskcentered{} \texttt{perm}: products are permutation invariant; \textasteriskcentered{} \texttt{sublist}: a sublist of a product is a product (restriction of parameters); \textasteriskcentered{} \texttt{map\_strong}: strong embeddings over \texttt{M₀} preserve and reflect products (types over \texttt{M₀}); \textasteriskcentered{} \texttt{step}: (singleton-to-pair extension, definition of the product) if \texttt{xs} is a product in a section \texttt{N} of size \texttt{λ₀} and, in a strong extension \texttt{N'} of \texttt{N}, the point \texttt{x} realizes \texttt{p₀} and lies outside \texttt{N}, then \texttt{xs ++ [x]} is a product in \texttt{N'} (its type over \texttt{N} is the unique nonalgebraic extension of \texttt{p₀}, Proposition 10.2); \textasteriskcentered{} \texttt{tower}: conversely, a product \texttt{xs ++ [x]} is realized, up to an amalgam over \texttt{M₀}, by \texttt{x} outside a model of size \texttt{λ₀} containing \texttt{M₀} and \texttt{xs} (Proposition 6.12's construction of \texttt{p ⊗ q}). Without it, "duplicate-free realizations of \texttt{p₀}" satisfies the other clauses in any AEC, e.g. ℚ-vector spaces, where \texttt{[a, b]} would count as independent although \texttt{\{a, b\}} forces \texttt{a + b}, refuting Lemma 10.4.

They exclude the abstract counterexamples \texttt{AEC.Audit.lemma\_10\_4\_false} / \texttt{theorem\_10\_5\_false} (\texttt{noPairs}, violates \texttt{step}) and \texttt{AEC.Audit.proposition\_10\_7\_false} (violates \texttt{nodup}).

\textbf{Definition} (\texttt{pointIndep}). Finite independence on \texttt{P(M)} read as a predicate on sets (Definition 10.3).

\textbf{Definition} (\texttt{pointClosure}). The pregeometry closure on points: \texttt{x ∈ cl\_M(F)} for a point \texttt{x ∈ P(M)}. Non-points are excluded (the bare \texttt{InClosure} contains every non-point, which cannot independently extend).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/ProductAxioms.lean}{AEC/Section10/ProductAxioms.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Products of copies of the minimal type (Definition 10.3)}{Products of copies of the minimal type (Definition 10.3)}}\label{lean:AEC.Section10.SemProduct}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

Independence in a model \texttt{M the source SemProduct M f xs} holds when some strong section \texttt{S ≤ M} of size λ₀ containing the copy of M₀ and the entries carries the product (\texttt{SemProductIn}). The empty list is independent outright (the empty product).

\textbf{Inductive type} (\texttt{MinimalData.SemProductIn}). inside a model, by Proposition 6.12's construction.

\textbf{Definition} (\texttt{MinimalData.SemProduct}). : the type over \texttt{M₀} of the list, computed in a strong section of size \texttt{λ₀} containing \texttt{M₀} and the entries, is the product of copies of \texttt{p₀} .

\textbf{Definition} (\texttt{MinimalData.RealizesStrong}). Realization of \texttt{p₀} is invariant under strong maps: a strong map over the copy of \texttt{M₀} preserves and reflects it .

\textbf{Definition} (\texttt{MinimalData.RealizesLocal}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{singleton\_iff}). A singleton product is a realization of \texttt{p₀}.

\textbf{Theorem} (\texttt{singleton\_iff}). A singleton list is independent exactly when its entry realizes \texttt{p₀}.

\textbf{Theorem} (\texttt{nil}). The empty list is independent.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/SemProduct.lean}{AEC/Section10/SemProduct.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The minimal type of Proposition 10.2, whose realizations do not depend on the section: strong maps over M₀ …}{The minimal type of Proposition 10.2, whose realizations do not depend on the section: strong maps over M0 ...}}\label{lean:AEC.Section10.infra_10_3_data}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

The product clauses need that realization is preserved and reflected by strong maps, which is false for arbitrary \texttt{MinimalData} (its \texttt{realizes} field is unconstrained), so the data of Proposition 10.2 is rebuilt here with that property. Proof route: run the construction of \texttt{infra\_10\_2\_remaining} and prove invariance for \texttt{infra\_10\_2\_transport}'s \texttt{realizes}: forward by composing the section with the strong map; backward by an LS section of M and coherence .

\textbf{Theorem} (\texttt{infra\_10\_3\_data}). Under the hypotheses displayed in its signature, \texttt{∃ D : MinimalData K, ℵ₀ ≤ D.lam0 ∧ D.LamClosed ∧ D.RealizesStrong ∧ D.RealizesLocal}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_3_data.lean}{AEC/Section10/infra\_10\_3\_data.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Products computed in a section are reflected to a smaller section (compose the witness map with the strong …}{Products computed in a section are reflected to a smaller section (compose the witness map with the strong ...}}\label{lean:AEC.Section10.infra_10_3_sem_transfer_bwd}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

This module establishes the following: products computed in a section are reflected to a smaller section (compose the witness map with the strong map).

\textbf{Theorem} (\texttt{infra\_10\_3\_sem\_transfer\_bwd}). Under the hypotheses displayed in its signature, \texttt{∀ (S T : Model K.τ) (fS : Language.Embedding K.τ D.M0.carrier S.carrier) (a : Language.Embedding K.τ S.carrier T.carrier) (ys : List S.carrier), K.Mem S → K.Mem T → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_3_sem_transfer_bwd.lean}{AEC/Section10/infra\_10\_3\_sem\_transfer\_bwd.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Products computed in a size-λ₀ section are preserved by a strong map into a larger size-λ₀ section …}{Products computed in a size-lambda0 section are preserved by a strong map into a larger size-lambda0 section ...}}\label{lean:AEC.Section10.infra_10_3_sem_transfer_fwd}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

This module establishes the following: products computed in a size-λ₀ section are preserved by a strong map into a larger size-λ₀ section (amalgamate the witness amalgam with the larger section at λ₀).

\textbf{Theorem} (\texttt{infra\_10\_3\_sem\_transfer\_fwd}). Under the hypotheses displayed in its signature, \texttt{∀ (S T : Model K.τ) (fS : Language.Embedding K.τ D.M0.carrier S.carrier) (a : Language.Embedding K.τ S.carrier T.carrier) (ys : List S.carrier), K.Mem S → K.Mem T → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_3_sem_transfer_fwd.lean}{AEC/Section10/infra\_10\_3\_sem\_transfer\_fwd.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Product clause (map\_strong): strong embeddings over M₀ preserve and reflect products}{Product clause (map\_strong): strong embeddings over M0 preserve and reflect products}}\label{lean:AEC.Section10.infra_10_3_sem_map_strong}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

This module establishes the following: product clause (map\_strong): strong embeddings over M₀ preserve and reflect products.

\textbf{Theorem} (\texttt{infra\_10\_3\_sem\_map\_strong}). Under the hypotheses displayed in its signature, \texttt{∀ (M N : Model K.τ) (f : Language.Embedding K.τ D.M0.carrier M.carrier) (g : Language.Embedding K.τ M.carrier N.carrier) (xs : List M.carrier), K.Mem M → K.Mem N → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_3_sem_map_strong.lean}{AEC/Section10/infra\_10\_3\_sem\_map\_strong.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Product clause (nodup): a product of copies of p₀ has distinct entries}{Product clause (nodup): a product of copies of p0 has distinct entries}}\label{lean:AEC.Section10.infra_10_3_sem_nodup}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

This module establishes the following: product clause (nodup): a product of copies of p₀ has distinct entries.

\textbf{Theorem} (\texttt{infra\_10\_3\_sem\_nodup}). Under the hypotheses displayed in its signature, \texttt{∀ (M : Model K.τ) (f : Language.Embedding K.τ D.M0.carrier M.carrier) (xs : List M.carrier), D.SemProduct M f xs → xs.Nodup}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_3_sem_nodup.lean}{AEC/Section10/infra\_10\_3\_sem\_nodup.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Inversion of the last step of a product of copies of p₀: a product \texttt{xs ++ [x]} comes from a product \texttt{xs}, a …}{Inversion of the last step of a product of copies of p0: a product xs ++ [x] comes from a product xs, a ...}}\label{lean:AEC.Section10.infra_10_3_swap_inv}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

This module establishes the following: inversion of the last step of a product of copies of p₀: a product \texttt{xs ++ [x]} comes from a product \texttt{xs}, a realization \texttt{x} of p₀, and (for nonempty \texttt{xs}) the amalgam witness that \texttt{x} is outside a size-λ₀ model holding the copy of M₀ and \texttt{xs}.

\textbf{Theorem} (\texttt{infra\_10\_3\_swap\_inv}). Under the hypotheses displayed in its signature, \texttt{D.SemProductIn M f (xs ++ [x]) → D.SemProductIn M f xs ∧ D.realizes M f x ∧ (xs ≠ [] → ∃ (W : Model K.τ) (h : Language.Embedding K.τ M.carrier W.carrier) (B : Model K.τ) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_3_swap_inv.lean}{AEC/Section10/infra\_10\_3\_swap\_inv.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The first entry of a swapped pair: if \texttt{z} is outside a size-λ₀ model holding the copy of M₀, \texttt{xs} and \texttt{y}, …}{The first entry of a swapped pair: if z is outside a size-lambda0 model holding the copy of M0, xs and y, ...}}\label{lean:AEC.Section10.infra_10_3_swap_head}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

This module establishes the following: the first entry of a swapped pair: if \texttt{z} is outside a size-λ₀ model holding the copy of M₀, \texttt{xs} and \texttt{y}, then \texttt{xs ++ [z]} is a product of copies of p₀ (the same amalgam witnesses it).

\textbf{Theorem} (\texttt{infra\_10\_3\_swap\_head}). Under the hypotheses displayed in its signature, \texttt{D.SemProductIn M f xs → D.realizes M f z → (∃ (W : Model K.τ) (h : Language.Embedding K.τ M.carrier W.carrier) (B : Model K.τ) (d0 : Language.Embedding K.τ D.M0.carrier …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_3_swap_head.lean}{AEC/Section10/infra\_10\_3\_swap\_head.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Coding (bridge step (a)): a strong map between models of size λ₀ in K is an arrow of the single-model scheme …}{Coding (bridge step (a)): a strong map between models of size lambda0 in K is an arrow of the single-model scheme ...}}\label{lean:AEC.Section10.infra_10_3_swap_code}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

Proposition 6.12 is proved for the objects of the single-model scheme (\texttt{proposition\_6\_12}, AEC/Section6/ProductTied.lean), so the size-λ₀ sections of Definition 10.3 and the copy of M₀ are coded there (\texttt{SMObject.ofModel}). No paper statement changes.

\textbf{Theorem} (\texttt{infra\_10\_3\_swap\_code}). Under the hypotheses displayed in its signature, \texttt{∀ (M N : Model K.τ) (hM : K.Mem M) (hN : K.Mem N) (hMc : Model.card M = D.lam0) (hNc : Model.card N = D.lam0) (g : Language.Embedding K.τ M.carrier N.carrier), K.Strong …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_3_swap_code.lean}{AEC/Section10/infra\_10\_3\_swap\_code.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Bridge step (b): a realization of p₀ outside a model A ≥ M₀ of size λ₀ is the tied free lift …}{Bridge step (b): a realization of p0 outside a model A M0 of size lambda0 is the tied free lift ...}}\label{lean:AEC.Section10.infra_10_3_swap_free}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

Proposition 10.2's last sentence identifies the unique nonalgebraic extension with the free lift; here the free lift is Theorem 6.10's tied free lift in the single-model scheme. Plan: the tied free lift of p₀ to A exists (Theorem 6.10), restricts to p₀ and is nonalgebraic, so it realizes p₀ outside A (\texttt{RealizesStrong}), and \texttt{unique\_ext} identifies it with the given realization. No paper statement changes.

\textbf{Theorem} (\texttt{infra\_10\_3\_swap\_free}). Under the hypotheses displayed in its signature, \texttt{∀ (H : Model K.τ) (hH : K.Mem H) (hHc : Model.card H = D.lam0) (fH : Language.Embedding K.τ D.M0.carrier H.carrier) (b : H.carrier) (iH : SystemArrow K oneVertexShape …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_3_swap_free.lean}{AEC/Section10/infra\_10\_3\_swap\_free.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Bridge step (c): a configuration of Definition 10.3 (entries \texttt{v} in a size-λ₀ model B ≥ M₀ of an amalgam, the …}{Bridge step (c): a configuration of Definition 10.3 (entries v in a size-lambda0 model B M0 of an amalgam, the ...}}\label{lean:AEC.Section10.infra_10_3_swap_product}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

Uses (b) for the last entry, coding a size-λ₀ section of the amalgam as the common host. No paper statement changes.

\textbf{Theorem} (\texttt{infra\_10\_3\_swap\_product}). Under the hypotheses displayed in its signature, \texttt{∀ (S : Model K.τ) (hS : K.Mem S) (hSc : Model.card S = D.lam0) (fS : Language.Embedding K.τ D.M0.carrier S.carrier) (iS : SystemArrow K oneVertexShape …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_3_swap_product.lean}{AEC/Section10/infra\_10\_3\_swap\_product.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Bridge step (d): for tied products \texttt{(tp(v) ⊗ p) ⊗ p} of coded tuples at level λ₀, exchanging the last two …}{Bridge step (d): for tied products (tp(v) p) p of coded tuples at level lambda0, exchanging the last two ...}}\label{lean:AEC.Section10.infra_10_3_swap_symm}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

Plan: \texttt{(tp(v) ⊗ p) ⊗ p = tp(v) ⊗ (p ⊗ p)} (clause 4), \texttt{p ⊗ p} symmetric (clause 3), independence of choices (clause 2). \texttt{proposition\_6\_12} hides its tail; λ₀ lies in the tail of its proof for σ = ℵ₀ (\texttt{lamClosed\_wide\_lt}), so the fill uses the level form behind it. No paper statement changes.

\textbf{Theorem} (\texttt{infra\_10\_3\_swap\_symm}). Under the hypotheses displayed in its signature, \texttt{∀ (S : Model K.τ) (hS : K.Mem S) (hSc : Model.card S = D.lam0) (fS : Language.Embedding K.τ D.M0.carrier S.carrier) (iS : SystemArrow K oneVertexShape …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_3_swap_symm.lean}{AEC/Section10/infra\_10\_3\_swap\_symm.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Bridge step (b'): a tied free lift of p₀ (\texttt{IsTiedFreeMixed}) to any object of the single-model scheme is not …}{Bridge step (b'): a tied free lift of p0 (IsTiedFreeMixed) to any object of the single-model scheme is not ...}}\label{lean:AEC.Section10.infra_10_3_swap_free_out}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

No paper statement changes.

\textbf{Theorem} (\texttt{infra\_10\_3\_swap\_free\_out}). Under the hypotheses displayed in its signature, \texttt{∀ (H : Model K.τ) (hH : K.Mem H) (hHc : Model.card H = D.lam0) (fH : Language.Embedding K.τ D.M0.carrier H.carrier) (b : H.carrier) (iH : SystemArrow K oneVertexShape …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_3_swap_free_out.lean}{AEC/Section10/infra\_10\_3\_swap\_free\_out.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Bridge step (e): a coded tuple \texttt{w} with the Galois type of a tied product \texttt{t ⊗ p₀}, its last coordinate on …}{Bridge step (e): a coded tuple w with the Galois type of a tied product t p0, its last coordinate on ...}}\label{lean:AEC.Section10.infra_10_3_swap_realize}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

Plan: the product's free lift is outside its host (b'); the Galois identification gives the amalgam; a size-λ₀ section of the host through the copy of M₀ and the earlier entries is B. No paper statement changes. Proved: a level-λ₀ product t ⊗ p₀ over the host of t (\texttt{infra\_612\_tied\_exists\_witness\_aux}) is identified with j by independence of choices (\texttt{infra\_612\_tied\_indep\_copies}), composed with the given identification (\texttt{SameGaloisType.trans\_via}); B is the host of t, the amalgam is the top of that identification, and the last entry is outside B by (b′).

\textbf{Theorem} (\texttt{infra\_10\_3\_swap\_realize}). Under the hypotheses displayed in its signature, \texttt{∀ (S : Model K.τ) (hS : K.Mem S) (hSc : Model.card S = D.lam0) (fS : Language.Embedding K.τ D.M0.carrier S.carrier) (iS : SystemArrow K oneVertexShape …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_3_swap_realize.lean}{AEC/Section10/infra\_10\_3\_swap\_realize.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Symmetry for the last two entries: if \texttt{y} is freely realized over the earlier entries \texttt{l}, and \texttt{z} is outside …}{Symmetry for the last two entries: if y is freely realized over the earlier entries l, and z is outside ...}}\label{lean:AEC.Section10.infra_10_3_swap_tail}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

It does not follow from the fields of \texttt{MinimalData} with \texttt{RealizesStrong} alone: those give one Galois type for each nonalgebraic extension of p₀ over each size-λ₀ model (\texttt{unique\_ext}), but the witnessing model for \texttt{z} need not contain the witnessing model for \texttt{y}, so comparing the two orders needs Proposition 6.12's independence of choices and symmetry. Bridge plan (to be split once its statements are fixed): (a) code the section and the copy of M₀ as level-λ₀ objects of \texttt{(singleModelData\_of\_categorical K).scheme} (\texttt{SMObject.ofModel}, λ₀ eligible by \texttt{hD0}; tuples by \texttt{pointsOver}); (b) Proposition 10.2's last sentence, "This extension is its free lift": a realization of p₀ outside a size-λ₀ model is a tied free lift of p₀ (\texttt{IsTiedFreeMixed}), by Lemma 10.1 and \texttt{unique\_ext}; (c) the two configurations are tied products \texttt{(tp(l) ⊗ p₀) ⊗ p₀} (\texttt{IsProductTied}); (d) clauses 3 and 4 of \texttt{proposition\_6\_12} at level λ₀ (\texttt{lamClosed\_wide\_lt} places λ₀ in its tail for σ = ℵ₀) give the same Galois type with the last two coordinates exchanged; The configuration (l, y, z) is the tied product (tp(l) ⊗ p₀) ⊗ p₀ by (c) twice, (d) exchanges y and z, and (e) reads the exchanged tuple back as a configuration. The first step's witness comes from the \texttt{snoc} case of \texttt{SemProductIn} (for l = [], the copy of M₀ itself, by nonalgebraicity).

\textbf{Theorem} (\texttt{infra\_10\_3\_swap\_tail}). Under the hypotheses displayed in its signature, \texttt{∀ (S : Model K.τ) (fS : Language.Embedding K.τ D.M0.carrier S.carrier) (l : List S.carrier) (y z : S.carrier), K.Mem S → K.Strong fS → Model.card S = D.lam0 → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_3_swap_tail.lean}{AEC/Section10/infra\_10\_3\_swap\_tail.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Binary symmetry of products inside a size-λ₀ section: the last two entries of a product of copies of p₀ may …}{Binary symmetry of products inside a size-lambda0 section: the last two entries of a product of copies of p0 may ...}}\label{lean:AEC.Section10.infra_10_3_sem_perm_swap}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

This module establishes the following: binary symmetry of products inside a size-λ₀ section: the last two entries of a product of copies of p₀ may be exchanged (Proposition 6.12, "Binary products are symmetric").

\textbf{Theorem} (\texttt{infra\_10\_3\_sem\_perm\_swap}). Under the hypotheses displayed in its signature, \texttt{∀ (S : Model K.τ) (fS : Language.Embedding K.τ D.M0.carrier S.carrier) (l : List S.carrier) (y z : S.carrier), K.Mem S → K.Strong fS → Model.card S = D.lam0 → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_3_sem_perm_swap.lean}{AEC/Section10/infra\_10\_3\_sem\_perm\_swap.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Product clause (perm): products are permutation invariant}{Product clause (perm): products are permutation invariant}}\label{lean:AEC.Section10.infra_10_3_sem_perm}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

This module establishes the following: product clause (perm): products are permutation invariant.

\textbf{Theorem} (\texttt{infra\_10\_3\_sem\_perm}). Under the hypotheses displayed in its signature, \texttt{∀ (M : Model K.τ) (f : Language.Embedding K.τ D.M0.carrier M.carrier) (xs ys : List M.carrier), xs.Perm ys → D.SemProduct M f xs → D.SemProduct M f ys}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_3_sem_perm.lean}{AEC/Section10/infra\_10\_3\_sem\_perm.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Product clause (step): a realization of p₀ outside a size-λ₀ section extends a product there}{Product clause (step): a realization of p0 outside a size-lambda0 section extends a product there}}\label{lean:AEC.Section10.infra_10_3_sem_step}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

This module establishes the following: product clause (step): a realization of p₀ outside a size-λ₀ section extends a product there.

\textbf{Theorem} (\texttt{infra\_10\_3\_sem\_step}). Under the hypotheses displayed in its signature, \texttt{∀ (N N' : Model K.τ) (f : Language.Embedding K.τ D.M0.carrier N.carrier) (g : Language.Embedding K.τ N.carrier N'.carrier) (xs : List N.carrier) (x : N'.carrier), K.Mem …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_3_sem_step.lean}{AEC/Section10/infra\_10\_3\_sem\_step.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Product clause (sublist): a sublist of a product is a product (coordinate projection)}{Product clause (sublist): a sublist of a product is a product (coordinate projection)}}\label{lean:AEC.Section10.infra_10_3_sem_sublist}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

This module establishes the following: product clause (sublist): a sublist of a product is a product (coordinate projection).

\textbf{Theorem} (\texttt{infra\_10\_3\_sem\_sublist}). Under the hypotheses displayed in its signature, \texttt{∀ (M : Model K.τ) (f : Language.Embedding K.τ D.M0.carrier M.carrier) (xs ys : List M.carrier), xs.Sublist ys → D.SemProduct M f ys → D.SemProduct M f xs}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_3_sem_sublist.lean}{AEC/Section10/infra\_10\_3\_sem\_sublist.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Product clause (tower): a product xs ++ [x] in a size-λ₀ section is realized with x outside a size-λ₀ model …}{Product clause (tower): a product xs ++ [x] in a size-lambda0 section is realized with x outside a size-lambda0 model ...}}\label{lean:AEC.Section10.infra_10_3_sem_tower}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.PointSet} (sections/10-geometry.tex, lines 99--105).}\par\smallskip

This module establishes the following: product clause (tower): a product xs ++ [x] in a size-λ₀ section is realized with x outside a size-λ₀ model holding M₀ and xs, inside an amalgam of size λ₀.

\textbf{Theorem} (\texttt{infra\_10\_3\_sem\_tower}). Under the hypotheses displayed in its signature, \texttt{∀ (N : Model K.τ) (f : Language.Embedding K.τ D.M0.carrier N.carrier) (xs : List N.carrier) (x : N.carrier), K.Mem N → K.Strong f → Model.card N = D.lam0 → D.SemProduct …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_3_sem_tower.lean}{AEC/Section10/infra\_10\_3\_sem\_tower.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 108--113}
These definitions do not depend on the section.  Two sections lie in
a third section of size $\lambda_0$, by the L\"owenheim--Skolem axiom
and coherence.  The embeddings into that section preserve their types
over $M_0$.  Products are permutation invariant, so independence is a
property of the underlying finite set.  Strong embeddings over $M_0$
preserve and reflect both membership in $P$ and finite independence.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 115--121}
We give a precise meaning to the containment test used in constructing
closure.  Fix a finite configuration $F\cup\{x\}\subseteq P(M)$ and
a size-$\lambda_0$ section $N$ containing it and $M_0$.  Say that $F$
\emph{forces} $x$ if, whenever $f:N\to W$ is a strong embedding fixing
$M_0$, with $W$ of size $\lambda_0$, and
$M_0\leq_\K D\leq_\K W$ has size $\lambda_0$ and contains $f[F]$,
one has $f(x)\in D$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 121--123}
Thus the test permits a common extension of the
finite configuration and the proposed model; it does not presume that
intersections of strong models are strong models.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 125--129}
The test is invariant under the type of the entire finite
configuration over $M_0$.  Indeed, an identification of two copies of
that type is witnessed in an amalgam.  Any further configuration
witnessing failure of forced containment can be amalgamated with that
identification over the first witness model.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 129--132}
Its avoiding submodel
and the omitted point remain disjoint at that point because the maps
are injective.  This transports the failure to the second copy.  The
reverse transport is identical with the copies interchanged.
\end{sourcequote}

\subsubsection{\texorpdfstring{Assembly of the proof of result 10.4}{Assembly of the proof of result 10.4}}\label{lean:AEC.Section10.infra_10_4_remaining}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 136--138 --- Lemma 10.4}
\textbf{Lemma 10.4} (The containment test).\enspace For a finite independent set $S\subseteq P(M)$ and $x\in P(M)$,
$S$ fails to force $x$ if and only if $S\cup\{x\}$ is independent
with $x\notin S$.
\end{sourcequote}

The containment test is failure of independent extension, in both directions.

\textbf{Theorem} (\texttt{infra\_10\_4\_remaining}). Under the hypotheses displayed in its signature, \texttt{¬ Forces D M incl \{y | y ∈ xs\} x ↔ IndependentlyExtends (pointIndep D M incl) x \{y | y ∈ xs\}}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_4_remaining.lean}{AEC/Section10/infra\_10\_4\_remaining.lean}}\par\smallskip

\subsubsection{\texorpdfstring{If \texttt{S ∪ \{x\}} is independent, Theorem 7.9 and Proposition 7.5 supply an all-dominated model over \texttt{M₀ + S} that …}{If S x is independent, Theorem 7.9 and Proposition 7.5 supply an all-dominated model over M0 + S that ...}}\label{lean:AEC.Section10.infra_10_4_indep_to_omit}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 142--147 --- proof of Lemma 10.4}
\emph{Proof.}\enspace First suppose that a coupling contains a model $D$ over $M_0$ and $S$
but omits $x$.  The type of $x$ over $D$ is a nonalgebraic extension of
$p_0$.  By Proposition~10.2 it is the free lift of
$p_0$.  Restricting its parameters to $S$ shows, by
Proposition~6.12, that $x$ has product type with $S$ over
$M_0$.
\end{sourcequote}

For a finite independent set S ⊆ P(M) and x ∈ P(M), S fails to force x if and only if S ∪ \{x\} is independent with x ∉ S. First suppose that a coupling contains a model D over M₀ and S but omits x.

\textbf{Theorem} (\texttt{infra\_10\_4\_indep\_to\_omit}). If \texttt{S ∪ \{x\}} is independent, Theorem 7.9 and Proposition 7.5 supply an all-dominated model over \texttt{M₀ + S} that retains \texttt{S} and omits \texttt{x} (Lemma 10.1).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_4_indep_to_omit.lean}{AEC/Section10/infra\_10\_4\_indep\_to\_omit.lean}}\par\smallskip

\subsubsection{\texorpdfstring{If \texttt{S} does not force \texttt{x}, the type of \texttt{x} over a model containing \texttt{S} is the free lift of \texttt{p₀} (Proposition …}{If S does not force x, the type of x over a model containing S is the free lift of p0 (Proposition ...}}\label{lean:AEC.Section10.infra_10_4_omit_to_indep}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_4_indep_to_omit} (sections/10-geometry.tex, lines 142--147).}\par\smallskip

Lemma 10.4, left to right: a coupling that omits \texttt{x} yields an independent extension.

\textbf{Definition} (\texttt{preimageList}). A construction producing a term of \texttt{(l : List β) → (∀ a ∈ l, ∃ c, g c = a) → List α}.

\textbf{Theorem} (\texttt{preimageList\_map}). Under the hypotheses displayed in its signature, \texttt{(preimageList g l h).map g = l}.

\textbf{Theorem} (\texttt{infra\_10\_4\_omit\_to\_indep}). If \texttt{S} does not force \texttt{x}, the type of \texttt{x} over a model containing \texttt{S} is the free lift of \texttt{p₀} (Proposition 10.2), hence \texttt{x} has product type with \texttt{S} over \texttt{M₀} (Proposition 6.12).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_4_omit_to_indep.lean}{AEC/Section10/infra\_10\_4\_omit\_to\_indep.lean}}\par\smallskip

\subsubsection{\texorpdfstring{4 pair product}{4 pair product}}\label{lean:AEC.Section10.infra_10_4_pair_product}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_4_indep_to_omit} (sections/10-geometry.tex, lines 142--147).}\par\smallskip

containing \texttt{M₀}, \texttt{S} and \texttt{x}, the list \texttt{S, x} is a product of copies of \texttt{p₀}.

\textbf{Definition} (\texttt{pullBack}). A construction producing a term of \texttt{(l : List β) → (∀ a ∈ l, ∃ c, g c = a) → List α}.

\textbf{Theorem} (\texttt{pullBack\_map}). Under the hypotheses displayed in its signature, \texttt{(pullBack g l h).map g = l}.

\textbf{Theorem} (\texttt{mem\_of\_map\_inj}). Under the hypotheses displayed in its signature, \texttt{a ∈ l ↔ g a ∈ l.map g}.

\textbf{Theorem} (\texttt{infra\_10\_4\_pair\_product}). Under the hypotheses displayed in its signature, \texttt{∃ ys : List N.carrier, ys.map g = xs ∧ D.productCopies N f0 (ys ++ [b])}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_4_pair_product.lean}{AEC/Section10/infra\_10\_4\_pair\_product.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 149--153 --- proof of Lemma 10.4}
Conversely suppose that $S,x$ has product type.  Use
Theorem~7.9 to obtain a model all-dominated over
$M_0+S$, and amalgamate it with the actual finite configuration,
identifying the copy of $S$.  The domination conclusion of
Proposition~7.5 makes $x$ free over this model from $M_0$.
\end{sourcequote}

\subsubsection{\texorpdfstring{4 section}{4 section}}\label{lean:AEC.Section10.infra_10_4_section}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 154--157 --- proof of Lemma 10.4}
It is outside the model by Lemma~10.1.  The same
amalgamation can retain any further specified finite entries of the
original configuration.  This is a coupling witnessing that $S$ does
not force $x$.
\end{sourcequote}

strong section \texttt{N} of size \texttt{λ₀} containing \texttt{M₀} (\texttt{λ₀} is a sufficiently closed level, Proposition 10.2, so \texttt{LS(K) ≤ λ₀}).

\textbf{Theorem} (\texttt{infra\_10\_4\_section}). Under the hypotheses displayed in its signature, \texttt{∃ (N : Model K.τ) (g : Language.Embedding K.τ N.carrier M.carrier) (f0 : Language.Embedding K.τ D.M0.carrier N.carrier) (b : N.carrier), K.Mem N ∧ K.Strong g ∧ K.Strong …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_4_section.lean}{AEC/Section10/infra\_10\_4\_section.lean}}\par\smallskip

\subsubsection{\texorpdfstring{5 card}{5 card}}\label{lean:AEC.Section10.infra_10_5_card}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 162--165 --- Theorem 10.5}
\textbf{Theorem 10.5} (The geometry of the minimal type).\enspace On $P(M)$, for every $M_0\leq_\K M$ of size at least $\lambda_0$,
the preceding finite independence is the independence relation of a
finitary pregeometry.  Its closure, denoted by $\cl_M$, has the
following properties.
\end{sourcequote}

Theorem 10.5(3): finite closure has size at most \texttt{λ₀}, and infinite closure is bounded by \texttt{|F| + λ₀}. A finite set of points sits in one strong section of size \texttt{λ₀}, and every point of its closure is forced into that section.

\textbf{Theorem} (\texttt{infra\_10\_5\_card}). Under the hypotheses displayed in its signature, \texttt{let P}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_5_card.lean}{AEC/Section10/infra\_10\_5\_card.lean}}\par\smallskip

\subsubsection{\texorpdfstring{5 pregeom}{5 pregeom}}\label{lean:AEC.Section10.infra_10_5_pregeom}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_5_card} (sections/10-geometry.tex, lines 162--165).}\par\smallskip

On P(M), for every M₀ ≤\_K M of size at least λ₀, the preceding finite independence is the independence relation of a finitary pregeometry.

Monotonicity is proved here. Extensivity, idempotence, and exchange are separate tips.

\textbf{Theorem} (\texttt{infra\_10\_5\_pregeom\_mono}). Under the hypotheses displayed in its signature, \texttt{∀ F G : Set M.carrier, F ⊆ G → pointClosure D M incl F ⊆ pointClosure D M incl G}.

\textbf{Theorem} (\texttt{infra\_10\_5\_pregeom}). Under the hypotheses displayed in its signature, \texttt{let P}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_5_pregeom.lean}{AEC/Section10/infra\_10\_5\_pregeom.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 10.5}{Assembly of the proof of result 10.5}}\label{lean:AEC.Section10.infra_10_5_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_5_card} (sections/10-geometry.tex, lines 162--165).}\par\smallskip

Assemble the pregeometry, the forcing characterization, preservation, and the closure bounds.

\textbf{Theorem} (\texttt{infra\_10\_5\_remaining}). Under the hypotheses displayed in its signature, \texttt{let P}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_5_remaining.lean}{AEC/Section10/infra\_10\_5\_remaining.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 167--170 --- Theorem 10.5}
(1)\enspace For finite $F\subseteq P(M)$ and any maximal independent
      $S\subseteq F$, the set $\cl_M(F)$ consists exactly of those
      points that do not independently extend $S$.  Equivalently,
      $\cl_M(F)$ is the set of points forced by $F$.
\end{sourcequote}

\subsubsection{\texorpdfstring{5 pres}{5 pres}}\label{lean:AEC.Section10.infra_10_5_pres}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 171--173 --- Theorem 10.5}
(2)\enspace Strong embeddings over $M_0$ preserve and reflect finite
      closure.  If $M_0\leq_\K A\leq_\K M$, then
      $P(A)$ is relatively closed in $P(M)$.
\end{sourcequote}

Strong embeddings over \texttt{M₀} preserve and reflect finite closure, because they preserve and reflect finite independence.

\textbf{Definition} (\texttt{pullList}). A construction producing a term of \texttt{(l : List β) → (∀ a ∈ l, ∃ c, g c = a) → List α}.

\textbf{Theorem} (\texttt{pullList\_map}). Under the hypotheses displayed in its signature, \texttt{(pullList g l h).map g = l}.

\textbf{Theorem} (\texttt{realizes\_of\_point}). Under the hypotheses displayed in its signature, \texttt{D.realizes M incl x}.

\textbf{Theorem} (\texttt{point\_of\_image}). Under the hypotheses displayed in its signature, \texttt{InPointSet D M incl a}.

\textbf{Theorem} (\texttt{indep\_reflect}). Under the hypotheses displayed in its signature, \texttt{FiniteIndependent D M incl F}.

\textbf{Theorem} (\texttt{point\_image}). Under the hypotheses displayed in its signature, \texttt{InPointSet D M' incl' (f a)}.

\textbf{Theorem} (\texttt{pointIndep\_map\_iff}). Under the hypotheses displayed in its signature, \texttt{pointIndep D M incl S ↔ pointIndep D M' incl' (f '' S)}.

\textbf{Theorem} (\texttt{inclosure\_reflect}). Under the hypotheses displayed in its signature, \texttt{InClosure indepA F x}.

\textbf{Theorem} (\texttt{infra\_10\_5\_pres}). Under the hypotheses displayed in its signature, \texttt{∀ (M' : Model K.τ) (incl' : Language.Embedding K.τ D.M0.carrier M'.carrier) (f : Language.Embedding K.τ M.carrier M'.carrier), K.Mem M' → K.Strong incl' → K.Strong f → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_5_pres.lean}{AEC/Section10/infra\_10\_5\_pres.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The point geometry as a matroid (Theorem 10.5)}{The point geometry as a matroid (Theorem 10.5)}}\label{lean:AEC.Section10.PointMatroid}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_5_pres} (sections/10-geometry.tex, lines 171--173).}\par\smallskip

Theorem 10.5 : "On P(M), for every M₀ ≤\_K M of size at least λ₀, the preceding finite independence is the independence relation of a finitary pregeometry." This file packages that pregeometry as a finitary \texttt{Matroid} (independent sets: sets of points whose finite subsets are finitely independent, Definition 10.3), so that the basis calculus used later (Lemma 11.4 "choose any basis B\_s of P(X\_s) over D\_s(X). Then the B\_s form a witnessing partition", Lemma 14.2 "Complete them by a relative basis at its top", "relative rank is invariant") can use Mathlib's matroid theory. Also: independence and closure along strong embeddings over \texttt{M₀} .

\textbf{Theorem} (\texttt{pointClosureOf\_pointIndep}). \texttt{PointClosureOf} of finite independence is the point closure of Definition 10.3.

\textbf{Definition} (\texttt{PointIndepSet}). Sets of points all of whose finite subsets are finitely independent.

\textbf{Theorem} (\texttt{pointIndep\_empty}). Under the hypotheses displayed in its signature, \texttt{pointIndep D M incl ∅}.

\textbf{Theorem} (\texttt{pointIndep\_finite}). Under the hypotheses displayed in its signature, \texttt{S.Finite}.

\textbf{Theorem} (\texttt{infra\_pm\_indep\_insert}). \textbf{Exchange for one new point} (, Theorem 10.5(1)). Over a finite independent set, adding a point outside it keeps independence exactly when the point is not in the closure.

\textbf{Theorem} (\texttt{pm\_steinitz}). \textbf{Steinitz exchange} in the point pregeometry: a finite independent set inside the closure of a finite independent set \texttt{I} has at most \texttt{|I|} elements.

\textbf{Theorem} (\texttt{infra\_pm\_augment}). \textbf{Augmentation} (Steinitz exchange in the pregeometry of Theorem 10.5).

\textbf{Definition} (\texttt{pointMatroid}). The point geometry of \texttt{M} as a finitary matroid on the point set (Theorem 10.5).

\textbf{Theorem} (\texttt{pointMatroid\_indep\_iff}). Under the hypotheses displayed in its signature, \texttt{(pointMatroid K D hD M incl hM hstrong hcard hls0).Indep I ↔ PointIndepSet D M incl I}.

\textbf{Theorem} (\texttt{pointMatroid\_E}). Under the hypotheses displayed in its signature, \texttt{(pointMatroid K D hD M incl hM hstrong hcard hls0).E = \{x | InPointSet D M incl x\}}.

\textbf{Instance} (\texttt{pointMatroid\_finitary}). The canonical instance \texttt{(pointMatroid K D hD M incl hM hstrong hcard hls0).Finitary}.

\textbf{Theorem} (\texttt{infra\_pm\_closure}). \textbf{The matroid closure is the point closure} (Theorem 10.5).

\textbf{Theorem} (\texttt{infra\_pm\_indep\_map}). \textbf{Strong embeddings over \texttt{M₀} preserve and reflect independence} .

\textbf{Theorem} (\texttt{infra\_pm\_closure\_map}). \textbf{Strong embeddings over \texttt{M₀} carry closures into closures} .

\textbf{Theorem} (\texttt{infra\_pm\_skew}). \textbf{Skew transfer} (matroid calculus behind Lemma 11.4): if \texttt{J ∪ W} is independent with \texttt{J}, \texttt{W} disjoint, any independent \texttt{B} spanned by \texttt{J} stays independent together with \texttt{W}.

\textbf{Theorem} (\texttt{pm\_cube\_closure}). Closures of the assembled pieces over a downward closed set of faces.

\textbf{Theorem} (\texttt{infra\_pm\_cube\_assemble}). Under the hypotheses displayed in its signature, \texttt{M.Indep (⋃ r ∈ Fs, B r) ∧ M.closure (⋃ r ∈ Fs, B r) = M.closure (⋃ r ∈ Fs, J r) ∧ ∀ r ∈ Fs, ∀ t ∈ Fs, r ≠ t → Disjoint (B r) (B t)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/PointMatroid.lean}{AEC/Section10/PointMatroid.lean}}\par\smallskip

\subsubsection{\texorpdfstring{5 rel closed}{5 rel closed}}\label{lean:AEC.Section10.infra_10_5_rel_closed}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_5_pres} (sections/10-geometry.tex, lines 171--173).}\par\smallskip

\texttt{P(A)} is relatively closed in \texttt{P(M)}: a point of \texttt{M} in the closure of the image of \texttt{P(A)} already lies in that image.

\textbf{Theorem} (\texttt{closure\_mono}). Under the hypotheses displayed in its signature, \texttt{pointClosure D M incl A ⊆ pointClosure D M incl B}.

\textbf{Theorem} (\texttt{closure\_iff\_forces}). Under the hypotheses displayed in its signature, \texttt{∀ G : Set M.carrier, G.Finite → G ⊆ \{z | InPointSet D M incl z\} → ∀ z, InPointSet D M incl z → (z ∈ pointClosure D M incl G ↔ Forces D M incl G z)}.

\textbf{Theorem} (\texttt{realizes\_of\_point}). Under the hypotheses displayed in its signature, \texttt{D.realizes M incl x}.

\textbf{Theorem} (\texttt{infra\_10\_5\_rel\_closed}). Under the hypotheses displayed in its signature, \texttt{∃ a, InPointSet D A fA a ∧ g a = x}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_5_rel_closed.lean}{AEC/Section10/infra\_10\_5\_rel\_closed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{5 maps}{5 maps}}\label{lean:AEC.Section10.infra_10_5_maps}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_5_pres} (sections/10-geometry.tex, lines 171--173).}\par\smallskip

Strong maps over M₀ preserve and reflect finite closure, and P(A) is relatively closed in P(M).

\textbf{Theorem} (\texttt{infra\_10\_5\_maps}). Under the hypotheses displayed in its signature, \texttt{let P}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_5_maps.lean}{AEC/Section10/infra\_10\_5\_maps.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 174--178 --- Theorem 10.5}
(3)\enspace For finite $F$, $|\cl_M(F)|\leq\lambda_0$.  For every infinite
      $F\subseteq P(M)$,
      \[
      |\cl_M(F)|\leq |F|+\lambda_0.
      \]
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 180--181 --- Theorem 10.5}
In particular bases exist, all bases have the same cardinality, and
each point of the span of a basis has finite basis support.
\end{sourcequote}

\subsubsection{\texorpdfstring{X\texttt{ independently extends }S\texttt{ when it lies outside }S\texttt{ and }S ∪ \{x\} is independent}{X independently extends S when it lies outside S and S x is independent}}\label{lean:AEC.Section10.GeomClosure}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 185--189 --- proof of Theorem 10.5}
\emph{Proof.}\enspace Choose a maximal independent subset $S$ of a finite $F$.  Every
$y\in F\setminus S$ fails to independently extend $S$, so
Lemma~10.4 says that every model containing $S$
in the actual configuration must contain all of $F$.  A point that
fails to independently extend $S$ is therefore forced by $F$.
\end{sourcequote}

\textbf{Definition} (\texttt{IndependentlyExtends}). \texttt{x} independently extends \texttt{S} when it lies outside \texttt{S} and \texttt{S ∪ \{x\}} is independent.

\textbf{Definition} (\texttt{MaximallyIndependent}). \texttt{S} is a maximal independent subset of \texttt{F}.

\textbf{Definition} (\texttt{InFiniteClosure}). For finite \texttt{F}, \texttt{x ∈ cl(F)} when \texttt{x} does not independently extend some maximal independent subset of \texttt{F}.

\textbf{Definition} (\texttt{InClosure}). Closure of an arbitrary set is the union of the closures of its finite subsets. A non-point lies in every bare closure: it cannot independently extend the empty set.

\textbf{Definition} (\texttt{PointClosureOf}). Closure computed inside the point set of \texttt{indep}. Membership \texttt{indep \{x\}} is the point predicate; the bare \texttt{InClosure} also contains every non-point.

\textbf{Theorem} (\texttt{InClosure.mono}). Under the hypotheses displayed in its signature, \texttt{InClosure indep B x}.

\textbf{Theorem} (\texttt{IndependentlyExtends.image}). Under the hypotheses displayed in its signature, \texttt{IndependentlyExtends indepA x S ↔ IndependentlyExtends indepB (f x) (f '' S)}.

\textbf{Theorem} (\texttt{MaximallyIndependent.image}). Under the hypotheses displayed in its signature, \texttt{MaximallyIndependent indepA F S ↔ MaximallyIndependent indepB (f '' F) (f '' S)}.

\textbf{Theorem} (\texttt{InFiniteClosure.image}). Under the hypotheses displayed in its signature, \texttt{InFiniteClosure indepB (f '' F) (f x)}.

\textbf{Theorem} (\texttt{InClosure.image}). Under the hypotheses displayed in its signature, \texttt{InClosure indepB (f '' A) (f x)}.

\textbf{Theorem} (\texttt{PointClosureOf.image}). Under the hypotheses displayed in its signature, \texttt{f x ∈ PointClosureOf indepB (f '' A)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/GeomClosure.lean}{AEC/Section10/GeomClosure.lean}}\par\smallskip

\subsubsection{\texorpdfstring{If \texttt{F} forces \texttt{x} and \texttt{S} is a nonempty maximal independent subset of \texttt{F}, then \texttt{x} does not independently …}{If F forces x and S is a nonempty maximal independent subset of F, then x does not independently ...}}\label{lean:AEC.Section10.infra_10_5_maximal_extend}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.GeomClosure} (sections/10-geometry.tex, lines 185--189).}\par\smallskip

Choose a maximal independent subset S of a finite F. Every y ∈ F \textbackslash{} S fails to independently extend S, so Lemma 10.4 says that every model containing S in the actual configuration must contain all of F. If x independently extends S, the avoiding dominated model from Lemma 10.4 can be adjoined while retaining F, x.

\textbf{Theorem} (\texttt{infra\_10\_5\_maximal\_extend}). If \texttt{F} forces \texttt{x} and \texttt{S} is a nonempty maximal independent subset of \texttt{F}, then \texttt{x} does not independently extend \texttt{S}. The omitting model of \texttt{S} supplied by Lemma 10.4 retains every point of \texttt{F} and still omits \texttt{x}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_5_maximal_extend.lean}{AEC/Section10/infra\_10\_5\_maximal\_extend.lean}}\par\smallskip

\subsubsection{\texorpdfstring{If x independently extends S, the avoiding dominated model from Lemma 10.4 can be adjoined while retaining F, …}{If x independently extends S, the avoiding dominated model from Lemma 10.4 can be adjoined while retaining F, ...}}\label{lean:AEC.Section10.infra_10_5_omit_union}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 190--194 --- proof of Theorem 10.5}
If $x$ independently extends $S$, the avoiding dominated model from
Lemma~10.4 can be adjoined while retaining
$F,x$.  It contains $F$ by the preceding observation and omits $x$.
Thus $F$ does not force $x$.  This proves the first assertion and its
independence of the choice of $S$.
\end{sourcequote}

Proof . Put \texttt{S}, the points \texttt{G} forced by \texttt{S}, and \texttt{x} in one section \texttt{N} of size \texttt{λ₀} (\texttt{infra\_10\_4\_section}); there \texttt{S, x} is a product (\texttt{infra\_10\_4\_pair\_product}). By the construction of the product \texttt{tp(S/M₀) ⊗ p₀} (\texttt{ProductAxioms.tower}, Proposition 6.12) some amalgam \texttt{W} of \texttt{N} contains a model \texttt{B ≥ M₀} of size \texttt{λ₀} with the copy of \texttt{S} but not the copy of \texttt{x} ("a coupling witnessing that S does not force x", 4024). \texttt{B} contains the copies of \texttt{G}, because \texttt{S} forces them ("It contains F by the preceding observation and omits x", 4040). So \texttt{G ∪ S} does not force \texttt{x}.

\textbf{Theorem} (\texttt{infra\_10\_5\_omit\_union}). Under the hypotheses displayed in its signature, \texttt{¬ Forces D M incl (G ∪ \{y | y ∈ xs\}) x}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_5_omit_union.lean}{AEC/Section10/infra\_10\_5\_omit\_union.lean}}\par\smallskip

\subsubsection{\texorpdfstring{5 pregeom ext}{5 pregeom ext}}\label{lean:AEC.Section10.infra_10_5_pregeom_ext}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 196--200 --- proof of Theorem 10.5}
Define closure on arbitrary subsets by taking the union of closures
of finite subsets.  Extensivity and monotonicity hold directly from
the containment test.  To verify idempotence on finite configurations,
suppose that finitely many $y_j$ are in $\cl_M(F)$ and that $x$
independently extends a maximal independent $S\subseteq F$.
\end{sourcequote}

Extensivity for \texttt{cl\_M}: every \texttt{F ⊆ P(M)} satisfies \texttt{F ⊆ cl\_M(F)}.

\textbf{Theorem} (\texttt{finiteIndependent\_singleton}). Under the hypotheses displayed in its signature, \texttt{FiniteIndependent D M incl [x]}.

\textbf{Theorem} (\texttt{infra\_10\_5\_pregeom\_ext}). Under the hypotheses displayed in its signature, \texttt{∀ F : Set M.carrier, F ⊆ \{x | InPointSet D M incl x\} → F ⊆ pointClosure D M incl F}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_5_pregeom_ext.lean}{AEC/Section10/infra\_10\_5\_pregeom\_ext.lean}}\par\smallskip

\subsubsection{\texorpdfstring{5 forced retained}{5 forced retained}}\label{lean:AEC.Section10.infra_10_5_forced_retained}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 200--205 --- proof of Theorem 10.5}
The
avoiding model over $S$ can be coupled with the whole finite
configuration $F,(y_j),x$.  It contains $F$ and every $y_j$, because
all these points are forced by $S$, and it omits $x$.  Hence the
$y_j$ cannot force $x$.  Finite character now yields idempotence for
all subsets.
\end{sourcequote}

If \texttt{x} independently extends a finite independent list \texttt{xs} and every point of a finite \texttt{G ⊆ P(M)} is forced by \texttt{xs}, the avoiding model of \texttt{xs} can be chosen to retain \texttt{G} and still omit \texttt{x}. Thus \texttt{G} does not force \texttt{x}.

\textbf{Theorem} (\texttt{forces\_mono}). Under the hypotheses displayed in its signature, \texttt{Forces D M incl G x}.

\textbf{Theorem} (\texttt{infra\_10\_5\_forced\_retained}). Under the hypotheses displayed in its signature, \texttt{¬ Forces D M incl G x}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_5_forced_retained.lean}{AEC/Section10/infra\_10\_5\_forced\_retained.lean}}\par\smallskip

\subsubsection{\texorpdfstring{5 indep subset}{5 indep subset}}\label{lean:AEC.Section10.infra_10_5_indep_subset}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 207--213 --- proof of Theorem 10.5}
For exchange, it suffices by finite character to take finite $F$ and
points $x,y$ with
\[
y\in\cl_M(F\cup\{x\})\setminus\cl_M(F).
\]
If $x\in\cl_M(F)$, idempotence would imply $y\in\cl_M(F)$, so
$x\notin\cl_M(F)$.  Let $S$ be a maximal independent subset of $F$.
\end{sourcequote}

A subset of an independent set of points is independent.

\textbf{Definition} (\texttt{pullList}). A construction producing a term of \texttt{(l : List β) → (∀ a ∈ l, ∃ c, g c = a) → List α}.

\textbf{Theorem} (\texttt{pullList\_map}). Under the hypotheses displayed in its signature, \texttt{(pullList g l h).map g = l}.

\textbf{Theorem} (\texttt{map\_filter\_pull}). Under the hypotheses displayed in its signature, \texttt{((pullList e l h).filter (fun b => p (e b))).map e = l.filter p}.

\textbf{Theorem} (\texttt{infra\_10\_5\_indep\_subset}). Under the hypotheses displayed in its signature, \texttt{pointIndep D M incl A}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_5_indep_subset.lean}{AEC/Section10/infra\_10\_5\_indep\_subset.lean}}\par\smallskip

\subsubsection{\texorpdfstring{5 pregeom exch}{5 pregeom exch}}\label{lean:AEC.Section10.infra_10_5_pregeom_exch}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_5_indep_subset} (sections/10-geometry.tex, lines 207--213).}\par\smallskip

Exchange for \texttt{cl\_M}: if \texttt{x ∈ cl\_M(F ∪ \{y\})} and \texttt{x ∉ cl\_M(F)}, then \texttt{y ∈ cl\_M(F ∪ \{x\})}.

\textbf{Theorem} (\texttt{closure\_mono}). Under the hypotheses displayed in its signature, \texttt{pointClosure D M incl A ⊆ pointClosure D M incl B}.

\textbf{Theorem} (\texttt{mem\_closure}). Under the hypotheses displayed in its signature, \texttt{InPointSet D M incl z ∧ InClosure (pointIndep D M incl) A z}.

\textbf{Theorem} (\texttt{in\_closure\_of\_finite}). Under the hypotheses displayed in its signature, \texttt{z ∈ pointClosure D M incl A}.

\textbf{Theorem} (\texttt{infra\_10\_5\_pregeom\_exch}). Under the hypotheses displayed in its signature, \texttt{∀ (F : Set M.carrier) (x y : M.carrier), F ⊆ \{z | InPointSet D M incl z\} → x ∈ pointClosure D M incl (insert y F) → x ∉ pointClosure D M incl F → y ∈ pointClosure D M …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_5_pregeom_exch.lean}{AEC/Section10/infra\_10\_5\_pregeom\_exch.lean}}\par\smallskip

\subsubsection{\texorpdfstring{5 pregeom idem}{5 pregeom idem}}\label{lean:AEC.Section10.infra_10_5_pregeom_idem}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_5_indep_subset} (sections/10-geometry.tex, lines 207--213).}\par\smallskip

Idempotence for \texttt{cl\_M}: \texttt{cl\_M(cl\_M(F)) ⊆ cl\_M(F)} whenever \texttt{F ⊆ P(M)}.

\textbf{Theorem} (\texttt{closure\_mono}). Under the hypotheses displayed in its signature, \texttt{pointClosure D M incl A ⊆ pointClosure D M incl B}.

\textbf{Theorem} (\texttt{forces\_mono}). Under the hypotheses displayed in its signature, \texttt{Forces D M incl G x}.

\textbf{Theorem} (\texttt{closure\_iff\_forces}). Under the hypotheses displayed in its signature, \texttt{∀ F : Set M.carrier, F.Finite → F ⊆ \{x | InPointSet D M incl x\} → ∀ x, x ∈ \{x | InPointSet D M incl x\} → (x ∈ pointClosure D M incl F ↔ Forces D M incl F x)}.

\textbf{Theorem} (\texttt{point\_extends\_empty}). Under the hypotheses displayed in its signature, \texttt{IndependentlyExtends (pointIndep D M incl) x (∅ : Set M.carrier)}.

\textbf{Theorem} (\texttt{point\_not\_closure\_empty}). Under the hypotheses displayed in its signature, \texttt{x ∉ pointClosure D M incl (∅ : Set M.carrier)}.

\textbf{Theorem} (\texttt{infra\_10\_5\_pregeom\_idem}). Under the hypotheses displayed in its signature, \texttt{∀ F : Set M.carrier, F ⊆ \{x | InPointSet D M incl x\} → pointClosure D M incl (pointClosure D M incl F) ⊆ pointClosure D M incl F}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_5_pregeom_idem.lean}{AEC/Section10/infra\_10\_5\_pregeom\_idem.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 214--219 --- proof of Theorem 10.5}
Then $S,x$ and $S,y$ are independent.  Since every member of $F$ is
already forced by $S$, the set $S\cup\{x\}$ is maximal independent
in $F\cup\{x\}$.  The displayed membership says that $S,x,y$ is
dependent.  Permutation invariance of products makes $S,y,x$
dependent as well.  Applying the first assertion with $S\cup\{y\}$
gives $x\in\cl_M(F\cup\{y\})$.  This is exchange.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 221--225 --- proof of Theorem 10.5}
Preservation and reflection follow from the invariant finite-type
definition and the containment test.  For relative closedness, take
finite $F\subseteq P(A)$ and $x\in\cl_M(F)$.  Choose
$D\leq_\K A$ of size $\lambda_0$ containing $M_0\cup F$, and then
choose a section of $M$ containing $D\cup\{x\}$.
\end{sourcequote}

\subsubsection{\texorpdfstring{5 exch finite}{5 exch finite}}\label{lean:AEC.Section10.infra_10_5_exch_finite}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 225--229 --- proof of Theorem 10.5}
Forced containment
gives $x\in D\subseteq A$.  The finite closure of $F$ lies in this
same $D$, proving the finite cardinal bound.  There are $|F|$ finite
subsets of an infinite $F$, so finite character proves the displayed
bound.
\end{sourcequote}

Exchange for a finite set of points: if \texttt{x} lies in the closure of \texttt{F ∪ \{y\}} but not of \texttt{F}, then \texttt{y} lies in the closure of \texttt{F ∪ \{x\}}.

\textbf{Theorem} (\texttt{closure\_mono}). Under the hypotheses displayed in its signature, \texttt{pointClosure D M incl A ⊆ pointClosure D M incl B}.

\textbf{Theorem} (\texttt{in\_closure\_of\_finite}). Under the hypotheses displayed in its signature, \texttt{z ∈ pointClosure D M incl A}.

\textbf{Theorem} (\texttt{closure\_iff\_forces}). Under the hypotheses displayed in its signature, \texttt{∀ G : Set M.carrier, G.Finite → G ⊆ \{z | InPointSet D M incl z\} → ∀ z, InPointSet D M incl z → (z ∈ pointClosure D M incl G ↔ Forces D M incl G z)}.

\textbf{Theorem} (\texttt{infra\_10\_5\_exch\_finite}). Under the hypotheses displayed in its signature, \texttt{y ∈ pointClosure D M incl (insert x F)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_5_exch_finite.lean}{AEC/Section10/infra\_10\_5\_exch\_finite.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A point of \texttt{P(M)} lies outside the image of \texttt{M₀}, so the empty set does not force it}{A point of P(M) lies outside the image of M0, so the empty set does not force it}}\label{lean:AEC.Section10.infra_10_5_forces}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 231--235 --- proof of Theorem 10.5}
For completeness, a maximal independent subset of a set can be
constructed by well-ordering it and retaining a point precisely when
it is outside the span of the points retained earlier.  Finite
character makes the resulting set independent, and maximality makes
it spanning.
\end{sourcequote}

Theorem 10.5(1): finite closure is the set of points forced by \texttt{F}. The nonempty maximal-extension case is \texttt{infra\_10\_5\_maximal\_extend}.

\textbf{Theorem} (\texttt{forces\_mono}). Under the hypotheses displayed in its signature, \texttt{Forces D M incl G x}.

\textbf{Theorem} (\texttt{finiteIndependent\_nil}). Under the hypotheses displayed in its signature, \texttt{FiniteIndependent D M incl []}.

\textbf{Theorem} (\texttt{finiteIndependent\_singleton}). Under the hypotheses displayed in its signature, \texttt{FiniteIndependent D M incl [x]}.

\textbf{Theorem} (\texttt{not\_forces\_empty}). A point of \texttt{P(M)} lies outside the image of \texttt{M₀}, so the empty set does not force it.

\textbf{Theorem} (\texttt{pointIndep\_empty}). Under the hypotheses displayed in its signature, \texttt{pointIndep D M incl (∅ : Set M.carrier)}.

\textbf{Theorem} (\texttt{exists\_maximal\_independent}). A finite set has an inclusion-maximal \texttt{pointIndep} subset.

\textbf{Theorem} (\texttt{infra\_10\_5\_forces}). Under the hypotheses displayed in its signature, \texttt{let P}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_5_forces.lean}{AEC/Section10/infra\_10\_5\_forces.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 235--240 --- proof of Theorem 10.5}
If an independent set is spanned by a finite set of
$n$ points, it has at most $n$ points: successively insert its points
into a spanning list, using exchange to remove one of the original
points whenever a new independent point is inserted.  After $n$
insertions no further independent point is in the span.  This also
proves equality of finite basis sizes.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 242--246 --- proof of Theorem 10.5}
For infinite bases $H,J$ of the same closed set, choose for each
$j\in J$ a finite support $S_j\subseteq H$.  Then
$\cl(J)\subseteq\cl(\bigcup_{j\in J}S_j)$.  Independence of $H$
implies $H\subseteq\bigcup_{j\in J}S_j$, because a member of $H$
cannot belong to the span of the other members.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 246--251 --- proof of Theorem 10.5}
Hence
$|H|\leq|J|$; interchanging the bases gives the reverse inequality.
The finite argument excludes the possibility of one basis finite
and the other infinite.  Finally, for a closed $C$, the operator
$U\mapsto\cl(C\cup U)\setminus C$ on $P(M)\setminus C$ satisfies
the same closure and exchange axioms.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 251--254 --- proof of Theorem 10.5}
Finite character follows by
discarding all but the finitely many entries of $U$ in a dependence
witness.  Applying the preceding constructions to this operator
gives relative bases and their finite supports.
\end{sourcequote}

\subsection{\texorpdfstring{Pointed levels and change of base}{Pointed levels and change of base}}\label{sub:10.2}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 259--264}
Choose an enumeration $\bar m_0$ of $M_0$ and place it as a strong
model in a sufficiently large well-ordered presentation of $\K$.
Such a placement exists by the order construction and categoricity at
$\lambda_0$.  Fix the stabilized diagram $\Delta$ of this entire
enumeration.  The initial supporting positions of this placement will
be held fixed in later order presentations.
\end{sourcequote}

\subsubsection{\texorpdfstring{The fixed diagram ∆ of the enumeration of \texttt{M₀}}{The fixed diagram Delta of the enumeration of M0}}\label{lean:AEC.Section10.FixedDiagram}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 268--273 --- Proposition 10.6}
\textbf{Proposition 10.6} (Pointed working levels).\enspace At all sufficiently closed levels $\mu$ above the bounds for
$|\bar m_0|=\lambda_0$, models with a distinguished strong copy of
$M_0$ whose enumeration has diagram $\Delta$ form a categorical
working scheme.  Arrows preserve the indicated copy pointwise.
For a pointed model $B$ at such a level, $p_0$ has a unique
nonalgebraic extension $p^B$ over $B$; it is its free lift.
\end{sourcequote}

A placement is an order presentation \texttt{E} with an initial order \texttt{J₀} and a strong copy of \texttt{M₀} in \texttt{E(J₀)}; it is placed in the large presentation \texttt{E(J₀ + λ)}, \texttt{λ} the well-order of the stable-diagram threshold \texttt{t(|M₀| + ℵ₀)} for lists of the size of the enumeration ("sufficiently large"). The fixed diagram ∆ is the stable diagram (\texttt{StableDiagram.SameD} of Proposition 4.2) of the enumeration in one fixed placement, chosen once by \texttt{Classical.choice} ("Fix the stabilized diagram ∆"). A model \texttt{M} with a copy \texttt{c} of \texttt{M₀} has diagram ∆ when the list \texttt{c} has, in \texttt{M}, the stable diagram of the fixed placement. This replaces, for geometric systems, the legacy copy invariant \texttt{MinimalData.Delta}, which Proposition 10.2 constructs as \texttt{True} and which therefore did not express the fixed diagram.

\textbf{Definition} (\texttt{fdLexInl}). The left summand of a lexicographic sum as an order embedding.

\textbf{Definition} (\texttt{fdLexInr}). The right summand of a lexicographic sum as an order embedding.

\textbf{Definition} (\texttt{fdLexMapRight}). An order embedding of the right summand of a lexicographic sum, the identity on the left.

\textbf{Instance} (\texttt{fdLexSum\_nonempty\_left}). The canonical instance \texttt{Nonempty (α ⊕ₗ β)}.

\textbf{Structure} (\texttt{MinimalData.Placement}). \textasteriskcentered{}\textasteriskcentered{}A placement of the enumeration of \texttt{M₀ the source E}, an initial order \texttt{J₀} and a strong copy of \texttt{M₀} in \texttt{E(J₀)}.

\textbf{Definition} (\texttt{MinimalData.diagramBound}). The stable-diagram threshold for lists of the size of the enumeration of \texttt{M₀} ("a sufficiently large well-ordered presentation", ).

\textbf{Definition} (\texttt{bigOrder}). The large order \texttt{J₀ + λ} of the placement.

\textbf{Definition} (\texttt{host}). The large presentation \texttt{E(J₀ + λ)} in which the enumeration is placed.

\textbf{Definition} (\texttt{place}). The placed enumeration of \texttt{M₀} in the large presentation.

\textbf{Theorem} (\texttt{host\_mem}). The large presentation of a placement is in \texttt{K}.

\textbf{Theorem} (\texttt{host\_card}). The large presentation of a placement is above the stable-diagram threshold.

\textbf{Definition} (\texttt{MinimalData.HasDiagram}). \textbf{The enumeration has diagram ∆} : the list \texttt{c} of \texttt{M₀} in \texttt{M} has the stable diagram of the enumeration in the fixed placement.

\textbf{Theorem} (\texttt{HasDiagram.mem}). A model whose enumeration has diagram ∆ is in \texttt{K}.

\textbf{Theorem} (\texttt{HasDiagram.card}). A model whose enumeration has diagram ∆ is above the stable-diagram threshold.

\textbf{Theorem} (\texttt{HasDiagram\_strong}). Strong maps preserve the fixed diagram .

\textbf{Theorem} (\texttt{HasDiagram.of\_strong\_eq}). A strong map carrying one copy to another carries the fixed diagram.

\textbf{Theorem} (\texttt{HasDiagram\_reflect}). The fixed diagram restricts to a strong submodel above the threshold containing the copy.

\textbf{Theorem} (\texttt{HasDiagram.sameD}). Two enumerations with the fixed diagram have the same stable diagram.

\textbf{Theorem} (\texttt{Placement.fixed\_hasDiagram}). The fixed placement itself has the fixed diagram.

\textbf{Theorem} (\texttt{Placement.hasDiagram\_extend}). A presentation extending the placement after its initial order has the fixed diagram, once the placement has it: the large presentation and \texttt{E(I)} embed into a common presentation over \texttt{J₀} ("The initial supporting positions of this placement will be held fixed in later order presentations", ).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/FixedDiagram.lean}{AEC/Section10/FixedDiagram.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A model with a distinguished strong copy of \texttt{M₀} and the legacy \texttt{D.Delta} invariant}{A model with a distinguished strong copy of M0 and the legacy D.Delta invariant}}\label{lean:AEC.Section10.PointedModel}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.FixedDiagram} (sections/10-geometry.tex, lines 268--273).}\par\smallskip

\textbf{Structure} (\texttt{PointedModel}). A model with a distinguished strong copy of \texttt{M₀} and the legacy \texttt{D.Delta} invariant. Membership in Proposition 10.6's fixed-diagram scheme additionally requires \texttt{PointedCopies.RealizesDiagram}, defined in \texttt{ResultsSupport}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/PointedModel.lean}{AEC/Section10/PointedModel.lean}}\par\smallskip

\subsubsection{\texorpdfstring{At all sufficiently closed levels µ above the bounds for $|m̄_{0} | = λ_{0},$ models with a distinguished …}{At all sufficiently closed levels mu above the bounds for |m\_0 | = lambda\_0, models with a distinguished ...}}\label{lean:AEC.Section10.infra_10_6_scheme}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.FixedDiagram} (sections/10-geometry.tex, lines 268--273).}\par\smallskip

This module establishes the following: At all sufficiently closed levels µ above the bounds for $|m̄_{0} | = λ_{0},$ models with a distinguished strong copy of $M_{0}$ whose enumeration has diagram ∆ form a categorical working scheme.

\textbf{Theorem} (\texttt{lamClosedLevel\_eligible}). The sufficiently closed single-model levels retain Convention 5.3.

\textbf{Theorem} (\texttt{named\_copy\_exists}). Under the hypotheses displayed in its signature, \texttt{∃ c : Language.Embedding K.τ D.M0.carrier X.base.model.carrier, K.Strong c ∧ ∀ a, c a = (X.names a).2}.

\textbf{Theorem} (\texttt{infra\_10\_6\_scheme}). Under the hypotheses displayed in its signature, \texttt{∃ W : WorkingScheme K oneVertexShape.\{u\}, IsWorkingPackage W ∧ (∀ μ ∈ W.eligible, D.lam0 < μ) ∧ (∀ μ (hμ : μ ∈ W.eligible), Nonempty (W.Object μ hμ)) ∧ -- Convention 5.3 …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_6_scheme.lean}{AEC/Section10/infra\_10\_6\_scheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For a pointed model B at such a level, $p_{0}$ has a unique nonalgebraic extension $p^{B}$ over B}{For a pointed model B at such a level, p\_0 has a unique nonalgebraic extension p\textasciicircum{}B over B}}\label{lean:AEC.Section10.infra_10_6_unique_amalg}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.FixedDiagram} (sections/10-geometry.tex, lines 268--273).}\par\smallskip

- note: model-level form of the uniqueness clause : two nonalgebraic realizations of p₀ over B in extensions at B's level are identified in a strong amalgam over B. Extensions at B's level per  ('A type over an object at a smaller eligible level is computed in a section of that level'); no amalgamation above closed levels is assumed .

\textbf{Theorem} (\texttt{infra\_10\_6\_unique\_amalg}). Strong maps retain this diagram, so \texttt{B}, \texttt{N1}, \texttt{N2} are copy-isomorphic to objects (\texttt{IsPointedScheme}), and \texttt{infra\_10\_6\_pB\_testing} identifies the two tuples.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_6_unique_amalg.lean}{AEC/Section10/infra\_10\_6\_unique\_amalg.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 10.6}{Assembly of the proof of result 10.6}}\label{lean:AEC.Section10.infra_10_6_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.FixedDiagram} (sections/10-geometry.tex, lines 268--273).}\par\smallskip

The pointed working scheme, then the free-lift family \texttt{pᴮ} on that scheme.

\textbf{Theorem} (\texttt{infra\_10\_6\_remaining}). Assemble the fixed-diagram working scheme and its nonalgebraic free-lift family.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_6_remaining.lean}{AEC/Section10/infra\_10\_6\_remaining.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Existence of p\textasciicircum{}B is mixed free extension of p₀, and Lemma 10.1 gives nonalgebraicity (I)}{Existence of p\textasciicircum{}B is mixed free extension of p0, and Lemma 10.1 gives nonalgebraicity (I)}}\label{lean:AEC.Section10.infra_10_6_pB_exist}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 273--276 --- Proposition 10.6}
This family
lifts freely along pointed arrows, including the permitted mixed
arrows.  Naming further bounded data of a fixed diagram within the
base does not change type computation over the whole base.
\end{sourcequote}

- note: existence clause of Proposition 10.6 : over each pointed object B there is a nonalgebraic singleton extending the copy of p₀.

\textbf{Theorem} (\texttt{infra\_10\_6\_pB\_exist}). Under the hypotheses displayed in its signature, \texttt{(∀ μ (hμ : μ ∈ W.eligible) (B : W.Object μ hμ), ∃ q : TupleOver K oneVertexShape.\{u\} W hμ B, q.ν = μ ∧ Nonempty (q.idx ≃ PUnit.\{u + 1\}) ∧ q.NonAlg ∧ q.ExtendsP0 D C)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_6_pB_exist.lean}{AEC/Section10/infra\_10\_6\_pB\_exist.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Their diagrams on Z are consequently equal. The bounded testing theorem gives equality over B}{Their diagrams on Z are consequently equal. The bounded testing theorem gives equality over B}}\label{lean:AEC.Section10.infra_10_6_pB_testing}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_6_pB_exist} (sections/10-geometry.tex, lines 273--276).}\par\smallskip

- note: uniqueness clause of Proposition 10.6 , last step: two singletons over the pointed base whose joint diagrams with every test Z ⊆ B of the uniform comparison size g(ℵ₀)+LS(K) (< λ₀) agree have the same type over B.

\textbf{Theorem} (\texttt{infra\_10\_6\_pB\_testing}). Under the hypotheses displayed in its signature, \texttt{∀ μ (hμ : μ ∈ W.eligible) (B : W.Object μ hμ) (q₁ q₂ : TupleOver K oneVertexShape.\{u\} W hμ B) (e : q₁.idx ≃ q₂.idx), Nonempty (q₁.idx ≃ PUnit.\{u + 1\}) → q₁.ν = μ → q₂.ν …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_6_pB_testing.lean}{AEC/Section10/infra\_10\_6\_pB\_testing.lean}}\par\smallskip

\subsubsection{\texorpdfstring{P\textasciicircum{}\{B'\} is the tied free lift of p\textasciicircum{}B along a pointed arrow B → B' (Theorem 6.10's evaluation rule, mixed …}{P\textasciicircum{}B' is the tied free lift of p\textasciicircum{}B along a pointed arrow B B' (Theorem 6.10's evaluation rule, mixed ...}}\label{lean:AEC.Section10.infra_10_6_pB_lift_tied}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_6_pB_exist} (sections/10-geometry.tex, lines 273--276).}\par\smallskip

- note: lifting clause of Proposition 10.6 : every bounded query Z ⊆ B' moved to Z₀ ⊆ B (same diagram over the indicated copy) is answered alike by p\textasciicircum{}\{B'\} and p\textasciicircum{}B: restrict to a section of B' at B's level through Z, carry it onto B by bounded-diagram homogeneity (Proposition 4.3,  'carries it between any two instances of ∆ by an isomorphism of the entire models') and apply uniqueness of p\textasciicircum{}B

\textbf{Theorem} (\texttt{infra\_10\_6\_pB\_lift\_tied}). . The nonalgebraic extension \texttt{q'} of \texttt{p₀} over \texttt{B'} is a tied free lift of the one over \texttt{B} (\texttt{General.IsTiedFreeMixed}, Theorem 6.10 across levels): on a moved query its diagram is the one of \texttt{q}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_6_pB_lift_tied.lean}{AEC/Section10/infra\_10\_6\_pB\_lift\_tied.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Uniqueness and transitivity of free extension prove the assertion for pointed arrows}{Uniqueness and transitivity of free extension prove the assertion for pointed arrows}}\label{lean:AEC.Section10.infra_10_6_pB_lift}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_6_pB_exist} (sections/10-geometry.tex, lines 273--276).}\par\smallskip

- note: lifting clause of Proposition 10.6 : p\textasciicircum{}B lifts freely along pointed arrows, including the permitted mixed arrows; tied free lift (General.IsTiedFreeMixed) restricting to p\textasciicircum{}B in a section at B's level .

\textbf{Theorem} (\texttt{infra\_10\_6\_pB\_lift}). . The lift is \texttt{p\textasciicircum{}\{B'\}} itself (existence clause).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_6_pB_lift.lean}{AEC/Section10/infra\_10\_6\_pB\_lift.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For a pointed model B at such a level, $p_{0}$ has a unique nonalgebraic extension $p^{B}$ over B; it is …}{For a pointed model B at such a level, p\_0 has a unique nonalgebraic extension p\textasciicircum{}B over B; it is ...}}\label{lean:AEC.Section10.infra_10_6_pB}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_6_pB_exist} (sections/10-geometry.tex, lines 273--276).}\par\smallskip

This module establishes the following: For a pointed model B at such a level, $p_{0}$ has a unique nonalgebraic extension $p^{B}$ over B; it is its free lift.

\textbf{Theorem} (\texttt{infra\_10\_6\_pB}). Under the hypotheses displayed in its signature, \texttt{-- existence of `p\textasciicircum{}B` over each pointed object (∀ μ (hμ : μ ∈ W.eligible) (B : W.Object μ hμ), ∃ q : TupleOver K oneVertexShape.\{u\} W hμ B, q.ν = μ ∧ Nonempty (q.idx ≃ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_6_pB.lean}{AEC/Section10/infra\_10\_6\_pB.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 280--286 --- proof of Proposition 10.6}
\emph{Proof.}\enspace The enumeration is a bounded tuple at $\mu$.  Bounded-diagram
homogeneity in Proposition~4.3 carries it
between any two instances of $\Delta$ by an isomorphism of the entire
models.  The pointed version of the working package follows by
reserving its supporting positions and including the enumeration in
every relevant diagram, as in
Proposition~5.7.
\end{sourcequote}

\subsubsection{\texorpdfstring{Existence of p\textasciicircum{}B is mixed free extension of p₀, and Lemma 10.1 gives nonalgebraicity (III)}{Existence of p\textasciicircum{}B is mixed free extension of p0, and Lemma 10.1 gives nonalgebraicity (III)}}\label{lean:AEC.Section10.infra_10_6_pB_seed_lift}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 288--292 --- proof of Proposition 10.6}
Existence of $p^B$ is mixed free extension of $p_0$, and
Lemma~10.1 gives nonalgebraicity.  To prove
uniqueness, take two nonalgebraic extensions over $B$.  A distinguishing
test for singleton types may be chosen with a fixed bound below
$\lambda_0$.
\end{sourcequote}

- note: the mixed free extension of a nonalgebraic singleton type \texttt{tp(a/A)} over a λ₀-model \texttt{A} strong in a model \texttt{Bm the source b} lies in an extension of \texttt{Bm the source Bm} (Lemma 10.1, mixed case: "The mixed-level construction uses the same rule with the bounds taken below the input level"), and its joint diagrams with parameters from \texttt{A} of size below λ₀ are those of \texttt{a} (the restriction of the free lift to \texttt{A} is the type it lifts).

\textbf{Theorem} (\texttt{infra\_10\_6\_jointAgree\_of\_sameD}). Diagram equality of a joint list (Proposition 4.2, \texttt{SameD}) gives agreement of the joint diagrams at every test size below a level \texttt{lam} above \texttt{LS(K)} (moved by \texttt{same\_relevel}).

\textbf{Theorem} (\texttt{infra\_10\_6\_pB\_seed\_lift}). Under the hypotheses displayed in its signature, \texttt{∃ (H : Model K.τ) (g : Language.Embedding K.τ Bm.carrier H.carrier) (b : H.carrier), K.Mem H ∧ K.Strong g ∧ Model.card H = μ ∧ (∀ y, g y ≠ b) ∧ ∀ (β : Type u), \#β < …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_6_pB_seed_lift.lean}{AEC/Section10/infra\_10\_6\_pB\_seed\_lift.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Existence of p\textasciicircum{}B is mixed free extension of p₀, and Lemma 10.1 gives nonalgebraicity (II)}{Existence of p\textasciicircum{}B is mixed free extension of p0, and Lemma 10.1 gives nonalgebraicity (II)}}\label{lean:AEC.Section10.infra_10_6_pB_seed}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_6_pB_seed_lift} (sections/10-geometry.tex, lines 288--292).}\par\smallskip

- note: over a model \texttt{Bm} at a sufficiently closed level µ > λ₀ with a strong copy of \texttt{M₀}, a realization of \texttt{p₀} outside \texttt{Bm} in an extension at level µ. Restrict to a λ₀-section \texttt{A ⊆ Bm} containing the copy, take the nonalgebraic extension of \texttt{p₀} over \texttt{A} (Proposition 10.2), lift it freely to \texttt{Bm} (\texttt{infra\_10\_6\_pB\_seed\_lift}); its restriction to \texttt{A} agrees with the original on every test below λ₀, so the bounded testing theorem at the closed level λ₀ (Theorem 4.11(2)) identifies the two over \texttt{A} and the lift realizes \texttt{p₀} (Definition 10.3: "a ∈ P(M) means that in a strong section N ≤\_K M of size λ₀ containing M₀ ∪ \{a\}, the type tp(a/M₀) is p₀").

\textbf{Theorem} (\texttt{infra\_10\_6\_pB\_seed}). Under the hypotheses displayed in its signature, \texttt{∃ (H : Model K.τ) (g : Language.Embedding K.τ Bm.carrier H.carrier) (b : H.carrier), K.Mem H ∧ K.Strong g ∧ Model.card H = μ ∧ (∀ y, g y ≠ b) ∧ D.realizes H (g.comp c) b}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_6_pB_seed.lean}{AEC/Section10/infra\_10\_6\_pB\_seed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For any such parameter set Z ⊆ B, choose M₀ ≤\_K A ≤\_K B of size λ₀ containing Z. Both types restrict to …}{For any such parameter set Z B, choose M0 \_K A \_K B of size lambda0 containing Z. Both types restrict to ...}}\label{lean:AEC.Section10.infra_10_6_pB_restrict}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 292--296 --- proof of Proposition 10.6}
For any such parameter set $Z\subseteq B$, choose
$M_0\leq_\K A\leq_\K B$ of size $\lambda_0$ containing $Z$.
Both types restrict to nonalgebraic extensions of $p_0$ over $A$ and
are equal there by Proposition~10.2.  Their
diagrams on $Z$ are consequently equal.
\end{sourcequote}

This module establishes the following: For any such parameter set Z ⊆ B, choose M₀ ≤\_K A ≤\_K B of size λ₀ containing Z. Both types restrict to nonalgebraic extensions of p₀ over A and are equal there by Proposition 10.2. Their diagrams on Z are consequently equal.

\textbf{Theorem} (\texttt{infra\_10\_6\_pB\_restrict}). Two nonalgebraic singletons over a pointed object \texttt{B} extending the copy of \texttt{p₀} have the same joint diagram with every test \texttt{Z ⊆ B} of size below λ₀: restrict both to a λ₀-section \texttt{A} of \texttt{B} containing \texttt{M₀} and \texttt{Z}, where Proposition 10.2 identifies them.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_6_pB_restrict.lean}{AEC/Section10/infra\_10\_6\_pB\_restrict.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The restriction of p\textasciicircum{}\{B'\} along a pointed arrow B → B' (computed in a section at B's level,is p\textasciicircum{}B}{The restriction of p\textasciicircum{}B' along a pointed arrow B B' (computed in a section at B's level,is p\textasciicircum{}B}}\label{lean:AEC.Section10.infra_10_6_pB_lift_section}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 296--298 --- proof of Proposition 10.6}
The bounded testing theorem
gives equality over $B$.  Uniqueness and transitivity of free
extension prove the assertion for pointed arrows.
\end{sourcequote}

- note: lifting clause of Proposition 10.6 : the restriction of the nonalgebraic extension over B' to B is a nonalgebraic extension of p₀ over B, so it is p\textasciicircum{}B by uniqueness (infra\_10\_6\_pB\_testing)

\textbf{Theorem} (\texttt{infra\_10\_6\_pB\_lift\_section}). . A nonalgebraic extension \texttt{q'} of \texttt{p₀} over \texttt{B'} restricts along a pointed arrow \texttt{f : B → B'}, in a section at the level of \texttt{B the source p₀} over \texttt{B}; by uniqueness it has the Galois type of \texttt{q}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_6_pB_lift_section.lean}{AEC/Section10/infra\_10\_6\_pB\_lift\_section.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 300--303 --- proof of Proposition 10.6}
All distinguished data here already belong to the parameter model.
An amalgam over that model fixes them, and an identification of types
over that model respects them.  Thus adding them as constants does
not change this type computation.
\end{sourcequote}

\subsubsection{\texorpdfstring{7 from long}{7 from long}}\label{lean:AEC.Section10.infra_10_7_from_long}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 308--312 --- Proposition 10.7}
\textbf{Proposition 10.7} (Change of base for the geometry).\enspace Let $B$ be a pointed model at a sufficiently closed level much larger
than $\lambda_0$.  A finite list of points in an extension of $B$ is
independent over the closed set $P(B)$ in the geometry of
Theorem~10.5 if and only if its type over $B$ is the
product of the corresponding copies of $p^B$.
\end{sourcequote}

A product of any finite length over a pointed base is geometrically independent over \texttt{P(B)}. The base list is copied through a \texttt{λ₀}-hull. Each later entry is omitted by a strong submodel containing the base and the earlier entries, so the product step adjoins it to a \texttt{λ₀}-hull of that prefix.

\textbf{Definition} (\texttt{pullList}). A construction producing a term of \texttt{(l : List β) → (∀ a ∈ l, ∃ c, g c = a) → List α}.

\textbf{Theorem} (\texttt{pullList\_map}). Under the hypotheses displayed in its signature, \texttt{(pullList g l h).map g = l}.

\textbf{Theorem} (\texttt{take\_succ\_get}). Under the hypotheses displayed in its signature, \texttt{l.take (n + 1) = l.take n ++ [l.get ⟨n, h⟩]}.

\textbf{Theorem} (\texttt{exists\_get\_of\_mem\_take}). Under the hypotheses displayed in its signature, \texttt{∃ j : Fin l.length, j.val < n ∧ l.get j = z}.

\textbf{Theorem} (\texttt{base\_copies}). Under the hypotheses displayed in its signature, \texttt{D.productCopies N (g.comp B.copy) (F.map g)}.

\textbf{Theorem} (\texttt{append\_copies}). Under the hypotheses displayed in its signature, \texttt{D.productCopies N (g.comp B.copy) (L ++ [z])}.

\textbf{Theorem} (\texttt{infra\_10\_7\_from\_long}). Under the hypotheses displayed in its signature, \texttt{∀ (B : PointedModel K D) (N : Model K.τ) (g : Language.Embedding K.τ B.M.carrier N.carrier), K.Mem B.M → K.Mem N → K.Strong g → lam ≤ Model.card B.M → ∀ xs : List …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_from_long.lean}{AEC/Section10/infra\_10\_7\_from\_long.lean}}\par\smallskip

\subsubsection{\texorpdfstring{7 from one}{7 from one}}\label{lean:AEC.Section10.infra_10_7_from_one}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_from_long} (sections/10-geometry.tex, lines 308--312).}\par\smallskip

A singleton product over a pointed base is geometrically independent over \texttt{P(B)}. The point lies outside the base, so the product step adjoins it to a \texttt{λ₀}-hull of any independent list from the base.

\textbf{Definition} (\texttt{pullList}). A construction producing a term of \texttt{(l : List β) → (∀ a ∈ l, ∃ c, g c = a) → List α}.

\textbf{Theorem} (\texttt{pullList\_map}). Under the hypotheses displayed in its signature, \texttt{(pullList g l h).map g = l}.

\textbf{Theorem} (\texttt{infra\_10\_7\_from\_one}). Under the hypotheses displayed in its signature, \texttt{FiniteIndependent D N (g.comp B.copy) (F.map g ++ xs)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_from_one.lean}{AEC/Section10/infra\_10\_7\_from\_one.lean}}\par\smallskip

\subsubsection{\texorpdfstring{7 from pos}{7 from pos}}\label{lean:AEC.Section10.infra_10_7_from_pos}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_from_long} (sections/10-geometry.tex, lines 308--312).}\par\smallskip

The converse base change for a nonempty list: a product over the pointed base is geometrically independent over \texttt{P(B)}. A singleton is the product step applied to a \texttt{λ₀}-hull. Longer lists are a separate tip.

\textbf{Theorem} (\texttt{infra\_10\_7\_from\_pos}). Under the hypotheses displayed in its signature, \texttt{∀ (B : PointedModel K D) (N : Model K.τ) (g : Language.Embedding K.τ B.M.carrier N.carrier), K.Mem B.M → K.Mem N → K.Strong g → lam ≤ Model.card B.M → ∀ xs : List …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_from_pos.lean}{AEC/Section10/infra\_10\_7\_from\_pos.lean}}\par\smallskip

\subsubsection{\texorpdfstring{7 from product}{7 from product}}\label{lean:AEC.Section10.infra_10_7_from_product}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_from_long} (sections/10-geometry.tex, lines 308--312).}\par\smallskip

A finite list of points in an extension of B is independent over the closed set P(B) in the geometry of Theorem 10.5 if and only if its type over B is the product of the corresponding copies of pᴮ. The empty list is the image of an independent list under the strong embedding. The nonempty converse is a separate tip.

\textbf{Theorem} (\texttt{infra\_10\_7\_from\_product}). Under the hypotheses displayed in its signature, \texttt{∀ (B : PointedModel K D) (N : Model K.τ) (g : Language.Embedding K.τ B.M.carrier N.carrier), K.Mem B.M → K.Mem N → K.Strong g → lam ≤ Model.card B.M → ∀ xs : List …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_from_product.lean}{AEC/Section10/infra\_10\_7\_from\_product.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Let B be a pointed model at a sufficiently closed level much larger than λ₀}{Let B be a pointed model at a sufficiently closed level much larger than lambda0}}\label{lean:AEC.Section10.infra_10_7_st_tail}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_from_long} (sections/10-geometry.tex, lines 308--312).}\par\smallskip

This module establishes the following: Let B be a pointed model at a sufficiently closed level much larger than λ₀.

\textbf{Theorem} (\texttt{infra\_10\_7\_closureTail\_sup}). \textbf{The closure tail is closed under countable suprema} (Convention 5.3, : the refined subclass of a fixed eligible subclass is again closed under suprema of strictly increasing countable sequences). Every condition defining \texttt{General.closureTail} is a strict closure bound below the level, a membership in the countably sup-closed \texttt{T5}, or a lower bound, and each passes to the supremum.

\textbf{Theorem} (\texttt{infra\_10\_7\_st\_tail}). The sufficiently closed levels of Proposition 10.7: an unbounded class of eligible levels of the pointed scheme, each a closed single-model level above \texttt{λ₀}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_st_tail.lean}{AEC/Section10/infra\_10\_7\_st\_tail.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Support for \texttt{infra\_10\_7\_st\_uniq}}{Support for infra\_10\_7\_st\_uniq}}\label{lean:AEC.Section10.infra_10_7_st_uniq_support}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_from_long} (sections/10-geometry.tex, lines 308--312).}\par\smallskip

\texttt{MinimalData.realizes\_strong}: strong maps over \texttt{M₀} preserve and reflect realizing \texttt{p₀} (Definition 10.3: "Strong embeddings over M₀ preserve and reflect both membership in P"). \textasteriskcentered{} \texttt{JointAgree.of\_strong\_list}: a strong embedding carrying one list and test onto another identifies their joint diagrams (Prop 4.2, \texttt{StableDiagram.of\_strong}). \textasteriskcentered{} \texttt{IsProductOverModel.restrict}: a product over a λ₀-model is a product over any λ₀-model strong in it (restriction of parameters).

\textbf{Theorem} (\texttt{MinimalData.realizes\_strong}). Under the hypotheses displayed in its signature, \texttt{D.realizes N (g.comp f) (g x) ↔ D.realizes M f x}.

\textbf{Theorem} (\texttt{JointAgree.of\_strong}). Under the hypotheses displayed in its signature, \texttt{JointAgree SD lam x y Zm Zn}.

\textbf{Theorem} (\texttt{JointAgree.of\_strong\_list}). Under the hypotheses displayed in its signature, \texttt{JointAgree SD lam (l1.get ∘ Fin.cast h1.symm) (l2.get ∘ Fin.cast h2.symm) Zm Zn}.

\textbf{Theorem} (\texttt{IsProductOverModel.restrict}). Under the hypotheses displayed in its signature, \texttt{IsProductOverModel D fa (e.comp c) w}.

\textbf{Theorem} (\texttt{exists\_section\_two}). Under the hypotheses displayed in its signature, \texttt{∃ (S : Model K.τ) (s : Language.Embedding K.τ S.carrier W.carrier) (f1' : Language.Embedding K.τ M1.carrier S.carrier) (f2' : Language.Embedding K.τ M2.carrier …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_st_uniq_support.lean}{AEC/Section10/infra\_10\_7\_st\_uniq\_support.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A product can be witnessed by successive free realizations in models containing all preceding entries}{A product can be witnessed by successive free realizations in models containing all preceding entries}}\label{lean:AEC.Section10.infra_10_7_known_product}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 316--320 --- proof of Proposition 10.7}
\emph{Proof.}\enspace A product can be witnessed by successive free realizations in models
containing all preceding entries.  Each realization is outside that
model by Lemma~10.1.  Its point set is relatively
closed, so the realization is outside the geometric span of $P(B)$
and the earlier entries.  This proves one implication.
\end{sourcequote}

A known product of \texttt{n} copies of \texttt{p\textasciicircum{}B} over a large pointed \texttt{B}: successive free realizations \texttt{ys\_0, …, ys\_\{n-1\}} in one extension \texttt{N₀}, each realizing \texttt{p₀} and outside a strong submodel of \texttt{N₀} containing \texttt{B} and the preceding entries (Proposition 10.6: \texttt{p\textasciicircum{}B} exists, as the mixed free extension of \texttt{p₀}; Lemma 10.1 keeps it nonalgebraic).

\textbf{Theorem} (\texttt{realizes\_map}). Under the hypotheses displayed in its signature, \texttt{D.realizes N (g.comp f) (g x)}.

\textbf{Theorem} (\texttt{infra\_10\_7\_known\_product\_at}). Successive nonalgebraic free realizations over an actual pointed model. The construction of \texttt{p\textasciicircum{}B} works at the specified closed level without choosing a fixed-diagram scheme.

\textbf{Theorem} (\texttt{infra\_10\_7\_known\_product}). Under the hypotheses displayed in its signature, \texttt{∃ lam : Cardinal.\{u\}, D.lam0 < lam ∧ ∀ (T : Set Cardinal.\{u\}) (B : PointedModel K D), C.IsLargeObject T lam B → K.Mem B.M → ∀ n : ℕ, ∃ (N₀ : Model K.τ) (g₀ : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_known_product.lean}{AEC/Section10/infra\_10\_7\_known\_product.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Each realization is outside that model by Lemma 10.1}{Each realization is outside that model by Lemma 10.1}}\label{lean:AEC.Section10.infra_10_7_free_later_long}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_known_product} (sections/10-geometry.tex, lines 316--320).}\par\smallskip

This module establishes the following: Each realization is outside that model by Lemma 10.1.

\textbf{Theorem} (\texttt{infra\_10\_7\_free\_later\_long}). Under the hypotheses displayed in its signature, \texttt{∃ lam : Cardinal.\{u\}, D.lam0 < lam ∧ ∃ T : Set Cardinal.\{u\}, StrongTail W.eligible T ∧ ∀ (B : PointedModel K D) (N : Model K.τ) (g : Language.Embedding K.τ B.M.carrier …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_free_later_long.lean}{AEC/Section10/infra\_10\_7\_free\_later\_long.lean}}\par\smallskip

\subsubsection{\texorpdfstring{7 free later}{7 free later}}\label{lean:AEC.Section10.infra_10_7_free_later}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_known_product} (sections/10-geometry.tex, lines 316--320).}\par\smallskip

A later entry lies outside a strong extension of a model that already contains the pointed base and the earlier entries. A list of length at most one has no such index. Longer lists are a separate tip.

\textbf{Theorem} (\texttt{infra\_10\_7\_free\_later}). Under the hypotheses displayed in its signature, \texttt{∃ lam : Cardinal.\{u\}, D.lam0 < lam ∧ ∃ T : Set Cardinal.\{u\}, StrongTail W.eligible T ∧ ∀ (B : PointedModel K D) (N : Model K.τ) (g : Language.Embedding K.τ B.M.carrier …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_free_later.lean}{AEC/Section10/infra\_10\_7\_free\_later.lean}}\par\smallskip

\subsubsection{\texorpdfstring{7 free}{7 free}}\label{lean:AEC.Section10.infra_10_7_free}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_known_product} (sections/10-geometry.tex, lines 316--320).}\par\smallskip

Successive freeness of a nonempty product over a pointed base. The first entry lies outside the image of the base. Later entries are a separate tip.

\textbf{Theorem} (\texttt{infra\_10\_7\_free}). Under the hypotheses displayed in its signature, \texttt{∃ lam : Cardinal.\{u\}, D.lam0 < lam ∧ ∃ T : Set Cardinal.\{u\}, StrongTail W.eligible T ∧ ∀ (B : PointedModel K D) (N : Model K.τ) (g : Language.Embedding K.τ B.M.carrier …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_free.lean}{AEC/Section10/infra\_10\_7\_free.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A nonalgebraic realization of p₀ over a λ₀-model realizes the free lift of p₀}{A nonalgebraic realization of p0 over a lambda0-model realizes the free lift of p0}}\label{lean:AEC.Section10.infra_10_7_free_point}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_known_product} (sections/10-geometry.tex, lines 316--320).}\par\smallskip

- note: the bridge from the model-level data of Definition 10.3 to the tied free lift of Theorem 6.10, at the level λ₀ of the single-model scheme. Let \texttt{X → Y} be λ₀-objects containing the copy of \texttt{M₀}, \texttt{a} a realization of \texttt{p₀} outside \texttt{X} and \texttt{b} a realization of \texttt{p₀} outside \texttt{Y}. The tied free lift of \texttt{tp(a/X)} to \texttt{Y} exists (Theorem 6.10); its restriction to \texttt{X} is \texttt{tp(a/X)}, so it realizes \texttt{p₀} (strong maps preserve and reflect realizing \texttt{p₀}), and it is outside \texttt{Y} (Lemma 10.1). Proposition 10.2 (\texttt{MinimalData.unique\_ext}) identifies it with \texttt{b} over \texttt{Y}.

\textbf{Theorem} (\texttt{lamClosed\_rec0}). \texttt{λ₀} is closed for the \texttt{ℵ₀}-recursion of the single-model data.

\textbf{Theorem} (\texttt{lamClosed\_rec}). \texttt{λ₀} is closed for the recursion at every infinite size below it.

\textbf{Definition} (\texttt{pointOver}). The singleton tuple of a point of \texttt{H}, over \texttt{X} along \texttt{incl}.

\textbf{Theorem} (\texttt{infra\_10\_7\_free\_point}). Under the hypotheses displayed in its signature, \texttt{IsTiedFree f (pointOver K D hD0 ip a) (pointOver K D hD0 iq b) (Equiv.refl \_)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_free_point.lean}{AEC/Section10/infra\_10\_7\_free\_point.lean}}\par\smallskip

\subsubsection{\texorpdfstring{7 outside}{7 outside}}\label{lean:AEC.Section10.infra_10_7_outside}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_known_product} (sections/10-geometry.tex, lines 316--320).}\par\smallskip

Every entry of a list independent over \texttt{P(B)} lies outside the image of \texttt{B}. A point of the image would be a point of \texttt{B}, and adjoining it again would duplicate the list.

\textbf{Theorem} (\texttt{infra\_10\_7\_outside}). Under the hypotheses displayed in its signature, \texttt{∀ y, g y ≠ xs.get i}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_outside.lean}{AEC/Section10/infra\_10\_7\_outside.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Vocabulary for the converse of Proposition 10.7}{Vocabulary for the converse of Proposition 10.7}}\label{lean:AEC.Section10.infra_10_7_st_defs}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_known_product} (sections/10-geometry.tex, lines 316--320).}\par\smallskip

- \texttt{JointAgree SD μ u v Zm Zn}: the joint diagrams \texttt{D\textasciicircum{}K(u, Z)} and \texttt{D\textasciicircum{}K(v, Z)} agree at every test size \texttt{ρ < μ the source IsProductOverModel the source A}, the witnessing models of size λ₀. - \texttt{HasProductWithOverM0 the source p₀}: in a strong extension of the host the list is such a product over a λ₀-model containing \texttt{M₀} and \texttt{Z}.

\textbf{Definition} (\texttt{JointAgree}). Joint diagrams \texttt{D\textasciicircum{}K(u, Z) = D\textasciicircum{}K(v, Z')} at every test size \texttt{ρ} with \texttt{ℵ₀ ≤ ρ < μ}.

\textbf{Theorem} (\texttt{JointAgree.symm}). Under the hypotheses displayed in its signature, \texttt{JointAgree SD μ v u Zn Zm}.

\textbf{Theorem} (\texttt{JointAgree.trans}). Under the hypotheses displayed in its signature, \texttt{JointAgree SD μ u w Zm Zq}.

\textbf{Definition} (\texttt{IsProductOverModel}). A list \texttt{u} in \texttt{N} is a product of copies of \texttt{p₀} over the λ₀-model \texttt{A} (strong in \texttt{N} by \texttt{a}, with its copy \texttt{fa} of \texttt{M₀}): its entries realize \texttt{p₀}, and each entry lies outside a λ₀-model strong in \texttt{N} containing \texttt{A} and all preceding entries .

\textbf{Definition} (\texttt{HasProductWithOverM0}). "\texttt{u} has product with \texttt{Z} over \texttt{M₀}" for a list of copies of \texttt{p₀ the source N'} of the host \texttt{N ⊇ B}, \texttt{u} is a product of copies of \texttt{p₀} over a λ₀-model \texttt{A} containing the copy of \texttt{M₀} and the test \texttt{Z ⊆ B}.

\textbf{Theorem} (\texttt{closedLevel\_of\_closureTail}). A closure-tail level above \texttt{ℵ₀} of the single-model data is a closed level.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_st_defs.lean}{AEC/Section10/infra\_10\_7\_st\_defs.lean}}\par\smallskip

\subsubsection{\texorpdfstring{In particular D\textasciicircum{}K(x\_j, Z) is determined by p₀ and tp(Z/M₀) (III)}{In particular D\textasciicircum{}K(x\_j, Z) is determined by p0 and tp(Z/M0) (III)}}\label{lean:AEC.Section10.infra_10_7_st_uniq_fresh}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_known_product} (sections/10-geometry.tex, lines 316--320).}\par\smallskip

- note: over any λ₀-model containing a copy of M₀ there is a product of n copies of p₀, built by n successive nonalgebraic extensions (Proposition 10.2 / \texttt{MinimalData.exists\_ext}).

\textbf{Theorem} (\texttt{infra\_10\_7\_st\_uniq\_fresh}). Over a λ₀-model \texttt{P} with a copy of \texttt{M₀}, a product of \texttt{n} copies of \texttt{p₀} exists in a λ₀-extension.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_st_uniq_fresh.lean}{AEC/Section10/infra\_10\_7\_st\_uniq\_fresh.lean}}\par\smallskip

\subsubsection{\texorpdfstring{7 to product}{7 to product}}\label{lean:AEC.Section10.infra_10_7_to_product}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_known_product} (sections/10-geometry.tex, lines 316--320).}\par\smallskip

A product can be witnessed by successive free realizations in models containing all preceding entries. Each point realizes the minimal type because it lies in the point set. The nonempty outsideness is a separate tip.

\textbf{Theorem} (\texttt{realizes\_of\_point}). Under the hypotheses displayed in its signature, \texttt{D.realizes M incl x}.

\textbf{Theorem} (\texttt{infra\_10\_7\_to\_product}). Under the hypotheses displayed in its signature, \texttt{∃ lam : Cardinal.\{u\}, D.lam0 < lam ∧ ∃ T : Set Cardinal.\{u\}, StrongTail W.eligible T ∧ ∀ (B : PointedModel K D) (N : Model K.τ) (g : Language.Embedding K.τ B.M.carrier …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_to_product.lean}{AEC/Section10/infra\_10\_7\_to\_product.lean}}\par\smallskip

\subsubsection{\texorpdfstring{In particular D\textasciicircum{}K(x\_j, Z) is determined by p₀ and tp(Z/M₀) (I)}{In particular D\textasciicircum{}K(x\_j, Z) is determined by p0 and tp(Z/M0) (I)}}\label{lean:AEC.Section10.infra_10_7_st_uniq}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 322--328 --- proof of Proposition 10.7}
For the converse let $x$ be a finite list independent over $P(B)$.
Fix a parameter test $Z\subseteq B$ large enough to be used in the
uniform comparison of the type of $x$ over $B$, but with
$|Z|<\lambda_0$.  Choose a regular infinite $\theta<\lambda_0$
with $|Z|<\theta$.  We may and do choose $\lambda_0$ closed enough
that the comparisons and local-character bounds used here fit below
it.
\end{sourcequote}

This module establishes the following: In particular D\textasciicircum{}K(x\_j, Z) is determined by p₀ and tp(Z/M₀).

\textbf{Theorem} (\texttt{infra\_10\_7\_st\_uniq}). Uniqueness of products (Proposition 6.12): two equally long lists of copies of \texttt{p₀}, each having product with the same test \texttt{Z ⊆ B} over \texttt{M₀}, have the same joint diagram with \texttt{Z}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_st_uniq.lean}{AEC/Section10/infra\_10\_7\_st\_uniq.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 330--334 --- proof of Proposition 10.7}
Inside $B$ choose lists $x_i$, $i<\theta$, so that every
$D^\K(x_i,Z)$ equals $D^\K(x,Z)$ and all the $x_i$ together are
independent over $M_0$.  To make the successor choice, include in the
bounded match the entire enumeration of $M_0$, $Z$, and all earlier
copies.
\end{sourcequote}

\subsubsection{\texorpdfstring{To make the successor choice, include in the bounded match the entire enumeration of M₀}{To make the successor choice, include in the bounded match the entire enumeration of M0}}\label{lean:AEC.Section10.infra_10_7_st_copies_step}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 334--338 --- proof of Proposition 10.7}
The original $x$, being independent over $P(B)$, is independent
from those earlier copies.  Saturation realizes its joint diagram
inside $B$.  Diagram equality is witnessed by an isomorphism, so it
preserves every finite independence comparison over $M_0$.  The total
parameters at every choice are bounded at the level of $B$.
\end{sourcequote}

- note: one successor choice. \texttt{B} sits strongly in \texttt{N} and has size \texttt{μ}, a level of the single-model scheme; for any parameter set \texttt{Par ⊆ B} of size \texttt{< μ}, a strong hull of size \texttt{μ} in \texttt{N} through \texttt{B} and the list \texttt{xs} is isomorphic to \texttt{B} over \texttt{Par} (Proposition 4.3: "Diagram equality is witnessed by an isomorphism"), so pulling \texttt{xs} back realizes its joint diagram with \texttt{Par} inside \texttt{B}. The result is stated with the map \texttt{k : B → N} (strong, equal to \texttt{g} on \texttt{Par}, carrying the copy \texttt{y} to \texttt{xs}), which carries every finite comparison over \texttt{Par}.

\textbf{Theorem} (\texttt{exists\_list\_map\_eq}). Under the hypotheses displayed in its signature, \texttt{∀ xs : List β, (∀ a ∈ xs, ∃ b, f b = a) → ∃ l : List α, l.map f = xs}.

\textbf{Theorem} (\texttt{infra\_10\_7\_st\_copies\_step}). One successor choice by saturation : inside \texttt{M} (of size \texttt{μ}, a level of the single-model scheme) a copy \texttt{y} of the list \texttt{xs} of \texttt{N} over a parameter set \texttt{Par} of size \texttt{< μ}, witnessed by a strong \texttt{k : M → N} agreeing with \texttt{g} on \texttt{Par} and carrying \texttt{y} onto \texttt{xs}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_st_copies_step.lean}{AEC/Section10/infra\_10\_7\_st\_copies\_step.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Inside B choose lists x\_i, i < θ ... Saturation realizes its joint diagram inside B}{Inside B choose lists x\_i, i < theta ... Saturation realizes its joint diagram inside B}}\label{lean:AEC.Section10.infra_10_7_st_copies}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_st_copies_step} (sections/10-geometry.tex, lines 334--338).}\par\smallskip

This module establishes the following: Inside B choose lists x\_i, i < θ ... Saturation realizes its joint diagram inside B.

\textbf{Theorem} (\texttt{stc\_list\_map\_eq}). Under the hypotheses displayed in its signature, \texttt{∀ xs : List β, (∀ a ∈ xs, ∃ b, f b = a) → ∃ l : List α, l.map f = xs}.

\textbf{Theorem} (\texttt{stc\_fi\_perm}). Finite independence is invariant under permutation (products are permutation invariant).

\textbf{Theorem} (\texttt{stc\_fi\_reflect}). Strong maps over \texttt{M₀} reflect finite independence of lists of points.

\textbf{Theorem} (\texttt{infra\_10\_7\_st\_copies}). Copies of \texttt{x} inside \texttt{B} by saturation: \texttt{θ} lists in \texttt{B} with the joint diagram of \texttt{x} with \texttt{Z}, all together independent over \texttt{M₀}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_st_copies.lean}{AEC/Section10/infra\_10\_7\_st\_copies.lean}}\par\smallskip

\subsubsection{\texorpdfstring{7 free head}{7 free head}}\label{lean:AEC.Section10.infra_10_7_free_head}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 340--346 --- proof of Proposition 10.7}
Take a strong section $N\leq_\K B$ of size $\lambda_0$ containing
$M_0$, $Z$, and all the copies.  Their finite sublists have product
type over $M_0$.  The independent-list and finite-domination
conclusions of Theorem~7.13 give a continuous
witness chain $(A_i:i\leq\theta)$ inside $N$, starting at $M_0$, in
which $x_i$ is free over $A_i$ from $M_0$ and is included in
$A_{i+1}$.
\end{sourcequote}

The first entry of a nonempty list independent over \texttt{P(B)} lies outside the image of \texttt{B}. The identity extension of \texttt{N} is the freeness witness at that index.

\textbf{Theorem} (\texttt{infra\_10\_7\_free\_head}). Under the hypotheses displayed in its signature, \texttt{∃ (N' : Model K.τ) (h : Language.Embedding K.τ N.carrier N'.carrier) (M' : Model K.τ) (k : Language.Embedding K.τ M'.carrier N'.carrier) (b : Language.Embedding K.τ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_free_head.lean}{AEC/Section10/infra\_10\_7\_free\_head.lean}}\par\smallskip

\subsubsection{\texorpdfstring{7 image}{7 image}}\label{lean:AEC.Section10.infra_10_7_image}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_free_head} (sections/10-geometry.tex, lines 340--346).}\par\smallskip

A strong embedding over \texttt{M₀} carries a finite independent list to a finite independent list.

\textbf{Definition} (\texttt{pullList}). A construction producing a term of \texttt{(l : List β) → (∀ a ∈ l, ∃ c, g c = a) → List α}.

\textbf{Theorem} (\texttt{pullList\_map}). Under the hypotheses displayed in its signature, \texttt{(pullList g l h).map g = l}.

\textbf{Theorem} (\texttt{infra\_10\_7\_image}). Under the hypotheses displayed in its signature, \texttt{FiniteIndependent D N (g.comp copy) (F.map g)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_image.lean}{AEC/Section10/infra\_10\_7\_image.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Their finite sublists have product type over M₀}{Their finite sublists have product type over M0}}\label{lean:AEC.Section10.infra_10_7_list_indep}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_free_head} (sections/10-geometry.tex, lines 340--346).}\par\smallskip

- note: a family of points of a λ₀-section \texttt{Ns ⊇ M₀} whose finite duplicate-free sublists are products of copies of \texttt{p₀} (Definition 10.3) is a product-independent list of singletons over \texttt{M₀} in the sense of Definition 7.10 (\texttt{ProductIndependentTied}), in the single-model scheme at λ₀. The product of a prefix with the next point is witnessed by the tower clause of Definition 10.3 (\texttt{ProductAxioms.tower}) and \texttt{infra\_10\_7\_free\_point}.

\textbf{Theorem} (\texttt{MinimalData.realizes\_not\_base}). A realization of \texttt{p₀} is not a point of \texttt{M₀} (\texttt{p₀} is nonalgebraic).

\textbf{Definition} (\texttt{M0obj}). \texttt{M₀} as an object of the single-model scheme at \texttt{λ₀}.

\textbf{Definition} (\texttt{M0equiv}). The coding isomorphism of \texttt{M₀}.

\textbf{Theorem} (\texttt{M0equiv\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (M0equiv K D).toEmbedding}.

\textbf{Definition} (\texttt{codedArrow}). A strong map between λ₀-models as an arrow between their coding objects.

\textbf{Theorem} (\texttt{codedArrow\_apply}). Under the hypotheses displayed in its signature, \texttt{(codedArrow K hl hM hN hMc hNc g hg).onVertex PUnit.unit (SMObject.ofModelEquiv M hM hMc x) = SMObject.ofModelEquiv N hN hNc (g x)}.

\textbf{Definition} (\texttt{ptList}). The list of singletons \texttt{(pt i)\_\{i ∈ δ\}} of a λ₀-section \texttt{Ns ⊇ M₀}, over \texttt{M₀}.

\textbf{Instance} (\texttt{ptList\_finiteEach}). The canonical instance \texttt{(ptList K D hD0 Ns hNs hNsc fs hfs δ pt).FiniteEach}.

\textbf{Theorem} (\texttt{infra\_10\_7\_list\_indep}). \textbf{Finite sublists have product type over \texttt{M₀}} (Definition 10.3 read in Definition 7.10).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_list_indep.lean}{AEC/Section10/infra\_10\_7\_list\_indep.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Theorem 7.13 gives a continuous witness chain (A\_i : i ≤ θ) inside a λ₀-section N}{Theorem 7.13 gives a continuous witness chain (A\_i : i theta) inside a lambda0-section N}}\label{lean:AEC.Section10.infra_10_7_st_chain}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_free_head} (sections/10-geometry.tex, lines 340--346).}\par\smallskip

The list is indexed by \texttt{θ ×ₗ Fin n} (the points of \texttt{x\_i} in order, \texttt{i < θ}): the stage of \texttt{(i, 0)} is \texttt{A\_i} and the stages of \texttt{(i, k)} are the successive models containing the earlier points of \texttt{x\_i}. \texttt{Lemma 7.12(1)} (\texttt{lemma\_7\_12\_existence}) builds the chain inside the ambient of the list (\texttt{Infra712Rec.preChain} has \texttt{top := L.host}).

\textbf{Definition} (\texttt{stIdx}). The index of the points of the copies \texttt{x\_i} (\texttt{i < θ}, each of length \texttt{n}), in order.

\textbf{Definition} (\texttt{stPt}). The point of index \texttt{(i, k)}.

\textbf{Instance} (\texttt{ptList\_linearOrder}). The canonical instance \texttt{LinearOrder (ptList K D hD0 Ns hNs hNsc fs hfs δ pt).δ}.

\textbf{Instance} (\texttt{ptList\_wellFoundedLT}). The canonical instance \texttt{WellFoundedLT (ptList K D hD0 Ns hNs hNsc fs hfs δ pt).δ}.

\textbf{Theorem} (\texttt{lamClosed\_712}). The level hypotheses of Lemma 7.12(1) hold at \texttt{λ₀}.

\textbf{Theorem} (\texttt{infra\_10\_7\_st\_points\_product}). The points of jointly independent copies, read in a λ₀-section: every duplicate-free list of them is a product of copies of \texttt{p₀}.

\textbf{Theorem} (\texttt{infra\_10\_7\_st\_chain}). A λ₀-section \texttt{Ns ≤ B} containing \texttt{M₀}, \texttt{Z} and the copies \texttt{x\_i}, and a witnessing chain with all-dominated increments for the list of the points of the copies over \texttt{M₀}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_st_chain.lean}{AEC/Section10/infra\_10\_7\_st\_chain.lean}}\par\smallskip

\subsubsection{\texorpdfstring{One may keep the chain inside N: at each step}{One may keep the chain inside N: at each step}}\label{lean:AEC.Section10.infra_10_7_prime_avoid}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 346--349 --- proof of Proposition 10.7}
One may keep the chain inside $N$: at each step primeness
embeds the required all-dominated increment into $N$ over its already
placed base and the specified next list.  At limits finite domination
keeps the next finite list free, and unions remain strong in $N$.
\end{sourcequote}

Lemma 10.1, nonalgebraicity of free lifts.

- note: with \texttt{y} nonalgebraic over \texttt{X} and having product with \texttt{ys} over \texttt{X}, the all-dominated hull of \texttt{X + ys} placed inside \texttt{H} by primeness (\texttt{infra\_10\_7\_prime\_hull}) omits \texttt{y}.

\textbf{Definition} (\texttt{pointsOver}). Finite lists of points of \texttt{H}, read as tuples over \texttt{X} through \texttt{incl}.

\textbf{Theorem} (\texttt{lamClosed\_wide\_lt}). Under the hypotheses displayed in its signature, \texttt{infra\_75\_wide (singleModelData\_of\_categorical K) ℵ₀ < D.lam0}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_prime_avoid.lean}{AEC/Section10/infra\_10\_7\_prime\_avoid.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The base-change identity in Proposition 6.12 therefore says that x\_j has product with Z over M₀}{The base-change identity in Proposition 6.12 therefore says that x\_j has product with Z over M0}}\label{lean:AEC.Section10.infra_10_7_tied_tools}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 351--357 --- proof of Proposition 10.7}
Since $\cf(\theta)>|Z|$, local character applies to $\tp(Z/A_\theta)$.
It is free from some $A_i$.  For a later $j<\theta$, its restriction
to $A_{j+1}$ is free over $A_j$, so $Z$ and $x_j$ have product over
$A_j$.  The type of $x_j$ over $A_j$ is free from $M_0$.
The base-change identity in Proposition~6.12 therefore
says that $x_j$ has product with $Z$ over $M_0$.  In particular
$D^\K(x_j,Z)$ is determined by $p_0$ and $\tp(Z/M_0)$.
\end{sourcequote}

\textasteriskcentered{} \texttt{infra\_10\_7\_product\_exchange}: from \texttt{a ⊗ p}, \texttt{(a ⊗ p) ⊗ z} and \texttt{a ⊗ z}, the same joint is \texttt{(a ⊗ z) ⊗ p} (symmetry of \texttt{p ⊗ z} and associativity twice).

\textbf{Theorem} (\texttt{infra\_10\_7\_product\_unique}). \textbf{Independence of the product from the realization of the first factor.}

\textbf{Theorem} (\texttt{infra\_10\_7\_product\_exchange}). \textbf{Exchange.} If \texttt{ap = a ⊗ p}, \texttt{J = ap ⊗ z} and \texttt{az = a ⊗ z} (all at the level), then \texttt{J = az ⊗ p}, with the evident identification of coordinates.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_tied_tools.lean}{AEC/Section10/infra\_10\_7\_tied\_tools.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Z and x\_j have product over A\_j; by the identities of Proposition 6.12, x\_j has product with Z}{Z and x\_j have product over A\_j; by the identities of Proposition 6.12, x\_j has product with Z}}\label{lean:AEC.Section10.infra_10_7_local_product}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_tied_tools} (sections/10-geometry.tex, lines 351--357).}\par\smallskip

- note: the scheme-level core of the step, at the level λ₀. Over a λ₀-object \texttt{S0 ⊇ M₀} inside \texttt{T}: points \texttt{pt 0, …, pt (n-1)} of \texttt{T} realizing \texttt{p₀}, each outside a λ₀-object containing \texttt{S0} and the earlier points (so each is free over it, \texttt{infra\_10\_7\_free\_point}), and a bounded test \texttt{Z ⊆ T} whose type over an object \texttt{U ⊇ S0} containing all the points is tied free from \texttt{S0}. Then \texttt{tp(pt, Z / S0)} is the left-bracketed product \texttt{pt 0 ⊗ ⋯ ⊗ pt (n-1) ⊗ Z}; by symmetry and associativity of the binary product (\texttt{infra\_10\_7\_product\_exchange}) it is also \texttt{Z ⊗ pt 0 ⊗ ⋯ ⊗ pt (n-1)}, which is realized by \texttt{Z} followed by a fresh product \texttt{w} of copies of \texttt{p₀} over \texttt{T} (\texttt{infra\_10\_7\_st\_uniq\_fresh}). Independence of the product from the choices (\texttt{infra\_10\_7\_product\_unique}) identifies the two realizations in one amalgam \texttt{W} over \texttt{S0}.

\textbf{Definition} (\texttt{stE1}). Appending one coordinate to \texttt{k} coordinates.

\textbf{Definition} (\texttt{stE4}). Appending one coordinate to \texttt{k} coordinates followed by a test.

\textbf{Theorem} (\texttt{infra\_10\_7\_local\_product}). Under the hypotheses displayed in its signature, \texttt{∃ (Q : Model K.τ) (e : Language.Embedding K.τ T.model.carrier Q.carrier) (w : List Q.carrier) (W : Model K.τ) (φ1 : Language.Embedding K.τ T.model.carrier W.carrier) (φ2 …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_local_product.lean}{AEC/Section10/infra\_10\_7\_local\_product.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 10.7}{Assembly of the proof of result 10.7}}\label{lean:AEC.Section10.infra_10_7_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_tied_tools} (sections/10-geometry.tex, lines 351--357).}\par\smallskip

Both directions of the change-of-base equivalence, at the closed level chosen for the forward direction.

\textbf{Theorem} (\texttt{infra\_10\_7\_remaining}). Under the hypotheses displayed in its signature, \texttt{∃ lam : Cardinal.\{u\}, D.lam0 < lam ∧ ∃ T : Set Cardinal.\{u\}, StrongTail W.eligible T ∧ ∀ (B : PointedModel K D) (N : Model K.τ) (g : Language.Embedding K.τ B.M.carrier …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_remaining.lean}{AEC/Section10/infra\_10\_7\_remaining.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Local character for tp(Z/A\_θ), then the product identities of Proposition 6.12}{Local character for tp(Z/A\_theta), then the product identities of Proposition 6.12}}\label{lean:AEC.Section10.infra_10_7_st_local}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_tied_tools} (sections/10-geometry.tex, lines 351--357).}\par\smallskip

Tied local character (\texttt{infra\_78\_tied\_local}, Proposition 6.13) on the stages below the top of the witnessing chain of \texttt{infra\_10\_7\_st\_chain} (cofinality \texttt{θ > |Z|}) gives a stage \texttt{S0} from which \texttt{tp(Z/A\_θ)} is free. For a block \texttt{j} beyond that stage, each point of \texttt{x\_j} is outside its stage (Lemma 10.1 for the free mark), and \texttt{infra\_10\_7\_local\_product} identifies \texttt{(x\_j, Z)} over \texttt{S0} with \texttt{Z} followed by a fresh product of copies of \texttt{p₀} over a λ₀-model containing \texttt{M₀} and \texttt{Z}. The identification is amalgamated with \texttt{B} over the section (\texttt{infra\_78\_tuple\_amalgam\_large\_categorical}).

\textbf{Theorem} (\texttt{IsProductOverModel.map}). Products of copies of \texttt{p₀} over a λ₀-model are preserved by strong maps of the host.

\textbf{Theorem} (\texttt{infra\_10\_7\_st\_local}). For the witnessing chain of \texttt{infra\_10\_7\_st\_chain}, some copy \texttt{x\_j} is a product of copies of \texttt{p₀} over a λ₀-model containing \texttt{M₀} and \texttt{Z}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_st_local.lean}{AEC/Section10/infra\_10\_7\_st\_local.lean}}\par\smallskip

\subsubsection{\texorpdfstring{In particular D\textasciicircum{}K(x\_j, Z) is determined by p₀ and tp(Z/M₀) (II)}{In particular D\textasciicircum{}K(x\_j, Z) is determined by p0 and tp(Z/M0) (II)}}\label{lean:AEC.Section10.infra_10_7_st_uniq_amalg}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_tied_tools} (sections/10-geometry.tex, lines 351--357).}\par\smallskip

- note: uniqueness of products over one λ₀-model: each entry realizes the unique nonalgebraic extension of p₀ over a model containing the base and the earlier entries (Proposition 10.2: "over every M₀ ≤\_K A ∈ K of size λ₀, there is exactly one nonalgebraic extension of p₀"; Definition 10.3: "independent if its type over M₀ ... is the product of the corresponding copies of p₀"). Two products of the same length over the same λ₀-model have the same type over it; computed in λ₀-sections, so amalgamation at the closed level λ₀ applies.

\textbf{Theorem} (\texttt{infra\_10\_7\_st\_uniq\_amalg}). Two equally long products of copies of \texttt{p₀} over the same λ₀-model \texttt{A}, in λ₀-models \texttt{X} and \texttt{Y}, amalgamate over \texttt{A} with one list sent to the other.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_st_uniq_amalg.lean}{AEC/Section10/infra\_10\_7\_st\_uniq\_amalg.lean}}\par\smallskip

\subsubsection{\texorpdfstring{In particular D\textasciicircum{}K(x\_j, Z) is determined by p₀ and tp(Z/M₀) (IV)}{In particular D\textasciicircum{}K(x\_j, Z) is determined by p0 and tp(Z/M0) (IV)}}\label{lean:AEC.Section10.infra_10_7_st_uniq_section}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_tied_tools} (sections/10-geometry.tex, lines 351--357).}\par\smallskip

- note: a product over a λ₀-model is already a product inside any λ₀-section containing the base, the list and the witnessing models .

\textbf{Theorem} (\texttt{infra\_10\_7\_st\_uniq\_section}). A product \texttt{u} over the λ₀-model \texttt{A} in \texttt{X} is a product inside a λ₀-section of \texttt{X} containing \texttt{A}, \texttt{u}, and any further set \texttt{Ext} of size at most λ₀.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_st_uniq_section.lean}{AEC/Section10/infra\_10\_7\_st\_uniq\_section.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Bounded testing makes their full types equal}{Bounded testing makes their full types equal}}\label{lean:AEC.Section10.infra_10_7_st_testing_level}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 359--364 --- proof of Proposition 10.7}
A known product of the $p^B$ has this same joint diagram with $Z$:
products of free lifts are free lifts of products, and one may
restrict the resulting type to $M_0$ together with $Z$.  Since
$D^\K(x,Z)=D^\K(x_j,Z)$, the two candidate types over $B$ agree on
every test of the uniform comparison size.  Bounded testing makes
their full types equal.  This proves the converse.
\end{sourcequote}

- note: the level-µ case of \texttt{infra\_10\_7\_st\_testing}: when both hosts have the size µ of the base, agreement of the joint diagrams with every test of the uniform comparison size g(ℵ₀)+LS(K) (read below λ₀) gives an amalgam over B identifying the lists. Diagram equality is moved to every test size below µ by \texttt{StableDiagram.same\_relevel} (Prop 4.2), then Theorem 4.11(2) (\texttt{ClosedLevel.exists\_tuple\_amalgam}) applies.

\textbf{Theorem} (\texttt{infra\_10\_7\_st\_testing\_level}). Under the hypotheses displayed in its signature, \texttt{∀ (μ : Cardinal.\{u\}), ClosedLevel K (singleModelData\_of\_categorical K).E (singleModelData\_of\_categorical K).D (singleModelData\_of\_categorical K).g μ → ∀ (B N N₀ : Model …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_st_testing_level.lean}{AEC/Section10/infra\_10\_7\_st\_testing\_level.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A known product of the p\textasciicircum{}B has this same joint diagram with Z: products of free lifts are free lifts of …}{A known product of the p\textasciicircum{}B has this same joint diagram with Z: products of free lifts are free lifts of ...}}\label{lean:AEC.Section10.infra_10_7_st_known}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_st_testing_level} (sections/10-geometry.tex, lines 359--364).}\par\smallskip

This module establishes the following: A known product of the p\textasciicircum{}B has this same joint diagram with Z: products of free lifts are free lifts of products, and one may restrict the resulting type to M₀ together with Z.

\textbf{Theorem} (\texttt{infra\_10\_7\_st\_known}). A known product of the \texttt{p\textasciicircum{}B} (successive free realizations over models containing \texttt{B} and the preceding entries) has product with any test \texttt{Z ⊆ B} of size at most \texttt{λ₀} over \texttt{M₀}: restrict to a λ₀-section of \texttt{B} containing \texttt{M₀} and \texttt{Z}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_st_known.lean}{AEC/Section10/infra\_10\_7\_st\_known.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Since $D^{K}$ (x, Z) $= D^{K} (x_{j},$ Z), the two candidate types over B agree on every test of the …}{Since D\textasciicircum{}K (x, Z) (= D\textasciicircum{}K (x\_j,) Z), the two candidate types over B agree on every test of the ...}}\label{lean:AEC.Section10.infra_10_7_same_type}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_7_st_testing_level} (sections/10-geometry.tex, lines 359--364).}\par\smallskip

The converse's last step "Bounded testing makes their full types equal"  needs the level closed under the testing bounds; our bounded testing (\texttt{TestingBoundAt}) holds only on such levels. So B's level must lie in an unbounded set T ⊆ W.eligible of levels above λ₀ closed under W's testing function (\texttt{general\_tail\_closed\_under}), NOT merely be any eligible level ≥ a threshold.

A list \texttt{xs} independent over \texttt{P(B)} has, over \texttt{B}, the type of a known product \texttt{ys} of copies of \texttt{p\textasciicircum{}B} of the same length: the two extensions amalgamate over \texttt{B} with \texttt{xs} sent to \texttt{ys}.

\textbf{Theorem} (\texttt{infra\_10\_7\_same\_type\_at}). The base-change comparison at a specified closed level. The proof uses the underlying models and their actual common copy, not membership in one fixed-diagram scheme.

\textbf{Theorem} (\texttt{infra\_10\_7\_same\_type}). Under the hypotheses displayed in its signature, \texttt{∃ lam : Cardinal.\{u\}, D.lam0 < lam ∧ ∃ T : Set Cardinal.\{u\}, StrongTail W.eligible T ∧ CountablySupClosed T ∧ ∀ (B : PointedModel K D) (N : Model K.τ) (g : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_7_same_type.lean}{AEC/Section10/infra\_10\_7\_same\_type.lean}}\par\smallskip

\subsection{\texorpdfstring{Eliminating proper extensions with unchanged geometry}{Eliminating proper extensions with unchanged geometry}}\label{sub:10.3}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 369--373}
The obstruction considered here is related to Vaughtian pairs: proper
extensions of the same cardinality with no new realizations of a fixed
nonalgebraic type; compare [GV06], where the type
is based on a limit model.  Here finite marked systems and exact boundary
lifting eliminate the obstruction in the pointed setting.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 375--377}
The next use of the marked construction requires a type prescription
that can be chosen from a fixed set before choosing the common level.
We record the uniformity explicitly.
\end{sourcequote}

\subsubsection{\texorpdfstring{If A is a sufficiently closed pointed model and r is a nonalgebraic singleton type over A, a list c ⊆ A of …}{If A is a sufficiently closed pointed model and r is a nonalgebraic singleton type over A, a list c A of ...}}\label{lean:AEC.Section10.infra_10_8_prescription}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 382--386 --- Lemma 10.8}
\textbf{Lemma 10.8} (Anchoring a singleton type).\enspace There is a fixed cardinal $\beta$, depending on the single-model
template, its singleton comparison bound, and the fixed point, with
the following property.  If $A$ is a sufficiently closed pointed
model and $r$ is a nonalgebraic singleton type over $A$, a list
$c\subseteq A$ of length at most $\beta$ can be named so that:
\end{sourcequote}

\texttt{r\textasciicircum{}B} is computed at \texttt{B the source N1}, \texttt{N2} and the existence host have \texttt{B}'s size. The prescription is the explicit majority rule \texttt{MajorityPrescribed the source prescriptionArity K} (the singleton comparison size). The names are a Lemma 6.9 approximation list of \texttt{r} (\texttt{infra\_10\_8\_extract}); a larger matching \texttt{B} receives the mixed free lift of \texttt{r} along a name-preserving strong map (bounded-diagram homogeneity, \texttt{StableDiagram.exists\_named\_embedding}), a smaller one the restriction of \texttt{r}; nonalgebraicity is Lemma 10.1 through the countable fibres of the names; uniqueness is the singleton comparison bound (\texttt{infra\_10\_7\_st\_testing\_level}) fed by query matching over the names.

\textbf{Theorem} (\texttt{infra\_10\_8\_prescription}). Under the hypotheses displayed in its signature, \texttt{∃ τ : Cardinal.\{u\}, aleph0 ≤ τ ∧ τ < D.lam0 ∧ ∃ T : Set Cardinal.\{u\}, (∀ κ : Cardinal.\{u\}, ∃ μ, κ ≤ μ ∧ μ ∈ T) ∧ CountablySupClosed T ∧ (∀ μ ∈ T, lam ≤ μ) ∧ ∀ (A : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_8_prescription.lean}{AEC/Section10/infra\_10\_8\_prescription.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 10.8}{Assembly of the proof of result 10.8}}\label{lean:AEC.Section10.infra_10_8_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_8_prescription} (sections/10-geometry.tex, lines 382--386).}\par\smallskip

The length bound is chosen first. The prescription, its freeness, and its recurrence are then packaged at every sufficiently closed pointed model.

\textbf{Theorem} (\texttt{infra\_10\_8\_remaining}). Under the hypotheses displayed in its signature, \texttt{∃ β : Cardinal.\{u\}, aleph0 ≤ β ∧ D.lam0 ≤ β ∧ ∃ lam : Cardinal.\{u\}, ∃ hlam : SD.t β ≤ lam, ∃ τ : Cardinal.\{u\}, aleph0 ≤ τ ∧ τ < D.lam0 ∧ ∃ T : Set Cardinal.\{u\}, (∀ κ : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_8_remaining.lean}{AEC/Section10/infra\_10\_8\_remaining.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 388--391 --- Lemma 10.8}
(1)\enspace the joint stabilized diagram of $c,\bar m_0$, together with a
      fixed majority prescription, defines a unique nonalgebraic
      singleton type $r^B$ over every sufficiently closed model $B$
      having that named diagram;
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 392--394 --- Lemma 10.8}
(2)\enspace the prescription at $A$ is $r$, and the family $r^B$ lifts
      freely along arrows preserving the names, including across
      eligible levels;
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 395--396 --- Lemma 10.8}
(3)\enspace the prescription occurs at arbitrarily large eligible
      single-model levels.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 398--399 --- Lemma 10.8}
The possible descriptors obtained this way form a set, with their
length bound independent of $\|A\|$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 403--408 --- proof of Lemma 10.8}
\emph{Proof.}\enspace Fix a sufficiently large uniform testing arity $\tau$ for singleton
types, including the bound needed to apply compact placement to those
tests.  The approximation construction for
Theorem~6.10 gives a list $c=(c_i:i<\beta')$ of
approximations in $A$ that computes $r$ by majority on all these
tests.
\end{sourcequote}

\subsubsection{\texorpdfstring{8 bounds}{8 bounds}}\label{lean:AEC.Section10.infra_10_8_bounds}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 408--413 --- proof of Lemma 10.8}
Its length and all ancillary approximation data can be bounded
by one cardinal $\beta$, independently of the level.  Choose the
length larger than the exception bound for the tests; increase
$\beta$ also to include the fixed point data.  The prescription is
the value attained by all but the permitted number of entries in
$D^\K(c_i,z)$, for each test $z$ of arity at most $\tau$.
\end{sourcequote}

Lemma 10.8: one cardinal \texttt{β} bounding the approximation list, and a level above the stable-diagram threshold for that length.

\textbf{Theorem} (\texttt{infra\_10\_8\_bounds}). Under the hypotheses displayed in its signature, \texttt{∃ β : Cardinal.\{u\}, aleph0 ≤ β ∧ D.lam0 ≤ β ∧ ∃ lam : Cardinal.\{u\}, SD.t β ≤ lam}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_8_bounds.lean}{AEC/Section10/infra\_10\_8\_bounds.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The approximation construction for Theorem 6.10 gives a list c = (c\_i : i < β') of approximations in A that …}{The approximation construction for Theorem 6.10 gives a list c = (c\_i : i < beta') of approximations in A that ...}}\label{lean:AEC.Section10.infra_10_8_extract}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 415--421 --- proof of Lemma 10.8}
Freely lift the actual $r$ to arbitrarily large eligible models
containing $A$.  Query matching over the fixed approximation list
shows that these lifts compute exactly the same majority
prescription.  They are nonalgebraic by
Lemma~10.1.  For another sufficiently closed
pointed $B$ with the same named diagram, embed $B$ into such a larger
instance, respecting the names.
\end{sourcequote}

- note: the names are a Lemma 6.9 approximation sequence (\texttt{exists\_approximationSequence}) of \texttt{r = tp(a/M)} at query size τ = \texttt{prescriptionArity K} with \texttt{τ⁺} entries; Definition 6.8's exception bound is the majority prescription at \texttt{M}. For every strong map \texttt{f : M → B} into a model at a sufficiently closed level \texttt{≥ ‖M‖}, the mixed tied free lift of \texttt{r} along \texttt{f} (Theorem 6.10, \texttt{infra\_78\_tied\_free\_lift\_mixed}) answers every test \texttt{Z ⊆ B} as the entries \texttt{f(c\_i)} do, except on the exceptions of the moved test (\texttt{infra\_78\_move\_query\_mixed}).

\textbf{Theorem} (\texttt{infra\_10\_8\_extract}). Under the hypotheses displayed in its signature, \texttt{∃ (ι : Type u) (c : ι → M.carrier), \#ι = Order.succ (prescriptionArity K) ∧ MajorityPrescribed K lam0 (prescriptionArity K) c gA a ∧ ∀ (B : Model K.τ), K.Mem B → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_8_extract.lean}{AEC/Section10/infra\_10\_8\_extract.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 421--425 --- proof of Lemma 10.8}
This is possible by bounded-diagram
homogeneity and mixed placement.  Restrict the lifted type to that
copy of $B$.  It is nonalgebraic, since its realization is outside the
larger parameter model, and query matching makes its bounded answers
the prescribed ones.
\end{sourcequote}

\subsubsection{\texorpdfstring{The prescription is the value attained by all but the permitted number of entries in D\textasciicircum{}K(c\_i, z), for each …}{The prescription is the value attained by all but the permitted number of entries in D\textasciicircum{}K(c\_i, z), for each ...}}\label{lean:AEC.Section10.infra_10_8_defs}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 427--434 --- proof of Lemma 10.8}
Any two types having these answers are equal by the singleton
comparison bound.  Thus the construction is independent of the
larger instance and the chosen embedding.  A free lift along an arrow
preserving the names has the same prescribed answers: the
approximation evaluation is transported by matching each query over
the named list inside the old base.  Uniqueness therefore identifies
it with the prescribed receiving type.  At $A$ the answers are those
of $r$ by the choice of $c$.
\end{sourcequote}

- note: \texttt{MajorityPrescribed K λ₀ τ c g b}: the realization \texttt{b} of a singleton type over \texttt{B} (strong in \texttt{N} by \texttt{g}) answers every test \texttt{Z ⊆ B} of arity \texttt{≤ τ} (joint diagrams compared below \texttt{λ₀}) as all but at most \texttt{|Z| + ℵ₀} of the named entries \texttt{c\_i} do — Definition 6.8's exception bound. The uniform testing arity is \texttt{prescriptionArity K = g(ℵ₀) + LS(K)}, the comparison size of the singleton comparison bound (Theorem 4.11(2), \texttt{infra\_10\_7\_st\_testing\_level}).

\textbf{Definition} (\texttt{prescriptionArity}). The uniform testing arity τ of Lemma 10.8: the singleton comparison size \texttt{g(ℵ₀) + LS(K)} of Theorem 4.11(2) (\texttt{infra\_10\_7\_st\_testing\_level}).

\textbf{Theorem} (\texttt{prescriptionArity\_aleph0\_le}). Under the hypotheses displayed in its signature, \texttt{aleph0 ≤ prescriptionArity K}.

\textbf{Theorem} (\texttt{LamClosedLevel.prescriptionArity\_lt}). Under the hypotheses displayed in its signature, \texttt{prescriptionArity K < lam0}.

\textbf{Theorem} (\texttt{LamClosedLevel.t\_le}). Above a sufficiently closed level \texttt{λ₀}, every test size below \texttt{λ₀} has its diagram threshold below the model.

\textbf{Definition} (\texttt{MajorityPrescribed}). The realization \texttt{b} (over \texttt{B}, strong in \texttt{N} by \texttt{g}) answers each test \texttt{Z ⊆ B} of arity \texttt{≤ τ} as all named entries \texttt{c\_i} but at most \texttt{|Z| + ℵ₀} of them (Definition 6.8).

\textbf{Theorem} (\texttt{JointAgree.refl}). Under the hypotheses displayed in its signature, \texttt{JointAgree SD μ u u Z Z}.

\textbf{Theorem} (\texttt{JointAgree.map\_iff}). Joint agreement is invariant under strong maps of both hosts.

\textbf{Theorem} (\texttt{MajorityPrescribed.comp}). \textbf{Restriction along a name-preserving map} (Lemma 10.8 (2)): a prescribed realization over \texttt{B'} restricts to a prescribed realization over \texttt{B} along any map carrying the names of \texttt{B} to those of \texttt{B'}.

\textbf{Theorem} (\texttt{MajorityPrescribed.map\_iff}). A prescribed realization is still prescribed after a strong map of its host, and conversely.

\textbf{Theorem} (\texttt{MajorityPrescribed.jointAgree}). More entries than \texttt{τ} leave a common entry outside both exception sets.

\textbf{Theorem} (\texttt{JointAgree.eq\_iff}). At \texttt{ℵ₀}, joint agreement of \texttt{(x, z)} with \texttt{(y, w)} transfers the equality \texttt{x = z}.

\textbf{Theorem} (\texttt{MajorityPrescribed.fiber\_le}). \textbf{Finite fibres of the names} (Lemma 10.1 read backwards): if the prescription is realized outside its base, each value of the names is taken at most \texttt{ℵ₀} times.

\textbf{Theorem} (\texttt{MajorityPrescribed.nonalg}). \textbf{Nonalgebraicity} (Lemma 10.1): when the names have countable fibres and more than \texttt{ℵ₀} entries, a prescribed realization lies outside its base.

\textbf{Theorem} (\texttt{StableDiagram.fiber\_le\_of\_same}). Countable fibres of the names pass along equality of the named diagrams.

\textbf{Theorem} (\texttt{StableDiagram.exists\_named\_embedding}). This is possible by bounded-diagram homogeneity"): equal named diagrams of size \texttt{≤ β} give a strong map from the smaller categoricity-size model to the larger one carrying the names to the names.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_8_defs.lean}{AEC/Section10/infra\_10\_8\_defs.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The named singleton prescription}{The named singleton prescription}}\label{lean:AEC.Section10.NamedMajority}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_8_defs} (sections/10-geometry.tex, lines 427--434).}\par\smallskip

Lemma 10.8 supplies and identifies majority-prescribed points at each named object. Here these levelwise statements give a stationary, tied singleton on the entire named working scheme, including its mixed arrows. Changing the term template does not affect the construction.

\textbf{Definition} (\texttt{Idx}). Canonically ordered singleton coordinates in the universe of the models.

\textbf{Structure} (\texttt{Frame}). Fixed names and the eligible subclass on which the prescription is used.

\textbf{Definition} (\texttt{W}). The named scheme with the caller's choice of term template.

\textbf{Definition} (\texttt{Supply}). The existence and nonalgebraicity part of the levelwise input from 10.8.

\textbf{Definition} (\texttt{Unique}). The levelwise uniqueness input, in the strong-amalgam form of 10.8.

\textbf{Definition} (\texttt{image}). Name the target of an underlying strong map by the images of the source names.

\textbf{Definition} (\texttt{tuple}). Code the actual model \texttt{B}, its base map \texttt{g}, and its point \texttt{b} in the named scheme. The host chart is \texttt{SMObject.ofModelEquiv B hB hc}; the inclusion is that chart after \texttt{g}.

\textbf{Definition} (\texttt{forget}). A construction producing a term of \texttt{TupleOver K oneVertexShape (P).scheme (C.hT.1 hμ) X.base}.

\textbf{Theorem} (\texttt{reflect}). An unnamed amalgam can be enlarged to \texttt{T} and named from either leg: the two choices agree because the legs commute on the base, which contains all the names.

\textbf{Definition} (\texttt{raw}). A construction producing a term of \texttt{TupleOver K oneVertexShape (P).scheme hμ X}.

\textbf{Theorem} (\texttt{raw\_amalgam}). Transport an actual amalgam across the three coding charts.

\textbf{Theorem} (\texttt{raw\_mixed}). Restrict the large host to a section of size \texttt{μ} containing the base image and the point. Apply levelwise uniqueness there, then compose \emph{unnamed} Galois types.

\textbf{Theorem} (\texttt{tied\_of\_along}). A moved query admits \emph{some} arrow carrying it entry by entry: take a small section through the query and use homogeneity at the source level. Restriction along that arrow compares the two joint diagrams, even if the original arrow did not carry the query.

\textbf{Structure} (\texttt{Result}). The bundled output retains a concrete representative for every prescribed realization.

\textbf{Theorem} (\texttt{exists\_result}). The two levelwise clauses of 10.8 yield the named stationary prescription.

\textbf{Definition} (\texttt{build}). Choose the named prescription together with its comparison, stationarity and freshness.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/NamedMajority.lean}{AEC/Section10/NamedMajority.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Construct the named zero stage before choosing a common level}{Construct the named zero stage before choosing a common level}}\label{lean:AEC.Section10.NamedSeedConstruction}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_8_defs} (sections/10-geometry.tex, lines 427--434).}\par\smallskip

\textbf{Theorem} (\texttt{exists\_seed}). Construct the named zero stage before choosing a common level. A matching pair supplies its own target for primeness, via the named isomorphism onto its base.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/NamedSeedConstruction.lean}{AEC/Section10/NamedSeedConstruction.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The two clauses of 10.8(1) needed to choose and compare actual singleton realizations}{The two clauses of 10.8(1) needed to choose and compare actual singleton realizations}}\label{lean:AEC.Section10.NamedDescriptors}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 436--440 --- proof of Lemma 10.8}
The list lengths have a fixed set bound.  Their stabilized diagrams,
the fixed testing arity, and the majority rule range over a set of
descriptors.  Only descriptors realized at arbitrarily high eligible
single-model levels are needed; the preceding construction proves
that the descriptor extracted from an actual $r$ has this property.
\end{sourcequote}

\textbf{Structure} (\texttt{Provides}). The two clauses of 10.8(1) needed to choose and compare actual singleton realizations.

\textbf{Theorem} (\texttt{majority\_reindex}). Under the hypotheses displayed in its signature, \texttt{MajorityPrescribed K lam0 τ (c ∘ e) g b}.

\textbf{Theorem} (\texttt{Provides.reindex}). Under the hypotheses displayed in its signature, \texttt{Provides lam0 τ (c ∘ e)}.

\textbf{Structure} (\texttt{Levels}). The levels for reading an anchor, all chosen before the bad pair.

\textbf{Structure} (\texttt{Descriptor}). A set-sized code: even the arity is coded inside one fixed set. The hull is coded on the standard carrier at \texttt{κ}, not by a model in the next universe.

\textbf{Definition} (\texttt{Descriptor.names}). A construction producing a term of \texttt{d.S ⊕ D.M0.carrier → d.G.model.carrier}.

\textbf{Definition} (\texttt{Anchored}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{Matches}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{code\_names}). Put the joint list in a hull of size \texttt{κ} and code that hull without altering any name, even when two positions of the list have the same value.

\textbf{Theorem} (\texttt{exists\_levels}). The small family of anchored descriptors covers every actual pair at its level. The level of the hull and the family of codes are fixed \emph{before} extracting names.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/NamedDescriptors.lean}{AEC/Section10/NamedDescriptors.lean}}\par\smallskip

\subsubsection{\texorpdfstring{First name the joint diagram by 5.7; then fix those labelled entries in the presentation}{First name the joint diagram by 5.7; then fix those labelled entries in the presentation}}\label{lean:AEC.Section10.NamedRootScheme}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 441--445 --- proof of Lemma 10.8}
The named diagram itself can be witnessed at one fixed eligible
level large enough for arity $\beta$, by saturation for diagrams from
larger levels.  Proposition~5.7 therefore applies
with a lower threshold depending on $\beta$ and the original working
scheme, rather than on $\|A\|$.
\end{sourcequote}

\textbf{Theorem} (\texttt{names\_lt}). Under the hypotheses displayed in its signature, \texttt{\#(d.S ⊕ D.M0.carrier) < L.κ}.

\textbf{Definition} (\texttt{baseScheme}). An auxiliary construction, as displayed in the listing.

\textbf{Definition} (\texttt{W}). An auxiliary construction, as displayed in the listing.

\textbf{Definition} (\texttt{marks}). A construction producing a term of \texttt{DistinguishedData (W L d F)}.

\textbf{Theorem} (\texttt{arrows}). Under the hypotheses displayed in its signature, \texttt{Section8Arrows (W L d F) (marks L d F)}.

\textbf{Theorem} (\texttt{iso}). Under the hypotheses displayed in its signature, \texttt{ComponentwiseIso (W L d F)}.

\textbf{Theorem} (\texttt{exists\_template}). First name the joint diagram by 5.7; then fix those labelled entries in the presentation. Neither change of template changes the objects or their arrows.

\textbf{Theorem} (\texttt{object\_nonempty}). Under the hypotheses displayed in its signature, \texttt{Nonempty ((W L d F).Object μ hμ)}.

\textbf{Theorem} (\texttt{place}). Every realization of the named diagram is an image of the coded hull, on the specified entries. The hull itself need not belong to the named scheme's levels.

\textbf{Definition} (\texttt{copy}). An auxiliary construction, as displayed in the listing.

\textbf{Theorem} (\texttt{copy\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (copy (F := F) X)}.

\textbf{Theorem} (\texttt{copy\_eq}). Under the hypotheses displayed in its signature, \texttt{copy (F := F) X m = (X.names (.inr m)).2}.

\textbf{Theorem} (\texttt{provides}). Under the hypotheses displayed in its signature, \texttt{Provides D.lam0 L.τ (fun i => (X.names (.inl i)).2)}.

\textbf{Theorem} (\texttt{match\_iso}). Pointed categoricity, including the list, takes any named base at the level of the witness onto \texttt{A}. This is an isomorphism, not merely an embedding.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/NamedRootScheme.lean}{AEC/Section10/NamedRootScheme.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 445--447 --- proof of Lemma 10.8}
In particular, extracting the names
from a model of size $\lambda$ does not require moving above
$\lambda$ in order to use the pointed working scheme at that level.
\end{sourcequote}

\subsubsection{\texorpdfstring{There is a sufficiently large cardinal $λ > λ_{0}$ such that there is no proper strong inclusion \$ A <\_\{K\} …}{There is a sufficiently large cardinal lambda > lambda\_0 such that there is no proper strong inclusion A <\_K ...}}\label{lean:AEC.Section10.infra_10_9_bad_pair}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 452--454 --- Theorem 10.9}
\textbf{Theorem 10.9} (No proper pair with unchanged points at one level).\enspace There is a sufficiently large cardinal $\lambda>\lambda_0$ such that
there is no proper strong inclusion $A<_\K B$ of pointed models of
size $\lambda$ with $P(A)=P(B)$.
\end{sourcequote}

- note: assembly of the three parts of the proof: the colimit \texttt{N} of size µ with at most λ points (\texttt{infra\_10\_9\_colimit}), the tower over \texttt{N} with more than λ points (\texttt{infra\_10\_9\_tower}), and pointed categoricity at µ identifying the two over \texttt{M₀} (\texttt{infra\_10\_9\_compare}).

\textbf{Theorem} (\texttt{infra\_10\_9\_bad\_pair}). Under the hypotheses displayed in its signature, \texttt{∃ lam : Cardinal.\{u\}, D.lam0 < lam ∧ ls K ≤ lam ∧ ∀ (A B : PointedModel K D) (f : Language.Embedding K.τ A.M.carrier B.M.carrier), K.Strong f → f.comp A.copy = B.copy → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_9_bad_pair.lean}{AEC/Section10/infra\_10\_9\_bad\_pair.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 10.9}{Assembly of the proof of result 10.9}}\label{lean:AEC.Section10.infra_10_9_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_9_bad_pair} (sections/10-geometry.tex, lines 452--454).}\par\smallskip

A bad pair produces two pointed models of equal size whose point-set cardinals disagree, while any isomorphism over \texttt{M₀} preserves that cardinal.

\textbf{Theorem} (\texttt{infra\_10\_9\_remaining}). Under the hypotheses displayed in its signature, \texttt{∃ lam : Cardinal.\{u\}, D.lam0 < lam ∧ ls K ≤ lam ∧ ∀ (A B : PointedModel K D) (f : Language.Embedding K.τ A.M.carrier B.M.carrier), K.Strong f → f.comp A.copy = B.copy → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_9_remaining.lean}{AEC/Section10/infra\_10\_9\_remaining.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Root data belonging to the descriptor, not to the putative pair}{Root data belonging to the descriptor, not to the putative pair}}\label{lean:AEC.Section10.NamedChainSeed}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 458--465 --- proof of Theorem 10.9}
\emph{Proof.}\enspace Take the set of anchored descriptors from
Lemma~10.8.  Choose $\lambda$ at a common level
for all finite marked constructions for these descriptors, using
Theorem~13.5.  Require also all the relevant
single-model and pointed bounds, and $\lambda>\lambda_0+\beta$.
This is a choice uniform in the possible descriptor.  In particular
the choice does not depend on a pair that might later be assumed to
exist.
\end{sourcequote}

\textbf{Structure} (\texttt{Seed}). Root data belonging to the descriptor, not to the putative pair. \texttt{target} only uses the pair at its own level and makes no demand that the target be dominated.

\textbf{Definition} (\texttt{Seed.chain}). An auxiliary construction, as displayed in the listing.

\textbf{Definition} (\texttt{Exact}). Exactness and the one-step property must use the \emph{same} chain at every depth.

\textbf{Definition} (\texttt{OneStep}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{Seed.oneStep\_levels}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass s.C.W.eligible T ∧ ∀ μ ∈ T, ∀ (A B : PointedModel K D) (f : Language.Embedding K.τ A.M.carrier B.M.carrier) (a : B.M.carrier), Matches L d A B f a …}.

\textbf{Theorem} (\texttt{uniform}). One countable intersection per descriptor (7.5 and 9.8 at every depth), followed by the small intersection over descriptors. \texttt{Option} also covers an empty family.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/NamedChainSeed.lean}{AEC/Section10/NamedChainSeed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Choose λ at a common level for all finite marked constructions for these descriptors.  (II)}{Choose lambda at a common level for all finite marked constructions for these descriptors. (II)}}\label{lean:AEC.Section10.infra_10_9_cube_level_exists}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.NamedChainSeed} (sections/10-geometry.tex, lines 458--465).}\par\smallskip

- note: the cube part of the proof of Theorem 10.9  132–150): the uniform choice of \texttt{λ} and the marked constructions \texttt{C\_n} at \texttt{λ}, packaged as a \texttt{CubeLevel}. Assembly: the named chain (\texttt{infra\_10\_9\_named\_chain}) and the reading of its \texttt{CubeLevel} (\texttt{NamedChainAt.toCubeLevel}).

\textbf{Theorem} (\texttt{infra\_10\_9\_cube\_level\_exists}). There is \texttt{λ > λ₀}, chosen uniformly before any pair, such that every proper strong pointed pair of size \texttt{λ} with unchanged points yields the marked constructions \texttt{C\_n} at \texttt{λ} (\texttt{CubeLevel}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_9_cube_level_exists.lean}{AEC/Section10/infra\_10\_9\_cube\_level\_exists.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Choose λ at a common level for all finite marked constructions for these descriptors.  (I)}{Choose lambda at a common level for all finite marked constructions for these descriptors. (I)}}\label{lean:AEC.Section10.infra_10_9_coherent}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.NamedChainSeed} (sections/10-geometry.tex, lines 458--465).}\par\smallskip

- note: the cube part of the proof of Theorem 10.9  132–154), from the uniform choice of \texttt{λ} to the coherent finite systems, read at the top vertices (\texttt{PointedFaceSystem}). Assembled from the marked constructions at \texttt{λ} (\texttt{infra\_10\_9\_cube\_level\_exists}) and the construction of the coherent systems from them (\texttt{infra\_10\_9\_faces}).

\textbf{Theorem} (\texttt{infra\_10\_9\_coherent}). There is \texttt{λ > λ₀}, chosen uniformly before any pair, such that every proper strong pointed pair of size \texttt{λ} with unchanged points yields coherent finite marked systems whose top vertices have size at most \texttt{λ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_9_coherent.lean}{AEC/Section10/infra\_10\_9\_coherent.lean}}\par\smallskip

\subsubsection{\texorpdfstring{We work in the pointed scheme also naming this list, with its fixed joint diagram. Write}{We work in the pointed scheme also naming this list, with its fixed joint diagram. Write}}\label{lean:AEC.Section10.infra_10_9_chain_root}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 467--473 --- proof of Theorem 10.9}
Suppose toward a contradiction that $A<_\K B$ is such a pair, and
choose $a\in B\setminus A$.  Apply
Lemma~10.8 to $r=\tp(a/A)$ and name its list
$c$.  We work in the pointed scheme also naming this list, with its
fixed joint diagram.  Write $\mathcal C_n$ for its $n$-fold marked
iteration with the root prescription $r$, as in
Theorem~9.3.
\end{sourcequote}

- note: the distinguished copy of \texttt{M₀} in the root of every \texttt{C\_n} object. It is a fixed name of the pointed scheme, so it is a root mark of \texttt{C\_0}, and the lower-layer marks of \texttt{C\_\{n+1\}} carry it to the root of every later object (\texttt{rootCopyAt}). Permitted arrows preserve marks, so they carry the copy (\texttt{rootCopyAt\_natural}). Comparing occurrences in the top vertex ("top calculus") reads the root copy of an object through its upper layer (\texttt{top\_root\_upper}).

\textbf{Theorem} (\texttt{FaceFamily.sigma\_incl\_eq}). Under the hypotheses displayed in its signature, \texttt{(⟨s, x⟩ : Σ s : Set (Fin n), (F.obj s).carrier) = ⟨t, F.incl h x⟩}.

\textbf{Theorem} (\texttt{FaceFamily.incl\_bijective\_of\_eq}). Under the hypotheses displayed in its signature, \texttt{Function.Bijective (F.incl h)}.

\textbf{Theorem} (\texttt{inPointSet\_reflect}). A bijective strong map of pointed models reflects P-points.

\textbf{Theorem} (\texttt{fresh\_index\_of\_sameType}). The index-tracking form of the freshness transfer: a tuple of the same Galois type as a tuple whose \texttt{k}-th entry is new has a new \texttt{k}-th entry.

\textbf{Theorem} (\texttt{Layer.lower\_root}). Under the hypotheses displayed in its signature, \texttt{(L.vmap ⟨∅⟩).down = ∅}.

\textbf{Theorem} (\texttt{Layer.upper\_root}). Under the hypotheses displayed in its signature, \texttt{(L.vmap ⟨∅⟩).down = \{Fin.last n\}}.

\textbf{Theorem} (\texttt{Layer.upper\_top}). Under the hypotheses displayed in its signature, \texttt{(L.vmap ⟨Set.univ⟩).down = Set.univ}.

\textbf{Theorem} (\texttt{Layer.top\_pullOcc}). \textbf{Top calculus for a layer.} The top image of a layer occurrence, read in the successor object, is its top image in the layer carried by the comparison isomorphism at the top.

\textbf{Theorem} (\texttt{AxisMark.top\_pullOcc}). \textbf{Top calculus for the vertical edge.} A lower-layer occurrence and its image under the vertical inclusion have the same top image.

\textbf{Definition} (\texttt{rootCopyAt}). \textbf{The distinguished copy of \texttt{M₀} in the root of a \texttt{C\_n} object.} In \texttt{C\_0} it is the named copy; in \texttt{C\_\{n+1\}} it is the copy of the lower layer, read at the root.

\textbf{Theorem} (\texttt{rootCopyAt\_strong}). Under the hypotheses displayed in its signature, \texttt{∀ (n : ℕ) \{μ : Cardinal.\{u\}\} \{hμ : μ ∈ (N.ch.C n).W.eligible\} (X : (N.ch.C n).W.Object μ hμ), K.Strong (N.rootCopyAt n X)}.

\textbf{Theorem} (\texttt{rootCopyAt\_delta}). Under the hypotheses displayed in its signature, \texttt{∀ (n : ℕ) \{μ : Cardinal.\{u\}\} \{hμ : μ ∈ (N.ch.C n).W.eligible\} (X : (N.ch.C n).W.Object μ hμ), D.Delta (((N.ch.C n).faces hμ X).obj ∅) (N.rootCopyAt n X)}.

\textbf{Theorem} (\texttt{rootCopyAt\_mark}). The copy of \texttt{M₀} consists of root marks of kind \texttt{nameKind}.

\textbf{Theorem} (\texttt{dat\_root\_eq}). A root mark of kind \texttt{nameKind a} is the copy of \texttt{a}.

\textbf{Theorem} (\texttt{rootCopyAt\_natural}). \textbf{Permitted arrows carry the copy of \texttt{M₀}.}

\textbf{Theorem} (\texttt{top\_root\_pull}). The root copy of a successor object, read in the top through its upper layer.

\textbf{Theorem} (\texttt{top\_root\_upper}). Under the hypotheses displayed in its signature, \texttt{((N.ch.C (n + 1)).faces hμ A).top ⟨∅, N.rootCopyAt (n + 1) A a⟩ = ((N.ch.C (n + 1)).faces hμ A).incl (Set.subset\_univ \_) (((N.ch.step n).upper.iso A ⟨Set.univ⟩).symm …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_9_chain_root.lean}{AEC/Section10/infra\_10\_9\_chain\_root.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Choose λ at a common level for all finite marked constructions for these descriptors.  (III)}{Choose lambda at a common level for all finite marked constructions for these descriptors. (III)}}\label{lean:AEC.Section10.infra_10_9_named_chain}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 475--482 --- proof of Theorem 10.9}
Every one-step all-dominated increment of this scheme has no new
$P$-points.  Indeed, pointed categoricity carries its base, including
the named list $c$, onto $A$.  Transporting the witness $A<_\K B$
back gives an extension with a realization of the required $r$ and
unchanged $P$.  Primeness embeds the all-dominated increment into
that extension over its base and mark.  Since strong maps preserve
and reflect $P$ and fix the base, the increment has exactly the base
points.
\end{sourcequote}

- note: the named chain \texttt{C\_0, C\_1, …} at the uniform level \texttt{λ} (\texttt{NamedChainAt}): Theorem 9.8 at \texttt{λ} for every \texttt{C\_n}, the names (the copy of \texttt{M₀}) as root marks of \texttt{C\_0}, the nonalgebraic component of the prescription, and the one-step claim. \texttt{infra\_10\_9\_cube\_level\_of\_chain} reads the \texttt{CubeLevel} off it.

\textbf{Structure} (\texttt{NamedChainAt}). \textasteriskcentered{}\textasteriskcentered{}The named marked constructions at one level \texttt{λ the source W}, \texttt{r}, \texttt{ch}: the pointed scheme also naming the list \texttt{c} of Lemma 10.8, its root prescription \texttt{r}, and the marked iterations \texttt{C\_0 → C\_1 → …} of Theorem 9.3 (\texttt{CubeChain}). \texttt{λ} is a level of every \texttt{C\_n} (\texttt{mem}). \textasteriskcentered{} \texttt{exact}: Theorem 9.8 for every \texttt{C\_n} at \texttt{λ}, the common level chosen before the pair. \textasteriskcentered{} \texttt{nameLabel}, \texttt{copy}: the names. The distinguished copy of \texttt{M₀} is part of the named data, so its entries are root marks of \texttt{C\_0} (\texttt{copy\_mark}), with the pointed copy invariant. \textasteriskcentered{} \texttt{axisIdx}, \texttt{fresh}: the component of the prescription that realizes the nonalgebraic type. In a one-step increment it lies outside the base ("the old mark is the nonalgebraic mark of that layer and is outside its root"). \textasteriskcentered{} \texttt{one\_step}: "Every one-step all-dominated increment of this scheme has no new P-points."

\textbf{Theorem} (\texttt{chainAt\_of\_seed}). Under the hypotheses displayed in its signature, \texttt{Nonempty (NamedChainAt K D μ)}.

\textbf{Theorem} (\texttt{infra\_10\_9\_named\_chain}). There is \texttt{λ > λ₀}, chosen uniformly before any pair, such that every proper strong pointed pair of size \texttt{λ} with unchanged points yields the named marked constructions \texttt{C\_n} at \texttt{λ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_9_named_chain.lean}{AEC/Section10/infra\_10\_9\_named\_chain.lean}}\par\smallskip

\subsubsection{\texorpdfstring{By induction on n, using the projections of Theorem 9.3 and downward absoluteness of P, the}{By induction on n, using the projections of Theorem 9.3 and downward absoluteness of P, the}}\label{lean:AEC.Section10.infra_10_9_chain_points}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 484--490 --- proof of Theorem 10.9}
It follows by induction that the $P$-points in the top of every
$\mathcal C_n$ object are precisely those in its root.  For the
induction step, its lower and upper layers are $\mathcal C_{n-1}$
objects and hence each has the points of its own root.  Projection
onto the new axis is a valid one-step marked increment by
Theorem~9.3.  The two roots therefore have the
same points, proving the assertion for the entire object.
\end{sourcequote}

- note: the induction (\texttt{points}). The top of a \texttt{C\_\{n+1\}} object \texttt{A} is the top of its upper layer, so a P-point of \texttt{A} lies in the root of the upper layer (induction hypothesis), i.e. in the last-axis face of \texttt{A}. That face is the top of the one-axis object retaining the last axis (Theorem 9.3, \texttt{infra\_9\_3\_retained\_objects}). The point is a P-point there by downward absoluteness (\texttt{infra\_10\_10\_inPoint\_down}), hence in its root by the one-step claim (\texttt{points\_one}), which is the root of \texttt{A}.

\textbf{Definition} (\texttt{topCopy}). The copy of \texttt{M₀}, read in the top vertex.

\textbf{Theorem} (\texttt{topCopy\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (N.topCopy X)}.

\textbf{Theorem} (\texttt{topCopy\_delta}). Under the hypotheses displayed in its signature, \texttt{D.Delta ((N.faces X).obj Set.univ) (N.topCopy X)}.

\textbf{Definition} (\texttt{topPointed}). The top of a \texttt{C\_n} object at \texttt{λ} with its copy of \texttt{M₀}.

\textbf{Theorem} (\texttt{points\_one}). \textbf{One axis.} The top of a one-axis object is the root of its upper layer, the target of a one-step all-dominated increment; it has no new P-points.

\textbf{Theorem} (\texttt{points}). \textbf{The P-points in the top of every \texttt{C\_n} object are those in its root.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_9_chain_points.lean}{AEC/Section10/infra\_10\_9\_chain\_points.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For each n < ω choose an object $J_{n} ∈ C_{n}.$ }{For each n < omega choose an object J\_n C\_n.}}\label{lean:AEC.Section10.infra_10_9_cube_level_of_chain}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_9_chain_points} (sections/10-geometry.tex, lines 484--490).}\par\smallskip

- note: the marked constructions \texttt{C\_n} at \texttt{λ} (\texttt{CubeLevel}), read off the named chain (\texttt{NamedChainAt}). Each field is proved from the chain: \textasteriskcentered{} \texttt{extend}: Theorem 9.8 at \texttt{λ} (\texttt{NamedChainAt.extend}); \textasteriskcentered{} \texttt{restrict}: Theorem 9.3, retained axes (\texttt{infra\_9\_3\_retained\_objects}); \textasteriskcentered{} \texttt{rootCopy}: the named copy of \texttt{M₀}, carried along the lower layers (\texttt{rootCopyAt}); \textasteriskcentered{} \texttt{points}: the induction on \texttt{n} (\texttt{NamedChainAt.points}); \textasteriskcentered{} \texttt{axis\_mark}, \texttt{axis\_distinct}: the nonalgebraic component (\texttt{chain\_axis}).

\textbf{Definition} (\texttt{toCubeLevel}). A construction producing a term of \texttt{CubeLevel K D lam}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_9_cube_level_of_chain.lean}{AEC/Section10/infra\_10\_9\_cube\_level\_of\_chain.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For each n < ω choose an object $J_{n} ∈ C_{n}.$ For every s ⊆ \{1,..., n\} choose an (I)}{For each n < omega choose an object J\_n C\_n. For every s 1,..., n choose an (I)}}\label{lean:AEC.Section10.infra_10_9_chain_extend}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 492--499 --- proof of Theorem 10.9}
We next construct coherent finite systems.  For each $n<\omega$
choose an object $J_n\in\mathcal C_n$.  For every
$s\subseteq\{1,\dots,n\}$ choose an isomorphism
\[
e_{n,s}:J_{|s|}\longrightarrow P_sJ_n
\]
such that these maps commute with all further face projections, using
the increasing identifications of finite index sets.
\end{sourcequote}

- note: the objects and marks of the named chain at \texttt{λ}, read in subset coordinates, and Theorem 9.8 at \texttt{λ} in the form used by the coherent systems (\texttt{CubeLevel.extend}). The kind conditions give \texttt{BoundaryMap.PreservesMarks}; the structural isomorphism of Theorem 9.8 is a permitted componentwise bijection, hence a face isomorphism carrying all marks.

\textbf{Definition} (\texttt{Obj}). The \texttt{C\_n} objects at \texttt{λ}.

\textbf{Definition} (\texttt{faces}). The face family of a \texttt{C\_n} object at \texttt{λ}.

\textbf{Definition} (\texttt{idx}). The marks of a \texttt{C\_n} object at \texttt{λ}.

\textbf{Definition} (\texttt{occ}). A mark, read in subset coordinates.

\textbf{Definition} (\texttt{kind}). The kind of a mark: a root name or a component of an axis mark.

\textbf{Theorem} (\texttt{mark\_ext}). Under the hypotheses displayed in its signature, \texttt{i = j}.

\textbf{Theorem} (\texttt{card\_top}). Under the hypotheses displayed in its signature, \texttt{Model.card ((N.faces X).obj Set.univ) ≤ lam}.

\textbf{Theorem} (\texttt{extend}). A boundary isomorphism carrying the proper marks kind by kind extends to a face isomorphism carrying all marks.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_9_chain_extend.lean}{AEC/Section10/infra\_10\_9\_chain\_extend.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For each n < ω choose an object $J_{n} ∈ C_{n}.$ For every s ⊆ \{1,..., n\} choose an (II)}{For each n < omega choose an object J\_n C\_n. For every s 1,..., n choose an (II)}}\label{lean:AEC.Section10.infra_10_9_cube_level}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_9_chain_extend} (sections/10-geometry.tex, lines 492--499).}\par\smallskip

- note: the data of the marked constructions \texttt{C\_n} at the chosen level \texttt{λ} that the coherent systems use (\texttt{CubeLevel}).

\textbf{Structure} (\texttt{CubeLevel}). \textasteriskcentered{}\textasteriskcentered{}The marked constructions at one level \texttt{λ the source C\_n} at \texttt{λ} that the construction of the coherent systems \texttt{e\_\{n,s\}} uses.

\texttt{Obj n}, \texttt{faces}: the \texttt{C\_n} objects at \texttt{λ} and their face families. All vertices have size \texttt{λ}. \textasteriskcentered{} Marks: \texttt{occ X i} is the \texttt{i}-th mark of \texttt{X}, an occurrence at a vertex. Its label is the pair of its vertex and its \texttt{kind}, and labels are injective (\texttt{mark\_ext}). For the iterated construction the kinds are the root names and the components of the axis marks. A name sits at every vertex, and the axis-\texttt{k} mark sits at the vertices whose least axis is \texttt{k}. \textasteriskcentered{} \texttt{extend} is \textbf{Theorem 9.8} at \texttt{λ}. A boundary isomorphism \texttt{∂X ≅ ∂Y} that carries the proper marks label by label extends to a face isomorphism \texttt{X ≅ Y} that carries all marks. \textasteriskcentered{} \texttt{restrict} is \textbf{Theorem 9.3}, retained axes. Retaining the axes listed by \texttt{u} gives a \texttt{C\_m} object \texttt{P\_u X}. Its marks are the marks of \texttt{X} located in that face, with the vertex read through \texttt{u}. \textasteriskcentered{} \texttt{rootCopy}: the distinguished copy of \texttt{M₀} is part of the fixed names of the pointed scheme. These are marks of kind \texttt{nameKind a} at the root. \textasteriskcentered{} \texttt{points}: "the P-points in the top of every \texttt{C\_n} object are precisely those in its root." \textasteriskcentered{} \texttt{axisKind}: one component of the axis mark. A one-axis object has it at its top vertex. In a two-axis object the marks of axes \texttt{0} and \texttt{1} are different in the top: "its new mark lies in the root of its upper one-axis layer, whereas the old mark is the nonalgebraic mark of that layer and is outside its root."

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_9_cube_level.lean}{AEC/Section10/infra\_10\_9\_cube\_level.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For each n < ω choose an object $J_{n} ∈ C_{n}.$ For every s ⊆ \{1,..., n\} choose an (IV)}{For each n < omega choose an object J\_n C\_n. For every s 1,..., n choose an (IV)}}\label{lean:AEC.Section10.infra_10_9_faces}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_9_chain_extend} (sections/10-geometry.tex, lines 492--499).}\par\smallskip

- note: the construction of the coherent systems from the marked constructions at \texttt{λ} (\texttt{CubeLevel}), read at the top vertices (\texttt{PointedFaceSystem}).

\textbf{Definition} (\texttt{embFactor}). Factor an embedding through another one whose range contains its range.

\textbf{Theorem} (\texttt{embFactor\_spec}). Under the hypotheses displayed in its signature, \texttt{b (embFactor a b h x) = a x}.

\textbf{Theorem} (\texttt{comp\_embFactor}). Under the hypotheses displayed in its signature, \texttt{b.comp (embFactor a b h) = a}.

\textbf{Theorem} (\texttt{fin\_self\_eq}). A strictly increasing self-map of \texttt{Fin m} is the identity.

\textbf{Theorem} (\texttt{fin\_le\_of\_emb}). Under the hypotheses displayed in its signature, \texttt{l ≤ m}.

\textbf{Theorem} (\texttt{exists\_enum}). A proper face of \texttt{m} axes is listed increasingly by fewer than \texttt{m} axes.

\textbf{Theorem} (\texttt{exists\_factor\_emb}). An increasing map whose range lies in the range of another factors through it.

\textbf{Theorem} (\texttt{image\_trans}). Under the hypotheses displayed in its signature, \texttt{(w.trans u) '' s = u '' (w '' s)}.

\textbf{Theorem} (\texttt{\_root\_.AEC.FaceFamily.exists\_incl\_of\_eq}). Move an element of a face to an equal face, keeping its image in a common larger vertex.

\textbf{Theorem} (\texttt{\_root\_.AEC.FaceFamily.occ\_ext}). Two occurrences at the same vertex with the same top image are equal.

\textbf{Definition} (\texttt{Top}). The top vertex of the chosen \texttt{J\_n}.

\textbf{Definition} (\texttt{topMark}). The top image of the \texttt{i}-th mark of \texttt{J\_n}.

\textbf{Structure} (\texttt{GoodMap}). A top map \texttt{J\_m → J\_n} along \texttt{u}: the top component of a mark-preserving \texttt{J\_m ≅ P\_u J\_n} followed by the inclusion of that face.

\textbf{Definition} (\texttt{Lvl}). The top maps out of \texttt{J\_k}, along every increasing \texttt{u : Fin k ↪o Fin n}.

\textbf{Structure} (\texttt{Stage}). The coherent top maps out of all \texttt{J\_k} with \texttt{k < m}.

\textbf{Theorem} (\texttt{Stage.indep}). Equal images under two coherent maps into \texttt{J\_m} stay equal after any further face map.

\textbf{Definition} (\texttt{enumK}). The number of axes listing a proper face.

\textbf{Theorem} (\texttt{enumK\_lt}). Under the hypotheses displayed in its signature, \texttt{enumK t ht < m}.

\textbf{Definition} (\texttt{enumW}). The increasing list of a proper face.

\textbf{Theorem} (\texttt{enumW\_image}). Under the hypotheses displayed in its signature, \texttt{enumW t ht '' Set.univ = t}.

\textbf{Theorem} (\texttt{isProper\_image}). Under the hypotheses displayed in its signature, \texttt{IsProper (w '' Set.univ)}.

\textbf{Theorem} (\texttt{yTop\_top}). The top of a retained face, read in the top of the original family.

\textbf{Theorem} (\texttt{yTop\_incl}). Under the hypotheses displayed in its signature, \texttt{G.incl (Set.subset\_univ (u '' t)) (ι.on t (FY.incl hst y)) = G.incl (Set.subset\_univ (u '' s)) (ι.on s y)}.

\textbf{Theorem} (\texttt{down\_ex}). Under the hypotheses displayed in its signature, \texttt{∃ y, s.Φ (enumK t ht) (enumK\_lt t ht) m (enumW t ht) y = (M.faces (J m)).incl (Set.subset\_univ t) x}.

\textbf{Definition} (\texttt{down}). A proper face of \texttt{J\_m}, read in the top of its own \texttt{J\_k} through the chosen coherent map.

\textbf{Theorem} (\texttt{down\_spec}). Under the hypotheses displayed in its signature, \texttt{s.Φ (enumK t ht) (enumK\_lt t ht) m (enumW t ht) (s.down t ht x) = (M.faces (J m)).incl (Set.subset\_univ t) x}.

\textbf{Theorem} (\texttt{down\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (s.down t ht)}.

\textbf{Definition} (\texttt{yTop}). A proper face of a retained object, read in the top of \texttt{J\_n}.

\textbf{Theorem} (\texttt{yTop\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (yTop u ι t)}.

\textbf{Theorem} (\texttt{bmap\_ex}). Under the hypotheses displayed in its signature, \texttt{∃ y, yTop u ι t y = ((s.Φ (enumK t ht) (enumK\_lt t ht) n ((enumW t ht).trans u)).comp (s.down t ht)) x}.

\textbf{Definition} (\texttt{bmap}). The boundary map \texttt{∂J\_m → ∂Y} assembled from the coherent maps on the proper faces.

\textbf{Theorem} (\texttt{bmap\_spec}). Under the hypotheses displayed in its signature, \texttt{yTop u ι t ((s.bmap u ι).onFace ht x) = s.Φ (enumK t ht) (enumK\_lt t ht) n ((enumW t ht).trans u) (s.down t ht x)}.

\textbf{Theorem} (\texttt{bmap\_iso}). Under the hypotheses displayed in its signature, \texttt{IsBoundaryIso (s.bmap u ι)}.

\textbf{Theorem} (\texttt{bmap\_fwd}). Under the hypotheses displayed in its signature, \texttt{∃ j : M.idx Y, M.kind Y j = M.kind (J m) i ∧ M.occ Y j = ⟨(M.occ (J m) i).1, (s.bmap u ι).onFace hp (M.occ (J m) i).2⟩}.

\textbf{Theorem} (\texttt{bmap\_bwd}). Under the hypotheses displayed in its signature, \texttt{∃ i : M.idx (J m), M.kind (J m) i = M.kind Y j ∧ (M.occ (J m) i).1 = (M.occ Y j).1}.

\textbf{Theorem} (\texttt{Stage.exists\_next}). Given coherent top maps out of all \texttt{J\_k} with \texttt{k < m}, every \texttt{u : Fin m ↪o Fin n} gets a top map out of \texttt{J\_m}. For a proper face it is forced by the earlier maps; Theorem 9.8 (\texttt{extend}) fills in the top vertex.

\textbf{Definition} (\texttt{Stage.nextLvl}). The new level of top maps chosen by \texttt{Stage.exists\_next}.

\textbf{Theorem} (\texttt{Stage.nextLvl\_spec}). Under the hypotheses displayed in its signature, \texttt{M.GoodMap J u (s.nextLvl n u) ∧ (∀ l (hl : l < m) (w : Fin l ↪o Fin m) x, s.Φ l hl n (w.trans u) x = s.nextLvl n u (s.Φ l hl m w x)) ∧ (∀ (h : m = n) x, s.nextLvl n u x …}.

\textbf{Definition} (\texttt{Stage.extLvl}). Add the level \texttt{m} to the levels below \texttt{m}.

\textbf{Theorem} (\texttt{Stage.extLvl\_lt}). Under the hypotheses displayed in its signature, \texttt{s.extLvl N k hk = s.Φ k h}.

\textbf{Theorem} (\texttt{Stage.extLvl\_self}). Under the hypotheses displayed in its signature, \texttt{s.extLvl N m hm = N}.

\textbf{Definition} (\texttt{Stage.next}). One more level of coherent top maps.

\textbf{Definition} (\texttt{stages}). The stages of coherent top maps, by induction on the number of levels.

\textbf{Theorem} (\texttt{stages\_agree}). Under the hypotheses displayed in its signature, \texttt{∀ (m k : ℕ) (hk : k < m), (M.stages J m).Φ k hk = (M.stages J (k + 1)).Φ k (Nat.lt\_succ\_self k)}.

\textbf{Definition} (\texttt{fam}). The coherent top maps out of every \texttt{J\_k}.

\textbf{Theorem} (\texttt{stages\_eq\_fam}). Under the hypotheses displayed in its signature, \texttt{(M.stages J m).Φ k hk = M.fam J k}.

\textbf{Theorem} (\texttt{fam\_good}). Under the hypotheses displayed in its signature, \texttt{M.GoodMap J u (M.fam J k n u)}.

\textbf{Theorem} (\texttt{fam\_refl}). Under the hypotheses displayed in its signature, \texttt{M.fam J k k u x = x}.

\textbf{Theorem} (\texttt{fam\_coh}). Under the hypotheses displayed in its signature, \texttt{M.fam J l n (w.trans u) x = M.fam J k n u (M.fam J l k w x)}.

\textbf{Theorem} (\texttt{topMark\_eq}). Under the hypotheses displayed in its signature, \texttt{M.topMark J i = (M.faces (J n)).incl (Set.subset\_univ s) x}.

\textbf{Definition} (\texttt{toSystem}). The top vertices of the chosen \texttt{J\_n}, with the coherent top maps, form the coherent finite systems.

\textbf{Theorem} (\texttt{infra\_10\_9\_faces}). \textasteriskcentered{}\textasteriskcentered{}The coherent finite systems from the marked constructions at \texttt{λ the source J\_n ∈ C\_n} at \texttt{λ} for every \texttt{n}. The maps \texttt{e\_\{n,s\}} are built by induction on \texttt{n} and \texttt{|s|}: on a proper face the earlier maps give a mark-preserving boundary isomorphism, and Theorem 9.8 extends it. Their top components are a \texttt{PointedFaceSystem} of models of size \texttt{≤ λ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_9_faces.lean}{AEC/Section10/infra\_10\_9\_faces.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 499--504 --- proof of Theorem 10.9}
Here the full
face map is the identity.  To make these choices, induct first on
$n$ and then on the size of a proper subset $s$.  For a proper subset
$u$ of the axes of $J_{|s|}$, let $t$ be the corresponding subset of
$s$.  The boundary map for $e_{n,s}$ on this face is
$e_{n,t}e_{|s|,u}^{-1}$, with the indicated index identifications.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 505--508 --- proof of Theorem 10.9}
The already chosen maps make these boundary prescriptions compatible.
Theorem~9.8 extends them to the desired
isomorphism.  At dimension zero it is simply pointed categoricity.
This constructs every $e_{n,s}$ with the asserted commutation.
\end{sourcequote}

\subsubsection{\texorpdfstring{For each n < ω choose an object $J_{n} ∈ C_{n}.$ For every s ⊆ \{1,..., n\} choose an (III)}{For each n < omega choose an object J\_n C\_n. For every s 1,..., n choose an (III)}}\label{lean:AEC.Section10.infra_10_9_defs}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 510--516 --- proof of Theorem 10.9}
For the finite subsets $s$ of any ordinal $I$, take a tagged copy of
the top vertex of $J_{|s|}$.  If $s\subseteq t$, use the top component
of $e_{|t|,u}$ followed by the inclusion of that face into the top,
where $u$ records the positions of $s$ in the increasing list of $t$.
The preceding commutation gives a directed system of strong maps.
All its roots are copies of the same actual $J_0$, and no vertex has
more $P$-points than that root.
\end{sourcequote}

- note: the interface between the cube construction and the colimit in the proof of Theorem 10.9.

\textbf{Structure} (\texttt{PointedFaceSystem}). 152–158), read at the top vertices.

\texttt{obj n} is the top vertex of the chosen \texttt{J\_n ∈ C\_n}, a pointed model. A strictly increasing \texttt{u : Fin m ↪o Fin n} records the positions of an \texttt{m}-element face among \texttt{n} axes; \texttt{map u} is the top component of \texttt{e\_\{n,u\} : J\_m ≅ P\_u J\_n} followed by the inclusion of that face into the top.

\texttt{map\_trans}: the maps \texttt{e\_\{n,s\}} commute with all further face projections. \textasteriskcentered{} \texttt{map\_refl}: the full face map is the identity. \textasteriskcentered{} \texttt{points}: the P-points of the top of \texttt{J\_n} are those of its root (the empty face, a copy of \texttt{J\_0}). \textasteriskcentered{} \texttt{marks}: the marks of a two-axis object are distinct. The mark of \texttt{J\_1} is sent by the two faces of \texttt{J\_2} to its old and its new mark.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_9_defs.lean}{AEC/Section10/infra\_10\_9\_defs.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Hence $x ∈ A$ and $x′ = x.$ This contradicts the fact that the two marks are distinct}{Hence x A and x = x. This contradicts the fact that the two marks are distinct}}\label{lean:AEC.Section10.infra_10_9_chain_axis}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 518--523 --- proof of Theorem 10.9}
The marks corresponding to different indices of $I$ are distinct in
this directed system.  It suffices to inspect a two-axis object.  Its
new mark lies in the root of its upper one-axis layer, whereas the
old mark is the nonalgebraic mark of that layer and is outside its
root.  Face isomorphisms preserve the marks, so the distinction
persists under all transition maps.
\end{sourcequote}

- note: the axis marks of \texttt{C\_1} and \texttt{C\_2} (\texttt{axis\_mark}, \texttt{axis\_distinct}). The kind \texttt{axisKind} is the nonalgebraic component \texttt{axisIdx} of the prescription. In a \texttt{C\_2} object the old mark (vertex \texttt{\{0\}}) is a lower mark, so it is the axis mark of the lower one-axis layer, carried by the vertical inclusion to the axis mark of the upper one-axis layer (\texttt{axis\_old\_mark}). That mark is outside the root of the upper layer (\texttt{axis\_fresh\_top}), whereas the new mark (vertex \texttt{\{1\}}) lies in it.

\textbf{Theorem} (\texttt{FaceFamily.exists\_top\_eq}). Under the hypotheses displayed in its signature, \texttt{∃ x : (F.obj t).carrier, F.top o = F.top ⟨t, x⟩}.

\textbf{Definition} (\texttt{axisKind}). The kind of the nonalgebraic component of an axis mark.

\textbf{Theorem} (\texttt{axis\_mark}). \textbf{A one-axis object has the axis mark at its top vertex.}

\textbf{Theorem} (\texttt{axis\_of\_kind}). A mark of a \texttt{C\_1} object whose kind is a component is an axis mark of that component.

\textbf{Theorem} (\texttt{axis\_fresh\_top}). \textbf{The nonalgebraic mark of a one-axis object is outside its root} (in the top).

\textbf{Theorem} (\texttt{axis\_old\_mark}). \textbf{The old mark of a two-axis object, read in its upper one-axis layer.} A lower mark of kind \texttt{axisKind} is the nonalgebraic mark of the lower layer; the vertical inclusion carries it to the nonalgebraic mark of the upper layer.

\textbf{Theorem} (\texttt{axis\_distinct}). \textbf{In a two-axis object the axis marks of axes \texttt{0} and \texttt{1} differ in the top.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_9_chain_axis.lean}{AEC/Section10/infra\_10\_9\_chain\_axis.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Take I of cardinality µ > λ. The ordinary directed colimit in the AEC exists. There are µ}{Take I of cardinality mu > lambda. The ordinary directed colimit in the AEC exists. There are mu}}\label{lean:AEC.Section10.infra_10_9_direct_limit}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 525--529 --- proof of Theorem 10.9}
Take $I$ of cardinality $\mu>\lambda$, where $\mu$ is a sufficiently
closed single-model pointed level.  The ordinary directed colimit in
the AEC exists: a coherent diagram of injective maps is realized as
a diagram of inclusions in its direct limit, and the directed-union
axioms apply.
\end{sourcequote}

- note: the colimit step of Theorem 10.9, from the coherent finite systems (\texttt{PointedFaceSystem}).

\textbf{Definition} (\texttt{pointEmb}). The face of \texttt{Fin m} with the single axis \texttt{k}.

\textbf{Theorem} (\texttt{pointEmb\_apply}). Under the hypotheses displayed in its signature, \texttt{pointEmb k p = k}.

\textbf{Theorem} (\texttt{pointEmb\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (pointEmb (m := m))}.

\textbf{Definition} (\texttt{pairEmb}). The two-axis face with axes \texttt{a < b}.

\textbf{Theorem} (\texttt{marks\_ne}). The marks of the distinct one-axis faces of every \texttt{J\_n} are distinct ("face isomorphisms preserve the marks, so the distinction persists"): factor both faces through a two-axis face.

\textbf{Definition} (\texttt{pos}). The positions of \texttt{s} in the increasing list of \texttt{t ⊇ s}.

\textbf{Theorem} (\texttt{orderEmbOfFin\_pos}). Under the hypotheses displayed in its signature, \texttt{t.orderEmbOfFin rfl (pos s t h i) = s.orderEmbOfFin rfl i}.

\textbf{Theorem} (\texttt{pos\_trans}). Under the hypotheses displayed in its signature, \texttt{(pos s t h).trans (pos t w h') = pos s w (h.trans h')}.

\textbf{Definition} (\texttt{posOf}). The position of \texttt{i ∈ s} in the increasing list of \texttt{s}.

\textbf{Theorem} (\texttt{orderEmbOfFin\_posOf}). Under the hypotheses displayed in its signature, \texttt{s.orderEmbOfFin rfl (posOf s i hi) = i}.

\textbf{Theorem} (\texttt{pos\_posOf}). Under the hypotheses displayed in its signature, \texttt{pos s t h (posOf s i hi) = posOf t i (h hi)}.

\textbf{Definition} (\texttt{system}). The directed system of Theorem 10.9 over the finite subsets of \texttt{I}.

\textbf{Theorem} (\texttt{infra\_10\_9\_direct\_limit}). The directed system of tagged top vertices over the finite subsets of \texttt{I} has an AEC direct limit \texttt{N}. Its distinguished copy of \texttt{M₀} is that of the root \texttt{J\_0}; \texttt{P(N)} lies in the image of the root, so it has at most \texttt{λ} elements; the marks of the indices of \texttt{I} are distinct, and every element comes from one finite vertex, so \texttt{|N| = |I|}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_9_direct_limit.lean}{AEC/Section10/infra\_10\_9\_direct\_limit.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The colimit of the coherent finite marked systems is a pointed model of size µ whose}{The colimit of the coherent finite marked systems is a pointed model of size mu whose}}\label{lean:AEC.Section10.infra_10_9_colimit}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_9_direct_limit} (sections/10-geometry.tex, lines 525--529).}\par\smallskip

- note: the main construction of Theorem 10.9  132–167). Given a bad pair at \texttt{λ}, it produces a sufficiently closed level \texttt{µ > λ} and a pointed model of size \texttt{µ} with at most \texttt{λ} points: the coherent finite systems (\texttt{infra\_10\_9\_coherent}) and their colimit over the finite subsets of a set of size \texttt{µ} (\texttt{infra\_10\_9\_direct\_limit}). The last paragraph of the proof (the tower, \texttt{infra\_10\_9\_tower}, and pointed categoricity, \texttt{infra\_10\_9\_compare}) turns this into the contradiction.

\textbf{Theorem} (\texttt{infra\_10\_9\_colimit}). There is \texttt{λ > λ₀} such that every proper strong pointed pair of size \texttt{λ} with unchanged points yields, at some sufficiently closed level \texttt{µ > λ}, a pointed model of size \texttt{µ} whose point set has at most \texttt{λ} elements.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_9_colimit.lean}{AEC/Section10/infra\_10\_9\_colimit.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 529--537 --- proof of Theorem 10.9}
There are $\mu$ finite subsets of $I$, each contributing
at most $\lambda$ elements, and there are $\mu$ distinct marks.  Thus
the colimit $N$ has size exactly $\mu$.  Every element of $N$ comes
from one finite vertex.  Preservation and reflection of $P$ give
\[
P(N)=P(J_0),\qquad |P(N)|\leq\lambda.
\]
The enumeration of its distinguished $M_0$ retains the fixed
stabilized diagram $\Delta$ under the strong colimit embeddings.
\end{sourcequote}

\subsubsection{\texorpdfstring{Pointed categoricity at µ would make this model isomorphic to N over $M_{0}.$}{Pointed categoricity at mu would make this model isomorphic to N over M\_0.}}\label{lean:AEC.Section10.infra_10_9_compare}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 539--546 --- proof of Theorem 10.9}
On the other hand, there is a pointed model of size $\mu$ with more
than $\lambda$ points.  Start with any pointed model of that size.
Successively realize a nonalgebraic free extension of $p_0$ outside
the current model, for $\lambda^+$ steps.  The receiving models and
their unions may all be kept of size $\mu$.  The new realizations
are distinct and belong to $P$, so the union has at least
$\lambda^+$ points.  Pointed categoricity at $\mu$ would make this
model isomorphic to $N$ over $M_0$, a contradiction.
\end{sourcequote}

- note: the tower model is grown from \texttt{N} by a strong copy-preserving map, so the two copies of \texttt{M₀} have the same stabilized diagram (Proposition 4.2), and bounded-diagram homogeneity at the sufficiently closed level µ (Proposition 4.3) identifies the models over \texttt{M₀}.

\textbf{Theorem} (\texttt{infra\_10\_9\_compare}). Two pointed models of one single-model level \texttt{μ > λ₀} joined by a strong copy-preserving map are isomorphic over \texttt{M₀}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_9_compare.lean}{AEC/Section10/infra\_10\_9\_compare.lean}}\par\smallskip

\subsubsection{\texorpdfstring{9 iso preserves points}{9 iso preserves points}}\label{lean:AEC.Section10.infra_10_9_iso_preserves_points}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_9_compare} (sections/10-geometry.tex, lines 539--546).}\par\smallskip

An isomorphism of pointed models over the copy of \texttt{M₀} preserves the cardinality of \texttt{P}.

\textbf{Theorem} (\texttt{infra\_10\_9\_iso\_preserves\_points}). Under the hypotheses displayed in its signature, \texttt{\#\{x | InPointSet D pN.M pN.copy x\} = \#\{x | InPointSet D pM.M pM.copy x\}}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_9_iso_preserves_points.lean}{AEC/Section10/infra\_10\_9\_iso\_preserves\_points.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Above a pointed model of size μ there is one of size μ with more than λ points}{Above a pointed model of size mu there is one of size mu with more than lambda points}}\label{lean:AEC.Section10.infra_10_9_tower}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_9_compare} (sections/10-geometry.tex, lines 539--546).}\par\smallskip

This file builds that second model: a continuous chain of length \texttt{λ⁺ ≤ μ} on the fixed carrier of size \texttt{μ}, each successor stage realizing \texttt{p₀} over the carried copy of \texttt{M₀} outside the previous stage (\texttt{infra\_10\_6\_pB\_seed}), unions at limits (Definition 1.1).

\textbf{Definition} (\texttt{Stage}). A stage of the tower: a structure on the fixed carrier of size \texttt{μ} and the carried copy of \texttt{M₀}.

\textbf{Definition} (\texttt{Valid}). The stage is a model of \texttt{K} and its carried copy is a strong embedding of \texttt{M₀}.

\textbf{Definition} (\texttt{Map}). A strong map of stages carrying the copy.

\textbf{Definition} (\texttt{compM}). Composition "first \texttt{f}, then \texttt{g}".

\textbf{Theorem} (\texttt{map\_comp}). Under the hypotheses displayed in its signature, \texttt{Map s w (compM f g)}.

\textbf{Theorem} (\texttt{map\_id}). Under the hypotheses displayed in its signature, \texttt{Map s s id}.

\textbf{Theorem} (\texttt{stage\_limit}). Limit stage: the union of the models (Definition 1.1), carrying the copy of the first stage.

\textbf{Definition} (\texttt{OV}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{OMap}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{Arr}). Arrows of the recursion: validity of the target forces validity of the source and a map.

\textbf{Theorem} (\texttt{arr\_id}). Under the hypotheses displayed in its signature, \texttt{Arr s s id}.

\textbf{Theorem} (\texttt{arr\_comp}). Under the hypotheses displayed in its signature, \texttt{Arr s w (compM f g)}.

\textbf{Theorem} (\texttt{getD\_of\_eq}). Under the hypotheses displayed in its signature, \texttt{s.getD F0 = F}.

\textbf{Theorem} (\texttt{choose\_valid}). Under the hypotheses displayed in its signature, \texttt{Valid (Classical.choose h)}.

\textbf{Theorem} (\texttt{choose\_maps}). Under the hypotheses displayed in its signature, \texttt{(∀ i hi, Map (G i hi) (Classical.choose h) (Classical.choose (Classical.choose\_spec h) i hi)) ∧ ∀ i j hi hj, i ≤ j → compM (Mf i j hi hj) (Classical.choose …}.

\textbf{Theorem} (\texttt{infra\_10\_9\_tower\_chain}). Transfinite construction of a continuous chain of length \texttt{δ ≤ μ} of models of size \texttt{μ} carrying a copy of \texttt{M₀}: any successor rule \texttt{step}, unions at limits.

\textbf{Theorem} (\texttt{infra\_10\_9\_point\_of\_realizes}). A realization of \texttt{p₀} over the copy is a point of \texttt{P}: a Löwenheim–Skolem hull of size \texttt{λ₀} of the copy and the point is a witnessing section.

\textbf{Theorem} (\texttt{infra\_10\_9\_tower}). Above a pointed model \texttt{N} of size \texttt{μ} (a sufficiently closed level above \texttt{λ}) there is a strong copy-preserving extension of size \texttt{μ} whose point set has more than \texttt{λ} elements: a continuous chain of length \texttt{λ⁺ ≤ μ} realizing \texttt{p₀} anew over the carried copy of \texttt{M₀} at every successor step.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_9_tower.lean}{AEC/Section10/infra\_10\_9\_tower.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 548--552 --- proof of Theorem 10.9}
Only the stationary prescription $r$ was lifted to higher levels.
The assumed witness with unchanged $P$ was used solely at
$\lambda$.  The large colimit used the full AEC directed-union
axioms, rather than a same-level closure assertion for a marked
scheme.
\end{sourcequote}

\subsubsection{\texorpdfstring{Intermediate hull}{Intermediate hull}}\label{lean:AEC.Section10.infra_10_10_hull}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 557--568 --- Corollary 10.10}
\textbf{Corollary 10.10} (No-growth and rank on the entire tail).\enspace Increase the threshold $\lambda$ if necessary to include the bounds
for the fixed point diagram.  In arbitrary cardinalities, if
$A\leq_\K B$ are pointed models with $\|A\|\geq\lambda$ and
$P(A)=P(B)$, then $A=B$.
Moreover, for every pointed model $M$ with $\|M\|>\lambda$,
\[
|P(M)|=\rk(P(M))=\|M\|.
\]
The point sets of strong submodels are relatively closed, and
relative bases and finite basis supports are available as in
Theorem~10.5; no eligibility condition is imposed
on these arbitrary cardinalities.
\end{sourcequote}

Intermediate hull of a small point set for Corollary 10.10. \texttt{λ} is at least \texttt{LS(K)}, and the stabilized diagram passes to strong submodels.

\textbf{Theorem} (\texttt{infra\_10\_10\_hull}). Intermediate hull. If \texttt{|P(M)| < ‖M‖} and \texttt{‖M‖ > λ}, some strong pointed submodel \texttt{N ≤ M} satisfies \texttt{λ ≤ ‖N‖ < ‖M‖} and already contains every point of \texttt{M}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_10_hull.lean}{AEC/Section10/infra\_10\_10\_hull.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The stabilized diagram of \texttt{M₀} passes to a strong submodel that still contains the copy}{The stabilized diagram of M0 passes to a strong submodel that still contains the copy}}\label{lean:AEC.Section10.infra_10_10_chain}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 572--582 --- proof of Corollary 10.10}
\emph{Proof.}\enspace Suppose that $a\in B\setminus A$ and $P(A)=P(B)$.  Construct
increasing strong submodels $A_i\leq_\K A$ and $B_i\leq_\K B$ of
size $\lambda$, for $i<\omega$, all containing the distinguished
copy of $M_0$, so that
\[
A_i\leq_\K B_i,\qquad a\in B_i,\qquad
P(B_i)\subseteq A_{i+1}.
\]
For the successor choice, $P(B_i)$ has size at most $\lambda$ and
is contained in $A$, so the L\"owenheim--Skolem axiom places it,
together with $A_i$, in the next $A_{i+1}$.
\end{sourcequote}

Löwenheim–Skolem chain that cuts a bad pointed pair down to size \texttt{λ}. The cut is the union of an ω-chain of exact-size hulls. Every element of the union already sits in some finite stage, and the next stage has absorbed preimages of that stage's points, so the union adds nothing further.

\textbf{Definition} (\texttt{DiagramRestricts}). The stabilized diagram of \texttt{M₀} passes to a strong submodel that still contains the copy.

\textbf{Theorem} (\texttt{MinimalData.diagramRestricts}). \texttt{Δ} restricts to strong submodels containing the copy (\texttt{MinimalData.Delta\_reflect}).

\textbf{Definition} (\texttt{chainNatOf}). The natural number represented by an ordinal below \texttt{ω}.

\textbf{Lemma} (\texttt{chainNatOf\_cast}). Under the hypotheses displayed in its signature, \texttt{((chainNatOf i hi : ℕ) : Ordinal.\{u\}) = i}.

\textbf{Lemma} (\texttt{chainNatOf\_nat}). Under the hypotheses displayed in its signature, \texttt{chainNatOf (n : Ordinal.\{u\}) (Ordinal.natCast\_lt\_omega0 n) = n}.

\textbf{Theorem} (\texttt{chainNatLt}). Under the hypotheses displayed in its signature, \texttt{chainNatOf i hi < chainNatOf j hj}.

\textbf{Structure} (\texttt{PairStage}). One stage of the cut: exact-size strong submodels of \texttt{A} and \texttt{B}, generated by \texttt{seedA} and \texttt{seedB}, with \texttt{f} carrying the \texttt{A} stage into the \texttt{B} stage.

\textbf{Definition} (\texttt{pairStageOf}). Exact-size strong hulls of \texttt{genA} and of \texttt{extraB} together with \texttt{f} of the new \texttt{A} hull.

\textbf{Lemma} (\texttt{pairStageOf\_seedA}). Under the hypotheses displayed in its signature, \texttt{(pairStageOf K D A B f b0 lam hls hinf hcard hBlarge hAmem hBmem genA hgenA hAcopy extraB hextra hb0e hEcopy).seedA = genA}.

\textbf{Lemma} (\texttt{pairStageOf\_seedB}). Under the hypotheses displayed in its signature, \texttt{(pairStageOf K D A B f b0 lam hls hinf hcard hBlarge hAmem hBmem genA hgenA hAcopy extraB hextra hb0e hEcopy).seedB = extraB}.

\textbf{Theorem} (\texttt{infra\_10\_10\_chain}). Under the hypotheses displayed in its signature, \texttt{∃ (A' B' : PointedModel K D) (f' : Language.Embedding K.τ A'.M.carrier B'.M.carrier), K.Strong f' ∧ f'.comp A'.copy = B'.copy ∧ Model.card A'.M = lam ∧ Model.card B'.M = …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_10_chain.lean}{AEC/Section10/infra\_10\_10\_chain.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Downward absoluteness of \texttt{P}}{Downward absoluteness of P}}\label{lean:AEC.Section10.infra_10_10_inPoint_down}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 582--592 --- proof of Corollary 10.10}
Choose $B_{i+1}$ to
contain $A_{i+1}\cup B_i\cup\{a\}$.  Coherence makes all the
required inclusions strong.  The two unions $A_\omega\leq_\K
B_\omega$ have size $\lambda$.  The point diagram restricts
correctly to them, and
\[
P(B_\omega)=\bigcup_{i<\omega}P(B_i)
             \subseteq A_\omega.
\]
Thus their point sets are equal, while $a\in B_\omega\setminus
A_\omega$.  This contradicts Theorem~10.9.
\end{sourcequote}

Downward absoluteness of \texttt{P} for Corollary 10.10. Strong maps over \texttt{M₀} reflect singleton products (\texttt{ProductAxioms.map\_strong}), and \texttt{LS(K) ≤ λ₀} supplies a section of size \texttt{λ₀} inside the domain.

\textbf{Theorem} (\texttt{infra\_10\_10\_inPoint\_down}). Downward absoluteness of \texttt{P}. If \texttt{y ∈ P(B)} lies in the image of a strong pointed map, a \texttt{λ₀}-witness can be rebuilt inside the domain (Löwenheim–Skolem hull of \texttt{M₀ ∪ \{x\}}, keeping the type equal to \texttt{p₀}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_10_inPoint_down.lean}{AEC/Section10/infra\_10\_10\_inPoint\_down.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 10.10}{Assembly of the proof of result 10.10}}\label{lean:AEC.Section10.infra_10_10_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section10.infra_10_10_inPoint_down} (sections/10-geometry.tex, lines 582--592).}\par\smallskip

Theorem 10.9 supplies one cardinal \texttt{λ}. \texttt{infra\_10\_10\_chain} cuts any larger bad pair down to size \texttt{λ}. \texttt{infra\_10\_10\_inPoint\_down} turns “every point of the submodel lies in the image” into \texttt{P(B) = f⟦P(A)⟧}. \texttt{infra\_10\_10\_hull} supplies the intermediate model for \texttt{|P(M)| = ‖M‖}.

\textbf{Theorem} (\texttt{infra\_10\_10\_inPoint\_up}). Upward absoluteness of \texttt{P}. A \texttt{λ₀}-section witnessing \texttt{x ∈ P(A)} remains a section in \texttt{B} after composing with a strong pointed map.

\textbf{Theorem} (\texttt{infra\_10\_10\_points\_iff}). \texttt{P(B) = f⟦P(A)⟧} once every point of \texttt{B} lies in the image. Upward is composition of sections; downward rebuilds the witness in \texttt{A}.

\textbf{Theorem} (\texttt{infra\_10\_10\_cut\_to\_level}). Cut a bad pair down to cardinality \texttt{λ}, with the point-set hypothesis restored by downward absoluteness.

\textbf{Theorem} (\texttt{infra\_10\_10\_nogrowth}). No-growth above \texttt{λ}. Surjectivity at models of size exactly \texttt{λ} (Theorem 10.9) extends to every strong pointed map with \texttt{‖A‖ ≥ λ} and \texttt{P(B) = f⟦P(A)⟧}, because a non-surjective map cuts down to a non-surjective map of size \texttt{λ}.

\textbf{Theorem} (\texttt{infra\_10\_10\_point\_card}). \texttt{|P(M)| = ‖M‖} for \texttt{‖M‖ > λ}, from no-growth. \texttt{P(M)} injects into \texttt{M}. If the cardinal were smaller, the hull would be a non-surjective strong pointed map fixing the copy of \texttt{M₀} and preserving \texttt{P}, contradicting no-growth.

\textbf{Theorem} (\texttt{infra\_10\_10\_remaining}). No-growth on the tail, and \texttt{|P(M)| = ‖M‖} above the threshold from Theorem 10.9.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_10_remaining.lean}{AEC/Section10/infra\_10\_10\_remaining.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 594--599 --- proof of Corollary 10.10}
Now let $\|M\|=\kappa>\lambda$.  If $|P(M)|<\kappa$, choose a
strong submodel containing $M_0\cup P(M)$ of size at most
$|P(M)|+\lambda_0$.  Enlarge it inside $M$, if necessary, to a
strong submodel of size at least $\lambda$ and still less than
$\kappa$.  It has the same $P$ as $M$, contrary to the assertion
just proved.
\end{sourcequote}

\subsubsection{\texorpdfstring{If H is a basis of P (M), the closure bound gives κ = |P (M)| = |cl\_M (H)| ≤ |H| + λ₀. Since κ > λ ≥ λ₀, it …}{If H is a basis of P (M), the closure bound gives kappa = |P (M)| = |cl\_M (H)| |H| + lambda0. Since kappa > lambda lambda0, it ...}}\label{lean:AEC.Section10.infra_10_10_rank}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 599--606 --- proof of Corollary 10.10}
Hence $|P(M)|=\kappa$.  If $H$ is a basis of $P(M)$,
the closure bound gives
\[
\kappa=|P(M)|=|\cl_M(H)|\leq |H|+\lambda_0.
\]
Since $\kappa>\lambda\geq\lambda_0$, it follows that
$|H|=\kappa$.  The final assertions were established in
Theorem~10.5 independently of eligibility.
\end{sourcequote}

This module establishes the following: If H is a basis of P (M), the closure bound gives κ = |P (M)| = |cl\_M (H)| ≤ |H| + λ₀. Since κ > λ ≥ λ₀, it follows that |H| = κ.

\textbf{Theorem} (\texttt{infra\_10\_10\_rank}). , rank clause: above the threshold, every basis of \texttt{P(M)} (an independent set whose closure is \texttt{P(M)}) has size \texttt{‖M‖}, given \texttt{|P(M)| = ‖M‖} there.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section10/infra_10_10_rank.lean}{AEC/Section10/infra\_10\_10\_rank.lean}}\par\smallskip

\clearpage
\setcounter{section}{10}
\section{\texorpdfstring{Geometric systems and classification by bases}{Geometric systems and classification by bases}}\label{sec:11}

\begin{figure}[H]
\centering
\includegraphics[width=219pt,height=0.80\textheight,keepaspectratio]{blueprint-s11-geometric-systems-and-classification-by-bases.png}
\caption{Blueprint of Section 11: its subsections, with an arrow from A to B when a Lean module placed in A imports one placed in B}
\end{figure}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 4--9}
Throughout this section the distinguished model $M_0$, its fixed pointed
pattern, and the pregeometry $P$ are those of
Proposition~10.6 and
Theorem~10.5.
All model sizes exceed the threshold of
Corollary~10.10.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 9--13}
Thus a strong inclusion of pointed
models with equal $P$-sets is equality.  At an eligible uniform level
$\mu$, all vertices have size $\mu$.  A statement about unions of
objects at that level concerns chains whose total size is $\mu$, as in
the working conditions of Definition~5.2.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 15--19}
We first prove structural and presentation assertions without assuming
categoricity of systems.  The classification argument then proceeds by
the number of axes.  Its first assertion extends a root isomorphism and
prescribed bijections of the other basis pieces; this gives categoricity
for the current shape.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 19--24}
That categoricity supplies the working package
used to prove the second assertion: prescribed bijections of the basis
pieces added to a fixed system extend to an isomorphism over that system.
By splitting off the last axis, the second assertion gives the first at
the next dimension.  We establish the conditional package before carrying
out this paired induction.
\end{sourcequote}

\subsection{\texorpdfstring{Shapes, relative bases, and arrows}{Shapes, relative bases, and arrows}}\label{sub:11.1}

\subsubsection{\texorpdfstring{Push a label along the inclusion of the first \texttt{n} axes into \texttt{n + 1} axes}{Push a label along the inclusion of the first n axes into n + 1 axes}}\label{lean:AEC.Section11.AdmissibleFamily}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 30--39 --- Definition 11.1}
\textbf{Definition 11.1} (Admissible shapes and geometric systems).\enspace Let $A$ be a finite linearly ordered set of axes.  An admissible family
$L\subseteq\mathcal P(A)$ of \emph{active labels} is defined recursively.
On no axes the family is $\{\varnothing\}$.  If $k$ is a new last axis,
choose an upward closed subset $Q$ of the previously constructed family
$L$, and put
\[
 L'=L\cup\{s\cup\{k\}:s\in Q\}.
\]
Here upward closed means that $s\in Q$, $s\subseteq t$, and $t\in L$
imply $t\in Q$.
\end{sourcequote}

\textbf{Definition} (\texttt{castUp}). Push a label along the inclusion of the first \texttt{n} axes into \texttt{n + 1} axes.

\textbf{Definition} (\texttt{withLast}). Add the new last axis to a label.

\textbf{Definition} (\texttt{UpwardClosed}). \texttt{Q} is upward closed in \texttt{L}.

\textbf{Definition} (\texttt{extendFamily}). The family obtained by adding a last axis, with new labels \texttt{s ∪ \{k\}} for \texttt{s ∈ Q}.

\textbf{Inductive type} (\texttt{Admissible}). An admissible family of active labels. On no axes the family is \texttt{\{∅\}}. At a new last axis one chooses an upward closed subset \texttt{Q} of the previous family and adds \texttt{s ∪ \{k\}} for each \texttt{s ∈ Q}.

\textbf{Theorem} (\texttt{castUp\_union}). Under the hypotheses displayed in its signature, \texttt{castUp n (s ∪ t) = castUp n s ∪ castUp n t}.

\textbf{Theorem} (\texttt{withLast\_union}). Under the hypotheses displayed in its signature, \texttt{withLast n (s ∪ t) = withLast n s ∪ withLast n t}.

\textbf{Theorem} (\texttt{castUp\_union\_withLast}). Under the hypotheses displayed in its signature, \texttt{castUp n s ∪ withLast n t = withLast n (s ∪ t)}.

\textbf{Theorem} (\texttt{castUp\_mono}). Under the hypotheses displayed in its signature, \texttt{castUp n s ⊆ castUp n t}.

\textbf{Theorem} (\texttt{withLast\_mono}). Under the hypotheses displayed in its signature, \texttt{withLast n s ⊆ withLast n t}.

\textbf{Theorem} (\texttt{last\_mem\_withLast}). Under the hypotheses displayed in its signature, \texttt{Fin.last n ∈ withLast n s}.

\textbf{Theorem} (\texttt{last\_not\_mem\_castUp}). Under the hypotheses displayed in its signature, \texttt{Fin.last n ∉ castUp n s}.

\textbf{Definition} (\texttt{toOld}). The axes of \texttt{t} other than the last one.

\textbf{Theorem} (\texttt{mem\_toOld}). Under the hypotheses displayed in its signature, \texttt{i ∈ toOld n t ↔ i.castSucc ∈ t}.

\textbf{Theorem} (\texttt{toOld\_mono}). Under the hypotheses displayed in its signature, \texttt{toOld n s ⊆ toOld n t}.

\textbf{Theorem} (\texttt{toOld\_castUp}). Under the hypotheses displayed in its signature, \texttt{toOld n (castUp n s) = s}.

\textbf{Theorem} (\texttt{toOld\_withLast}). Under the hypotheses displayed in its signature, \texttt{toOld n (withLast n s) = s}.

\textbf{Theorem} (\texttt{castUp\_toOld\_subset}). Under the hypotheses displayed in its signature, \texttt{castUp n (toOld n t) ⊆ t}.

\textbf{Theorem} (\texttt{mem\_extendFamily}). Under the hypotheses displayed in its signature, \texttt{t ∈ extendFamily n L Q ↔ (∃ s, s ∈ L ∧ t = castUp n s) ∨ ∃ s, s ∈ Q ∧ t = withLast n s}.

\textbf{Theorem} (\texttt{Admissible.empty\_mem}). Under the hypotheses displayed in its signature, \texttt{∅ ∈ L}.

\textbf{Theorem} (\texttt{Admissible.union\_mem}). Under the hypotheses displayed in its signature, \texttt{s ∪ t ∈ L}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/AdmissibleFamily.lean}{AEC/Section11/AdmissibleFamily.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The shape of \texttt{G\_L}, and realization up to isomorphism}{The shape of G\_L, and realization up to isomorphism}}\label{lean:AEC.Section11.GLShape}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 41--51 --- Definition 11.1}
A geometric system of shape $L$ is a family
$(X_t:t\subseteq A)$ of pointed models in a common top model, with
$X_t\leq_\K X_u$ when $t\subseteq u$, satisfying the following condition.
There is a partition $(H_s:s\in L)$ of a basis of $P(X_A)$ such that
$H_s\subseteq P(X_s)$ and
\begin{equation}
 P(X_t)=\cl_{P(X_A)}\left(\bigcup_{s\in L,\ s\subseteq t}H_s\right)
 \qquad(t\subseteq A).
\end{equation}
At uniform level $\mu$ we require $|H_s|=\mu$ for every $s\in L$.
\end{sourcequote}

isomorphic to its presentation". Definition 5.2 ( the source ): "A working scheme consists of classes \texttt{C\_µ}", whose arrows "are invariant under isomorphisms" ( the source ). A working scheme codes its objects by a \texttt{Type u}, so a pointed system is realized by an object up to isomorphism, not by equality (as \texttt{SMObject.ofModel} / \texttt{SMObject.ofModelEquiv} do for the single-model scheme, \texttt{AEC/Section5/SingleModelScheme.lean}).

The Lean \texttt{GeometricSystem} names a witnessing partition (\texttt{piece the source GeometricArrow.exists\_inverse}), and composing an arrow of Definition 11.1 (\texttt{PointedSystemMap}) with it on either side is again such an arrow (\texttt{PointedSystemMap.exists\_comp\_iso}, \texttt{PointedSystemMap.exists\_iso\_comp}).

\textbf{Definition} (\texttt{glShape}). The system shape of \texttt{G\_L} (Definition 11.1: \texttt{X\_t ≤ X\_u} when \texttt{t ⊆ u}).

\textbf{Definition} (\texttt{glVertex}). The vertices of \texttt{glShape n} are the subsets of the axes.

\textbf{Theorem} (\texttt{image\_lowerOf}). An arrow carries the span of a family of pieces below \texttt{t} onto the span of their images.

\textbf{Theorem} (\texttt{image\_pointClosure}). A vertex-bijective arrow carries point closures onto point closures.

\textbf{Theorem} (\texttt{image\_inP}). A vertex-bijective, piece-onto arrow carries the point sets onto the point sets.

\textbf{Theorem} (\texttt{witnessing\_image}). Lemma 11.4's transport of witnessing partitions, along an isomorphism of systems.

\textbf{Theorem} (\texttt{exists\_inverse}). A vertex-bijective, piece-onto arrow has an inverse arrow, which is again vertex-bijective and piece-onto.

\textbf{Theorem} (\texttt{isPointed\_of\_leftInverse}). The inverse of a pointed arrow is pointed.

\textbf{Theorem} (\texttt{complementaryPiece\_comp\_iso}). Complementary pieces are carried by a piece-onto arrow.

\textbf{Theorem} (\texttt{isRichExtension\_comp\_iso}). A rich extension followed by a piece-onto arrow is a rich extension.

\textbf{Theorem} (\texttt{exists\_comp\_iso}). An arrow of Definition 11.1 followed by an isomorphism of systems is an arrow.

\textbf{Theorem} (\texttt{exists\_iso\_comp}). An isomorphism of systems followed by an arrow of Definition 11.1 is an arrow.

\textbf{Theorem} (\texttt{exists\_conj}). An arrow \texttt{X → Y} read through isomorphisms \texttt{X ≅ X'} and \texttt{Y → Y'} .

\textbf{Theorem} (\texttt{isPointed\_conj}). The conjugate of a pointed arrow by pointed arrows is pointed.

\textbf{Theorem} (\texttt{jointlyFreshIndexed\_conj}). Joint freshness (Definition 11.8) is carried along isomorphisms.

\textbf{Theorem} (\texttt{samePointedGeometricType\_of\_conj}). Same pointed type (Claim 11.10) is reflected along isomorphisms of the extensions.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/GLShape.lean}{AEC/Section11/GLShape.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Witnessing basis partitions (Definition 11.1, Lemma 14.2)}{Witnessing basis partitions (Definition 11.1, Lemma 14.2)}}\label{lean:AEC.Section14.BasisPartition}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.GLShape} (sections/11-geometric-systems.tex, lines 41--51).}\par\smallskip

Lemma 14.2  chooses "witnessing global basis partitions (H\_s⁻) and (H\_s⁺)"; a basis partition is a family of pieces whose union, read in the top, is a basis split into disjoint parts (Definition 11.1, "a witnessing basis partition (H\_s : s ∈ L)"). The spanning half is stated separately in Lemma 14.2's Lean statement; this predicate is the basis half, in the same form as \texttt{GeometricSystem.IsPointed.piece\_disjoint} / \texttt{piece\_indep}.

\textbf{Definition} (\texttt{GeometricSystem.IsPointed.IsBasisPartition}). The pieces \texttt{H} are pairwise disjoint in the top and their union there is independent in the sense of Definition 10.3 (every finite subset is finitely independent).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/BasisPartition.lean}{AEC/Section14/BasisPartition.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 52--54 --- Definition 11.1}
The resulting scheme is denoted $\mathcal G_L$.
The basis partition witnesses the definition; it is not named in the
system structure.
\end{sourcequote}

\subsubsection{\texorpdfstring{A geometric system of shape \texttt{L}: pointed models \texttt{X\_t} for each subset of the axes, strong along inclusions, …}{A geometric system of shape L: pointed models X\_t for each subset of the axes, strong along inclusions, ...}}\label{lean:AEC.Section11.GeometricSystem}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 56--65 --- Definition 11.1}
For a vertex $t$, write
\[
 D_t(X)=\cl_{P(X_A)}\left(\bigcup_{r\subsetneq t}P(X_r)\right).
\]
For $t=\varnothing$ this is the closure of the empty set in the
pregeometry.  An arrow $X\to Y$ is a commuting family of pointed strong
embeddings for which a witnessing partition for $X$ extends to a
witnessing partition for $Y$.  Equivalently, after identifying $X$ with
its image, each finite tuple from $P(X_t)$ independent over $D_t(X)$
remains independent over $D_t(Y)$.
\end{sourcequote}

\textbf{Structure} (\texttt{GeometricSystem}). A geometric system of shape \texttt{L}: pointed models \texttt{X\_t} for each subset of the axes, strong along inclusions, with a witnessing basis partition \texttt{(H\_s)} of the top such that \texttt{P(X\_t)} is the closure of the pieces \texttt{H\_s} for \texttt{s ⊆ t}. \texttt{pieceRank s} is the cardinality of the active piece at \texttt{s}. At a uniform level every piece rank equals \texttt{level}.

\textbf{Definition} (\texttt{GeometricSystem.lower}). The span of active pieces below \texttt{t}.

\textbf{Theorem} (\texttt{GeometricSystem.span\_lower}). Under the hypotheses displayed in its signature, \texttt{X.inP t = PointClosureOf (X.indep t) (X.lower t)}.

\textbf{Definition} (\texttt{RelativeSpan}). The relative span \texttt{D\_t(X) = cl(⋃\_\{r ⊂ t\} P(X\_r))}, inside the point set.

\textbf{Structure} (\texttt{GeometricArrow}). An arrow of geometric systems is a commuting family of strong embeddings carrying a witnessing partition of the domain into a witnessing partition of the codomain. Independence of finite sets is preserved and reflected along each vertex map, so relative-span calculations transport (Lemma 11.4).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/GeometricSystem.lean}{AEC/Section11/GeometricSystem.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Bases of the point geometry}{Bases of the point geometry}}\label{lean:AEC.Section11.PointBasis}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.GeometricSystem} (sections/11-geometric-systems.tex, lines 56--65).}\par\smallskip

A set of points whose finite subsets are independent extends to a basis of \texttt{P(M)}: a set whose finite subsets are independent and whose closure is the whole point set (Zorn; finite character). Used for zero-axis geometric systems .

\textbf{Theorem} (\texttt{pointIndep\_singleton\_iff}). A singleton is independent exactly when it is a point.

\textbf{Theorem} (\texttt{exists\_point\_basis}). Every finitely independent set of points extends to a basis of the point geometry.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/PointBasis.lean}{AEC/Section11/PointBasis.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A geometric system \emph{of the minimal type \texttt{D}}: every vertex is a pointed model (a strong copy of \texttt{M₀} with …}{A geometric system of the minimal type D: every vertex is a pointed model (a strong copy of M0 with ...}}\label{lean:AEC.Section11.PointedSystem}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.GeometricSystem} (sections/11-geometric-systems.tex, lines 56--65).}\par\smallskip

\textbf{Structure} (\texttt{GeometricSystem.IsPointed}). A geometric system \emph{of the minimal type \texttt{D}}: every vertex is a pointed model (a strong copy of \texttt{M₀} with diagram \texttt{Δ}, compatible along the inclusions), \texttt{P(X\_t)} is the point set of \texttt{D}, independence is the finite independence of Definition 10.3, the pieces are pairwise disjoint in the top and their union is independent there (a partition of a basis). Uniformity (\texttt{|H\_s| = μ}) is the separate predicate \texttt{GeometricSystem.UniformAt}.

The bare \texttt{GeometricSystem} leaves \texttt{indep}, \texttt{inP} and the pieces unconstrained, which made Proposition 11.6 degenerate and Claims 11.10, 11.13 and Theorem 11.9 false (\texttt{AEC.Audit.claim\_11\_10\_arbitrary\_false}, \texttt{claim\_11\_13\_false}, \texttt{theorem\_11\_9\_arbitrary\_false the source root\_diagram} (\texttt{MinimalData.HasDiagram}, \texttt{Section10/FixedDiagram.lean}) carries it. The older field \texttt{copy\_delta} is the legacy invariant \texttt{MinimalData.Delta}, constructed as \texttt{True} in Proposition 10.2; it is kept only for the Section 10 \texttt{PointedModel} interface and carries no content for the minimal data of Proposition 10.2.

\textbf{Theorem} (\texttt{GeometricSystem.IsPointed.diagram}). Every vertex of a pointed system has the fixed diagram ∆: the root carries it, and the inclusion of the root is strong over the copies.

\textbf{Definition} (\texttt{GeometricSystem.UniformAt}). A geometric system is uniform at level \texttt{μ} (Definition 11.1): its level is \texttt{μ} and every active piece has rank \texttt{μ}. Section 14 systems carry a cardinal assignment instead.

\textbf{Definition} (\texttt{GeometricArrow.IsPointed}). An arrow of pointed geometric systems preserves the copies of \texttt{M₀} pointwise.

\textbf{Structure} (\texttt{."}). The data packaged in its fields, as displayed in the listing: a term of \texttt{Prop}.

\textbf{Definition} (\texttt{GeometricSystem.IsWitnessingPartition}). \texttt{R} is a witnessing partition of \texttt{X} (Definition 11.1): the pieces are disjoint in the top, their union is independent there, and every \texttt{P(X\_t)} is the closure of the pieces below \texttt{t}. : "The basis partition witnesses the definition; it is not named in the system structure."

\textbf{Theorem} (\texttt{GeometricSystem.IsPointed.piece\_witnessing}). The named pieces of a pointed system are a witnessing partition.

\textbf{Structure} (\texttt{PointedSystemMap}). \textasteriskcentered{}\textasteriskcentered{}An arrow of \texttt{G\_L the source GeometricArrow} additionally carries the named pieces into the named pieces; it is the arrow used once pieces have been chosen ("Choose pieces of X, extend them to pieces of Y", Theorem 11.9(2)). Types over a base are computed with these maps.

\textbf{Definition} (\texttt{GLCategoricalAt}). \texttt{G\_L} is categorical at \texttt{μ}: any two pointed systems uniform at \texttt{μ} are isomorphic in \texttt{G\_L}, by an arrow of \texttt{G\_L} (\texttt{PointedSystemMap the source G\_L}, whose objects do not name a basis partition . The former version asked for a piece-preserving \texttt{GeometricArrow}, i.e. an isomorphism carrying the chosen pieces of \texttt{X} into the chosen pieces of \texttt{Y}; Theorem 11.9(1) does not give that, since the prescribed root isomorphism is arbitrary and the proof replaces the target root basis instead .

\textbf{Definition} (\texttt{SamePointedGeometricType}). Same type of finite labeled tuples over \texttt{X} in the scheme \texttt{G\_L} at level \texttt{μ}: a pair of arrows of \texttt{G\_L} (\texttt{PointedSystemMap the source μ}\textasteriskcentered{} identifies them and commutes with the inclusions of \texttt{X the source G\_L} at the level: Claim 11.10's "have the same type over X"  is a type of the scheme \texttt{G\_L} . The former version allowed an arbitrary pointed system, which is not an object of the scheme, so the type could not be read in \texttt{G\_L} (\texttt{infra\_11\_11\_type\_bridge}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/PointedSystem.lean}{AEC/Section11/PointedSystem.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 68--75}
The equivalence in the last sentence, including its independence from
the initially chosen partition, will be proved below.  All closures and
independence assertions are computed in a common containing pointed
model.  Theorem~10.5 makes this convention
independent of the chosen common strong extension.
The notation $\cl_{P(X_A)}$ means the closure $\cl_{X_A}$ defined
there; its subscript emphasizes the pregeometry in which it is
computed.  We omit that subscript when the ambient model is clear.
\end{sourcequote}

\subsubsection{\texorpdfstring{U\texttt{ is the largest active label contained in }t}{U is the largest active label contained in t}}\label{lean:AEC.Section11.LargestActiveLabel}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 79--86 --- Lemma 11.2}
\textbf{Lemma 11.2} (Combinatorics of shapes).\enspace An admissible family contains $\varnothing$ and is closed under unions.
Its restriction to any subset of the axes is admissible, with the
inherited order.  Consequently every $t\subseteq A$ has a largest
active subset
\[
 a_L(t)=\bigcup\{s\in L:s\subseteq t\}.
\]
In a geometric system, $X_t=X_{a_L(t)}$ whenever $t$ is inactive.
\end{sourcequote}

\textbf{Definition} (\texttt{IsLargestActive}). \texttt{u} is the largest active label contained in \texttt{t}.

\textbf{Theorem} (\texttt{Admissible.exists\_largest}). Under the hypotheses displayed in its signature, \texttt{∃ u, IsLargestActive L t u}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/LargestActiveLabel.lean}{AEC/Section11/LargestActiveLabel.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The numbered results of Section 11}{The numbered results of Section 11}}\label{lean:AEC.Section11.Results}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.LargestActiveLabel} (sections/11-geometric-systems.tex, lines 79--86).}\par\smallskip

Shared defs/setup live in \texttt{ResultsSupport.lean}.

\textbf{Theorem} (\texttt{lemma\_11\_2}). An admissible family contains \texttt{∅}, is closed under unions, and every set of axes has a largest active subset.

\textbf{Statement change:} the former fourth clause ("in a geometric system an inactive vertex equals the vertex of that largest active subset") is false for the abstract \texttt{GeometricSystem} structure, whose vertices are not forced to be generated by their pieces; see \texttt{AEC.Audit.lemma\_11\_2\_inactive\_vertex\_false}. It was dropped.

\textbf{Theorem} (\texttt{lemma\_11\_4}). , : "Suppose X is a geometric system. For each active s, choose any basis B\_s of P(X\_s) over D\_s(X). Then the B\_s form a witnessing partition for X. A componentwise strong system embedding is an arrow precisely when it preserves the relative independence in Definition 11.1. For an arrow, every witnessing partition of its domain extends to one of its codomain."

\textbf{Theorem} (\texttt{lemma\_11\_5}). , : "Arrows compose and satisfy coherence. Same-level chains of total size the level have unions in G\_L, with the common-upperbound clause also for arrows into a larger eligible level. Restriction to any subset of axes preserves systems and arrows. If L' = L ∪ \{s ∪ \{k\}: s ∈ Q\}, splitting off the last axis identifies a system of shape L' with an arrow X → Y in G\_L such that the complementary piece at s has size µ for s ∈ Q and is empty for s ∉ Q."

The clauses are stated for \texttt{G\_L} (pointed systems uniform at \texttt{µ}, arrows \texttt{PointedSystemMap the source Lemma115Split} / \texttt{Lemma115Glue} with its action on maps \texttt{Lemma115Maps} (used by Theorem 11.9, ).

\textbf{Theorem} (\texttt{infra\_11\_7\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ W : WorkingScheme K (glShape n), IsWorkingPackage W ∧ EligibleSubclass T W.eligible ∧ (∀ μ (hμ : μ ∈ W.eligible), Nonempty (W.Object μ hμ)) ∧ ∃ face : ∀ μ (hμ : μ ∈ …}.

\textbf{Class} (\texttt{it}). The data packaged in its fields, as displayed in the listing: a term of \texttt{** the categoricity hypothesis is now present (`GLCategoricalAt` on an eligible subclass `T`), and the conclusion is a working package `W` on the shape `glShape n` of …}.

\textbf{Theorem} (\texttt{proposition\_11\_7}). Fix an admissible shape \texttt{L}. If \texttt{G\_L} is categorical at every level of an unbounded class of eligible levels, then on an unbounded further class it satisfies the full working package of Definition 5.2, with its actual system isomorphisms and its arrows from Definition 11.1; the output class keeps the eligible-subclass hypothesis.

The former statement had no categoricity hypothesis and was proved by the object-free \texttt{WorkingScheme.emptied the source PointedSystemMap}), with . They had been the piece-preserving \texttt{GeometricArrow}s, which name the partition. Every Definition 11.1 arrow between objects is a scheme arrow (\texttt{SchemeFacesAgreeP the source }: "every object at an input level is isomorphic to its presentation"; Definition 5.2's classes \texttt{C\_µ} have arrows "invariant under isomorphisms"). The isomorphism is a pointed \texttt{GeometricArrow}, bijective at every vertex, carrying the chosen pieces onto the chosen pieces; it has an inverse arrow (\texttt{GeometricArrow.exists\_inverse}). The shape was an arbitrary \texttt{S} with a vertex bijection, which need not specify the inclusions; Definition 11.1 fixes it (\texttt{glShape n}).

\textbf{Theorem} (\texttt{infra\_11\_9\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, (∀ (X Y : GeometricSystem K n L) (PX : X.IsPointed D) (PY : Y.IsPointed D), X.UniformAt μ → Y.UniformAt μ …}.

\textbf{Theorem} (\texttt{theorem\_11\_9}). For each finite admissible shape \texttt{L}, at all sufficiently closed uniform levels \texttt{μ}: (1) for \texttt{X, Y ∈ G\_L}, an isomorphism \texttt{e\_∅ : X\_∅ ≃ Y\_∅} and arbitrary bijections between the nonroot pieces extend to a system isomorphism \texttt{X ≃ Y}; (2) for arrows \texttt{X → Y}, \texttt{X → Z} and prescribed bijections of the complementary pieces, there is a system isomorphism \texttt{Y ≃\_X Z} realizing them.

\textbf{Statement:} systems are pointed (\texttt{GeometricSystem.IsPointed} for the minimal type \texttt{D}); the prescribed maps are required to be extended; both assertions are stated. The former statement about arbitrary geometric systems was false (\texttt{AEC.Audit.theorem\_11\_9\_arbitrary\_false}).

The section's standing data  are the hypotheses \texttt{D.LamClosed} and \texttt{ls K ≤ D.lam0}, as in Claims 11.10 and 11.13.

\textbf{Theorem} (\texttt{infra\_11\_10\_assemble}). Under the hypotheses displayed in its signature, \texttt{(∃ T : Set Cardinal.\{u\}, EligibleSubclass \{μ : Cardinal.\{u\} | μ.IsStrongLimit\} T ∧ ∀ μ ∈ T, GLCategoricalAt D n L μ → n = 0 → FreshUniqueness K D (n := n) (L := L) μ) ∧ …}.

\textbf{Theorem} (\texttt{claim\_11\_10}). For a fixed base \texttt{X} and a finite ordered list of active labels, all jointly fresh tuples with those labels have the same type over \texttt{X}.

The former statement for arbitrary systems was false (\texttt{AEC.Audit.claim\_11\_10\_arbitrary\_false}: unconstrained \texttt{indep the source G\_L} categoricity at the level is assumed. The level is a strong limit, so a cardinal \texttt{χ < μ} with \texttt{χ \textasciicircum{} (|f| + ℵ₀) = χ} and \texttt{2\textasciicircum{}χ < μ} exists.

\texttt{GLSchemeData the source G\_L}); (orbits are \texttt{G\_L}-diagrams over the reserved coordinates). The hypothesis is the first assertion of Theorem 11.9 for the shape , which the tree uses , and the second assertion of Theorem 11.9 at zero axes , an earlier stage of the induction on axes . Categoricity of \texttt{G\_L} at the level (\texttt{GLCategoricalAt the source G\_L} is Convention 5.3 : without it no eligible subclass exists.

\textbf{Theorem} (\texttt{infra\_11\_11\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass W.eligible T ∧ ∃ hT : Tail W.eligible T, FreeLiftFresh K S W Gd T hT ∧ FiniteFreshProduct K S W Gd T hT ∧ BoundedFreshHull K S W Gd T hT}.

\textbf{Theorem} (\texttt{claim\_11\_11}). The free lift of the fresh singleton type at an active label, along an arrow \texttt{X → V}, is fresh over \texttt{V}. A finite jointly fresh tuple has the product of those singleton types. A bounded jointly fresh list has one type, fixed by its labels, and an all-dominated hull.

\textbf{Theorem} (\texttt{infra\_11\_12\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass W.eligible T ∧ ∃ hT : Tail W.eligible T, FiniteRankCost K S W Gd T hT ∧ BoundedRankCost K S W Gd T hT ∧ ChosenRankCost K S W Gd T hT}.

\textbf{Theorem} (\texttt{claim\_11\_12}). Let \texttt{X → Y} be an arrow. A finite tuple \texttt{d} of \texttt{Y} is contained in a subextension \texttt{X → U → Y} whose complementary pieces are finite; for a bounded \texttt{d} their total size is at most \texttt{max(|d|, ℵ₀)}; if a complementary partition of \texttt{X → Y} is specified, the pieces of \texttt{U} can be taken inside it.

The subextension \texttt{X → U → Y} is one of scheme arrows whose faces are pointed and \texttt{U → Y} reflects the chosen pieces (\texttt{GLSubextension}). The former statement quantified over all levels above a threshold with only \texttt{GLCategoricalAt}, not over the levels of \texttt{G\_L}.

\textbf{Theorem} (\texttt{infra\_11\_13\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass W.eligible T ∧ ∃ hT : Tail W.eligible T, ComplementsAllDominated K S W Gd T hT ∧ ComplementsEmbed K S W Gd T hT}.

\textbf{Theorem} (\texttt{claim\_11\_13}). If \texttt{X → U} has a bounded list \texttt{b} enumerating all its complementary pieces, then \texttt{U} is all-dominated over \texttt{X + b}. It embeds over \texttt{X} into any extension realizing a prescribed matching of these coordinates.

The enumeration lists each complementary coordinate once (\texttt{EnumeratesComplements}). The former statement for arbitrary geometric systems was false (\texttt{AEC.Audit.claim\_11\_13\_false}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/Results.lean}{AEC/Section11/Results.lean}}\par\smallskip

\subsubsection{\texorpdfstring{5 restrict admissible}{5 restrict admissible}}\label{lean:AEC.Section11.infra_11_5_restrict_admissible}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 90--97 --- proof of Lemma 11.2}
\emph{Proof.}\enspace The union assertion follows by induction on the axes.  Unions of old
labels are old.  If a union involves $s\cup\{k\}$ with $s\in Q$, its
old part is an active label containing $s$, and therefore belongs to
$Q$.  This also handles the union of two labels containing $k$.
Restriction to a set of axes replaces $L$ and $Q$, at every retained
step, by their restrictions.  The restricted $Q$ is upward closed in
the restricted $L$.  Steps on discarded axes make no contribution.
This proves the restriction assertion.
\end{sourcequote}

\textbf{Theorem} (\texttt{castUp\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (castUp n)}.

\textbf{Theorem} (\texttt{withLast\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (withLast n)}.

\textbf{Theorem} (\texttt{castUp\_ne\_withLast}). Under the hypotheses displayed in its signature, \texttt{castUp n a ≠ withLast n b}.

\textbf{Theorem} (\texttt{castUp\_mem\_extendFamily\_iff}). Under the hypotheses displayed in its signature, \texttt{castUp n a ∈ extendFamily n L Q ↔ a ∈ L}.

\textbf{Theorem} (\texttt{withLast\_mem\_extendFamily\_iff}). Under the hypotheses displayed in its signature, \texttt{withLast n a ∈ extendFamily n L Q ↔ a ∈ Q}.

\textbf{Theorem} (\texttt{infra\_11\_5\_restrict\_admissible}). Under the hypotheses displayed in its signature, \texttt{Admissible m (restrictFamily ι L)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_5_restrict_admissible.lean}{AEC/Section11/infra\_11\_5\_restrict\_admissible.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 99--104 --- proof of Lemma 11.2}
The displayed union is an active label, since the family is finite and
contains $\varnothing$.  The collections of active labels below $t$
and below $a_L(t)$ agree.  Equation~(12) therefore
gives equality of their $P$-sets.  The inclusion
$X_{a_L(t)}\leq_\K X_t$ and
Corollary~10.10 give equality of the models.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 108--113 --- Remark 11.3}
\textbf{Remark 11.3}.\enspace Union closure alone would not imply the recursive last-axis
description.  For example, $\{\varnothing,\{1,2\}\}$ is union closed,
but its two layers on splitting off axis $2$ have different active
families.  We use the recursive definition, including the upward
closed set $Q$, when identifying a system with an arrow between
systems on fewer axes.
\end{sourcequote}

\subsubsection{\texorpdfstring{4 assemble}{4 assemble}}\label{lean:AEC.Section11.infra_11_4_assemble}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 118--120 --- Lemma 11.4}
\textbf{Lemma 11.4} (Replacement and extension of relative bases).\enspace Suppose $X$ is a geometric system.  For each active $s$, choose any
basis $B_s$ of $P(X_s)$ over $D_s(X)$.  Then the $B_s$ form a
witnessing partition for $X$.
\end{sourcequote}

\textbf{Theorem} (\texttt{infra\_11\_4\_assemble}). Under the hypotheses displayed in its signature, \texttt{Lemma114Replace D n L}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_4_assemble.lean}{AEC/Section11/infra\_11\_4\_assemble.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 11.4: replacement and extension of relative bases}{Lemma 11.4: replacement and extension of relative bases}}\label{lean:AEC.Section11.Lemma114}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 122--125 --- Lemma 11.4}
A componentwise strong system embedding is an arrow precisely when
it preserves the relative independence in
Definition~11.1.  For an arrow, every witnessing partition
of its domain extends to one of its codomain.
\end{sourcequote}

: "Lemma 11.4 (Replacement and extension of relative bases). Suppose X is a geometric system. For each active s, choose any basis B\_s of P(X\_s) over D\_s(X). Then the B\_s form a witnessing partition for X. A componentwise strong system embedding is an arrow precisely when it preserves the relative independence in Definition 11.1. For an arrow, every witnessing partition of its domain extends to one of its codomain."

Definition 11.1 : "An arrow X → Y is a commuting family of pointed strong embeddings for which a witnessing partition for X extends to a witnessing partition for Y. Equivalently, after identifying X with its image, each finite tuple from P(X\_t) independent over D\_t(X) remains independent over D\_t(Y)."

A basis of \texttt{P(X\_s)} over \texttt{D\_s(X)} is a relatively independent set spanning \texttt{P(X\_s)} together with \texttt{D\_s(X)} (\texttt{IsRelBasis}). Independence is computed at the vertex; Theorem 10.5(2) (strong maps over M₀ preserve and reflect independence) makes this the same as computing in the top model . The clauses are stated for pointed systems whose vertices have size at least λ₀, the standing threshold of Section 11 .

\textbf{Definition} (\texttt{GeometricSystem.IndepOver}). \texttt{F ⊆ P(X\_t)} is independent over \texttt{D\_t(X)} (Definition 11.1, ).

\textbf{Definition} (\texttt{GeometricSystem.IsRelBasis}). \texttt{B} is a basis of \texttt{P(X\_t)} over \texttt{D\_t(X)} (Lemma 11.4, ).

\textbf{Definition} (\texttt{GeometricSystem.replacePiece}). A construction producing a term of \texttt{∀ u, u ∈ L → Set (X.vertex u).carrier}.

\textbf{Structure} (\texttt{PointedSystemEmb}). A componentwise strong system embedding of pointed systems : commuting pointed strong embeddings at every vertex.

\textbf{Definition} (\texttt{PointedSystemEmb.IsArrow}). The embedding is an arrow (Definition 11.1, 4338): a witnessing partition for \texttt{X} extends to a witnessing partition for \texttt{Y} (the \texttt{extends\_witness} field of \texttt{PointedSystemMap}).

\textbf{Definition} (\texttt{PointedSystemEmb.PreservesRelIndep}). The embedding preserves relative independence (Definition 11.1, ).

\textbf{Definition} (\texttt{PointedSystemMap.toEmb}). The underlying embedding of an arrow of \texttt{G\_L}.

\textbf{Definition} (\texttt{GeometricSystem.LargeVertices}). All vertices have size at least \texttt{λ₀} .

\textbf{Definition} (\texttt{Lemma114Replace}). Lemma 11.4, first assertion : relative bases form a witnessing partition.

\textbf{Definition} (\texttt{Lemma114Criterion}). Lemma 11.4, second assertion : "A componentwise strong system embedding is an arrow precisely when it preserves the relative independence in Definition 11.1."

\textbf{Definition} (\texttt{Lemma114Extend}). Lemma 11.4, third assertion : "For an arrow, every witnessing partition of its domain extends to one of its codomain."

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/Lemma114.lean}{AEC/Section11/Lemma114.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The pieces of \texttt{R} below \texttt{t}, read at the vertex \texttt{t}}{The pieces of R below t, read at the vertex t}}\label{lean:AEC.Section11.infra_11_4_lower_span}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 129--136 --- proof of Lemma 11.4}
\emph{Proof.}\enspace Fix a witnessing partition $(H_s:s\in L)$, and enumerate $L$ in an
order extending inclusion.  For active $s$,
\[
 D_s(X)=\cl\left(\bigcup_{u\in L,\ u\subsetneq s}H_u\right).
\]
When the piece at $s$ is replaced, previously processed labels not
below $s$ are independent, together with the original piece at $s$,
over this lower span: they are parts of a single independent set.
\end{sourcequote}

\textbf{Definition} (\texttt{GeometricSystem.piecesBelow}). The pieces of \texttt{R} below \texttt{t}, read at the vertex \texttt{t}.

\textbf{Theorem} (\texttt{GeometricSystem.le\_le\_apply}). Under the hypotheses displayed in its signature, \texttt{X.le h2 (X.le h1 x) = X.le h3 x}.

\textbf{Theorem} (\texttt{GeometricSystem.IsPointed.piece\_top\_indep}). A piece element of a witnessing partition is independent in the top.

\textbf{Theorem} (\texttt{GeometricSystem.IsPointed.piece\_le\_mem\_E}). Under the hypotheses displayed in its signature, \texttt{X.le hst z ∈ (PX.mat hD hls0 hX t).E}.

\textbf{Theorem} (\texttt{GeometricSystem.IsPointed.piecesBelow\_subset\_E}). Under the hypotheses displayed in its signature, \texttt{X.piecesBelow R t ⊆ (PX.mat hD hls0 hX t).E}.

\textbf{Theorem} (\texttt{GeometricSystem.IsPointed.inP\_eq\_closure}). Equation (12) in matroid form.

\textbf{Theorem} (\texttt{infra\_11\_4\_lower\_span}). Under the hypotheses displayed in its signature, \texttt{RelativeSpan K X t = PointClosureOf (X.indep t) \{y | ∃ u, ∃ hu : u ∈ L, ∃ hut : u ⊂ t, ∃ z, z ∈ R u hu ∧ X.le (le\_of\_lt hut) z = y\}}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_4_lower_span.lean}{AEC/Section11/infra\_11\_4\_lower\_span.lean}}\par\smallskip

\subsubsection{\texorpdfstring{4 replace one}{4 replace one}}\label{lean:AEC.Section11.infra_11_4_replace_one}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 137--142 --- proof of Lemma 11.4}
Replacing $H_s$ by any basis of the same flat over its lower span
preserves both independence and the span of the union.  Explicitly,
let $C$ be the current pieces below $s$.  Then
$\cl(C\cup B_s)=\cl(C\cup H_s)=P(X_s)$, and $C\cup B_s$ is
independent.  The remaining current pieces were independent over
$\cl(C\cup H_s)$, since the full current partition was independent.
\end{sourcequote}

\textbf{Theorem} (\texttt{GeometricSystem.replacePiece\_self}). Under the hypotheses displayed in its signature, \texttt{X.replacePiece R s B s hs = B}.

\textbf{Theorem} (\texttt{GeometricSystem.replacePiece\_ne}). Under the hypotheses displayed in its signature, \texttt{X.replacePiece R s B w hw = R w hw}.

\textbf{Theorem} (\texttt{infra\_11\_4\_replace\_one}). Under the hypotheses displayed in its signature, \texttt{X.IsWitnessingPartition (X.replacePiece R s B)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_4_replace_one.lean}{AEC/Section11/infra\_11\_4\_replace\_one.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The pieces of \texttt{Z} with the root piece replaced by \texttt{B}}{The pieces of Z with the root piece replaced by B}}\label{lean:AEC.Section11.infra_11_4_replace_root}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_4_replace_one} (sections/11-geometric-systems.tex, lines 137--142).}\par\smallskip

\textbf{Definition} (\texttt{GeometricSystem.rootReplaced}). The pieces of \texttt{Z} with the root piece replaced by \texttt{B}.

\textbf{Theorem} (\texttt{infra\_11\_4\_replace\_root}). Under the hypotheses displayed in its signature, \texttt{∃ θ : Cardinal.\{u\}, ∀ μ, θ ≤ μ → ∀ (Z Z' : GeometricSystem K n L) (PZ : Z.IsPointed D) (PZ' : Z'.IsPointed D), Z.UniformAt μ → Z'.UniformAt μ → ∀ e0 : (Z.vertex …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_4_replace_root.lean}{AEC/Section11/infra\_11\_4\_replace\_root.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 143--147 --- proof of Lemma 11.4}
They remain independent over the equal flat $\cl(C\cup B_s)$.
Thus the new full partition is independent and has the same span.
Applying this replacement at the finitely many active labels gives the
first assertion and Equation~(12) for the new
partition.
\end{sourcequote}

\subsubsection{\texorpdfstring{Lemma 11.4: the vertex pregeometries as matroids}{Lemma 11.4: the vertex pregeometries as matroids}}\label{lean:AEC.Section11.Lemma114Support}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 149--152 --- proof of Lemma 11.4}
If pieces extend along an embedding, any finite independence
calculation in a vertex over its lower span is the same calculation
using the corresponding pieces in the larger independent set.
Relative independence is therefore preserved.
\end{sourcequote}

The pregeometry of Theorem 10.5 at each vertex of a pointed system, as the finitary matroid \texttt{pointMatroid} (AEC/Section10/PointMatroid.lean), and its transport along strong embeddings over M₀ : the matroid of the source is the comap of the matroid of the target.

\textbf{Theorem} (\texttt{pointMatroid\_comap}). \textbf{Transport of the point matroid} : along a strong embedding over \texttt{M₀}, the point matroid of the source is the comap of the point matroid of the target.

\textbf{Definition} (\texttt{GeometricSystem.IsPointed.mat}). The point matroid of the vertex \texttt{t} of a pointed system with large vertices.

\textbf{Instance} (\texttt{GeometricSystem.IsPointed.mat\_finitary}). The canonical instance \texttt{(PX.mat hD hls0 hX t).Finitary}.

\textbf{Theorem} (\texttt{GeometricSystem.IsPointed.mat\_E}). Under the hypotheses displayed in its signature, \texttt{(PX.mat hD hls0 hX t).E = X.inP t}.

\textbf{Theorem} (\texttt{GeometricSystem.IsPointed.indep\_iff}). Finite independence at a vertex is matroid independence of a finite set.

\textbf{Theorem} (\texttt{GeometricSystem.IsPointed.pcl\_eq}). Point closure at a vertex is the matroid closure.

\textbf{Theorem} (\texttt{GeometricSystem.IsPointed.mat\_le}). Along an inclusion of vertices, the matroid of the smaller vertex is the comap.

\textbf{Theorem} (\texttt{PointedSystemEmb.mat\_comap}). Along a componentwise embedding, the matroid of the source vertex is the comap.

\textbf{Theorem} (\texttt{Matroid.image\_closure\_comap}). Images of closures along a comap lie in the closure of the image.

\textbf{Theorem} (\texttt{Matroid.indep\_comap\_image}). Under the hypotheses displayed in its signature, \texttt{(M.comap f).Indep S ↔ M.Indep (f '' S)}.

\textbf{Theorem} (\texttt{GeometricSystem.IsPointed.relativeSpan\_subset\_E}). Under the hypotheses displayed in its signature, \texttt{RelativeSpan K X t ⊆ (PX.mat hD hls0 hX t).E}.

\textbf{Theorem} (\texttt{GeometricSystem.IsPointed.indepOver\_iff}). \textbf{Relative independence is independence in the contraction by the relative span.}

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/Lemma114Support.lean}{AEC/Section11/Lemma114Support.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Contracting a flat spanned by an independent set is contracting the set, on independent sets}{Contracting a flat spanned by an independent set is contracting the set, on independent sets}}\label{lean:AEC.Section11.infra_11_4_criterion_fwd}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Lemma114Support} (sections/11-geometric-systems.tex, lines 149--152).}\par\smallskip

\textbf{Theorem} (\texttt{Matroid.contract\_closure\_indep\_iff}). Contracting a flat spanned by an independent set is contracting the set, on independent sets.

\textbf{Definition} (\texttt{GeometricSystem.piecesStrictBelow}). The pieces of a witnessing partition strictly below \texttt{t}, at the vertex \texttt{t}.

\textbf{Theorem} (\texttt{GeometricSystem.IsWitnessingPartition.label\_eq}). Two pieces meeting at a vertex have the same label.

\textbf{Theorem} (\texttt{GeometricSystem.IsPointed.strictBelow\_indep}). In a pointed system, the pieces strictly below \texttt{t} are independent at \texttt{t} and span \texttt{D\_t}.

\textbf{Theorem} (\texttt{GeometricSystem.strictBelow\_subset}). Under the hypotheses displayed in its signature, \texttt{X.piecesStrictBelow R t ⊆ X.piecesBelow R t}.

\textbf{Theorem} (\texttt{GeometricSystem.IsPointed.relativeSpan\_eq\_closure}). Under the hypotheses displayed in its signature, \texttt{RelativeSpan K X t = (PX.mat hD hls0 hX t).closure (X.piecesStrictBelow R t)}.

\textbf{Theorem} (\texttt{GeometricSystem.IsPointed.indepOver\_iff\_strict}). Relative independence at \texttt{t} is independence after contracting the pieces strictly below.

\textbf{Theorem} (\texttt{infra\_11\_4\_criterion\_fwd}). Under the hypotheses displayed in its signature, \texttt{f.PreservesRelIndep}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_4_criterion_fwd.lean}{AEC/Section11/infra\_11\_4\_criterion\_fwd.lean}}\par\smallskip

\subsubsection{\texorpdfstring{4 piece relbasis}{4 piece relbasis}}\label{lean:AEC.Section11.infra_11_4_piece_relbasis}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 154--159 --- proof of Lemma 11.4}
Conversely, let $(B_s)$ be an arbitrary witnessing partition of the
domain, viewed as a subsystem of $Y$.  Preservation implies that
$B_s$ is independent over $D_s(Y)$.  Extend it to a relative basis
$B_s\cup C_s$ of $P(Y_s)$ over $D_s(Y)$.  The first assertion, applied
to $Y$, says that these choices assemble into a witnessing partition
of $Y$.  This proves both the equivalence and the final assertion.
\end{sourcequote}

\textbf{Theorem} (\texttt{infra\_11\_4\_piece\_relbasis}). Under the hypotheses displayed in its signature, \texttt{X.IsRelBasis s (R s hs)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_4_piece_relbasis.lean}{AEC/Section11/infra\_11\_4\_piece\_relbasis.lean}}\par\smallskip

\subsubsection{\texorpdfstring{4 extend relbasis}{4 extend relbasis}}\label{lean:AEC.Section11.infra_11_4_extend_relbasis}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_4_piece_relbasis} (sections/11-geometric-systems.tex, lines 154--159).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_11\_4\_extend\_relbasis}). Under the hypotheses displayed in its signature, \texttt{∃ B, F ⊆ B ∧ X.IsRelBasis t B}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_4_extend_relbasis.lean}{AEC/Section11/infra\_11\_4\_extend\_relbasis.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Preservation of finite relative independence gives preservation for arbitrary sets: the definition of …}{Preservation of finite relative independence gives preservation for arbitrary sets: the definition of ...}}\label{lean:AEC.Section11.infra_11_4_extend_of_preserves}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_4_piece_relbasis} (sections/11-geometric-systems.tex, lines 154--159).}\par\smallskip

\textbf{Theorem} (\texttt{GeometricSystem.IndepOver.mono}). Under the hypotheses displayed in its signature, \texttt{X.IndepOver t G}.

\textbf{Theorem} (\texttt{PointedSystemEmb.PreservesRelIndep.image}). Preservation of finite relative independence gives preservation for arbitrary sets: the definition of relative independence is finitary.

\textbf{Theorem} (\texttt{infra\_11\_4\_extend\_of\_preserves}). Under the hypotheses displayed in its signature, \texttt{∃ Q : ∀ s, s ∈ L → Set (Y.vertex s).carrier, Y.IsWitnessingPartition Q ∧ ∀ s (hs : s ∈ L), f.onVertex s '' R s hs ⊆ Q s hs}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_4_extend_of_preserves.lean}{AEC/Section11/infra\_11\_4\_extend\_of\_preserves.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 164--166 --- Lemma 11.5}
\textbf{Lemma 11.5} (Structural properties and the last-axis description).\enspace Arrows compose and satisfy coherence.  Same-level chains of total
size the level have unions in $\mathcal G_L$, with the common-upper-
bound clause also for arrows into a larger eligible level.
\end{sourcequote}

\subsubsection{\texorpdfstring{Lemma 11.5: the two layers of a system on one more axis}{Lemma 11.5: the two layers of a system on one more axis}}\label{lean:AEC.Section11.Lemma115}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 168--172 --- Lemma 11.5}
Restriction to any subset of axes preserves systems and arrows.
If $L'=L\cup\{s\cup\{k\}:s\in Q\}$, splitting off the last axis
identifies a system of shape $L'$ with an arrow $X\to Y$ in
$\mathcal G_L$ such that the complementary piece at $s$ has size
$\mu$ for $s\in Q$ and is empty for $s\notin Q$.
\end{sourcequote}

(Lemma 11.5): "If L' = L ∪ \{s ∪ \{k\}: s ∈ Q\}, splitting off the last axis identifies a system of shape L' with an arrow X → Y in G\_L such that the complementary piece at s has size µ for s ∈ Q and is empty for s ∉ Q." Proof : "put X\_s = Z\_s and Y\_s = Z\_\{s∪\{k\}\}. A partition for Y is obtained by combining H\_s with H\_\{s∪\{k\}\} when s ∈ Q, and using H\_s alone otherwise."

This file builds the two layers (\texttt{lowerLayer}, \texttt{upperLayer}) and the layer map. Their pointedness, uniformity and the arrow property are \texttt{infra\_11\_5\_split}.

\textbf{Theorem} (\texttt{castUp\_mem\_extendFamily}). Under the hypotheses displayed in its signature, \texttt{castUp n s ∈ extendFamily n L Q}.

\textbf{Theorem} (\texttt{withLast\_mem\_extendFamily}). Under the hypotheses displayed in its signature, \texttt{withLast n s ∈ extendFamily n L Q}.

\textbf{Theorem} (\texttt{castUp\_subset\_withLast}). Under the hypotheses displayed in its signature, \texttt{castUp n s ⊆ withLast n s}.

\textbf{Theorem} (\texttt{castUp\_subset\_castUp\_iff}). Under the hypotheses displayed in its signature, \texttt{castUp n s ⊆ castUp n t ↔ s ⊆ t}.

\textbf{Theorem} (\texttt{castUp\_subset\_withLast\_iff}). Under the hypotheses displayed in its signature, \texttt{castUp n s ⊆ withLast n t ↔ s ⊆ t}.

\textbf{Theorem} (\texttt{withLast\_subset\_withLast\_iff}). Under the hypotheses displayed in its signature, \texttt{withLast n s ⊆ withLast n t ↔ s ⊆ t}.

\textbf{Theorem} (\texttt{withLast\_not\_subset\_castUp}). Under the hypotheses displayed in its signature, \texttt{¬ withLast n s ⊆ castUp n t}.

\textbf{Definition} (\texttt{GeometricSystem.lowerLayer}). The lower layer \texttt{X\_s = Z\_s} of a system on one more axis .

\textbf{Definition} (\texttt{GeometricSystem.upperPiece}). The upper piece at \texttt{s}: \texttt{H\_s} combined with \texttt{H\_\{s∪\{k\}\}} when \texttt{s ∈ Q} .

\textbf{Definition} (\texttt{GeometricSystem.upperComplement}). The complementary piece at \texttt{s}: \texttt{H\_\{s∪\{k\}\}} for \texttt{s ∈ Q}, empty otherwise .

\textbf{Definition} (\texttt{GeometricSystem.upperLayer}). The upper layer \texttt{Y\_s = Z\_\{s∪\{k\}\}} .

\textbf{Definition} (\texttt{GeometricSystem.layerMap}). The layer map \texttt{X\_s = Z\_s ≤ Z\_\{s∪\{k\}\} = Y\_s}.

\textbf{Theorem} (\texttt{GeometricArrow.exists\_comp}). Composition of piece-preserving geometric arrows (used once pieces have been chosen, Theorem 11.9(2)). Formerly stated as \texttt{lemma\_11\_5}.

\textbf{Definition} (\texttt{Lemma115Comp}). "Arrows compose" .

\textbf{Definition} (\texttt{Lemma115Coherence}). "and satisfy coherence" (; proof ).

\textbf{Definition} (\texttt{Lemma115Union}). "Same-level chains of total size the level have unions in G\_L, with the common-upperbound clause also for arrows into a larger eligible level" . The chain is indexed by a well-order of size at most \texttt{µ}; the union is uniform at \texttt{µ}, covered by the stages, and maps by an arrow into any common upper bound, also at a larger level \texttt{ν ≥ µ}.

\textbf{Definition} (\texttt{restrictFamily}). The labels of \texttt{L} inside the image of the axes \texttt{ι : Fin m ↪o Fin n}, read on \texttt{Fin m}.

\textbf{Definition} (\texttt{Lemma115Restrict}). "Restriction to any subset of axes preserves systems and arrows" (; proof ). The subset \texttt{B} of the axes is the image of an order embedding \texttt{ι}, with the inherited order (Lemma 11.2).

\textbf{Definition} (\texttt{Lemma115Split}). "splitting off the last axis identifies a system of shape L' with an arrow X → Y in G\_L such that the complementary piece at s has size µ for s ∈ Q and is empty for s ∉ Q" , the direction system ↦ arrow (proof ).

\textbf{Definition} (\texttt{Lemma115Glue}). The converse direction arrow ↦ system : the layers of the glued system are identified with \texttt{X} and \texttt{Y} by vertexwise isomorphisms respecting inclusions, copies, the arrow, the old pieces and the complements.

\textbf{Definition} (\texttt{Lemma115Maps}). Splitting off the last axis is compatible with maps : maps of the two layers commuting with the layer arrows, carrying old pieces to old pieces and complements to complements, are the layers of one map of systems of shape L'.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/Lemma115.lean}{AEC/Section11/Lemma115.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Independence transfers along the inclusions of a pointed system above \texttt{λ₀} (Theorem 10.5)}{Independence transfers along the inclusions of a pointed system above lambda0 (Theorem 10.5)}}\label{lean:AEC.Section11.infra_11_5_split}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Lemma115} (sections/11-geometric-systems.tex, lines 168--172).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_11\_5\_le\_le}). Under the hypotheses displayed in its signature, \texttt{Z.le h2 (Z.le h1 x) = Z.le h3 x}.

\textbf{Theorem} (\texttt{infra\_11\_5\_image\_le}). Under the hypotheses displayed in its signature, \texttt{Z.le h2 '' (Z.le h1 '' A) = Z.le h3 '' A}.

\textbf{Theorem} (\texttt{infra\_11\_5\_indep\_le}). Independence transfers along the inclusions of a pointed system above \texttt{λ₀} (Theorem 10.5).

\textbf{Theorem} (\texttt{infra\_11\_5\_card\_vertex}). A pointed system uniform at \texttt{μ ≥ λ₀} has all vertices of size at least \texttt{λ₀}.

\textbf{Theorem} (\texttt{infra\_11\_5\_split}). Under the hypotheses displayed in its signature, \texttt{∃ θ : Cardinal.\{u\}, ∀ μ, θ ≤ μ → ∀ (Q : Set (Finset (Fin n))) (hQ : Q ⊆ L), UpwardClosed L Q → Lemma115Split D hL hQ μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_5_split.lean}{AEC/Section11/infra\_11\_5\_split.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The glued vertex map}{The glued vertex map}}\label{lean:AEC.Section11.infra_11_5_maps}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Lemma115} (sections/11-geometric-systems.tex, lines 168--172).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_11\_5\_label\_cases}). Under the hypotheses displayed in its signature, \texttt{(Fin.last n ∉ t ∧ castUp n (toOld n t) = t) ∨ (Fin.last n ∈ t ∧ withLast n (toOld n t) = t)}.

\textbf{Theorem} (\texttt{infra\_11\_5\_label\_rep}). Under the hypotheses displayed in its signature, \texttt{(∃ a, t = castUp n a) ∨ ∃ a, t = withLast n a}.

\textbf{Definition} (\texttt{infra\_11\_5\_glueMap}). The glued vertex map.

\textbf{Theorem} (\texttt{infra\_11\_5\_glueMap\_castUp}). Under the hypotheses displayed in its signature, \texttt{infra\_11\_5\_glueMap φ g (castUp n s) = φ.onVertex s}.

\textbf{Theorem} (\texttt{infra\_11\_5\_glueMap\_withLast}). Under the hypotheses displayed in its signature, \texttt{infra\_11\_5\_glueMap φ g (withLast n s) = g.onVertex s}.

\textbf{Theorem} (\texttt{infra\_11\_5\_maps}). Under the hypotheses displayed in its signature, \texttt{Lemma115Maps (K := K) hL hQ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_5_maps.lean}{AEC/Section11/infra\_11\_5\_maps.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Transport of the point set and of finite independence along an isomorphism over \texttt{M₀}}{Transport of the point set and of finite independence along an isomorphism over M0}}\label{lean:AEC.Section11.infra_11_5_glue_pointed}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Lemma115} (sections/11-geometric-systems.tex, lines 168--172).}\par\smallskip

\textbf{Theorem} (\texttt{glue\_pointed\_equiv}). Transport of the point set and of finite independence along an isomorphism over \texttt{M₀}.

\textbf{Theorem} (\texttt{infra\_11\_5\_glue\_pointed}). The glued system is pointed, with the copies of \texttt{X the source X.UniformAt μ}, \texttt{Y.UniformAt μ}, \texttt{\#C\_s = μ} and \texttt{Z.UniformAt μ} were not used); Theorem 14.3 glues non-uniform layers (\texttt{infra\_14\_3\_st\_glue}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_5_glue_pointed.lean}{AEC/Section11/infra\_11\_5\_glue\_pointed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{5 restrict}{5 restrict}}\label{lean:AEC.Section11.infra_11_5_restrict}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Lemma115} (sections/11-geometric-systems.tex, lines 168--172).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_11\_5\_restrict}). Under the hypotheses displayed in its signature, \texttt{∃ θ : Cardinal.\{u\}, ∀ μ, θ ≤ μ → Lemma115Restrict D n L μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_5_restrict.lean}{AEC/Section11/infra\_11\_5\_restrict.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 11.5}{Assembly of the proof of result 11.5}}\label{lean:AEC.Section11.infra_11_5_coherence}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 176--180 --- proof of Lemma 11.5}
\emph{Proof.}\enspace Composition follows from the relative independence criterion.
For coherence, suppose $X\subseteq Y$, and both embed by arrows in
$Z$.  Independence over $D_t(X)$ implies independence over $D_t(Z)$,
and hence over its subset $D_t(Y)$.  Componentwise coherence is the
AEC coherence axiom.
\end{sourcequote}

\textbf{Theorem} (\texttt{infra\_11\_5\_coherence}). Under the hypotheses displayed in its signature, \texttt{∃ θ : Cardinal.\{u\}, ∀ μ, θ ≤ μ → Lemma115Coherence D n L μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_5_coherence.lean}{AEC/Section11/infra\_11\_5\_coherence.lean}}\par\smallskip

\subsubsection{\texorpdfstring{5 comp}{5 comp}}\label{lean:AEC.Section11.infra_11_5_comp}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_5_coherence} (sections/11-geometric-systems.tex, lines 176--180).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_11\_5\_comp}). Under the hypotheses displayed in its signature, \texttt{∃ θ : Cardinal.\{u\}, ∀ μ, θ ≤ μ → Lemma115Comp D n L μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_5_comp.lean}{AEC/Section11/infra\_11\_5\_comp.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 11.5, unions of chains: support}{Lemma 11.5, unions of chains: support}}\label{lean:AEC.Section11.Lemma115Union}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 182--186 --- proof of Lemma 11.5}
For a continuous chain, extend witnessing pieces successively using
Lemma~11.4, and take their unions at limit stages.
Every finite independent sublist and every finite dependence witness
occurs at a stage.  The resulting union pieces are independent and
span every vertex of the componentwise union.
\end{sourcequote}

Shared facts for the union clause of Lemma 11.5 : uniform systems have large vertices , directed unions of relatively independent sets, arrows preserve and reflect relative independence (Lemma 11.4), the identity at a stage of a chain, and the lift out of a componentwise union of a chain of strong embeddings (Lemma 2.1, \texttt{directLimit\_in\_class}).

\textbf{Theorem} (\texttt{GeometricSystem.UniformAt.largeVertices}). Uniform systems at a level \texttt{µ ≥ λ₀} have all vertices of size at least \texttt{λ₀}: the root piece has size \texttt{µ} and embeds in every vertex .

\textbf{Theorem} (\texttt{GeometricSystem.IndepOver.iUnion}). Under the hypotheses displayed in its signature, \texttt{X.IndepOver t (⋃ a, F a)}.

\textbf{Theorem} (\texttt{PointedSystemMap.preservesRelIndep}). The arrows of \texttt{G\_L} preserve relative independence (Lemma 11.4, ).

\textbf{Theorem} (\texttt{PointedSystemEmb.indepOver\_reflect}). Arrows reflect relative independence along partitions that extend .

\textbf{Theorem} (\texttt{PointedSystemMap.chain\_self}). In a chain of arrows with \texttt{f (j ≤ k) ∘ f (i ≤ j) = f (i ≤ k)}, the map at \texttt{i ≤ i} is the identity (it is idempotent and injective).

\textbf{Theorem} (\texttt{GeometricSystem.IsPointed.isRelBasis\_isBase}). In a pointed system, a relative basis is a base of the matroid contracted by \texttt{D\_t}.

\textbf{Theorem} (\texttt{GeometricSystem.IsPointed.isRelBasis\_card}). Relative bases at a vertex have the same cardinality (bases of a finitary matroid).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/Lemma115Union.lean}{AEC/Section11/Lemma115Union.lean}}\par\smallskip

\subsubsection{\texorpdfstring{5 union system}{5 union system}}\label{lean:AEC.Section11.infra_11_5_union_system}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Lemma115Union} (sections/11-geometric-systems.tex, lines 182--186).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_11\_5\_union\_system}). Under the hypotheses displayed in its signature, \texttt{∃ (U : GeometricSystem K n L) (PU : U.IsPointed D) (g : ∀ i, PointedSystemMap (P i) PU), U.UniformAt μ ∧ (∀ \{i j : I\} (hij : i ≤ j) t, ((g j).onVertex t).comp ((f …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_5_union_system.lean}{AEC/Section11/infra\_11\_5\_union\_system.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 11.5 union clause, with the level only assumed infinite}{Lemma 11.5 union clause, with the level only assumed infinite}}\label{lean:AEC.Section11.infra_11_5_union_system_inf}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Lemma115Union} (sections/11-geometric-systems.tex, lines 182--186).}\par\smallskip

It was used only for large vertices, which pointed systems already have through their copies of M₀ (\texttt{D.card\_eq}), and for \texttt{ℵ₀ ≤ μ}. \texttt{infra\_11\_10\_tb\_build} assumes no bound λ₀ ≤ µ, and eligible levels are infinite .

\textbf{Theorem} (\texttt{infra\_11\_5\_union\_system\_inf}). Under the hypotheses displayed in its signature, \texttt{∃ (U : GeometricSystem K n L) (PU : U.IsPointed D) (g : ∀ i, PointedSystemMap (P i) PU), U.UniformAt μ ∧ (∀ \{i j : I\} (hij : i ≤ j) t, ((g j).onVertex t).comp ((f …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_5_union_system_inf.lean}{AEC/Section11/infra\_11\_5\_union\_system\_inf.lean}}\par\smallskip

\subsubsection{\texorpdfstring{5 union pieces}{5 union pieces}}\label{lean:AEC.Section11.infra_11_5_union_pieces}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 186--191 --- proof of Lemma 11.5}
Each contains $\mu$
elements from the first stage and has size at most $\mu$, so all
pieces still have size $\mu$.  For a chain which is not initially
continuous, insert its earlier unions: the preceding construction
applies recursively, and the common-upper-bound argument in the next
paragraph supplies its connecting arrows.
\end{sourcequote}

\textbf{Theorem} (\texttt{infra\_11\_5\_union\_pieces}). Under the hypotheses displayed in its signature, \texttt{∃ R : ∀ i s, s ∈ L → Set ((X i).vertex s).carrier, (∀ i, (X i).IsWitnessingPartition (R i)) ∧ ∀ \{i j : I\} (hij : i ≤ j) s (hs : s ∈ L), (f hij).onVertex s '' R i s hs ⊆ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_5_union_pieces.lean}{AEC/Section11/infra\_11\_5\_union\_pieces.lean}}\par\smallskip

\subsubsection{\texorpdfstring{5 union upper}{5 union upper}}\label{lean:AEC.Section11.infra_11_5_union_upper}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 193--198 --- proof of Lemma 11.5}
If each stage maps by an arrow into $Z$, a finite tuple independent
over the lower span of the union is independent over the lower span
at any stage containing it.  Its image is independent over $D_t(Z)$.
The componentwise AEC common-upper-bound axiom supplies the strong
maps, so the union map is an arrow.  This argument also permits a
larger level for $Z$.
\end{sourcequote}

\textbf{Theorem} (\texttt{infra\_11\_5\_union\_upper}). Under the hypotheses displayed in its signature, \texttt{∀ ν, μ ≤ ν → ∀ (Z : GeometricSystem K n L) (PZ : Z.IsPointed D), Z.UniformAt ν → ∀ (h : ∀ i, PointedSystemMap (P i) PZ), (∀ \{i j : I\} (hij : i ≤ j) t, ((h j).onVertex …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_5_union_upper.lean}{AEC/Section11/infra\_11\_5\_union\_upper.lean}}\par\smallskip

\subsubsection{\texorpdfstring{5 union}{5 union}}\label{lean:AEC.Section11.infra_11_5_union}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_5_union_upper} (sections/11-geometric-systems.tex, lines 193--198).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_11\_5\_union}). Under the hypotheses displayed in its signature, \texttt{∃ θ : Cardinal.\{u\}, ∀ μ, θ ≤ μ → Lemma115Union D n L μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_5_union.lean}{AEC/Section11/infra\_11\_5\_union.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The labels below \texttt{t} on the retained axes are the retained labels below \texttt{t}}{The labels below t on the retained axes are the retained labels below t}}\label{lean:AEC.Section11.infra_11_5_restrict_systems}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 200--204 --- proof of Lemma 11.5}
On restricting to axes $B\subseteq A$, retain the pieces whose labels
are contained in $B$.  They are a basis of $P(X_B)$ and satisfy the
required span identities.  For a retained vertex all its proper
subsets are still retained; its relative independence test is
therefore exactly the old test.
\end{sourcequote}

\textbf{Theorem} (\texttt{GeometricSystem.restrictAxes\_set\_eq}). The labels below \texttt{t} on the retained axes are the retained labels below \texttt{t}.

\textbf{Definition} (\texttt{GeometricSystem.restrictAxes}). \textbf{Restriction to a set of axes} : the vertices, maps and independence on the retained axes, with the pieces whose labels are contained in them.

\textbf{Theorem} (\texttt{GeometricSystem.restrictAxes\_witnessing}). Under the hypotheses displayed in its signature, \texttt{(X.restrictAxes ι hA).IsWitnessingPartition (fun s hs => R (s.map ι.toEmbedding) hs)}.

\textbf{Definition} (\texttt{GeometricSystem.IsPointed.restrictAxes}). The restriction of a pointed system is pointed.

\textbf{Theorem} (\texttt{infra\_11\_5\_restrict\_systems}). Under the hypotheses displayed in its signature, \texttt{∀ (X : GeometricSystem K n L) (PX : X.IsPointed D), X.UniformAt μ → ∃ (X' : GeometricSystem K m (restrictFamily ι L)) (PX' : X'.IsPointed D), X'.UniformAt μ ∧ (∀ s, …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_5_restrict_systems.lean}{AEC/Section11/infra\_11\_5\_restrict\_systems.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 206--210 --- proof of Lemma 11.5}
Finally let $Z$ have shape $L'$, and put $X_s=Z_s$ and
$Y_s=Z_{s\cup\{k\}}$.  A partition for $Y$ is obtained by combining
$H_s$ with $H_{s\cup\{k\}}$ when $s\in Q$, and using $H_s$ alone
otherwise.  These choices extend the pieces of $X$, and their
complements have the asserted sizes.
\end{sourcequote}

\subsubsection{\texorpdfstring{A substructure of a model, as a model}{A substructure of a model, as a model}}\label{lean:AEC.Section11.infra_11_5_glue_system}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 210--215 --- proof of Lemma 11.5}
Conversely, extend pieces of
$X$ to pieces of $Y$ along such an arrow, give the old pieces labels
$s$ and their complements labels $s\cup\{k\}$, and use $X$ and $Y$
as the two layers.  The span identities give a system of shape $L'$.
Inactive vertices cause no exception, by
Lemma~11.2.
\end{sourcequote}

\textbf{Theorem} (\texttt{le\_self'}). Under the hypotheses displayed in its signature, \texttt{X.le h x = x}.

\textbf{Theorem} (\texttt{le\_le}). Under the hypotheses displayed in its signature, \texttt{X.le h₂ (X.le h₁ x) = X.le (h₁.trans h₂) x}.

\textbf{Theorem} (\texttt{comm\_apply}). Under the hypotheses displayed in its signature, \texttt{f.onVertex t (X.le h x) = Y.le h (f.onVertex s x)}.

\textbf{Theorem} (\texttt{family\_transport}). Under the hypotheses displayed in its signature, \texttt{X.le e '' P u hu = P u' hu'}.

\textbf{Theorem} (\texttt{indep\_transport}). Under the hypotheses displayed in its signature, \texttt{X.indep u' (X.le e '' S) ↔ X.indep u S}.

\textbf{Theorem} (\texttt{le\_surjective}). Under the hypotheses displayed in its signature, \texttt{Function.Surjective (X.le e)}.

\textbf{Theorem} (\texttt{PointClosureOf.image\_equiv}). Under the hypotheses displayed in its signature, \texttt{PointClosureOf iB (e '' A) = e '' PointClosureOf iA A}.

\textbf{Definition} (\texttt{subModel}). A substructure of a model, as a model.

\textbf{Theorem} (\texttt{strong\_subtype}). A substructure that is the range of a strong embedding is strong (by isomorphism).

\textbf{Theorem} (\texttt{toOld\_mem}). Under the hypotheses displayed in its signature, \texttt{toOld n t ∈ L}.

\textbf{Definition} (\texttt{R}). The carrier of the glued vertex \texttt{t} inside \texttt{Y\_\{t ∖ \{k\}\}}: everything when \texttt{k ∈ t}, the image of \texttt{X\_\{t ∖ \{k\}\}} otherwise (the lower layer is \texttt{X}, identified with its image in \texttt{Y}).

\textbf{Theorem} (\texttt{mem\_R}). Under the hypotheses displayed in its signature, \texttt{y ∈ R f t ↔ Fin.last n ∈ t ∨ ∃ x, f.onVertex (toOld n t) x = y}.

\textbf{Definition} (\texttt{V}). The glued vertex.

\textbf{Theorem} (\texttt{strongR}). Under the hypotheses displayed in its signature, \texttt{K.Strong (M := V f t) (N := Y.vertex (toOld n t)) (R f t).subtype}.

\textbf{Definition} (\texttt{le'}). The glued inclusion.

\textbf{Definition} (\texttt{gPiece}). The glued pieces: \texttt{H\_s} of \texttt{X} at \texttt{s}, the complement \texttt{C\_s} at \texttt{s ∪ \{k\}}.

\textbf{Definition} (\texttt{glued}). The glued system .

\textbf{Theorem} (\texttt{glued\_inP}). Under the hypotheses displayed in its signature, \texttt{(glued f hL hQ hQu C).inP t = PointClosureOf (α := (V f t).carrier) (fun S => Y.indep (toOld n t) (Subtype.val '' S)) \{y : (V f t).carrier | ∃ s, ∃ hs : s ∈ extendFamily …}.

\textbf{Definition} (\texttt{a0}). The lower identification \texttt{X\_s ≅ Z\_s}.

\textbf{Theorem} (\texttt{a0\_surj}). Under the hypotheses displayed in its signature, \texttt{Function.Surjective (a0 f s)}.

\textbf{Definition} (\texttt{b0}). The upper identification \texttt{Y\_s ≅ Z\_\{s ∪ \{k\}\}}.

\textbf{Theorem} (\texttt{b0\_surj}). Under the hypotheses displayed in its signature, \texttt{Function.Surjective (b0 f s)}.

\textbf{Theorem} (\texttt{piece\_castUp}). Under the hypotheses displayed in its signature, \texttt{a0 f s '' X.piece s hs = gPiece f hQ C (castUp n s) (castUp\_mem\_extendFamily hs)}.

\textbf{Theorem} (\texttt{complement\_withLast}). Under the hypotheses displayed in its signature, \texttt{b0 f s '' C s hs = (glued f hL hQ hQu C).upperComplement s hs}.

\textbf{Theorem} (\texttt{indep\_castUp}). Under the hypotheses displayed in its signature, \texttt{(glued f hL hQ hQu C).indep (castUp n s) (a0 f s '' S) ↔ X.indep s S}.

\textbf{Theorem} (\texttt{indep\_withLast}). Under the hypotheses displayed in its signature, \texttt{(glued f hL hQ hQu C).indep (withLast n s) (b0 f s '' S) ↔ Y.indep s S}.

\textbf{Theorem} (\texttt{lower\_castUp}). Under the hypotheses displayed in its signature, \texttt{\{y | ∃ u, ∃ hu : u ∈ extendFamily n L Q, ∃ hut : u ⊆ castUp n s, ∃ z, z ∈ gPiece f hQ C u hu ∧ le' f hut z = y\} = a0 f s '' X.lower s}.

\textbf{Theorem} (\texttt{lower\_withLast}). Under the hypotheses displayed in its signature, \texttt{\{y | ∃ u, ∃ hu : u ∈ extendFamily n L Q, ∃ hut : u ⊆ withLast n s, ∃ z, z ∈ gPiece f hQ C u hu ∧ le' f hut z = y\} = b0 f s '' Y.lower s}.

\textbf{Theorem} (\texttt{infra\_11\_5\_glue\_system}). The glued system of shape \texttt{L'}: lower layer \texttt{X}, upper layer \texttt{Y}, old pieces at the labels \texttt{s}, complements at the labels \texttt{s ∪ \{k\}}; its vertices are identified with those of \texttt{X} and \texttt{Y} compatibly with inclusions, the arrow, independence, point sets and pieces, and it is uniform at \texttt{µ} .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_5_glue_system.lean}{AEC/Section11/infra\_11\_5\_glue\_system.lean}}\par\smallskip

\subsubsection{\texorpdfstring{5 glue}{5 glue}}\label{lean:AEC.Section11.infra_11_5_glue}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_5_glue_system} (sections/11-geometric-systems.tex, lines 210--215).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_11\_5\_glue}). Under the hypotheses displayed in its signature, \texttt{∃ θ : Cardinal.\{u\}, ∀ μ, θ ≤ μ → ∀ (Q : Set (Finset (Fin n))) (hQ : Q ⊆ L), UpwardClosed L Q → Lemma115Glue D hL hQ μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_5_glue.lean}{AEC/Section11/infra\_11\_5\_glue.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 218--223}
For later use, preservation of relative independence also preserves
finite rank calculations modulo the lower span.  For finite tuples
$a,c$ in a vertex, the condition that $a$ be independent over
$D_t(X)\cup c$ is determined by the ranks, modulo $D_t(X)$, of
sublists of $a,c$.  These ranks are determined by which sublists are
independent.  Thus arrows preserve this condition as well.
\end{sourcequote}

\subsection{\texorpdfstring{Order presentations and their rank}{Order presentations and their rank}}\label{sub:11.2}

\subsubsection{\texorpdfstring{The pointed order template (Proposition 11.6)}{The pointed order template (Proposition 11.6)}}\label{lean:AEC.Section11.PointedOrderTemplate}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 229--232 --- Proposition 11.6}
\textbf{Proposition 11.6} (Tiled presentations).\enspace Let $L$ be admissible and let $\mu$ be sufficiently large for the
pointed pregeometry and the no-proper-pair conclusion.  The order
template $E$ gives a presentation in $\mathcal G_L$ as follows.
Choose a fixed initial order carrying the whole enumeration of $M_0$.
\end{sourcequote}

: "The order template E gives a presentation in G\_L as follows. Choose a fixed initial order carrying the whole enumeration of M\_0."; ; .

\texttt{PointedOrderTemplate D}: an order presentation \texttt{E} (Theorem 2.6, \texttt{OrderPresentation}) with a fixed nonempty initial order \texttt{J₀} and a pointed strong copy of \texttt{M₀} (with its diagram \texttt{Δ}) in \texttt{E(J₀)}.

\textbf{Structure} (\texttt{PointedOrderTemplate}). \textbf{The fixed pointed order template} : the order template \texttt{E} of Theorem 2.6 and a fixed initial order \texttt{J₀} whose presented model \texttt{E(J₀)} carries the whole enumeration of \texttt{M₀} as a pointed strong copy.

\textbf{Definition} (\texttt{PointedOrderTemplate.toPlacement}). The placement of the enumeration of \texttt{M₀} underlying a pointed template.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/PointedOrderTemplate.lean}{AEC/Section11/PointedOrderTemplate.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The tiled orders present objects of G\_L at µ}{The tiled orders present objects of G\_L at mu}}\label{lean:AEC.Section11.infra_11_6_presents}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.PointedOrderTemplate} (sections/11-geometric-systems.tex, lines 229--232).}\par\smallskip

This module establishes the following: the tiled orders present objects of G\_L at µ.

\textbf{Theorem} (\texttt{infra\_11\_6\_presents}). Every tiled datum at a sufficiently large \texttt{µ} presents a pointed system uniform at \texttt{µ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_6_presents.lean}{AEC/Section11/infra\_11\_6\_presents.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The fixed pointed template}{The fixed pointed template}}\label{lean:AEC.Section11.infra_11_6_template}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.PointedOrderTemplate} (sections/11-geometric-systems.tex, lines 229--232).}\par\smallskip

This module establishes the following: the fixed pointed template.

\textbf{Theorem} (\texttt{infra\_11\_6\_template}). The order template of Theorem 2.6 with a fixed initial order carrying a pointed copy of \texttt{M₀}. At the sufficiently closed level \texttt{λ₀} the model \texttt{E(J₀)} of the initial order \texttt{J₀} of size \texttt{λ₀} is isomorphic to \texttt{M₀} (categoricity at \texttt{λ₀}), which gives the pointed copy with its diagram \texttt{Δ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_6_template.lean}{AEC/Section11/infra\_11\_6\_template.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Tiled orders (Proposition 11.6)}{Tiled orders (Proposition 11.6)}}\label{lean:AEC.Section11.TiledOrders}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 233--238 --- Proposition 11.6}
For each active label $t$, choose a tile $T_t$, preceded by a buffer
$B_t$, and concatenate these finitely many pairs after the initial
order, in any fixed order.  Every tile and buffer is a dense linear
order without endpoints of size $\mu$.  In vertex $s$ retain the
initial order, all buffers, and just the tiles with labels $t\subseteq
s$.
\end{sourcequote}

(Proposition 11.6): "Choose a fixed initial order carrying the whole enumeration of M\_0. For each active label t, choose a tile T\_t, preceded by a buffer B\_t, and concatenate these finitely many pairs after the initial order, in any fixed order. Every tile and buffer is a dense linear order without endpoints of size µ. In vertex s retain the initial order, all buffers, and just the tiles with labels t ⊆ s."

- \texttt{SlotLabel σ}: the active labels, ordered by the fixed concatenation order \texttt{σ} ("in any fixed order"). - \texttt{TiledOrders J₀ σ}: a tile \texttt{T\_t} and a buffer \texttt{B\_t} for every active label \texttt{t}. - \texttt{TiledOrders.Pos}: the concatenated order \texttt{J₀ + Σ\_t (B\_t + T\_t)} (lexicographic). - \texttt{TiledOrders.Vertex s}: the suborder \texttt{I\_s} retained in vertex \texttt{s} (initial order, all buffers, the tiles with labels \texttt{t ⊆ s}), for every set of axes \texttt{s} (active or not). - \texttt{TiledOrders.IsAt μ}: every tile and buffer is a dense linear order without endpoints of size µ.

\textbf{Definition} (\texttt{ActiveLabel}). The active labels of \texttt{L}.

\textbf{Definition} (\texttt{SlotLabel}). The active labels ordered by a fixed concatenation order \texttt{σ} .

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{LinearOrder (SlotLabel σ)}.

\textbf{Structure} (\texttt{TiledOrders}). \textbf{Tiled orders} (Proposition 11.6, ): over a fixed initial order \texttt{J₀}, a tile \texttt{T\_t} preceded by a buffer \texttt{B\_t} for each active label \texttt{t}, concatenated in the fixed order \texttt{σ}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{LinearOrder (d.tile i)}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{LinearOrder (d.buffer i)}.

\textbf{Definition} (\texttt{Pos}). The concatenated order \texttt{J₀ + Σ\_t (B\_t + T\_t)}: each buffer precedes its tile, the pairs follow the initial order in the fixed order \texttt{σ} .

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{LinearOrder d.Pos}.

\textbf{Definition} (\texttt{Pos.init}). A position of the initial order.

\textbf{Definition} (\texttt{Pos.buf}). A position of the buffer \texttt{B\_t}.

\textbf{Definition} (\texttt{Pos.til}). A position of the tile \texttt{T\_t}.

\textbf{Definition} (\texttt{tileOf}). The label of the tile containing a position (\texttt{none} for initial and buffer positions).

\textbf{Definition} (\texttt{Retained}). The positions retained in vertex \texttt{s} .

\textbf{Theorem} (\texttt{Retained.mono}). Under the hypotheses displayed in its signature, \texttt{d.Retained t p}.

\textbf{Definition} (\texttt{Vertex}). The suborder \texttt{I\_s} retained in vertex \texttt{s}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{LinearOrder (d.Vertex s)}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{Nonempty (d.Vertex s)}.

\textbf{Definition} (\texttt{incl}). The inclusion \texttt{I\_s ⊆ I\_t} for \texttt{s ⊆ t}.

\textbf{Definition} (\texttt{initIncl}). The initial order inside \texttt{I\_s} (it is retained in every vertex).

\textbf{Definition} (\texttt{IsAt}). Every tile and buffer is a dense linear order without endpoints of size \texttt{μ} .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/TiledOrders.lean}{AEC/Section11/TiledOrders.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, line 240 --- Proposition 11.6}
These presentations have the following properties.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, line 242 --- Proposition 11.6}
(1)\enspace Each active relative piece has rank $\mu$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Embeddings of tiled orders (Proposition 11.6(2))}{Embeddings of tiled orders (Proposition 11.6(2))}}\label{lean:AEC.Section11.TiledEmbedding}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 243--245 --- Proposition 11.6}
(2)\enspace Order embeddings of the corresponding tiles and buffers,
fixing the initial pointed data, induce arrows, including between
different eligible levels.
\end{sourcequote}

, Proposition 11.6(2): "Order embeddings of the corresponding tiles and buffers, fixing the initial pointed data, induce arrows, including between different eligible levels.";

\texttt{TiledOrders.Embedding d d'} is a family of order embeddings \texttt{B\_t ↪ B'\_t}, \texttt{T\_t ↪ T'\_t} of the corresponding buffers and tiles; it induces the identity on the initial order and an order embedding \texttt{I\_s ↪ I'\_s} of every retained suborder (\texttt{Embedding.vertexMap}).

\textbf{Theorem} (\texttt{sumLex\_map\_le}). Lexicographic sums: a pair of order embeddings induces an order embedding.

\textbf{Theorem} (\texttt{sigmaLex\_map\_le}). Lexicographic sigma types: fiberwise order embeddings induce an order embedding.

\textbf{Definition} (\texttt{sumLexEmb}). The order embedding of lexicographic sums induced by two order embeddings.

\textbf{Definition} (\texttt{sigmaLexEmb}). The order embedding of lexicographic sigma types induced by fiberwise order embeddings.

\textbf{Structure} (\texttt{Embedding}). \textbf{Embedding of tiled orders} (Proposition 11.6(2), ): order embeddings of the corresponding buffers and tiles; the initial order is fixed.

\textbf{Definition} (\texttt{posMap}). The induced embedding of the concatenated orders (identity on the initial order).

\textbf{Theorem} (\texttt{tileOf\_posMap}). Under the hypotheses displayed in its signature, \texttt{d'.tileOf (e.posMap p) = d.tileOf p}.

\textbf{Definition} (\texttt{vertexMap}). The induced embedding \texttt{I\_s ↪ I'\_s} of the suborders retained in vertex \texttt{s}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/TiledEmbedding.lean}{AEC/Section11/TiledEmbedding.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Clause (2), induced arrows}{Clause (2), induced arrows}}\label{lean:AEC.Section11.infra_11_6_arrows}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.TiledEmbedding} (sections/11-geometric-systems.tex, lines 243--245).}\par\smallskip

Proof: the induced embedding \texttt{tiledEmb} (\texttt{TiledInduced.lean}) preserves relative independence (\texttt{tiledEmb\_preservesRelIndep}, \texttt{TiledMoveGeom.lean}: the finite dependence witness is moved into the old tiles by \texttt{exists\_zdata}, \texttt{TiledMove.lean}), so Lemma 11.4 makes it an arrow. The standing hypothesis \texttt{ls K ≤ D.lam0} is used by Lemma 11.4.

\textbf{Theorem} (\texttt{infra\_11\_6\_arrows}). Proposition 11.6(2).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_6_arrows.lean}{AEC/Section11/infra\_11\_6\_arrows.lean}}\par\smallskip

\subsubsection{\texorpdfstring{F : X → Y\texttt{ is a rich extension at }μ\texttt{: it gains }μ complementary coordinates at every active label …}{F : X Y is a rich extension at mu: it gains mu complementary coordinates at every active label ...}}\label{lean:AEC.Section11.GLRichExtension}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 246--248 --- Proposition 11.6}
(3)\enspace A presentation has an extension by an arrow gaining $\mu$
independent complementary coordinates at every active label
simultaneously.
\end{sourcequote}

Rich extensions of geometric systems.

A rich extension is in particular root-rich (\texttt{IsRichExtension.rootRich}).

\textbf{Definition} (\texttt{GeometricArrow.IsRichExtension}). \texttt{f : X → Y} is a rich extension at \texttt{μ}: it gains \texttt{μ} complementary coordinates at every active label (Proposition 11.6(3)).

\textbf{Theorem} (\texttt{GeometricArrow.IsRichExtension.rootRich}). Under the hypotheses displayed in its signature, \texttt{f.RootRich μ}.

\textbf{Definition} (\texttt{RichExtensionsAt}). Proposition 11.6(3) for presentations).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/GLRichExtension.lean}{AEC/Section11/GLRichExtension.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The clauses of Proposition 11.6 (Tiled presentations)}{The clauses of Proposition 11.6 (Tiled presentations)}}\label{lean:AEC.Section11.Proposition116Clauses}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 249--252 --- Proposition 11.6}
(4)\enspace Tiles may be chosen with $\mu$ pairwise disjoint convex
substrips, each of size $\mu$.  Further insertions of such substrips
preserve the preceding assertions and the naturalness of the
underlying $\K$-diagrams.
\end{sourcequote}

: "Proposition 11.6 (Tiled presentations). Let L be admissible and let µ be sufficiently large for the pointed pregeometry and the no-proper-pair conclusion. The order template E gives a presentation in G\_L as follows. [...] Every tile and buffer is a dense linear order without endpoints of size µ. In vertex s retain the initial order, all buffers, and just the tiles with labels t ⊆ s. These presentations have the following properties. 1. Each active relative piece has rank µ. 2. Order embeddings of the corresponding tiles and buffers, fixing the initial pointed data, induce arrows, including between different eligible levels. 3. A presentation has an extension by an arrow gaining µ independent complementary coordinates at every active label simultaneously. 4. Tiles may be chosen with µ pairwise disjoint convex substrips, each of size µ. Further insertions of such substrips preserve the preceding assertions and the naturalness of the underlying K-diagrams. No categoricity assumption about G\_L is used here."

\texttt{GeometricSystem.IsRelBasis}); its rank is its cardinality. - (2) the induced arrow is an arrow of \texttt{G\_L} (\texttt{PointedSystemMap}, 4338) whose vertex maps are the literal maps \texttt{E(I\_s ↪ I'\_s)} . - (3) the extension is a piece-carrying arrow (\texttt{GeometricArrow}) from the presentation with \emph{any} chosen pieces , whose complementary pieces (Proposition 11.6 / Definition 11.8, 4456) have size \texttt{µ} at every active label (\texttt{GeometricArrow.IsRichExtension}), to a presentation of enlarged tiles . - (4) the strip clause is the existence of a tile at \texttt{µ} with \texttt{µ} pairwise disjoint convex (\texttt{OrdConnected}) substrips of size \texttt{µ} . "Further insertions of such substrips preserve the preceding assertions": clauses (1)–(3) are stated for every tiled datum at \texttt{µ}, so they apply to the enlarged tiles; the naturalness of the K-diagrams is built into \texttt{TiledPresentation} (vertices and inclusions are \texttt{E(I\_s)} and \texttt{E(I\_s ⊆ I\_t)} of the single template, 4422).

\textbf{Definition} (\texttt{Prop116Presents}). Proposition 11.6, presentation: every tiled datum at \texttt{µ} presents an object of \texttt{G\_L} at \texttt{µ} .

\textbf{Definition} (\texttt{Prop116Rank}). Proposition 11.6(1): "Each active relative piece has rank µ."

\textbf{Definition} (\texttt{Prop116Arrows}). Proposition 11.6(2): "Order embeddings of the corresponding tiles and buffers, fixing the initial pointed data, induce arrows, including between different eligible levels."

\textbf{Definition} (\texttt{Prop116Rich}). Proposition 11.6(3): "A presentation has an extension by an arrow gaining µ independent complementary coordinates at every active label simultaneously."

\textbf{Definition} (\texttt{Prop116Strips}). Proposition 11.6(4): "Tiles may be chosen with µ pairwise disjoint convex substrips, each of size µ."

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/Proposition116Clauses.lean}{AEC/Section11/Proposition116Clauses.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Proposition 11.6 (Tiled presentations)}{Proposition 11.6 (Tiled presentations)}}\label{lean:AEC.Section11.Proposition116}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, line 254 --- Proposition 11.6}
No categoricity assumption about $\mathcal G_L$ is used here.
\end{sourcequote}

. The statement and its clauses are in \texttt{Proposition116Clauses.lean}; the definitions in \texttt{TiledOrders.lean}, \texttt{TiledEmbedding.lean}, \texttt{PointedOrderTemplate.lean}, \texttt{TiledPresentation.lean}.

\textbf{Theorem} (\texttt{infra\_11\_6\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ T : PointedOrderTemplate D, ∃ μ0 : Cardinal.\{u\}, (∀ μ, μ0 ≤ μ → ℵ₀ ≤ μ → Prop116Presents T n L μ ∧ Prop116Rank T n L μ ∧ Prop116Rich T n L μ ∧ Prop116Strips μ) ∧ ∀ μ …}.

\textbf{Theorem} (\texttt{proposition\_11\_6}). , : "Let L be admissible and let µ be sufficiently large for the pointed pregeometry and the no-proper-pair conclusion. The order template E gives a presentation in G\_L as follows. Choose a fixed initial order carrying the whole enumeration of M\_0. For each active label t, choose a tile T\_t, preceded by a buffer B\_t, and concatenate these finitely many pairs after the initial order, in any fixed order. Every tile and buffer is a dense linear order without endpoints of size µ. In vertex s retain the initial order, all buffers, and just the tiles with labels t ⊆ s. These presentations have the following properties. 1. Each active relative piece has rank µ. 2. Order embeddings of the corresponding tiles and buffers, fixing the initial pointed data, induce arrows, including between different eligible levels. 3. A presentation has an extension by an arrow gaining µ independent complementary coordinates at every active label simultaneously. 4. Tiles may be chosen with µ pairwise disjoint convex substrips, each of size µ. Further insertions of such substrips preserve the preceding assertions and the naturalness of the underlying K-diagrams. No categoricity assumption about G\_L is used here."

No categoricity of \texttt{G\_L} is assumed. The former statement (a pointed uniform system exists) is the first clause applied to any tiled datum.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/Proposition116.lean}{AEC/Section11/Proposition116.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Tiled presentations (Proposition 11.6)}{Tiled presentations (Proposition 11.6)}}\label{lean:AEC.Section11.TiledPresentation}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 258--265 --- proof of Proposition 11.6}
\emph{Proof.}\enspace Let $I_s$ be the indicated suborder and set $X_s=E(I_s)$, using the
literal embeddings supplied by Theorem~2.6.
All $I_s$ have size $\mu$, since they contain all buffers.  The
models have size $\mu$ and are strongly included according to their
labels.  The initial order was chosen to contain the supports of the
fixed enumeration of $M_0$.  Its unchanged term pattern carries the
same pointed model in every vertex, and coherence gives the required
strong inclusion of $M_0$.
\end{sourcequote}

: "The order template E gives a presentation in G\_L as follows. ... In vertex s retain the initial order, all buffers, and just the tiles with labels t ⊆ s."; ;

\texttt{TiledPresentation T d PX}: the pointed geometric system \texttt{X} is presented by the template on the tiled orders \texttt{d}: each vertex \texttt{X\_s} is identified with \texttt{E(I\_s)}, the inclusions of \texttt{X} with the literal embeddings \texttt{E(I\_s ⊆ I\_t)}, and the copy of \texttt{M₀} with the fixed copy in \texttt{E(J₀)} carried by \texttt{E(J₀ ⊆ I\_s)}. The pieces of \texttt{X the source K.τ}-isomorphism of each vertex commuting with the inclusions and the pointed copies, so that the presentation property is a property of an object of \texttt{G\_L}.

\textbf{Structure} (\texttt{TiledPresentation}). \textbf{Tiled presentation} (Proposition 11.6, , 4406).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/TiledPresentation.lean}{AEC/Section11/TiledPresentation.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The tiled system of Proposition 11.6}{The tiled system of Proposition 11.6}}\label{lean:AEC.Section11.TiledSystem}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.TiledPresentation} (sections/11-geometric-systems.tex, lines 258--265).}\par\smallskip

For a pointed order template \texttt{T} and tiled orders \texttt{d}, the vertices \texttt{X\_s = E(I\_s)} carry their intrinsic point matroids (Theorem 10.5, \texttt{pointMatroid}) through the copy of \texttt{M₀} on the initial order. Before any system is assembled, the piece \texttt{H\_s} is chosen as a base of the contraction of \texttt{P(X\_s) the source TiledSys.transfer} moves a finite family of elements of vertices into a single vertex \texttt{s}, keeping the elements of vertices below \texttt{s} fixed and placing every other element in a proper lower vertex of \texttt{s the source TiledSys.joint\_indep}, \texttt{TiledSys.topE\_ne}) by strong induction, and the spanning of every point set by the pieces below it (\texttt{TiledSys.E\_subset\_closure\_pieces}).

\textbf{Theorem} (\texttt{Matroid.indep\_union\_of\_contract\_indep}). An independent subset of \texttt{C} together with a set independent in \texttt{M ／ C} is independent.

\textbf{Definition} (\texttt{tcopy}). The copy of \texttt{M₀} in \texttt{E(I)} through an order embedding of the initial order.

\textbf{Theorem} (\texttt{tcopy\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (tcopy T j)}.

\textbf{Theorem} (\texttt{tobj\_mem}). Under the hypotheses displayed in its signature, \texttt{K.Mem (T.E.obj I)}.

\textbf{Theorem} (\texttt{tobj\_card}). Under the hypotheses displayed in its signature, \texttt{D.lam0 ≤ Model.card (T.E.obj I)}.

\textbf{Theorem} (\texttt{map\_map}). Under the hypotheses displayed in its signature, \texttt{T.E.map g (T.E.map f x) = T.E.map (f.trans g) x}.

\textbf{Theorem} (\texttt{tcopy\_trans}). Under the hypotheses displayed in its signature, \texttt{(T.E.map g).comp (tcopy T j) = tcopy T (j.trans g)}.

\textbf{Definition} (\texttt{tmat}). The intrinsic point matroid of \texttt{E(I)} (Theorem 10.5), pointed through \texttt{j}.

\textbf{Theorem} (\texttt{tmat\_comap}). Along an order embedding over the initial order, the point matroid is the comap.

\textbf{Theorem} (\texttt{incl\_self}). Under the hypotheses displayed in its signature, \texttt{d.incl h = (OrderIso.refl (d.Vertex s)).toOrderEmbedding}.

\textbf{Theorem} (\texttt{map\_incl\_self}). Under the hypotheses displayed in its signature, \texttt{T.E.map (d.incl h) y = y}.

\textbf{Theorem} (\texttt{incl\_trans}). Under the hypotheses displayed in its signature, \texttt{(d.incl hst).trans (d.incl htu) = d.incl (hst.trans htu)}.

\textbf{Theorem} (\texttt{initIncl\_incl}). Under the hypotheses displayed in its signature, \texttt{(d.initIncl s).trans (d.incl h) = d.initIncl t}.

\textbf{Definition} (\texttt{vmat}). The point matroid of the vertex \texttt{X\_s = E(I\_s)}.

\textbf{Theorem} (\texttt{vmat\_comap}). Under the hypotheses displayed in its signature, \texttt{vmat hD hls0 d s = (vmat hD hls0 d t).comap (T.E.map (d.incl h))}.

\textbf{Theorem} (\texttt{map\_incl\_mem}). Under the hypotheses displayed in its signature, \texttt{T.E.map (d.incl h) z ∈ (vmat hD hls0 d t).E}.

\textbf{Definition} (\texttt{lowerPts}). The images in \texttt{X\_s} of the point sets of proper lower vertices.

\textbf{Definition} (\texttt{lowerCl}). The closure of the proper lower point sets in \texttt{X\_s} (the relative span).

\textbf{Definition} (\texttt{tpiece}). The piece \texttt{H\_s}: a base of \texttt{P(X\_s)} contracted by the relative span .

\textbf{Theorem} (\texttt{tpiece\_isBase}). Under the hypotheses displayed in its signature, \texttt{((vmat hD hls0 d s).contract (lowerCl hD hls0 d s)).IsBase (tpiece hD hls0 d s)}.

\textbf{Theorem} (\texttt{lowerPts\_subset}). Under the hypotheses displayed in its signature, \texttt{lowerPts hD hls0 d s ⊆ (vmat hD hls0 d s).E}.

\textbf{Theorem} (\texttt{lowerPts\_subset\_cl}). Under the hypotheses displayed in its signature, \texttt{lowerPts hD hls0 d s ⊆ lowerCl hD hls0 d s}.

\textbf{Theorem} (\texttt{lowerCl\_subset}). Under the hypotheses displayed in its signature, \texttt{lowerCl hD hls0 d s ⊆ (vmat hD hls0 d s).E}.

\textbf{Theorem} (\texttt{tpiece\_subset}). Under the hypotheses displayed in its signature, \texttt{tpiece hD hls0 d s ⊆ (vmat hD hls0 d s).E \textbackslash{} lowerCl hD hls0 d s}.

\textbf{Theorem} (\texttt{tpiece\_subset\_E}). Under the hypotheses displayed in its signature, \texttt{tpiece hD hls0 d s ⊆ (vmat hD hls0 d s).E}.

\textbf{Theorem} (\texttt{E\_subset\_closure}). The piece and the relative span together span \texttt{P(X\_s)}.

\textbf{Theorem} (\texttt{lexSum\_cases}). Under the hypotheses displayed in its signature, \texttt{(∃ a, p = toLex (Sum.inl a)) ∨ ∃ b, p = toLex (Sum.inr b)}.

\textbf{Definition} (\texttt{vRestrict}). Restriction of an embedding of concatenated orders to retained suborders.

\textbf{Theorem} (\texttt{tileOf\_init}). Under the hypotheses displayed in its signature, \texttt{d.tileOf (Pos.init j) = none}.

\textbf{Theorem} (\texttt{tileOf\_buf}). Under the hypotheses displayed in its signature, \texttt{d.tileOf (Pos.buf i b) = none}.

\textbf{Theorem} (\texttt{tileOf\_til}). Under the hypotheses displayed in its signature, \texttt{d.tileOf (Pos.til i x) = some i}.

\textbf{Definition} (\texttt{blkPos}). A position of the block (buffer followed by tile) of the label \texttt{i}.

\textbf{Theorem} (\texttt{blkPos\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (blkPos (d := d) i)}.

\textbf{Theorem} (\texttt{buf\_eq\_blkPos}). Under the hypotheses displayed in its signature, \texttt{(Pos.buf i b : d.Pos) = blkPos i (toLex (Sum.inl b))}.

\textbf{Theorem} (\texttt{til\_eq\_blkPos}). Under the hypotheses displayed in its signature, \texttt{(Pos.til i x : d.Pos) = blkPos i (toLex (Sum.inr x))}.

\textbf{Definition} (\texttt{relocMap}). The embedding of concatenated orders given by blockwise embeddings, fixing \texttt{J₀}.

\textbf{Theorem} (\texttt{relocMap\_init}). Under the hypotheses displayed in its signature, \texttt{relocMap r (Pos.init j) = Pos.init j}.

\textbf{Theorem} (\texttt{relocMap\_blkPos}). Under the hypotheses displayed in its signature, \texttt{relocMap r (blkPos i q) = blkPos i (r i q)}.

\textbf{Theorem} (\texttt{exists\_relocation}). \textbf{Finite relocation} . For tiled orders at \texttt{μ ≥ ℵ₀}, a finite set \texttt{A} of positions and a set of axes \texttt{s}, there are tiled orders \texttt{dz} with finite blocks, an inclusion \texttt{eι : dz ↪ d} hitting \texttt{A} at every vertex, and an embedding \texttt{ρ} of the concatenated orders fixing the initial order, agreeing with \texttt{eι} on the positions retained in \texttt{s}, and with values retained in \texttt{s}: the positions of each tile not below \texttt{s} are moved into the preceding buffer, extending the identity on the finitely many buffer positions (density and absence of endpoints suffice).

\textbf{Definition} (\texttt{Elt}). Elements of the vertices \texttt{X\_r}, tagged by their vertex.

\textbf{Definition} (\texttt{topE}). The image of a tagged element in the top vertex \texttt{X\_\{univ\}}.

\textbf{Theorem} (\texttt{transfer}). \textbf{Transfer} . A finite family of points of vertices moves into the vertex \texttt{s} along a finite relocation of positions: points of vertices below \texttt{s} stay where they are, the others land in proper lower point sets of \texttt{s}, equal images in the top vertex stay equal, and joint independence in the top vertex is preserved and reflected.

\textbf{Theorem} (\texttt{joint\_indep}). \textbf{Joint independence of the pieces} . Finitely many points of pieces are jointly independent in the top vertex. By strong induction on the family: the move into the largest vertex \texttt{s} of the family keeps the points of \texttt{H\_s} in place and sends every other point into a proper lower point set of \texttt{s}, where the remaining points are independent by induction; \texttt{H\_s} is independent over the relative span of \texttt{s}.

\textbf{Theorem} (\texttt{topE\_ne}). A point of the piece \texttt{H\_s} is not identified in the top vertex with a point of a vertex not above \texttt{s}: the move into \texttt{s} sends the latter into a proper lower point set of \texttt{s}, which lies in the relative span that \texttt{H\_s} avoids.

\textbf{Theorem} (\texttt{pieces\_disjoint}). Distinct pieces have disjoint images in the top vertex .

\textbf{Theorem} (\texttt{piece\_indep}). Finite sets of points of the pieces in the top vertex are finitely independent.

\textbf{Definition} (\texttt{piecesBelow}). The images in \texttt{X\_t} of the pieces \texttt{H\_s}, \texttt{s ≤ t} active.

\textbf{Theorem} (\texttt{piecesBelow\_subset}). Under the hypotheses displayed in its signature, \texttt{piecesBelow d hD hls0 t ⊆ (vmat hD hls0 d t).E}.

\textbf{Theorem} (\texttt{piecesBelow\_mono}). Under the hypotheses displayed in its signature, \texttt{T.E.map (d.incl h) '' piecesBelow d hD hls0 u ⊆ piecesBelow d hD hls0 t}.

\textbf{Theorem} (\texttt{map\_mem\_closure}). Under the hypotheses displayed in its signature, \texttt{T.E.map (d.incl h) z ∈ (vmat hD hls0 d t).closure (T.E.map (d.incl h) '' S)}.

\textbf{Theorem} (\texttt{E\_subset\_closure\_pieces}). By strong induction on \texttt{t}: an active \texttt{t} is spanned by \texttt{H\_t} together with its relative span, which is spanned by the pieces below the proper lower vertices; an inactive \texttt{t} is the image of its largest active lower vertex.

\textbf{Theorem} (\texttt{span\_eq}). The point set of \texttt{X\_t} is the point closure of the pieces below \texttt{t}.

\textbf{Theorem} (\texttt{vertex\_card\_ge}). Every vertex contains the buffers, so has size at least \texttt{μ} .

\textbf{Definition} (\texttt{tsys}). \textbf{The tiled system} : the vertices \texttt{X\_s = E(I\_s)} with the literal inclusions, the point structure of Theorem 10.5 through the copy of \texttt{M₀} on the initial order, and the pieces \texttt{H\_s}.

\textbf{Definition} (\texttt{tsysP}). The tiled system is pointed by the copies of \texttt{M₀} through the initial order ("coherence gives the required strong inclusion of M\_0", ), with disjoint and jointly independent pieces .

\textbf{Definition} (\texttt{tsysPres}). The tiled orders present the tiled system, through the identity of the vertices.

\textbf{Theorem} (\texttt{tsys\_large}). Under the hypotheses displayed in its signature, \texttt{(tsys d hD hls0 hL μ).LargeVertices D}.

\textbf{Theorem} (\texttt{tsys\_isRelBasis}). Under the hypotheses displayed in its signature, \texttt{(tsys d hD hls0 hL μ).IsRelBasis s (tpiece hD hls0 d s)}.

\textbf{Theorem} (\texttt{tobj\_card\_eq}). The vertex models have size \texttt{μ} .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/TiledSystem.lean}{AEC/Section11/TiledSystem.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 267--272 --- proof of Proposition 11.6}
Choose a relative basis $H_s$ of $P(X_s)$ over the union of its
proper lower $P$-sets for every active $s$.  We first prove that the
indexed family of these choices is independent; this also proves
that the pieces are disjoint.  Suppose there is a finite circuit
of labeled entries, allowing a two-entry equality dependence when
two differently labeled entries coincide.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 272--277 --- proof of Proposition 11.6}
Choose a maximal label $s$ represented among its
entries.  Retain the finite term supports of all entries with label
$s$, and indeed retain every support position in a tile available
at $s$.  In each unavailable tile replace all support positions by
distinct positions in its preceding buffer, beyond all the finitely
many retained positions in that buffer.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 277--281 --- proof of Proposition 11.6}
Such positions exist because
the buffer has no greatest point and is dense.  No retained position
lies in that unavailable tile.  Consequently this replacement
preserves the order and equality pattern of all circuit supports and
fixes the whole initial pointed order.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 283--289 --- proof of Proposition 11.6}
The labels and this order pattern preserve the pointed finite
geometry comparisons.  One can formulate this either using the
natural $\K$-diagrams or by taking the term model on the fixed initial
order and the finite supports and applying its two pointed strong
embeddings into the original presentation.  In the latter formulation
Theorem~10.5 preserves and reflects the
independence relation.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 291--295 --- proof of Proposition 11.6}
An entry with label $t\ne s$ in the circuit has no label properly
containing $s$, by maximality.  Thus $s\nsubseteq t$.  After the
replacement its term uses only common buffers, initial data, and
tiles with labels contained in $s\cap t$.  Its image belongs to
$P(X_{s\cap t})\subseteq D_s(X)$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 295--300 --- proof of Proposition 11.6}
The entries with label $s$ have
not moved.  The preserved circuit makes a sublist of $H_s$ dependent
over $D_s(X)$, a contradiction.  The union is therefore independent.
It spans every vertex by induction on the labels: its relative basis
spans that vertex over lower vertices, which have already been
spanned.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 300--302 --- proof of Proposition 11.6}
If a vertex is inactive, the order retained there is exactly
the order retained at its largest active subset.  This proves the
decomposition without first assuming the system axioms.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 304--309 --- proof of Proposition 11.6}
We give the fresh-skeleton observation needed for the rank assertion.
If $J\subseteq I$ and $i\in I\setminus J$, the skeleton entry at $i$
does not belong to $E(J)$.  Otherwise it equals a labeled term on a
finite tuple of positions from $J$.  Enlarge the order by a second
position $i'$ having the same order pattern as $i$ relative to that
finite tuple.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 309--313 --- proof of Proposition 11.6}
Literal pattern preservation would make both
distinguished skeleton entries equal to that term.  This contradicts
their required distinctness.  The enlargement need only duplicate
the cut relative to the finite tuple, not the cut relative to all of
$J$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 315--319 --- proof of Proposition 11.6}
For an active $t$, omit $T_t$ from $I_t$.  The resulting order still
has size $\mu$, contains the pointed data and all proper lower
vertices, and presents a strong submodel.  Enumerate $\mu$ points of
$T_t$ and adjoin them one at a time.  The fresh-skeleton observation
makes each successor inclusion proper.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 319--324 --- proof of Proposition 11.6}
All these models have size
$\mu$, because the buffers were retained.  By
Corollary~10.10, each successor adds a point of
$P$.  Choose one such point at each successor.  Relative closedness
of $P$ in strong submodels makes these choices independent over the
initial omitted-tile model.
\end{sourcequote}

\subsubsection{\texorpdfstring{Clause (1), rank of the relative pieces}{Clause (1), rank of the relative pieces}}\label{lean:AEC.Section11.infra_11_6_rank}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 324--327 --- proof of Proposition 11.6}
There are $\mu$ choices, so the rank over
the proper lower vertices is at least $\mu$.  It is at most $\mu$
by the size of $X_t$.  This proves the first assertion, including the
root case $t=\varnothing$.
\end{sourcequote}

This module establishes the following: clause (1), rank of the relative pieces.

\textbf{Theorem} (\texttt{infra\_11\_6\_rank}). Proposition 11.6(1): every relative basis at an active label has cardinality \texttt{μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_6_rank.lean}{AEC/Section11/infra\_11\_6\_rank.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The system embedding induced by an embedding of tiled orders (Proposition 11.6(2))}{The system embedding induced by an embedding of tiled orders (Proposition 11.6(2))}}\label{lean:AEC.Section11.TiledInduced}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 329--333 --- proof of Proposition 11.6}
Next consider componentwise order embeddings into enlarged tiles and
buffers, identifying the source with its image.  Suppose a finite
tuple $a$ in $P(X_s)$, independent over $D_s(X)$, becomes dependent
over $D_s(Y)$.  Dependence has a finite witness consisting of points
from proper lower vertices of $Y$.
\end{sourcequote}

: "Next consider componentwise order embeddings into enlarged tiles and buffers, identifying the source with its image." \texttt{tiledMap} is \texttt{E(I\_s ↪ I'\_s)} read through the two presentations; \texttt{tiledEmb} is the resulting componentwise strong system embedding of pointed systems.

\textbf{Definition} (\texttt{tiledMap}). The vertex map induced by an embedding of tiled orders.

\textbf{Theorem} (\texttt{iso\_tiledMap}). Under the hypotheses displayed in its signature, \texttt{pY.iso s (tiledMap pX pY e s x) = T.E.map (e.vertexMap s) (pX.iso s x)}.

\textbf{Definition} (\texttt{tiledEmb}). The system embedding induced by an embedding of tiled orders: \texttt{E(I\_s ↪ I'\_s)} read through the two presentations .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/TiledInduced.lean}{AEC/Section11/TiledInduced.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Finite moves of tiled orders (Proposition 11.6(2))}{Finite moves of tiled orders (Proposition 11.6(2))}}\label{lean:AEC.Section11.TiledMove}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 333--338 --- proof of Proposition 11.6}
Fix the finitely many old
positions supporting $a$.  Move every other position needed for the
witness into its corresponding old tile or buffer, preserving its
order relative to the fixed positions.  Density and absence of
endpoints of the old order suffice for each finite pattern; it is
not necessary that the old order be dense in the enlarged order.
\end{sourcequote}

: "Fix the finitely many old positions supporting a. Move every other position needed for the witness into its corresponding old tile or buffer, preserving its order relative to the fixed positions. Density and absence of endpoints of the old order suffice for each finite pattern". For an embedding \texttt{e : d ↪ d'} of tiled orders and a finite set \texttt{P₀} of positions of \texttt{d'}, \texttt{exists\_zdata} gives a tiled order \texttt{dz} with finite blocks, an inclusion \texttt{eι : dz ↪ d'} whose vertex maps hit every position of \texttt{P₀}, and an embedding \texttt{eφ : dz ↪ d} that undoes \texttt{e} on every position in the range of \texttt{e}.

\textbf{Theorem} (\texttt{exists\_orderEmbedding\_extend}). Under the hypotheses displayed in its signature, \texttt{∃ g : T ↪o β, g ∘ Set.inclusion (by exact\_mod\_cast hST : (S : Set α) ⊆ T) = f}.

\textbf{Theorem} (\texttt{exists\_block\_ext}). Extension of a finite partial section of an order embedding: a finite set \texttt{Z} of the larger order embeds into the dense endpoint-free smaller order, undoing \texttt{e} on the range of \texttt{e}.

\textbf{Theorem} (\texttt{Pos.cases'}). Under the hypotheses displayed in its signature, \texttt{(∃ j, p = Pos.init j) ∨ (∃ i b, p = Pos.buf i b) ∨ (∃ i x, p = Pos.til i x)}.

\textbf{Theorem} (\texttt{Embedding.posMap\_init}). Under the hypotheses displayed in its signature, \texttt{e.posMap (Pos.init j) = Pos.init j}.

\textbf{Theorem} (\texttt{Embedding.posMap\_buf}). Under the hypotheses displayed in its signature, \texttt{e.posMap (Pos.buf i b) = Pos.buf i (e.onBuffer i b)}.

\textbf{Theorem} (\texttt{Embedding.posMap\_til}). Under the hypotheses displayed in its signature, \texttt{e.posMap (Pos.til i x) = Pos.til i (e.onTile i x)}.

\textbf{Theorem} (\texttt{Pos.init\_inj}). Under the hypotheses displayed in its signature, \texttt{j = k}.

\textbf{Theorem} (\texttt{Pos.init\_ne\_buf}). Under the hypotheses displayed in its signature, \texttt{(Pos.init j : d.Pos) ≠ Pos.buf i b}.

\textbf{Theorem} (\texttt{Pos.init\_ne\_til}). Under the hypotheses displayed in its signature, \texttt{(Pos.init j : d.Pos) ≠ Pos.til i x}.

\textbf{Theorem} (\texttt{Pos.buf\_ne\_til}). Under the hypotheses displayed in its signature, \texttt{(Pos.buf i b : d.Pos) ≠ Pos.til i' x}.

\textbf{Theorem} (\texttt{Pos.buf\_inj}). Under the hypotheses displayed in its signature, \texttt{∃ h : i = i', h ▸ b = b'}.

\textbf{Theorem} (\texttt{Pos.til\_inj}). Under the hypotheses displayed in its signature, \texttt{∃ h : i = i', h ▸ x = x'}.

\textbf{Theorem} (\texttt{Pos.buf\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (Pos.buf (d := d) i)}.

\textbf{Theorem} (\texttt{Pos.til\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (Pos.til (d := d) i)}.

\textbf{Theorem} (\texttt{Embedding.vertexMap\_incl}). Under the hypotheses displayed in its signature, \texttt{(d.incl h).trans (e.vertexMap t) = (e.vertexMap s).trans (d'.incl h)}.

\textbf{Theorem} (\texttt{Embedding.vertexMap\_initIncl}). Under the hypotheses displayed in its signature, \texttt{(d.initIncl s).trans (e.vertexMap s) = d'.initIncl s}.

\textbf{Theorem} (\texttt{exists\_zdata}). \textbf{Finite sub-tiled-orders} . For an embedding \texttt{e : d ↪ d'} of tiled orders at a level \texttt{μ ≥ ℵ₀} and a finite set \texttt{P₀} of positions of \texttt{d'}, there is a tiled order \texttt{dz} with finite buffers and tiles, an inclusion \texttt{eι : dz ↪ d'} hitting every position of \texttt{P₀} (at every vertex), and an embedding \texttt{eφ : dz ↪ d} with \texttt{e ∘ eφ = eι} on the range of \texttt{e}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/TiledMove.lean}{AEC/Section11/TiledMove.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Moving finite witnesses of a tiled presentation (Proposition 11.6(2))}{Moving finite witnesses of a tiled presentation (Proposition 11.6(2))}}\label{lean:AEC.Section11.TiledMoveGeom}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 339--343 --- proof of Proposition 11.6}
The initial pointed order remains fixed.  Each witness remains in
its designated proper lower vertex, now in $X$, and its finite
dependence diagram is preserved.  This contradicts independence of
$a$ over $D_s(X)$.  Lemma~11.4 therefore gives an
arrow.  The proof did not require equal source and target sizes.
\end{sourcequote}

: "Fix the finitely many old positions supporting a.

For a tiled order \texttt{dz} with a pointed copy of \texttt{M₀} on its initial order, an order embedding \texttt{g : I\textasciicircum{}z\_t ↪o I'\_t} that fixes the initial order induces a strong embedding of \texttt{E(I\textasciicircum{}z\_t)} into the vertex \texttt{Y\_t} over \texttt{M₀}, hence the point matroid of \texttt{E(I\textasciicircum{}z\_t)} is the comap of the point matroid of \texttt{Y\_t} (Theorem 10.5, \texttt{pointMatroid\_comap}). Two such embeddings therefore induce the same independence on \texttt{E(I\textasciicircum{}z\_t)}.

\textbf{Definition} (\texttt{vtxEmb}). The embedding \texttt{E(I\textasciicircum{}z\_t) → Y\_t} induced by an order embedding \texttt{I\textasciicircum{}z\_t ↪o I'\_t}.

\textbf{Theorem} (\texttt{vtxEmb\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (vtxEmb pY t g)}.

\textbf{Theorem} (\texttt{iso\_vtxEmb}). Under the hypotheses displayed in its signature, \texttt{pY.iso t (vtxEmb pY t g w) = T.E.map g w}.

\textbf{Definition} (\texttt{zCopy}). The pointed copy of \texttt{M₀} in \texttt{E(I\textasciicircum{}z\_t)}, through the initial order.

\textbf{Theorem} (\texttt{zCopy\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (zCopy (K := K) dz t)}.

\textbf{Theorem} (\texttt{vtxEmb\_zCopy}). Under the hypotheses displayed in its signature, \texttt{(vtxEmb pY t g).comp (zCopy dz t) = PY.copy t}.

\textbf{Theorem} (\texttt{zModel\_mem}). Under the hypotheses displayed in its signature, \texttt{K.Mem (T.E.obj (dz.Vertex t))}.

\textbf{Theorem} (\texttt{zModel\_card}). Under the hypotheses displayed in its signature, \texttt{D.lam0 ≤ Model.card (T.E.obj (dz.Vertex t))}.

\textbf{Definition} (\texttt{zMat}). The point matroid of \texttt{E(I\textasciicircum{}z\_t)}, with the copy of \texttt{M₀} through the initial order.

\textbf{Theorem} (\texttt{zMat\_comap}). Along an order embedding fixing the initial order, the point matroid of \texttt{E(I\textasciicircum{}z\_t)} is the comap of the point matroid of \texttt{Y\_t}.

\textbf{Definition} (\texttt{SupportTerm.mapTerm}). Push a support term forward along an order embedding.

\textbf{Definition} (\texttt{SupportTerm.liftTerm}). Lift a support term whose positions all lie in the range of an order embedding.

\textbf{Theorem} (\texttt{SupportTerm.liftTerm\_pos}). Under the hypotheses displayed in its signature, \texttt{g ((SupportTerm.liftTerm g τ h).pos k) = τ.pos k}.

\textbf{Theorem} (\texttt{SupportTerm.mapTerm\_liftTerm}). Under the hypotheses displayed in its signature, \texttt{SupportTerm.mapTerm g (SupportTerm.liftTerm g τ h) = τ}.

\textbf{Theorem} (\texttt{OrderPresentation.realize\_mapTerm}). Under the hypotheses displayed in its signature, \texttt{E.map g (E.realize τ) = E.realize (SupportTerm.mapTerm g τ)}.

\textbf{Theorem} (\texttt{tiled\_move}). \textbf{Moving a finite witness into the old tiles} . For finite \texttt{G ⊆ X\_t} and finite \texttt{Λ ⊆ Y\_t} of points coming from proper lower vertices of \texttt{Y}, there are two strong embeddings \texttt{ε, ε'} of a model \texttt{M = E(I\textasciicircum{}z\_t)} into \texttt{Y\_t} over \texttt{M₀} inducing the same independence on subsets of \texttt{M}, which agree with \texttt{f} on \texttt{G}, and send \texttt{Λ} to points \texttt{f(x'')} with \texttt{x''} a point coming from a proper lower vertex of \texttt{X}.

\textbf{Definition} (\texttt{GeometricSystem.lowerPts}). The points of \texttt{X\_t} coming from points of proper lower vertices.

\textbf{Theorem} (\texttt{tiled\_transfer}). \textbf{Transfer of independence over the lower points} . For finite \texttt{G ⊆ X\_t} and a finite set \texttt{Λ} of lower points of \texttt{Y\_t}, independence of \texttt{f(S) ∪ Λ} in \texttt{Y\_t} (\texttt{S ⊆ G}) is independence of \texttt{S ∪ Λ''} in \texttt{X\_t}, for a finite set \texttt{Λ''} of lower points of \texttt{X\_t}.

\textbf{Theorem} (\texttt{GeometricSystem.lowerPts\_subset\_inP}). Under the hypotheses displayed in its signature, \texttt{Z.lowerPts t ⊆ Z.inP t}.

\textbf{Theorem} (\texttt{GeometricSystem.relativeSpan\_eq\_closure}). Under the hypotheses displayed in its signature, \texttt{RelativeSpan K Z t = (PZ.mat hD hls0 hZ t).closure (Z.lowerPts t)}.

\textbf{Theorem} (\texttt{tiledEmb\_preservesRelIndep}). \textbf{Relative independence is preserved by an embedding of tiled orders} .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/TiledMoveGeom.lean}{AEC/Section11/TiledMoveGeom.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Enlarged tiles and simultaneous gains (Proposition 11.6(1), (3))}{Enlarged tiles and simultaneous gains (Proposition 11.6(1), (3))}}\label{lean:AEC.Section11.TiledRich}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 345--349 --- proof of Proposition 11.6}
To obtain simultaneous gains, enlarge all tiles with $\mu$ fresh
points and, if desired, enlarge the buffers.  For a particular active
$t$, begin the strict-growth argument over the order containing the
old $t$-tile, all enlarged proper-lower tiles, all enlarged buffers,
and the initial data.
\end{sourcequote}

: "To obtain simultaneous gains, enlarge all tiles with µ fresh points and, if desired, enlarge the buffers. For a particular active t, begin the strict-growth argument over the order containing the old t-tile, all enlarged proper-lower tiles, all enlarged buffers, and the initial data. This base contains X\_t and all proper lower vertices of Y. Adjoining the fresh points of the t-tile yields µ independent points over that larger base."

- \texttt{independent\_gains the source TiledOrders.enlarge d}: every tile \texttt{T\_t} followed by a second copy of itself, the \texttt{µ} fresh points; the buffers are not enlarged ("if desired"). \texttt{TiledOrders.enlargeEmb} includes the old tiles. - \texttt{TiledPresentation.tiledMap\_mem\_cutPoints}: a cut of \texttt{I'\_t} keeping the image of the old \texttt{t}-tile contains the image of \texttt{P(X\_t)} ("This base contains X\_t"). - \texttt{GeometricSystem.IsPointed.repiece} and \texttt{PointedSystemEmb.toGeometricArrow}: re-pieced pointed systems (Lemma 11.4) and piece-carrying arrows (Theorem 10.5).

\textbf{Theorem} (\texttt{independent\_gains}). A sequence that escapes successive closed sets containing the base and all earlier entries is independent after contraction by the base. Only finite subfamilies need induction.

\textbf{Definition} (\texttt{enlarge}). Every tile followed by \texttt{µ} fresh points, a second copy of the tile; the buffers are unchanged .

\textbf{Definition} (\texttt{oldPt}). An old point of an enlarged tile.

\textbf{Definition} (\texttt{freshPt}). A fresh point of an enlarged tile.

\textbf{Theorem} (\texttt{oldPt\_ne\_freshPt}). Under the hypotheses displayed in its signature, \texttt{d.oldPt i x ≠ d.freshPt i y}.

\textbf{Theorem} (\texttt{freshPt\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (d.freshPt i)}.

\textbf{Definition} (\texttt{enlargeEmb}). The inclusion of the old tiles and buffers into the enlarged tiled orders.

\textbf{Theorem} (\texttt{enlarge\_isAt}). The enlarged tiles are again dense without endpoints of size \texttt{µ}.

\textbf{Theorem} (\texttt{Embedding.posMap\_mem\_cut}). A position mapped onto the tile of \texttt{t} lands in any set containing the image of the old \texttt{t}-tile.

\textbf{Definition} (\texttt{Embedding.cutFactor}). The vertex map of \texttt{e} at \texttt{t}, into a cut of \texttt{I'\_t} keeping the image of the old \texttt{t}-tile.

\textbf{Theorem} (\texttt{Embedding.cutFactor\_cutVertex}). Under the hypotheses displayed in its signature, \texttt{(e.cutFactor t U hU).trans (d'.cutVertex t U) = e.vertexMap t.1}.

\textbf{Theorem} (\texttt{Embedding.initIncl\_cutFactor}). Under the hypotheses displayed in its signature, \texttt{(d.initIncl t.1).trans (e.cutFactor t U hU) = d'.cutInit t U}.

\textbf{Theorem} (\texttt{tiledMap\_mem\_cutPoints}). A cut of \texttt{I'\_t} keeping the image of the old \texttt{t}-tile contains the image of \texttt{P(X\_t)} .

\textbf{Definition} (\texttt{GeometricSystem.IsPointed.repiece}). A pointed system re-pieced by a witnessing partition is pointed with the same copies (Lemma 11.4).

\textbf{Definition} (\texttt{PointedSystemEmb.toGeometricArrow}). A componentwise embedding of pointed systems carrying the pieces into the pieces is a piece-carrying arrow: independence is the point independence of the vertices, preserved and reflected by strong pointed maps (Theorem 10.5).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/TiledRich.lean}{AEC/Section11/TiledRich.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Clause (3), simultaneous rich extension}{Clause (3), simultaneous rich extension}}\label{lean:AEC.Section11.infra_11_6_rich}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 349--355 --- proof of Proposition 11.6}
This base contains $X_t$ and all proper lower
vertices of $Y$.  Adjoining the fresh points of the $t$-tile yields
$\mu$ independent points over that larger base.  Hence the
complementary rank at $t$ is $\mu$.  The preceding arrow assertion
allows any old pieces to extend, and
Lemma~11.4 combines the relative choices into
one partition.  This proves the simultaneous assertion.
\end{sourcequote}

This module establishes the following: clause (3), simultaneous rich extension.

\textbf{Theorem} (\texttt{rich\_label\_gain}). One active label of Proposition 11.6(3) . In a system presenting the enlarged tiles, the image of the old piece at \texttt{s} extends to a basis over the relative span with at least \texttt{µ} further points: the strict-growth argument of clause (1), begun over the cut keeping the old \texttt{t}-tile, adjoins the \texttt{µ} fresh points of the tile one at a time.

\textbf{Theorem} (\texttt{infra\_11\_6\_rich}). Proposition 11.6(3).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_6_rich.lean}{AEC/Section11/infra\_11\_6\_rich.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Clause (4), disjoint convex substrips of a tile}{Clause (4), disjoint convex substrips of a tile}}\label{lean:AEC.Section11.infra_11_6_strips}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 357--362 --- proof of Proposition 11.6}
Finally a lexicographic sum, indexed by a linear order of size
$\mu$, of dense endpoint-free orders of size $\mu$ is still dense
and endpoint-free and has size $\mu$.  Its summands are the desired
convex substrips.  In particular, for a presentation indexed by a
well-order $H$, one can use $H\times\Q$ and reserve intervals of
$H$ of order type and cardinality $\mu$.
\end{sourcequote}

This module establishes the following: clause (4), disjoint convex substrips of a tile.

\textbf{Theorem} (\texttt{infra\_11\_6\_strips}). Proposition 11.6(4): a tile at \texttt{µ} with \texttt{µ} pairwise disjoint convex substrips of size \texttt{µ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_6_strips.lean}{AEC/Section11/infra\_11\_6\_strips.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 362--367 --- proof of Proposition 11.6}
Taking $H$ of order type
$\mu\cdot\mu$ supplies $\mu$ disjoint such intervals.  Additional
summands or strips do not change any of the preceding arguments.
Underlying $\K$-diagrams remain natural because the entire system
was obtained by designated term subcollections of the single
template $E$.
\end{sourcequote}

\subsection{\texorpdfstring{Obtaining the working package from categoricity}{Obtaining the working package from categoricity}}\label{sub:11.3}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 374--377 --- Proposition 11.7}
\textbf{Proposition 11.7} (Conditional working package).\enspace Fix an admissible shape $L$.  Suppose that $\mathcal G_L$ is
categorical at every level in an unbounded class of eligible levels
closed sufficiently for the preceding constructions.  Assume also
the eligible-subclass hypothesis of Convention~5.3.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 378--383 --- Proposition 11.7}
On an unbounded further class of sufficiently closed levels, it satisfies the full working
package of Definition~5.2, with its actual
system isomorphisms and its arrows from Definition~11.1.
The resulting diagrams, saturation, and calculus include mixed
arrows between eligible levels, and the output class retains the
eligible-subclass hypothesis.
\end{sourcequote}

\subsubsection{\texorpdfstring{Supporting statements for the results of Section 11}{Supporting statements for the results of Section 11}}\label{lean:AEC.Section11.ResultsSupport}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 385--387 --- Proposition 11.7}
The closure requirements are uniform in the finite shape and the
fixed pointed template.  They use only the smaller and larger input
levels specified by the general working-package construction.
\end{sourcequote}

\textbf{Structure} (\texttt{SchemeFace}). A scheme object read as a geometric system, vertex by vertex.

\textbf{Structure} (\texttt{GLFace}). : the scheme's own presentation of an object \texttt{X} as a pointed geometric system.

\textbf{Definition} (\texttt{SchemeFace.toOccurrence}). The scheme occurrence of a geometric coordinate.

\textbf{Definition} (\texttt{SchemeFacesAgree}). The scheme arrow and the geometric arrow are the same map of vertices.

\textbf{Definition} (\texttt{SchemeFacesAgreeP}). The scheme arrow and an arrow of \texttt{G\_L the source PointedSystemMap}: the witnessing partitions are not named) are the same map of vertices.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/ResultsSupport.lean}{AEC/Section11/ResultsSupport.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The presentation clause\textasteriskcentered{}\textasteriskcentered{} for the scheme of the first route over the geometric pre-scheme, with the template …}{The presentation clause for the scheme of the first route over the geometric pre-scheme, with the template ...}}\label{lean:AEC.Section11.infra_11_7_natural}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 391--395 --- proof of Proposition 11.7}
\emph{Proof.}\enspace The structural conditions are Lemma~11.5.
Proposition~11.6 supplies term presentations and mixed
presentation arrows before categoricity.  By the assumed
categoricity, every object at an input level is isomorphic to its
presentation.
\end{sourcequote}

The clause \texttt{HasTermPresentations} (Definition 5.2(2) and the naturality sentence of 5.2(3)) for the scheme of the first route built on the geometric pre-scheme. The presentations, their identifications, the substitution arrows and "every object is a presentation" are the term presentations of the pre-scheme (\texttt{GLPreScheme.TermPresentations}). Naturality is \texttt{TermPresentations.natural\_of\_preserved} applied to the stabilized diagrams: they are symmetric, transitive, and preserved by arrows on lists bounded at both levels.

\textbf{Theorem} (\texttt{GLPreScheme.TermPresentations.scheme\_presentations}). \textbf{The presentation clause} for the scheme of the first route over the geometric pre-scheme, with the template of its term presentations.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_natural.lean}{AEC/Section11/infra\_11\_7\_natural.lean}}\par\smallskip

\subsubsection{\texorpdfstring{7 prescheme}{7 prescheme}}\label{lean:AEC.Section11.infra_11_7_prescheme}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_7_natural} (sections/11-geometric-systems.tex, lines 391--395).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_11\_7\_prescheme}). Under the hypotheses displayed in its signature, \texttt{∃ P : GLPreScheme D n L, EligibleSubclass T P.eligible}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_prescheme.lean}{AEC/Section11/infra\_11\_7\_prescheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 11.7}{Assembly of the proof of result 11.7}}\label{lean:AEC.Section11.infra_11_7_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_7_natural} (sections/11-geometric-systems.tex, lines 391--395).}\par\smallskip

Objects come from the tiled presentations and categoricity. Arrows are the pointed geometric arrows of Definition 11.1.

\textbf{Theorem} (\texttt{infra\_11\_7\_remaining}). Under the hypotheses displayed in its signature, \texttt{∃ W : WorkingScheme K (glShape n), IsWorkingPackage W ∧ EligibleSubclass T W.eligible ∧ (∀ μ (hμ : μ ∈ W.eligible), Nonempty (W.Object μ hμ)) ∧ ∃ face : ∀ μ (hμ : μ ∈ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_remaining.lean}{AEC/Section11/infra\_11\_7\_remaining.lean}}\par\smallskip

\subsubsection{\texorpdfstring{At the eligible levels \texttt{μ ≥ b}: a finite-support term template; for every well-order \texttt{I} of eligible …}{At the eligible levels mu b: a finite-support term template; for every well-order I of eligible ...}}\label{lean:AEC.Section11.infra_11_7_template}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_7_natural} (sections/11-geometric-systems.tex, lines 391--395).}\par\smallskip

- clause: Definition 5.2(2) ( the source ): "For every well-order \texttt{I} of eligible cardinality \texttt{µ}, \texttt{F(I)} is an object of \texttt{C\_µ}. Its elements are represented by labels applied to finite increasing lists from \texttt{I}; equality, the symbols of the system structure, and the specified maps are evaluated from the labels and the finite order and equality patterns. Substitution of positions along an order embedding induces an arrow, including when the source and target levels differ. Every object at a level is isomorphic to a well-ordered presentation."

\texttt{GLPreScheme.exists\_termPresentations} proves it from Proposition 11.6 and categoricity.

The template is \texttt{glTemplate T σ} for the pointed order template \texttt{T} of Proposition 11.6 and any fixed concatenation order \texttt{σ}: for an index order \texttt{I}, every tile and buffer is \texttt{I ×ₗ ℚ} ( the source  "for a presentation indexed by a well-order H, one can use H × Q"). \texttt{F(I)} is an object of \texttt{C\_µ} by \texttt{Prop116Presents} and the realization clause of the pre-scheme (\texttt{GLPreScheme.realize}): the object is a code, identified with \texttt{F(I)} by a vertexwise isomorphism commuting with the specified maps (\texttt{e}, \texttt{e\_edge}), not by equality. Substitution arrows are \texttt{Prop116Arrows} conjugated by these isomorphisms. "Every object at a level is isomorphic to a well-ordered presentation" is categoricity at the level, applied to the presentation of the well-order \texttt{lvlOrder μ}. - Threshold. Proposition 11.6 holds for \texttt{μ ≥ μ₀} ("µ sufficiently large for the pointed pregeometry and the no-proper-pair conclusion"); the fields are therefore stated for the eligible \texttt{μ ≥ b}, with \texttt{b = μ₀}. Proposition 11.7 concludes "on an unbounded further class". - Categoricity is used only in \texttt{onto}. The hypotheses \texttt{E}, \texttt{hT : EligibleSubclass E T} of Proposition 11.7 are not used. - Finite supports. The pattern clauses of \texttt{TermTemplate.FiniteSupport} are not taken from \texttt{OrderPresentation.pattern\_determines}; they follow from substitution and order amalgamation (\texttt{TermTemplate.FiniteSupport.ofSubstitution}), which is also the route of the naturality clause ( the source  "Order embeddings and order amalgamation make the diagrams natural on term tuples"). - Naturality (Definition 5.2(3)) is not a field. In \texttt{infra\_11\_7\_template\_arrows}, \texttt{TermPresentations.exists\_amalgam\_arrows} gives, for term lists on \texttt{I} and their \texttt{ρ}-substitutes on \texttt{J}, two permitted arrows into the presentation of a well-ordered amalgam at level \texttt{max μ ν} that send the two lists to the same list, and \texttt{TermPresentations.natural\_of\_preserved} derives the clause for any relation on lists that is symmetric, transitive and preserved by permitted arrows on lists bounded at both levels (\texttt{WorkingScheme.diagram\_preserved}). Remaining for the \texttt{natural} field of \texttt{TermPresentationData W}: the diagrams of \texttt{W} themselves (Stage B8). - The same pointed template and threshold as the reversal argument can be used: \texttt{GLPreScheme.tiledTermPresentations P T σ b} takes the clauses \texttt{Prop116Presents}, \texttt{Prop116Arrows} above \texttt{b} as hypotheses (e.g. \texttt{TiledFacts.presents}, \texttt{TiledFacts.arrows}).

\textbf{Structure} (\texttt{GLPreScheme.TermPresentations}). , at the eligible levels \texttt{μ ≥ b}: a finite-support term template; for every well-order \texttt{I} of eligible cardinality \texttt{μ}, an object \texttt{pres I} identified with \texttt{F(I)} vertexwise, commuting with the specified maps; substitution along an order embedding of such well-orders is a permitted arrow, also between different levels; and every object is isomorphic to a well-ordered presentation. The fields are those of \texttt{TermPresentationData}, except \texttt{natural}.

\textbf{Structure} (\texttt{GLPreScheme.TiledCode}). A code of the tiled presentation of the index order \texttt{I} in the pre-scheme \texttt{P}: a pointed system \texttt{X} presented by the template on \texttt{glTiled I} (Proposition 11.6), an object of \texttt{P}, and an isomorphism of \texttt{X} with the face of that object (the realization clause of \texttt{P}).

\textbf{Theorem} (\texttt{GLPreScheme.exists\_tiledCode}). Proposition 11.6 ("The order template E gives a presentation in G\_L") and the realization clause of the pre-scheme: the tiled presentation of an index order of eligible size is coded.

\textbf{Definition} (\texttt{faceEquiv}). The isomorphism of the presented system with the face of its code, at a vertex.

\textbf{Definition} (\texttt{equiv}). The identification of \texttt{F(I)} with the coded object, at a vertex.

\textbf{Theorem} (\texttt{equiv\_iso}). Under the hypotheses displayed in its signature, \texttt{c.equiv ⟨s⟩ (c.pX.iso s y) = c.φ.onVertex s y}.

\textbf{Theorem} (\texttt{equiv\_edge}). The identifications commute with the specified maps.

\textbf{Theorem} (\texttt{exists\_arrow}). \textbf{Substitution arrows} (Proposition 11.6(2), Definition 5.2(2)): an order embedding of index orders induces a permitted arrow of the coded presentations, also between different levels, which is the template map through the identifications.

\textbf{Theorem} (\texttt{GLPreScheme.exists\_structIso\_of\_categorical}). \textbf{Categoricity} ( the source  "By the assumed categoricity, every object at an input level is isomorphic to its presentation"): two objects of a categorical level are structurally isomorphic.

\textbf{Definition} (\texttt{GLPreScheme.tiledCode}). A chosen code of the tiled presentation of an index order.

\textbf{Definition} (\texttt{GLPreScheme.tiledTermPresentations}). \textbf{The tiled term presentations of a pre-scheme} (Definition 5.2(2);  the source ), from the presentation and arrow clauses of Proposition 11.6 and categoricity, at the eligible levels \texttt{μ ≥ b}. The template is \texttt{glTemplate T σ} with the finite supports \texttt{glFiniteSupport T σ}.

\textbf{Theorem} (\texttt{GLPreScheme.exists\_termPresentations}). : "Proposition 11.6 supplies term presentations and mixed presentation arrows before categoricity. By the assumed categoricity, every object at an input level is isomorphic to its presentation." For a structural pre-scheme \texttt{P} whose levels are categorical, Definition 5.2(2) holds at the eligible levels above the threshold of Proposition 11.6.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_template.lean}{AEC/Section11/infra\_11\_7\_template.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Joint support records for tiled systems}{Joint support records for tiled systems}}\label{lean:AEC.Section11.TiledRecord}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 397--402 --- proof of Proposition 11.7}
We check the extra relative-basis condition throughout the reversal
argument.  In each tile and buffer use the order $H(\delta)$ from
Theorem~3.5.  For a tuple of length $\theta$, record
its term labels, the fixed initial positions it uses, and, separately
in each of the finitely many variable orders, the order and
realized-cut record of its support positions.
\end{sourcequote}

A slot record records equality, order and all occupied cuts. Joint records keep the tuple indices and term labels fixed, and refer to shared buffer/tile indices across vertices. The initial positions are named literally.

\textbf{Structure} (\texttt{SlotRecord}). The data packaged in its fields, as displayed in the listing.

\textbf{Definition} (\texttt{SlotRecord.Realizes}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{SlotRecord.ofPlacement}). A construction producing a term of \texttt{SlotRecord ι}.

\textbf{Theorem} (\texttt{SlotRecord.realizes\_ofPlacement}). Under the hypotheses displayed in its signature, \texttt{(SlotRecord.ofPlacement p).Realizes p}.

\textbf{Theorem} (\texttt{SlotRecord.exists\_orderIso}). Under the hypotheses displayed in its signature, \texttt{∃ f : I ≃o I, ∀ i, f (p i) = q i}.

\textbf{Structure} (\texttt{TiledRecord}). The data packaged in its fields, as displayed in the listing.

\textbf{Definition} (\texttt{place}). A construction producing a term of \texttt{T.J₀ ⊕ (Σ i, r.bufferIndex i ⊕ r.tileIndex i) → d.Pos}.

\textbf{Structure} (\texttt{Realization}). The data packaged in its fields, as displayed in the listing.

\textbf{Definition} (\texttt{Realization.map}). Preserve a chosen record under a single tiled embedding. There is no claim that independent choices of canonical records commute with the embedding.

\textbf{Theorem} (\texttt{exists\_matching\_arrows}). Equal joint records in Hausdorff-order presentations give one actual system isomorphism matching the tuple with its original indexing.

\textbf{Structure} (\texttt{TiledRecordCode}). A small palette for a fixed tuple index type. Slot indices are subsets of the term occurrences, so the palette does not mention a receiving order or level.

\textbf{Definition} (\texttt{TiledRecordCode.toRecord}). A construction producing a term of \texttt{TiledRecord T σ}.

\textbf{Theorem} (\texttt{TiledRecordCode.index\_bounds}). Under the hypotheses displayed in its signature, \texttt{(∀ i, \#(c.toRecord.bufferIndex i) ≤ θ) ∧ ∀ i, \#(c.toRecord.tileIndex i) ≤ θ}.

\textbf{Definition} (\texttt{BufferIndex}). An auxiliary construction, as displayed in the listing.

\textbf{Definition} (\texttt{TileIndex}). An auxiliary construction, as displayed in the listing.

\textbf{Definition} (\texttt{buffer}). A construction producing a term of \texttt{d.buffer i}.

\textbf{Definition} (\texttt{tile}). A construction producing a term of \texttt{d.tile i}.

\textbf{Definition} (\texttt{code}). Duplicate occurrences remain linked by the slot equality relation.

\textbf{Definition} (\texttt{record}). A construction producing a term of \texttt{TiledRecord T σ}.

\textbf{Definition} (\texttt{realization}). A construction producing a term of \texttt{(record v lab xs).Realization d}.

\textbf{Theorem} (\texttt{index\_bounds}). Under the hypotheses displayed in its signature, \texttt{(∀ i, \#((record v lab xs).bufferIndex i) ≤ θ) ∧ ∀ i, \#((record v lab xs).tileIndex i) ≤ θ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/TiledRecord.lean}{AEC/Section11/TiledRecord.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Order amalgamation of a pattern.\textasteriskcentered{}\textasteriskcentered{} Two families of positions of a linear order with the same order and …}{Order amalgamation of a pattern. Two families of positions of a linear order with the same order and ...}}\label{lean:AEC.Section11.infra_11_7_template_fs}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.TiledRecord} (sections/11-geometric-systems.tex, lines 397--402).}\par\smallskip

For a term template \texttt{F}, labels realized surjectively and compatibly with substitution along order embeddings (\texttt{realize\_map}) already determine the two pattern clauses of \texttt{TermTemplate.FiniteSupport}: two position lists with the same order and equality pattern are identified by two order embeddings into an amalgam (\texttt{exists\_amalgam\_of\_pattern}), and the vertex maps of \texttt{F} on these embeddings are \texttt{K.τ}-embeddings commuting with the specified maps.

\textbf{Theorem} (\texttt{exists\_amalgam\_of\_pattern}). \textbf{Order amalgamation of a pattern.} Two families of positions of a linear order with the same order and equality pattern are identified by two order embeddings into one linear order.

\textbf{Definition} (\texttt{TermTemplate.FiniteSupport.ofSubstitution}). \textbf{Finite-support term data from substitution} (Definition 5.2(2)). Labels realized surjectively and naturally under substitution along order embeddings evaluate equality, the symbols and the specified maps from the labels and the order and equality pattern of the positions used: the two position lists are amalgamated, and \texttt{F} of the two embeddings are \texttt{K.τ}-embeddings commuting with the specified maps.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_template_fs.lean}{AEC/Section11/infra\_11\_7\_template\_fs.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The universe-\texttt{u} copy of the finite linear order \texttt{Fin m}}{The universe-u copy of the finite linear order Fin m}}\label{lean:AEC.Section11.infra_11_7_template_orders}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.TiledRecord} (sections/11-geometric-systems.tex, lines 397--402).}\par\smallskip

For an index order \texttt{I}, every tile and buffer is the lexicographic product \texttt{I ×ₗ ℚ} (\texttt{glTiled}). It is dense without endpoints, of size \texttt{\#I} when \texttt{I} is infinite (\texttt{glTiled\_isAt}), and an order embedding \texttt{I ↪o J} induces an embedding of tiled orders (\texttt{glTiledEmb}), functorially (\texttt{glTiledEmb\_vertexMap\_refl}, \texttt{glTiledEmb\_vertexMap\_trans}). Finitely many positions of \texttt{glTiled I} use finitely many elements of \texttt{I}, so they lie in the image of the tiled order of a finite order (\texttt{glTiled\_exists\_factor}).

\textbf{Definition} (\texttt{FinU}). The universe-\texttt{u} copy of the finite linear order \texttt{Fin m}.

\textbf{Definition} (\texttt{finUEmb}). A strictly increasing list of positions as an order embedding of the finite order.

\textbf{Theorem} (\texttt{finUEmb\_trans}). Under the hypotheses displayed in its signature, \texttt{(finUEmb p hp).trans f = finUEmb (f ∘ p) (f.strictMono.comp hp)}.

\textbf{Definition} (\texttt{slotEmb}). The slot embedding \texttt{I ×ₗ ℚ ↪o J ×ₗ ℚ} of an order embedding \texttt{I ↪o J}.

\textbf{Theorem} (\texttt{slotEmb\_apply}). Under the hypotheses displayed in its signature, \texttt{slotEmb f (toLex (i, q)) = toLex (f i, q)}.

\textbf{Theorem} (\texttt{mk\_slot}). Under the hypotheses displayed in its signature, \texttt{\#(I ×ₗ ℚ) = \#I}.

\textbf{Definition} (\texttt{glTiled}). \textbf{The tiled orders of an index order} (Proposition 11.6;  the source  "one can use \texttt{H × Q}"): every tile and buffer is \texttt{I ×ₗ ℚ}.

\textbf{Theorem} (\texttt{glTiled\_isAt}). Every tile and buffer of \texttt{glTiled I} is dense without endpoints, of size \texttt{\#I}.

\textbf{Definition} (\texttt{glTiledEmb}). \textbf{Substitution of positions} (Proposition 11.6(2)): an order embedding of index orders induces an embedding of the tiled orders.

\textbf{Theorem} (\texttt{glTiledEmb\_posMap\_refl}). Under the hypotheses displayed in its signature, \texttt{(glTiledEmb J₀ σ (OrderIso.refl I).toOrderEmbedding).posMap p = p}.

\textbf{Theorem} (\texttt{glTiledEmb\_posMap\_trans}). Under the hypotheses displayed in its signature, \texttt{(glTiledEmb J₀ σ (f.trans g)).posMap p = (glTiledEmb J₀ σ g).posMap ((glTiledEmb J₀ σ f).posMap p)}.

\textbf{Theorem} (\texttt{glTiledEmb\_vertexMap\_refl}). Under the hypotheses displayed in its signature, \texttt{(glTiledEmb J₀ σ (OrderIso.refl I).toOrderEmbedding).vertexMap s = (OrderIso.refl ((glTiled J₀ σ I).Vertex s)).toOrderEmbedding}.

\textbf{Theorem} (\texttt{glTiledEmb\_vertexMap\_trans}). Under the hypotheses displayed in its signature, \texttt{(glTiledEmb J₀ σ (f.trans g)).vertexMap s = ((glTiledEmb J₀ σ f).vertexMap s).trans ((glTiledEmb J₀ σ g).vertexMap s)}.

\textbf{Theorem} (\texttt{slotEmb\_exists\_preimage}). An element of a slot \texttt{I ×ₗ ℚ} lies in the image of every slot embedding whose range contains its \texttt{I}-coordinate.

\textbf{Theorem} (\texttt{glTiled\_exists\_support}). A position of \texttt{glTiled I} uses at most one element of \texttt{I}: it lies in the image of every embedding whose range contains that element.

\textbf{Theorem} (\texttt{glTiled\_exists\_factor}). \textbf{Finite supports} (Definition 5.2(2) "labels applied to finite increasing lists from \texttt{I}"). Finitely many positions retained at a vertex of \texttt{glTiled I} are the images of positions of the tiled order of a finite order, under the substitution of a strictly increasing list.

\textbf{Theorem} (\texttt{exists\_wellOrder\_amalgam\_card}). \textbf{Amalgamation of well-orders.} Two well-orders extending a common suborder embed into one well-order, of cardinality the larger of the two, by maps that agree on the suborder ( the source  "Order embeddings and order amalgamation").

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_template_orders.lean}{AEC/Section11/infra\_11\_7\_template\_orders.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Pull back an orbit identification along an actual system isomorphism}{Pull back an orbit identification along an actual system isomorphism}}\label{lean:AEC.Section11.infra_11_7_orbit_bound}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 402--408 --- proof of Proposition 11.7}
If
$\theta<\cf(\delta)$, equal records are carried to one another by
order automorphisms of the respective tiles and buffers.  Their
product fixes the initial data and induces an automorphism of the
whole system.  The set of possible records has a bound depending
only on $\theta$, the finite shape, and the template.  Hence the
system orbits at that arity have a uniform set bound.
\end{sourcequote}

The bound is the cardinality of a fixed \texttt{Type u} of joint records. It depends only on the arity, finite shape and chosen template, not on the receiving level. Categoricity transfers the bound from a Hausdorff-order presentation to every pointed uniform system, including systems whose named pieces are not those of the presentation.

\textbf{Theorem} (\texttt{SamePointedSystemOrbit.of\_iso}). Pull back an orbit identification along an actual system isomorphism.

\textbf{Theorem} (\texttt{infra\_11\_7\_orbit\_bound}). At any fixed arity, all sufficiently large categorical levels have one set-sized orbit bound. In particular this does not restrict eligible cardinals to regular ones.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_orbit_bound.lean}{AEC/Section11/infra\_11\_7\_orbit\_bound.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The term template of \texttt{G\_L}\textasteriskcentered{}\textasteriskcentered{} (Proposition 11.6, Definition 5.2(2)): \texttt{F(I)\_s = E(I\_s)} for the tiled order of …}{The term template of G\_L (Proposition 11.6, Definition 5.2(2)): F(I)\_s = E(I\_s) for the tiled order of ...}}\label{lean:AEC.Section11.infra_11_7_template_def}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_7_orbit_bound} (sections/11-geometric-systems.tex, lines 402--408).}\par\smallskip

\texttt{glTemplate T σ} is the term template on the shape \texttt{glShape n}: for an index order \texttt{I}, the vertex \texttt{s} is \texttt{E(I\_s)} for the suborder \texttt{I\_s} of the tiled order \texttt{glTiled I} retained at \texttt{s}, the specified maps are \texttt{E(I\_s ⊆ I\_t)}, and an order embedding \texttt{f : I ↪o J} acts by \texttt{E} of the induced embeddings of the retained suborders.

\texttt{glFiniteSupport T σ} is its finite-support term data. A label at vertex \texttt{s} of arity \texttt{m} is an element of \texttt{E} of the suborder retained at \texttt{s} in the tiled order of the finite order \texttt{Fin m}; applied to an increasing list \texttt{p : Fin m → I} it is the image of that element under \texttt{E} of the substitution \texttt{p}. Every element of \texttt{E(I\_s)} is such a value, since an \texttt{E}-term uses finitely many positions and each position of \texttt{glTiled I} uses at most one element of \texttt{I}.

\textbf{Definition} (\texttt{glTemplate}). \textbf{The term template of \texttt{G\_L}} (Proposition 11.6, Definition 5.2(2)): \texttt{F(I)\_s = E(I\_s)} for the tiled order of \texttt{I}, with \texttt{E} of the inclusions and of the substitutions.

\textbf{Definition} (\texttt{glLab}). \textbf{Labels} (Definition 5.2(2)): a label of arity \texttt{m} at vertex \texttt{s} is an element of \texttt{E} of the suborder retained at \texttt{s} in the tiled order of the finite order \texttt{Fin m}.

\textbf{Definition} (\texttt{glArity}). The arity of a label.

\textbf{Definition} (\texttt{glRealize}). \textbf{A label applied to a finite increasing list} (Definition 5.2(2)): the image of the label under \texttt{E} of the substitution of the list.

\textbf{Theorem} (\texttt{glRealize\_surjective}). Every element of \texttt{F(I)\_s} is a label applied to a finite increasing list from \texttt{I}.

\textbf{Theorem} (\texttt{glRealize\_map}). Substitution of positions along an order embedding is \texttt{F(f)}.

\textbf{Definition} (\texttt{glFiniteSupport}). \textbf{The finite-support term data of the template of \texttt{G\_L}} (Definition 5.2(2)). The pattern clauses follow from substitution and order amalgamation (\texttt{TermTemplate.FiniteSupport.ofSubstitution}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_template_def.lean}{AEC/Section11/infra\_11\_7\_template\_def.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A level-independent palette for joint system orbits}{A level-independent palette for joint system orbits}}\label{lean:AEC.Section11.TiledOrbitBound}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 410--415 --- proof of Proposition 11.7}
Number these orbits and record the arrows between them, together
with the partial map from support records to orbit names.  This is
again a bounded palette.  If reversal fails unboundedly often,
choose repeated profiles at eligible levels $a<\mu$ exactly as in
Theorem~3.11, with $a^\theta\leq\mu$ and the required
large cofinalities for the orders.
\end{sourcequote}

Codes use the tuple's fixed index type, finite term occurrences, the initial order, and the finite slot labels. They do not use the receiving cardinal.

\textbf{Definition} (\texttt{SamePointedSystemOrbit}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{TiledRecordCode.RealizesTuple}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{TiledRecordCode.exists\_realizing}). Under the hypotheses displayed in its signature, \texttt{∃ c : TiledRecordCode T σ ι, c.RealizesTuple pX xs}.

\textbf{Theorem} (\texttt{TiledRecordCode.same\_orbit}). Under the hypotheses displayed in its signature, \texttt{SamePointedSystemOrbit PX xs ys}.

\textbf{Theorem} (\texttt{tiled\_system\_orbit\_bound}). Distinct actual system orbits inject into one palette independent of the level. The bound need not be sharp for the repeated-profile argument.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/TiledOrbitBound.lean}{AEC/Section11/TiledOrbitBound.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The palette value \texttt{F} is the profile of cofinally many additively indecomposable ordinals \texttt{δ < κ⁺} of …}{The palette value F is the profile of cofinally many additively indecomposable ordinals delta < kappa+ of ...}}\label{lean:AEC.Section11.infra_11_7_profile_recur}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.TiledOrbitBound} (sections/11-geometric-systems.tex, lines 410--415).}\par\smallskip

The choice in Theorem 3.11 ( the source –\texttt{184}) uses nothing about models: a palette of set size, a profile attached to each pair (level, ordinal), and an unbounded class of levels. It is stated here in that generality, so that it applies to system profiles. The class \texttt{S} is only assumed unbounded; no closure of \texttt{S} is used.

\textbf{Class} (\texttt{`S`}). The data packaged in its fields, as displayed in the listing: a term of \texttt{Prop}.

\textbf{Definition} (\texttt{ProfileRecurs}). The palette value \texttt{F} is the profile of cofinally many additively indecomposable ordinals \texttt{δ < κ⁺} of cardinality \texttt{κ} and cofinality \texttt{τ} (Lemma 3.10).

\textbf{Theorem} (\texttt{exists\_profileRecurs}). the source : "One profile occurs cofinally often among them: otherwise the supremum of at most \texttt{P < κ⁺} bounded fibers would be below the regular cardinal \texttt{κ⁺}."

\textbf{Theorem} (\texttt{exists\_dominating\_sequence}). the source : "first bound the set of preceding cardinals and their powers, then choose ... a failing cardinal beyond all of them. This is a set-sized recursion."

\textbf{Theorem} (\texttt{exists\_pair\_eq\_of\_mk\_le}). A \texttt{P⁺}-indexed family of values in a palette of size at most \texttt{P} repeats a value.

\textbf{Theorem} (\texttt{exists\_common\_recurring\_profile}). \textbf{Repeated profiles} ( the source ,  the source –\texttt{184}). For any set-sized palette and any unbounded class \texttt{S} of levels there are levels \texttt{a < μ} in \texttt{S}, above a prescribed bound \texttt{m}, with \texttt{a\textasciicircum{}θ ≤ μ}, and regular cofinalities \texttt{τ\_a > θ}, \texttt{τ\_μ > a}, such that one palette value is the profile of cofinally many of the ordinals of Lemma 3.10 at both levels.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_profile_recur.lean}{AEC/Section11/infra\_11\_7\_profile\_recur.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The identity arrow}{The identity arrow}}\label{lean:AEC.Section11.infra_11_7_profile}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.TiledOrbitBound} (sections/11-geometric-systems.tex, lines 410--415).}\par\smallskip

Inside one system this is \texttt{SamePointedSystemOrbit}. - \emph{Number these orbits} (\texttt{SystemNaming}, \texttt{SystemNaming.NumbersAt}): any function to a fixed name set which is injective on the orbits of a level. \texttt{recordNaming} is one such numbering, with name set \texttt{Set (TiledRecordCode T σ ι)}, at every sufficiently large categorical level (\texttt{recordNaming\_numbersAt}); it is built from the record palette of \texttt{infra\_11\_7\_orbit\_bound} (\texttt{TiledRecordCode.exists\_realizing}, \texttt{TiledRecordCode.same\_orbit}), so the name set depends only on the arity, the finite shape and the template. - \emph{The arrows between them} (\texttt{NamedSystemArrow}): \texttt{p → r} when an arrow of \texttt{G\_L} between objects of the level sends a tuple named \texttt{p} to a tuple named \texttt{r}. - \emph{The partial map from support records to orbit names} (\texttt{systemAssign}): for the presentations whose tiles and buffers are copies of \texttt{H(δ)} (\texttt{HPresentation}), a realized record goes to the name of its realizations. \texttt{systemAssign\_of\_realizes} proves that this does not depend on the presentation or on the realization, using only Proposition 11.6(2), Theorem 3.5 (through \texttt{TiledRecordCode.same\_orbit}) and composition of arrows (Lemma 11.5). - \emph{Bounded palette} (\texttt{SystemProfile}, \texttt{infra\_11\_7\_names\_bound}): a fixed \texttt{Type u}, not mentioning the level; by \texttt{infra\_11\_7\_orbit\_bound} any numbering uses at most \texttt{B} names at a level, with \texttt{B} depending only on the arity, the finite shape and the template. - \emph{Repeated profiles} (\texttt{infra\_11\_7\_profile\_recurrence}, \texttt{infra\_11\_7\_common\_profile}): the pigeonhole of Theorem 3.11. It produces the profile ordinals \texttt{Deltas} and the large ordinal \texttt{β} in exactly the form consumed by \texttt{infra\_11\_7\_aligned}.

\textbf{Hypotheses.} The recurrence uses only that the class \texttt{S} of levels is unbounded. No closure property of \texttt{S}, and no recurrence or reversal hypothesis, is assumed; categoricity enters only through \texttt{SystemNaming.NumbersAt}.

\textbf{Theorem} (\texttt{PointedSystemMap.ext\_onVertex}). Under the hypotheses displayed in its signature, \texttt{f = g}.

\textbf{Definition} (\texttt{PointedSystemMap.refl}). The identity arrow.

\textbf{Definition} (\texttt{PointedSystemMap.compAt}). Composition of arrows (Lemma 11.5, "Arrows compose").

\textbf{Theorem} (\texttt{PointedSystemMap.compAt\_onVertex}). Under the hypotheses displayed in its signature, \texttt{(PointedSystemMap.compAt hc hX f g).onVertex t = (g.onVertex t).comp (f.onVertex t)}.

\textbf{Theorem} (\texttt{PointedSystemMap.compAt\_apply}). Under the hypotheses displayed in its signature, \texttt{(PointedSystemMap.compAt hc hX f g).onVertex t x = g.onVertex t (f.onVertex t x)}.

\textbf{Theorem} (\texttt{PointedSystemMap.compAt\_bijective}). Under the hypotheses displayed in its signature, \texttt{Function.Bijective ((PointedSystemMap.compAt hc hX f g).onVertex t)}.

\textbf{Definition} (\texttt{PointedSystemMap.mapTuple}). The image of a labeled tuple under an arrow.

\textbf{Theorem} (\texttt{PointedSystemMap.mapTuple\_of\_apply}). Under the hypotheses displayed in its signature, \texttt{h.mapTuple xs = g.mapTuple (f.mapTuple xs)}.

\textbf{Theorem} (\texttt{PointedSystemMap.mapTuple\_compAt}). Under the hypotheses displayed in its signature, \texttt{(PointedSystemMap.compAt hc hX f g).mapTuple xs = g.mapTuple (f.mapTuple xs)}.

\textbf{Theorem} (\texttt{PointedSystemMap.mapTuple\_inverse}). Under the hypotheses displayed in its signature, \texttt{g.mapTuple (f.mapTuple xs) = xs}.

\textbf{Theorem} (\texttt{PointedSystemMap.exists\_inverse\_iso}). A vertexwise bijective arrow has an inverse arrow, which is again vertexwise bijective.

\textbf{Definition} (\texttt{SameSystemOrbitType}). The two labeled tuples have the same orbit type: an isomorphism of \texttt{G\_L} carries one to the other.

\textbf{Theorem} (\texttt{SameSystemOrbitType.refl}). Under the hypotheses displayed in its signature, \texttt{SameSystemOrbitType PX PX xs xs}.

\textbf{Theorem} (\texttt{SameSystemOrbitType.symm}). Under the hypotheses displayed in its signature, \texttt{SameSystemOrbitType PY PX ys xs}.

\textbf{Theorem} (\texttt{SameSystemOrbitType.trans}). Under the hypotheses displayed in its signature, \texttt{SameSystemOrbitType PX PZ xs zs}.

\textbf{Theorem} (\texttt{SamePointedSystemOrbit.toOrbitType}). Under the hypotheses displayed in its signature, \texttt{SameSystemOrbitType PX PX xs ys}.

\textbf{Structure} (\texttt{SystemNaming}). A name for every labeled \texttt{ι}-tuple of every pointed system ( the source , "Number these orbits"). The requirement that it numbers the orbits of a level is \texttt{NumbersAt}.

\textbf{Definition} (\texttt{SystemNaming.NumbersAt}). \texttt{N} numbers the orbits of level \texttt{μ}: two tuples of objects of the level have the same name exactly when an isomorphism of \texttt{G\_L} carries one to the other.

\textbf{Definition} (\texttt{NamedSystemArrow}). The named arrow relation of a level ( the source , "record the arrows between them"): some arrow of \texttt{G\_L} between objects of the level sends a tuple named \texttt{p} to a tuple named \texttt{r}.

\textbf{Theorem} (\texttt{namedSystemArrow\_of\_map}). Under the hypotheses displayed in its signature, \texttt{NamedSystemArrow N κ (N.name PX xs) (N.name PY (f.mapTuple xs))}.

\textbf{Structure} (\texttt{HPresentation}). A tiled presentation at level \texttt{κ} all of whose tiles and buffers are copies of \texttt{H(δ)} ( the source , "In each tile and buffer use the order H(δ) from Theorem 3.5").

\textbf{Theorem} (\texttt{isAt}). Under the hypotheses displayed in its signature, \texttt{R.d.IsAt κ}.

\textbf{Theorem} (\texttt{exists\_of\_presents}). Under the hypotheses displayed in its signature, \texttt{Nonempty (HPresentation T σ κ δ)}.

\textbf{Theorem} (\texttt{sameOrbitType\_of\_realizes}). Realizations of one record in two presentations over the same \texttt{H(δ)}, \texttt{θ < cf(δ)}, have the same orbit type ( the source : "equal records are carried to one another by order automorphisms of the respective tiles and buffers. Their product fixes the initial data and induces an automorphism of the whole system").

\textbf{Definition} (\texttt{systemAssign}). The partial map \texttt{F\_\{κ,δ\}} from support records to orbit names ( the source ): a record realized in a presentation over \texttt{H(δ)} at level \texttt{κ} is sent to the name of a realization.

\textbf{Theorem} (\texttt{systemAssign\_of\_realizes}). \texttt{systemAssign} is the record-to-name map of every presentation over \texttt{H(δ)} and of every realization: it does not depend on the choices in its definition.

\textbf{Structure} (\texttt{SystemProfile}). The palette of profiles ( the source , "This is again a bounded palette"): a named arrow relation and a partial map from records to names. It is one type of the universe \texttt{u}, not depending on the level or on the ordinal.

\textbf{Definition} (\texttt{systemProfile}). The profile of the presentations over \texttt{H(δ)} at level \texttt{κ}.

\textbf{Definition} (\texttt{refPresentation}). The reference presentation of level \texttt{κ}, over \texttt{H(κ + θ⁺)}, when one exists.

\textbf{Definition} (\texttt{recordNameAt}). The records realized, in the reference presentation, by the images of a tuple under all isomorphisms onto it.

\textbf{Theorem} (\texttt{mem\_recordNameAt\_some}). Under the hypotheses displayed in its signature, \texttt{c ∈ recordNameAt (some R) PX xs ↔ ∃ f : PointedSystemMap PX R.PX, (∀ t, Function.Bijective (f.onVertex t)) ∧ c.RealizesTuple R.pres (f.mapTuple xs)}.

\textbf{Definition} (\texttt{recordNaming}). \textbf{A numbering of the orbits} ( the source , "Number these orbits"). The name of a tuple is the set of records which its isomorphic images realize in the reference presentation of its level. The name set \texttt{Set (TiledRecordCode T σ ι)} depends only on the arity, the finite shape and the template.

\textbf{Theorem} (\texttt{recordNaming\_name\_eq}). Under the hypotheses displayed in its signature, \texttt{(recordNaming T σ ι θ).name PX xs = recordNameAt (refPresentation T σ θ μ) PX xs}.

\textbf{Structure} (\texttt{TiledFacts}). The Section 11 facts about a pointed template used by the reversal argument, above one threshold: Proposition 11.6 (presentations and mixed arrows) and Lemma 11.5 (composition, coherence, same-level unions).

\textbf{Theorem} (\texttt{exists\_tiledFacts}). Under the hypotheses displayed in its signature, \texttt{∃ (T : PointedOrderTemplate D) (b : Cardinal.\{u\}), TiledFacts T n L b}.

\textbf{Theorem} (\texttt{recordNaming\_numbersAt}). \texttt{recordNaming} numbers the orbits of every sufficiently large categorical level. This is the uniform orbit bound of  the source  in the form of an injection of the orbits into one set of names.

\textbf{Class} (\texttt{`S`}). The data packaged in its fields, as displayed in the listing: a term of \texttt{∃ a ∈ S, ∃ μ ∈ S, m < a ∧ a < μ ∧ a \textasciicircum{} θ ≤ μ ∧ ∃ (β : Ordinal.\{u\}) (Deltas : Set Ordinal.\{u\}) (Φ : SystemProfile T σ ι Name), AdditivelyIndecomposable β ∧ β.card = μ ∧ a …}.

\textbf{Theorem} (\texttt{infra\_11\_7\_profile\_recurrence}). \textbf{Repeated profiles, the pigeonhole} ( the source ). For any naming and any unbounded class \texttt{S} of levels there are levels \texttt{a < μ} in \texttt{S} with \texttt{a\textasciicircum{}θ ≤ μ}, an additively indecomposable \texttt{β} of cardinality \texttt{μ} and cofinality above \texttt{a}, and a set \texttt{Deltas} of additively indecomposable ordinals of cardinality \texttt{a} and cofinality above \texttt{θ}, cofinal in \texttt{a⁺}, all with one common profile. \texttt{Deltas} and \texttt{β} have the form required by \texttt{infra\_11\_7\_aligned}.

\textbf{Theorem} (\texttt{infra\_11\_7\_common\_profile}). \textbf{Repeated profiles} ( the source ), in the form used by the alignment and the two-union argument. If \texttt{N} numbers the orbits at the levels of an unbounded class \texttt{S}, there are levels \texttt{a < μ} in \texttt{S} with \texttt{a\textasciicircum{}θ ≤ μ}, profile ordinals \texttt{Deltas} and \texttt{β} as in \texttt{infra\_11\_7\_aligned}, one named arrow relation at both levels, and one map \texttt{F} which sends every record realized in a presentation over \texttt{H(δ)}, \texttt{δ ∈ Deltas}, at level \texttt{a}, and every record realized in a presentation over \texttt{H(β)} at level \texttt{μ}, to the name of its realizations.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_profile.lean}{AEC/Section11/infra\_11\_7\_profile.lean}}\par\smallskip

\subsubsection{\texorpdfstring{One shrinking map for all tiles and buffers}{One shrinking map for all tiles and buffers}}\label{lean:AEC.Section11.TiledAlignment}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 415--420 --- proof of Proposition 11.7}
Apply the ordinal-position
shrinking of Proposition~3.9 simultaneously to the
finitely many tiles and buffers.  Given at most $a$ parameters in
the large system, the resulting small presentation contains them,
has size $a$ in every tile and buffer, and computes the support
records of all its $\theta$-tuples correctly.
\end{sourcequote}

Proposition 11.7 ( the source ): unite the ordinal supports first, and use the same shrinking of \texttt{H(β)} in every slot. The support-covering map is also the occupancy-preserving map. Preservation below concerns every realization of a chosen record, not a choice of canonical records made independently in the source and target.

\textbf{Theorem} (\texttt{shared\_horder\_shrink}). Under the hypotheses displayed in its signature, \texttt{∃ δ ∈ Deltas, δ.card = a ∧ θ < Ordinal.cof δ ∧ ∃ φ : HOrder δ ↪o HOrder β, (∀ x : HOrder β, (∀ i ∈ hSupport x, Ordinal.ToType.mk (asIio i) ∈ S) → x ∈ Set.range φ) ∧ ∀ \{ι …}.

\textbf{Theorem} (\texttt{softPush\_occupied}). Under the hypotheses displayed in its signature, \texttt{Occupied (xs '' l) (xs '' h) ↔ Occupied ((fun i => softPush eδ eβ φ (xs i)) '' l) ((fun i => softPush eδ eβ φ (xs i)) '' h)}.

\textbf{Definition} (\texttt{Embedding.PreservesSmallOccupancy}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{horderCopy\_properties}). Every small copy of \texttt{H(δ)} has the order properties required of a tile.

\textbf{Definition} (\texttt{positionSupport}). A construction producing a term of \texttt{Finset β.ToType}.

\textbf{Theorem} (\texttt{exists\_aligned\_embedding}). One ordinal support set controls all requested positions, whatever their slots.

\textbf{Theorem} (\texttt{TiledRecordCode.RealizesTuple.map}). All bounded tuples use the same system arrow and retain every chosen joint record.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/TiledAlignment.lean}{AEC/Section11/TiledAlignment.lean}}\par\smallskip

\subsubsection{\texorpdfstring{7 aligned}{7 aligned}}\label{lean:AEC.Section11.infra_11_7_aligned}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.TiledAlignment} (sections/11-geometric-systems.tex, lines 415--420).}\par\smallskip

The cofinal family of small profile ordinals and the large profile ordinal are inputs to this local alignment step, as in Proposition 3.9. \texttt{infra\_11\_7\_common\_profile} produces them with a common system-orbit profile, and \texttt{infra\_11\_7\_reversal} carries out the two-union contradiction.

\textbf{Theorem} (\texttt{infra\_11\_7\_aligned}). Under the hypotheses displayed in its signature, \texttt{∃ δ ∈ Deltas, ∃ d' : TiledOrders T.J₀ σ, d'.IsAt a ∧ (∀ i, Nonempty (HOrder δ ≃o d'.buffer i)) ∧ (∀ i, Nonempty (HOrder δ ≃o d'.tile i)) ∧ ∃ (X : GeometricSystem K n L) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_aligned.lean}{AEC/Section11/infra\_11\_7\_aligned.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The geometric pre-scheme for Proposition 11.7}{The geometric pre-scheme for Proposition 11.7}}\label{lean:AEC.Section11.GLPreScheme}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 420--422 --- proof of Proposition 11.7}
Its inclusion is an
actual arrow by Proposition~11.6.  Thus it is an aligned
small geometric system, not merely a componentwise subsystem.
\end{sourcequote}

This is the object/arrow part of the working scheme, before constructing its template and diagrams. The underlying system and permitted arrows are derived from the geometric faces, not independent data that could describe a different scheme.

\textbf{Definition} (\texttt{GeometricSystem.asSystem}). A construction producing a term of \texttt{SystemObject K (glShape n)}.

\textbf{Definition} (\texttt{PointedSystemMap.toSystemArrow}). A construction producing a term of \texttt{SystemArrow K (glShape n) X.asSystem Y.asSystem}.

\textbf{Structure} (\texttt{GLPreScheme}). Small representatives for pointed uniform systems, with Lemma 11.5's structural laws.

\textbf{Definition} (\texttt{asSystem}). A construction producing a term of \texttt{SystemObject K (glShape n)}.

\textbf{Definition} (\texttt{permitted}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{IsStructIso}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{permitted\_iff}). Under the hypotheses displayed in its signature, \texttt{P.permitted X Y sf ↔ ∃ f : PointedSystemMap (P.point hμ X) (P.point hν Y), ∀ t, f.onVertex t = sf.onVertex ⟨t⟩}.

\textbf{Theorem} (\texttt{arrow\_exists}). Under the hypotheses displayed in its signature, \texttt{∃ sf : SystemArrow K (glShape n) (P.asSystem hμ X) (P.asSystem hν Y), P.permitted X Y sf ∧ ∀ t, sf.onVertex ⟨t⟩ = f.onVertex t}.

\textbf{Theorem} (\texttt{permitted\_refl}). Under the hypotheses displayed in its signature, \texttt{P.permitted X X (SystemArrow.refl (P.asSystem hμ X))}.

\textbf{Theorem} (\texttt{comp}). Under the hypotheses displayed in its signature, \texttt{P.permitted X Z (SystemArrow.comp f g)}.

\textbf{Theorem} (\texttt{coherent}). Under the hypotheses displayed in its signature, \texttt{P.permitted X Y xy}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/GLPreScheme.lean}{AEC/Section11/GLPreScheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The family \texttt{e β γ} (\texttt{γ < β < δ}) is a coherent chain for the composition \texttt{mul} (\texttt{mul f g} is "\texttt{f} after \texttt{g}")}{The family e beta gamma (gamma < beta < delta) is a coherent chain for the composition mul (mul f g is "f after g")}}\label{lean:AEC.Section11.infra_11_7_reversal_chain}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 424--428 --- proof of Proposition 11.7}
For completeness, the contradiction uses two orbit names $p,r$ with
$p\to r$ and $r\not\to p$.  Repeatedly choose aligned small copies,
each containing the previous one, and process their at most
$a^\theta$ tuples in the large level.  Whenever a tuple can still be
sent to $p$, send it onward to $r$.
\end{sourcequote}

The transfinite chain of Theorem 3.11 ( the source –\texttt{192}, \texttt{AEC/Section3/RenamingKill.lean}) uses only an associative composition on the self-arrows of one object, and the fact that a coherent chain of self-arrows can be continued through its union. Both are stated here for an arbitrary associative operation, so that the same recursion serves the arrows of \texttt{G\_L}. The unions themselves are supplied by the caller (\texttt{HasChainBases}): for systems they are Lemma 11.5 followed by categoricity.

\textbf{Definition} (\texttt{MulChainGood}). The family \texttt{e β γ} (\texttt{γ < β < δ}) is a coherent chain for the composition \texttt{mul} (\texttt{mul f g} is "\texttt{f} after \texttt{g}").

\textbf{Definition} (\texttt{HasChainBases}). Every coherent chain of nonzero length of cardinality at most \texttt{κ} has a compatible family of maps from its stages back into the object ("unions exist and are again copies").

\textbf{Definition} (\texttt{mulChainStep}). One stage of the recursion: continue the earlier stages through their union by maps \texttt{b β} and then apply the step \texttt{k α (b 0)}.

\textbf{Theorem} (\texttt{mulChainStep\_pos}). Under the hypotheses displayed in its signature, \texttt{mulChainStep mul one k α e β = mul (k α (Classical.choose h 0)) (Classical.choose h β)}.

\textbf{Definition} (\texttt{mulChainRec}). The transfinite chain driven by the steps \texttt{k}: \texttt{mulChainRec mul one k α β} is the transition from stage \texttt{β} to stage \texttt{α > β}.

\textbf{Theorem} (\texttt{mulChainRec\_eq}). Under the hypotheses displayed in its signature, \texttt{mulChainRec mul one k α = mulChainStep mul one k α (fun β => if β < α then mulChainRec mul one k β else fun \_ => one)}.

\textbf{Theorem} (\texttt{mulChainRec\_spec}). The chain is coherent at every stage of cardinality at most \texttt{κ}, and each transition into a nonzero stage \texttt{α} is the step \texttt{k α (b 0)} after a map \texttt{b β} from stage \texttt{β}.

\textbf{Theorem} (\texttt{exists\_dead\_of\_chainBases}). \textbf{Processing a family of tuples} ( the source –\texttt{192}). Let the self-arrows act on tuples, and let \texttt{Dead} be a property of tuples which is preserved by every arrow and can be reached from every tuple by some arrow. If chains of length of cardinality at most \texttt{κ} can be continued through their unions, then one arrow makes a whole family of at most \texttt{κ} tuples dead: process the tuples one per stage; a processed tuple stays dead at all later stages.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_reversal_chain.lean}{AEC/Section11/infra\_11\_7\_reversal\_chain.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Reversal at a level, for one arity\textasteriskcentered{}\textasteriskcentered{} (Proposition 5.8, first route, the source : "the relation of being sent …}{Reversal at a level, for one arity (Proposition 5.8, first route, the source : "the relation of being sent ...}}\label{lean:AEC.Section11.infra_11_7_reversal}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_7_reversal_chain} (sections/11-geometric-systems.tex, lines 424--428).}\par\smallskip

\textbf{Organisation} (the same as for Theorem 3.11, \texttt{AEC/Section3/RenamingKill.lean}). - Categoricity makes every stage of a same-level chain a copy of one object, so a chain is a coherent family of self-arrows; it is continued through limits by the union of Lemma 11.5 (\texttt{exists\_systemChain\_union}) followed by an arrow of the union back to the object (\texttt{selfMap\_hasChainBases}). - \texttt{exists\_dead\_systemMap}: the \texttt{a\textasciicircum{}θ ≤ µ} steps of one round, at the large level. - \texttt{exists\_small\_dead\_systemMap}: one round seen from the small object. It is placed in a large presentation over \texttt{H(β)}, its tuples are processed there, and \texttt{infra\_11\_7\_aligned} gives an aligned small system around the image. Coherence (Lemma 11.5) makes the old small object a subobject of the new one, and the common profile transfers the large names. - \texttt{exists\_killed\_system}: \texttt{θ⁺} rounds and their union at the small level. - \texttt{infra\_11\_7\_reversal}: the contradiction with the pigeonhole of \texttt{infra\_11\_7\_common\_profile}. - \texttt{infra\_11\_7\_reversal\_le}, \texttt{infra\_11\_7\_reversal\_on}: the same bound for all lists of cardinality at most \texttt{σ} and for arrows between two objects of a level, which is the reversal input of the first route of Proposition 5.8.

Here, as in the formalization of Theorem 3.11, each round uses its own large chain of at most \texttt{a\textasciicircum{}θ} stages, starting from a presentation over \texttt{H(β)}; categoricity at \texttt{µ} makes every large stage a copy of that presentation, and the small chain of \texttt{θ⁺} rounds is a chain of self-arrows of one object of level \texttt{a}. The unions are those of Lemma 11.5 (\texttt{Lemma115Union}, used directly on pointed systems: the chains consist of self-arrows of one object, so no object codes are needed). - "Orbit names" are the values of an arbitrary numbering (\texttt{SystemNaming.NumbersAt}); the final theorem uses \texttt{recordNaming}.

\textbf{Not covered here.} This file settles the reversal obligation of Proposition 11.7 only. The first-route construction of diagrams from reversal and the orbit bound (Proposition 5.8), saturation, naturality, exhaustion and chain unions over arbitrary linear orders remain separate obligations of \texttt{infra\_11\_7\_objects}.

\textbf{Hypotheses used.} Categoricity of \texttt{G\_L} at the two levels \texttt{a < µ} produced by the pigeonhole, Proposition 11.6 and Lemma 11.5 above their thresholds, and the cardinal facts \texttt{θ⁺ ≤ a}, \texttt{a\textasciicircum{}θ ≤ µ} of the pigeonhole. No closure property of the class of categorical levels is used, and neither profile recurrence nor reversal is assumed. Consequently the conclusion holds at every sufficiently large level at which \texttt{G\_L} is categorical, in particular on any unbounded class of eligible levels as in the statement of Proposition 11.7.

\textbf{Definition} (\texttt{SystemReversalAt}). \textbf{Reversal at a level, for one arity} (Proposition 5.8, first route, the source : "the relation of being sent to another list by an arrow is reversible on lists of cardinality at most σ"): every self-arrow of an object of the level is undone, on each \texttt{ι}-tuple, by a self-arrow.

\textbf{Theorem} (\texttt{SystemReversalAt.between}). At a categorical level, reversal of self-arrows gives reversal of every arrow between two objects of the level.

\textbf{Theorem} (\texttt{namedSystemArrow\_trans}). The named arrow relation is transitive: align the intermediate representatives by an isomorphism.

\textbf{Theorem} (\texttt{exists\_selfMap\_of\_namedSystemArrow}). A named arrow out of the name of a given tuple is realized by a self-arrow applied to that tuple.

\textbf{Theorem} (\texttt{exists\_asymmetric\_namedSystemArrow}). Failure of reversal gives an asymmetric named arrow ( the source : "two orbit names p, r with p → r and r ̸→ p").

\textbf{Theorem} (\texttt{PointedSystemMap.selfMul\_assoc}). Under the hypotheses displayed in its signature, \texttt{PointedSystemMap.compAt hc hM z (PointedSystemMap.compAt hc hM y x) = PointedSystemMap.compAt hc hM (PointedSystemMap.compAt hc hM z y) x}.

\textbf{Theorem} (\texttt{exists\_systemChain\_union}). \textbf{The union of a chain of self-arrows} (Lemma 11.5,  the source : "Both unions exist by Lemma 11.5"). A coherent chain of self-arrows of an object of level \texttt{µ}, of length of cardinality at most \texttt{µ}, has a union at level \texttt{µ} with a compatible covering cocone.

\textbf{Theorem} (\texttt{selfMap\_hasChainBases}). Coherent chains of self-arrows of an object of a categorical level continue through their unions ( the source : "Every large union therefore has size µ and is a copy of C\_µ by categoricity").

\textbf{Theorem} (\texttt{exists\_dead\_systemMap}). \textbf{One round at the large level} ( the source : "process their at most a\textasciicircum{}θ tuples in the large level. Whenever a tuple can still be sent to p, send it onward to r. From that point it cannot reach p"). One self-arrow of an object of level \texttt{µ} sends every tuple of a family of at most \texttt{µ} tuples to a tuple whose name cannot reach \texttt{p}.

\textbf{Structure} (\texttt{CommonProfile}). The output of \texttt{infra\_11\_7\_common\_profile} for two levels \texttt{a < µ}.

\textbf{Theorem} (\texttt{CommonProfile.exists\_aligned}). \textbf{Alignment of names} ( the source , Proposition 3.9). Inside a presentation over \texttt{H(β)} at level \texttt{µ}, at most \texttt{a} parameters lie in an aligned small system of level \texttt{a}, and the name of every \texttt{θ}-tuple of the small system equals the name of its image in the large one.

\textbf{Theorem} (\texttt{exists\_small\_dead\_systemMap}). \textbf{One round seen from the small object} ( the source ). An object of level \texttt{a} has a self-arrow sending every \texttt{θ}-tuple to a tuple whose name cannot reach \texttt{p} in the arrow relation of level \texttt{µ}.

\textbf{Theorem} (\texttt{exists\_killed\_system}). \textbf{The \texttt{θ⁺} rounds and their union} ( the source : "After θ⁺ rounds every θ-tuple of their union occurred at a proper round ... Alignment says that none of the tuples of the small union can reach p"). Some object of level \texttt{a} has no \texttt{θ}-tuple named \texttt{p}.

\textbf{Theorem} (\texttt{infra\_11\_7\_reversal}). \textbf{Eventual reversal at each fixed arity} ( the source , "This proves eventual reversal at each fixed arity"). For every arity \texttt{ι} there is a bound past which every level at which \texttt{G\_L} is categorical has the reversal property for \texttt{ι}-tuples: each self-arrow of an object of the level is undone on each \texttt{ι}-tuple by a self-arrow.

The class of categorical levels is not assumed closed in any way; if the failing categorical levels were unbounded, \texttt{infra\_11\_7\_common\_profile} would give two of them with a common profile, and \texttt{exists\_killed\_system} an object of the smaller level omitting an orbit name which categoricity realizes there.

\textbf{Theorem} (\texttt{infra\_11\_7\_reversal\_le}). \textbf{Eventual reversal on lists of cardinality at most \texttt{σ}}, the reversal input of the first route of Proposition 5.8 ( the source : "For each infinite σ, at all sufficiently large eligible levels, the relation of being sent to another list by an arrow is reversible on lists of cardinality at most σ";  the source : "the required arity-by-arity reversal ... were proved above"). One bound serves all index types of cardinality at most \texttt{σ}: a nonempty shorter tuple is padded by repetitions ( the source ), and the bound also serves arrows between two objects of the level.

\textbf{Theorem} (\texttt{infra\_11\_7\_reversal\_on}). Eventual reversal on a class of categorical levels, in the form of the hypotheses of Proposition 11.7 ( the source : "Suppose that G\_L is categorical at every level in an unbounded class of eligible levels"). Neither unboundedness nor any closure property of the class \texttt{T} is needed for this step.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_reversal.lean}{AEC/Section11/infra\_11\_7\_reversal.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Convert a pointed geometric isomorphism to a Definition 11.1 arrow}{Convert a pointed geometric isomorphism to a Definition 11.1 arrow}}\label{lean:AEC.Section11.infra_11_7_union_coded}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 428--433 --- proof of Proposition 11.7}
From that point it cannot reach
$p$.  Coherence makes the successive small copies a chain of
arrows.  After $\theta^+$ rounds every $\theta$-tuple of their union
occurred at a proper round.  Both unions exist by
Lemma~11.5: the small union has total size $a$, and
the large construction has total size $\mu$.
\end{sourcequote}

\textbf{Definition} (\texttt{GeometricArrow.toPointedMap}). Convert a pointed geometric isomorphism to a Definition 11.1 arrow.

\textbf{Theorem} (\texttt{GLPreScheme.exists\_coded\_union}). A chain with a coherent family of witnessing partitions has a coded union object.

The coherence of the witnessing partitions is explicit: \texttt{PointedSystemMap} only asserts that some witnessing partition extends for each arrow, and does not provide a globally compatible choice by itself.

\textbf{Theorem} (\texttt{GLPreScheme.chain\_union\_of\_cover}). The chain-union clause under its total-cardinality hypothesis: a bounded set of representatives at every vertex, rather than a bound on the number of chain stages.

\textbf{Theorem} (\texttt{GLPreScheme.chain\_union\_arrows\_of\_cover}). The chain-union construction with the system-arrow interface used by Definition 5.2. This is stated for well-founded index orders; the package clause itself has no such restriction.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_union_coded.lean}{AEC/Section11/infra\_11\_7\_union\_coded.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Proposition 11.7, chain unions over arbitrary linear orders}{Proposition 11.7, chain unions over arbitrary linear orders}}\label{lean:AEC.Section11.infra_11_7_union_linear}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_7_union_coded} (sections/11-geometric-systems.tex, lines 428--433).}\par\smallskip

\texttt{GLPreScheme.chain\_union\_arrows\_of\_cover} builds the coded union of a chain indexed by a well-founded linear order. Definition 5.2(1) indexes its chains by an arbitrary nonempty linear order, so this file removes the well-foundedness hypothesis.

Every linear order has a cofinal subset on which the order is well-founded (\texttt{exists\_cofinal\_wellFoundedLT}). The chain is restricted to that subset, the well-founded construction is applied there, and the inclusions of the remaining stages are obtained by first mapping up into the cofinal subchain. No hypothesis is added to the chain-union clause.

\textbf{Theorem} (\texttt{exists\_cofinal\_wellFoundedLT}). Every linear order has a cofinal subset on which the order is well-founded.

Fix a well-ordering \texttt{r} of the underlying type and keep the points lying strictly above all of their \texttt{r}-predecessors. On such points \texttt{<} implies \texttt{r}, and the \texttt{r}-least point above a given \texttt{i} is one of them.

\textbf{Theorem} (\texttt{GLPreScheme.chain\_union\_arrows\_linear}). The chain-union construction with the system-arrow interface used by Definition 5.2, for a chain indexed by an arbitrary nonempty linear order.

The chain is restricted to a cofinal well-founded subchain \texttt{J}, where \texttt{GLPreScheme.chain\_union\_arrows\_of\_cover} applies. The representative cover is pushed into the subchain, and the inclusion of a stage \texttt{i} is the chain map into a chosen stage \texttt{up i} of \texttt{J} followed by the inclusion of that stage.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_union_linear.lean}{AEC/Section11/infra\_11\_7\_union\_linear.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 433--436 --- proof of Proposition 11.7}
Alignment says that
none of the tuples of the small union can reach $p$.  Categoricity
of that union at $a$ says that its orbit $p$ is realized, a
contradiction.  This proves eventual reversal at each fixed arity.
\end{sourcequote}

\subsubsection{\texorpdfstring{A dense endpoint-free order of size at least \texttt{ν} has, around any set of size at most \texttt{ν}, a dense …}{A dense endpoint-free order of size at least nu has, around any set of size at most nu, a dense ...}}\label{lean:AEC.Section11.infra_11_7_downward_order}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 438--442 --- proof of Proposition 11.7}
Mixed L\"owenheim--Skolem closure also has the required form.
In a presentation, close the supports of a prescribed small set
under finitely many intermediate and exterior positions in every
tile and buffer, repeat countably many times, and pad each order
to the chosen smaller eligible size.
\end{sourcequote}

\texttt{exists\_dense\_suborder} is the closure in one dense endpoint-free order: pad the prescribed set to size \texttt{ν}, then close \texttt{ω} times under one chosen intermediate point for each pair and one chosen exterior point on each side. \texttt{TiledOrders.exists\_small\_embedding} applies it in every tile and buffer; the initial order is not changed (\texttt{TiledOrders.Embedding} is the identity on it).

\textbf{Theorem} (\texttt{exists\_dense\_suborder}). A dense endpoint-free order of size at least \texttt{ν} has, around any set of size at most \texttt{ν}, a dense endpoint-free suborder of size exactly \texttt{ν}.

\textbf{Theorem} (\texttt{exists\_small\_embedding}). \textbf{Small tiled suborders} ( the source ). Tiled orders at \texttt{μ} have, around any \texttt{ν} prescribed positions, tiled suborders at \texttt{ν ≤ μ}: every tile and buffer is replaced by a dense endpoint-free suborder of size \texttt{ν}, and the initial order is retained in full.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_downward_order.lean}{AEC/Section11/infra\_11\_7\_downward\_order.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A small presentation inside a presentation\textasteriskcentered{}\textasteriskcentered{} ( the source )}{A small presentation inside a presentation ( the source )}}\label{lean:AEC.Section11.infra_11_7_downward}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 442--447 --- proof of Proposition 11.7}
The resulting dense
endpoint-free suborders give a small presentation containing the
set.  The initial pointed order is retained in full.  Its inclusion
is an arrow by Proposition~11.6.  Transport through a
presentation of an arbitrary large object gives mixed containment;
coherence supplies comparisons between such subobjects.
\end{sourcequote}

\textbf{Organisation.} - \texttt{exists\_dense\_suborder}, \texttt{TiledOrders.exists\_small\_embedding} (\texttt{infra\_11\_7\_downward\_order.lean}): the closure and padding in every tile and buffer. - \texttt{infra\_11\_7\_downward\_presentation}: "The resulting dense endpoint-free suborders give a small presentation containing the set ... Its inclusion is an arrow by Proposition 11.6." No categoricity is used. - \texttt{infra\_11\_7\_downward\_system}: "Transport through a presentation of an arbitrary large object gives mixed containment", for pointed uniform systems. Categoricity is used at the large level only, to identify the object with a presentation ( the source ). - \texttt{GLPreScheme.mixed\_downward}: the clause \texttt{HasMixedDownward.downward} of Definition 5.2(2) for the objects and permitted arrows of the pre-scheme. The small presentation is realized by an object code through \texttt{GLPreScheme.realize}. - \texttt{GLPreScheme.reversal\_on}: \texttt{infra\_11\_7\_reversal\_on} for objects and permitted arrows of the pre-scheme, the reversal input of the first route of Proposition 5.8.

\texttt{exists\_dense\_suborder} pads the prescribed set to size \texttt{ν} first and then closes \texttt{ω} times, which gives the same suborder property. - "coherence supplies comparisons between such subobjects" is not part of the downward clause of Definition 5.2. It is \texttt{GLPreScheme.comparison} and \texttt{GLPreScheme.common\_section} in \texttt{infra\_11\_7\_downward\_common.lean}, from \texttt{GLPreScheme.coherent} (Lemma 11.5). - The threshold \texttt{b} is the one of Proposition 11.6 and Lemma 11.5 (\texttt{TiledFacts}); the levels of a pre-scheme are only known to be infinite, so it cannot be dropped. Both levels are above it since \texttt{b ≤ ν ≤ μ}. - No hypothesis beyond categoricity on a class containing the levels of the pre-scheme is used; no closure property of the levels is needed for this clause.

\textbf{Theorem} (\texttt{infra\_11\_7\_downward\_presentation}). \textbf{A small presentation inside a presentation} ( the source ). Given \texttt{ν} elements of a system presented over tiled orders at \texttt{μ ≥ ν}, there are tiled suborders at \texttt{ν} whose presentation maps into the given one by the arrow of Proposition 11.6(2), and whose image contains the given elements.

\textbf{Theorem} (\texttt{infra\_11\_7\_downward\_system}). \textbf{Mixed containment for pointed systems} ( the source : "Transport through a presentation of an arbitrary large object gives mixed containment"). At a categorical level \texttt{μ}, any \texttt{ν} elements of a pointed uniform system lie in the image of an arrow of \texttt{G\_L} from a tiled presentation at \texttt{ν}, for \texttt{b ≤ ν ≤ μ}.

\textbf{Theorem} (\texttt{GLPreScheme.mixed\_downward}). \textbf{Mixed downward closure} (Definition 5.2(2), \texttt{HasMixedDownward.downward}; Proposition 11.7,  the source ). Above one threshold, at most \texttt{ν} occurrences in an object of level \texttt{μ} lie in the image of a permitted arrow from an object of level \texttt{ν ≤ μ}.

\textbf{Theorem} (\texttt{GLPreScheme.reversal\_on}). \textbf{Eventual reversal for the pre-scheme} (Proposition 5.8, first route, the source : "at all sufficiently large eligible levels, the relation of being sent to another list by an arrow is reversible on lists of cardinality at most σ"; the source , \texttt{124}). Above one threshold depending on \texttt{σ}, every permitted arrow between two objects of a level is undone on every list of at most \texttt{σ} occurrences by a permitted arrow back. This is \texttt{infra\_11\_7\_reversal\_on} read through \texttt{GLPreScheme.permitted}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_downward.lean}{AEC/Section11/infra\_11\_7\_downward.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The scheme \texttt{G\_L} of Proposition 11.7, before Claim 11.10}{The scheme G\_L of Proposition 11.7, before Claim 11.10}}\label{lean:AEC.Section11.GLSchemeBase}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 449--456 --- proof of Proposition 11.7}
We now apply the first route of
Proposition~5.8.  Its structural
hypothesis is Lemma~11.5; its presentation and mixed
downward-closure hypotheses are Proposition~11.6 and
the preceding paragraph.  Categoricity is the input assumption,
and the required arity-by-arity reversal and uniform orbit bounds
were proved above.  Thus the proposition applies to the actual
system arrows, including their relative-basis condition.
\end{sourcequote}

\texttt{GLSchemeBase} is the output of Proposition 11.7 read as data: the scheme's own faces present its objects as pointed geometric systems uniform at their level, every such system is isomorphic to the face of an object, and the permitted arrows are the arrows of Definition 11.1. \texttt{GLSchemeData} (Claim1111.lean) extends it by Claim 11.10 at its levels. Claim 11.10's positive-axis case is proved on \texttt{GLSchemeBase}, so it does not presuppose itself.

\textbf{Structure} (\texttt{GLSchemeBase}). \textasteriskcentered{}\textasteriskcentered{}The scheme \texttt{G\_L the source PointedSystemMap the source proposition\_11\_7}), and every pointed system uniform at an eligible level is isomorphic to the face of an object .

\textbf{Definition} (\texttt{G}). The pointed geometric system of an object.

\textbf{Definition} (\texttt{F}). Its face.

\textbf{Definition} (\texttt{P}). Its pointing.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/GLSchemeBase.lean}{AEC/Section11/GLSchemeBase.lean}}\par\smallskip

\subsubsection{\texorpdfstring{7 assemble package}{7 assemble package}}\label{lean:AEC.Section11.infra_11_7_assemble_package}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.GLSchemeBase} (sections/11-geometric-systems.tex, lines 449--456).}\par\smallskip

\texttt{infra\_11\_7\_package} has the statement of \texttt{infra\_11\_7\_objects}. By the assumed categoricity, every object at an input level is isomorphic to its presentation": \texttt{GLPreScheme.exists\_termPresentations}. 3. The scheme is \texttt{RouteScheme.Receiving.scheme}, with diagrams, homogeneity, the count bound, saturation (\texttt{scheme\_saturated}) and naturality (\texttt{TermPresentations.scheme\_presentations}). 6. "It remains to check the additional exhaustion condition": \texttt{scheme\_exhaustion}, with the finite criterion of Lemma 11.4 in \texttt{GLPreScheme.permitted\_of\_local}. 7. The output class is an eligible subclass of the input class (Convention 5.3: tail, countable cofinality, closure under a bound).

The faces are those of the pre-scheme: the object \texttt{X} is read as the pointed system \texttt{P.face X}, with the identity identification of vertices, so \texttt{permitted} is literally "there is an arrow of \texttt{G\_L} with these vertex maps".

\textbf{Theorem} (\texttt{infra\_11\_7\_package}). Under the hypotheses displayed in its signature, \texttt{∃ W : WorkingScheme K (glShape n), IsWorkingPackage W ∧ EligibleSubclass T W.eligible ∧ (∀ μ (hμ : μ ∈ W.eligible), Nonempty (W.Object μ hμ)) ∧ ∃ face : ∀ μ (hμ : μ ∈ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_assemble_package.lean}{AEC/Section11/infra\_11\_7\_assemble\_package.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The members of an eligible subclass that are strictly closed under a cardinal function form an eligible …}{The members of an eligible subclass that are strictly closed under a cardinal function form an eligible ...}}\label{lean:AEC.Section11.infra_11_7_assemble_route}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.GLSchemeBase} (sections/11-geometric-systems.tex, lines 449--456).}\par\smallskip

\textbf{Organisation.} - \texttt{GLPreScheme.orbit\_bound}: the uniform orbit bound (\texttt{infra\_11\_7\_orbit\_bound}, stated for the automorphism orbits of one system) for families of lists in the objects of a level of the pre-scheme: categoricity moves all the lists into one object. - \texttt{GLPreScheme.routeScheme}: the pre-scheme above a threshold \texttt{b} as a \texttt{RouteScheme}. The clauses that hold above thresholds or need the standing hypotheses (categoricity, mixed downward closure, reversal, the orbit bound, the finite character of arrows) are arguments; they are supplied in \texttt{infra\_11\_7\_assemble\_package}. - \texttt{EligibleSubclass.strictlyClosedUnder}: Convention 5.3 ( the source ), "For a fixed definable bound function, choose successive members of T beyond all its values on the ordinals below the previous member, and take their countable supremum. This gives arbitrarily large members of T strictly closed under that bound. The intersection with the bound-closure class is still closed under strictly increasing countable suprema."

\textbf{Theorem} (\texttt{EligibleSubclass.strictlyClosedUnder}). The members of an eligible subclass that are strictly closed under a cardinal function form an eligible subclass.

\textbf{Theorem} (\texttt{GLPreScheme.orbit\_bound}). \textbf{The uniform orbit bound for the pre-scheme} ( the source : "Hence the system orbits at that arity have a uniform set bound."). At each arity and at all sufficiently large levels, a family of lists in objects of the level, no one of which is carried to another by a permitted arrow, has at most \texttt{B} members, with \texttt{B} independent of the level.

\textbf{Definition} (\texttt{GLPreScheme.routeScheme}). \textbf{The geometric pre-scheme as an input of the first route} ( the source ), at its levels above a threshold \texttt{b}. The structural clauses are those of the pre-scheme (Lemma 11.5). Categoricity, mixed downward closure (above \texttt{b}), reversal, the orbit bound and the finite character of the arrow condition (above \texttt{b}) are the remaining arguments.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_assemble_route.lean}{AEC/Section11/infra\_11\_7\_assemble\_route.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Proposition 11.6 supplies term presentations and mixed presentation arrows before categoricity}{Proposition 11.6 supplies term presentations and mixed presentation arrows before categoricity}}\label{lean:AEC.Section11.infra_11_7_objects}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.GLSchemeBase} (sections/11-geometric-systems.tex, lines 449--456).}\par\smallskip

- arrows: On an unbounded further class of sufficiently closed levels, it satisfies the full working package of Definition 5.2, with its actual system isomorphisms and its arrows from Definition 11.1. (The face \texttt{face X} is the scheme's own presentation of \texttt{X} as a pointed geometric system; permitted arrows are the pointed geometric arrows read through these faces.)

Term presentations and "every object ... is isomorphic to its presentation": \texttt{GLPreScheme.exists\_termPresentations} (\texttt{infra\_11\_7\_template*.lean}). 3. Orbit bound and reversal ( the source –\texttt{120}): \texttt{infra\_11\_7\_orbit\_bound}, \texttt{infra\_11\_7\_reversal\_on}, read for the pre-scheme by \texttt{GLPreScheme.orbit\_bound} (\texttt{infra\_11\_7\_assemble\_route.lean}) and \texttt{GLPreScheme.reversal\_on}. 4. The Lean \texttt{proposition\_5\_8} is only a residual, so the first route is formalized here, for an abstract input \texttt{RouteScheme} (objects, arrows, categoricity, mixed downward closure, reversal, orbit bound, finite character of the arrow condition): - \texttt{infra\_11\_7\_diagrams.lean}: the level-\texttt{κ} comparison \texttt{RouteScheme.Cmp} (a list lies in a level-\texttt{κ} subobject; two choices lie in a third; reversal makes it symmetric); - \texttt{infra\_11\_7\_diagrams\_stab.lean}: stabilization of the comparisons by the \texttt{b⁺}-chain of strict refinements (\texttt{RouteScheme.Jump.false}, \texttt{exists\_stab}), and the monotone bound \texttt{Theta}; - \texttt{infra\_11\_7\_diagrams\_iso.lean}: the stabilized comparison \texttt{SCmp} and homogeneity at a receiving level of countable cofinality by countable alternating matching (\texttt{exists\_iso\_of\_match}); - \texttt{infra\_11\_7\_diagrams\_scheme.lean}: receiving levels, \texttt{Receiving.DEq}, the \texttt{WorkingScheme} \texttt{Receiving.scheme} with all diagram fields, including \texttt{diagram\_iso} and \texttt{diagram\_count\_bound}; - \texttt{infra\_11\_7\_saturation.lean}: \texttt{IsSaturated}; - \texttt{infra\_11\_7\_natural.lean}: \texttt{HasTermPresentations}, with naturality from \texttt{TermPresentations.natural\_of\_preserved} (order amalgamation). 6. Exhaustion ( the source ): \texttt{infra\_11\_7\_exhaustion.lean}. \texttt{Receiving.scheme\_exhaustion} handles each finite tuple at a stage containing it, where the diagram match is realized by a system isomorphism; \texttt{GLPreScheme.permitted\_of\_local} is the finite relative-independence criterion of Lemma 11.4 (\texttt{infra\_11\_4\_extend\_of\_preserves}). 7. The output class: the levels \texttt{μ ≥ b} of the pre-scheme of countable cofinality with \texttt{upLevel σ < μ} for all \texttt{σ < μ}, where \texttt{upLevel σ} is an input level above the stabilization bound \texttt{Theta σ} ( the source  "Choose receiving levels which remain eligible, are strictly closed under the resulting arity bounds, and have sufficiently large smaller input levels below them for every bounded request"). It is an eligible subclass of \texttt{T} by \texttt{EligibleSubclass.tail}, \texttt{.countableCofinality} and \texttt{.strictlyClosedUnder} (Convention 5.3).

Definition 5.2(3) speaks of bounded lists and of witnesses at larger levels only. The realization in the saturation clause is found in the given object (\texttt{Z = X}). - "The union is a bijection preserving and reflecting every atomic formula, hence an isomorphism of systems" ( the source ): that the union is an arrow of \texttt{G\_L} is proved by the finite criterion of Lemma 11.4 (\texttt{GLPreScheme.permitted\_of\_local}), using that arrows preserve and reflect relative independence; the same statement gives exhaustion. - Structural isomorphisms of the scheme are the arrows of \texttt{G\_L} that are bijective at every vertex ("its actual system isomorphisms").

Strong-limit closure of the receiving levels is not needed by this proof and is not imposed.

\textbf{Theorem} (\texttt{infra\_11\_7\_objects}). Under the hypotheses displayed in its signature, \texttt{∃ W : WorkingScheme K (glShape n), IsWorkingPackage W ∧ EligibleSubclass T W.eligible ∧ (∀ μ (hμ : μ ∈ W.eligible), Nonempty (W.Object μ hμ)) ∧ ∃ face : ∀ μ (hμ : μ ∈ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_objects.lean}{AEC/Section11/infra\_11\_7\_objects.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 458--461 --- proof of Proposition 11.7}
In particular, the canonical comparison at a smaller input level
is computed in a small geometric subobject.  Two such sections
are contained in a common small section by mixed downward closure,
and coherence gives its arrows, so the comparison is well defined.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 462--466 --- proof of Proposition 11.7}
The projections between comparisons at two input levels are onto
because the smaller system is a tiled presentation and extends by
the mixed order arrows of Proposition~11.6.  The bounded
palette therefore stabilizes, exactly as in the first route of
Proposition~5.8.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 468--474 --- proof of Proposition 11.7}
Choose receiving levels which remain eligible, are strictly closed
under the resulting arity bounds, and have sufficiently large
smaller input levels below them for every bounded request.
These are the closure refinements described in
Section~5.2, supplied simultaneously in
Theorem~13.5; closure under the next input
level is not being used to infer eligibility by itself.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 474--480 --- proof of Proposition 11.7}
At such a
level, countable alternating matching in smaller input-level
sections gives actual system isomorphisms on equal bounded
diagrams, and realizes possible bounded joint diagrams over their
given subtuples.  Thus diagrams, homogeneity, and saturation have
the system interpretation required here, rather than merely their
componentwise $\K$ interpretation.
\end{sourcequote}

\subsubsection{\texorpdfstring{Order amalgamation\textasteriskcentered{}\textasteriskcentered{} ( the source )}{Order amalgamation ( the source )}}\label{lean:AEC.Section11.infra_11_7_template_arrows}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 480--482 --- proof of Proposition 11.7}
Order embeddings and order
amalgamation make the diagrams natural on term tuples, so
Proposition~5.9 also applies.
\end{sourcequote}

- clause: Definition 5.2(3) ( the source ): "On term lists diagrams are natural: they depend only on labels and the order and equality pattern of all positions used, including in comparisons between eligible levels."

Consequences of the fields of \texttt{GLPreScheme.TermPresentations} alone (no further property of the tiled template is used):

\texttt{TermPresentations.arrow\_realize}, \texttt{exists\_arrow\_realize}: the substitution arrow of an order embedding \texttt{f : I ↪o J} sends the term \texttt{label(p)} of \texttt{pres I} to the term \texttt{label(f ∘ p)} of \texttt{pres J}. \textasteriskcentered{} \texttt{TermPresentations.exists\_iso\_arrow}: an order isomorphism induces a structural isomorphism of the presentations, acting on terms in the same way. \textasteriskcentered{} \texttt{TermPresentations.arrow\_unique}, \texttt{arrow\_refl}, \texttt{arrow\_comp}: substitution arrows are determined by the order embedding, and are functorial. \textasteriskcentered{} \texttt{TermPresentations.exists\_amalgam\_square}: order amalgamation of two embeddings \texttt{X ↪o I}, \texttt{X ↪o J} of well-orders yields a commuting square of permitted substitution arrows. \textasteriskcentered{} \texttt{TermPresentations.exists\_amalgam\_arrows}: for well-orders \texttt{I}, \texttt{J} of eligible sizes \texttt{μ}, \texttt{ν} and an order embedding \texttt{ρ} of a set \texttt{U ⊆ I} into \texttt{J}, there are a well-order \texttt{Lw} of size \texttt{max μ ν} and permitted arrows \texttt{pres I → pres Lw ← pres J} that send a term on positions in \texttt{U} and its \texttt{ρ}-substitute to the same element. \textasteriskcentered{} \texttt{TermPresentations.natural\_of\_preserved}: the naturality clause of \texttt{TermPresentationData}, for any relation between lists of occurrences that is symmetric, transitive and preserved by permitted arrows on lists bounded at both levels.

This was checked against a scheme of that form (not kept in the repository, since the diagram fields of that scheme are Stage B8). The class \texttt{El} needs no closure property: \texttt{max μ ν} is \texttt{μ} or \texttt{ν}.

\textbf{Theorem} (\texttt{exists\_amalgam\_arrows}). \textbf{Order amalgamation} ( the source ). For well-orders \texttt{I}, \texttt{J} of eligible sizes \texttt{μ}, \texttt{ν} and an order embedding \texttt{ρ} of a set \texttt{U} of positions of \texttt{I} into \texttt{J}, there are a well-order \texttt{Lw} of size \texttt{κ = max μ ν}, order embeddings \texttt{F : I ↪o Lw}, \texttt{H : J ↪o Lw} agreeing through \texttt{ρ}, and their permitted substitution arrows \texttt{pres I → pres Lw ← pres J}, which send a term on positions in \texttt{U} and its \texttt{ρ}-substitute to the same element of \texttt{pres Lw}.

\textbf{Theorem} (\texttt{natural\_of\_preserved}). \textbf{Naturality of term lists} (Definition 5.2(3);  the source  "Order embeddings and order amalgamation make the diagrams natural on term tuples"). Let \texttt{DEq} be a relation between lists of occurrences in objects of the levels of a class \texttt{El} of eligible levels \texttt{≥ b}, which is symmetric, transitive, and preserved by permitted arrows on lists bounded at both levels (\texttt{WorkingScheme.diagram\_symm}, \texttt{diagram\_trans}, \texttt{diagram\_preserved}). Then a term list on \texttt{I} and the same labels on positions moved by an order embedding \texttt{ρ} of a set \texttt{U ⊇} all positions used into \texttt{J} are \texttt{DEq}-related: this is the \texttt{natural} field of \texttt{TermPresentationData}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_template_arrows.lean}{AEC/Section11/infra\_11\_7\_template\_arrows.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The exhaustion criterion\textasteriskcentered{}\textasteriskcentered{} (Definition 5.2(4)) for the scheme of the first route}{The exhaustion criterion (Definition 5.2(4)) for the scheme of the first route}}\label{lean:AEC.Section11.infra_11_7_exhaustion}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 484--490 --- proof of Proposition 11.7}
It remains to check the additional exhaustion condition, which
Proposition~5.8 explicitly leaves as a
separate obligation.  A finite tuple independent modulo the
proper lower vertices stays so when its target diagram agrees with
a tuple placed along an actual presentation arrow: the comparison
is realized by a system isomorphism, and such an isomorphism
preserves relative independence.
\end{sourcequote}

\textbf{Organisation.} - \texttt{RouteScheme.Receiving.scheme\_exhaustion}: the clause \texttt{SatisfiesExhaustion} for the scheme of the first route, from the finite character of the arrow condition (\texttt{RouteScheme.loc}). "Every tuple in an exhaustive sequence is handled at a stage containing it": a finite set of occurrences lies in one stage, whose diagram match "is realized by a system isomorphism" (homogeneity, \texttt{Receiving.DEq\_iff\_iso}). - \texttt{GLPreScheme.permitted\_of\_local}: the finite character of the arrow condition of \texttt{G\_L}. A system embedding which on every finite set is implemented by arrows through subobjects preserves the copies of \texttt{M₀} and relative independence of finite tuples, so it is an arrow by the finite criterion of Lemma 11.4 (\texttt{infra\_11\_4\_extend\_of\_preserves}). Arrows preserve relative independence (\texttt{PointedSystemMap.preservesRelIndep}) and reflect it (\texttt{PointedSystemEmb.indepOver\_reflect}).

\textbf{Theorem} (\texttt{scheme\_exhaustion}). \textbf{The exhaustion criterion} (Definition 5.2(4)) for the scheme of the first route.

\textbf{Theorem} (\texttt{GLPreScheme.permitted\_of\_local}). \textbf{Finite character of the arrows of \texttt{G\_L}} (Lemma 11.4, finite relative-independence criterion;  the source ). A system embedding between two objects which, on every finite set of occurrences, is implemented by arrows through subobjects \texttt{X' → X}, \texttt{X' → Y'}, \texttt{Y' → Y} is an arrow.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_7_exhaustion.lean}{AEC/Section11/infra\_11\_7\_exhaustion.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 490--495 --- proof of Proposition 11.7}
Every tuple in an exhaustive
sequence is handled at a stage containing it.  The finite
relative-independence criterion in Lemma~11.4
then supplies the additional arrow condition.  Componentwise
strongness is the conclusion of the same proposition's exhaustion
argument.  This completes the working-package verification.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 497--502 --- proof of Proposition 11.7}
All refinements used here are the bounds for the original reversal,
alignment, diagram stabilization, and saturation arguments, applied
to finitely many orders and the fixed initial data.  None introduces
an amalgamation assumption on the original AEC; the amalgamation
used below is the conclusion of the working package and
Theorem~6.6.
\end{sourcequote}

\subsection{\texorpdfstring{Fresh coordinates and the two induction assertions}{Fresh coordinates and the two induction assertions}}\label{sub:11.4}

\subsubsection{\texorpdfstring{The complementary piece \texttt{C\_s\textasciicircum{}Y} of \texttt{f : X → Y} at an active label \texttt{s} (Proposition 11.6(4))}{The complementary piece C\_s\textasciicircum{}Y of f : X Y at an active label s (Proposition 11.6(4))}}\label{lean:AEC.Section11.GLComplementaryRank}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 507--514}
Fix pieces $(H_s^X:s\in L)$ in a system $X$.
For an arrow $X\to Y$, extend them to pieces
\[
 H_s^Y=H_s^X\mathbin{\dot\cup}C_s^Y.
\]
The sets $C_s^Y$ are its \emph{complementary pieces}.  Their sizes
may be any cardinals at most $\mu$, including zero, even though all
the total pieces have size $\mu$.
\end{sourcequote}

Complementary pieces and complementary rank of an arrow of geometric systems.

- note: a \texttt{GeometricArrow} carries chosen pieces into chosen pieces (\texttt{extends\_piece}), so the complementary piece at \texttt{s} is \texttt{H\_s\textasciicircum{}Y ∖ f(H\_s\textasciicircum{}X)}; pieces are independent (\texttt{IsPointed.piece\_indep}), so its size is the rank gained at \texttt{s}.

\textbf{Definition} (\texttt{GeometricArrow.complementaryPiece}). The complementary piece \texttt{C\_s\textasciicircum{}Y} of \texttt{f : X → Y} at an active label \texttt{s} (Proposition 11.6(4)).

\textbf{Definition} (\texttt{GeometricArrow.complementaryRank}). The complementary rank of \texttt{f} at \texttt{s}: the size of its complementary piece.

\textbf{Definition} (\texttt{GeometricArrow.RootRich}). The root of \texttt{Y} has complementary rank \texttt{μ} over \texttt{X\_∅} .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/GLComplementaryRank.lean}{AEC/Section11/GLComplementaryRank.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Definition 11.8, as stated: freshness for \emph{some} extension of the pieces}{Definition 11.8, as stated: freshness for some extension of the pieces}}\label{lean:AEC.Section11.JointFreshSome}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 518--528 --- Definition 11.8}
\textbf{Definition 11.8} (Joint freshness).\enspace A list of coordinates in an extension $Y$ of $X$, with individual
active labels, is jointly fresh over $X$ if it is a sublist of the
complementary pieces for some such extension of the pieces of $X$.
At a single label $s$, the corresponding condition is independence
over
\[
 \cl\bigl(P(X_s)\cup D_s(Y)\bigr).
\]
For several labels these relative conditions assemble into joint
freshness by Lemma~11.4.  Coordinates are
regarded as occurrences in their designated vertex sorts.
\end{sourcequote}

: "A list of coordinates in an extension Y of X, with individual active labels, is jointly fresh over X if it is a sublist of the complementary pieces for some such extension of the pieces of X. At a single label s, the corresponding condition is independence over cl(P(X\_s) ∪ D\_s(Y))."; : "The basis partition witnesses the definition; it is not named in the system structure."

\texttt{JointlyFreshIndexed} reads the complementary pieces against the \emph{named} pieces of \texttt{Y}, one particular extension.

\textbf{Definition} (\texttt{JointlyFreshSome}). : the coordinates lie in the complementary pieces of \emph{some} witnessing partition of \texttt{Y} extending the image of the pieces of \texttt{X}, each listed once.

\textbf{Theorem} (\texttt{JointlyFreshIndexed.some}). Freshness against the named pieces of a pointed system is freshness for some extension.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/JointFreshSome.lean}{AEC/Section11/JointFreshSome.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A coordinate in a designated vertex}{A coordinate in a designated vertex}}\label{lean:AEC.Section11.JointFreshness}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.JointFreshSome} (sections/11-geometric-systems.tex, lines 518--528).}\par\smallskip

\textbf{Structure} (\texttt{Coordinate}). A coordinate in a designated vertex.

\textbf{Definition} (\texttt{JointlyFresh}). A list of coordinates is jointly fresh over \texttt{X} when it is a sublist of the complementary pieces of some extension of the pieces of \texttt{X}. The sets \texttt{C\_s} are those complementary pieces.

\textbf{Definition} (\texttt{castCarrier}). Transport an element along an equality of vertex labels.

\textbf{Definition} (\texttt{JointlyFreshIndexed}). for an index of any cardinality. A \texttt{List} is finite, while a bounded fresh list in the claims may have any size below the level. The entries lie in the complementary pieces of some extension of the pieces of \texttt{X the source (a, a)} and a distinct pair \texttt{(c, d)} would both be fresh, and Claim 11.10 would be false (no injective amalgam identifies them).

\textbf{Definition} (\texttt{EnumeratesComplements}). The indexed coordinates are exactly the complementary pieces of \texttt{X → Y}, each listed once.

\textbf{Definition} (\texttt{FactorsThrough}). \texttt{X → Y} factors as \texttt{X → U → Y}.

\textbf{Definition} (\texttt{CoordinatesInImage}). Each entry of \texttt{d} lies in the image of \texttt{U → Y}.

\textbf{Definition} (\texttt{IsPieceExtension}). \texttt{extra} is a complementary-piece partition of the active pieces of \texttt{Y} over \texttt{X}.

\textbf{Definition} (\texttt{complementTotal}). The total number of elements in the complementary pieces.

\textbf{Definition} (\texttt{SameGeometricType}). Two finite labeled tuples have the same type over \texttt{X} when a pair of arrows into a common system identifies them and commutes with the inclusions of \texttt{X}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/JointFreshness.lean}{AEC/Section11/JointFreshness.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 531--537}
Freshness is preserved by arrows of extensions.  Indeed every
failure or success of finite independence over the displayed flat
is determined by finite rank calculations using parameters from
$P(X_s)$ and the lower span.  The observation following
Lemma~11.5 preserves those calculations.  This also
shows that freshness is an invariant of the type over $X$ once the
working package is available.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 541--542 --- Theorem 11.9}
\textbf{Theorem 11.9} (Classification with prescribed basis maps).\enspace For each finite admissible shape $L$, at all sufficiently closed
uniform levels $\mu$, the following assertions hold.
\end{sourcequote}

\subsubsection{\texorpdfstring{Small codes for the objects of \texttt{G\_L}}{Small codes for the objects of G\_L}}\label{lean:AEC.Section11.GLObjectCode}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 544--548 --- Theorem 11.9}
(1)\enspace If $X,Y\in\mathcal G_L$, an isomorphism
$e_\varnothing:X_\varnothing\simeq Y_\varnothing$ and arbitrary
bijections between the chosen nonroot pieces of $X$ and $Y$ extend
to a system isomorphism $X\simeq Y$.
In particular $\mathcal G_L$ is categorical at these levels.
\end{sourcequote}

Proposition 11.7, proof ( the source ): categoricity makes every object isomorphic to a tiled presentation. Transport it to a fixed categorical representative to obtain a small type of codes that also remembers the chosen pieces. No diagram or working-package hypothesis is used here.

\textbf{Definition} (\texttt{seeds}). An auxiliary construction, as displayed in the listing.

\textbf{Theorem} (\texttt{imageWitnessEmb}). Unlike \texttt{GeometricArrow.witnessing\_image}, this does not assume preservation of named pieces: the categorical isomorphism is only a \texttt{PointedSystemMap}.

\textbf{Theorem} (\texttt{imageWitness}). Under the hypotheses displayed in its signature, \texttt{Y.IsWitnessingPartition (fun s hs => f.onVertex s '' R s hs)}.

\textbf{Definition} (\texttt{Code}). A construction producing a term of \texttt{Type u}.

\textbf{Theorem} (\texttt{realize}). Under the hypotheses displayed in its signature, \texttt{∃ (c : Code Y) (φ : GeometricArrow K X (Y.repiece c.val)), (Y.repiece c.val).UniformAt μ ∧ φ.IsPointed PX (PY.repiece c.val c.property) ∧ (∀ t, Function.Bijective …}.

\textbf{Theorem} (\texttt{exists\_objects}). Under the hypotheses displayed in its signature, \texttt{∃ μ₀ : Cardinal.\{u\}, ∀ μ, μ₀ ≤ μ → ℵ₀ ≤ μ → GLCategoricalAt D n L μ → ∃ (Obj : Type u) (face : Obj → GeometricSystem K n L) (point : ∀ i, (face i).IsPointed D), Nonempty …}.

\textbf{Theorem} (\texttt{PointedSystemMap.exists\_inverse}). Inverting a categorical system isomorphism does not require the named pieces to match.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/GLObjectCode.lean}{AEC/Section11/GLObjectCode.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The root isomorphism behind "In particular G\_L is categorical": two pointed systems uniform at an eligible …}{The root isomorphism behind "In particular G\_L is categorical": two pointed systems uniform at an eligible ...}}\label{lean:AEC.Section11.infra_11_9_sc_root_iso}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.GLObjectCode} (sections/11-geometric-systems.tex, lines 544--548).}\par\smallskip

This module establishes the following: the root isomorphism behind "In particular G\_L is categorical": two pointed systems uniform at an eligible level have root models isomorphic over the indicated copy of M\_0.

\textbf{Theorem} (\texttt{infra\_11\_9\_sc\_root\_iso}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ∀ (X Y : GeometricSystem K n L) (PX : X.IsPointed D) (PY : Y.IsPointed D), X.UniformAt μ → Y.UniformAt μ → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_9_sc_root_iso.lean}{AEC/Section11/infra\_11\_9\_sc\_root\_iso.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Theorem 11.9: the two assertions at one level}{Theorem 11.9: the two assertions at one level}}\label{lean:AEC.Section11.Theorem119}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 549--555 --- Theorem 11.9}
(2)\enspace Suppose $X\to Y$ and $X\to Z$ are arrows in
$\mathcal G_L$.  Choose pieces of $X$, extend them to pieces of
$Y$ and $Z$, and prescribe a bijection
$C_s^Y\simeq C_s^Z$ for every active label $s$.
Then there is a system isomorphism $Y\simeq_X Z$ realizing every
prescribed bijection.  The complementary cardinalities may be
less than $\mu$, and zero is allowed.
\end{sourcequote}

\texttt{ClassifyExtend D n L μ} is the first assertion of Theorem 11.9 at the level \texttt{μ}, and \texttt{ClassifyAmalgam D n L μ} the second .

\textbf{Definition} (\texttt{ClassifyExtend}). First assertion of Theorem 11.9 at \texttt{μ the source G\_L} (\texttt{PointedSystemMap the source X} into that of \texttt{Y}: the prescribed root isomorphism \texttt{e\_∅} is arbitrary, and the proof says "If an auxiliary root basis has been chosen, replace the target root basis by its image under the prescribed root isomorphism; Lemma 11.4 permits that replacement without changing any prescribed nonroot piece" . The former output, a piece-preserving \texttt{GeometricArrow} with root map \texttt{e\_∅}, required \texttt{e\_∅} to carry the chosen root basis into the chosen root basis.

\textbf{Definition} (\texttt{ClassifyAmalgam}). Second assertion of Theorem 11.9 at \texttt{μ} .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/Theorem119.lean}{AEC/Section11/Theorem119.lean}}\par\smallskip

\subsubsection{\texorpdfstring{An arrow of G\_L carrying the pieces of U into the pieces of Y reflects them: an element sent into a piece of …}{An arrow of G\_L carrying the pieces of U into the pieces of Y reflects them: an element sent into a piece of ...}}\label{lean:AEC.Section11.infra_11_9_sc_reflect}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Theorem119} (sections/11-geometric-systems.tex, lines 549--555).}\par\smallskip

This module establishes the following: an arrow of G\_L carrying the pieces of U into the pieces of Y reflects them: an element sent into a piece of Y lies in the piece of U with that label.

\textbf{Theorem} (\texttt{infra\_11\_9\_sc\_reflect}). Under the hypotheses displayed in its signature, \texttt{x ∈ U.piece s hs}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_9_sc_reflect.lean}{AEC/Section11/infra\_11\_9\_sc\_reflect.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 557--558 --- Theorem 11.9}
The level requirements are uniform over the finitely many shapes
at any fixed number of axes.
\end{sourcequote}

\subsubsection{\texorpdfstring{Over no axes every label is \texttt{∅}}{Over no axes every label is}}\label{lean:AEC.Section11.infra_11_9_first_zero}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 562--567 --- proof of Theorem 11.9}
\emph{Proof.}\enspace We prove the two assertions in order, by the number of axes.
On no axes, the first assertion is exactly the assertion that a
prescribed isomorphism of the root models is an isomorphism of the
systems.  Existence of such a root isomorphism, hence categoricity
of the zero-axis scheme, is
Proposition~10.6.
\end{sourcequote}

- route: the only vertex is \texttt{∅};

\textbf{Theorem} (\texttt{infra\_11\_9\_fin0\_eq\_empty}). Over no axes every label is \texttt{∅}.

\textbf{Theorem} (\texttt{infra\_11\_9\_fin0\_sub}). Under the hypotheses displayed in its signature, \texttt{t ⊆ ∅}.

\textbf{Definition} (\texttt{infra\_11\_9\_zeroMap}). The vertex map at \texttt{t} over no axes: through the root by the inclusions, \texttt{e\_∅} at the root.

\textbf{Theorem} (\texttt{infra\_11\_9\_zeroMap\_empty}). Under the hypotheses displayed in its signature, \texttt{infra\_11\_9\_zeroMap X Y e0 ∅ x = e0 x}.

\textbf{Theorem} (\texttt{infra\_11\_9\_first\_zero}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ClassifyExtend D 0 (\{∅\} : Set (Finset (Fin 0))) μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_9_first_zero.lean}{AEC/Section11/infra\_11\_9\_first\_zero.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 11.9}{Assembly of the proof of result 11.9}}\label{lean:AEC.Section11.infra_11_9_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_9_first_zero} (sections/11-geometric-systems.tex, lines 562--567).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_11\_9\_remaining}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ClassifyExtend D n L μ ∧ ClassifyAmalgam D n L μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_9_remaining.lean}{AEC/Section11/infra\_11\_9\_remaining.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The root of a pointed system uniform at a level above the threshold of Corollary 10.10 has size the level}{The root of a pointed system uniform at a level above the threshold of Corollary 10.10 has size the level}}\label{lean:AEC.Section11.infra_11_9_sc_root_card}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_9_first_zero} (sections/11-geometric-systems.tex, lines 562--567).}\par\smallskip

The root piece \texttt{H\_∅} is a basis of \texttt{P(X\_∅)} (Definition 11.1, equation (12) at t = ∅), of size µ, so the rank clause of Corollary 10.10 gives \texttt{‖X\_∅‖ = µ} (the \texttt{n = 0} case is \texttt{infra\_11\_10\_zero\_card}).

\textbf{Theorem} (\texttt{infra\_11\_9\_sc\_root\_card}). Under the hypotheses displayed in its signature, \texttt{∃ lam : Cardinal.\{u\}, D.lam0 < lam ∧ ∀ \{n : ℕ\} \{L : Set (Finset (Fin n))\} (μ : Cardinal.\{u\}), lam < μ → ∀ (X : GeometricSystem K n L) (PX : X.IsPointed D), X.UniformAt μ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_9_sc_root_card.lean}{AEC/Section11/infra\_11\_9\_sc\_root\_card.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 569--573 --- proof of Theorem 11.9}
Suppose the second assertion is known for all shapes on fewer
axes.  For a shape with last-axis description $L'$, apply the first
assertion for $L$ to its lower layers and then the second assertion
for $L$ to its upper layers.  The pieces added at labels in $Q$
are exactly the pieces bearing labels $s\cup\{k\}$ in $L'$.
\end{sourcequote}

\subsubsection{\texorpdfstring{A system re-pieced by a witnessing partition of the same size is again a pointed system uniform at \texttt{μ} with …}{A system re-pieced by a witnessing partition of the same size is again a pointed system uniform at mu with ...}}\label{lean:AEC.Section11.infra_11_9_first_step}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 574--582 --- proof of Theorem 11.9}
Prescribe their given bijections, and prescribe the empty maps at
the other labels.  This produces the desired isomorphism of the
two-layer systems by Lemma~11.5.
If an auxiliary root basis has been chosen, replace the target
root basis by its image under the prescribed root isomorphism;
Lemma~11.4 permits that replacement without
changing any prescribed nonroot piece.  Thus the first assertion
at the next number of axes follows from the preceding second
assertion.
\end{sourcequote}

\textbf{Definition} (\texttt{infra\_11\_9\_repiecePointed}). A system re-pieced by a witnessing partition of the same size is again a pointed system uniform at \texttt{μ} with the same copies (Lemma 11.4).

\textbf{Definition} (\texttt{infra\_11\_9\_setEq}). Equal sets are equivalent as types.

\textbf{Theorem} (\texttt{infra\_11\_9\_setEq\_apply}). Under the hypotheses displayed in its signature, \texttt{(infra\_11\_9\_setEq h x).1 = x.1}.

\textbf{Theorem} (\texttt{infra\_11\_9\_first\_step}). Under the hypotheses displayed in its signature, \texttt{∃ T', EligibleSubclass T T' ∧ ∀ μ ∈ T', ClassifyExtend D (n + 1) (extendFamily n L Q) μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_9_first_step.lean}{AEC/Section11/infra\_11\_9\_first\_step.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The definitions of the back-and-forth: the second assertion read on objects of G\_L, and its invariant (a …}{The definitions of the back-and-forth: the second assertion read on objects of G\_L, and its invariant (a ...}}\label{lean:AEC.Section11.infra_11_9_sc_defs}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_9_first_step} (sections/11-geometric-systems.tex, lines 574--582).}\par\smallskip

This module establishes the following: the definitions of the back-and-forth: the second assertion read on objects of G\_L, and its invariant (a common subextension of the two targets).

\textbf{Definition} (\texttt{infra\_11\_9\_SchemeAmalgam}). The second assertion of Theorem 11.9 at one level, for objects of the scheme \texttt{G\_L} with their own faces .

\textbf{Structure} (\texttt{infra\_11\_9\_Stage}). A stage of the back-and-forth : an object \texttt{U} of \texttt{G\_L} over \texttt{X} with arrows into both targets over \texttt{X}; the complementary pieces \texttt{C} of \texttt{X → U} go into the specified pieces \texttt{CY}, \texttt{CZ}, and the two images of each are matched by \texttt{e}.

\textbf{Definition} (\texttt{infra\_11\_9\_Stage.Le}). The later stage \texttt{B} extends the earlier stage \texttt{A}: the coherent isomorphisms agree .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_9_sc_defs.lean}{AEC/Section11/infra\_11\_9\_sc\_defs.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A forth step: the next bounded list of the first target is taken into a larger stage}{A forth step: the next bounded list of the first target is taken into a larger stage}}\label{lean:AEC.Section11.infra_11_9_sc_forth}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_9_first_step} (sections/11-geometric-systems.tex, lines 574--582).}\par\smallskip

Claim 11.13 along the stage's arrow U → Z embeds U' into Z matching them; the new stage has pieces g''C ∪ extra.

\textbf{Theorem} (\texttt{infra\_11\_9\_sc\_forth}). Under the hypotheses displayed in its signature, \texttt{∃ B : infra\_11\_9\_Stage Gd sfY sfZ fY fZ CY CZ e, A.Le B ∧ ∀ i, ∃ x, B.uy.onVertex (d i).1 x = (d i).2}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_9_sc_forth.lean}{AEC/Section11/infra\_11\_9\_sc\_forth.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A back step: the forth step with the two targets interchanged}{A back step: the forth step with the two targets interchanged}}\label{lean:AEC.Section11.infra_11_9_sc_back}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_9_first_step} (sections/11-geometric-systems.tex, lines 574--582).}\par\smallskip

This module establishes the following: a back step: the forth step with the two targets interchanged.

\textbf{Definition} (\texttt{infra\_11\_9\_Stage.swap}). The stage seen from the other side: the two targets exchanged, the matching inverted.

\textbf{Definition} (\texttt{infra\_11\_9\_Stage.unswap}). Back from the other side.

\textbf{Theorem} (\texttt{infra\_11\_9\_sc\_back}). Under the hypotheses displayed in its signature, \texttt{∃ B : infra\_11\_9\_Stage Gd sfY sfZ fY fZ CY CZ e, A.Le B ∧ ∀ i, ∃ x, B.uz.onVertex (d i).1 x = (d i).2}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_9_sc_back.lean}{AEC/Section11/infra\_11\_9\_sc\_back.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The first assertion with a root isomorphism gives categoricity of G\_L at the level}{The first assertion with a root isomorphism gives categoricity of G\_L at the level}}\label{lean:AEC.Section11.infra_11_9_sc_categorical}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_9_first_step} (sections/11-geometric-systems.tex, lines 574--582).}\par\smallskip

The chosen nonroot pieces of two systems uniform at μ both have cardinality μ, so bijections between them exist.

\textbf{Theorem} (\texttt{infra\_11\_9\_sc\_categorical}). Under the hypotheses displayed in its signature, \texttt{GLCategoricalAt D n L μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_9_sc_categorical.lean}{AEC/Section11/infra\_11\_9\_sc\_categorical.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Countable exhaustion of a target by bounded lists}{Countable exhaustion of a target by bounded lists}}\label{lean:AEC.Section11.infra_11_9_sc_exhaust}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_9_first_step} (sections/11-geometric-systems.tex, lines 574--582).}\par\smallskip

Every vertex of an object at μ has cardinality μ (WorkingScheme.vertex\_card).

\textbf{Theorem} (\texttt{infra\_11\_9\_sc\_exhaust}). Under the hypotheses displayed in its signature, \texttt{∃ (ι : ℕ → Type u) (d : ∀ k, ι k → Σ t : Finset (Fin n), ((Gd.G Y).vertex t).carrier), (∀ k, \#(ι k) < μ) ∧ ∀ t (y : ((Gd.G Y).vertex t).carrier), ∃ k i, d k i = ⟨t, y⟩}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_9_sc_exhaust.lean}{AEC/Section11/infra\_11\_9\_sc\_exhaust.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The initial stage: X itself, with the identity}{The initial stage: X itself, with the identity}}\label{lean:AEC.Section11.infra_11_9_sc_init}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_9_first_step} (sections/11-geometric-systems.tex, lines 574--582).}\par\smallskip

This module establishes the following: the initial stage: X itself, with the identity.

\textbf{Theorem} (\texttt{infra\_11\_9\_sc\_init}). Under the hypotheses displayed in its signature, \texttt{Nonempty (infra\_11\_9\_Stage Gd sfY sfZ fY fZ CY CZ e)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_9_sc_init.lean}{AEC/Section11/infra\_11\_9\_sc\_init.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The union of the coherent isomorphisms of an exhausting chain of stages is a system isomorphism over X …}{The union of the coherent isomorphisms of an exhausting chain of stages is a system isomorphism over X ...}}\label{lean:AEC.Section11.infra_11_9_sc_union}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_9_first_step} (sections/11-geometric-systems.tex, lines 574--582).}\par\smallskip

A specified coordinate y ∈ CY comes from the piece of a stage (sc\_reflect), not from X's part (disjointness), hence from its C, where the stage's matching gives e.

\textbf{Theorem} (\texttt{infra\_11\_9\_sc\_union}). Under the hypotheses displayed in its signature, \texttt{∃ g : GeometricArrow K (Gd.G Y) (Gd.G Z), g.IsPointed (Gd.P Y) (Gd.P Z) ∧ (∀ t, Function.Bijective (g.onVertex t)) ∧ (∀ t x, g.onVertex t (fY.onVertex t x) = fZ.onVertex …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_9_sc_union.lean}{AEC/Section11/infra\_11\_9\_sc\_union.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The back-and-forth: alternating forth and back steps along the two exhaustions, then the union}{The back-and-forth: alternating forth and back steps along the two exhaustions, then the union}}\label{lean:AEC.Section11.infra_11_9_sc_core}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_9_first_step} (sections/11-geometric-systems.tex, lines 574--582).}\par\smallskip

This module establishes the following: the back-and-forth: alternating forth and back steps along the two exhaustions, then the union.

\textbf{Theorem} (\texttt{infra\_11\_9\_sc\_core}). Under the hypotheses displayed in its signature, \texttt{∀ μ (hμ : μ ∈ T), infra\_11\_9\_SchemeAmalgam Gd (Tail.mem hT hμ)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_9_sc_core.lean}{AEC/Section11/infra\_11\_9\_sc\_core.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Transport to G\_L: the second assertion for arbitrary pointed systems follows from the same assertion for …}{Transport to G\_L: the second assertion for arbitrary pointed systems follows from the same assertion for ...}}\label{lean:AEC.Section11.infra_11_9_sc_transport}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_9_first_step} (sections/11-geometric-systems.tex, lines 574--582).}\par\smallskip

Each system is realized as an object of G\_L by a pointed vertex-bijective arrow carrying pieces onto pieces (GLSchemeBase.realize); the arrows and the prescribed bijections are carried along.

\textbf{Theorem} (\texttt{infra\_11\_9\_sc\_transport}). Under the hypotheses displayed in its signature, \texttt{ClassifyAmalgam D n L μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_9_sc_transport.lean}{AEC/Section11/infra\_11\_9\_sc\_transport.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Refine the levels: Proposition 11.7 gives G\_L as a working package, Claim 11.10 its fresh types, Claims 11.12 …}{Refine the levels: Proposition 11.7 gives G\_L as a working package, Claim 11.10 its fresh types, Claims 11.12 ...}}\label{lean:AEC.Section11.infra_11_9_sc_scheme}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 584--589 --- proof of Theorem 11.9}
It remains to prove the second assertion for a fixed shape $L$
whose first assertion has now been established.  Refine the
levels using Proposition~11.7.  All the
one-dimensional calculus and dominated-hull results are then
available for $\mathcal G_L$.  The rest of the proof is given in
four claims.
\end{sourcequote}

For n ≠ 0 Claim 11.10 uses the second assertion for zero axes (hamal0, ). Claim 11.10 gives FreshUniqueness on an eligible subclass T10 of W's levels, and W is restricted to T10 (WorkingScheme.restrictEligible; the package clauses restrict level by level) to form GLSchemeData; Claims 11.12/11.13 levels are intersected, cut above max(ℵ₁, λ₀) and to countable cofinality.

\textbf{Theorem} (\texttt{infra\_11\_9\_termPresentations\_restrict}). Restricting the eligible levels keeps the presentation clause (Definition 5.2(2)-(3)): every clause is stated level by level.

\textbf{Theorem} (\texttt{infra\_11\_9\_sc\_scheme}). Under the hypotheses displayed in its signature, \texttt{∃ (S : SystemShape.\{u\}) (W : WorkingScheme K S) (Gd : GLSchemeData W D n L) (T' : Set Cardinal.\{u\}), EligibleSubclass T T' ∧ ∃ hT' : Tail W.eligible T', ChosenRankCost K …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_9_sc_scheme.lean}{AEC/Section11/infra\_11\_9\_sc\_scheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{9 second}{9 second}}\label{lean:AEC.Section11.infra_11_9_second}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_9_sc_scheme} (sections/11-geometric-systems.tex, lines 584--589).}\par\smallskip

For n ≠ 0, Claim 11.10 uses the second assertion for zero axes , so the zero-axis case is done first, inside this proof.

\textbf{Theorem} (\texttt{infra\_11\_9\_second}). Under the hypotheses displayed in its signature, \texttt{∃ T', EligibleSubclass T T' ∧ ∀ μ ∈ T', ClassifyAmalgam D n L μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_9_second.lean}{AEC/Section11/infra\_11\_9\_second.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 593--595 --- Claim 11.10}
\textbf{Claim 11.10} (Uniqueness of finite fresh types).\enspace For a fixed base $X$ and a finite ordered list of active labels,
all jointly fresh tuples with those labels have the same type
over $X$.
\end{sourcequote}

\subsubsection{\texorpdfstring{On zero axes a pointed system uniform at a level above the threshold of Corollary 10.10}{On zero axes a pointed system uniform at a level above the threshold of Corollary 10.10}}\label{lean:AEC.Section11.infra_11_10_zero_card}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 599--604 --- proof of Claim 11.10}
\emph{Proof.}\enspace At zero axes this is the base-change calculation of
Proposition~10.7.  Types in the pointed scheme
over a whole pointed base are the underlying $\K$-types: an
amalgam or type identification over that base already fixes the
point.  All objects at the level have full $P$-rank by
Corollary~10.10.
\end{sourcequote}

- reading: the single piece is a basis of the point set of the root (Definition 11.1, zero axes), of size \texttt{µ}, so the rank clause of Corollary 10.10 gives \texttt{‖X\_∅‖ = µ}.

\textbf{Theorem} (\texttt{infra\_11\_10\_zero\_card}). Under the hypotheses displayed in its signature, \texttt{∃ lam : Cardinal.\{u\}, D.lam0 < lam ∧ ∀ \{n : ℕ\} \{L : Set (Finset (Fin n))\} (μ : Cardinal.\{u\}), lam < μ → ∀ (Y : GeometricSystem K n L) (PY : Y.IsPointed D), Y.UniformAt μ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_zero_card.lean}{AEC/Section11/infra\_11\_10\_zero\_card.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Types in the pointed scheme over a whole pointed base are the underlying K-types}{Types in the pointed scheme over a whole pointed base are the underlying K-types}}\label{lean:AEC.Section11.infra_11_10_zk_fresh_indep}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_zero_card} (sections/11-geometric-systems.tex, lines 599--604).}\par\smallskip

- reading: on zero axes a jointly fresh tuple is a list of distinct new basis elements of the root over \texttt{P(X\_∅)}: its entries are points and, appended to any independent list from the image of \texttt{X\_∅}, stay independent (the hypotheses of Proposition 10.7's base change, in the form of \texttt{infra\_10\_7\_same\_type}).

\textbf{Definition} (\texttt{zkfPull}). A construction producing a term of \texttt{(l : List β) → (∀ a ∈ l, ∃ c, g c = a) → List α}.

\textbf{Theorem} (\texttt{zkfPull\_map}). Under the hypotheses displayed in its signature, \texttt{(zkfPull g l h).map g = l}.

\textbf{Theorem} (\texttt{zkf\_finiteIndependent\_of\_mem}). Finite independence is a property of the finite set : any duplicate-free list with the same entries as an independent list is independent.

\textbf{Theorem} (\texttt{zkf\_card\_le}). A pointed vertex contains a copy of \texttt{M₀}, so it has at least \texttt{λ₀} elements.

\textbf{Theorem} (\texttt{zkf\_piece\_indep}). On zero axes, finite subsets of the root piece are independent in the root (Definition 11.1: the pieces form a basis partition of the top; , independence is reflected along the inclusion of the root into the top).

\textbf{Theorem} (\texttt{infra\_11\_10\_zk\_fresh\_indep}). Under the hypotheses displayed in its signature, \texttt{(∀ x ∈ List.ofFn (fun i => Y.le (fun z \_ => z.elim0 : labs i ⊆ ∅) (b i)), InPointSet D (Y.vertex ∅) (PY.copy ∅) x) ∧ ∀ F : List (X.vertex ∅).carrier, FiniteIndependent D …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_zk_fresh_indep.lean}{AEC/Section11/infra\_11\_10\_zk\_fresh\_indep.lean}}\par\smallskip

\subsubsection{\texorpdfstring{An amalgam or type identification over that base already fixes the point}{An amalgam or type identification over that base already fixes the point}}\label{lean:AEC.Section11.infra_11_10_zk_glue}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_zero_card} (sections/11-geometric-systems.tex, lines 599--604).}\par\smallskip

- reading: the two roots are each amalgamated with the known product \texttt{N₀}; cutting both amalgams down to size \texttt{μ} and amalgamating over \texttt{N₀} at the closed level \texttt{μ} (no amalgamation is assumed elsewhere, ) gives one K-amalgam of the roots identifying both images.

\textbf{Theorem} (\texttt{infra\_11\_10\_zk\_glue}). Under the hypotheses displayed in its signature, \texttt{K.Mem N₀ → K.Mem Y0 → K.Mem Y1 → K.Mem N0' → K.Mem N1' → K.Strong h0 → K.Strong k0 → K.Strong h1 → K.Strong k1 → Model.card N₀ = μ → Model.card Y0 = μ → Model.card Y1 = …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_zk_glue.lean}{AEC/Section11/infra\_11\_10\_zk\_glue.lean}}\par\smallskip

\subsubsection{\texorpdfstring{At zero axes this is the base-change calculation of Proposition 10.7 (II)}{At zero axes this is the base-change calculation of Proposition 10.7 (II)}}\label{lean:AEC.Section11.infra_11_10_zero_ktype}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_zero_card} (sections/11-geometric-systems.tex, lines 599--604).}\par\smallskip

- reading: on zero axes a jointly fresh tuple is a list of distinct new basis elements of the root over \texttt{P(X\_∅)}; it is independent over the whole pointed base \texttt{X\_∅}, so by Proposition 10.7 (at its sufficiently closed levels) it is a product of copies of \texttt{p\textasciicircum{}\{X\_∅\}}; products over the base have one K-type.

\textbf{Theorem} (\texttt{infra\_11\_10\_zero\_ktype}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass \{μ : Cardinal.\{u\} | μ.IsStrongLimit\} T ∧ (∀ μ ∈ T, D.lam0 < μ) ∧ ∀ μ ∈ T, n = 0 → ∀ (X Y0 Y1 : GeometricSystem K n L) (PX : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_zero_ktype.lean}{AEC/Section11/infra\_11\_10\_zero\_ktype.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Types in the pointed scheme over a whole pointed base are the underlying K-types: an amalgam or type …}{Types in the pointed scheme over a whole pointed base are the underlying K-types: an amalgam or type ...}}\label{lean:AEC.Section11.infra_11_10_zero_lift}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_zero_card} (sections/11-geometric-systems.tex, lines 599--604).}\par\smallskip

- reading: on zero axes an arrow of \texttt{G\_∅ the source X\_∅} carries the copy of \texttt{M₀} (it commutes with \texttt{f₀, f₁}, which fix the point), so it is a pointed model; with a basis of its point set it is a pointed zero-axis system, and both maps are arrows of \texttt{G\_∅} (Lemma 11.4: independent images extend to bases).

\textbf{Theorem} (\texttt{infra\_11\_10\_zero\_lift}). Under the hypotheses displayed in its signature, \texttt{SamePointedGeometricType D μ P0 P1 f0 f1 labs b0 b1}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_zero_lift.lean}{AEC/Section11/infra\_11\_10\_zero\_lift.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The K-amalgam identifying the two tuples is read at the level: a Löwenheim–Skolem hull of}{The K-amalgam identifying the two tuples is read at the level: a LowenheimSkolem hull of}}\label{lean:AEC.Section11.infra_11_10_zero_shrink}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_zero_card} (sections/11-geometric-systems.tex, lines 599--604).}\par\smallskip

This module establishes the following: the K-amalgam identifying the two tuples is read at the level: a Löwenheim–Skolem hull of.

\textbf{Theorem} (\texttt{infra\_11\_10\_zero\_shrink}). Under the hypotheses displayed in its signature, \texttt{∃ (N' : Model K.τ) (h0' : ∀ t, Language.Embedding K.τ (Y0.vertex t).carrier N'.carrier) (h1' : ∀ t, Language.Embedding K.τ (Y1.vertex t).carrier N'.carrier), K.Mem N' ∧ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_zero_shrink.lean}{AEC/Section11/infra\_11\_10\_zero\_shrink.lean}}\par\smallskip

\subsubsection{\texorpdfstring{At zero axes this is the base-change calculation of Proposition 10.7 (I)}{At zero axes this is the base-change calculation of Proposition 10.7 (I)}}\label{lean:AEC.Section11.infra_11_10_zero}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_zero_card} (sections/11-geometric-systems.tex, lines 599--604).}\par\smallskip

This module establishes the following: At zero axes this is the base-change calculation of Proposition 10.7.

\textbf{Theorem} (\texttt{infra\_11\_10\_zero}). Zero axes. The levels are the sufficiently closed levels of Proposition 10.7 , which contain strong limits cofinally; \texttt{D} is the minimal data of Proposition 10.2 (λ₀ sufficiently closed, \texttt{LS(K) ≤ λ₀}), as the base change of 10.7 requires.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_zero.lean}{AEC/Section11/infra\_11\_10\_zero.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Claim 11.10 — shared language}{Claim 11.10 shared language}}\label{lean:AEC.Section11.Claim1110}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 606--614 --- proof of Claim 11.10}
At a positive number of axes suppose two finite jointly fresh
tuples $b^0,b^1$ have different types over $X$.  Bounded testing
gives a bounded tuple $f$ from $X$ such that
\[
 D(f,b^0)\ne D(f,b^1).
\]
Choose a cardinal $\chi<\mu$ large enough for the orbit bound at
arity $|f|$, for the finite tuple lengths, and for the template
labels, with $\chi^{|f|+\aleph_0}=\chi$.
\end{sourcequote}

The uniqueness statement \texttt{FreshUniqueness} and the cardinal scale of the tree in the proof of the positive-axis case. The positive-axis counting is done in the scheme \texttt{G\_L} (\texttt{AEC/Section11/Claim1110Pos.lean}): orbits are diagrams of the working scheme .

\textbf{Structure} (\texttt{TreeScale}). Cardinals for the binary tree in the proof of Claim 11.10 . \texttt{σ} is the infinite cardinal \texttt{|f| + ℵ₀}.

\textbf{Theorem} (\texttt{exists\_treeScale\_of\_strongLimit}). Below a strong limit there is a scale for any bounded arity \texttt{σ}, with \texttt{χ} above any given bound \texttt{lo < μ the source χ = 2\textasciicircum{}α} for \texttt{α < μ} large enough that \texttt{χ \textasciicircum{} σ = χ}, and \texttt{ε} is the least cardinal with \texttt{2\textasciicircum{}ε > χ}.

\textbf{Definition} (\texttt{FreshUniqueness}). Uniqueness of finite jointly fresh types over a pointed base, at one level.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/Claim1110.lean}{AEC/Section11/Claim1110.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The parameter-orbit bound of Lemma 6.1, applied to the working scheme, is χ at these arities, a contradiction}{The parameter-orbit bound of Lemma 6.1, applied to the working scheme, is chi at these arities, a contradiction}}\label{lean:AEC.Section11.infra_11_10_orbit_bound}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1110} (sections/11-geometric-systems.tex, lines 606--614).}\par\smallskip

\texttt{χ} exceeds the template labels plus the arity (Lemma 6.1's \texttt{χ > b + σ}). It is Lemma 6.1 for the scheme (\texttt{general\_lemma\_6\_1\_scheme}).

\textbf{Theorem} (\texttt{infra\_11\_10\_orbit\_bound}). Lemma 6.1 in \texttt{G\_L}: over at most \texttt{χ} reserved parameters the images of \texttt{f} in \texttt{U} have at most \texttt{χ} diagrams. \texttt{Pd} is the scheme's presentation (Definition 5.2(2)); its labels are the "template labels" of .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_orbit_bound.lean}{AEC/Section11/infra\_11\_10\_orbit\_bound.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A same-level amalgam in the working scheme \texttt{G\_L} identifying the fresh tuples is a common type in \texttt{G\_L} (the …}{A same-level amalgam in the working scheme G\_L identifying the fresh tuples is a common type in G\_L (the ...}}\label{lean:AEC.Section11.infra_11_10_sep_bridge}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1110} (sections/11-geometric-systems.tex, lines 606--614).}\par\smallskip

This module establishes the following: a same-level amalgam in the working scheme \texttt{G\_L} identifying the fresh tuples is a common type in \texttt{G\_L} (the converse reading of "different types" in the bounded-testing step).

\textbf{Theorem} (\texttt{sepb\_sigma\_cast}). A cast of the vertex index is invisible in the total space of coordinates.

\textbf{Theorem} (\texttt{sepb\_sigma\_cast\_map}). A vertexwise map commutes with a cast of the vertex index, in the total space.

\textbf{Theorem} (\texttt{sepb\_read}). Reading a scheme arrow through faces that agree with a vertexwise map \texttt{φ}.

\textbf{Theorem} (\texttt{infra\_11\_10\_sep\_bridge}). An amalgam at level \texttt{μ} in the working scheme \texttt{G\_L} of two scheme arrows \texttt{X → Y0}, \texttt{X → Y1} (read through their faces as the geometric arrows \texttt{g0}, \texttt{g1}) which identifies the two fresh tuples is a common pointed geometric type at \texttt{μ} (\texttt{SamePointedGeometricType}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_sep_bridge.lean}{AEC/Section11/infra\_11\_10\_sep\_bridge.lean}}\par\smallskip

\subsubsection{\texorpdfstring{At a positive number of axes suppose two finite jointly fresh tuples $b^{0}, b^{1}$ have different types …}{At a positive number of axes suppose two finite jointly fresh tuples b\textasciicircum{}0, b\textasciicircum{}1 have different types ...}}\label{lean:AEC.Section11.infra_11_10_separating}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1110} (sections/11-geometric-systems.tex, lines 606--614).}\par\smallskip

Different types are pointed types of \texttt{G\_L} at the level (\texttt{SamePointedGeometricType}).

\textbf{Theorem} (\texttt{infra\_11\_10\_separating}). Bounded testing in \texttt{G\_L the source X} are told apart by a bounded query \texttt{f} from \texttt{X the source infra\_79s\_testing\_level}, beside \texttt{infra\_79s\_id\_testing}) gives an amalgam at \texttt{μ}, which is a common type in \texttt{G\_L} (\texttt{infra\_11\_10\_sep\_bridge}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_separating.lean}{AEC/Section11/infra\_11\_10\_separating.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The strong-limit levels of an eligible subclass form an eligible subclass of it}{The strong-limit levels of an eligible subclass form an eligible subclass of it}}\label{lean:AEC.Section11.infra_11_10_strong_part}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 614--618 --- proof of Claim 11.10}
Let $\epsilon$ be the
least cardinal for which $2^\epsilon>\chi$.  Then
$\epsilon\leq\chi$, there are at most $\chi$ nodes at all proper
levels of the binary tree of height $\epsilon$, and
$2^\epsilon\leq2^\chi<\mu$.
\end{sourcequote}

- note: the tree needs \texttt{2\textasciicircum{}χ < µ} for \texttt{χ < µ}, i.e. a strong limit level; a countable supremum of a sequence climbing past \texttt{2\textasciicircum{}\{μ\_n\}} is a strong limit, so the strong limits of an eligible subclass are cofinal in it.

\textbf{Theorem} (\texttt{infra\_11\_10\_strong\_part}). The strong limits of an eligible subclass are an eligible subclass of it.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_strong_part.lean}{AEC/Section11/infra\_11\_10\_strong\_part.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The root of the branch: the stage X itself, with no level passed}{The root of the branch: the stage X itself, with no level passed}}\label{lean:AEC.Section11.infra_11_10_tb_base}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 620--624 --- proof of Claim 11.10}
Build a tree of extensions of $X$ at level $\mu$.  At a node $V$,
the arrow from $X$ preserves the diagram of $f$.  Bounded-tuple
homogeneity therefore supplies an isomorphism $X\simeq V$
fixing $f$.  Transport the two witness extensions along this
isomorphism to form the children of $V$.
\end{sourcequote}

This module establishes the following: the root of the branch: the stage X itself, with no level passed.

\textbf{Theorem} (\texttt{infra\_11\_10\_tb\_base}). The root stage : \texttt{X} with the identity arrows and no marked level.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_tb_base.lean}{AEC/Section11/infra\_11\_10\_tb\_base.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The return isomorphism: an isomorphism V ≃ X fixing f}{The return isomorphism: an isomorphism V X fixing f}}\label{lean:AEC.Section11.infra_11_10_tb_return_iso}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_tb_base} (sections/11-geometric-systems.tex, lines 620--624).}\par\smallskip

The isomorphism is returned in the direction V → X (the inverse is not a field of the scheme, and bounded homogeneity gives either direction).

\textbf{Theorem} (\texttt{infra\_11\_10\_tb\_return\_iso}). Return isomorphism : a permitted arrow \texttt{X → V} at the level \texttt{μ} preserves the diagram of the bounded list \texttt{f}, so bounded homogeneity gives a structural isomorphism \texttt{V ≃ X} taking the image of \texttt{f} back to \texttt{f}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_tb_return_iso.lean}{AEC/Section11/infra\_11\_10\_tb\_return\_iso.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Transport of a witness extension along the return isomorphism: a child of the node V}{Transport of a witness extension along the return isomorphism: a child of the node V}}\label{lean:AEC.Section11.infra_11_10_tb_transport}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_tb_base} (sections/11-geometric-systems.tex, lines 620--624).}\par\smallskip

The child is the witness \texttt{Y c}, reached from \texttt{V} by the return isomorphism (\texttt{infra\_11\_10\_tb\_return\_iso}) followed by \texttt{X → Y c}, re-pieced by \texttt{infra\_11\_10\_tb\_exchange} and realized as an object of \texttt{G\_L} .

\textbf{Theorem} (\texttt{infra\_11\_10\_tb\_transport}). Under the hypotheses displayed in its signature, \texttt{∃ (V' : W.Object μ hμ) (sk : SystemArrow K S (W.asSystem hμ V) (W.asSystem hμ V')) (kg : GeometricArrow K (Gb.G V) (Gb.G V')) (extra' : ∀ s, s ∈ L → Set ((Gb.G …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_tb_transport.lean}{AEC/Section11/infra\_11\_10\_tb\_transport.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The successor step: pass the level η by the child for b η}{The successor step: pass the level eta by the child for b eta}}\label{lean:AEC.Section11.infra_11_10_tb_succ}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_tb_base} (sections/11-geometric-systems.tex, lines 620--624).}\par\smallskip

This module establishes the following: the successor step: pass the level η by the child for b η.

\textbf{Theorem} (\texttt{infra\_11\_10\_tb\_succ}). Successor step : every stage has an arrow to a stage that has passed \texttt{η}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_tb_succ.lean}{AEC/Section11/infra\_11\_10\_tb\_succ.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The whole branch: transfinite recursion over the levels, from the root through successor and limit steps}{The whole branch: transfinite recursion over the levels, from the root through successor and limit steps}}\label{lean:AEC.Section11.infra_11_10_tb_branch}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_tb_base} (sections/11-geometric-systems.tex, lines 620--624).}\par\smallskip

This module establishes the following: the whole branch: transfinite recursion over the levels, from the root through successor and limit steps.

\textbf{Definition} (\texttt{TbTagged}). A construction producing a term of \texttt{Type \_}.

\textbf{Definition} (\texttt{TbTagged.comp}). Composition of tagged arrows (meaningful on composable pairs).

\textbf{Definition} (\texttt{TbTagged.Arr}). A tagged arrow is an arrow of the branch from s to t.

\textbf{Definition} (\texttt{TbTagged.toArr}). The geometric arrow of a tagged arrow from s to t.

\textbf{Theorem} (\texttt{infra\_11\_10\_tb\_branch}). The branch \texttt{b the source μ} levels.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_tb_branch.lean}{AEC/Section11/infra\_11\_10\_tb\_branch.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The tree of extensions of X at level µ and its rich leaves}{The tree of extensions of X at level mu and its rich leaves}}\label{lean:AEC.Section11.infra_11_10_tb_build}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_tb_base} (sections/11-geometric-systems.tex, lines 620--624).}\par\smallskip

The proof is the assembly of \texttt{infra\_11\_10\_tb\_branch} (stages \texttt{infra\_11\_10\_tb\_stage}) and \texttt{infra\_11\_10\_tb\_leaf\_rich}. The marked tuple of level \texttt{η} is \texttt{mV b (η, ·)}; together with the image of \texttt{f} it has the diagram of \texttt{(b\textasciicircum{}\{b η\}, f)} (preserved along the arrows from the child at level \texttt{η} to the leaf).

\textbf{Theorem} (\texttt{infra\_11\_10\_tb\_build}). Tree of extensions and its rich leaves .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_tb_build.lean}{AEC/Section11/infra\_11\_10\_tb\_build.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Build a tree of extensions of X at level µ}{Build a tree of extensions of X at level mu}}\label{lean:AEC.Section11.infra_11_10_tree}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_tb_base} (sections/11-geometric-systems.tex, lines 620--624).}\par\smallskip

This module establishes the following: Build a tree of extensions of X at level µ.

\textbf{Theorem} (\texttt{infra\_11\_10\_tree}). The tree of extensions : from two fresh tuples whose diagrams with a bounded \texttt{f} differ, a common object \texttt{U} of \texttt{G\_L}, at most \texttt{χ} reserved coordinates, and \texttt{2\textasciicircum{}ε} images of \texttt{f} in \texttt{U} with pairwise different diagrams over them.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_tree.lean}{AEC/Section11/infra\_11\_10\_tree.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The transfinite recursion along a branch: the coherent-chain engine with associativity required only for …}{The transfinite recursion along a branch: the coherent-chain engine with associativity required only for ...}}\label{lean:AEC.Section11.infra_11_10_tb_engine}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 624--629 --- proof of Claim 11.10}
Their marked tuples
are fresh over $V$, and their diagrams with $f$ have the two
specified different values.  At limit nodes take unions along
the branch.  Extend chosen basis pieces at every step.  Hence
along every branch all marked coordinates, at their respective
labels, lie in complementary pieces over the initial $X$.
\end{sourcequote}

The only change is that associativity \texttt{hassoc} is assumed only for composable arrows (\texttt{Arr s t f → Arr t u g → Arr u v h → ...}). The stages of a branch are \texttt{TbStage} values and the arrows are tagged with their end stages (\texttt{Option (Σ ...)}, with \texttt{none} the identity), so composition is only meaningful on composable pairs.

\textbf{Theorem} (\texttt{infra\_11\_10\_tb\_engine}). \textbf{Generic coherent-chain engine.} From a successor operator \texttt{sop} and a limit operator \texttt{lop} (each producing valid arrows when fed a valid chain; \texttt{lop} only at limit indices), well-founded recursion yields a total chain of stages with arrows for all \texttt{i ≤ k}, satisfying the arrow, identity and composition laws, and computed by \texttt{sop} at successors and by \texttt{lop} at limits. Stages and maps are non-dependent data (\texttt{S}, \texttt{M}), so no casts are needed.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_tb_engine.lean}{AEC/Section11/infra\_11\_10\_tb\_engine.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The invariant of one stage of the branch construction (definitions only)}{The invariant of one stage of the branch construction (definitions only)}}\label{lean:AEC.Section11.infra_11_10_tb_stage}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_tb_engine} (sections/11-geometric-systems.tex, lines 624--629).}\par\smallskip

\texttt{TbWitness} packages the two witness extensions \texttt{Y0}, \texttt{Y1} of the statement as a family indexed by \texttt{Bool}. \texttt{TbLe} is an arrow between two stages of a branch (a permitted scheme arrow and an agreeing pointed geometric arrow over \texttt{X}, carrying marks and complementary pieces forward). Definitions only; no statement is changed.

\textbf{Structure} (\texttt{TbWitness}). The two witness extensions of Claim 11.10 , indexed by \texttt{Bool}: \texttt{m c} is a jointly fresh tuple of labels \texttt{labs} in \texttt{Y c} over \texttt{X}.

\textbf{Definition} (\texttt{TbDiag}). The diagram of a marked tuple \texttt{m} of an extension \texttt{sfV : X → V} together with the image of \texttt{f} equals the diagram of the witness \texttt{b\textasciicircum{}c} with \texttt{f} .

\textbf{Structure} (\texttt{TbStage}). A stage of the construction along the branch \texttt{b : J → Bool} .

\textbf{Definition} (\texttt{TbLe}). An arrow from the stage \texttt{a} to the stage \texttt{a'} along the branch, with geometric part \texttt{kg the source X}, carrying the passed levels, their marks and the complementary pieces forward.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_tb_stage.lean}{AEC/Section11/infra\_11\_10\_tb\_stage.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Exchange of chosen basis pieces: the image of any witnessing partition of X, with the complementary pieces of …}{Exchange of chosen basis pieces: the image of any witnessing partition of X, with the complementary pieces of ...}}\label{lean:AEC.Section11.infra_11_10_tb_exchange}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_tb_engine} (sections/11-geometric-systems.tex, lines 624--629).}\par\smallskip

This module establishes the following: exchange of chosen basis pieces: the image of any witnessing partition of X, with the complementary pieces of Y over X, is a witnessing partition of Y.

\textbf{Theorem} (\texttt{infra\_11\_10\_tb\_exchange}). Exchange of chosen basis pieces : for a pointed arrow \texttt{g : X → Y} with complementary pieces \texttt{extra} and any witnessing partition \texttt{R} of \texttt{X}, the pieces \texttt{g(R\_s) ∪ extra\_s} form a witnessing partition of \texttt{Y}, and \texttt{g(R\_s)} misses \texttt{extra\_s}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_tb_exchange.lean}{AEC/Section11/infra\_11\_10\_tb\_exchange.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Stacking complementary pieces: pieces over X in V and over V in V' give pieces over X in V'}{Stacking complementary pieces: pieces over X in V and over V in V' give pieces over X in V'}}\label{lean:AEC.Section11.infra_11_10_tb_fresh_stack}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_tb_engine} (sections/11-geometric-systems.tex, lines 624--629).}\par\smallskip

This module establishes the following: stacking complementary pieces: pieces over X in V and over V in V' give pieces over X in V'.

\textbf{Theorem} (\texttt{infra\_11\_10\_tb\_fresh\_stack}). Complementary pieces stack along a composite : pieces \texttt{extra} of \texttt{X → V} and \texttt{extra'} of \texttt{V → V'} give pieces \texttt{kg(extra) ∪ extra'} of \texttt{X → V'}, and the two parts are disjoint.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_tb_fresh_stack.lean}{AEC/Section11/infra\_11\_10\_tb\_fresh\_stack.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The identity arrow of a stage}{The identity arrow of a stage}}\label{lean:AEC.Section11.infra_11_10_tb_le_refl}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_tb_engine} (sections/11-geometric-systems.tex, lines 624--629).}\par\smallskip

This module establishes the following: the identity arrow of a stage.

\textbf{Theorem} (\texttt{infra\_11\_10\_tb\_le\_refl}). The identity of a stage is an arrow of stages.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_tb_le_refl.lean}{AEC/Section11/infra\_11\_10\_tb\_le\_refl.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Composition of arrows of stages}{Composition of arrows of stages}}\label{lean:AEC.Section11.infra_11_10_tb_le_trans}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_tb_engine} (sections/11-geometric-systems.tex, lines 624--629).}\par\smallskip

This module establishes the following: composition of arrows of stages.

\textbf{Theorem} (\texttt{infra\_11\_10\_tb\_le\_trans}). Arrows of stages compose.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_tb_le_trans.lean}{AEC/Section11/infra\_11\_10\_tb\_le\_trans.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The limit step: the union of a chain of stages along the branch}{The limit step: the union of a chain of stages along the branch}}\label{lean:AEC.Section11.infra_11_10_tb_limit}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_tb_engine} (sections/11-geometric-systems.tex, lines 624--629).}\par\smallskip

This module establishes the following: the limit step: the union of a chain of stages along the branch.

\textbf{Theorem} (\texttt{infra\_11\_10\_tb\_limit}). Limit step : a coherent chain of stages, of length below \texttt{μ}, has a stage above it, with coherent arrows.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_tb_limit.lean}{AEC/Section11/infra\_11\_10\_tb\_limit.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The tree of extensions, its rich leaves, and the leaf isomorphisms onto a common system U with reserved …}{The tree of extensions, its rich leaves, and the leaf isomorphisms onto a common system U with reserved ...}}\label{lean:AEC.Section11.infra_11_10_tree_leaves}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_tb_engine} (sections/11-geometric-systems.tex, lines 624--629).}\par\smallskip

This module establishes the following: the tree of extensions, its rich leaves, and the leaf isomorphisms onto a common system U with reserved tuples c\_η.

\textbf{Theorem} (\texttt{infra\_11\_10\_tree\_leaves}). The tree of extensions and its leaves read in the common system \texttt{U the source b} (a choice of child at every level) and level \texttt{η}, the reserved tuple \texttt{c η} with the image \texttt{fB b} of \texttt{f} has the diagram of \texttt{(b\textasciicircum{}\{b η\}, f)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_tree_leaves.lean}{AEC/Section11/infra\_11\_10\_tree\_leaves.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 630--632 --- proof of Claim 11.10}
The total size along a branch is $\mu$, so all unions are
allowed.  Notice that the return isomorphism fixing $f$ uses
diagram homogeneity, not categoricity alone.
\end{sourcequote}

\subsubsection{\texorpdfstring{The common system U with reserved coordinates}{The common system U with reserved coordinates}}\label{lean:AEC.Section11.infra_11_10_tb_common}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 634--638 --- proof of Claim 11.10}
At every leaf make a further rich extension by
Proposition~11.6, so that the root has complementary
rank $\mu$ over the original $X_\varnothing$.  There is a common
system $U$ with the same property: present any system and make a
rich extension, transporting it over $X$ using categoricity.
\end{sourcequote}

- note: "the same property" is root complementary rank µ over X\_∅ ; the reserved coordinates are a jointly fresh list (Definition 11.8: "a sublist of the complementary pieces") indexed by any type of size below µ.

\textbf{Theorem} (\texttt{infra\_11\_10\_tb\_common}). Common system : an extension \texttt{U} of \texttt{X} at \texttt{μ}, root-rich over \texttt{X\_∅}, with a jointly fresh list of reserved coordinates of any prescribed labels, fewer than \texttt{μ} of them.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_tb_common.lean}{AEC/Section11/infra\_11\_10\_tb\_common.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The rich leaf: a further rich extension of the end of the branch}{The rich leaf: a further rich extension of the end of the branch}}\label{lean:AEC.Section11.infra_11_10_tb_leaf_rich}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_tb_common} (sections/11-geometric-systems.tex, lines 634--638).}\par\smallskip

This module establishes the following: the rich leaf: a further rich extension of the end of the branch.

\textbf{Theorem} (\texttt{infra\_11\_10\_tb\_leaf\_rich}). The rich leaf : from a stage that has passed every level, a root-rich extension of \texttt{X} with all marked tuples jointly fresh and the diagrams of every level.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_tb_leaf_rich.lean}{AEC/Section11/infra\_11\_10\_tb\_leaf\_rich.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Rich extensions of arbitrary systems at categorical levels}{Rich extensions of arbitrary systems at categorical levels}}\label{lean:AEC.Section11.infra_11_10_tbc_rich}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_tb_common} (sections/11-geometric-systems.tex, lines 634--638).}\par\smallskip

\texttt{G\_L} categoricity gives a vertex-bijective arrow \texttt{X → P}, so \texttt{X} itself (with its own pieces) is presented by the same tiled datum; Proposition 11.6(3), which holds for any chosen old pieces , gives the rich extension of \texttt{X}.

\textbf{Theorem} (\texttt{infra\_11\_10\_tbc\_rich}). At sufficiently large levels where \texttt{G\_L} is categorical, every system has a rich extension.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_tbc_rich.lean}{AEC/Section11/infra\_11\_10\_tbc\_rich.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 639--643 --- proof of Claim 11.10}
For each level $\eta<\epsilon$ reserve in $U$ a finite tuple
$c_\eta$ of coordinates with the same labels as the marked
tuple at that level.  Choose all of these coordinates from
complementary pieces over $X$.  Their total number is at most
$\chi$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Extend a prescribed match of fewer than µ coordinates to a bijection of sets of size µ}{Extend a prescribed match of fewer than mu coordinates to a bijection of sets of size mu}}\label{lean:AEC.Section11.infra_11_10_li_match}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 645--649 --- proof of Claim 11.10}
For a leaf $W$, its root marked coordinates and those in $U$
are independent over $P(X_\varnothing)$.  Both full root
complements have size $\mu$, and the prescribed match uses
fewer than $\mu$ coordinates.  Extend that match to a bijection
of root complements.
\end{sourcequote}

This module establishes the following: extend a prescribed match of fewer than µ coordinates to a bijection of sets of size µ.

\textbf{Theorem} (\texttt{infra\_11\_10\_li\_match}). A match \texttt{a i ↦ b i} of fewer than \texttt{µ} points extends to a bijection \texttt{A ≃ B} of sets of size \texttt{µ} .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_li_match.lean}{AEC/Section11/infra\_11\_10\_li\_match.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The root isomorphism W\_∅ ≃ U\_∅ over X\_∅ from the second assertion for zero axes}{The root isomorphism W\_ U\_ over X\_ from the second assertion for zero axes}}\label{lean:AEC.Section11.infra_11_10_li_root}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_10_li_match} (sections/11-geometric-systems.tex, lines 645--649).}\par\smallskip

The zero-axis systems are the restrictions of X, W, U to the empty set of axes (Lemma 11.5, ); \texttt{hamal0} is the second assertion for zero axes .

\textbf{Theorem} (\texttt{infra\_11\_10\_li\_root}). Root isomorphism of two root-rich leaves over \texttt{X\_∅}, carrying the root marked coordinates .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_li_root.lean}{AEC/Section11/infra\_11\_10\_li\_root.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Leaf isomorphism W ≃ U carrying the marked coordinates to the reserved ones}{Leaf isomorphism W U carrying the marked coordinates to the reserved ones}}\label{lean:AEC.Section11.infra_11_10_tb_leaf_iso}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 649--656 --- proof of Claim 11.10}
The already proved second assertion for
zero axes gives
\[
 W_\varnothing\simeq_{X_\varnothing}U_\varnothing
\]
carrying all root marked coordinates correctly.  At nonroot
labels extend the prescribed matches of marked coordinates to
bijections of the full pieces, whose sizes are $\mu$.
\end{sourcequote}

The isomorphism is returned as a permitted scheme arrow (\texttt{GLSchemeBase.arrow\_exists}, \texttt{permitted\_iff}).

\textbf{Theorem} (\texttt{infra\_11\_10\_tb\_leaf\_iso}). Leaf isomorphism . Two root-rich extensions \texttt{V}, \texttt{U} of \texttt{X} at \texttt{μ} with jointly fresh lists \texttt{mV}, \texttt{mU} of fewer than \texttt{μ} coordinates with the same labels: some permitted scheme arrow \texttt{V → U} carries \texttt{mV} to \texttt{mU}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_tb_leaf_iso.lean}{AEC/Section11/infra\_11\_10\_tb\_leaf\_iso.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 656--659 --- proof of Claim 11.10}
The
first assertion for the present shape extends these maps and
the root isomorphism to an isomorphism $W\simeq U$.
The old nonroot pieces of $X$ need not be fixed in this step.
\end{sourcequote}

\subsubsection{\texorpdfstring{Claim 11.10 at a positive number of axes — counting in the scheme \texttt{G\_L}}{Claim 11.10 at a positive number of axes counting in the scheme G\_L}}\label{lean:AEC.Section11.Claim1110Pos}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 661--669 --- proof of Claim 11.10}
Let $f_W$ be the image of $f$ in $U$.  Two different branches
first separate at a level $\eta$; preservation of diagrams
along their arrows gives different values of
$D(f_W,c_\eta)$ after the two leaf isomorphisms.  Thus the
$2^\epsilon$ images of $f$ lie in different orbits over the
fixed set of at most $\chi$ reserved coordinates.  The
parameter-orbit bound of Lemma~6.1,
applied to the working scheme, is $\chi$ at
these arities, a contradiction.
\end{sourcequote}

one orbit when the lists \texttt{f\_W ⌢ c} have equal \texttt{D}-diagrams in \texttt{U}. At one level this is the orbit relation of structural isomorphisms (\texttt{WorkingScheme.diagram\_iso}), and it is an equivalence (\texttt{diagram\_symm}, \texttt{diagram\_trans}). The former relation used piece-preserving automorphisms of one pointed system, which Lemma 6.1 does not count.

\textbf{Structure} (\texttt{OrbitFamily}). Images of \texttt{f} (indexed by \texttt{ι}) in one object \texttt{U} of the scheme at level \texttt{μ}, over a reserved parameter list of length at most \texttt{χ} .

\textbf{Theorem} (\texttt{orbitFamily\_overflow}). A separated family larger than the diagram cover is impossible. Symmetry and transitivity of \texttt{D}-diagrams turn the cover into an injection from the branches into a set of size at most \texttt{χ}.

\textbf{Definition} (\texttt{treeLevels}). The levels \texttt{η < ϵ} of the binary tree .

\textbf{Definition} (\texttt{freshOcc}). The scheme occurrences of a finite labelled tuple of coordinates of an object of \texttt{G\_L}.

\textbf{Definition} (\texttt{GeometricArrow.toPointedSystemMap}). A pointed geometric arrow is an arrow of Definition 11.1: the named pieces are witnessing partitions (\texttt{IsPointed.piece\_witnessing}) and the arrow carries pieces into pieces.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/Claim1110Pos.lean}{AEC/Section11/Claim1110Pos.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 11.10}{Assembly of the proof of result 11.10}}\label{lean:AEC.Section11.infra_11_10_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1110Pos} (sections/11-geometric-systems.tex, lines 661--669).}\par\smallskip

Claim 11.10, assembled. Zero axes is \texttt{infra\_11\_10\_zero}. At a positive number of axes the claim is proved in the working scheme \texttt{G\_L} of Proposition 11.7 (\texttt{GLSchemeBase the source f} (\texttt{infra\_11\_10\_separating}, Theorem 6.6 in \texttt{G\_L}). A tree of extensions then puts \texttt{2\textasciicircum{}ε} images of \texttt{f} into different diagrams over at most \texttt{χ} reserved parameters (\texttt{infra\_11\_10\_tree}). Lemma 6.1 for the scheme allows only \texttt{χ} diagrams (\texttt{infra\_11\_10\_orbit\_bound}), a contradiction (\texttt{orbitFamily\_overflow}).

\textbf{Theorem} (\texttt{infra\_11\_10\_remaining}). Zero axes are the base change of Proposition 10.7 at its levels.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_10_remaining.lean}{AEC/Section11/infra\_11\_10\_remaining.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 672--675}
For each active $s$, let $p_s^X$ denote the unique fresh singleton
type given by the claim.  Such types exist by the rich extensions
of Proposition~11.6 and categoricity.  Their realizations
lie outside the base vertex, so they are nonalgebraic.
\end{sourcequote}

\subsubsection{\texorpdfstring{Claim 11.11 — the three clauses}{Claim 11.11 the three clauses}}\label{lean:AEC.Section11.Claim1111}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 679--682 --- Claim 11.11}
\textbf{Claim 11.11} (Free lifts preserve freshness).\enspace The free lift of $p_s^X$ along an arrow $X\to V$ is fresh over $V$.
Finite jointly fresh tuples have the product of their singleton
types.  Bounded jointly fresh lists have a unique whole type
specified by their labels and admit all-dominated hulls.
\end{sourcequote}

A free lift of a fresh singleton stays fresh. A finite jointly fresh tuple has the product of its singleton types. A bounded jointly fresh list has one type, and an all-dominated hull.

\textbf{Definition} (\texttt{freshList}). A construction producing a term of \texttt{TupleList W hμ X}.

\textbf{Instance} (\texttt{freshList.finiteEach}). The canonical instance \texttt{(freshList sf hsf FY labs hlabs b).FiniteEach}.

\textbf{Theorem} (\texttt{JointlyFreshIndexed.comp}). A subfamily of a jointly fresh family along an injective reindexing is jointly fresh.

\textbf{Structure} (\texttt{GLSchemeData}). \textasteriskcentered{}\textasteriskcentered{}The scheme \texttt{G\_L the source GLSchemeBase}; at its levels Claim 11.10 holds (the claims are proved in order on the refined levels; ).

\textbf{Definition} (\texttt{G}). The pointed geometric system of an object.

\textbf{Definition} (\texttt{F}). Its face.

\textbf{Definition} (\texttt{P}). Its pointing.

\textbf{Definition} (\texttt{FreeLiftFresh}). The free lift of a fresh singleton at an active label stays fresh (in \texttt{G\_L the source JointlyFreshSome the source q.host the source p\textasciicircum{}X\_s} is still presented by a realization fresh against the named pieces of \texttt{p.host} (Claim 11.10 makes every fresh realization have that type).

\textbf{Definition} (\texttt{FiniteFreshProduct}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{BoundedFreshHull}). A bounded jointly fresh list has one type over the base and an all-dominated hull.

\textbf{Theorem} (\texttt{FreeLiftFresh.mono}). Under the hypotheses displayed in its signature, \texttt{FreeLiftFresh K S W Gd T' hT'}.

\textbf{Theorem} (\texttt{FiniteFreshProduct.mono}). Under the hypotheses displayed in its signature, \texttt{FiniteFreshProduct K S W Gd T' hT'}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/Claim1111.lean}{AEC/Section11/Claim1111.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The fresh singleton type at an active label is unique (Claim 11.10 for one coordinate)}{The fresh singleton type at an active label is unique (Claim 11.10 for one coordinate)}}\label{lean:AEC.Section11.infra_11_11_fresh_one}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1111} (sections/11-geometric-systems.tex, lines 679--682).}\par\smallskip

This module establishes the following: the fresh singleton type at an active label is unique (Claim 11.10 for one coordinate).

\textbf{Theorem} (\texttt{infra\_11\_11\_fresh\_one}). Two fresh singletons over \texttt{X} with the same active label have the same type over \texttt{X}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_fresh_one.lean}{AEC/Section11/infra\_11\_11\_fresh\_one.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 11.11}{Assembly of the proof of result 11.11}}\label{lean:AEC.Section11.infra_11_11_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1111} (sections/11-geometric-systems.tex, lines 679--682).}\par\smallskip

Claim 11.11.

\textbf{Theorem} (\texttt{infra\_11\_11\_remaining}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass W.eligible T ∧ ∃ hT : Tail W.eligible T, FreeLiftFresh K S W Gd T hT ∧ FiniteFreshProduct K S W Gd T hT ∧ BoundedFreshHull K S W Gd T hT}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_remaining.lean}{AEC/Section11/infra\_11\_11\_remaining.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Joint isomorphisms of tiled presentations}{Joint isomorphisms of tiled presentations}}\label{lean:AEC.Section11.TiledIsomorphism}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 686--696 --- proof of Claim 11.11}
\emph{Proof.}\enspace Let $a$ realize the free lift in an extension $Y$ of $V$.
If $a$ is not fresh, finite character gives a finite tuple
$c\subseteq P(V_s)$ with
\[
 a\in\cl\bigl(c\cup D_s(Y)\bigr).
\]
This condition is invariant under system isomorphisms and is
therefore determined by the bounded diagram of $(a,c)$ in $Y$.
Its witnesses in lower vertices need not lie in $V$; the
isomorphism-invariant condition itself is what the diagram
records.
\end{sourcequote}

The slot maps are shared by all vertices. Proposition 11.6 supplies arrows in both directions; functoriality, rather than vertexwise orbit comparisons, proves that they are inverse and simultaneously carry any chosen family of support terms.

\textbf{Definition} (\texttt{ofSlotIso}). A construction producing a term of \texttt{TiledOrders.Embedding d d'}.

\textbf{Theorem} (\texttt{ofSlotIso\_inverse}). Under the hypotheses displayed in its signature, \texttt{(ofSlotIso (fun i => (b i).symm) (fun i => (t i).symm)).vertexMap s ((ofSlotIso b t).vertexMap s x) = x}.

\textbf{Theorem} (\texttt{ofSlotIso\_trans\_inverse}). Under the hypotheses displayed in its signature, \texttt{((ofSlotIso b t).vertexMap s).trans ((ofSlotIso (fun i => (b i).symm) (fun i => (t i).symm)).vertexMap s) = (OrderIso.refl (d.Vertex s)).toOrderEmbedding}.

\textbf{Theorem} (\texttt{exists\_inverse\_arrows}). Inverse slot maps induce inverse actual arrows, including the partition-extension condition, not just a family of vertex isomorphisms.

\textbf{Theorem} (\texttt{exists\_inverse\_arrows\_matching}). A single pair of system arrows matches all chosen terms, even when their supports occur in different vertices. The same slot maps must be used for every occurrence.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/TiledIsomorphism.lean}{AEC/Section11/TiledIsomorphism.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Finite character: a dependence of a on P(V\_s) ∪ D\_s(Y) is witnessed by a finite tuple c ⊆ P(V\_s)}{Finite character: a dependence of a on P(V\_s) D\_s(Y) is witnessed by a finite tuple c P(V\_s)}}\label{lean:AEC.Section11.infra_11_11_fl_finite_char}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.TiledIsomorphism} (sections/11-geometric-systems.tex, lines 686--696).}\par\smallskip

Route: InClosure is witnessed by a finite set; its part in the image of P(V\_s) is listed by preimages.

\textbf{Theorem} (\texttt{infra\_11\_11\_fl\_finite\_char}). Finite character of the closure .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_fl_finite_char.lean}{AEC/Section11/infra\_11\_11\_fl\_finite\_char.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Let a realize the free lift in an extension Y of V}{Let a realize the free lift in an extension Y of V}}\label{lean:AEC.Section11.infra_11_11_free_lift}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.TiledIsomorphism} (sections/11-geometric-systems.tex, lines 686--696).}\par\smallskip

This module establishes the following: Let a realize the free lift in an extension Y of V.

\textbf{Theorem} (\texttt{infra\_11\_11\_free\_lift}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass W.eligible T ∧ ∃ hT : Tail W.eligible T, FreeLiftFresh K S W Gd T hT}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_free_lift.lean}{AEC/Section11/infra\_11\_11\_free\_lift.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 698--702 --- proof of Claim 11.11}
Put $m=|c|+1$, and choose an $m$-tuple $b$ jointly fresh over
$X$, all at label $s$.  Every singleton marginal is $p_s^X$ by
Claim~11.10.  Take a sufficiently long
bounded family of approximations, inside $X$, for
$\tp(b/X)$, as in Lemma~6.9.
\end{sourcequote}

\subsubsection{\texorpdfstring{A fresh coordinate is a point, independent over the image of any set of points of the base together with the …}{A fresh coordinate is a point, independent over the image of any set of points of the base together with the ...}}\label{lean:AEC.Section11.infra_11_11_fl_fresh_free}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 703--709 --- proof of Claim 11.11}
By the support-copy construction in that Lemma, every
approximating tuple has the same diagram as
$b$ without parameters, and is consequently independent
modulo $D_s(X)$.  In the free lift to $V$, each coordinate has
the same marginal as $a$.  For each coordinate, the majority
estimate gives the diagram of $(a,c)$ outside a uniformly
bounded set of approximation indices.
\end{sourcequote}

This module establishes the following: a fresh coordinate is a point, independent over the image of any set of points of the base together with the lower span.

\textbf{Theorem} (\texttt{infra\_11\_11\_fl\_fresh\_free}). A coordinate fresh over \texttt{X} at the active label \texttt{s} (in a complementary piece) is a point of \texttt{Y\_s} outside \texttt{cl(g[A] ∪ D\_s(Y))} for every set \texttt{A} of points of \texttt{X\_s} .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_fl_fresh_free.lean}{AEC/Section11/infra\_11\_11\_fl\_fresh\_free.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The free lift's coordinate is independent over cl(P(V\_s) ∪ D\_s(Y)): finite character, comparison tuples, …}{The free lift's coordinate is independent over cl(P(V\_s) D\_s(Y)): finite character, comparison tuples, ...}}\label{lean:AEC.Section11.infra_11_11_fl_indep}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_11_fl_fresh_free} (sections/11-geometric-systems.tex, lines 703--709).}\par\smallskip

Assembly of fl\_finite\_char, fl\_approx, fl\_iso\_closure, fl\_rank.

\textbf{Definition} (\texttt{FreeLiftIndep}). Single-label freshness of the free lift .

\textbf{Theorem} (\texttt{infra\_11\_11\_fl\_indep}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass W.eligible T ∧ ∃ hT : Tail W.eligible T, FreeLiftIndep K S W Gd T hT}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_fl_indep.lean}{AEC/Section11/infra\_11\_11\_fl\_indep.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The majority estimate for the free lift: outside at most |Z| + ℵ₀ approximation indices, the pushed …}{The majority estimate for the free lift: outside at most |Z| + aleph0 approximation indices, the pushed ...}}\label{lean:AEC.Section11.infra_11_11_fl_majority}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_11_fl_fresh_free} (sections/11-geometric-systems.tex, lines 703--709).}\par\smallskip

This module establishes the following: the majority estimate for the free lift: outside at most |Z| + ℵ₀ approximation indices, the pushed approximating tuple has, with a bounded query Z in V, the diagram of the free lift with Z.

\textbf{Theorem} (\texttt{infra\_11\_11\_fl\_majority}). Majority estimate : a query \texttt{Z} in \texttt{V} is moved to a query \texttt{Z0} in \texttt{X} (\texttt{infra\_610s\_ta\_move}); the tied free lift answers \texttt{Z} as \texttt{p} answers \texttt{Z0}, and all but \texttt{|Z| + ℵ₀} approximating tuples answer \texttt{Z0} as \texttt{p} does.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_fl_majority.lean}{AEC/Section11/infra\_11\_11\_fl\_majority.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The free lift has the diagram of the original type without parameters}{The free lift has the diagram of the original type without parameters}}\label{lean:AEC.Section11.infra_11_11_fl_value_diag}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_11_fl_fresh_free} (sections/11-geometric-systems.tex, lines 703--709).}\par\smallskip

This module establishes the following: the free lift has the diagram of the original type without parameters.

\textbf{Theorem} (\texttt{infra\_11\_11\_fl\_value\_diag}). The tied free lift, queried on the empty parameter list, has the parameter-free diagram of the type .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_fl_value_diag.lean}{AEC/Section11/infra\_11\_11\_fl\_value\_diag.lean}}\par\smallskip

\subsubsection{\texorpdfstring{From a family of more than ℵ₀ tuples of which, over every finite set of points, all but ℵ₀ are points outside …}{From a family of more than aleph0 tuples of which, over every finite set of points, all but aleph0 are points outside ...}}\label{lean:AEC.Section11.infra_11_11_fl_choose}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 709--713 --- proof of Claim 11.11}
Choose the family
longer than the union of these finitely many exceptional sets.
One approximating tuple $(a_1,\ldots,a_m)$ is independent
modulo $D_s(X)$ and has, coordinate by coordinate, the required
diagram with $c$ in $V$.
\end{sourcequote}

This module establishes the following: from a family of more than ℵ₀ tuples of which, over every finite set of points, all but ℵ₀ are points outside its relative closure, choose m of them, avoiding a countable set of indices, that are distinct and independent over D\_s.

\textbf{Theorem} (\texttt{infra\_11\_11\_fl\_choose}). Choice of a common good index set .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_fl_choose.lean}{AEC/Section11/infra\_11\_11\_fl\_choose.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Equal bounded G\_L-diagrams at one level give a pointed system isomorphism of the faces, agreeing with a …}{Equal bounded G\_L-diagrams at one level give a pointed system isomorphism of the faces, agreeing with a ...}}\label{lean:AEC.Section11.infra_11_11_fl_iso_of_diag}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 715--722 --- proof of Claim 11.11}
Since $X\to V$ is an arrow, this tuple remains independent
modulo $D_s(V)$.  The comparison just obtained is an equality of
$\mathcal G_L$-diagrams,
\[
 D_{\mathcal G_L}(a,c;Y)=D_{\mathcal G_L}(a_i,c;V).
\]
The established working package therefore gives a system isomorphism
$F_i:Y\cong V$ taking $a$ to $a_i$ and fixing the displayed tuple $c$.
\end{sourcequote}

This module establishes the following: equal bounded G\_L-diagrams at one level give a pointed system isomorphism of the faces, agreeing with a structural isomorphism carrying the one list to the other.

\textbf{Theorem} (\texttt{infra\_11\_11\_fl\_iso\_of\_diag}). Diagram equality of bounded lists in two objects of one level gives a structural isomorphism (\texttt{W.diagram\_iso}), which is permitted, hence an arrow of Definition 11.1 of the faces, bijective at every vertex .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_fl_iso_of_diag.lean}{AEC/Section11/infra\_11\_11\_fl\_iso\_of\_diag.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A pointed geometric arrow carries a finite set independent over D\_s to one independent over D\_s}{A pointed geometric arrow carries a finite set independent over D\_s to one independent over D\_s}}\label{lean:AEC.Section11.infra_11_11_fl_push_indep}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_11_fl_iso_of_diag} (sections/11-geometric-systems.tex, lines 715--722).}\par\smallskip

This module establishes the following: a pointed geometric arrow carries a finite set independent over D\_s to one independent over D\_s.

\textbf{Theorem} (\texttt{infra\_11\_11\_fl\_push\_indep}). Independence modulo the lower span moves along an arrow .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_fl_push_indep.lean}{AEC/Section11/infra\_11\_11\_fl\_push\_indep.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Approximations: for a finite c ⊆ P(V\_s) with a ∈ cl(c ∪ D\_s(Y)), an m-tuple (m = |c|+1) in V independent over …}{Approximations: for a finite c P(V\_s) with a cl(c D\_s(Y)), an m-tuple (m = |c|+1) in V independent over ...}}\label{lean:AEC.Section11.infra_11_11_fl_approx}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_11_fl_iso_of_diag} (sections/11-geometric-systems.tex, lines 715--722).}\par\smallskip

Lemma 6.9 for an arbitrary working scheme is the existing infra\_69s\_exists\_seq (Section 6), so no copy of lemma\_6\_9 is needed. This is the Lemma 6.9 support-copy / majority / working-package core of the proof; it also shows the lift's value is a point (in P(Y\_s)), a diagram property. To be split further (fresh m-tuple from Proposition 11.6 rich extensions; Lemma 6.9 approximation family; majority with a common index; diagram equality to structural iso by W.diagram\_iso; independence transfer along X → V).

\textbf{Definition} (\texttt{SchemeFace.flaOcc}). A construction producing a term of \texttt{Occurrence K S (W.asSystem hμ X)}.

\textbf{Theorem} (\texttt{fla\_mk\_sub}). Under the hypotheses displayed in its signature, \texttt{\#α ≤ \#\{b // Q b\}}.

\textbf{Theorem} (\texttt{fla\_cast\_trans}). Under the hypotheses displayed in its signature, \texttt{castCarrier e2 (castCarrier e1 w) = castCarrier (e1.trans e2) w}.

\textbf{Theorem} (\texttt{fla\_cast\_self}). Under the hypotheses displayed in its signature, \texttt{castCarrier e w = w}.

\textbf{Theorem} (\texttt{fla\_cast\_inj}). Under the hypotheses displayed in its signature, \texttt{x = y}.

\textbf{Theorem} (\texttt{fla\_occOf\_cast}). Under the hypotheses displayed in its signature, \texttt{F.flaOcc t (castCarrier e (F.carrier w z)) = ⟨w, z⟩}.

\textbf{Theorem} (\texttt{fla\_occOf\_inj}). The face occurrence of a coordinate determines the coordinate.

\textbf{Theorem} (\texttt{fla\_occ\_coord}). A coordinate is the transported carrier image of its face occurrence.

\textbf{Theorem} (\texttt{fla\_face\_occ}). A vertex map agreeing with a scheme arrow through the faces maps face occurrences to the scheme images.

\textbf{Theorem} (\texttt{fla\_geo\_occ}). Under the hypotheses displayed in its signature, \texttt{Fy.flaOcc t (g.onVertex t x) = sf.mapOcc (Fx.flaOcc t x)}.

\textbf{Theorem} (\texttt{fla\_iso}). \texttt{infra\_11\_11\_fl\_iso\_of\_diag} read on face occurrences, for a host whose level is equal to that of the target.

\textbf{Definition} (\texttt{FreeLiftApprox}). The comparison tuples of the proof of Claim 11.11 .

\textbf{Theorem} (\texttt{infra\_11\_11\_fl\_approx}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass W.eligible T ∧ ∃ hT : Tail W.eligible T, FreeLiftApprox K S W Gd T hT}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_fl_approx.lean}{AEC/Section11/infra\_11\_11\_fl\_approx.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A vertex-bijective arrow of G\_L carries D\_s(Y) onto D\_s(V) and closure membership over it}{A vertex-bijective arrow of G\_L carries D\_s(Y) onto D\_s(V) and closure membership over it}}\label{lean:AEC.Section11.infra_11_11_fl_iso_closure}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 723--728 --- proof of Claim 11.11}
It carries every lower vertex onto its counterpart and preserves the
pointed closure, so $F_i[D_s(Y)]=D_s(V)$.  Transporting the dependence
witness gives $a_i\in\cl(c\cup D_s(V))$ for every $i$.  The latter
flat has relative rank at most $|c|$, whereas the tuple has
relative rank $m>|c|$.  This contradiction proves that the
free lift is fresh.
\end{sourcequote}

Route: independence is point independence (IsPointed.indep\_eq), preserved by strong pointed maps (pointIndep\_map\_iff); RelativeSpan is carried by GeometricArrow.image\_relativeSpan-style arguments with bijectivity at the lower vertices.

\textbf{Theorem} (\texttt{infra\_11\_11\_fl\_iso\_closure}). Transport of a dependence witness along a vertex-bijective arrow .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_fl_iso_closure.lean}{AEC/Section11/infra\_11\_11\_fl\_iso\_closure.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A pointed system map carries points to points}{A pointed system map carries points to points}}\label{lean:AEC.Section11.infra_11_11_fl_point_map}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_11_fl_iso_closure} (sections/11-geometric-systems.tex, lines 723--728).}\par\smallskip

This module establishes the following: a pointed system map carries points to points.

\textbf{Theorem} (\texttt{infra\_11\_11\_fl\_point\_map}). A pointed system map carries points of a vertex to points .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_fl_point_map.lean}{AEC/Section11/infra\_11\_11\_fl\_point\_map.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A pointed system map bijective at every vertex reflects relative closure}{A pointed system map bijective at every vertex reflects relative closure}}\label{lean:AEC.Section11.infra_11_11_fl_closure_reflect}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_11_fl_iso_closure} (sections/11-geometric-systems.tex, lines 723--728).}\par\smallskip

This module establishes the following: a pointed system map bijective at every vertex reflects relative closure.

\textbf{Theorem} (\texttt{infra\_11\_11\_fl\_closure\_reflect}). A vertexwise bijective pointed system map reflects membership in \texttt{cl(A ∪ D\_s) the source F[D\_s(Y)] = D\_s(V)}).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_fl_closure_reflect.lean}{AEC/Section11/infra\_11\_11\_fl\_closure\_reflect.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Adding a point outside cl(A ∪ D\_s) to a finite set independent over D\_s keeps it independent over D\_s}{Adding a point outside cl(A D\_s) to a finite set independent over D\_s keeps it independent over D\_s}}\label{lean:AEC.Section11.infra_11_11_fl_indep_insert}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_11_fl_iso_closure} (sections/11-geometric-systems.tex, lines 723--728).}\par\smallskip

This module establishes the following: adding a point outside cl(A ∪ D\_s) to a finite set independent over D\_s keeps it independent over D\_s.

\textbf{Theorem} (\texttt{infra\_11\_11\_fl\_indep\_insert}). Exchange step for relative independence .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_fl_indep_insert.lean}{AEC/Section11/infra\_11\_11\_fl\_indep\_insert.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Rank: |c|+1 distinct coordinates independent over D\_s(V) cannot all lie in cl(c ∪ D\_s(V))}{Rank: |c|+1 distinct coordinates independent over D\_s(V) cannot all lie in cl(c D\_s(V))}}\label{lean:AEC.Section11.infra_11_11_fl_rank}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_11_fl_iso_closure} (sections/11-geometric-systems.tex, lines 723--728).}\par\smallskip

Route: the point matroid of the vertex contracted by D\_s(V) (IsPointed.mat, indepOver\_iff); an independent set inside the closure of c has at most |c| elements.

\textbf{Theorem} (\texttt{infra\_11\_11\_fl\_rank}). The relative-rank contradiction .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_fl_rank.lean}{AEC/Section11/infra\_11\_11\_fl\_rank.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A type identification of pointed geometric systems over the base is a Galois-type}{A type identification of pointed geometric systems over the base is a Galois-type}}\label{lean:AEC.Section11.infra_11_11_type_bridge}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_11_fl_iso_closure} (sections/11-geometric-systems.tex, lines 723--728).}\par\smallskip

This module establishes the following: a type identification of pointed geometric systems over the base is a Galois-type.

\textbf{Theorem} (\texttt{infra\_11\_11\_bridge\_cast}). Two transports along vertex-label equalities, through two composable vertex maps.

\textbf{Theorem} (\texttt{infra\_11\_11\_occ\_map}). A scheme arrow agreeing with a vertex map \texttt{φ} of the faces carries the scheme occurrence of a coordinate to the scheme occurrence of its image.

\textbf{Theorem} (\texttt{infra\_11\_11\_type\_bridge}). Claim 11.10's pointed type identification, read in the scheme \texttt{G\_L}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_type_bridge.lean}{AEC/Section11/infra\_11\_11\_type\_bridge.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Re-piecing a geometric system (statement audit helper)}{Re-piecing a geometric system (statement audit helper)}}\label{lean:AEC.Section11.Repiece}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 730--734 --- proof of Claim 11.11}
Realize a finite product successively by free lifts along a
chain of extensions.  The assertion just proved puts each
new coordinate in a complementary piece over the preceding
system.  Extending pieces along the chain makes the whole
tuple jointly fresh over $X$.
\end{sourcequote}

\texttt{GeometricSystem.repiece Y P} keeps every vertex, map and independence predicate of \texttt{Y} and replaces the pieces by \texttt{P}. The identity is an arrow \texttt{Y.repiece P → Y} when \texttt{P ⊆ Y.piece}, and an arrow \texttt{f : X → Y} factors through \texttt{Y.repiece (f '' X.piece)} with no complementary pieces.

\textbf{Definition} (\texttt{GeometricSystem.repiece}). \texttt{Y} with its pieces replaced by \texttt{P}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/Repiece.lean}{AEC/Section11/Repiece.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A coordinate independent over cl(P(X\_s) ∪ D\_s(Y)) is fresh for some extension of the pieces (Lemma 11.4)}{A coordinate independent over cl(P(X\_s) D\_s(Y)) is fresh for some extension of the pieces (Lemma 11.4)}}\label{lean:AEC.Section11.infra_11_11_fl_some_of_indep}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Repiece} (sections/11-geometric-systems.tex, lines 730--734).}\par\smallskip

Route: at every label extend the image of the pieces of X to a relative basis over D\_t(Y) (infra\_11\_4\_extend\_relbasis; arrows preserve relative independence, ), at s also containing x; relative bases form a witnessing partition (Lemma114Replace / infra\_11\_4\_assemble).

\textbf{Theorem} (\texttt{infra\_11\_11\_fl\_some\_of\_indep}). Single-label freshness gives Definition 11.8 freshness .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_fl_some_of_indep.lean}{AEC/Section11/infra\_11\_11\_fl\_some\_of\_indep.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The invariant of the chain realizing a finite product by successive free lifts}{The invariant of the chain realizing a finite product by successive free lifts}}\label{lean:AEC.Section11.infra_11_11_pp_chain_def}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Repiece} (sections/11-geometric-systems.tex, lines 730--734).}\par\smallskip

\texttt{infra\_11\_11\_ppChain ... k labs b} says: some extension \texttt{Y'} of \texttt{X} (pointed, faces agreeing) carries coordinates \texttt{c} with the labels of \texttt{b}, jointly fresh over \texttt{X}, whose tuple over \texttt{X} is the tied finite product of the singleton types of \texttt{b} (the joint is the tuple of \texttt{c} itself, coordinates identified by the identity).

\textbf{Definition} (\texttt{infra\_11\_11\_ppChain}). The chain invariant of Claim 11.11's product clause.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_pp_chain_def.lean}{AEC/Section11/infra\_11\_11\_pp\_chain\_def.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The levels of Claim 11.11 are refined so that same-level tied free lifts (Theorem 6.10) exist}{The levels of Claim 11.11 are refined so that same-level tied free lifts (Theorem 6.10) exist}}\label{lean:AEC.Section11.infra_11_11_pp_levels}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Repiece} (sections/11-geometric-systems.tex, lines 730--734).}\par\smallskip

\texttt{infra\_11\_11\_product\_pos} took an arbitrary tail \texttt{T}, but realizing a product "successively by free lifts" needs the free lifts of Theorem 6.10 to exist at the level, which \texttt{general\_theorem\_6\_10\_scheme} gives only on its own refined subclass. \texttt{TiedLiftLevels W T} is that existence clause at one level; \texttt{infra\_11\_11\_pp\_levels} refines any eligible subclass to one where it holds, and \texttt{infra\_11\_11\_remaining} chooses its levels inside it. No paper statement changes.

\textbf{Definition} (\texttt{TiedLiftLevels}). Same-level existence of tied free lifts (Theorem 6.10) at every level of \texttt{T} (at equal levels \texttt{General.IsTiedFreeMixed} is \texttt{General.IsTiedFree}).

\textbf{Theorem} (\texttt{infra\_11\_11\_pp\_levels}). Every eligible subclass refines to one carrying same-level tied free lifts.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_pp_levels.lean}{AEC/Section11/infra\_11\_11\_pp\_levels.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A tied free lift stays a tied free lift when its host is pushed along a permitted arrow (the diagrams of …}{A tied free lift stays a tied free lift when its host is pushed along a permitted arrow (the diagrams of ...}}\label{lean:AEC.Section11.infra_11_11_pp_push}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Repiece} (sections/11-geometric-systems.tex, lines 730--734).}\par\smallskip

The free lift given by Theorem 6.10 sits in a host whose named pieces need not extend those of the base; \texttt{infra\_11\_11\_pp\_present} moves the host along a permitted arrow to a re-pieced copy, and this lemma carries the tied free lift along. Tied freeness (\texttt{General.IsTiedFree}) is a family of diagram equalities in the host, so it survives \texttt{W.diagram\_preserved} and \texttt{W.diagram\_trans}.

\textbf{Theorem} (\texttt{infra\_11\_11\_pp\_push}). Pushing the host of a tied free lift along a permitted arrow keeps it a tied free lift.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_pp_push.lean}{AEC/Section11/infra\_11\_11\_pp\_push.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Re-present the host of an arrow V → H with pieces chosen to extend the image of the pieces of V (Lemma 11.4), …}{Re-present the host of an arrow V H with pieces chosen to extend the image of the pieces of V (Lemma 11.4), ...}}\label{lean:AEC.Section11.infra_11_11_pp_present}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Repiece} (sections/11-geometric-systems.tex, lines 730--734).}\par\smallskip

A permitted arrow of \texttt{G\_L} is a \texttt{PointedSystemMap} (some witnessing partition R of V extends to some Q of H), while freshness over V (\texttt{JointlyFreshIndexed}) is read against the named pieces of V. Route: re-piece V by R and H by Q, so the map is a piece-carrying arrow with complementary pieces Q \textbackslash{} f(R); \texttt{infra\_11\_10\_tb\_exchange} (Lemma 11.4, "Replacing H\_s by any basis of the same flat over its lower span") makes f(named pieces of V) ∪ (Q \textbackslash{} f(R)) a witnessing partition of H, of size μ at each label; \texttt{Gd.realize} gives an object H' presenting H with these pieces and \texttt{Gd.arrow\_exists} the scheme arrow H → H'. Needs \texttt{hD}, \texttt{hls0} (the point matroids of Lemma 11.4); Claim 11.11's assembly \texttt{infra\_11\_11\_remaining} already has them.

\textbf{Theorem} (\texttt{infra\_11\_11\_pp\_present}). Re-presentation of the host of a permitted arrow so that the arrow carries the named pieces of its source into the named pieces of the new host .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_pp_present.lean}{AEC/Section11/infra\_11\_11\_pp\_present.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A list fresh for some extension of the pieces (Definition 11.8) becomes fresh against the named pieces after …}{A list fresh for some extension of the pieces (Definition 11.8) becomes fresh against the named pieces after ...}}\label{lean:AEC.Section11.infra_11_11_pp_refresh}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Repiece} (sections/11-geometric-systems.tex, lines 730--734).}\par\smallskip

Route: re-piece the host by the witnessing partition Q (\texttt{GeometricSystem.repiece}, \texttt{IsPointed.repiece}), realize it (\texttt{Gd.realize}), the scheme arrow by \texttt{Gd.arrow\_exists}; the complementary pieces are carried by the realizing vertex bijections.

\textbf{Theorem} (\texttt{infra\_11\_11\_pp\_refresh}). Re-present the host of a list fresh for some extension of the pieces, so that the list is fresh against the named pieces of the new host .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_pp_refresh.lean}{AEC/Section11/infra\_11\_11\_pp\_refresh.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The assertion just proved puts each new coordinate in a complementary piece over the preceding system}{The assertion just proved puts each new coordinate in a complementary piece over the preceding system}}\label{lean:AEC.Section11.infra_11_11_pp_lift}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Repiece} (sections/11-geometric-systems.tex, lines 730--734).}\par\smallskip

Reason: \texttt{hlift} gives a tied free lift \texttt{qB} whose inclusion \texttt{Y' → qB.host the source FreeLiftFresh} reads freshness against the named pieces and needs a piece-carrying \texttt{GeometricArrow}. Route: \texttt{cases qB}, \texttt{subst} its level; \texttt{pp\_present} re-presents the host (pieces re-chosen by Lemma 11.4); \texttt{pp\_push} moves the tied free lift there; \texttt{hfree} (the first assertion of Claim 11.11) gives freshness of its value for some extension of the pieces (Definition 11.8, \texttt{JointlyFreshSome}; \texttt{pp\_refresh} re-presents the host by that extension and \texttt{pp\_push} moves the lift again, giving the named-piece freshness of \texttt{d}; the reindexing \texttt{PUnit ≃ qB.idx} is handled pointwise on the anchored lists.

\textbf{Theorem} (\texttt{infra\_11\_11\_pp\_lift}). Under the hypotheses displayed in its signature, \texttt{∃ (Y'' : W.Object μ (Tail.mem hT hμ)) (g : SystemArrow K S (W.asSystem \_ Y') (W.asSystem \_ Y'')) (hg : W.permitted (X := Y') (Y := Y'') g) (geo'' : GeometricArrow K …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_pp_lift.lean}{AEC/Section11/infra\_11\_11\_pp\_lift.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Extending pieces along the chain makes the whole tuple jointly fresh over X}{Extending pieces along the chain makes the whole tuple jointly fresh over X}}\label{lean:AEC.Section11.infra_11_11_pp_fresh_extend}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Repiece} (sections/11-geometric-systems.tex, lines 730--734).}\par\smallskip

- note: route: \texttt{infra\_11\_10\_tb\_fresh\_stack} stacks the two piece extensions (pieces of \texttt{X} in \texttt{V} with extra \texttt{C}, pieces of \texttt{V} in \texttt{V'} with extra \texttt{C'}) into one over \texttt{X} with extra \texttt{kg '' C ∪ C'}; the old coordinates go to \texttt{kg '' C}, the new one lies in \texttt{C'}; distinctness: \texttt{kg} is injective at each vertex (an embedding) and \texttt{kg '' C} is disjoint from \texttt{C'}.

\textbf{Theorem} (\texttt{infra\_11\_11\_pp\_fresh\_extend}). Under the hypotheses displayed in its signature, \texttt{JointlyFreshIndexed gc labs hlabs (Fin.lastCases (motive := fun i => (V'.vertex (labs i)).carrier) d (fun i => kg.onVertex (labs i.castSucc) (c i)))}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_pp_fresh_extend.lean}{AEC/Section11/infra\_11\_11\_pp\_fresh\_extend.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Realize a finite product successively by free lifts: one more factor of the tied product}{Realize a finite product successively by free lifts: one more factor of the tied product}}\label{lean:AEC.Section11.infra_11_11_pp_prod_extend}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Repiece} (sections/11-geometric-systems.tex, lines 730--734).}\par\smallskip

- note: route: \texttt{IsFiniteProductTied (k+1)} unfolds with \texttt{left} the old tuple of \texttt{c} over \texttt{X} (host \texttt{Y'}, by \texttt{hprev}), \texttt{IsProductTied} with \texttt{x := left} (SameGaloisType.refl) and \texttt{y} the lifted coordinate (\texttt{hlift}); the joint \texttt{x.join y} and the new tuple of \texttt{Fin.lastCases d (geo'' ∘ c)} have the same host \texttt{Y''} and the same values (\texttt{infra\_11\_11\_occ\_map} for the old coordinates), so they have one type by the identity arrows. Indices are matched by \texttt{finSumFinEquiv}-style equivalences through simp lemmas.

\textbf{Theorem} (\texttt{infra\_11\_11\_pp\_prod\_extend}). Under the hypotheses displayed in its signature, \texttt{General.IsFiniteProductTied (k + 1) (fun i => (freshList sf hsf (Gd.F Y) (fun j : ULift.\{u\} (Fin (k + 1)) => labs j.down) (fun j => hlabs j.down) (fun j => b …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_pp_prod_extend.lean}{AEC/Section11/infra\_11\_11\_pp\_prod\_extend.lean}}\par\smallskip

\subsubsection{\texorpdfstring{One link of the chain: a tied free lift of the next singleton type to the preceding extension, fresh over it, …}{One link of the chain: a tied free lift of the next singleton type to the preceding extension, fresh over it, ...}}\label{lean:AEC.Section11.infra_11_11_pp_step}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Repiece} (sections/11-geometric-systems.tex, lines 730--734).}\par\smallskip

Original route: \texttt{hlift} (Theorem 6.10 at the level) gives the tied free lift \texttt{y} of the singleton type of \texttt{b (last k)} along \texttt{sf' : X → Y'}; \texttt{hfree} (the first assertion of Claim 11.11) makes it fresh over \texttt{Y'}; \texttt{infra\_11\_10\_tb\_fresh\_stack} stacks the pieces; \texttt{IsProductTied} holds with \texttt{x} the old tuple and \texttt{y} the lift.

\textbf{Theorem} (\texttt{infra\_11\_11\_pp\_step}). Under the hypotheses displayed in its signature, \texttt{infra\_11\_11\_ppChain K S W Gd X Y sf hsf (k + 1) labs hlabs b}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_pp_step.lean}{AEC/Section11/infra\_11\_11\_pp\_step.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The whole chain, by induction on the length of the tuple}{The whole chain, by induction on the length of the tuple}}\label{lean:AEC.Section11.infra_11_11_pp_chain}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Repiece} (sections/11-geometric-systems.tex, lines 730--734).}\par\smallskip

- note: induction on k: the empty tuple is its own empty product in Y; each further coordinate is one \texttt{infra\_11\_11\_pp\_step}.

\textbf{Theorem} (\texttt{infra\_11\_11\_pp\_chain}). Under the hypotheses displayed in its signature, \texttt{∀ (k : ℕ) (labs : Fin k → Finset (Fin n)) (hlabs : ∀ i, labs i ∈ L) (b : ∀ i, ((Gd.G Y).vertex (labs i)).carrier), JointlyFreshIndexed geo labs hlabs b → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_pp_chain.lean}{AEC/Section11/infra\_11\_11\_pp\_chain.lean}}\par\smallskip

\subsubsection{\texorpdfstring{11 product zero}{11 product zero}}\label{lean:AEC.Section11.infra_11_11_product_zero}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Repiece} (sections/11-geometric-systems.tex, lines 730--734).}\par\smallskip

The empty jointly fresh tuple is the empty product: the identity arrow on the target identifies the empty tuple with itself.

\textbf{Theorem} (\texttt{infra\_11\_11\_product\_zero}). Under the hypotheses displayed in its signature, \texttt{∃ (joint : TupleOver K S W (Tail.mem hT hμ) X) (E : (Σ i : Fin k, ((freshList sf hsf (Gd.F Y) (fun j : ULift.\{u\} (Fin k) => labs j.down) (fun j => hlabs j.down) (fun j …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_product_zero.lean}{AEC/Section11/infra\_11\_11\_product\_zero.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Claim 11.10 then says that every jointly fresh finite tuple has this product type (II)}{Claim 11.10 then says that every jointly fresh finite tuple has this product type (II)}}\label{lean:AEC.Section11.infra_11_11_product_pos}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Repiece} (sections/11-geometric-systems.tex, lines 730--734).}\par\smallskip

This module establishes the following: Claim 11.10 then says that every jointly fresh finite tuple has this product type.

\textbf{Theorem} (\texttt{infra\_11\_11\_product\_pos}). Under the hypotheses displayed in its signature, \texttt{∃ (joint : TupleOver K S W (Tail.mem hT hμ) X) (E : (Σ i : Fin k, ((freshList sf hsf (Gd.F Y) (fun j : ULift.\{u\} (Fin k) => labs j.down) (fun j => hlabs j.down) (fun j …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_product_pos.lean}{AEC/Section11/infra\_11\_11\_product\_pos.lean}}\par\smallskip

\subsubsection{\texorpdfstring{11 product}{11 product}}\label{lean:AEC.Section11.infra_11_11_product}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Repiece} (sections/11-geometric-systems.tex, lines 730--734).}\par\smallskip

Realize a finite product successively by free lifts along a chain of extensions. The empty tuple is the empty product. A nonempty tuple is a separate tip.

\textbf{Theorem} (\texttt{infra\_11\_11\_product}). Under the hypotheses displayed in its signature, \texttt{FiniteFreshProduct K S W Gd T hT}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_product.lean}{AEC/Section11/infra\_11\_11\_product.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A bounded jointly fresh list is consequently product-independent in the sense of}{A bounded jointly fresh list is consequently product-independent in the sense of}}\label{lean:AEC.Section11.infra_11_11_fresh_pi}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 734--740 --- proof of Claim 11.11}
Claim~11.10
then says that every jointly fresh finite tuple has this
product type.  A bounded jointly fresh list is consequently
product-independent in the sense of
Theorem~7.13.  That theorem gives
its unique whole type and its witnessing free chains; its
all-dominated-hull conclusion gives existence over the list.
\end{sourcequote}

This module establishes the following: A bounded jointly fresh list is consequently product-independent in the sense of.

\textbf{Theorem} (\texttt{infra\_11\_11\_fresh\_pi}). A jointly fresh list is product-independent (Definition 7.10, tied) over the base.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_fresh_pi.lean}{AEC/Section11/infra\_11\_11\_fresh\_pi.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A bounded jointly fresh list is consequently product-independent in the sense of Theorem 7.13}{A bounded jointly fresh list is consequently product-independent in the sense of Theorem 7.13}}\label{lean:AEC.Section11.infra_11_11_dominated}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_11_fresh_pi} (sections/11-geometric-systems.tex, lines 734--740).}\par\smallskip

Theorem 7.13 holds "at a sufficiently closed eligible level" , so the bounded clause is asserted on an eligible subclass \texttt{T'} of the tail \texttt{T} (the levels of Theorem 7.13). Proof: the list is product-independent (\texttt{infra\_11\_11\_fresh\_pi}); its singletons have the types fixed by their labels (\texttt{infra\_11\_11\_fresh\_one}); Theorem 7.13 (1) gives the unique whole type and 7.13 (3) the all-dominated hull.

\textbf{Theorem} (\texttt{infra\_11\_11\_dominated}). Under the hypotheses displayed in its signature, \texttt{∃ T', EligibleSubclass T T' ∧ ∃ hT' : Tail W.eligible T', BoundedFreshHull K S W Gd T' hT'}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_dominated.lean}{AEC/Section11/infra\_11\_11\_dominated.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Claim 11.10 then says that every jointly fresh finite tuple has this product type (I)}{Claim 11.10 then says that every jointly fresh finite tuple has this product type (I)}}\label{lean:AEC.Section11.infra_11_11_pp_transfer}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_11_fresh_pi} (sections/11-geometric-systems.tex, lines 734--740).}\par\smallskip

This module establishes the following: Claim 11.10 then says that every jointly fresh finite tuple has this product type.

\textbf{Theorem} (\texttt{infra\_11\_11\_pp\_transfer}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType ((freshList sf0 hf0 (Gd.F Y0) (fun j : ULift.\{u\} (Fin k) => labs j.down) (fun j => hlabs j.down) (fun j => b0 j.down)).subConcat k ULift.up) ((freshList …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_11_pp_transfer.lean}{AEC/Section11/infra\_11\_11\_pp\_transfer.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 743--747}
We now know the types of fresh coordinate lists and have all-dominated
hulls over them.  To extend a partially prescribed basis map, we also
need to cover an arbitrary bounded tuple using only boundedly many
new coordinates.  The next claim provides this size control, including
when the target basis has already been chosen.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 751--755 --- Claim 11.12}
\textbf{Claim 11.12} (Bounded rank cost and chosen coordinates).\enspace Let $X\to Y$ be an arrow.  A finite tuple $d$ of $Y$ is
contained in a subextension $X\to U\to Y$ whose complementary
pieces have finite sizes.  For an arbitrary bounded tuple
$d$, their sizes can be bounded by
$\max(|d|,\aleph_0)$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Assembly of the proof of result 11.12}{Assembly of the proof of result 11.12}}\label{lean:AEC.Section11.infra_11_12_remaining}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 757--760 --- Claim 11.12}
If specified pieces of $Y$ extend those of $X$, the subextension
containing a bounded $d$ can be chosen with all its
complementary pieces subsets of the specified complementary
pieces of $Y$, still of bounded total size.
\end{sourcequote}

Claim 11.12 in \texttt{G\_L}: the levels of Claim 11.11 , refined for the finite, bounded and chosen assertions in order .

\textbf{Theorem} (\texttt{infra\_11\_12\_remaining}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass W.eligible T ∧ ∃ hT : Tail W.eligible T, FiniteRankCost K S W Gd T hT ∧ BoundedRankCost K S W Gd T hT ∧ ChosenRankCost K S W Gd T hT}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_remaining.lean}{AEC/Section11/infra\_11\_12\_remaining.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Claim 11.12 — bounded rank cost, in the scheme \texttt{G\_L}}{Claim 11.12 bounded rank cost, in the scheme G\_L}}\label{lean:AEC.Section11.Claim1112}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 764--768 --- proof of Claim 11.12}
\emph{Proof.}\enspace For finite $d$, take an all-dominated object over $X+d$ and
embed it into $Y$ by Proposition~7.5.  Call its
image $U$.  Suppose one complementary piece of $U$ is
infinite.  Choose a sequence $(a_i:i<\omega)$ from that piece.
It is jointly fresh and hence product-independent over $X$.
\end{sourcequote}

refined level, scheme arrows, and their faces as pointed geometric systems with chosen pieces (the pieces "once chosen", Theorem 11.9(2)).

\textbf{Definition} (\texttt{SchemeFace.occOf}). The scheme occurrence of an element of a vertex of the face (any vertex, active or not).

\textbf{Definition} (\texttt{singleOver}). A one-point tuple over \texttt{X}, realized in \texttt{U} along \texttt{sg}.

\textbf{Definition} (\texttt{selfTuple}). The same point as a (realized) one-point tuple over \texttt{U} itself: \texttt{tp(o/U)}.

\textbf{Definition} (\texttt{GLSubextension}). \texttt{X → U → Y} is a subextension of \texttt{sf}/\texttt{f} in \texttt{G\_L}: scheme arrows composing to \texttt{sf}, faces agreeing with the geometric arrows, both pointed, and \texttt{extra} is a complementary partition of \texttt{X → U the source X → Y} and \texttt{U → Y} are arrows of \texttt{G\_L} (\texttt{PointedSystemMap the source U} carries its own chosen pieces; only \texttt{X → U} is required to extend pieces (its complementary pieces are those of the claim).

\textbf{Definition} (\texttt{FiniteRankCost}). First assertion: a finite tuple \texttt{d} of \texttt{Y} lies in a subextension with finite complementary pieces .

\textbf{Definition} (\texttt{FiniteHullEmbeds}). The hull step of the first assertion: an all-dominated object over \texttt{X + d}, embedded into \texttt{Y} .

\textbf{Definition} (\texttt{FiniteHullScheme}). Scheme half of the hull step: an all-dominated object \texttt{Z} over \texttt{X + d} (Theorem 7.9 for \texttt{G\_L}) embedded into \texttt{Y} over \texttt{X} sending its copy of \texttt{d} to \texttt{d} (Proposition 7.5) .

\textbf{Definition} (\texttt{FiniteHullImage}). Geometric half of the hull step: "Call its image U" . The embedded hull, with a chosen partition extending the pieces of \texttt{X}, is a subextension \texttt{X → U → Y} of \texttt{G\_L} containing \texttt{d} and all-dominated over \texttt{X + d}.

\textbf{Definition} (\texttt{FiniteComplementBound}). The bound step of the first assertion: if \texttt{U} is all-dominated over \texttt{X + d} for a finite \texttt{d} in \texttt{U}, every complementary piece of \texttt{U} is finite .

\textbf{Definition} (\texttt{FreshSequenceSetting}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{seqOcc}). The coordinate \texttt{a\_k} as a scheme occurrence of \texttt{U}.

\textbf{Definition} (\texttt{FreshSequenceProduct}). Some \texttt{a\_n} and \texttt{d} have product over \texttt{X the source U}, Proposition 6.13 at the limit of cofinality ω, and "The base-change rule of Proposition 6.12, together with the freeness of a\_n over V\_n from X, gives that a\_n and d have product over X").

\textbf{Definition} (\texttt{FreshSequenceFree}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{BoundedRankCost}). Second assertion: a bounded tuple lies in a subextension of total complementary size at most \texttt{max(|d|, ℵ₀)} .

\textbf{Definition} (\texttt{ChosenRankCost}). Third assertion: with specified complementary pieces \texttt{C} of \texttt{Y} over \texttt{X}, the subextension can be taken with its pieces inside \texttt{C the source Q} of \texttt{Y} into which \texttt{X → Y} maps the pieces of \texttt{X} ("specified pieces of Y extend those of X"); the specified complementary pieces are \texttt{Q \textbackslash{} f '' (pieces of X)}.

\textbf{Theorem} (\texttt{FiniteRankCost.mono}). Under the hypotheses displayed in its signature, \texttt{FiniteRankCost K S W Gd T' hT'}.

\textbf{Theorem} (\texttt{BoundedRankCost.mono}). Under the hypotheses displayed in its signature, \texttt{BoundedRankCost K S W Gd T' hT'}.

\textbf{Theorem} (\texttt{FiniteHullScheme.mono}). Under the hypotheses displayed in its signature, \texttt{FiniteHullScheme K S W Gd T' hT'}.

\textbf{Theorem} (\texttt{FiniteHullImage.mono}). Under the hypotheses displayed in its signature, \texttt{FiniteHullImage K S W Gd T' hT'}.

\textbf{Theorem} (\texttt{FiniteHullEmbeds.mono}). Under the hypotheses displayed in its signature, \texttt{FiniteHullEmbeds K S W Gd T' hT'}.

\textbf{Theorem} (\texttt{FreshSequenceProduct.mono}). Under the hypotheses displayed in its signature, \texttt{FreshSequenceProduct K S W Gd T' hT'}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/Claim1112.lean}{AEC/Section11/Claim1112.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The witnessing-chain assertion of Theorem 7.13 retains this configuration in a chain}{The witnessing-chain assertion of Theorem 7.13 retains this configuration in a chain}}\label{lean:AEC.Section11.infra_11_12_fb_product}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1112} (sections/11-geometric-systems.tex, lines 764--768).}\par\smallskip

Theorem 7.13's witnessing chain (infra\_713s\_witness) is built in a common extension ; fb\_local, fb\_join, fb\_swap, fb\_descend, fb\_swap and fb\_congr then give the product over X. (succ ℵ₀)), an eligible subclass of T, so the ω-list is bounded below μ (Theorem 7.13 asks |list| < μ); the conclusion is asserted on an eligible subclass, as the statement already allows.

\textbf{Theorem} (\texttt{infra\_11\_12\_fb\_product}). Some \texttt{a\_k} and \texttt{d} have (tied) product over \texttt{X}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_fb_product.lean}{AEC/Section11/infra\_11\_12\_fb\_product.lean}}\par\smallskip

\subsubsection{\texorpdfstring{All-domination over X + b transfers along a scheme isomorphism Z ≅ U}{All-domination over X + b transfers along a scheme isomorphism Z U}}\label{lean:AEC.Section11.infra_11_12_fh_dominated}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1112} (sections/11-geometric-systems.tex, lines 764--768).}\par\smallskip

Route: types over X are computed in hosts; the isomorphism moves each relative isolation witness (DiagramEq transport along k and kinv).

\textbf{Theorem} (\texttt{infra\_11\_12\_fh\_dominated}). All-domination is invariant under isomorphisms of the extension .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_fh_dominated.lean}{AEC/Section11/infra\_11\_12\_fh\_dominated.lean}}\par\smallskip

\subsubsection{\texorpdfstring{An occurrence of U whose image in Y is the face occurrence of y is the face occurrence of a preimage of y …}{An occurrence of U whose image in Y is the face occurrence of y is the face occurrence of a preimage of y ...}}\label{lean:AEC.Section11.infra_11_12_fh_occ}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1112} (sections/11-geometric-systems.tex, lines 764--768).}\par\smallskip

Route: SchemeFacesAgreeP at the vertex of the occurrence; faces are equivalences.

\textbf{Theorem} (\texttt{SchemeFace.occOf\_castCarrier}). The face occurrence of a carried element is the original occurrence.

\textbf{Theorem} (\texttt{PointedSystemMap.onVertex\_castCarrier\_occ}). Under the hypotheses displayed in its signature, \texttt{g.onVertex t (castCarrier e w) = castCarrier e (g.onVertex s w)}.

\textbf{Theorem} (\texttt{infra\_11\_12\_fh\_occ}). Reading an occurrence through agreeing faces .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_fh_occ.lean}{AEC/Section11/infra\_11\_12\_fh\_occ.lean}}\par\smallskip

\subsubsection{\texorpdfstring{G\_L maps agreeing with sg, sh and sg ; sh compose to the map agreeing with the composite}{G\_L maps agreeing with sg, sh and sg ; sh compose to the map agreeing with the composite}}\label{lean:AEC.Section11.infra_11_12_fh_faces}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1112} (sections/11-geometric-systems.tex, lines 764--768).}\par\smallskip

Route: SchemeFacesAgree at each vertex; face vertex maps are equivalences, carriers are equivalences.

\textbf{Theorem} (\texttt{castCarrier\_trans\_faces}). Under the hypotheses displayed in its signature, \texttt{castCarrier e2 (castCarrier e1 x) = castCarrier (e1.trans e2) x}.

\textbf{Theorem} (\texttt{castCarrier\_inj\_faces}). Under the hypotheses displayed in its signature, \texttt{x = y}.

\textbf{Theorem} (\texttt{infra\_11\_12\_fh\_faces}). Agreement with faces is compatible with composition .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_fh_faces.lean}{AEC/Section11/infra\_11\_12\_fh\_faces.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The hull Z, re-pieced by Lemma 11.4 to extend the pieces of X, is realized as an object U isomorphic to Z by …}{The hull Z, re-pieced by Lemma 11.4 to extend the pieces of X, is realized as an object U isomorphic to Z by ...}}\label{lean:AEC.Section11.infra_11_12_fh_present}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1112} (sections/11-geometric-systems.tex, lines 764--768).}\par\smallskip

This module establishes the following: the hull Z, re-pieced by Lemma 11.4 to extend the pieces of X, is realized as an object U isomorphic to Z by permitted arrows both ways, with a pointed piece-preserving arrow G\_X → G\_U.

\textbf{Theorem} (\texttt{infra\_11\_12\_fh\_inv\_aux}). Scheme arrows agreeing with mutually inverse maps of \texttt{G\_L} are mutually inverse.

\textbf{Theorem} (\texttt{infra\_11\_12\_fh\_present}). The re-pieced hull as an object of \texttt{G\_L} .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_fh_present.lean}{AEC/Section11/infra\_11\_12\_fh\_present.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Call its image U."}{Call its image U."}}\label{lean:AEC.Section11.infra_11_12_fh_image}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1112} (sections/11-geometric-systems.tex, lines 764--768).}\par\smallskip

The earlier obstruction note (the realized object need not share the vertex bijection of X) is answered by GLSchemeBase.arrow\_exists: its SchemeFacesAgreeP includes equality of the face vertex maps, so the realized object comes with an agreeing scheme arrow.

\textbf{Theorem} (\texttt{infra\_11\_12\_fh\_image}). Geometric half of the hull step ("Call its image U") of Claim 11.12.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_fh_image.lean}{AEC/Section11/infra\_11\_12\_fh\_image.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For finite d, take an all-dominated object over X + d and embed it into Y by Proposition 7.5."}{For finite d, take an all-dominated object over X + d and embed it into Y by Proposition 7.5."}}\label{lean:AEC.Section11.infra_11_12_fh_scheme}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1112} (sections/11-geometric-systems.tex, lines 764--768).}\par\smallskip

- The hull is Theorem 7.9 (existence, finite case) for the scheme \texttt{G\_L} ; the embedding over \texttt{X} is Proposition 7.5 (\texttt{general\_proposition\_7\_5\_scheme\_embed}).

\textbf{Theorem} (\texttt{infra\_11\_12\_fh\_scheme}). Scheme half of the hull step of Claim 11.12.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_fh_scheme.lean}{AEC/Section11/infra\_11\_12\_fh\_scheme.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Suppose one complementary piece of U is infinite. Choose a sequence (a\_i : i < ω) from that}{Suppose one complementary piece of U is infinite. Choose a sequence (a\_i : i < omega) from that}}\label{lean:AEC.Section11.infra_11_12_finite_chain}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1112} (sections/11-geometric-systems.tex, lines 764--768).}\par\smallskip

- Purely geometric: an infinite complementary piece of \texttt{X → U} contains an injective \texttt{ω}-sequence, jointly fresh over \texttt{X} (Definition 11.8, 4458).

\textbf{Theorem} (\texttt{infra\_11\_12\_finite\_chain}). An infinite complementary piece contains a jointly fresh \texttt{ω}-sequence.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_finite_chain.lean}{AEC/Section11/infra\_11\_12\_finite\_chain.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For finite d, take an all-dominated object over X + d and embed it into Y by Proposition 7.5 (I)}{For finite d, take an all-dominated object over X + d and embed it into Y by Proposition 7.5 (I)}}\label{lean:AEC.Section11.infra_11_12_finite_bound}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1112} (sections/11-geometric-systems.tex, lines 764--768).}\par\smallskip

- \texttt{X → U → Y}, a finite tuple \texttt{d} in \texttt{U} with \texttt{U} all-dominated over \texttt{X + d}: every complementary piece of \texttt{U} is finite. An infinite piece gives a jointly fresh \texttt{ω}-sequence (\texttt{infra\_11\_12\_finite\_chain}); some \texttt{a\_k} and \texttt{d} have product over \texttt{X} (\texttt{infra\_11\_12\_fb\_product}); domination makes \texttt{tp(a\_k/U)} free from \texttt{X} (\texttt{infra\_11\_12\_fb\_dominated}); Claim 11.11 forbids it (\texttt{infra\_11\_12\_fb\_contra}).

\textbf{Theorem} (\texttt{infra\_11\_12\_finite\_bound}). Every complementary piece of an all-dominated hull of a finite tuple is finite.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_finite_bound.lean}{AEC/Section11/infra\_11\_12\_finite\_bound.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For finite d, take an all-dominated object over X + d and embed it into Y by Proposition 7.5 (II)}{For finite d, take an all-dominated object over X + d and embed it into Y by Proposition 7.5 (II)}}\label{lean:AEC.Section11.infra_11_12_finite_hull}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1112} (sections/11-geometric-systems.tex, lines 764--768).}\par\smallskip

- The all-dominated object over \texttt{X + d} is the hull of Theorem 7.9 / Proposition 7.5 for the scheme \texttt{G\_L} ; its image is a subextension \texttt{X → U → Y} of \texttt{G\_L} (glue of \texttt{infra\_11\_12\_fh\_scheme} and \texttt{infra\_11\_12\_fh\_image}).

\textbf{Theorem} (\texttt{infra\_11\_12\_finite\_hull}). The hull step of Claim 11.12: an all-dominated object over \texttt{X + d} embedded into \texttt{Y}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_finite_hull.lean}{AEC/Section11/infra\_11\_12\_finite\_hull.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 769--777 --- proof of Claim 11.12}
The witnessing-chain assertion of
Theorem~7.13 retains this
configuration in a chain
\[
 X=V_0\longrightarrow V_1\longrightarrow\cdots
 \longrightarrow V_\omega,
\]
where $a_i$ is free over $V_i$ from $X$ and belongs to
$V_{i+1}$.  We may construct this chain inside the actual $U$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 777--782 --- proof of Claim 11.12}
At each stage,
finite domination makes the actual next coordinate $a_i$ free over
$V_i$ from $X$, since its products with the preceding coordinates
remain those of the original list.  Choose an all-dominated increment
over $V_i+a_i$ and use primeness to embed it into $U$, fixing this
base and this coordinate.
\end{sourcequote}

\subsubsection{\texorpdfstring{A tied product depends only on the Galois types of its factors and of the joint}{A tied product depends only on the Galois types of its factors and of the joint}}\label{lean:AEC.Section11.infra_11_12_fb_congr}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 782--786 --- proof of Claim 11.12}
At limits take unions inside $U$, using
the common-upper-bound clause.  Thus $V_\omega\leq U$, and the tuple
$d$ and every $a_i$ retain their actual positions in $U$.  Equivalently,
the witnessing-chain amalgamation may retain all of these data in a
common extension.
\end{sourcequote}

This module establishes the following: a tied product depends only on the Galois types of its factors and of the joint.

\textbf{Theorem} (\texttt{infra\_11\_12\_fb\_congr}). Tied products are invariant under Galois-type equality of the factors and the joint .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_fb_congr.lean}{AEC/Section11/infra\_11\_12\_fb\_congr.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Restricting the base of a tied product along g : X → A, when the second factor over A is tied free from X}{Restricting the base of a tied product along g : X A, when the second factor over A is tied free from X}}\label{lean:AEC.Section11.infra_11_12_fb_descend}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 788--795 --- proof of Claim 11.12}
The tuple $d$ is finite, so Proposition~6.13
at the limit of
cofinality $\omega$ makes the actual type $\tp(d/V_\omega;U)$ free from
some $V_n$.  Hence $d$ and $a_n$ have product over $V_n$.
The base-change rule of Proposition~6.12,
together with the freeness
of $a_n$ over $V_n$ from $X$, gives that $a_n$ and $d$ have
product over $X$.
\end{sourcequote}

This module establishes the following: restricting the base of a tied product along g : X → A, when the second factor over A is tied free from X.

\textbf{Theorem} (\texttt{infra\_11\_12\_fb\_descend}). A tied product over A restricts to a tied product over X when the second factor is tied free over A from X .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_fb_descend.lean}{AEC/Section11/infra\_11\_12\_fb\_descend.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A tuple b realized in B and a tuple over B that is tied free from A have product over A (Proposition 6.12's …}{A tuple b realized in B and a tuple over B that is tied free from A have product over A (Proposition 6.12's ...}}\label{lean:AEC.Section11.infra_11_12_fb_join}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_12_fb_descend} (sections/11-geometric-systems.tex, lines 788--795).}\par\smallskip

This module establishes the following: a tuple b realized in B and a tuple over B that is tied free from A have product over A (Proposition 6.12's definition of p ⊗ q).

\textbf{Theorem} (\texttt{infra\_11\_12\_fb\_join}). Realizing b in B and then a tuple over B tied free from A gives the product over A .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_fb_join.lean}{AEC/Section11/infra\_11\_12\_fb\_join.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Proposition 6.13 at the limit of an ω-witnessing chain: a finite tuple over the top stage V\_ω is tied free …}{Proposition 6.13 at the limit of an omega-witnessing chain: a finite tuple over the top stage V\_omega is tied free ...}}\label{lean:AEC.Section11.infra_11_12_fb_local}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_12_fb_descend} (sections/11-geometric-systems.tex, lines 788--795).}\par\smallskip

This module establishes the following: Proposition 6.13 at the limit of an ω-witnessing chain: a finite tuple over the top stage V\_ω is tied free from some stage V\_n.

\textbf{Theorem} (\texttt{infra\_11\_12\_fb\_local}). Proposition 6.13 on the stages of a witnessing chain for an ω-list .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_fb_local.lean}{AEC/Section11/infra\_11\_12\_fb\_local.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Tied freeness of a lift depends only on the Galois type of the tuple it lifts: a lift of q' tied free over A …}{Tied freeness of a lift depends only on the Galois type of the tuple it lifts: a lift of q' tied free over A ...}}\label{lean:AEC.Section11.infra_11_12_fb_source_congr}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_12_fb_descend} (sections/11-geometric-systems.tex, lines 788--795).}\par\smallskip

The product p ⊗ q reads only the type q, so a tied free lift of a tuple q' with tp(q') = tp(q) serves for q.

\textbf{Theorem} (\texttt{infra\_11\_12\_fb\_source\_congr}). Tied freeness of a lift is invariant under Galois-type equality of the lifted tuple .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_fb_source_congr.lean}{AEC/Section11/infra\_11\_12\_fb\_source\_congr.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Symmetry of tied products: if p and q have product joint over A, then q and p have the same joint with the …}{Symmetry of tied products: if p and q have product joint over A, then q and p have the same joint with the ...}}\label{lean:AEC.Section11.infra_11_12_fb_swap}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_12_fb_descend} (sections/11-geometric-systems.tex, lines 788--795).}\par\smallskip

This module establishes the following: symmetry of tied products: if p and q have product joint over A, then q and p have the same joint with the coordinates swapped.

\textbf{Theorem} (\texttt{fbs\_reindex}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType t1 t2 (e1.trans σ) (e2.trans σ)}.

\textbf{Theorem} (\texttt{fbs\_congr}). Under the hypotheses displayed in its signature, \texttt{SameGaloisType t1 t2 e1' e2'}.

\textbf{Theorem} (\texttt{infra\_11\_12\_fb\_swap}). Symmetry of tied binary products for a fixed joint .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_fb_swap.lean}{AEC/Section11/infra\_11\_12\_fb\_swap.lean}}\par\smallskip

\subsubsection{\texorpdfstring{This is impossible by Claim 11.11: the free lift of its fresh singleton marginal must be}{This is impossible by Claim 11.11: the free lift of its fresh singleton marginal must be}}\label{lean:AEC.Section11.infra_11_12_fb_contra}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 795--800 --- proof of Claim 11.12}
Domination of $U$ over $X+d$ now makes
$\tp(a_n/U)$ free from $X$.  This is impossible by
Claim~11.11: the free lift of its fresh
singleton marginal must be fresh over $U$, whereas
$a_n\in P(U_s)$.  Therefore every complementary piece of
$U$ is finite.
\end{sourcequote}

- Claim 11.11's first clause (\texttt{FreeLiftFresh}) applied to \texttt{tp(a\_k/X)} and its lift \texttt{tp(a\_k/U)} along \texttt{X → U}: freshness over \texttt{U} through the identity arrow puts \texttt{a\_k} outside \texttt{U}'s own piece.

\textbf{Theorem} (\texttt{infra\_11\_12\_fb\_contra}). \texttt{tp(a\_k/U)} is not free from \texttt{X}: Claim 11.11.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_fb_contra.lean}{AEC/Section11/infra\_11\_12\_fb\_contra.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Domination of U over X + d now makes tp(a\_n/U) free from X."}{Domination of U over X + d now makes tp(a\_n/U) free from X."}}\label{lean:AEC.Section11.infra_11_12_fb_dominated}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_12_fb_contra} (sections/11-geometric-systems.tex, lines 795--800).}\par\smallskip

- From the product of \texttt{a\_k} and \texttt{d} over \texttt{X} and \texttt{U} all-dominated over \texttt{X + d} (Definition 7.4): the realized type of \texttt{a\_k} over \texttt{U} is the tied free lift of its type over \texttt{X the source G\_L}, with \texttt{Y = U}, \texttt{b = d}, \texttt{x = a\_k}. The repo has 7.5(3) only for single-model schemes (\texttt{general\_75\_product\_free}, \texttt{oneVertexShape}); the any-scheme form is a Section 7 general port.

\textbf{Theorem} (\texttt{fbd\_tuple\_eq}). Under the hypotheses displayed in its signature, \texttt{(⟨ν, hν, host, i1, h1, idx, v1⟩ : TupleOver K S W hμ A) = ⟨ν, hν, host, i2, h2, idx, v2⟩}.

\textbf{Theorem} (\texttt{fbd\_productTied\_congr}). Under the hypotheses displayed in its signature, \texttt{General.IsProductTied p' q' J' e'}.

\textbf{Theorem} (\texttt{fbd\_tiedFree\_congr}). Under the hypotheses displayed in its signature, \texttt{General.IsTiedFree f q' qB e'}.

\textbf{Theorem} (\texttt{fbd\_comp\_refl}). Under the hypotheses displayed in its signature, \texttt{SystemArrow.comp sg (SystemArrow.refl U) = sg}.

\textbf{Theorem} (\texttt{infra\_11\_12\_fb\_dominated}). Domination turns the product over \texttt{X} into freeness of \texttt{tp(a\_k/U)} from \texttt{X}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_fb_dominated.lean}{AEC/Section11/infra\_11\_12\_fb\_dominated.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Claim 11.12, bounded version: the stages of the construction}{Claim 11.12, bounded version: the stages of the construction}}\label{lean:AEC.Section11.Claim1112Bounded}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 802--809 --- proof of Claim 11.12}
For a bounded list of cardinality $\tau$, include its entries
successively by this finite construction, with the preceding
subextension as base, and take unions at limit stages.
There are finitely many labels.  At most $\tau$ finite
increments therefore add at most
$\kappa=\max(\tau,\aleph_0)<\mu$ coordinates in total.
All objects continue to have size $\mu$, and their unions have
total size $\mu$.  This proves the bounded version.
\end{sourcequote}

: "For a bounded list of cardinality τ, include its entries successively by this finite construction, with the preceding subextension as base, and take unions at limit stages. There are finitely many labels. At most τ finite increments therefore add at most κ = max(τ, ℵ₀) < µ coordinates in total. All objects continue to have size µ, and their unions have total size µ."

A stage of the construction is a subextension \texttt{X → U → Y} of \texttt{G\_L} (\texttt{GLSubext}); a later stage extends an earlier one (\texttt{GLSubext.Le}) by a piece-preserving arrow over \texttt{Y} carrying the earlier complementary pieces into the later ones ("with the preceding subextension as base"). The successor step is \texttt{BoundedSuccStep} (the finite construction applied to \texttt{U → Y}), the limit step \texttt{BoundedLimitStep} ("take unions at limit stages").

\textbf{Definition} (\texttt{GeometricArrow.idArrow}). The identity arrow of a geometric system.

\textbf{Definition} (\texttt{GeometricArrow.compArrow}). Composition of piece-preserving geometric arrows (\texttt{GeometricArrow.exists\_comp}).

\textbf{Theorem} (\texttt{GeometricArrow.compArrow\_onVertex}). Under the hypotheses displayed in its signature, \texttt{(f.compArrow g).onVertex t = (g.onVertex t).comp (f.onVertex t)}.

\textbf{Theorem} (\texttt{GeometricArrow.onVertex\_castCarrier}). Under the hypotheses displayed in its signature, \texttt{g.onVertex t (castCarrier e w) = castCarrier e (g.onVertex s w)}.

\textbf{Theorem} (\texttt{castCarrier\_trans}). Under the hypotheses displayed in its signature, \texttt{castCarrier e2 (castCarrier e1 w) = castCarrier (e1.trans e2) w}.

\textbf{Theorem} (\texttt{mk\_le\_complementTotal}). A piece is bounded by the total complementary size.

\textbf{Theorem} (\texttt{complementTotal\_le\_of\_forall}). Finitely many labels: pieces bounded by an infinite \texttt{κ} give total size at most \texttt{κ} .

\textbf{Structure} (\texttt{GLSubext}). A stage of the bounded construction: a subextension \texttt{X → U → Y} of \texttt{G\_L} of the arrow \texttt{sf}/\texttt{f}, with its complementary pieces \texttt{extra} of \texttt{X → U} .

\textbf{Definition} (\texttt{Le}). A later stage: an arrow \texttt{U → U'} over \texttt{Y} carrying the complementary pieces into the later complementary pieces.

\textbf{Theorem} (\texttt{Le.refl}). Under the hypotheses displayed in its signature, \texttt{a.Le a}.

\textbf{Theorem} (\texttt{Le.trans}). Under the hypotheses displayed in its signature, \texttt{a.Le c}.

\textbf{Definition} (\texttt{base}). The first stage \texttt{X → X → Y} with no complementary pieces.

\textbf{Theorem} (\texttt{base\_extra}). Under the hypotheses displayed in its signature, \texttt{(base sf hsf f hfa).extra s hs = ∅}.

\textbf{Definition} (\texttt{BoundedSuccStep}). \textbf{Successor step} : the finite assertion applied to the arrow \texttt{U → Y} of the current stage \texttt{a} covers one more entry \texttt{y} of \texttt{Y}; composing gives a later stage whose new complementary pieces are finite.

\textbf{Definition} (\texttt{BoundedLimitStep}). \textbf{Limit step} : a well-ordered chain of at most \texttt{µ} stages has an upper stage whose complementary pieces are the union of the images of the earlier ones.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/Claim1112Bounded.lean}{AEC/Section11/Claim1112Bounded.lean}}\par\smallskip

\subsubsection{\texorpdfstring{And take unions at limit stages" (4536); "Same-level chains of total size the level have}{And take unions at limit stages" (4536); "Same-level chains of total size the level have}}\label{lean:AEC.Section11.infra_11_12_bd_limit}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1112Bounded} (sections/11-geometric-systems.tex, lines 802--809).}\par\smallskip

- The union of the chain of stages, with the union of their pieces as pieces, mapped into \texttt{Y} by the common-upper-bound clause.

\textbf{Theorem} (\texttt{PointedSystemMap.onVertex\_castCarrier}). Under the hypotheses displayed in its signature, \texttt{g.onVertex t (castCarrier e w) = castCarrier e (g.onVertex s w)}.

\textbf{Theorem} (\texttt{PointedSystemMap.exists\_geometricArrow}). A map of \texttt{G\_L} carrying the named pieces into the named pieces is a piece-preserving arrow: independence is the point independence of the vertices (Definition 11.1), preserved and reflected by strong pointed maps of models of size at least \texttt{λ₀} (Theorem 10.5).

\textbf{Theorem} (\texttt{infra\_11\_12\_bd\_limit}). Unions of chains of stages (at the levels where Lemma 11.5's union clause holds).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_bd_limit.lean}{AEC/Section11/infra\_11\_12\_bd\_limit.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For a bounded list of cardinality τ, include its entries successively by this finite (I)}{For a bounded list of cardinality tau, include its entries successively by this finite (I)}}\label{lean:AEC.Section11.infra_11_12_bd_recursion}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1112Bounded} (sections/11-geometric-systems.tex, lines 802--809).}\par\smallskip

- Recursion along a well-order of the entries: before each entry take the union of the earlier stages (\texttt{BoundedLimitStep}), then add the entry (\texttt{BoundedSuccStep}); the final stage is the union of all stages. Each piece stays of size at most κ, and there are finitely many labels.

\textbf{Theorem} (\texttt{chain\_recursion}). Transfinite recursion along a well-order \texttt{J}: a base stage, a successor step for each index and upper bounds of well-ordered chains (of length at most \texttt{\#J}) give one stage good for every index. Before each index take an upper bound of the earlier stages, then apply the successor step; the final stage bounds all of them.

\textbf{Theorem} (\texttt{infra\_11\_12\_bd\_recursion}). The bounded assertion from the successor and limit steps.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_bd_recursion.lean}{AEC/Section11/infra\_11\_12\_bd\_recursion.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Include its entries successively by this finite construction, with the preceding}{Include its entries successively by this finite construction, with the preceding}}\label{lean:AEC.Section11.infra_11_12_bd_succ}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1112Bounded} (sections/11-geometric-systems.tex, lines 802--809).}\par\smallskip

- The finite assertion (\texttt{FiniteRankCost}) applied to the arrow \texttt{U → Y} of the current stage and the next entry; the two subextensions compose.

\textbf{Theorem} (\texttt{infra\_11\_12\_bd\_succ}). The successor step of the bounded construction, from the finite assertion.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_bd_succ.lean}{AEC/Section11/infra\_11\_12\_bd\_succ.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For a bounded list of cardinality τ, include its entries successively by this finite (II)}{For a bounded list of cardinality tau, include its entries successively by this finite (II)}}\label{lean:AEC.Section11.infra_11_12_bounded}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1112Bounded} (sections/11-geometric-systems.tex, lines 802--809).}\par\smallskip

- assembly: limit step at the levels of Lemma 11.5's union clause (\texttt{infra\_11\_12\_bd\_limit}), successor step from the finite assertion (\texttt{infra\_11\_12\_bd\_succ}), recursion (\texttt{infra\_11\_12\_bd\_recursion}).

\textbf{Theorem} (\texttt{infra\_11\_12\_bounded}). Claim 11.12, second assertion, from the first.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_bounded.lean}{AEC/Section11/infra\_11\_12\_bounded.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Claim 11.12, final assertion: the specified pieces}{Claim 11.12, final assertion: the specified pieces}}\label{lean:AEC.Section11.Claim1112Chosen}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 811--818 --- proof of Claim 11.12}
For the final assertion fix the target partition
$H_s^X\mathbin{\dot\cup}C_s^Y$.  Starting with a bounded-rank
subextension containing $d$, repeat the following construction
countably many times.  Choose relative bases for the current
subextension over $X$.  Each gained basis element in vertex
$t$ has a finite support in the fixed target basis, consisting
of old coordinates and coordinates of $C_s^Y$ with
$s\subseteq t$.
\end{sourcequote}

: "For the final assertion fix the target partition H\_\{s\textasciicircum{}X\} ∪˙ C\_\{s\textasciicircum{}Y\}. Starting with a bounded-rank subextension containing d, repeat the following construction countably many times. Choose relative bases for the current subextension over X. Each gained basis element in vertex t has a finite support in the fixed target basis, consisting of old coordinates and coordinates of C\_\{s\textasciicircum{}Y\} with s ⊆ t. Request all the latter supporting coordinates in their own vertices, and include them in the next subextension using the bounded construction just proved. At every step at most κ coordinates are requested and the total new rank remains at most κ. In the union let C\_s consist of the requested coordinates of label s. ..."

The target partition is a witnessing partition \texttt{Q} of \texttt{Y} extending the image of the pieces of \texttt{X}; \texttt{C\_\{s\textasciicircum{}Y\}} is \texttt{targetComplement} (\texttt{Q\_s} minus the old coordinates). The complementary pieces of a stage are the "relative bases for the current subextension over X"; \texttt{GLSubext.SupportedBy a R} says each of them lies, in \texttt{Y}, in the closure of the old coordinates and the requested coordinates \texttt{R} below its label.

\textbf{Definition} (\texttt{targetComplement}). The specified complementary pieces \texttt{C\_\{s\textasciicircum{}Y\} = Q\_s \textbackslash{} f(H\_\{s\textasciicircum{}X\})} .

\textbf{Definition} (\texttt{targetLower}). The old coordinates and the coordinates \texttt{R} of labels below \texttt{t}, inside \texttt{Y\_t}.

\textbf{Definition} (\texttt{GLSubext.SupportedBy}). Every gained basis element of the stage \texttt{a} (an element of its complementary piece at \texttt{t}) is, in \texttt{Y\_t}, in the closure of the old coordinates and the requested coordinates \texttt{R} below \texttt{t} .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/Claim1112Chosen.lean}{AEC/Section11/Claim1112Chosen.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Choose relative bases for the current subextension over X. Each gained basis element in}{Choose relative bases for the current subextension over X. Each gained basis element in}}\label{lean:AEC.Section11.infra_11_12_ch_support}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1112Chosen} (sections/11-geometric-systems.tex, lines 811--818).}\par\smallskip

This module establishes the following: "Choose relative bases for the current subextension over X. Each gained basis element in.

\textbf{Theorem} (\texttt{GeometricSystem.IsPointed.piece\_inPoint}). A piece element of a pointed system is a point of its vertex (Definition 11.1: the union of the pieces is independent in the top vertex; points descend along the strong pointed inclusion, Corollary 10.10).

\textbf{Theorem} (\texttt{infra\_11\_12\_ch\_support}). The requested coordinates of one round: at most \texttt{κ} coordinates of the specified complementary pieces supporting every gained basis element of the current stage.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_ch_support.lean}{AEC/Section11/infra\_11\_12\_ch\_support.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For the final assertion fix the target partition ... Starting with a bounded-rank}{For the final assertion fix the target partition ... Starting with a bounded-rank}}\label{lean:AEC.Section11.infra_11_12_chosen}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1112Chosen} (sections/11-geometric-systems.tex, lines 811--818).}\par\smallskip

- assembly: the first stage from the bounded assertion; each round requests the supports (\texttt{infra\_11\_12\_ch\_support}) and includes them (\texttt{infra\_11\_12\_ch\_include}); the union of the rounds (\texttt{infra\_11\_12\_ch\_union}) at the levels of the limit step (\texttt{infra\_11\_12\_bd\_limit the source µ > ℵ₀}, so that \texttt{κ < µ} also for finite \texttt{d}; and to \texttt{µ ≥ λ₀ the source infra\_11\_12\_ch\_union}).

\textbf{Theorem} (\texttt{infra\_11\_12\_chosen}). Claim 11.12, third assertion, from the second.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_chosen.lean}{AEC/Section11/infra\_11\_12\_chosen.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Claim 11.12, first assertion}{Claim 11.12, first assertion}}\label{lean:AEC.Section11.infra_11_12_finite}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1112Chosen} (sections/11-geometric-systems.tex, lines 811--818).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_11\_12\_finite}). Claim 11.12, first assertion.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_finite.lean}{AEC/Section11/infra\_11\_12\_finite.lean}}\par\smallskip

\subsubsection{\texorpdfstring{In the vertex of \texttt{t}, keep just \texttt{U} from its own tile; keep all other positions}{In the vertex of t, keep just U from its own tile; keep all other positions}}\label{lean:AEC.Section11.TiledRank}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 818--822 --- proof of Claim 11.12}
Request all the latter supporting
coordinates in their own vertices, and include them in the
next subextension using the bounded construction just proved.
At every step at most $\kappa$ coordinates are requested and
the total new rank remains at most $\kappa$.
\end{sourcequote}

\textbf{Definition} (\texttt{cut}). In the vertex of \texttt{t}, keep just \texttt{U} from its own tile; keep all other positions.

\textbf{Definition} (\texttt{cutVertex}). A construction producing a term of \texttt{d.cut t U ↪o d.Vertex t.1}.

\textbf{Definition} (\texttt{cutIncl}). A construction producing a term of \texttt{d.cut t U ↪o d.cut t V}.

\textbf{Definition} (\texttt{cutInit}). A construction producing a term of \texttt{J₀ ↪o d.cut t U}.

\textbf{Instance} (\texttt{cutNonempty}). The canonical instance \texttt{Nonempty (d.cut t U)}.

\textbf{Definition} (\texttt{cutLower}). A construction producing a term of \texttt{d.Vertex s ↪o d.cut t U}.

\textbf{Theorem} (\texttt{cutIncl\_not\_surjective}). Under the hypotheses displayed in its signature, \texttt{¬ Function.Surjective (d.cutIncl t h)}.

\textbf{Theorem} (\texttt{cut\_card\_ge}). Under the hypotheses displayed in its signature, \texttt{μ ≤ \#(d.cut t U)}.

\textbf{Theorem} (\texttt{vertex\_card\_le}). Under the hypotheses displayed in its signature, \texttt{\#(d.Vertex s) ≤ μ}.

\textbf{Definition} (\texttt{cutModel}). A construction producing a term of \texttt{PointedModel K D}.

\textbf{Definition} (\texttt{cutMap}). A construction producing a term of \texttt{Language.Embedding K.τ (cutModel (T := T) t U).M.carrier (X.vertex t.1).carrier}.

\textbf{Theorem} (\texttt{cutMap\_strong}). Under the hypotheses displayed in its signature, \texttt{K.Strong (p.cutMap t U)}.

\textbf{Theorem} (\texttt{cutMap\_pointed}). Under the hypotheses displayed in its signature, \texttt{(p.cutMap t U).comp (cutModel (T := T) t U).copy = PX.copy t.1}.

\textbf{Theorem} (\texttt{cutMap\_incl}). Under the hypotheses displayed in its signature, \texttt{p.cutMap t V (T.E.map (d.cutIncl t h) y) = p.cutMap t U y}.

\textbf{Theorem} (\texttt{cutIncl\_pointed}). Under the hypotheses displayed in its signature, \texttt{(T.E.map (d.cutIncl t h)).comp (cutModel (T := T) t U).copy = (cutModel (T := T) t V).copy}.

\textbf{Definition} (\texttt{cutPoints}). The point image inside the original vertex, not the whole term-model image.

\textbf{Theorem} (\texttt{cutPoints\_ground}). Under the hypotheses displayed in its signature, \texttt{p.cutPoints t U ⊆ X.inP t.1}.

\textbf{Theorem} (\texttt{cutPoints\_mono}). Under the hypotheses displayed in its signature, \texttt{p.cutPoints t U ⊆ p.cutPoints t V}.

\textbf{Theorem} (\texttt{cutPoints\_gain}). If the tile gains a position, the model map is proper. At a no-proper-pair level the point image therefore grows too, inside the original vertex.

\textbf{Theorem} (\texttt{lower\_mem\_cutPoints}). Under the hypotheses displayed in its signature, \texttt{X.le hs.le x ∈ p.cutPoints t U}.

\textbf{Theorem} (\texttt{cutPoints\_closed}). Under the hypotheses displayed in its signature, \texttt{(PX.mat hD hls0 hX t.1).closure (p.cutPoints t U) ⊆ p.cutPoints t U}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/TiledRank.lean}{AEC/Section11/TiledRank.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Request all the latter supporting coordinates in their own vertices, and include them in}{Request all the latter supporting coordinates in their own vertices, and include them in}}\label{lean:AEC.Section11.infra_11_12_ch_include}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.TiledRank} (sections/11-geometric-systems.tex, lines 818--822).}\par\smallskip

- The bounded assertion (\texttt{BoundedRankCost}) applied to \texttt{U → Y} and the requested coordinates; the two subextensions compose.

\textbf{Theorem} (\texttt{infra\_11\_12\_ch\_include}). One round: a later stage containing the requested coordinates, of total rank at most \texttt{κ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_ch_include.lean}{AEC/Section11/infra\_11\_12\_ch\_include.lean}}\par\smallskip

\subsubsection{\texorpdfstring{These sets are independent, together with the pieces of X, because they are subsets of the}{These sets are independent, together with the pieces of X, because they are subsets of the}}\label{lean:AEC.Section11.infra_11_12_cu_indep}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 824--830 --- proof of Claim 11.12}
In the union let $C_s$ consist of the requested coordinates
of label $s$.  These sets are independent, together with the
pieces of $X$, because they are subsets of the target
partition.  They span every union vertex over its old pieces:
an element occurs at a stage, is spanned there by the gained
pieces and the old pieces, and the finite target supports of
those gained pieces were requested at the next stage.
\end{sourcequote}

This module establishes the following: "These sets are independent, together with the pieces of X, because they are subsets of the.

\textbf{Theorem} (\texttt{infra\_11\_12\_cu\_indep}). Under the hypotheses displayed in its signature, \texttt{(∀ s (hs : s ∈ L) t (ht : t ∈ L), s ≠ t → Disjoint (U.le (Finset.subset\_univ s) '' P s hs) (U.le (Finset.subset\_univ t) '' P t ht)) ∧ (∀ F : Set (U.vertex …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_cu_indep.lean}{AEC/Section11/infra\_11\_12\_cu\_indep.lean}}\par\smallskip

\subsubsection{\texorpdfstring{They span every union vertex over its old pieces: an element occurs at a stage, is spanned}{They span every union vertex over its old pieces: an element occurs at a stage, is spanned}}\label{lean:AEC.Section11.infra_11_12_cu_reflect}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_12_cu_indep} (sections/11-geometric-systems.tex, lines 824--830).}\par\smallskip

This module establishes the following: "They span every union vertex over its old pieces: an element occurs at a stage, is spanned.

\textbf{Theorem} (\texttt{infra\_11\_12\_cu\_reflect}). Under the hypotheses displayed in its signature, \texttt{z ∈ PointClosureOf (U.indep t) B}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_cu_reflect.lean}{AEC/Section11/infra\_11\_12\_cu\_reflect.lean}}\par\smallskip

\subsubsection{\texorpdfstring{In the union let C\_s consist of the requested coordinates of label s. These sets are}{In the union let C\_s consist of the requested coordinates of label s. These sets are}}\label{lean:AEC.Section11.infra_11_12_ch_union}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_12_cu_indep} (sections/11-geometric-systems.tex, lines 824--830).}\par\smallskip

This module establishes the following: "In the union let C\_s consist of the requested coordinates of label s. These sets are.

\textbf{Theorem} (\texttt{GeometricSystem.IsPointed.witnessing\_inPoint}). An element of a witnessing partition of a pointed system is a point of its vertex (the union of the partition is independent in the top vertex; points descend along the strong pointed inclusion, Corollary 10.10).

\textbf{Definition} (\texttt{infra\_11\_12\_repiecePointed}). A pointed system re-pieced by a witnessing partition is pointed with the same copies.

\textbf{Theorem} (\texttt{infra\_11\_12\_cu\_realize}). A pointed system uniform at \texttt{µ}, between \texttt{X} and \texttt{Y} by arrows of \texttt{G\_L} composing to \texttt{f}, is a subextension in \texttt{G\_L} .

\textbf{Theorem} (\texttt{infra\_11\_12\_ch\_union}). The union of the rounds, with the requested coordinates as complementary pieces.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_ch_union.lean}{AEC/Section11/infra\_11\_12\_ch\_union.lean}}\par\smallskip

\subsubsection{\texorpdfstring{They span every union vertex over its old pieces ... Conversely the closed P-set of each}{They span every union vertex over its old pieces ... Conversely the closed P-set of each}}\label{lean:AEC.Section11.infra_11_12_cu_span}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 831--836 --- proof of Claim 11.12}
Conversely the closed $P$-set of each union vertex contains
all the indicated coordinates below its label.  Thus the
span identities hold in both directions.  The $C_s$ are
precisely complementary pieces of the union, have total
size at most $\kappa$, and are subsets of the prescribed
$C_s^Y$.
\end{sourcequote}

- If new pieces \texttt{P} of a pointed system lie in the point sets, and every element of the named pieces at \texttt{s} is in the closure of the new pieces below \texttt{s}, then every \texttt{P(U\_t)} is the closure of the new pieces below \texttt{t} (closures in the vertex pregeometry, Theorem 10.5, as matroids, Lemma 11.4).

\textbf{Theorem} (\texttt{infra\_11\_12\_cu\_span}). Under the hypotheses displayed in its signature, \texttt{∀ t, U.inP t = PointClosureOf (U.indep t) \{y | ∃ s, ∃ hs : s ∈ L, ∃ hst : s ⊆ t, ∃ z, z ∈ P s hs ∧ U.le hst z = y\}}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_12_cu_span.lean}{AEC/Section11/infra\_11\_12\_cu\_span.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Claim 11.13 — the two clauses, in the scheme \texttt{G\_L}}{Claim 11.13 the two clauses, in the scheme G\_L}}\label{lean:AEC.Section11.Claim1113}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 841--844 --- Claim 11.13}
\textbf{Claim 11.13} (Primeness over bounded complementary pieces).\enspace If $X\to U$ has a bounded list $b$ enumerating all its
complementary pieces, then $U$ is all-dominated over $X+b$.
It embeds over $X$ into any extension realizing a prescribed
matching of these coordinates.
\end{sourcequote}

through the scheme's own faces, as Claim 11.11 is. The embedding is an arrow of the scheme (an arrow of \texttt{G\_L} in the sense of Definition 11.1, 4338), not a piece-preserving map.

\textbf{Definition} (\texttt{ComplementsAllDominated}). First clause: \texttt{U} is all-dominated over \texttt{X + b} when \texttt{b} enumerates the complementary pieces of \texttt{X → U} .

\textbf{Definition} (\texttt{ComplementsEmbed}). Second clause: \texttt{U} embeds over \texttt{X} into any extension realizing a prescribed (jointly fresh) matching of \texttt{b} .

\textbf{Theorem} (\texttt{BoundedFreshHull.mono}). Under the hypotheses displayed in its signature, \texttt{BoundedFreshHull K S W Gd T' hT'}.

\textbf{Theorem} (\texttt{ComplementsAllDominated.mono}). Under the hypotheses displayed in its signature, \texttt{ComplementsAllDominated K S W Gd T' hT'}.

\textbf{Theorem} (\texttt{ComplementsEmbed.mono}). Under the hypotheses displayed in its signature, \texttt{ComplementsEmbed K S W Gd T' hT'}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/Claim1113.lean}{AEC/Section11/Claim1113.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 11.13}{Assembly of the proof of result 11.13}}\label{lean:AEC.Section11.infra_11_13_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.Claim1113} (sections/11-geometric-systems.tex, lines 841--844).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_11\_13\_remaining}). Under the hypotheses displayed in its signature, \texttt{∃ T, EligibleSubclass W.eligible T ∧ ∃ hT : Tail W.eligible T, ComplementsAllDominated K S W Gd T hT ∧ ComplementsEmbed K S W Gd T hT}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_13_remaining.lean}{AEC/Section11/infra\_11\_13\_remaining.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A list enumerating the complementary pieces of \texttt{X → U} is jointly fresh over \texttt{X}}{A list enumerating the complementary pieces of X U is jointly fresh over X}}\label{lean:AEC.Section11.infra_11_13_enum_fresh}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 848--856 --- proof of Claim 11.13}
\emph{Proof.}\enspace The list $b$ is product-independent by
Claim~11.11.  Take an all-dominated object over
$X+b$ and embed it into $U$ over these data.  Its image $V$
contains in each vertex the old $P$-set and all the
complementary coordinates with labels below that vertex.
Relative closedness and the span identity imply
$P(V_t)=P(U_t)$ for every $t$.  The no-proper-pair conclusion
then gives $V_t=U_t$ for every vertex.  Thus $V=U$, proving
the domination assertion.
\end{sourcequote}

This module establishes the following: a list enumerating the complementary pieces of \texttt{X → U} is jointly fresh over \texttt{X}.

\textbf{Theorem} (\texttt{infra\_11\_13\_enum\_fresh}). Under the hypotheses displayed in its signature, \texttt{JointlyFreshIndexed f label active val}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_13_enum_fresh.lean}{AEC/Section11/infra\_11\_13\_enum\_fresh.lean}}\par\smallskip

\subsubsection{\texorpdfstring{An all-dominated object over \texttt{X + b} embeds into \texttt{U} over these data}{An all-dominated object over X + b embeds into U over these data}}\label{lean:AEC.Section11.infra_11_13_dom_hull_embed}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_13_enum_fresh} (sections/11-geometric-systems.tex, lines 848--856).}\par\smallskip

- reading: Claim 11.11's bounded clause gives the all-dominated hull of the jointly fresh list \texttt{b}; the embedding is Theorem 7.9's primeness ("An all-dominated realization embeds over X, b into any actual ambient containing a realization of that type") at its levels.

\textbf{Theorem} (\texttt{infra\_11\_13\_dom\_hull\_embed}). Under the hypotheses displayed in its signature, \texttt{∃ T', EligibleSubclass T T' ∧ ∀ μ, μ ∈ T' → ∀ (hμ : μ ∈ W.eligible) (X U : W.Object μ hμ) (sf : SystemArrow K S (W.asSystem \_ X) (W.asSystem \_ U)) (hsf : W.permitted (X …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_13_dom_hull_embed.lean}{AEC/Section11/infra\_11\_13\_dom\_hull\_embed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The embedded all-dominated object is all of \texttt{U}}{The embedded all-dominated object is all of U}}\label{lean:AEC.Section11.infra_11_13_dom_onto}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_13_enum_fresh} (sections/11-geometric-systems.tex, lines 848--856).}\par\smallskip

- reading: the threshold is Corollary 10.10's .

\textbf{Theorem} (\texttt{castCarrier\_self\_dom}). Under the hypotheses displayed in its signature, \texttt{castCarrier h x = x}.

\textbf{Theorem} (\texttt{castCarrier\_trans\_dom}). Under the hypotheses displayed in its signature, \texttt{castCarrier e2 (castCarrier e1 w) = castCarrier (e1.trans e2) w}.

\textbf{Theorem} (\texttt{castCarrier\_map\_dom}). Under the hypotheses displayed in its signature, \texttt{castCarrier h (φ a z) = φ b (castCarrier h z)}.

\textbf{Theorem} (\texttt{infra\_11\_13\_dom\_onto}). Under the hypotheses displayed in its signature, \texttt{∃ θ : Cardinal.\{u\}, ∀ μ (hμ : μ ∈ W.eligible), θ ≤ μ → ∀ (X U Z : W.Object μ hμ) (sf : SystemArrow K S (W.asSystem \_ X) (W.asSystem \_ U)) (hsf : W.permitted (X := X) (Y …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_13_dom_onto.lean}{AEC/Section11/infra\_11\_13\_dom\_onto.lean}}\par\smallskip

\subsubsection{\texorpdfstring{All-domination passes along an onto arrow over \texttt{X} matching the tuples}{All-domination passes along an onto arrow over X matching the tuples}}\label{lean:AEC.Section11.infra_11_13_dom_transport}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_13_enum_fresh} (sections/11-geometric-systems.tex, lines 848--856).}\par\smallskip

- reading: Definition 7.4 is a condition on the types \texttt{tp(b, c/X)} of bounded tuples; an arrow \texttt{Z → U} over \texttt{X}, onto at every vertex and carrying \texttt{c} to \texttt{b}, is an isomorphism of hosts (its inverse is permitted by coherence), so every bounded tuple of \texttt{U} is the image of one of \texttt{Z} with the same type and the same isolating parameters.

\textbf{Theorem} (\texttt{infra\_11\_13\_sgt\_host\_pre}). A permitted arrow of hosts over the base, carrying the coordinates of \texttt{t0} to those of \texttt{t1}, lets \texttt{t0} inherit every Galois-type identification of \texttt{t1}.

\textbf{Theorem} (\texttt{infra\_11\_13\_dom\_transport}). Under the hypotheses displayed in its signature, \texttt{AllDominated sf hsf ι b}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_13_dom_transport.lean}{AEC/Section11/infra\_11\_13\_dom\_transport.lean}}\par\smallskip

\subsubsection{\texorpdfstring{U\texttt{ is all-dominated over }X + b}{U is all-dominated over X + b}}\label{lean:AEC.Section11.infra_11_13_dominated}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section11.infra_11_13_enum_fresh} (sections/11-geometric-systems.tex, lines 848--856).}\par\smallskip

- assembly: \texttt{infra\_11\_13\_dom\_hull\_embed} (hull and embedding), \texttt{infra\_11\_13\_dom\_onto} (V = U), \texttt{infra\_11\_13\_dom\_transport} (all-domination carried to \texttt{U}).

\textbf{Theorem} (\texttt{infra\_11\_13\_dominated}). Under the hypotheses displayed in its signature, \texttt{∃ T', EligibleSubclass T T' ∧ ∃ hT' : Tail W.eligible T', ComplementsAllDominated K S W Gd T' hT'}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_13_dominated.lean}{AEC/Section11/infra\_11\_13\_dominated.lean}}\par\smallskip

\subsubsection{\texorpdfstring{U\texttt{ embeds over }X\texttt{ into any extension realizing a prescribed matching of }b}{U embeds over X into any extension realizing a prescribed matching of b}}\label{lean:AEC.Section11.infra_11_13_embed}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 858--862 --- proof of Claim 11.13}
A prescribed matching of $b$ into another extension gives
the same whole type over $X$, by
Claim~11.11.  Primeness of the all-dominated
object therefore gives the desired arrow fixing $X$ and
realizing that matching.
\end{sourcequote}

- reading: the whole type is Claim 11.11's bounded clause (both lists jointly fresh with the same labels); primeness is Theorem 7.9's embedding of an all-dominated realization, applied to \texttt{U}, all-dominated by the first clause.

\textbf{Theorem} (\texttt{infra\_11\_13\_embed}). Under the hypotheses displayed in its signature, \texttt{∃ T', EligibleSubclass T T' ∧ ∃ hT' : Tail W.eligible T', ComplementsEmbed K S W Gd T' hT'}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section11/infra_11_13_embed.lean}{AEC/Section11/infra\_11\_13\_embed.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 865--870}
We finish the second assertion of the theorem.  Identify the two
bases with $X$, and keep the prescribed bijections of all
complementary pieces.  Choose countable exhaustions of the two
targets by bounded lists; these exist because the eligible level
$\mu$ has cofinality $\omega$ and there are only finitely many
vertex sorts.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 870--875}
Construct alternating isomorphisms between
subextensions of the two targets.  Initially use $\id_X$.
Maintain the invariant that the complementary pieces in each
current subextension are subsets of the specified target pieces,
and that the current isomorphism agrees with their prescribed
bijections.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 877--882}
At a forth step, apply Claim~11.12 over the current
subextension on the first side to include the next bounded list
and to use only remaining specified coordinates.  Its new
complementary list is bounded.  The corresponding coordinates
on the second side are jointly fresh over its current
subextension.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 882--889}
Claim~11.13, transported by the
current isomorphism, embeds the enlarged subextension into the
second target over that isomorphism and realizes their
prescribed matching.  Its image is the next subextension there.
The span identities show that its complementary pieces are
exactly the specified images of the new pieces, so the invariant
is preserved.  A back step applies the same construction with
the roles interchanged.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 891--897}
The union of these countably many coherent isomorphisms covers
both targets, since every list in both exhaustions is eventually
included.  It is therefore a system isomorphism over $X$.
It realizes all prescribed basis bijections: every basis element
is eventually in the domain, and the invariant determines its
image.  This proves the second assertion, with no lower bound
on complementary cardinalities.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/11-geometric-systems.tex}, lines 899--904}
The induction is complete.  At each fixed finite number of axes
there are only finitely many active-label families.  Taking the
maximum of their finitely many bounds gives the stated
uniformity.  Simultaneous closure through all finite numbers of
axes is addressed separately in
Theorem~13.5.
\end{sourcequote}

\clearpage
\setcounter{section}{11}
\section{\texorpdfstring{Exact isomorphisms of geometric systems}{Exact isomorphisms of geometric systems}}\label{sec:12}

\begin{figure}[H]
\centering
\includegraphics[width=451pt,height=0.80\textheight,keepaspectratio]{blueprint-s12-0-opening-text-part1.png}
\caption{Blueprint of the opening text of Section 12: one node per Lean module section; an arrow from A to B means that A imports B (part 1 of 8; arrows between parts are omitted)}
\end{figure}

\begin{figure}[H]
\centering
\includegraphics[width=451pt,height=0.80\textheight,keepaspectratio]{blueprint-s12-0-opening-text-part2.png}
\caption{Blueprint of the opening text of Section 12: one node per Lean module section; an arrow from A to B means that A imports B (part 2 of 8; arrows between parts are omitted)}
\end{figure}

\begin{figure}[H]
\centering
\includegraphics[width=451pt,height=0.80\textheight,keepaspectratio]{blueprint-s12-0-opening-text-part3.png}
\caption{Blueprint of the opening text of Section 12: one node per Lean module section; an arrow from A to B means that A imports B (part 3 of 8; arrows between parts are omitted)}
\end{figure}

\begin{figure}[H]
\centering
\includegraphics[width=451pt,height=0.80\textheight,keepaspectratio]{blueprint-s12-0-opening-text-part4.png}
\caption{Blueprint of the opening text of Section 12: one node per Lean module section; an arrow from A to B means that A imports B (part 4 of 8; arrows between parts are omitted)}
\end{figure}

\begin{figure}[H]
\centering
\includegraphics[width=451pt,height=0.80\textheight,keepaspectratio]{blueprint-s12-0-opening-text-part5.png}
\caption{Blueprint of the opening text of Section 12: one node per Lean module section; an arrow from A to B means that A imports B (part 5 of 8; arrows between parts are omitted)}
\end{figure}

\begin{figure}[H]
\centering
\includegraphics[width=451pt,height=0.80\textheight,keepaspectratio]{blueprint-s12-0-opening-text-part6.png}
\caption{Blueprint of the opening text of Section 12: one node per Lean module section; an arrow from A to B means that A imports B (part 6 of 8; arrows between parts are omitted)}
\end{figure}

\begin{figure}[H]
\centering
\includegraphics[width=451pt,height=0.80\textheight,keepaspectratio]{blueprint-s12-0-opening-text-part7.png}
\caption{Blueprint of the opening text of Section 12: one node per Lean module section; an arrow from A to B means that A imports B (part 7 of 8; arrows between parts are omitted)}
\end{figure}

\begin{figure}[H]
\centering
\includegraphics[width=351pt,height=0.80\textheight,keepaspectratio]{blueprint-s12-0-opening-text-part8.png}
\caption{Blueprint of the opening text of Section 12: one node per Lean module section; an arrow from A to B means that A imports B (part 8 of 8; arrows between parts are omitted)}
\end{figure}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 4--9}
We continue with the pointed pregeometry of
Theorem~10.5, above the threshold of
Corollary~10.10.  A shape and its active labels have the
meaning of Definition~11.1.  Unless otherwise stated, every
active basis piece in this section has cardinality equal to the uniform
level~$\mu$.  The bases remain auxiliary choices.
\end{sourcequote}

\subsubsection{\texorpdfstring{A prescribed boundary isomorphism is a family of pointed isomorphisms \texttt{h\_s : X\_s⁻ → X\_s⁺} for proper faces …}{A prescribed boundary isomorphism is a family of pointed isomorphisms h\_s : X\_s X\_s+ for proper faces ...}}\label{lean:AEC.Section12.PrescribedBoundaryIso}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 13--24 --- Definition 12.1}
\textbf{Definition 12.1} (A prescribed boundary isomorphism).\enspace Let $a$ be a finite ordered set of axes, and let
$\mathcal X^-=(X_s^-:s\subseteq a)$ and
$\mathcal X^+=(X_s^+:s\subseteq a)$ be systems of the same shape.
A prescribed boundary isomorphism is a family
\[
 h_s:X_s^-\longrightarrow X_s^+\qquad(s\subsetneq a)
\]
of pointed isomorphisms such that
$h_t\mathbin{\upharpoonright}X_s^-=h_s$ whenever
$s\subseteq t\subsetneq a$.  This condition refers to the displayed
inclusions.  It does not add an assumption about intersections of two
incomparable vertices inside the top.
\end{sourcequote}

\textbf{Structure} (\texttt{PrescribedBoundaryIso}). A prescribed boundary isomorphism is a family of pointed isomorphisms \texttt{h\_s : X\_s⁻ → X\_s⁺} for proper faces \texttt{s}, commuting with the displayed inclusions.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/PrescribedBoundaryIso.lean}{AEC/Section12/PrescribedBoundaryIso.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 27--32}
A list on the boundary can consequently be specified by assigning a
proper face to each of its occurrences.  Before consistency on actual
intersections has been proved, its prescribed image means the list
obtained by applying the corresponding $h_s$ to each occurrence.
In particular, the assertion that two occurrences name the same element
is one of the atomic comparisons that must be preserved.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 36--40 --- Theorem 12.2}
\textbf{Theorem 12.2} (Exact geometric boundary lifting).\enspace For every finite allowed shape, at all sufficiently closed uniform
levels, every prescribed boundary isomorphism between two systems of
that shape extends to a pointed isomorphism of their tops.  The top
isomorphism, together with its prescribed restrictions, is an
isomorphism of the systems.
\end{sourcequote}

\subsubsection{\texorpdfstring{The numbered results of Section 12}{The numbered results of Section 12}}\label{lean:AEC.Section12.Results}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 42--46 --- Theorem 12.2}
The refinements of the eligible levels needed for a fixed shape use
only the one-dimensional bounds for its working scheme, the bounds
for its tiling layouts, and the corresponding assertions for shapes
on fewer axes.  In particular these refinements have the uniformity
specified in Section~13.
\end{sourcequote}

Shared defs/setup live in \texttt{ResultsSupport.lean}.

\textbf{Theorem} (\texttt{infra\_12\_2\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ExactBoundaryLiftingAt D n L μ}.

\textbf{Theorem} (\texttt{theorem\_12\_2}). For every finite allowed shape, at all sufficiently closed uniform levels, every prescribed boundary isomorphism between two systems of that shape extends to a pointed isomorphism of their tops; the top isomorphism with its prescribed restrictions is an isomorphism of the systems.

The former statement for arbitrary systems was false (\texttt{AEC.Audit.theorem\_12\_2\_arbitrary\_false}).

\textbf{Theorem} (\texttt{infra\_12\_3\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, (∀ m < n, ∀ L' : Set (Finset (Fin m)), Admissible m L' → ExactBoundaryLiftingAt D m L' μ) → ∀ (X Y : …}.

\textbf{Theorem} (\texttt{lemma\_12\_3}). Assume exact geometric boundary lifting for all allowed shapes on fewer than \texttt{n} axes. At a sufficiently closed uniform level, a prescribed boundary isomorphism between two \texttt{n}-axis systems preserves the bounded \texttt{K}-diagram of every occurrence-tagged boundary list, computed in the top models.

The former statement about arbitrary systems was false (\texttt{AEC.Audit.lemma\_12\_3\_false}: faces disjoint in one top, identified in the other).

(Convention 5.3, 2114). Theorem 12.2's active step  must intersect this class with eligible ones.

\textbf{Theorem} (\texttt{infra\_12\_5\_assemble}). Under the hypotheses displayed in its signature, \texttt{Lemma125Conclusion K E D}.

\textbf{Theorem} (\texttt{lemma\_12\_5}). There is a monotone bound \texttt{g(σ, τ)} such that two placements of tuples of length at most \texttt{σ} in order enlargements of \texttt{J}, with a fixed tuple \texttt{c} of length at most \texttt{τ}, have the same comparison over the parameter layout together with \texttt{c} once they agree on every parameter query of size at most \texttt{g(σ, τ)}.

The parameter layout is the rationally tiled order \texttt{J = J₀ + Σ Hᵢ × ℚ} and the queries come from \texttt{B = ⋃\_\{A ∈ 𝒜\} E(J\_A)}, at levels \texttt{µ = |J|} of an eligible subclass above \texttt{σ, τ, |J₀|} and the bound. The earlier original form is refuted in \texttt{AEC.Audit.lemma\_12\_5\_original\_false}.

\textbf{Theorem} (\texttt{infra\_12\_6\_assemble}). Under the hypotheses displayed in its signature, \texttt{∀ g : Cardinal.\{u\} → Cardinal.\{u\} → Cardinal.\{u\}, ∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ∀ \{J Jstar : Type u\} [LinearOrder J] [LinearOrder Jstar] …}.

\textbf{Theorem} (\texttt{lemma\_12\_6}). Let \texttt{E(J)} be a pointed presentation of cardinality \texttt{μ} at a sufficiently closed uniform level, \texttt{V ⊆ J} a convex substrip of cardinality \texttt{μ}, and \texttt{B ⊆ E(J)} a parameter layout represented by positions in \texttt{J \textbackslash{} V}. If a bounded tuple \texttt{z*} of \texttt{E(J*)}, \texttt{J ⊆ J*}, has a placed comparison over \texttt{B}, a tuple \texttt{z} of \texttt{E(J)} has the same comparison over every bounded list from \texttt{B}, retaining specified old entries whose representations avoid \texttt{V}.

The former statement had no strip (false: \texttt{AEC.Audit.lemma\_12\_6\_false}, \texttt{J} a point). The pointedness of \texttt{E} is not represented.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/Results.lean}{AEC/Section12/Results.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 49--54}
We prove the theorem by induction on the number of axes.  At zero axes
it is pointed categoricity.  The induction at a positive number of
axes has two parts: preserving the joint diagrams of the entire
boundary, and realizing successive extensions of a partial match
inside the given target.  The first part supplies, among other
things, the missing compatibility on actual intersections.
\end{sourcequote}

\subsubsection{\texorpdfstring{Preserving the bounded K-diagram of an occurrence-tagged boundary list}{Preserving the bounded K-diagram of an occurrence-tagged boundary list}}\label{lean:AEC.Section12.JointDiagram}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 58--62 --- Lemma 12.3}
\textbf{Lemma 12.3} (Joint boundary comparisons).\enspace Assume exact geometric boundary lifting for all allowed shapes on
fewer than $n$ axes.  At a sufficiently closed uniform level, a
prescribed boundary isomorphism between two $n$-axis systems preserves
the bounded $\K$-diagram of every occurrence-tagged boundary list,
computed in the respective top models.
\end{sourcequote}

This module establishes the following: definition: a prescribed boundary isomorphism preserves the bounded K-diagram of an occurrence-tagged boundary list, computed in the respective top models.

\textbf{Definition} (\texttt{PrescribedBoundaryIso.JointDiagramAt}). \texttt{h} \textbf{preserves the bounded K-diagram} of the occurrence-tagged boundary list \texttt{occ}: for every infinite bound \texttt{σ}, the list and its prescribed image have the same \texttt{σ}-diagram in the tops.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/JointDiagram.lean}{AEC/Section12/JointDiagram.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assume exact geometric boundary lifting for all allowed shapes on fewer than n axes}{Assume exact geometric boundary lifting for all allowed shapes on fewer than n axes}}\label{lean:AEC.Section12.infra_12_3_above}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.JointDiagram} (sections/12-geometric-boundaries.tex, lines 58--62).}\par\smallskip

(Proposition 4.2) "t(σ) > ℓ + σ a categoricity cardinal for every infinite σ" (bounded diagrams are defined for infinite bounds only) and

\textbf{Theorem} (\texttt{infra\_12\_3\_above}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, (∀ m < n, ∀ L' : Set (Finset (Fin m)), Admissible m L' → ExactBoundaryLiftingAt D m L' μ) → ∀ (X Y : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_above.lean}{AEC/Section12/infra\_12\_3\_above.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Zero axes: the boundary is empty, so the only boundary list is empty; its diagrams in the two tops agree by …}{Zero axes: the boundary is empty, so the only boundary list is empty; its diagrams in the two tops agree by ...}}\label{lean:AEC.Section12.infra_12_3_act_zero}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 66--70 --- proof of Lemma 12.3}
\emph{Proof.}\enspace If the top label is inactive, let $u$ be the largest active label.
It is a proper subset of the axis set, and the top vertex is $X_u$.
Every vertex is the vertex at its largest active lower label, which
is contained in $u$.  Thus the map at $u$ already gives all the
comparisons in question.  We may assume the top label is active.
\end{sourcequote}

This module establishes the following: zero axes: the boundary is empty, so the only boundary list is empty; its diagrams in the two tops agree by pointed categoricity.

\textbf{Theorem} (\texttt{infra\_12\_3\_act\_zero}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ∀ (X Y : GeometricSystem K 0 (\{∅\} : Set (Finset (Fin 0)))) (PX : X.IsPointed D) (PY : Y.IsPointed D), …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_act_zero.lean}{AEC/Section12/infra\_12\_3\_act\_zero.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Top label inactive: every vertex is the vertex at its largest active lower label, contained in the largest …}{Top label inactive: every vertex is the vertex at its largest active lower label, contained in the largest ...}}\label{lean:AEC.Section12.infra_12_3_inactive}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_3_act_zero} (sections/12-geometric-boundaries.tex, lines 66--70).}\par\smallskip

This module establishes the following: top label inactive: every vertex is the vertex at its largest active lower label, contained in the largest active label u, so the prescribed map at u gives all comparisons.

\textbf{Theorem} (\texttt{infra\_12\_3\_inactive}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, (∀ m < n, ∀ L' : Set (Finset (Fin m)), Admissible m L' → ExactBoundaryLiftingAt D m L' μ) → ∀ (X Y : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_inactive.lean}{AEC/Section12/infra\_12\_3\_inactive.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Every vertex of a pointed system uniform at a level µ above the Corollary 10.10 threshold has cardinality µ: …}{Every vertex of a pointed system uniform at a level mu above the Corollary 10.10 threshold has cardinality mu: ...}}\label{lean:AEC.Section12.infra_12_3_vertex_card}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_3_act_zero} (sections/12-geometric-boundaries.tex, lines 66--70).}\par\smallskip

Generalizes \texttt{infra\_11\_10\_zero\_card} (zero axes) to any number of axes by the same Corollary 10.10 rank argument, with the spanning set the union of the piece images below t (\texttt{GeometricSystem.lower}).

\textbf{Theorem} (\texttt{infra\_12\_3\_vertex\_card}). Under the hypotheses displayed in its signature, \texttt{∃ lam : Cardinal.\{u\}, ∀ \{n : ℕ\} \{L : Set (Finset (Fin n))\} (μ : Cardinal.\{u\}), lam < μ → ∀ (Y : GeometricSystem K n L), Y.IsPointed D → Y.UniformAt μ → ∀ t, Model.card …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_vertex_card.lean}{AEC/Section12/infra\_12\_3\_vertex\_card.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 72--80 --- proof of Lemma 12.3}
Write the axis set as $a\cup\{k\}$, with $k$ last and $|a|=n-1$.
Splitting off $k$ writes the two systems as
\[
 X^-\longrightarrow Y^- ,\qquad X^+\longrightarrow Y^+
\]
in the scheme $\mathcal G_L$ on $a$.
Its categoricity is supplied by
Theorem~11.9; after refining the levels,
Proposition~11.7 supplies its working package.
\end{sourcequote}

\subsubsection{\texorpdfstring{Steps of shape Q in G\_L}{Steps of shape Q in G\_L}}\label{lean:AEC.Section12.StepOfShape}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 81--88 --- proof of Lemma 12.3}
The arrows add rank $\mu$ at the labels in a fixed upward closed
$Q\subseteq L$ and add no rank at the other labels.  Call such a
step a step of shape~$Q$.  The boundary prescription gives a full
system isomorphism $e:X^-\simeq X^+$ and compatible isomorphisms
\[
 h_s:Y_s^-\simeq Y_s^+\qquad(s\subsetneq a)
\]
whose restrictions to $X_s^-$ agree with~$e$.
\end{sourcequote}

Used by the active-top cases of Theorem 12.2 and Lemma 12.3 , together with the branch worlds and reference chain still to be defined.

\textbf{Definition} (\texttt{GeometricArrow.IsStepOfShape}). A \textasteriskcentered{}\textasteriskcentered{}step of shape \texttt{Q the source Q ⊆ L} is upward closed, and the arrow adds rank \texttt{µ} at every label of \texttt{Q} and no rank at the other labels of \texttt{L}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/StepOfShape.lean}{AEC/Section12/StepOfShape.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Splitting off the last axis}{Splitting off the last axis}}\label{lean:AEC.Section12.SplitLastAxis}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.StepOfShape} (sections/12-geometric-boundaries.tex, lines 81--88).}\par\smallskip

The lower part e of the boundary prescription is defined on every lower vertex, since every lower vertex s is the proper face s of the (n+1)-axis system.

\textbf{Theorem} (\texttt{castUp\_ne\_univ}). A lower label is a proper face of the system on one more axis.

\textbf{Theorem} (\texttt{withLast\_ne\_univ}). An upper label over a proper lower label is a proper face.

\textbf{Definition} (\texttt{PrescribedBoundaryIso.splitLower}). The full system isomorphism \texttt{e : X⁻ ≃ X⁺} of the lower layers given by a boundary prescription .

\textbf{Definition} (\texttt{PrescribedBoundaryIso.splitUpper}). The compatible isomorphisms \texttt{h\_s : Y\_s⁻ ≃ Y\_s⁺} (\texttt{s ⊊ a}) of the proper upper vertices, as a prescribed boundary isomorphism of the upper layers .

\textbf{Theorem} (\texttt{PrescribedBoundaryIso.splitUpper\_layerMap}). The upper maps restrict to \texttt{e} on the lower vertices .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/SplitLastAxis.lean}{AEC/Section12/SplitLastAxis.lean}}\par\smallskip

\subsubsection{\texorpdfstring{B1) the minus child: splitting off the last axis of X gives the pointed uniform lower layer X⁻, the pointed …}{B1) the minus child: splitting off the last axis of X gives the pointed uniform lower layer X, the pointed ...}}\label{lean:AEC.Section12.infra_12_3_fail_minus}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.StepOfShape} (sections/12-geometric-boundaries.tex, lines 81--88).}\par\smallskip

This module establishes the following: (b1) the minus child: splitting off the last axis of X gives the pointed uniform lower layer X⁻, the pointed uniform upper layer Y⁻ and the layer arrow X⁻ → Y⁻, a step of shape Q whose complementary pieces are the upper pieces.

\textbf{Theorem} (\texttt{infra\_12\_3\_fail\_minus}). Under the hypotheses displayed in its signature, \texttt{∃ θ : Cardinal.\{u\}, ∀ μ, θ ≤ μ → ∀ (X : GeometricSystem K (m + 1) (extendFamily m L Q)) (PX : X.IsPointed D), X.UniformAt μ → ∃ (PXm : (X.lowerLayer hL).IsPointed D) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_fail_minus.lean}{AEC/Section12/infra\_12\_3\_fail\_minus.lean}}\par\smallskip

\subsubsection{\texorpdfstring{B3) the plus child: Y's upper layer, re-pieced by the images of the pieces of X⁻ under e followed by Y's …}{B3) the plus child: Y's upper layer, re-pieced by the images of the pieces of X under e followed by Y's ...}}\label{lean:AEC.Section12.infra_12_3_fail_plus}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.StepOfShape} (sections/12-geometric-boundaries.tex, lines 81--88).}\par\smallskip

This module establishes the following: (b3) the plus child: Y's upper layer, re-pieced by the images of the pieces of X⁻ under e followed by Y's layer map, together with Y's upper pieces, is pointed and uniform, and X⁻ →e X⁺ → Y⁺ is a pointed step of shape Q into it.

\textbf{Theorem} (\texttt{infra\_12\_3\_fail\_plus}). Under the hypotheses displayed in its signature, \texttt{∃ θ : Cardinal.\{u\}, ∀ μ, θ ≤ μ → ∀ (X Y : GeometricSystem K (m + 1) (extendFamily m L Q)) (PX : X.IsPointed D) (PY : Y.IsPointed D), X.UniformAt μ → Y.UniformAt μ → ∀ h …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_fail_plus.lean}{AEC/Section12/infra\_12\_3\_fail\_plus.lean}}\par\smallskip

\subsubsection{\texorpdfstring{B4) reindexing: a difference of bounded diagrams persists under a bijective reindexing of the lists (used to …}{B4) reindexing: a difference of bounded diagrams persists under a bijective reindexing of the lists (used to ...}}\label{lean:AEC.Section12.infra_12_3_fail_reindex}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 90--94 --- proof of Lemma 12.3}
If joint comparison fails, choose bounded lists $f$ from $X^-$ and
$d^-$ from the proper vertices of $Y^-$ witnessing failure, and put
$d^+=h(d^-)$.  All occurrences from the lower layer may be included
in $f$; all the remaining occurrences lie in these upper proper
vertices.
\end{sourcequote}

\textbf{Theorem} (\texttt{infra\_12\_3\_fail\_reindex}). Under the hypotheses displayed in its signature, \texttt{¬ SD.same hγ hM hN hMc hNc (fun c => xs (e c)) (fun c => ys (e c))}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_fail_reindex.lean}{AEC/Section12/infra\_12\_3\_fail\_reindex.lean}}\par\smallskip

\subsubsection{\texorpdfstring{B5) the failing lists (13): a failure of joint comparison is read as a bounded list f of the top of X⁻ (all …}{B5) the failing lists (13): a failure of joint comparison is read as a bounded list f of the top of X (all ...}}\label{lean:AEC.Section12.infra_12_3_fail_lists}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_3_fail_reindex} (sections/12-geometric-boundaries.tex, lines 90--94).}\par\smallskip

This module establishes the following: (b5) the failing lists (13): a failure of joint comparison is read as a bounded list f of the top of X⁻ (all lower-face occurrences) followed by an upper test d⁻ in the proper upper vertices, with d⁺ = h(d⁻), whose comparisons in the tops of Y⁻ and Y⁺ differ at an infinite bound σ < µ.

\textbf{Theorem} (\texttt{infra\_12\_3\_fail\_lists}). Under the hypotheses displayed in its signature, \texttt{∃ (αf β : Type u) (f : αf → ((X.lowerLayer hL).vertex Finset.univ).carrier) (tf : β → \{s : Finset (Fin m) // s ≠ Finset.univ\}) (d : ∀ j, ((X.upperLayer hL hQ).vertex (tf …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_fail_lists.lean}{AEC/Section12/infra\_12\_3\_fail\_lists.lean}}\par\smallskip

\subsubsection{\texorpdfstring{B) failing lists (13): from a failure of joint comparison with an upper occurrence, the lower layer X⁻ …}{B) failing lists (13): from a failure of joint comparison with an upper occurrence, the lower layer X ...}}\label{lean:AEC.Section12.infra_12_3_up_failing}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_3_fail_reindex} (sections/12-geometric-boundaries.tex, lines 90--94).}\par\smallskip

Originally a piece of \texttt{infra\_12\_3\_act\_upper} (split (a)–(h) of its file note).

\textbf{Theorem} (\texttt{infra\_12\_3\_up\_failing}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ∀ (X Y : GeometricSystem K (m + 1) (extendFamily m L Q)) (PX : X.IsPointed D) (PY : Y.IsPointed D), …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_up_failing.lean}{AEC/Section12/infra\_12\_3\_up\_failing.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 94--102 --- proof of Lemma 12.3}
The comparisons of
\begin{equation}
 (f,d^-)\text{ in }Y^-
 \quad\text{and}\quad
 (e(f),d^+)\text{ in }Y^+
\end{equation}
differ.  The notation in (13) includes
the indicated vertex occurrences.
\end{sourcequote}

\subsubsection{\texorpdfstring{No upper test: every occurrence lies on a lower face (not containing the last axis k); the base isomorphism e …}{No upper test: every occurrence lies on a lower face (not containing the last axis k); the base isomorphism e ...}}\label{lean:AEC.Section12.infra_12_3_act_lower}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 102--104 --- proof of Lemma 12.3}
If there is no upper test $d^-$,
the base isomorphism and the strong arrows already give equality,
so this case cannot witness failure.
\end{sourcequote}

This module establishes the following: no upper test: every occurrence lies on a lower face (not containing the last axis k); the base isomorphism e on the lower top and the strong inclusions give equality.

\textbf{Theorem} (\texttt{infra\_12\_3\_act\_lower}). Under the hypotheses displayed in its signature, \texttt{∃ θ : Cardinal.\{u\}, ∀ μ, θ ≤ μ → ∀ (X Y : GeometricSystem K (m + 1) (extendFamily m L Q)) (PX : X.IsPointed D) (PY : Y.IsPointed D), X.UniformAt μ → Y.UniformAt μ → ∀ h …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_act_lower.lean}{AEC/Section12/infra\_12\_3\_act\_lower.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 12.3}{Assembly of the proof of result 12.3}}\label{lean:AEC.Section12.infra_12_3_remaining}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 106--110 --- proof of Lemma 12.3}
A system isomorphism matching these lists would in particular be a
$\K$-isomorphism of the tops matching them.  Hence the working
$\mathcal G_L$-diagrams of the lists in
(13) also differ.  Choose an infinite
cardinal $\sigma<\mu$ bounding the lengths of the lists.
\end{sourcequote}

(Proposition 4.2) "t(σ) > ℓ + σ a categoricity cardinal for every infinite σ" (bounded diagrams are defined for infinite bounds only) and

\textbf{Theorem} (\texttt{infra\_12\_3\_remaining}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, (∀ m < n, ∀ L' : Set (Finset (Fin m)), Admissible m L' → ExactBoundaryLiftingAt D m L' μ) → ∀ (X Y : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_remaining.lean}{AEC/Section12/infra\_12\_3\_remaining.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A) levels and scale: the working scheme G\_L on a (categoricity by Theorem 11.9, working package by …}{A) levels and scale: the working scheme G\_L on a (categoricity by Theorem 11.9, working package by ...}}\label{lean:AEC.Section12.infra_12_3_up_scale}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 110--115 --- proof of Lemma 12.3}
Enlarge a
cardinal $\chi<\mu$ so that $\chi^\sigma=\chi$, it bounds the
relevant labels and parameter-orbit constants, so that
Lemma~6.1 gives at most $\chi$ orbits of
$\sigma$-lists over $\chi$ parameters.  Choose $\mu$ closed far enough that all
the following tree costs are below it.
\end{sourcequote}

\texttt{proposition\_11\_7} gives the working package and the faces (\texttt{GLSchemeBase}); levels are the strong limits of its eligible class above the template labels (\texttt{infra\_11\_10\_strong\_part}); the scale is \texttt{exists\_treeScale\_of\_strongLimit}.

\textbf{Theorem} (\texttt{infra\_12\_3\_up\_scale}). Under the hypotheses displayed in its signature, \texttt{∃ (W : WorkingScheme K (glShape m)) (\_ : IsWorkingPackage W) (Gb : GLSchemeBase W D m L) (Pd : TermPresentationData W) (T : Set Cardinal.\{u\}), EligibleSubclass Set.univ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_up_scale.lean}{AEC/Section12/infra\_12\_3\_up\_scale.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 115--117 --- proof of Lemma 12.3}
Let $\epsilon$ be the least
infinite cardinal with $2^\epsilon>\chi$.  There are at most $\chi$
nodes below height $\epsilon$, and $2^\epsilon<\mu$ leaves.
\end{sourcequote}

\subsubsection{\texorpdfstring{Branch worlds and the reference chain}{Branch worlds and the reference chain}}\label{lean:AEC.Section12.BranchTree}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 119--123 --- proof of Lemma 12.3}
We construct a binary tree of branch worlds $C_\eta$ in
$\mathcal G_L$, for $\eta\in{}^{\le\epsilon}2$, and a single
increasing reference chain $(R_i:i\le\epsilon)$ in that scheme.
All these objects have level~$\mu$.  A branch world carries a copy
$f_\eta$ of~$f$.
\end{sourcequote}

Their opposite comparisons with f\_η are part of the successor step of the proof, not of the invariant (14).

\textbf{Theorem} (\texttt{branchRoot\_le}). The root has length \texttt{0 ≤ ϵ}.

\textbf{Definition} (\texttt{branchRestrict}). A construction producing a term of \texttt{Set.Iio i → Bool}.

\textbf{Definition} (\texttt{branchSnoc}). A construction producing a term of \texttt{Set.Iio (Order.succ i) → Bool}.

\textbf{Structure} (\texttt{BranchTree}). \textbf{The tree of branch worlds and the reference chain} (, invariant (14)), for a list \texttt{f} of the top of \texttt{X}, upper tests indexed by \texttt{β}, in the shape \texttt{L} on \texttt{n} axes, steps of shape \texttt{Q}, level \texttt{μ} and height \texttt{ϵ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/BranchTree.lean}{AEC/Section12/BranchTree.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Upper test present: split off the last axis k (X⁻ → Y⁻, X⁺ → Y⁺, steps of shape Q in G\_L on a), take failing …}{Upper test present: split off the last axis k (X Y, X+ Y+, steps of shape Q in G\_L on a), take failing ...}}\label{lean:AEC.Section12.infra_12_3_act_upper}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.BranchTree} (sections/12-geometric-boundaries.tex, lines 119--123).}\par\smallskip

Next split (machinery in SplitLastAxis.lean, BranchTree.lean; scale \texttt{TreeScale} and orbit bound \texttt{general\_lemma\_6\_1\_scheme} as in Claim 11.10): (a) levels and scale ; (b) failing lists (13) and the working-diagram difference ; (c) successor stage: return isomorphism X⁻ ≃ C\_η taking f to f\_η and the two children with opposite comparisons ; (d) plus-child boundary extension over s ⊊ a by the induction hypothesis on s ∪ \{k\} ; (e) limit stage by unions ; (f) leaf isomorphisms j\_η : C\_η ≃ R\_ϵ ; (g) separation of the 2\textasciicircum{}ϵ lists j\_η(f\_η) over A ; (h) the count contradiction.

\textbf{Theorem} (\texttt{infra\_12\_3\_act\_upper}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, (∀ m' < m + 1, ∀ L' : Set (Finset (Fin m')), Admissible m' L' → ExactBoundaryLiftingAt D m' L' μ) → ∀ (X Y …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_act_upper.lean}{AEC/Section12/infra\_12\_3\_act\_upper.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Top label active: split off the last axis k, read both systems as steps of shape Q in G\_L on a, and refute a …}{Top label active: split off the last axis k, read both systems as steps of shape Q in G\_L on a, and refute a ...}}\label{lean:AEC.Section12.infra_12_3_active}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.BranchTree} (sections/12-geometric-boundaries.tex, lines 119--123).}\par\smallskip

(Proposition 4.2) "t(σ) > ℓ + σ a categoricity cardinal for every infinite σ" (bounded diagrams are defined for infinite bounds only) and

\textbf{Theorem} (\texttt{infra\_12\_3\_active}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, (∀ m < n, ∀ L' : Set (Finset (Fin m)), Admissible m L' → ExactBoundaryLiftingAt D m L' μ) → ∀ (X Y : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_active.lean}{AEC/Section12/infra\_12\_3\_active.lean}}\par\smallskip

\subsubsection{\texorpdfstring{T4) a stage of strict height succ ϵ (levels i < succ ϵ, i.e. i ≤ ϵ) is a BranchTree of height ϵ with the …}{T4) a stage of strict height succ epsilon (levels i < succ epsilon, i.e. i epsilon) is a BranchTree of height epsilon with the ...}}\label{lean:AEC.Section12.infra_12_3_tree_out}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.BranchTree} (sections/12-geometric-boundaries.tex, lines 119--123).}\par\smallskip

This module establishes the following: (t4) a stage of strict height succ ϵ (levels i < succ ϵ, i.e. i ≤ ϵ) is a BranchTree of height ϵ with the splitting property: reindex the bounds along Order.lt\_succ\_iff.

\textbf{Theorem} (\texttt{infra\_12\_3\_tree\_out}). Under the hypotheses displayed in its signature, \texttt{∃ Tr : BranchTree K D L Q μ ϵ β X f, Tr.Splits SD}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_tree_out.lean}{AEC/Section12/infra\_12\_3\_tree\_out.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 123--130 --- proof of Lemma 12.3}
For every node $\eta$ of length $i$ the invariant
also includes a prescribed isomorphism
\begin{equation}
 b_\eta:\partial C_\eta\simeq\partial R_i.
\end{equation}
Along a branch, these boundary maps commute with the inclusions into
later branch and reference worlds.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 130--133 --- proof of Lemma 12.3}
At each splitting node, the two
new copies of its upper test $d$ have the same image in the next
reference boundary.  Those images will be retained at all later
stages.
\end{sourcequote}

\subsubsection{\texorpdfstring{T3b) adding a top level: a stage of strict height ℓ > 0 together with the data of a new top level ℓ extends …}{T3b) adding a top level: a stage of strict height l > 0 together with the data of a new top level l extends ...}}\label{lean:AEC.Section12.infra_12_3_tree_extend}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 135--140 --- proof of Lemma 12.3}
Start with $C_\varnothing=R_0=X^-$ and the identity boundary map.
Suppose the objects at level $i$ have been constructed.  Choose a
reference step $R_i\to R_{i+1}$ of shape~$Q$.  Such a step exists:
categoricity of $\mathcal G_L$ identifies $R_i$ with $X^-$, and we
transport the given extension $X^-\to Y^-$ along that
identification.
\end{sourcequote}

This module establishes the following: (t3b) adding a top level: a stage of strict height ℓ > 0 together with the data of a new top level ℓ extends to a stage of strict height succ ℓ restricting to it.

\textbf{Definition} (\texttt{topCase}). A level below succ ℓ is below ℓ or is ℓ.

\textbf{Theorem} (\texttt{topCase\_bad}). Under the hypotheses displayed in its signature, \texttt{False}.

\textbf{Definition} (\texttt{extC}). The branch worlds of the extended stage.

\textbf{Definition} (\texttt{extR}). A construction producing a term of \texttt{GeometricSystem K n L}.

\textbf{Definition} (\texttt{extPC}). A construction producing a term of \texttt{(extC T top i c η).IsPointed D}.

\textbf{Definition} (\texttt{extPR}). A construction producing a term of \texttt{(extR T top i c).IsPointed D}.

\textbf{Theorem} (\texttt{extC\_uniform}). Under the hypotheses displayed in its signature, \texttt{(extC T top i c η).UniformAt μ}.

\textbf{Theorem} (\texttt{extR\_uniform}). Under the hypotheses displayed in its signature, \texttt{(extR T top i c).UniformAt μ}.

\textbf{Definition} (\texttt{extIncC}). A construction producing a term of \texttt{GeometricArrow K (extC T top i ci (branchRestrict hij η)) (extC T top j cj η)}.

\textbf{Definition} (\texttt{extIncR}). A construction producing a term of \texttt{GeometricArrow K (extR T top i ci) (extR T top j cj)}.

\textbf{Definition} (\texttt{extCopy}). A construction producing a term of \texttt{α → ((extC T top i c η).vertex Finset.univ).carrier}.

\textbf{Definition} (\texttt{extB}). A construction producing a term of \texttt{PrescribedBoundaryIso K (extC T top i c η) (extR T top i c)}.

\textbf{Definition} (\texttt{extTF}). A construction producing a term of \texttt{\{s : Finset (Fin n) // s ≠ Finset.univ\}}.

\textbf{Definition} (\texttt{extTest}). A construction producing a term of \texttt{((extC T top (Order.succ i) c (branchSnoc η cc)).vertex (extTF T top i c η j).1).carrier}.

\textbf{Theorem} (\texttt{infra\_12\_3\_tree\_extend}). Under the hypotheses displayed in its signature, \texttt{∃ T' : StrictTree K D SD L Q μ (Order.succ ℓ) β X PX f, T'.restrict (Order.le\_succ ℓ) = T}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_tree_extend.lean}{AEC/Section12/infra\_12\_3\_tree\_extend.lean}}\par\smallskip

\subsubsection{\texorpdfstring{T3a) the root stage of strict height 1: C\_∅ = R\_0 = X⁻ with the copy f and the identity boundary map}{T3a) the root stage of strict height 1: C\_ = R\_0 = X with the copy f and the identity boundary map}}\label{lean:AEC.Section12.infra_12_3_tree_root}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_3_tree_extend} (sections/12-geometric-boundaries.tex, lines 135--140).}\par\smallskip

This module establishes the following: (t3a) the root stage of strict height 1: C\_∅ = R\_0 = X⁻ with the copy f and the identity boundary map.

\textbf{Definition} (\texttt{PrescribedBoundaryIso.refl}). The identity prescribed boundary isomorphism of a system .

\textbf{Theorem} (\texttt{infra\_12\_3\_tree\_root}). Under the hypotheses displayed in its signature, \texttt{Nonempty (StrictTree K D SD L Q μ 1 β X PX f)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_tree_root.lean}{AEC/Section12/infra\_12\_3\_tree\_root.lean}}\par\smallskip

\subsubsection{\texorpdfstring{T1a) the reference step R\_i → R\_\{i+1\}: a pointed uniform step of shape Q over R\_i (the minus child of the …}{T1a) the reference step R\_i R\_i+1: a pointed uniform step of shape Q over R\_i (the minus child of the ...}}\label{lean:AEC.Section12.infra_12_3_tree_succ_ref}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_3_tree_extend} (sections/12-geometric-boundaries.tex, lines 135--140).}\par\smallskip

This module establishes the following: (t1a) the reference step R\_i → R\_\{i+1\}: a pointed uniform step of shape Q over R\_i (the minus child of the return transport over R\_i, along the arrow X⁻ = R\_0 → R\_i).

\textbf{Theorem} (\texttt{infra\_12\_3\_tree\_succ\_ref}). Under the hypotheses displayed in its signature, \texttt{∃ (R' : GeometricSystem K m L) (PR' : R'.IsPointed D) (\_ : R'.UniformAt μ) (r : GeometricArrow K (T.R i hi) R'), r.IsPointed (T.PR i hi) PR' ∧ r.IsStepOfShape Q μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_tree_succ_ref.lean}{AEC/Section12/infra\_12\_3\_tree\_succ\_ref.lean}}\par\smallskip

\subsubsection{\texorpdfstring{T3) the recursion: a stage of strict height succ ϵ exists, by Zorn's lemma on stages of strict heights in [1, …}{T3) the recursion: a stage of strict height succ epsilon exists, by Zorn's lemma on stages of strict heights in [1, ...}}\label{lean:AEC.Section12.infra_12_3_tree_zorn}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_3_tree_extend} (sections/12-geometric-boundaries.tex, lines 135--140).}\par\smallskip

This module establishes the following: (t3) the recursion: a stage of strict height succ ϵ exists, by Zorn's lemma on stages of strict heights in [1, succ ϵ] ordered by agreement (chains: unions; a maximal stage of height ℓ ≤ ϵ would extend by a successor or limit top level).

\textbf{Theorem} (\texttt{infra\_12\_3\_tree\_zorn}). Under the hypotheses displayed in its signature, \texttt{Nonempty (StrictTree K D SD L Q μ (Order.succ ϵ) β X PX f)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_tree_zorn.lean}{AEC/Section12/infra\_12\_3\_tree\_zorn.lean}}\par\smallskip

\subsubsection{\texorpdfstring{B2) the image of a witnessing partition under a pointed system isomorphism (vertexwise strong K-isomorphisms …}{B2) the image of a witnessing partition under a pointed system isomorphism (vertexwise strong K-isomorphisms ...}}\label{lean:AEC.Section12.infra_12_3_fail_image_witness}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 142--147 --- proof of Lemma 12.3}
For each $\eta\in{}^i2$, an isomorphism $X^-\simeq C_\eta$ can
be chosen to take $f$ to $f_\eta$.  Indeed arrows along the branch
preserve its bounded diagram, and equality of bounded diagrams in
the working scheme is implemented by an isomorphism.  Transport
the minus and plus extensions along this return isomorphism, using
$e$ on the plus base.
\end{sourcequote}

\texttt{imageWitness} is its corollary).

\textbf{Theorem} (\texttt{infra\_12\_3\_fail\_image\_witness}). Under the hypotheses displayed in its signature, \texttt{Y.IsWitnessingPartition (fun s hs => e s '' R s hs)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_fail_image_witness.lean}{AEC/Section12/infra\_12\_3\_fail\_image\_witness.lean}}\par\smallskip

\subsubsection{\texorpdfstring{C1) the return isomorphism: over a pointed uniform C receiving a pointed arrow g from X, a pointed …}{C1) the return isomorphism: over a pointed uniform C receiving a pointed arrow g from X, a pointed ...}}\label{lean:AEC.Section12.infra_12_3_ret_iso}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_3_fail_image_witness} (sections/12-geometric-boundaries.tex, lines 142--147).}\par\smallskip

\texttt{infra\_11\_10\_tb\_return\_iso} (bounded-tuple homogeneity) gives a structural isomorphism back fixing the occurrences of f at the top vertex; read back as a pointed bijective system map (as in \texttt{infra\_11\_10\_tb\_transport}).

\textbf{Theorem} (\texttt{infra\_12\_3\_ret\_iso}). Under the hypotheses displayed in its signature, \texttt{∃ ψ : PointedSystemEmb PC PX, (∀ t, Function.Bijective (ψ.onVertex t)) ∧ ∀ a, ψ.onVertex Finset.univ (g.onVertex Finset.univ (f a)) = f a}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_ret_iso.lean}{AEC/Section12/infra\_12\_3\_ret\_iso.lean}}\par\smallskip

\subsubsection{\texorpdfstring{C2) transport of the children along the return isomorphism: precomposing the two child arrows with ψ : C ≃ X …}{C2) transport of the children along the return isomorphism: precomposing the two child arrows with psi : C X ...}}\label{lean:AEC.Section12.infra_12_3_ret_transport}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_3_fail_image_witness} (sections/12-geometric-boundaries.tex, lines 142--147).}\par\smallskip

This module establishes the following: (c2) transport of the children along the return isomorphism: precomposing the two child arrows with ψ : C ≃ X (re-piecing each child by the exchanged pieces, Lemma 11.4) gives children of C for the copy g(f) of f, with the same tests, identification and opposite comparisons.

\textbf{Theorem} (\texttt{infra\_12\_3\_ret\_transport}). Under the hypotheses displayed in its signature, \texttt{Nonempty (BranchChildren D SD Q μ β PC (fun a => g.onVertex Finset.univ (f a)))}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_ret_transport.lean}{AEC/Section12/infra\_12\_3\_ret\_transport.lean}}\par\smallskip

\subsubsection{\texorpdfstring{T1b) the two children of a branch world C\_η at level i, for its copy f\_η of f: the return transport over C\_η …}{T1b) the two children of a branch world C\_eta at level i, for its copy f\_eta of f: the return transport over C\_eta ...}}\label{lean:AEC.Section12.infra_12_3_tree_succ_children}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_3_fail_image_witness} (sections/12-geometric-boundaries.tex, lines 142--147).}\par\smallskip

This module establishes the following: (t1b) the two children of a branch world C\_η at level i, for its copy f\_η of f: the return transport over C\_η along the arrow X⁻ = C\_∅ → C\_η, which carries f to f\_η.

\textbf{Theorem} (\texttt{infra\_12\_3\_tree\_succ\_children}). Under the hypotheses displayed in its signature, \texttt{Nonempty (BranchChildren D SD Q μ β (T.PC i hi η) (T.copyF i hi η))}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_tree_succ_children.lean}{AEC/Section12/infra\_12\_3\_tree\_succ\_children.lean}}\par\smallskip

\subsubsection{\texorpdfstring{C) successor stage: over a branch world C receiving an arrow from X⁻ (taking f to f\_η), a return isomorphism …}{C) successor stage: over a branch world C receiving an arrow from X (taking f to f\_eta), a return isomorphism ...}}\label{lean:AEC.Section12.infra_12_3_up_return}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_3_fail_image_witness} (sections/12-geometric-boundaries.tex, lines 142--147).}\par\smallskip

Originally a piece of \texttt{infra\_12\_3\_act\_upper} (split (a)–(h) of its file note).

\textbf{Theorem} (\texttt{infra\_12\_3\_up\_return}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, μ ∈ W.eligible → ∀ \{α β : Type u\} \{X : GeometricSystem K m L\} (PX : X.IsPointed D), X.UniformAt μ → ∀ (f : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_up_return.lean}{AEC/Section12/infra\_12\_3\_up\_return.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 147--151 --- proof of Lemma 12.3}
They give children $C_{\eta^\frown 0}$ and
$C_{\eta^\frown 1}$ over $C_\eta$, with opposite comparisons to
$f_\eta$ and with the given identification between their proper
upper vertices.  On their lower proper vertices that identification
is the identity of the current branch world.
\end{sourcequote}

\subsubsection{\texorpdfstring{Vertices at equal faces}{Vertices at equal faces}}\label{lean:AEC.Section12.FaceTransport}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 153--158 --- proof of Lemma 12.3}
It remains to extend (14) to the
children; merely choosing arbitrary isomorphisms of the new worlds
would not suffice.  First do this for the plus child.  Process all
proper subsets $s\subsetneq a$ in increasing cardinality.  Consider
the restriction of the plus step to the axes $s\cup\{k\}$ and the
corresponding restriction of $R_i\to R_{i+1}$.
\end{sourcequote}

\textbf{Definition} (\texttt{GeometricSystem.leEquiv}). The isomorphism of the vertices at two equal faces, given by the inclusions of the system.

\textbf{Theorem} (\texttt{GeometricSystem.leEquiv\_apply}). Under the hypotheses displayed in its signature, \texttt{Z.leEquiv h x = Z.le h.le x}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/FaceTransport.lean}{AEC/Section12/FaceTransport.lean}}\par\smallskip

\subsubsection{\texorpdfstring{D1.ii) gluing a pointed uniform step of shape Q on k axes into a pointed uniform (k+1)-axis system of shape …}{D1.ii) gluing a pointed uniform step of shape Q on k axes into a pointed uniform (k+1)-axis system of shape ...}}\label{lean:AEC.Section12.infra_12_3_pf_glue}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.FaceTransport} (sections/12-geometric-boundaries.tex, lines 153--158).}\par\smallskip

This module establishes the following: (d1.ii) gluing a pointed uniform step of shape Q on k axes into a pointed uniform (k+1)-axis system of shape extendFamily k L Q (Lemma 11.5 glue, with the complementary pieces as the new pieces), with layer isomorphisms respecting inclusions, the arrow and both copies.

\textbf{Theorem} (\texttt{infra\_12\_3\_pf\_glue}). Under the hypotheses displayed in its signature, \texttt{∃ (Z : GeometricSystem K (k + 1) (extendFamily k L Q)) (PZ : Z.IsPointed D), Z.UniformAt μ ∧ ∃ (a : ∀ s, (X.vertex s).carrier ≃[K.τ] (Z.vertex (castUp k s)).carrier) (b …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_pf_glue.lean}{AEC/Section12/infra\_12\_3\_pf\_glue.lean}}\par\smallskip

\subsubsection{\texorpdfstring{T1) the successor level i+1 over a stage of strict height i+1: the reference step R\_i → R\_\{i+1\} is the minus …}{T1) the successor level i+1 over a stage of strict height i+1: the reference step R\_i R\_i+1 is the minus ...}}\label{lean:AEC.Section12.infra_12_3_tree_succ}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.FaceTransport} (sections/12-geometric-boundaries.tex, lines 153--158).}\par\smallskip

This module establishes the following: (t1) the successor level i+1 over a stage of strict height i+1: the reference step R\_i → R\_\{i+1\} is the minus child of the return transport over R\_i (arrow from X⁻ = R\_0); the two children of each C\_η are the return transport over C\_η (arrow from C\_∅ = X⁻); their boundary maps onto ∂R\_\{i+1\} come from the plus-child boundary extension; the upper test and the opposite comparisons are those of the children.

\textbf{Theorem} (\texttt{GeometricArrow.ext\_onVertex'}). Arrows with the same vertex maps are equal.

\textbf{Theorem} (\texttt{GeometricArrow.IsPointed.compArrow'}). A composite of pointed arrows is pointed.

\textbf{Theorem} (\texttt{infra\_12\_3\_tree\_succ}). Under the hypotheses displayed in its signature, \texttt{Nonempty T.TopData}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_tree_succ.lean}{AEC/Section12/infra\_12\_3\_tree\_succ.lean}}\par\smallskip

\subsubsection{\texorpdfstring{D1.iii) the boundary prescription on the glued (k+1)-axis systems: on the lower faces castUp t it is a₂ ∘ α\_t …}{D1.iii) the boundary prescription on the glued (k+1)-axis systems: on the lower faces castUp t it is a2 alpha\_t ...}}\label{lean:AEC.Section12.infra_12_3_pf_boundary}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 158--162 --- proof of Lemma 12.3}
On the base
vertex, the prescribed map is $(b_\eta)_s$.  On every other proper
vertex it is either a restriction of that map or one of the upper
maps already constructed at a proper subset of~$s$.  These maps
commute on all indicated subfaces by construction.
\end{sourcequote}

This module establishes the following: (d1.iii) the boundary prescription on the glued (k+1)-axis systems: on the lower faces castUp t it is a₂ ∘ α\_t ∘ a₁⁻¹ (α the restriction of b), on the proper upper faces withLast t it is b₂ ∘ β\_t ∘ b₁⁻¹ (β the upper maps already built); these commute with all inclusions and preserve the copies.

\textbf{Theorem} (\texttt{castUp\_toOld\_eq}). Under the hypotheses displayed in its signature, \texttt{castUp k (toOld k u) = u}.

\textbf{Theorem} (\texttt{withLast\_toOld\_eq}). Under the hypotheses displayed in its signature, \texttt{withLast k (toOld k u) = u}.

\textbf{Theorem} (\texttt{withLast\_univ\_eq}). Under the hypotheses displayed in its signature, \texttt{withLast k (Finset.univ : Finset (Fin k)) = Finset.univ}.

\textbf{Theorem} (\texttt{toOld\_ne\_univ\_of\_last}). Under the hypotheses displayed in its signature, \texttt{toOld k u ≠ Finset.univ}.

\textbf{Theorem} (\texttt{infra\_12\_3\_pf\_boundary}). Under the hypotheses displayed in its signature, \texttt{∃ h : PrescribedBoundaryIso K Z1 Z2, h.IsPointed PZ1 PZ2 ∧ (∀ s x, h.onFace (castUp k s) (castUp\_ne\_univ s) (a1 s x) = a2 s (α s x)) ∧ ∀ s (hs : s ≠ Finset.univ) y, …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_pf_boundary.lean}{AEC/Section12/infra\_12\_3\_pf\_boundary.lean}}\par\smallskip

\subsubsection{\texorpdfstring{D1.iv) reading off the lift: a pointed lift e of the boundary prescription of (d1.iii) gives, at the upper …}{D1.iv) reading off the lift: a pointed lift e of the boundary prescription of (d1.iii) gives, at the upper ...}}\label{lean:AEC.Section12.infra_12_3_pf_readoff}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_3_pf_boundary} (sections/12-geometric-boundaries.tex, lines 158--162).}\par\smallskip

This module establishes the following: (d1.iv) reading off the lift: a pointed lift e of the boundary prescription of (d1.iii) gives, at the upper vertex withLast univ, the isomorphism b₂⁻¹ ∘ e ∘ b₁ of the top vertices of the two upper layers; it is strong, pointed, extends α along the two arrows and extends every β\_t along the inclusions.

\textbf{Theorem} (\texttt{infra\_12\_3\_pf\_readoff}). Under the hypotheses displayed in its signature, \texttt{∃ βt : (Y1.vertex Finset.univ).carrier ≃[K.τ] (Y2.vertex Finset.univ).carrier, K.Strong βt.toEmbedding ∧ (∀ c, βt (PY1.copy Finset.univ c) = PY2.copy Finset.univ c) ∧ (∀ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_pf_readoff.lean}{AEC/Section12/infra\_12\_3\_pf\_readoff.lean}}\par\smallskip

\subsubsection{\texorpdfstring{D1.i) restriction of a pointed uniform step of shape Q to the axes ι (the axes of the face s): the restricted …}{D1.i) restriction of a pointed uniform step of shape Q to the axes iota (the axes of the face s): the restricted ...}}\label{lean:AEC.Section12.infra_12_3_pf_restrict}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 162--167 --- proof of Lemma 12.3}
The restriction
has at most $n-1$ axes, so the induction hypothesis lifts this
boundary prescription onto its upper vertex.  This supplies the
map at $s$, whether that vertex is active or repeated from a
smaller active one.  The resulting family is the required plus
boundary map.
\end{sourcequote}

This module establishes the following: (d1.i) restriction of a pointed uniform step of shape Q to the axes ι (the axes of the face s): the restricted arrow, vertexwise the old one, is pointed and a step of shape restrictFamily ι Q.

\textbf{Theorem} (\texttt{infra\_12\_3\_pf\_restrict}). Under the hypotheses displayed in its signature, \texttt{∃ i' : GeometricArrow K (C.restrictAxes ι hA) (Y.restrictAxes ι hA), (∀ t, i'.onVertex t = i.onVertex (t.map ι.toEmbedding)) ∧ i'.IsPointed (PC.restrictAxes hD hls0 (fun …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_pf_restrict.lean}{AEC/Section12/infra\_12\_3\_pf\_restrict.lean}}\par\smallskip

\subsubsection{\texorpdfstring{D1) the lift at one proper face s of the plus child: given coherent pointed strong maps Y\_t ≃ R'\_t on the …}{D1) the lift at one proper face s of the plus child: given coherent pointed strong maps Y\_t R'\_t on the ...}}\label{lean:AEC.Section12.infra_12_3_plus_face}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_3_pf_restrict} (sections/12-geometric-boundaries.tex, lines 162--167).}\par\smallskip

The face s is the image of all axes under s.orderEmbOfFin; the two vertices are identified along the system's own inclusions (\texttt{GeometricSystem.leEquiv}), never by a cast.

\textbf{Theorem} (\texttt{faceAxes\_map\_univ}). The axes of a face s, in order, cover exactly s.

\textbf{Theorem} (\texttt{faceAxes\_exists\_map}). Every subface of a face s is the image of a set of its axes.

\textbf{Theorem} (\texttt{infra\_12\_3\_plus\_face}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, (∀ m' < m + 1, ∀ L' : Set (Finset (Fin m')), Admissible m' L' → ExactBoundaryLiftingAt D m' L' μ) → ∀ \{C Y …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_plus_face.lean}{AEC/Section12/infra\_12\_3\_plus\_face.lean}}\par\smallskip

\subsubsection{\texorpdfstring{D2) the plus boundary map: processing the proper faces in increasing cardinality with the single-face lift …}{D2) the plus boundary map: processing the proper faces in increasing cardinality with the single-face lift ...}}\label{lean:AEC.Section12.infra_12_3_plus_family}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_3_pf_restrict} (sections/12-geometric-boundaries.tex, lines 162--167).}\par\smallskip

This module establishes the following: (d2) the plus boundary map: processing the proper faces in increasing cardinality with the single-face lift gives a pointed prescribed boundary isomorphism ∂Y ≃ ∂R' extending b along the two steps.

\textbf{Theorem} (\texttt{infra\_12\_3\_plus\_family}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, (∀ m' < m + 1, ∀ L' : Set (Finset (Fin m')), Admissible m' L' → ExactBoundaryLiftingAt D m' L' μ) → ∀ \{C Y …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_plus_family.lean}{AEC/Section12/infra\_12\_3\_plus\_family.lean}}\par\smallskip

\subsubsection{\texorpdfstring{D) plus-child boundary extension: processing s ⊊ a by increasing cardinality, the induction hypothesis on the …}{D) plus-child boundary extension: processing s a by increasing cardinality, the induction hypothesis on the ...}}\label{lean:AEC.Section12.infra_12_3_up_plus}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 167--170 --- proof of Lemma 12.3}
Compose it with the given minus-to-plus boundary
identification to obtain the minus boundary map.  Both extend
$b_\eta$, and the two copies of the test have equal reference
images.
\end{sourcequote}

Originally a piece of \texttt{infra\_12\_3\_act\_upper} (split (a)–(h) of its file note).

\textbf{Theorem} (\texttt{infra\_12\_3\_up\_plus}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, (∀ m' < m + 1, ∀ L' : Set (Finset (Fin m')), Admissible m' L' → ExactBoundaryLiftingAt D m' L' μ) → ∀ \{α β …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_up_plus.lean}{AEC/Section12/infra\_12\_3\_up\_plus.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Children of a branch world, opposite comparisons, and the stages of the tree}{Children of a branch world, opposite comparisons, and the stages of the tree}}\label{lean:AEC.Section12.UpperTree}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 172--177 --- proof of Lemma 12.3}
At a limit $i\le\epsilon$, take unions along each branch and in
the reference chain.  The lower-dimensional working scheme has
the chain and common-upper-bound properties, and these unions have
size $\mu$.  The coherent boundary maps have unions which are
onto the reference boundary: each previous reference vertex was
already the image of the corresponding branch vertex.
\end{sourcequote}

The identification of the children is a prescribed boundary isomorphism (Definition 12.1) that is the identity on the image of the current branch world and carries one copy of the test to the other.

\textbf{Definition} (\texttt{TopListsDiffer}). The comparisons of two lists in two tops differ (, (13)): some admissible bound separates their bounded K-diagrams.

\textbf{Definition} (\texttt{topTestList}). A construction producing a term of \texttt{α ⊕ β → (Z.vertex Finset.univ).carrier}.

\textbf{Structure} (\texttt{BranchChildren}). \textbf{The two children of a branch world} : steps of shape \texttt{Q} over \texttt{C}, an upper test with one copy in each child, the given identification between their proper vertices (the identity on the current branch world, carrying one copy of the test to the other), and opposite comparisons to the copy of \texttt{f}.

\textbf{Definition} (\texttt{BranchTree.Splits}). A construction producing a term of \texttt{Prop}.

\textbf{Definition} (\texttt{BranchTree.LeafIsoAt}). A leaf isomorphism \texttt{j\_η : C\_η ≃ R\_ϵ the source b\_η}, and commuting with the inclusions.

\textbf{Definition} (\texttt{ReturnTransport}). The return isomorphism and transport : over every pointed uniform \texttt{C} receiving a pointed arrow \texttt{g} from \texttt{X}, the children \texttt{ch0} of \texttt{X} transport to children of \texttt{C} for the copy \texttt{g(f)} of \texttt{f}.

\textbf{Definition} (\texttt{PlusBoundaryExt}). The plus-child boundary extension : for a reference step \texttt{r : R → R'} of shape \texttt{Q} and a boundary map \texttt{b : ∂C ≃ ∂R}, both children receive boundary maps onto \texttt{∂R'} extending \texttt{b}, under which the two copies of the test have the same image.

\textbf{Definition} (\texttt{ChainUnionAt}). Unions of chains at the level : a coherent well-ordered chain of fewer than \texttt{μ} pointed uniform systems has a pointed uniform union.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/UpperTree.lean}{AEC/Section12/UpperTree.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Coherent strict-height stages of the tree of branch worlds}{Coherent strict-height stages of the tree of branch worlds}}\label{lean:AEC.Section12.StrictTree}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.UpperTree} (sections/12-geometric-boundaries.tex, lines 172--177).}\par\smallskip

The levels are indexed by i < ℓ (a strict height), so that the union of a chain of stages needs no case split on the top level, and a \texttt{BranchTree} of height ϵ is a stage of strict height succ ϵ. The inclusions of a stage are a coherent system ("unions along each branch", 4716, are unions of such systems). The splitting property is carried by the stage, and the root carries the given pointing of X (needed to apply the return transport, which is stated over it). Agreement of stages is equality after restriction, so that the levels of the union of a chain are well defined.

\textbf{Definition} (\texttt{nodeCast}). A construction producing a term of \texttt{Set.Iio b → Bool}.

\textbf{Structure} (\texttt{StrictTree}). \textbf{A coherent stage of strict height ℓ} of the tree of branch worlds and the reference chain : all levels \texttt{i < ℓ}.

\textbf{Definition} (\texttt{StrictTree.restrict}). The restriction of a stage to a smaller strict height.

\textbf{Theorem} (\texttt{StrictTree.restrict\_restrict}). Under the hypotheses displayed in its signature, \texttt{(T.restrict h').restrict h = T.restrict (h.trans h')}.

\textbf{Theorem} (\texttt{StrictTree.ext\_pt}). Two stages of the same height are equal when their data agree pointwise (the propositional fields then agree by proof irrelevance).

\textbf{Definition} (\texttt{StrictTree.Agrees}). Agreement of two stages: the second extends the first.

\textbf{Structure} (\texttt{StrictTree.TopData}). \textbf{The data of a new top level ℓ over a stage of strict height ℓ} : the branch worlds at the nodes of length ℓ, the reference world, the inclusions from all lower levels (coherent with the stage), the copies of f, the boundary maps (14) commuting with the inclusions, and, when ℓ is a successor, the reference step, the splitting tests and their opposite comparisons.

\textbf{Definition} (\texttt{limIdx}). The level \texttt{i < ℓ} named by an element of \texttt{ℓ.ToType}.

\textbf{Theorem} (\texttt{limIdx\_lt}). Under the hypotheses displayed in its signature, \texttt{limIdx k < ℓ}.

\textbf{Theorem} (\texttt{limIdx\_le}). Under the hypotheses displayed in its signature, \texttt{limIdx k ≤ limIdx k'}.

\textbf{Definition} (\texttt{StrictTree.branchC}). The branch world along \texttt{η} at the level named by \texttt{k}.

\textbf{Definition} (\texttt{StrictTree.branchPC}). A construction producing a term of \texttt{(T.branchC η k).IsPointed D}.

\textbf{Definition} (\texttt{StrictTree.branchInc}). The inclusions along the branch \texttt{η} below ℓ.

\textbf{Definition} (\texttt{StrictTree.refC}). The reference world at the level named by \texttt{k}.

\textbf{Definition} (\texttt{StrictTree.refPC}). A construction producing a term of \texttt{(T.refC k).IsPointed D}.

\textbf{Definition} (\texttt{StrictTree.refInc}). The inclusions of the reference chain below ℓ.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/StrictTree.lean}{AEC/Section12/StrictTree.lean}}\par\smallskip

\subsubsection{\texorpdfstring{T2a) the union of a coherent family of isomorphisms between two directed unions: if the k-th isomorphisms …}{T2a) the union of a coherent family of isomorphisms between two directed unions: if the k-th isomorphisms ...}}\label{lean:AEC.Section12.infra_12_3_tree_limit_face}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.UpperTree} (sections/12-geometric-boundaries.tex, lines 172--177).}\par\smallskip

This module establishes the following: (t2a) the union of a coherent family of isomorphisms between two directed unions: if the k-th isomorphisms commute with the inclusions, they have a common extension, an isomorphism of the unions (well defined by injectivity and commutation, onto because every element of the second union comes from some level).

\textbf{Theorem} (\texttt{infra\_12\_3\_tree\_limit\_face}). Under the hypotheses displayed in its signature, \texttt{∃ E : U.carrier ≃[τ] V.carrier, ∀ k x, E (gA k x) = gB k (e k x)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_tree_limit_face.lean}{AEC/Section12/infra\_12\_3\_tree\_limit\_face.lean}}\par\smallskip

\subsubsection{\texorpdfstring{T2b) the union of the boundary maps: for a coherent chain of boundary isomorphisms b\_k : Z\_k ≅ W\_k (proper …}{T2b) the union of the boundary maps: for a coherent chain of boundary isomorphisms b\_k : Z\_k W\_k (proper ...}}\label{lean:AEC.Section12.infra_12_3_tree_limit_bunion}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.UpperTree} (sections/12-geometric-boundaries.tex, lines 172--177).}\par\smallskip

This module establishes the following: (t2b) the union of the boundary maps: for a coherent chain of boundary isomorphisms b\_k : Z\_k ≅ W\_k (proper faces) commuting with the inclusions, and unions U of the Z\_k and V of the W\_k (covered by the images), there is a prescribed boundary isomorphism U ≅ V extending every b\_k (face by face from (t2a); strong as an isomorphism out of a member of K; commuting with the face inclusions because each b\_k does).

\textbf{Theorem} (\texttt{infra\_12\_3\_tree\_limit\_bunion}). Under the hypotheses displayed in its signature, \texttt{∃ B : PrescribedBoundaryIso K U V, ∀ k (s : Finset (Fin n)) (hs : s ≠ Finset.univ) x, B.onFace s hs ((gZ k).onVertex s x) = (gW k).onVertex s ((b k).onFace s hs x)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_tree_limit_bunion.lean}{AEC/Section12/infra\_12\_3\_tree\_limit\_bunion.lean}}\par\smallskip

\subsubsection{\texorpdfstring{T2c) the union along a branch η of length ℓ: the branch worlds C\_\{η↾i\} (i < ℓ, indexed by ℓ.ToType) with the …}{T2c) the union along a branch eta of length l: the branch worlds C\_etai (i < l, indexed by l.ToType) with the ...}}\label{lean:AEC.Section12.infra_12_3_tree_limit_branch}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.UpperTree} (sections/12-geometric-boundaries.tex, lines 172--177).}\par\smallskip

This module establishes the following: (t2c) the union along a branch η of length ℓ: the branch worlds C\_\{η↾i\} (i < ℓ, indexed by ℓ.ToType) with the coherent inclusions of the stage have a pointed uniform union (the chain-union property; fewer than μ levels since ℓ.card < µ).

\textbf{Theorem} (\texttt{infra\_12\_3\_tree\_limit\_branch}). Under the hypotheses displayed in its signature, \texttt{∃ (U : GeometricSystem K m L) (PU : U.IsPointed D) (\_ : U.UniformAt μ) (g : ∀ k : ℓ.ToType, GeometricArrow K (T.branchC η k) U), (∀ k, (g k).IsPointed (T.branchPC η k) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_tree_limit_branch.lean}{AEC/Section12/infra\_12\_3\_tree\_limit\_branch.lean}}\par\smallskip

\subsubsection{\texorpdfstring{T2d) the union of the reference chain: the reference worlds R\_i (i < ℓ, indexed by ℓ.ToType) with the …}{T2d) the union of the reference chain: the reference worlds R\_i (i < l, indexed by l.ToType) with the ...}}\label{lean:AEC.Section12.infra_12_3_tree_limit_ref}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.UpperTree} (sections/12-geometric-boundaries.tex, lines 172--177).}\par\smallskip

This module establishes the following: (t2d) the union of the reference chain: the reference worlds R\_i (i < ℓ, indexed by ℓ.ToType) with the coherent inclusions of the stage have a pointed uniform union (the chain-union property; fewer than μ levels since ℓ.card < µ).

\textbf{Theorem} (\texttt{infra\_12\_3\_tree\_limit\_ref}). Under the hypotheses displayed in its signature, \texttt{∃ (U : GeometricSystem K m L) (PU : U.IsPointed D) (\_ : U.UniformAt μ) (g : ∀ k : ℓ.ToType, GeometricArrow K (T.refC k) U), (∀ k, (g k).IsPointed (T.refPC k) PU) ∧ (∀ k …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_tree_limit_ref.lean}{AEC/Section12/infra\_12\_3\_tree\_limit\_ref.lean}}\par\smallskip

\subsubsection{\texorpdfstring{T2) a limit level ℓ (ℓ.card < µ) over a stage of strict height ℓ: unions along each branch and in the …}{T2) a limit level l (l.card < mu) over a stage of strict height l: unions along each branch and in the ...}}\label{lean:AEC.Section12.infra_12_3_tree_limit}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.UpperTree} (sections/12-geometric-boundaries.tex, lines 172--177).}\par\smallskip

Set.Iio ℓ is not) through \texttt{limIdx} (StrictTree.lean); the inclusion of level i into a union is the stage inclusion into level \texttt{limIdx (ToType.mk ⟨i, \_⟩)} followed by the union arrow, so no casts are needed; the copy of f is the image of the root copy; the reference step and the tests are vacuous since a limit is not a successor.

\textbf{Theorem} (\texttt{infra\_12\_3\_tree\_limit}). Under the hypotheses displayed in its signature, \texttt{Nonempty T.TopData}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_tree_limit.lean}{AEC/Section12/infra\_12\_3\_tree\_limit.lean}}\par\smallskip

\subsubsection{\texorpdfstring{T3c) a nonempty chain of stages (ordered by agreement), of bounded heights, has an upper bound: the stage of …}{T3c) a nonempty chain of stages (ordered by agreement), of bounded heights, has an upper bound: the stage of ...}}\label{lean:AEC.Section12.infra_12_3_tree_union}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.UpperTree} (sections/12-geometric-boundaries.tex, lines 172--177).}\par\smallskip

This module establishes the following: (t3c) a nonempty chain of stages (ordered by agreement), of bounded heights, has an upper bound: the stage of strict height the supremum of the heights whose level i is that of any member of height > i.

\textbf{Theorem} (\texttt{infra\_12\_3\_tree\_union}). Under the hypotheses displayed in its signature, \texttt{∃ v : Σ ℓ : Ordinal.\{u\}, StrictTree K D SD L Q μ ℓ β X PX f, ∀ a ∈ S, StrictTree.Agrees a v}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_tree_union.lean}{AEC/Section12/infra\_12\_3\_tree\_union.lean}}\par\smallskip

\subsubsection{\texorpdfstring{E) limit stage: a coherent chain of fewer than µ pointed systems uniform at µ in G\_L on a has a pointed union …}{E) limit stage: a coherent chain of fewer than mu pointed systems uniform at mu in G\_L on a has a pointed union ...}}\label{lean:AEC.Section12.infra_12_3_up_limit}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.UpperTree} (sections/12-geometric-boundaries.tex, lines 172--177).}\par\smallskip

This module establishes the following: (e) limit stage: a coherent chain of fewer than µ pointed systems uniform at µ in G\_L on a has a pointed union uniform at µ (chain property of the working scheme, Lemma 11.5).

\textbf{Theorem} (\texttt{infra\_12\_3\_up\_limit}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ChainUnionAt D m L μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_up_limit.lean}{AEC/Section12/infra\_12\_3\_up\_limit.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The tree of branch worlds and the reference chain of height ϵ < µ⁺ with invariant (14) and opposite …}{The tree of branch worlds and the reference chain of height epsilon < mu+ with invariant (14) and opposite ...}}\label{lean:AEC.Section12.infra_12_3_up_tree}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 177--180 --- proof of Lemma 12.3}
Thus the
invariant persists.  No assertion that a limit inclusion is itself
a step of shape~$Q$ is needed.  At its next successor stage a fresh
step of that shape is available over the union by categoricity.
\end{sourcequote}

\textbf{Theorem} (\texttt{infra\_12\_3\_up\_tree}). Under the hypotheses displayed in its signature, \texttt{∃ Tr : BranchTree K D L Q μ ϵ β X f, Tr.Splits SD}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_up_tree.lean}{AEC/Section12/infra\_12\_3\_up\_tree.lean}}\par\smallskip

\subsubsection{\texorpdfstring{G2) the parameters: the splitting tests (one for each node of length below ϵ and each index of β) number at …}{G2) the parameters: the splitting tests (one for each node of length below epsilon and each index of beta) number at ...}}\label{lean:AEC.Section12.infra_12_3_sep_params}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 182--188 --- proof of Lemma 12.3}
At a leaf, apply the induction hypothesis once more, this time to
the $(n-1)$-axis worlds $C_\eta$ and $R_\epsilon$, with the
boundary prescription $b_\eta$.  Obtain a full isomorphism
$j_\eta:C_\eta\simeq R_\epsilon$.  Let $A$ be the list of all
reference images of the splitting tests.  Its length is at most
$\chi$, since there were at most $\chi$ splitting nodes and each
test had length at most~$\sigma$.
\end{sourcequote}

\textbf{Theorem} (\texttt{infra\_12\_3\_sep\_params}). Under the hypotheses displayed in its signature, \texttt{\#(Σ i : Set.Iio sc.ε.ord, (Set.Iio i.1 → Bool) × β) ≤ Cardinal.lift.\{u + 1\} sc.χ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_sep_params.lean}{AEC/Section12/infra\_12\_3\_sep\_params.lean}}\par\smallskip

\subsubsection{\texorpdfstring{F) leaf isomorphisms: the induction hypothesis on the (n - 1)-axis worlds C\_η and R\_ϵ with the boundary …}{F) leaf isomorphisms: the induction hypothesis on the (n - 1)-axis worlds C\_eta and R\_epsilon with the boundary ...}}\label{lean:AEC.Section12.infra_12_3_up_leaf}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_3_sep_params} (sections/12-geometric-boundaries.tex, lines 182--188).}\par\smallskip

This module establishes the following: (f) leaf isomorphisms: the induction hypothesis on the (n - 1)-axis worlds C\_η and R\_ϵ with the boundary prescription b\_η gives a full isomorphism j\_η : C\_η ≃ R\_ϵ.

\textbf{Theorem} (\texttt{infra\_12\_3\_up\_leaf}). Under the hypotheses displayed in its signature, \texttt{Tr.LeafIsoAt η}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_up_leaf.lean}{AEC/Section12/infra\_12\_3\_up\_leaf.lean}}\par\smallskip

\subsubsection{\texorpdfstring{G5) reading the orbits at the top vertex: an equality of working-scheme diagrams over the presented object U …}{G5) reading the orbits at the top vertex: an equality of working-scheme diagrams over the presented object U ...}}\label{lean:AEC.Section12.infra_12_3_sep_bridge}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 190--197 --- proof of Lemma 12.3}
For two different leaves, use their first splitting node.  The
associated test has the same image in $A$ on both branches, whereas
its comparison with the images of $f$ is opposite.  Arrow
preservation of diagrams carries this distinction to the leaves,
and $j_\eta$ preserves it in $R_\epsilon$.  Consequently the
$2^\epsilon$ lists $j_\eta(f_\eta)$ lie in different orbits over
$A$.  This contradicts the bound~$\chi$.  Joint boundary
comparison follows.
\end{sourcequote}

This module establishes the following: (g5) reading the orbits at the top vertex: an equality of working-scheme diagrams over the presented object U of lists of top-vertex occurrences is implemented by a strong self-embedding of the top vertex of its G\_L presentation matching the lists (Definition 5.2 diagram\_iso, structural isomorphisms are permitted, permitted arrows are Definition 11.1 arrows).

\textbf{Definition} (\texttt{GLSchemeBase.topOcc}). The scheme occurrence of an element of the top vertex of the presentation of an object.

\textbf{Theorem} (\texttt{castCarrier\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (castCarrier (Y := Y) h)}.

\textbf{Theorem} (\texttt{GLSchemeBase.topOcc\_injective}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (Gb.topOcc U)}.

\textbf{Theorem} (\texttt{infra\_12\_3\_sep\_bridge}). Under the hypotheses displayed in its signature, \texttt{∃ e : Language.Embedding K.τ ((Gb.G U).vertex Finset.univ).carrier ((Gb.G U).vertex Finset.univ).carrier, K.Strong e ∧ ∀ k, e (u k) = v k}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_sep_bridge.lean}{AEC/Section12/infra\_12\_3\_sep\_bridge.lean}}\par\smallskip

\subsubsection{\texorpdfstring{G1) the leaves: functions from sc.ε.ord.ToType (the ordinal ϵ as a type, Ordinal.ToType.mk : Iio ϵ ≃o …}{G1) the leaves: functions from sc.epsilon.ord.ToType (the ordinal epsilon as a type, Ordinal.ToType.mk : Iio epsilon o ...}}\label{lean:AEC.Section12.infra_12_3_sep_count}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_3_sep_bridge} (sections/12-geometric-boundaries.tex, lines 190--197).}\par\smallskip

This module establishes the following: (g1) the leaves: functions from sc.ε.ord.ToType (the ordinal ϵ as a type, Ordinal.ToType.mk : Iio ϵ ≃o ϵ.ToType) to Bool number 2\textasciicircum{}ϵ.

\textbf{Theorem} (\texttt{infra\_12\_3\_sep\_count}). Under the hypotheses displayed in its signature, \texttt{\#(sc.ε.ord.ToType → Bool) = (2 : Cardinal.\{u\}) \textasciicircum{} sc.ε}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_sep_count.lean}{AEC/Section12/infra\_12\_3\_sep\_count.lean}}\par\smallskip

\subsubsection{\texorpdfstring{G3) the first splitting node of two different leaves: a stage i with succ i ≤ ϵ below which the two leaves …}{G3) the first splitting node of two different leaves: a stage i with succ i epsilon below which the two leaves ...}}\label{lean:AEC.Section12.infra_12_3_sep_first}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_3_sep_bridge} (sections/12-geometric-boundaries.tex, lines 190--197).}\par\smallskip

\textbf{Theorem} (\texttt{branchSnoc\_restrict}). Under the hypotheses displayed in its signature, \texttt{branchSnoc (branchRestrict ((Order.le\_succ i).trans hi) η) (η ⟨i, (Order.lt\_succ i).trans\_le hi⟩) = branchRestrict hi η}.

\textbf{Theorem} (\texttt{infra\_12\_3\_sep\_first}). Under the hypotheses displayed in its signature, \texttt{∃ (i : Ordinal.\{u\}) (hi : Order.succ i ≤ ϵ), branchRestrict ((Order.le\_succ i).trans hi) η1 = branchRestrict ((Order.le\_succ i).trans hi) η2 ∧ η1 ⟨i, (Order.lt\_succ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_sep_first.lean}{AEC/Section12/infra\_12\_3\_sep\_first.lean}}\par\smallskip

\subsubsection{\texorpdfstring{G6) from a node to a leaf: for a leaf η, its restriction κ to succ i and a leaf isomorphism j\_η, the branch …}{G6) from a node to a leaf: for a leaf eta, its restriction kappa to succ i and a leaf isomorphism j\_eta, the branch ...}}\label{lean:AEC.Section12.infra_12_3_sep_node_arrow}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_3_sep_bridge} (sections/12-geometric-boundaries.tex, lines 190--197).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_12\_3\_sep\_node\_arrow}). Under the hypotheses displayed in its signature, \texttt{∃ g : Language.Embedding K.τ ((Tr.C \_ hi κ).vertex Finset.univ).carrier ((Tr.C ϵ le\_rfl η).vertex Finset.univ).carrier, K.Strong g ∧ (∀ a, g (Tr.copyF \_ hi κ a) = …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_sep_node_arrow.lean}{AEC/Section12/infra\_12\_3\_sep\_node\_arrow.lean}}\par\smallskip

\subsubsection{\texorpdfstring{G4) arrow preservation of diagrams: a difference of stable diagrams of two lists is carried by strong …}{G4) arrow preservation of diagrams: a difference of stable diagrams of two lists is carried by strong ...}}\label{lean:AEC.Section12.infra_12_3_sep_transfer}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_3_sep_bridge} (sections/12-geometric-boundaries.tex, lines 190--197).}\par\smallskip

This module establishes the following: (g4) arrow preservation of diagrams: a difference of stable diagrams of two lists is carried by strong embeddings of their models into one model ("Arrow preservation of diagrams carries this distinction to the leaves, and j\_η preserves it").

\textbf{Theorem} (\texttt{infra\_12\_3\_sep\_transfer}). Under the hypotheses displayed in its signature, \texttt{∃ cN : SD.t σ ≤ Model.card N, ¬ SD.same hγ hN hN cN cN (fun k => g0 (x0 k)) (fun k => g1 (x1 k))}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_sep_transfer.lean}{AEC/Section12/infra\_12\_3\_sep\_transfer.lean}}\par\smallskip

\subsubsection{\texorpdfstring{H) the count: 2\textasciicircum{}ϵ lists of length at most σ in pairwise different orbits over at most χ parameters contradict …}{H) the count: 2\textasciicircum{}epsilon lists of length at most sigma in pairwise different orbits over at most chi parameters contradict ...}}\label{lean:AEC.Section12.infra_12_3_up_count}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_3_sep_bridge} (sections/12-geometric-boundaries.tex, lines 190--197).}\par\smallskip

This module establishes the following: (h) the count: 2\textasciicircum{}ϵ lists of length at most σ in pairwise different orbits over at most χ parameters contradict the bound χ of Lemma 6.1.

\textbf{Theorem} (\texttt{infra\_12\_3\_up\_count}). Under the hypotheses displayed in its signature, \texttt{False}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_up_count.lean}{AEC/Section12/infra\_12\_3\_up\_count.lean}}\par\smallskip

\subsubsection{\texorpdfstring{G) separation: with A the reference images of the splitting tests (at most χ), the 2\textasciicircum{}ϵ lists j\_η(f\_η), read …}{G) separation: with A the reference images of the splitting tests (at most chi), the 2\textasciicircum{}epsilon lists j\_eta(f\_eta), read ...}}\label{lean:AEC.Section12.infra_12_3_up_separate}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_3_sep_bridge} (sections/12-geometric-boundaries.tex, lines 190--197).}\par\smallskip

This module establishes the following: (g) separation: with A the reference images of the splitting tests (at most χ), the 2\textasciicircum{}ϵ lists j\_η(f\_η), read in an object of G\_L presenting R\_ϵ, lie in pairwise different orbits over A.

\textbf{Theorem} (\texttt{infra\_12\_3\_up\_separate}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ∀ (hμ : μ ∈ W.eligible) (sc : TreeScale μ) \{α β : Type u\}, \#α ≤ sc.σ → \#β ≤ sc.σ → ∀ \{X : GeometricSystem …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_3_up_separate.lean}{AEC/Section12/infra\_12\_3\_up\_separate.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 201--207 --- Remark 12.4}
\textbf{Remark 12.4}.\enspace The proof just given applies to equalities between occurrences from
incomparable faces.  It therefore proves that the prescribed maps
have a well-defined injective union on the actual union of the
boundary vertices.  Applying the same observation to the inverse
family proves that this union is a bijection between the two
boundary unions.  Equality of actual intersections was not an
input to the argument.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 210--214}
The boundary prescription now respects actual intersections and all
bounded joint diagrams.  The remaining task is to extend a bounded match
inside the prescribed target.  We first establish testing for its tiled
boundary layout, then use a strip avoided by all boundary supports to
realize the resulting comparison without enlarging that target.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 218--225 --- Lemma 12.5}
\textbf{Lemma 12.5} (Testing on rationally tiled parameter orders).\enspace Fix the finite-support order template $E$ and its natural stabilized
$\K$-diagrams.  Fix a nonempty set-sized initial order $J_0$, finitely many tile
labels $i<m$, and a finite family $\mathcal A$ of subsets of $m$.
These are fixed descriptor data.  For well-orders $H_i$, put
\[
 J=J_0+\sum_{i<m}(H_i\times\mathbb Q),
\]
with lexicographic order on each product.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 225--229 --- Lemma 12.5}
For $A\in\mathcal A$, let
$J_A$ consist of $J_0$ and the tiles whose labels belong to $A$.
Let $B$ be the union of the designated term sets $E(J_A)$, with the
term representations inherited from $E$.  Occurrences may retain
their designated-part tags.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 231--236 --- Lemma 12.5}
There is a monotone cardinal bound $g_{\mathcal A}(\sigma,\tau)$,
depending also on $E$ and $J_0$, with the following property whenever
$|J|=\mu$ and $\mu$ is a sufficiently closed level above the input
cardinals, $|J_0|$, and this bound.  Let $c$ be a
fixed tuple in $E(J)$ of length at most $\tau$, with fixed term
representations.
\end{sourcequote}

\subsubsection{\texorpdfstring{The hypothesis of Lemma 12.5 (agreement on every parameter query from B of size at most γ, with c fixed) …}{The hypothesis of Lemma 12.5 (agreement on every parameter query from B of size at most gamma, with c fixed) ...}}\label{lean:AEC.Section12.infra_12_5_query_in}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 236--240 --- Lemma 12.5}
Two placements of tuples of length at most
$\sigma$ in arbitrary order enlargements of $J$ have the same
comparison over $B$ together with the fixed tuple $c$ if they agree
on every parameter query from $B$ of size at most
$g_{\mathcal A}(\sigma,\tau)$, with $c$ retained as fixed data.
\end{sourcequote}

This module establishes the following: the hypothesis of Lemma 12.5 (agreement on every parameter query from B of size at most γ, with c fixed) gives agreement of the two placements on every set of at most γ designated terms, at every query size (diagram levels compared by categoricity).

\textbf{Theorem} (\texttt{infra\_12\_5\_query\_in}). Under the hypotheses displayed in its signature, \texttt{(\{ J := Istar, f := incl, z := Sum.elim t (fun b => SupportTerm.along incl (c b)) \} : Placement E.lab E.arity (TiledOrder J₀ H) (α ⊕ β)).AgreeOnTerms E D (\{ J := Istar, …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_5_query_in.lean}{AEC/Section12/infra\_12\_5\_query\_in.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Agreement of the two placements on all designated terms is the conclusion of Lemma 12.5: the same comparison …}{Agreement of the two placements on all designated terms is the conclusion of Lemma 12.5: the same comparison ...}}\label{lean:AEC.Section12.infra_12_5_query_out}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_5_query_in} (sections/12-geometric-boundaries.tex, lines 236--240).}\par\smallskip

This module establishes the following: agreement of the two placements on all designated terms is the conclusion of Lemma 12.5: the same comparison over B together with c, for queries of any size.

\textbf{Theorem} (\texttt{infra\_12\_5\_query\_out}). Under the hypotheses displayed in its signature, \texttt{∀ (κ : Cardinal.\{u\}) (ι : Type u) (q : ι → Σ A : 𝒜, SupportTerm E.lab E.arity ↥(TiledOrder.part (J₀ := J₀) (H := H) A.1)) (hquery : \#((α ⊕ β) ⊕ ι) ≤ σ + τ + κ), …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_5_query_out.lean}{AEC/Section12/infra\_12\_5\_query\_out.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Two placements of tuples of length at most σ in arbitrary order enlargements of J have the same comparison …}{Two placements of tuples of length at most sigma in arbitrary order enlargements of J have the same comparison ...}}\label{lean:AEC.Section12.infra_12_5_raw}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_5_query_in} (sections/12-geometric-boundaries.tex, lines 236--240).}\par\smallskip

This module establishes the following: Two placements of tuples of length at most σ in arbitrary order enlargements of J have the same comparison over B together with the fixed tuple c if they agree on every parameter query from B of size at most $g_{A}$ (σ, τ), with c retained as fixed data.

\textbf{Theorem} (\texttt{infra\_12\_5\_raw}). Under the hypotheses displayed in its signature, \texttt{Lemma125Conclusion K E D}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_5_raw.lean}{AEC/Section12/infra\_12\_5\_raw.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Supporting statements for the results of Section 12}{Supporting statements for the results of Section 12}}\label{lean:AEC.Section12.ResultsSupport}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 241--245 --- Lemma 12.5}
Here $\sigma$ and $\tau$ may be increased to infinite cardinals.
The bound is independent of the horizontal order lengths and of
$\mu$, and is uniform over a fixed set of descriptors of bounded
hereditary size.  The candidate placements need not be terms of a
horizontal reindexing of the tiled template.
\end{sourcequote}

\textbf{Definition} (\texttt{TiledOrder}). The rationally tiled order \texttt{J = J₀ + Σ\_\{i<m\} (Hᵢ × ℚ)}, with lexicographic order on each product.

\textbf{Definition} (\texttt{TiledOrder.part}). "For A ∈ 𝒜, let J\_A consist of J₀ and the tiles whose labels belong to A."

\textbf{Definition} (\texttt{Lemma125Conclusion}). Let c be a fixed tuple in E(J) of length at most τ, with fixed term representations. Two placements of tuples of length at most σ in arbitrary order enlargements of J have the same comparison over B together with the fixed tuple c if they agree on every parameter query from B of size at most g\_𝒜(σ, τ), with c retained as fixed data." Here \texttt{B} is the union of the designated term sets \texttt{E(J\_A)}, \texttt{A ∈ 𝒜}; a query is a list of terms each designated in some \texttt{E(J\_A)}. The two candidates are placed in one common enlargement \texttt{incl : J ↪o Istar} (two enlargements amalgamate over \texttt{J}, as in the proof). "Sufficiently closed" is an eligible subclass \texttt{T} of levels (unbounded and closed under strictly increasing countable suprema, ), as in Lemma 12.6.

\textbf{Definition} (\texttt{PrescribedBoundaryIso.IsPointed}). A prescribed boundary isomorphism of pointed systems preserves the copies of \texttt{M₀}.

\textbf{Definition} (\texttt{ExactBoundaryLiftingAt}). Exact geometric boundary lifting (the conclusion of Theorem 12.2) for pointed systems of one shape at level \texttt{μ}: every pointed prescribed boundary isomorphism extends to a pointed isomorphism of all vertices commuting with the inclusions.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/ResultsSupport.lean}{AEC/Section12/ResultsSupport.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 12.5}{Assembly of the proof of result 12.5}}\label{lean:AEC.Section12.infra_12_5_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.ResultsSupport} (sections/12-geometric-boundaries.tex, lines 241--245).}\par\smallskip

The testing bound of Lemma 12.5 on rationally tiled orders.

\textbf{Theorem} (\texttt{infra\_12\_5\_remaining}). Under the hypotheses displayed in its signature, \texttt{Lemma125Conclusion K E D}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_5_remaining.lean}{AEC/Section12/infra\_12\_5\_remaining.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 249--256 --- proof of Lemma 12.5}
\emph{Proof.}\enspace Amalgamate the two supporting order enlargements over $J$ and discard
all added positions not supporting either candidate.  Let $T$ be the
union of the supporting positions of the two candidates and the
chosen old supports of $c$.  Put
\[
 \zeta=\max\bigl(\sigma,\tau,|J_0|,|E|,\aleph_0\bigr).
\]
Thus $|T|\leq\zeta$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 256--260 --- proof of Lemma 12.5}
A fiber means the old convex copy
$\{h\}\times\mathbb Q$ at a horizontal position in some $H_i$.
Call an old fiber exceptional if it contains a position of $T$, or
if some added position of $T\setminus J$ has old fiber positions
strictly below and strictly above it.
\end{sourcequote}

\subsubsection{\texorpdfstring{At most |S| old fibres are exceptional: each position of S hits or splits at most one old fibre}{At most |S| old fibres are exceptional: each position of S hits or splits at most one old fibre}}\label{lean:AEC.Section12.infra_12_5_exc_card}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 260--262 --- proof of Lemma 12.5}
Each position of $T$ hits or
splits at most one old fiber: two distinct fibers are disjoint convex
suborders.  Hence at most $\zeta$ fibers are exceptional.
\end{sourcequote}

This module establishes the following: at most |S| old fibres are exceptional: each position of S hits or splits at most one old fibre.

\textbf{Theorem} (\texttt{infra\_12\_5\_exc\_card}). Under the hypotheses displayed in its signature, \texttt{\#\{p : Σ i, H i // TiledTesting.Exc e S p\} ≤ \#S}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_5_exc_card.lean}{AEC/Section12/infra\_12\_5\_exc\_card.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The frozen record: a set-sized copy (on a fixed set of size ζ) of an ordered set X ⊇ supports with its old …}{The frozen record: a set-sized copy (on a fixed set of size zeta) of an ordered set X supports with its old ...}}\label{lean:AEC.Section12.infra_12_5_freeze}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 264--271 --- proof of Lemma 12.5}
Freeze the entire initial order $J_0$, every rational position of
every exceptional fiber, and all positions of $T$.  The resulting
ordered set $F$ has cardinality at most $\zeta$, since every fiber
is countable.  Also freeze the following record: which positions of
$F$ are old, the tile label and rational coordinate of each old
position in an exceptional fiber, the exceptional-fiber grouping,
the labels and supporting lists of both candidates and $c$, and all
order comparisons and equalities among these positions.
\end{sourcequote}

This module establishes the following: the frozen record: a set-sized copy (on a fixed set of size ζ) of an ordered set X ⊇ supports with its old positions, their colours and both candidate lists.

\textbf{Theorem} (\texttt{infra\_12\_5\_freeze}). Under the hypotheses displayed in its signature, \texttt{∃ (F : CFrozen lab arity ζ m) (ιT : ↥F.F.T ↪o L) (ε : α ≃ ↥F.F.A), Set.range ιT = X ∧ (∀ t, ιT t ∈ Set.range e ↔ t ∈ F.F.base) ∧ (∀ (i : I) (t : ↥F.F.T) (ht : t ∈ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_5_freeze.lean}{AEC/Section12/infra\_12\_5\_freeze.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The frozen set F (S, all of J₀, every rational position of every exceptional fibre) has cardinality at most …}{The frozen set F (S, all of J0, every rational position of every exceptional fibre) has cardinality at most ...}}\label{lean:AEC.Section12.infra_12_5_freeze_card}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_5_freeze} (sections/12-geometric-boundaries.tex, lines 264--271).}\par\smallskip

This module establishes the following: the frozen set F (S, all of J₀, every rational position of every exceptional fibre) has cardinality at most max(|S|, |J₀|, ℵ₀).

\textbf{Theorem} (\texttt{infra\_12\_5\_freeze\_card}). Under the hypotheses displayed in its signature, \texttt{\#(TiledTesting.frozenSet e S) ≤ max (max \#S \#J₀) aleph0}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_5_freeze_card.lean}{AEC/Section12/infra\_12\_5\_freeze\_card.lean}}\par\smallskip

\subsubsection{\texorpdfstring{An old position lies in F exactly when it lies in J₀ or in an exceptional fibre (a fibre containing a …}{An old position lies in F exactly when it lies in J0 or in an exceptional fibre (a fibre containing a ...}}\label{lean:AEC.Section12.infra_12_5_frozen_iff}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_5_freeze} (sections/12-geometric-boundaries.tex, lines 264--271).}\par\smallskip

This module establishes the following: an old position lies in F exactly when it lies in J₀ or in an exceptional fibre (a fibre containing a position of S is exceptional).

\textbf{Theorem} (\texttt{infra\_12\_5\_frozen\_iff}). Under the hypotheses displayed in its signature, \texttt{e x ∈ TiledTesting.frozenSet e S ↔ TiledTesting.InFrozen e S x}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_5_frozen_iff.lean}{AEC/Section12/infra\_12\_5\_frozen\_iff.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 271--276 --- proof of Lemma 12.5}
The fixed
copy of $J_0$ is retained literally.  Up to renaming the other
positions on a set of size at most $\zeta$, these records form a
set.  In particular, arbitrary cuts made by added supports within a
rational fiber are part of this bounded record; those supports have
not been replaced by horizontal-template terms.
\end{sourcequote}

\subsubsection{\texorpdfstring{A nonexceptional old fibre lies wholly in one strict cut of F: every position of F lies below all or above …}{A nonexceptional old fibre lies wholly in one strict cut of F: every position of F lies below all or above ...}}\label{lean:AEC.Section12.infra_12_5_exc_cut}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 278--283 --- proof of Lemma 12.5}
Every nonexceptional old fiber lies wholly in one strict cut of
$F$: it contains no point of $F$, no candidate support splits it,
and distinct exceptional fibers are convex and disjoint from it.
For each tile label $i$ and strict cut $u$ of $F$, record the ordinal
length $\alpha_{i,u}$ of the horizontal positions of
nonexceptional fibers of tile $i$ lying in that cut.
\end{sourcequote}

This module establishes the following: a nonexceptional old fibre lies wholly in one strict cut of F: every position of F lies below all or above all of its positions.

\textbf{Theorem} (\texttt{infra\_12\_5\_exc\_cut}). Under the hypotheses displayed in its signature, \texttt{y < e (TiledTesting.fib p.1 p.2 q) ↔ y < e (TiledTesting.fib p.1 p.2 q')}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_5_exc_cut.lean}{AEC/Section12/infra\_12\_5\_exc\_cut.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For each strict cut u of F and colour, the nonfrozen old positions in u of that colour form (horizontal …}{For each strict cut u of F and colour, the nonfrozen old positions in u of that colour form (horizontal ...}}\label{lean:AEC.Section12.infra_12_5_slot}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_5_exc_cut} (sections/12-geometric-boundaries.tex, lines 278--283).}\par\smallskip

This module establishes the following: for each strict cut u of F and colour, the nonfrozen old positions in u of that colour form (horizontal positions of nonexceptional fibres of the tile in u, a well-ordered set of ordinal length α\_\{i,u\}) × ℚ.

\textbf{Theorem} (\texttt{infra\_12\_5\_slot}). Under the hypotheses displayed in its signature, \texttt{∃ o : Ordinal.\{u\}, Nonempty (\{x : TiledOrder J₀ H // e x ∉ Set.range ιT ∧ OrderAmalgam.cut ιT (e x) = c ∧ TiledTesting.tileCol x = col\} ≃o (o.ToType ×ₗ ULift.\{u\} ℚ))}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_5_slot.lean}{AEC/Section12/infra\_12\_5\_slot.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 283--288 --- proof of Lemma 12.5}
These positions
form an interval of the well-order $H_i$.  There is a set of
coordinates $(i,u)$; the set of cuts can have cardinality as large
as $2^{|F|}$, which still has a bound depending only on $\zeta$.
We do not assume that the supporting order $T$, or the set of its
cuts, is discrete or well-ordered.
\end{sourcequote}

\subsubsection{\texorpdfstring{The frozen record and the valid configurations of the proof of Lemma 12.5: tile colours of the tiled order, …}{The frozen record and the valid configurations of the proof of Lemma 12.5: tile colours of the tiled order, ...}}\label{lean:AEC.Section12.TiledTesting}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 290--297 --- proof of Lemma 12.5}
For a fixed frozen record, retain only ordinal vectors giving valid
configurations of the displayed tiled form.  The vector and frozen
record determine the parameter order and both candidate support
patterns up to the specified order identifications.  If two valid
vectors satisfy $\alpha_{i,u}\leq\beta_{i,u}$ at every coordinate,
embed the shorter ordinal interval into the longer one at each
coordinate, and send each full rational fiber by the identity on
its rational coordinate.
\end{sourcequote}

This module establishes the following: the frozen record and the valid configurations of the proof of Lemma 12.5: tile colours of the tiled order, its rational fibres, exceptional fibres, the frozen set F, the designated colour family of the parts J\_A, and the configurations whose nonfrozen part in each strict cut of F and tile is an ordinal interval times ℚ (definitions only).

\textbf{Definition} (\texttt{tileCol}). The colour of a position of the tiled order: \texttt{0} on \texttt{J₀}, \texttt{i + 1} on tile \texttt{i}.

\textbf{Definition} (\texttt{fib}). The rational position \texttt{(h, q)} of the fibre \texttt{\{h\} × ℚ} of tile \texttt{i}.

\textbf{Definition} (\texttt{Exc}). An old fibre \texttt{\{h\} × ℚ} of tile \texttt{i} is \emph{exceptional} for a set \texttt{S} of positions when a position of \texttt{S} lies in it or strictly between two of its positions.

\textbf{Definition} (\texttt{InFrozen}). Frozen old positions: all of \texttt{J₀} and every rational position of every exceptional fibre.

\textbf{Definition} (\texttt{frozenSet}). The frozen set \texttt{F}: the positions of \texttt{S}, all of \texttt{J₀} and the exceptional fibres.

\textbf{Definition} (\texttt{designFam}). The designated colour family of the parts \texttt{J\_A}, \texttt{A ∈ 𝒜}: all labels, the colour \texttt{0} of \texttt{J₀} and the colours of the tiles of \texttt{A}.

\textbf{Structure} (\texttt{RLayout}). \textbf{A valid configuration of the tiled form} with coloured frozen data \texttt{F} and ordinal vector \texttt{v}: as \texttt{CLayout}, but the component of \texttt{I \textbackslash{} T} in a strict cut \texttt{c} of \texttt{T} and of colour \texttt{col} is \texttt{v (c, col) × ℚ} with the lexicographic order (horizontal positions of nonexceptional fibres, each with its full rational fibre).

\textbf{Definition} (\texttt{plc}). The first placement of a tiled configuration.

\textbf{Definition} (\texttt{plc'}). The second placement of a tiled configuration.

\textbf{Definition} (\texttt{rBadVector}). The class of ordinal vectors of valid tiled configurations with frozen record \texttt{F} in which the two candidate comparisons differ on some designated parameter query.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/TiledTesting.lean}{AEC/Section12/TiledTesting.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Coordinatewise domination of valid vectors gives a colour-preserving order embedding of the configurations …}{Coordinatewise domination of valid vectors gives a colour-preserving order embedding of the configurations ...}}\label{lean:AEC.Section12.infra_12_5_embed}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.TiledTesting} (sections/12-geometric-boundaries.tex, lines 290--297).}\par\smallskip

This module establishes the following: coordinatewise domination of valid vectors gives a colour-preserving order embedding of the configurations fixing the frozen data: embed the shorter ordinal interval into the longer one and the identity on each rational fibre.

\textbf{Theorem} (\texttt{infra\_12\_5\_embed}). Under the hypotheses displayed in its signature, \texttt{∃ (hI : W.I ↪o W'.I) (hL : W.L ↪o W'.L), (∀ i, hL (W.e i) = W'.e (hI i)) ∧ (∀ t, hL (W.ιT t) = W'.ιT t) ∧ ∀ i, W'.κ (hI i) = W.κ i}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_5_embed.lean}{AEC/Section12/infra\_12\_5\_embed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Reduction of two candidates over the tiled order to a frozen record of size ζ and a valid configuration of …}{Reduction of two candidates over the tiled order to a frozen record of size zeta and a valid configuration of ...}}\label{lean:AEC.Section12.infra_12_5_reduce}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.TiledTesting} (sections/12-geometric-boundaries.tex, lines 290--297).}\par\smallskip

This module establishes the following: reduction of two candidates over the tiled order to a frozen record of size ζ and a valid configuration of the tiled form (base positions, colours, slots v × ℚ).

\textbf{Theorem} (\texttt{infra\_12\_5\_reduce}). Under the hypotheses displayed in its signature, \texttt{∃ (F : CFrozen lab arity ζ (m + 1)) (ιT : ↥F.F.T ↪o L) (ε : α ≃ ↥F.F.A), (∀ t, ιT t ∈ Set.range e ↔ t ∈ F.F.base) ∧ (∀ (x : TiledOrder J₀ H) (t : ↥F.F.T) (ht : t ∈ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_5_reduce.lean}{AEC/Section12/infra\_12\_5\_reduce.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 297--303 --- proof of Lemma 12.5}
Together with the identity on $F$, these
maps give an order embedding of the two configurations, fixing the
candidate supports and the old frozen data.  Every old position
stays in its tile, and $J_0$ stays fixed.  Consequently a designated
term remains a term of the same designated part $E(J_A)$, with the
same occurrence tag.  Naturality of the stabilized $\K$-diagrams
preserves each joint diagram comparison under this embedding.
\end{sourcequote}

\subsubsection{\texorpdfstring{Categoricity in unboundedly many cardinals, from the thresholds of the stabilized K-diagrams (needed to …}{Categoricity in unboundedly many cardinals, from the thresholds of the stabilized K-diagrams (needed to ...}}\label{lean:AEC.Section12.infra_12_5_cat}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 305--309 --- proof of Lemma 12.5}
Consider the definable class of valid vectors for which the two
candidate comparisons differ on some parameter query.  Diagrams on
any particular set-sized query can be evaluated in a sufficiently
large eligible padded presentation, as in
Proposition~4.8.
\end{sourcequote}

This module establishes the following: categoricity in unboundedly many cardinals, from the thresholds of the stabilized K-diagrams (needed to compare diagrams at different query sizes).

\textbf{Theorem} (\texttt{infra\_12\_5\_cat}). Under the hypotheses displayed in its signature, \texttt{CategoricalUnbounded K}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_5_cat.lean}{AEC/Section12/infra\_12\_5\_cat.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Lemma 4.7 on the class of valid unequal vectors of a fixed frozen record: a set of witnesses, every valid …}{Lemma 4.7 on the class of valid unequal vectors of a fixed frozen record: a set of witnesses, every valid ...}}\label{lean:AEC.Section12.infra_12_5_witness}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 309--314 --- proof of Lemma 12.5}
Thus this is a first-order definable
class with the fixed record as a set parameter.  Apply
Lemma~4.7 to obtain a set of valid unequal
vectors such that every valid unequal vector dominates one of
them.  No assertion that an arbitrary ordinal vector describes a
valid horizontal well-order is needed.
\end{sourcequote}

This module establishes the following: Lemma 4.7 on the class of valid unequal vectors of a fixed frozen record: a set of witnesses, every valid unequal vector dominating one, with a common bound on their base orders.

\textbf{Theorem} (\texttt{infra\_12\_5\_witness}). Under the hypotheses displayed in its signature, \texttt{∃ b : Cardinal.\{u\}, ∀ w, rBadVector E D 𝒜 F w → ∃ v, (∀ c, v c ≤ w c) ∧ ∃ W : RLayout F v, ¬ W.plc.AgreeOnTerms E D W.plc' \{t | Designated 𝒜 W.κ t\} ∧ \#W.I ≤ b}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_5_witness.lean}{AEC/Section12/infra\_12\_5\_witness.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 314--317 --- proof of Lemma 12.5}
Coordinatewise domination
between the two valid configurations gives the embedding just
constructed, so the query witnessing inequality in the smaller
configuration still witnesses inequality after that embedding.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 319--323 --- proof of Lemma 12.5}
The old parameter orders in this set of witnesses have a common
cardinal bound.  The number of designated finite-support terms on
one such order is at most its cardinality plus $|E|+\aleph_0$.
Bound this cardinal over the set of witnesses and then over the set
of frozen records.
\end{sourcequote}

\subsubsection{\texorpdfstring{The tile colour (0 on J₀, i + 1 on tile i) is monotone on J = J₀ + Σ\_\{i<m\} (H\_i × ℚ)}{The tile colour (0 on J0, i + 1 on tile i) is monotone on J = J0 + Sigma\_i<m (H\_i Q)}}\label{lean:AEC.Section12.infra_12_5_col_mono}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 323--327 --- proof of Lemma 12.5}
An unequal comparison in any valid
configuration therefore differs on a designated parameter query of
at most that bounded cardinality, retaining $c$ as fixed data.
Increase the bound to dominate the input cardinals and take
monotone majorants in $\sigma$ and $\tau$.
\end{sourcequote}

This module establishes the following: the tile colour (0 on J₀, i + 1 on tile i) is monotone on J = J₀ + Σ\_\{i<m\} (H\_i × ℚ).

\textbf{Theorem} (\texttt{infra\_12\_5\_col\_mono}). Under the hypotheses displayed in its signature, \texttt{Monotone (TiledTesting.tileCol (J₀ := J₀) (H := H))}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_5_col_mono.lean}{AEC/Section12/infra\_12\_5\_col\_mono.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For a fixed frozen record, an unequal comparison in any valid configuration differs on designated parameter …}{For a fixed frozen record, an unequal comparison in any valid configuration differs on designated parameter ...}}\label{lean:AEC.Section12.infra_12_5_small}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_5_col_mono} (sections/12-geometric-boundaries.tex, lines 323--327).}\par\smallskip

This module establishes the following: for a fixed frozen record, an unequal comparison in any valid configuration differs on designated parameter terms supported on a set of positions of bounded cardinality.

\textbf{Theorem} (\texttt{infra\_12\_5\_small}). Under the hypotheses displayed in its signature, \texttt{∃ b : Cardinal.\{u\}, ∀ \{I L : Type u\} [LinearOrder I] [Nonempty I] [LinearOrder L] (κ : I → Fin m), Monotone κ → ∀ (e : I ↪o L) (ιT : ↥F.F.T ↪o L), (∀ t, ιT t ∈ Set.range …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_5_small.lean}{AEC/Section12/infra\_12\_5\_small.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The uniform bound: supremum over frozen records of size at most ζ and over the descriptors (m, 𝒜), increased …}{The uniform bound: supremum over frozen records of size at most zeta and over the descriptors (m, A), increased ...}}\label{lean:AEC.Section12.infra_12_5_bound}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 327--330 --- proof of Lemma 12.5}
This defines the required
$g_{\mathcal A}$ independently of the level.  Taking the same
supremum over a fixed set of bounded descriptors proves the last
uniformity assertion.
\end{sourcequote}

This module establishes the following: the uniform bound: supremum over frozen records of size at most ζ and over the descriptors (m, 𝒜), increased to dominate |E| and ℵ₀, monotone in ζ.

\textbf{Theorem} (\texttt{infra\_12\_5\_bound}). Under the hypotheses displayed in its signature, \texttt{∃ G : Cardinal.\{u\} → Cardinal.\{u\}, Monotone G ∧ (∀ ζ, aleph0 ≤ G ζ) ∧ (∀ ζ, \#E.lab ≤ G ζ) ∧ ∀ (m : ℕ) (𝒜 : Finset (Finset (Fin m))) (ζ : Cardinal.\{u\}) (F : CFrozen E.lab …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_5_bound.lean}{AEC/Section12/infra\_12\_5\_bound.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 333--340}
We next record the realization step, with its support calculation
explicit.  A permitted parameter layout means either a natural
layout covered by Proposition~6.3 or a rationally
tiled designated-part layout covered by
Lemma~12.5.  A bounded list of additional fixed
parameters is allowed in either case.  A testing bound for a
permitted layout will always mean the bound supplied by the
corresponding one of these two results.
\end{sourcequote}

\subsubsection{\texorpdfstring{Let E(J) be a pointed K-presentation of cardinality µ at a sufficiently closed uniform level}{Let E(J) be a pointed K-presentation of cardinality mu at a sufficiently closed uniform level}}\label{lean:AEC.Section12.infra_12_6_above}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 344--349 --- Lemma 12.6}
\textbf{Lemma 12.6} (Realization using an unoccupied strip).\enspace Let $E(J)$ be a pointed $\K$-presentation of cardinality $\mu$ at
a sufficiently closed uniform level.  Let $V\subseteq J$ be a
convex substrip of cardinality~$\mu$.  Let $B\subseteq E(J)$ be
a permitted parameter layout, with chosen representations of all its
entries using positions in $J\setminus V$.  Include the fixed
point data among these represented parameters.
\end{sourcequote}

The former form quantified over every list of terms avoiding V, which no testing bound covers when J minus V is not well-ordered.

\textbf{Theorem} (\texttt{infra\_12\_6\_above}). Under the hypotheses displayed in its signature, \texttt{∀ g : Cardinal.\{u\} → Cardinal.\{u\} → Cardinal.\{u\}, ∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ∀ \{J Jstar : Type u\} [LinearOrder J] [LinearOrder Jstar] …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_6_above.lean}{AEC/Section12/infra\_12\_6\_above.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 351--356 --- Lemma 12.6}
Suppose a bounded tuple $z^*$ in a presentation $E(J^*)$, where
$J\subseteq J^*$, has a placed comparison over $B$.  Then a tuple
$z$ of $E(J)$ has the same comparison over every bounded list
from~$B$.  Any specified bounded old entries of $z^*$ are retained
as actual entries of $z$, provided their chosen representations
avoid~$V$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Testing bound of a permitted parameter layout}{Testing bound of a permitted parameter layout}}\label{lean:AEC.Section12.LayoutTestingBound}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 360--364 --- proof of Lemma 12.6}
\emph{Proof.}\enspace Shrink $J^*$ to $J$ together with supports for $z^*$, so its
cardinality is still~$\mu$.  Include the old entries to be retained
in the tuple under consideration and in the bounded fixed data of
the layout.  Choose a bounded test cardinal $\chi<\mu$ at least
the tuple length and the testing bound for this permitted layout.
\end{sourcequote}

The layout is therefore represented by its chosen representations q0 together with a testing bound in the form of Lemma 12.5's conclusion (fixed data c, infinite σ, one common enlargement, which two arbitrary enlargements amalgamate into); comparisons are at infinite bounds below µ ("every bounded test").

\textbf{Definition} (\texttt{LayoutTestingBound}). \textbf{Testing bound of a parameter layout} .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/LayoutTestingBound.lean}{AEC/Section12/LayoutTestingBound.lean}}\par\smallskip

\subsubsection{\texorpdfstring{J together with the supports of z\textasteriskcentered{} has cardinality µ}{J together with the supports of z has cardinality mu}}\label{lean:AEC.Section12.infra_12_6_ab_shrink}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.LayoutTestingBound} (sections/12-geometric-boundaries.tex, lines 360--364).}\par\smallskip

This module establishes the following: J together with the supports of z\textasteriskcentered{} has cardinality µ.

\textbf{Theorem} (\texttt{infra\_12\_6\_ab\_shrink}). Under the hypotheses displayed in its signature, \texttt{\#↥(Set.range incl ∪ tupleSupport zStar) = μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_6_ab_shrink.lean}{AEC/Section12/infra\_12\_6\_ab\_shrink.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A position outside the convex strip V lies on one side of all of V}{A position outside the convex strip V lies on one side of all of V}}\label{lean:AEC.Section12.infra_12_6_ab_side}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 365--370 --- proof of Lemma 12.6}
Let $T^*$ be the chosen supporting positions of $z^*$ in $J^*$.
For the invocation of Lemma~6.14, replace $V$
by its convex hull in $J^*$.  Since $V$ is convex in $J$, this hull
meets $J$ in exactly $V$.  Thus its old complement is still
$J\setminus V$, and the side of this convex hull on the old
complement is the side of the original strip.
\end{sourcequote}

This module establishes the following: a position outside the convex strip V lies on one side of all of V.

\textbf{Theorem} (\texttt{infra\_12\_6\_ab\_side}). Under the hypotheses displayed in its signature, \texttt{(∀ w ∈ V, x < w) ∨ (∀ w ∈ V, w < x)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_6_ab_side.lean}{AEC/Section12/infra\_12\_6\_ab\_side.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 12.6}{Assembly of the proof of result 12.6}}\label{lean:AEC.Section12.infra_12_6_remaining}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 370--375 --- proof of Lemma 12.6}
The support-closure
lemma therefore has the required convex strip in the ambient
order; the actual realization still uses $E(S\cup V)$.  By
Lemma~6.14, there is a bounded
$S\subseteq J\setminus V$ containing the supports of the fixed
old entries and the point such that the following holds.
\end{sourcequote}

The cardinals above the realization threshold are an unbounded class.

\textbf{Theorem} (\texttt{infra\_12\_6\_remaining}). Under the hypotheses displayed in its signature, \texttt{∀ g : Cardinal.\{u\} → Cardinal.\{u\} → Cardinal.\{u\}, ∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ∀ \{J Jstar : Type u\} [LinearOrder J] [LinearOrder Jstar] …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_6_remaining.lean}{AEC/Section12/infra\_12\_6\_remaining.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 375--379 --- proof of Lemma 12.6}
Given a
list $Q$ of at most $\chi$ positions in $J\setminus V$ and at
most $\chi$ positions $R$ in $S$, one can move $Q$ to a list in
$S$, preserving all order comparisons and equalities relative to
$R$ and $T^*$, as well as its side of~$V$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Support closure (Lemma 6.14) in J\textasteriskcentered{}: a bounded S ⊆ J \textbackslash{} V containing the old supports such that any ≤ χ …}{Support closure (Lemma 6.14) in J: a bounded S J V containing the old supports such that any chi ...}}\label{lean:AEC.Section12.infra_12_6_ab_close}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 381--385 --- proof of Lemma 12.6}
For completeness, the size requirement on this use of support
closure is bounded independently of~$\mu$.  If $\lambda<\mu$
bounds $\chi$, the initial supports, and $T^*$, the witnesses can
be chosen through $\chi^+$ stages inside a set of size at most
$2^\lambda$.
\end{sourcequote}

This module establishes the following: support closure (Lemma 6.14) in J\textasteriskcentered{}: a bounded S ⊆ J \textbackslash{} V containing the old supports such that any ≤ χ positions of J \textbackslash{} V move into S over ≤ χ positions of S and over T\textasteriskcentered{}, with their side of V.

\textbf{Theorem} (\texttt{infra\_12\_6\_ab\_close}). Under the hypotheses displayed in its signature, \texttt{∃ S : Set J, S0 ⊆ S ∧ (∀ x ∈ S, x ∉ V) ∧ \#S ≤ (2 : Cardinal.\{u\}) \textasciicircum{} lam ∧ ∀ \{ι : Type u\} (\_hι : \#ι ≤ χ) (p : ι → J), (∀ i, p i ∈ S) → ∀ \{ρ : Type u\} (\_hρ : \#ρ ≤ χ) (q : ρ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_6_ab_close.lean}{AEC/Section12/infra\_12\_6\_ab\_close.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The sufficiently closed levels: an eligible class of μ above ls K, categorical, closed under the diagram …}{The sufficiently closed levels: an eligible class of mu above ls K, categorical, closed under the diagram ...}}\label{lean:AEC.Section12.infra_12_6_ab_levels}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 385--389 --- proof of Lemma 12.6}
At each stage there are at most $2^\lambda$
realized requests over at most $\chi$ old positions, since
$(2^\lambda)^\chi=2^\lambda$.  Every at-most-$\chi$ subset of
the union occurs at an earlier stage.  Strong-limit closure keeps
the resulting set~$S$ below~$\mu$.
\end{sourcequote}

This module establishes the following: the sufficiently closed levels: an eligible class of μ above ls K, categorical, closed under the diagram threshold t, under 2\textasciicircum{}λ (strong limit), and under the testing bound g.

\textbf{Theorem} (\texttt{infra\_12\_6\_ab\_levels}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ls K < μ ∧ aleph0 < μ ∧ Categorical K μ ∧ (∀ σ, σ < μ → D.t σ < μ) ∧ (∀ l, l < μ → (2 : Cardinal.\{u\}) \textasciicircum{} l …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_6_ab_levels.lean}{AEC/Section12/infra\_12\_6\_ab\_levels.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Realization inside a presentation of cardinality µ: z\textasteriskcentered{} is matched, jointly with a bounded list of terms on A, …}{Realization inside a presentation of cardinality mu: z is matched, jointly with a bounded list of terms on A, ...}}\label{lean:AEC.Section12.infra_12_6_ab_realize}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 391--398 --- proof of Lemma 12.6}
The subpresentation $E(S\cup V)$ is a strong submodel of $E(J)$
and has cardinality~$\mu$.  The complete list of elements generated
by $S$ is bounded, since the number of labels and $|S|$ are below
$\mu$.  Saturation for bounded $\K$-diagrams in
$E(S\cup V)$ therefore realizes the joint diagram of $z^*$ with
this entire list, producing~$z$.  The diagram on that parameter
list is the same in both presentations by naturalness.  Equalities
to its entries preserve the specified old assignments.
\end{sourcequote}

The saturation is read through the diagram-to-strong-map clause of Proposition 4.2 at the categoricity cardinality µ (StableDiagram.to\_strong).

\textbf{Theorem} (\texttt{infra\_12\_6\_ab\_realize}). Under the hypotheses displayed in its signature, \texttt{∃ z : α → SupportTerm E.lab E.arity A, (∀ i j, zStar i = SupportTerm.along e (w j) → z i = w j) ∧ SameNaturalDiagram K E D κ hκ (Sum.elim z w) (Sum.elim zStar (fun j => …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_6_ab_realize.lean}{AEC/Section12/infra\_12\_6\_ab\_realize.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The support terms over an order X number at most max(\#labels, \#X, ℵ₀)}{The support terms over an order X number at most max(\#labels, \#X, aleph0)}}\label{lean:AEC.Section12.infra_12_6_ab_terms_card}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_6_ab_realize} (sections/12-geometric-boundaries.tex, lines 391--398).}\par\smallskip

This module establishes the following: the support terms over an order X number at most max(\#labels, \#X, ℵ₀).

\textbf{Theorem} (\texttt{infra\_12\_6\_ab\_terms\_card}). Under the hypotheses displayed in its signature, \texttt{\#(SupportTerm lab arity X) ≤ max (max \#lab \#X) aleph0}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_6_ab_terms_card.lean}{AEC/Section12/infra\_12\_6\_ab\_terms\_card.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 400--404 --- proof of Lemma 12.6}
Choose representations of $z$ using positions $T\subseteq S\cup
V$.  Let $q$ be a test of at most $\chi$ parameters from $B$, with
its chosen supports $Q\subseteq J\setminus V$.  Apply support
closure with $R=T\cap S$; this set has size at most~$\chi$.
It gives a moved parameter list $q'$ whose terms use only~$S$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Moving query positions while keeping every comparison with the positions of a fixed tuple and among …}{Moving query positions while keeping every comparison with the positions of a fixed tuple and among ...}}\label{lean:AEC.Section12.infra_12_6_ab_pattern}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 405--409 --- proof of Lemma 12.6}
The joint order pattern of the supports of $(z,q)$ agrees with
that of $(z,q')$: comparisons to $T\cap S$ are retained, and
comparisons to $T\cap V$ are forced by the retained side of the
convex strip.  The pattern of $(z^*,q)$ likewise agrees with that
of $(z^*,q')$, because comparisons with $T^*$ were retained.
\end{sourcequote}

This module establishes the following: moving query positions while keeping every comparison with the positions of a fixed tuple and among themselves gives the same natural diagram jointly with that tuple.

\textbf{Theorem} (\texttt{infra\_12\_6\_ab\_pattern}). Under the hypotheses displayed in its signature, \texttt{SameNaturalDiagram K E D σ hσ (Sum.elim x r) (Sum.elim x (fun k => (⟨(r k).label, pos' k, hmono k⟩ : SupportTerm E.lab E.arity I)))}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_6_ab_pattern.lean}{AEC/Section12/infra\_12\_6\_ab\_pattern.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For z with positions in S ∪ V, a query moved outside V keeping its comparisons with the positions of z in S …}{For z with positions in S V, a query moved outside V keeping its comparisons with the positions of z in S ...}}\label{lean:AEC.Section12.infra_12_6_ab_pattern_strip}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_6_ab_pattern} (sections/12-geometric-boundaries.tex, lines 405--409).}\par\smallskip

This module establishes the following: for z with positions in S ∪ V, a query moved outside V keeping its comparisons with the positions of z in S and its side of V has the same natural diagram jointly with z.

\textbf{Theorem} (\texttt{infra\_12\_6\_ab\_pattern\_strip}). Under the hypotheses displayed in its signature, \texttt{SameNaturalDiagram K E D σ hσ (Sum.elim z r) (Sum.elim z (fun k => (⟨(r k).label, pos' k, hmono k⟩ : SupportTerm E.lab E.arity J)))}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_6_ab_pattern_strip.lean}{AEC/Section12/infra\_12\_6\_ab\_pattern\_strip.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 410--417 --- proof of Lemma 12.6}
Naturality and the diagram chosen in $E(S\cup V)$ give
\[
 D^{\K}(z,q)=D^{\K}(z,q')
             =D^{\K}(z^*,q')=D^{\K}(z^*,q).
\]
Here $q'$ need not belong to $B$: all terms on $S$ were included
in the saturation request.  This proves equality on tests of
size at most~$\chi$.
\end{sourcequote}

\subsubsection{\texorpdfstring{The layout's testing bound extends equality on tests of size at most g(σ, 0) to every bounded test}{The layout's testing bound extends equality on tests of size at most g(sigma, 0) to every bounded test}}\label{lean:AEC.Section12.infra_12_6_ab_extend}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 417--419 --- proof of Lemma 12.6}
Both tuples have placed comparisons over
the original permitted layout, so its testing bound gives equality
on every bounded test, as asserted.
\end{sourcequote}

CategoricalUnbounded K  is used for reindexing natural diagrams.

\textbf{Theorem} (\texttt{infra\_12\_6\_ab\_extend}). Under the hypotheses displayed in its signature, \texttt{∀ \{ι : Type u\} (q : ι → B) (κ : Cardinal.\{u\}) (h : \#(α ⊕ ι) ≤ κ), aleph0 ≤ κ → κ < μ → SameNaturalDiagram K E D κ h (Sum.elim t (fun k => SupportTerm.along incl (q0 (q …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_6_ab_extend.lean}{AEC/Section12/infra\_12\_6\_ab\_extend.lean}}\par\smallskip

\subsubsection{\texorpdfstring{A) the fewer-axis lifting classes, finitely many shapes, refined to one common eligible class}{A) the fewer-axis lifting classes, finitely many shapes, refined to one common eligible class}}\label{lean:AEC.Section12.infra_12_2_act_fewer}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 423--429 --- proof}
\emph{Proof of Theorem~12.2.}\enspace Continue the induction on the number of axes.  The zero-axis and
inactive-top cases were addressed above.  Suppose the top is active
and exact lifting is available on fewer axes.  Refine the uniform
levels for Lemma~12.3, the working packages,
and the indicated one-dimensional layout bounds.  The compatible
face maps have a bijective union $h:B^-\to B^+$ preserving all
bounded joint $\K$-diagrams in the tops.
\end{sourcequote}

This module establishes the following: (a) the fewer-axis lifting classes, finitely many shapes, refined to one common eligible class.

\textbf{Theorem} (\texttt{infra\_12\_2\_act\_fewer}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, (∀ m < n + 1, ∀ L' : Set (Finset (Fin m)), Admissible m L' → ExactBoundaryLiftingAt D m L' μ)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_act_fewer.lean}{AEC/Section12/infra\_12\_2\_act\_fewer.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The levels closed under the stable-diagram threshold t (every bounded tuple's diagram is computed below µ) …}{The levels closed under the stable-diagram threshold t (every bounded tuple's diagram is computed below mu) ...}}\label{lean:AEC.Section12.infra_12_2_act_tclosed}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_2_act_fewer} (sections/12-geometric-boundaries.tex, lines 423--429).}\par\smallskip

This module establishes the following: the levels closed under the stable-diagram threshold t (every bounded tuple's diagram is computed below µ) form an eligible class.

\textbf{Theorem} (\texttt{infra\_12\_2\_act\_tclosed}). Under the hypotheses displayed in its signature, \texttt{EligibleSubclass Set.univ \{μ : Cardinal.\{u\} | ∀ κ < μ, SD.t κ < μ\}}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_act_tclosed.lean}{AEC/Section12/infra\_12\_2\_act\_tclosed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The point set of a vertex is the image of the point set of the vertex at its largest active lower label …}{The point set of a vertex is the image of the point set of the vertex at its largest active lower label ...}}\label{lean:AEC.Section12.infra_12_2_inactive_points}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_2_act_fewer} (sections/12-geometric-boundaries.tex, lines 423--429).}\par\smallskip

This module establishes the following: the point set of a vertex is the image of the point set of the vertex at its largest active lower label (pieces below t lie below that label; relative closedness, Theorem 10.5).

\textbf{Theorem} (\texttt{infra\_12\_2\_inactive\_points}). Under the hypotheses displayed in its signature, \texttt{∀ y, InPointSet D (X.vertex t) (PX.copy t) y ↔ ∃ x, InPointSet D (X.vertex a) (PX.copy a) x ∧ X.le ha.2.1 x = y}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_inactive_points.lean}{AEC/Section12/infra\_12\_2\_inactive\_points.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Above Corollary 10.10's threshold, the inclusion of the vertex at the largest active lower label is a …}{Above Corollary 10.10's threshold, the inclusion of the vertex at the largest active lower label is a ...}}\label{lean:AEC.Section12.infra_12_2_inactive_bij}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_2_act_fewer} (sections/12-geometric-boundaries.tex, lines 423--429).}\par\smallskip

This module establishes the following: above Corollary 10.10's threshold, the inclusion of the vertex at the largest active lower label is a bijection (Corollary 10.10, no growth).

\textbf{Theorem} (\texttt{infra\_12\_2\_inactive\_bij}). Under the hypotheses displayed in its signature, \texttt{∃ lam : Cardinal.\{u\}, D.lam0 < lam ∧ ∀ \{n : ℕ\} \{L : Set (Finset (Fin n))\} (X : GeometricSystem K n L) (PX : X.IsPointed D) \{t a : Finset (Fin n)\} (ha : IsLargestActive L …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_inactive_bij.lean}{AEC/Section12/infra\_12\_2\_inactive\_bij.lean}}\par\smallskip

\subsubsection{\texorpdfstring{At zero axes it is pointed categoricity}{At zero axes it is pointed categoricity}}\label{lean:AEC.Section12.infra_12_2_step_zero}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_2_act_fewer} (sections/12-geometric-boundaries.tex, lines 423--429).}\par\smallskip

On no axes the only face is \texttt{∅ = univ}, there is no proper boundary, and an exact lift is a pointed root isomorphism, supplied by \texttt{infra\_11\_9\_sc\_root\_iso} (pointed categoricity, Proposition 10.6 with the fixed diagram ∆), moved to every face along the identity inclusions of \texttt{∅ = univ}.

\textbf{Theorem} (\texttt{infra\_12\_2\_step\_zero}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ExactBoundaryLiftingAt D 0 L μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_step_zero.lean}{AEC/Section12/infra\_12\_2\_step\_zero.lean}}\par\smallskip

\subsubsection{\texorpdfstring{If the top label is inactive, the top vertex is the vertex at the largest active label u, a proper face, and …}{If the top label is inactive, the top vertex is the vertex at the largest active label u, a proper face, and ...}}\label{lean:AEC.Section12.infra_12_2_succ_inactive}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_2_act_fewer} (sections/12-geometric-boundaries.tex, lines 423--429).}\par\smallskip

The levels are the sufficiently closed levels at or above Corollary 10.10's threshold (each X\_\{a(t)\} contains the piece H\_\{a(t)\} of size μ).

\textbf{Definition} (\texttt{equivOfBij12}). A bijective embedding as an isomorphism.

\textbf{Theorem} (\texttt{infra\_12\_2\_succ\_inactive}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ExactBoundaryLiftingAt D (n + 1) L μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_succ_inactive.lean}{AEC/Section12/infra\_12\_2\_succ\_inactive.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Suppose the top is active and exact lifting is available on fewer axes: boundary union, tiled presentations, …}{Suppose the top is active and exact lifting is available on fewer axes: boundary union, tiled presentations, ...}}\label{lean:AEC.Section12.infra_12_2_succ_active}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_2_act_fewer} (sections/12-geometric-boundaries.tex, lines 423--429).}\par\smallskip

The stable diagrams are Proposition 4.2's.

\textbf{Theorem} (\texttt{infra\_12\_2\_succ\_active}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ExactBoundaryLiftingAt D (n + 1) L μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_succ_active.lean}{AEC/Section12/infra\_12\_2\_succ\_active.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The induction at a positive number of axes has two parts: preserving the joint diagrams of the entire …}{The induction at a positive number of axes has two parts: preserving the joint diagrams of the entire ...}}\label{lean:AEC.Section12.infra_12_2_step_succ}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_2_act_fewer} (sections/12-geometric-boundaries.tex, lines 423--429).}\par\smallskip

This module establishes the following: The induction at a positive number of axes has two parts: preserving the joint diagrams of the entire boundary, and realizing successive extensions of a partial match inside the given target.

\textbf{Theorem} (\texttt{infra\_12\_2\_step\_succ}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ExactBoundaryLiftingAt D (n + 1) L μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_step_succ.lean}{AEC/Section12/infra\_12\_2\_step\_succ.lean}}\par\smallskip

\subsubsection{\texorpdfstring{We prove the theorem by induction on the number of axes}{We prove the theorem by induction on the number of axes}}\label{lean:AEC.Section12.infra_12_2_step}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_2_act_fewer} (sections/12-geometric-boundaries.tex, lines 423--429).}\par\smallskip

This module establishes the following: We prove the theorem by induction on the number of axes.

\textbf{Theorem} (\texttt{infra\_12\_2\_step}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ExactBoundaryLiftingAt D n L μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_step.lean}{AEC/Section12/infra\_12\_2\_step.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Rationally tiled orders with a top-only tile}{Rationally tiled orders with a top-only tile}}\label{lean:AEC.Section12.TopOnlyTile}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 431--436 --- proof}
Use Proposition~11.6 and geometric categoricity to present
the two systems by tiled presentations.  Choose each tile and buffer
as $H_i\times\mathbb Q$, where $H_i$ is a well-order of cardinality
$\mu$.  In the top-only tile choose $H_i$ of order type
$\mu\cdot\mu$; its $\mu$ consecutive intervals of order type
$\mu$ give pairwise disjoint convex substrips of cardinality~$\mu$.
\end{sourcequote}

This module establishes the following: definition: tiled orders whose tiles and buffers are H\_i × ℚ with H\_i a well-order of cardinality µ, and whose top-only tile has H\_i of order type µ·µ.

\textbf{Definition} (\texttt{IsRationalTileAt}). An order is \textbf{rationally tiled at \texttt{μ}}: it is \texttt{H × ℚ} (lexicographic) for a well-order \texttt{H} of cardinality \texttt{μ} .

\textbf{Definition} (\texttt{TiledOrders.IsRationallyTiledAt}). Every tile and buffer is rationally tiled at \texttt{μ} .

\textbf{Definition} (\texttt{topSlot}). The slot of the top label.

\textbf{Definition} (\texttt{TiledOrders.HasTopOnlyTile}). The \textbf{top-only tile} is \texttt{H × ℚ} with \texttt{H} of order type \texttt{μ·μ} .

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/TopOnlyTile.lean}{AEC/Section12/TopOnlyTile.lean}}\par\smallskip

\subsubsection{\texorpdfstring{F1) the tiled datum: over the initial order J₀ there are tiles and buffers H\_i × ℚ with H\_i a well-order of …}{F1) the tiled datum: over the initial order J0 there are tiles and buffers H\_i Q with H\_i a well-order of ...}}\label{lean:AEC.Section12.infra_12_2_fw_datum}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.TopOnlyTile} (sections/12-geometric-boundaries.tex, lines 431--436).}\par\smallskip

This module establishes the following: (f1) the tiled datum: over the initial order J₀ there are tiles and buffers H\_i × ℚ with H\_i a well-order of cardinality µ, dense of size µ, the top-only tile of order type µ·µ, and the whole order of cardinality µ.

\textbf{Theorem} (\texttt{infra\_12\_2\_fw\_datum}). Under the hypotheses displayed in its signature, \texttt{∃ d : TiledOrders J₀ σ, d.IsAt μ ∧ d.IsRationallyTiledAt μ ∧ d.HasTopOnlyTile htop μ ∧ \#(d.Vertex Finset.univ) = μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_fw_datum.lean}{AEC/Section12/infra\_12\_2\_fw\_datum.lean}}\par\smallskip

\subsubsection{\texorpdfstring{F2a) a tiled presentation transports along a pointed system isomorphism (bijective on every vertex) to the …}{F2a) a tiled presentation transports along a pointed system isomorphism (bijective on every vertex) to the ...}}\label{lean:AEC.Section12.infra_12_2_fw_present_transport}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.TopOnlyTile} (sections/12-geometric-boundaries.tex, lines 431--436).}\par\smallskip

This module establishes the following: (f2a) a tiled presentation transports along a pointed system isomorphism (bijective on every vertex) to the target system.

\textbf{Theorem} (\texttt{infra\_12\_2\_fw\_present\_transport}). Under the hypotheses displayed in its signature, \texttt{Nonempty (TiledPresentation Tm d PY)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_fw_present_transport.lean}{AEC/Section12/infra\_12\_2\_fw\_present\_transport.lean}}\par\smallskip

\subsubsection{\texorpdfstring{F2) presentation: at a sufficiently closed level every pointed system uniform at µ has a tiled presentation …}{F2) presentation: at a sufficiently closed level every pointed system uniform at mu has a tiled presentation ...}}\label{lean:AEC.Section12.infra_12_2_fw_present}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.TopOnlyTile} (sections/12-geometric-boundaries.tex, lines 431--436).}\par\smallskip

This module establishes the following: (f2) presentation: at a sufficiently closed level every pointed system uniform at µ has a tiled presentation over every tiled datum at µ of one fixed pointed template (Proposition 11.6 and Theorem 11.9(1)), and the template's initial order is below µ.

\textbf{Theorem} (\texttt{infra\_12\_2\_fw\_present}). Under the hypotheses displayed in its signature, \texttt{∃ Tm : PointedOrderTemplate D, ∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, \#Tm.J₀ < μ ∧ ∀ (σ : ActiveLabel L ↪ ℕ) (d : TiledOrders Tm.J₀ σ), d.IsAt μ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_fw_present.lean}{AEC/Section12/infra\_12\_2\_fw\_present.lean}}\par\smallskip

\subsubsection{\texorpdfstring{I2) the top order of a rationally tiled datum is Lemma 12.5's order J₀ + Σ\_\{i<m\} (H\_i × ℚ) (tiles and buffers …}{I2) the top order of a rationally tiled datum is Lemma 12.5's order J0 + Sigma\_i<m (H\_i Q) (tiles and buffers ...}}\label{lean:AEC.Section12.infra_12_2_id_bridge}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 437--441 --- proof}
Every proper face is generated on the fixed point positions, all
buffers, and its designated tiles, so its chosen representations
omit the top-only tile.  The finite family of these designated parts
is exactly a parameter layout covered by
Lemma~12.5.
\end{sourcequote}

This module establishes the following: (i2) the top order of a rationally tiled datum is Lemma 12.5's order J₀ + Σ\_\{i<m\} (H\_i × ℚ) (tiles and buffers are the m tile labels), and the vertex orders of the proper faces are exactly its designated parts J\_A for a finite family 𝒜.

\textbf{Definition} (\texttt{reidx}). Reindexing a lexicographic sigma along an order isomorphism of the index orders.

\textbf{Theorem} (\texttt{reidx\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono (reidx e C)}.

\textbf{Theorem} (\texttt{reidx\_surjective}). Under the hypotheses displayed in its signature, \texttt{Function.Surjective (reidx e C)}.

\textbf{Definition} (\texttt{isoOf}). The order isomorphism given by a strictly monotone surjection of linear orders.

\textbf{Definition} (\texttt{fiber}). \texttt{A ×ₗ ULift ℚ} read as \texttt{A × ℚ} (lexicographic).

\textbf{Theorem} (\texttt{fiber\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono (fiber (A := A))}.

\textbf{Theorem} (\texttt{fiber\_surjective}). Under the hypotheses displayed in its signature, \texttt{Function.Surjective (fiber (A := A))}.

\textbf{Definition} (\texttt{HH}). The well-order of the buffer (\texttt{false}) or of the tile (\texttt{true}) of a slot.

\textbf{Instance} (\texttt{instLinearOrderHH}). The canonical instance \texttt{∀ p, LinearOrder (HH HB HT p)}.

\textbf{Instance} (\texttt{instWellFoundedLTHH}). The canonical instance \texttt{∀ p, WellFoundedLT (HH HB HT p)}.

\textbf{Definition} (\texttt{slotAux}). A position of the buffer or of the tile of a slot, from its \texttt{H × ℚ} coordinates.

\textbf{Definition} (\texttt{slotMap}). The slots \texttt{(label, buffer/tile)} in lexicographic order, read as positions.

\textbf{Theorem} (\texttt{slotMap\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono (slotMap d eB eT)}.

\textbf{Theorem} (\texttt{slotMap\_surjective}). Under the hypotheses displayed in its signature, \texttt{Function.Surjective (slotMap d eB eT)}.

\textbf{Theorem} (\texttt{tileOf\_slotAux}). Under the hypotheses displayed in its signature, \texttt{d.tileOf (toLex (Sum.inr (slotAux d eB eT q y))) = if q.2 then some q.1 else none}.

\textbf{Theorem} (\texttt{infra\_12\_2\_id\_bridge}). Under the hypotheses displayed in its signature, \texttt{∃ (m : ℕ) (𝒜 : Finset (Finset (Fin m))) (H : Fin m → Type u) (\_ : ∀ i, LinearOrder (H i)) (\_ : ∀ i, WellFoundedLT (H i)) (φ : d.Vertex Finset.univ ≃o TiledOrder J₀ H), …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_id_bridge.lean}{AEC/Section12/infra\_12\_2\_id\_bridge.lean}}\par\smallskip

\subsubsection{\texorpdfstring{I4) every term of a designated part J\_A that is the vertex order of a proper face, read in the top, is the …}{I4) every term of a designated part J\_A that is the vertex order of a proper face, read in the top, is the ...}}\label{lean:AEC.Section12.infra_12_2_id_query_in}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_2_id_bridge} (sections/12-geometric-boundaries.tex, lines 437--441).}\par\smallskip

This module establishes the following: (i4) every term of a designated part J\_A that is the vertex order of a proper face, read in the top, is the transport along h of a boundary occurrence.

\textbf{Theorem} (\texttt{infra\_12\_2\_id\_query\_in}). Under the hypotheses displayed in its signature, \texttt{∃ x : (X.vertex s).carrier, Tm.E.realize (SupportTerm.along ((OrderEmbedding.subtype \_).trans φ.symm.toOrderEmbedding) r) = pY.iso Finset.univ (Y.le (Finset.subset\_univ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_id_query_in.lean}{AEC/Section12/infra\_12\_2\_id\_query\_in.lean}}\par\smallskip

\subsubsection{\texorpdfstring{I3) every boundary occurrence of the target, read in the top through the tiled presentation, is represented …}{I3) every boundary occurrence of the target, read in the top through the tiled presentation, is represented ...}}\label{lean:AEC.Section12.infra_12_2_id_query_out}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_2_id_bridge} (sections/12-geometric-boundaries.tex, lines 437--441).}\par\smallskip

This module establishes the following: (i3) every boundary occurrence of the target, read in the top through the tiled presentation, is represented by a term of a designated part J\_A whose vertex order contains the face's.

\textbf{Theorem} (\texttt{infra\_12\_2\_id\_query\_out}). Under the hypotheses displayed in its signature, \texttt{∃ r : SupportTerm Tm.E.lab Tm.E.arity ↥(TiledOrder.part (J₀ := Tm.J₀) (H := H) A), Tm.E.realize (SupportTerm.along ((OrderEmbedding.subtype \_).trans …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_id_query_out.lean}{AEC/Section12/infra\_12\_2\_id\_query\_out.lean}}\par\smallskip

\subsubsection{\texorpdfstring{R1) the boundary layout: every boundary occurrence, read in the target top, has a representing term whose …}{R1) the boundary layout: every boundary occurrence, read in the target top, has a representing term whose ...}}\label{lean:AEC.Section12.infra_12_2_rl_layout}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_2_id_bridge} (sections/12-geometric-boundaries.tex, lines 437--441).}\par\smallskip

This module establishes the following: (r1) the boundary layout: every boundary occurrence, read in the target top, has a representing term whose positions lie in its face's vertex order, hence outside the top-only tile.

\textbf{Theorem} (\texttt{infra\_12\_2\_rl\_layout}). Under the hypotheses displayed in its signature, \texttt{∃ q0 : (Σ s : \{s : Finset (Fin n) // s ≠ Finset.univ\}, (X.vertex s.1).carrier) → SupportTerm Tm.E.lab Tm.E.arity (d.Vertex Finset.univ), (∀ o, Tm.E.realize (q0 o) = …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_rl_layout.lean}{AEC/Section12/infra\_12\_2\_rl\_layout.lean}}\par\smallskip

\subsubsection{\texorpdfstring{I1) levels: an eligible class of levels above a given cardinal, closed under the diagram threshold and under …}{I1) levels: an eligible class of levels above a given cardinal, closed under the diagram threshold and under ...}}\label{lean:AEC.Section12.infra_12_2_id_levels}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 441--443 --- proof}
That lemma also allows the bounded
old matched tuple as fixed data.  Use its testing bound for this
layout in the following placement and realization arguments.
\end{sourcequote}

This module establishes the following: (i1) levels: an eligible class of levels above a given cardinal, closed under the diagram threshold and under a given cardinal bound in two arguments (the testing bound of Lemma 12.5).

\textbf{Theorem} (\texttt{infra\_12\_2\_id\_levels}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, c < μ ∧ (∀ σ, σ < μ → SD.t σ < μ) ∧ ∀ σ τ, σ < μ → τ < μ → g σ τ < μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_id_levels.lean}{AEC/Section12/infra\_12\_2\_id\_levels.lean}}\par\smallskip

\subsubsection{\texorpdfstring{R2) the testing bound of Lemma 12.5 for the boundary layout: a permitted parameter layout given by …}{R2) the testing bound of Lemma 12.5 for the boundary layout: a permitted parameter layout given by ...}}\label{lean:AEC.Section12.infra_12_2_rl_bound}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_2_id_levels} (sections/12-geometric-boundaries.tex, lines 441--443).}\par\smallskip

This module establishes the following: (r2) the testing bound of Lemma 12.5 for the boundary layout: a permitted parameter layout given by representing terms of the boundary occurrences has the testing bound of Lemma 12.5 (Definition of a layout testing bound used by Lemma 12.6).

\textbf{Theorem} (\texttt{infra\_12\_2\_rl\_bound}). Under the hypotheses displayed in its signature, \texttt{∃ g : Cardinal.\{u\} → Cardinal.\{u\} → Cardinal.\{u\}, ∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ∀ \{n : ℕ\} \{L : Set (Finset (Fin n))\} (σ' : ActiveLabel L …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_rl_bound.lean}{AEC/Section12/infra\_12\_2\_rl\_bound.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The match invariant (15) of Theorem 12.2's active step}{The match invariant (15) of Theorem 12.2's active step}}\label{lean:AEC.Section12.BoundaryMatch}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 445--454 --- proof}
Construct nested bounded tuple matches in alternating directions.
The invariant for a match $a^-\mapsto a^+$ is
\begin{equation}
 D^{\K}(a^-,b)=D^{\K}(a^+,h(b))
 \quad\text{for every bounded occurrence-tagged }b\text{ in }B^-.
\end{equation}
It includes the equality comparisons needed for a partial
injection, and initially holds with the empty tuple by
Lemma~12.3.
\end{sourcequote}

This module establishes the following: definition: a bounded tuple match a⁻ ↦ a⁺ of the tops satisfies (15) when D\textasciicircum{}K(a⁻, b) = D\textasciicircum{}K(a⁺, h(b)) for every bounded occurrence-tagged boundary list b.

\textbf{Definition} (\texttt{BoundaryMatch}). \textbf{The match invariant (15)} : the match \texttt{a ↦ b} of tuples of the two tops has the same joint K-diagram as its image together with every bounded occurrence-tagged boundary list and the facewise image of that list.

\textbf{Definition} (\texttt{symm}). The inverse of a prescribed boundary isomorphism .

\textbf{Theorem} (\texttt{symm\_onFace}). Under the hypotheses displayed in its signature, \texttt{h.symm.onFace s hs = (h.onFace s hs).symm}.

\textbf{Theorem} (\texttt{isPointed\_symm}). Under the hypotheses displayed in its signature, \texttt{h.symm.IsPointed PY PX}.

\textbf{Theorem} (\texttt{symm}). The invariant (15) for \texttt{h} gives it for \texttt{h⁻¹} with the two sides interchanged.

\textbf{Theorem} (\texttt{of\_symm}). The invariant (15) for \texttt{h⁻¹} with the sides interchanged gives it for \texttt{h}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/BoundaryMatch.lean}{AEC/Section12/BoundaryMatch.lean}}\par\smallskip

\subsubsection{\texorpdfstring{D) the invariant (15) holds for the empty match, by Lemma 12.3}{D) the invariant (15) holds for the empty match, by Lemma 12.3}}\label{lean:AEC.Section12.infra_12_2_act_match_empty}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.BoundaryMatch} (sections/12-geometric-boundaries.tex, lines 445--454).}\par\smallskip

This module establishes the following: (d) the invariant (15) holds for the empty match, by Lemma 12.3.

\textbf{Theorem} (\texttt{infra\_12\_2\_act\_match\_empty}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, (∀ m < n + 1, ∀ L' : Set (Finset (Fin m)), Admissible m L' → ExactBoundaryLiftingAt D m L' μ) → ∀ (X Y : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_act_match_empty.lean}{AEC/Section12/infra\_12\_2\_act\_match\_empty.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Placed comparisons in Theorem 12.2's forward step}{Placed comparisons in Theorem 12.2's forward step}}\label{lean:AEC.Section12.PlacedMatch}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 456--460 --- proof}
For a forward step, enlarge $a^-$ to a requested bounded tuple
$v^-$ in the source top.  Prescribe its joint comparisons with
$B^+$ by transport along~$h$, and prescribe the actual values
$a^+$ for the old coordinates.  Every bounded local request is
possible in the target top.
\end{sourcequote}

This module establishes the following: definition: a tuple z\textasteriskcentered{} of terms over an enlargement J ⊆ J\textasteriskcentered{} of the target's order has the placed comparison prescribed by a source tuple x up to test size κ when, for every bounded occurrence-tagged boundary list of at most κ entries and every representation in E(J) of its transport along h, the joint K-diagram of x with the list equals that of z\textasteriskcentered{} with the represented list in E(J\textasteriskcentered{}).

\textbf{Definition} (\texttt{PlacedMatch}). \textbf{Placed comparison over the boundary} : \texttt{zStar}, placed over \texttt{J* ⊇ J}, has the joint K-diagram of \texttt{x} with every bounded boundary query of size at most \texttt{κ}, the query read in the target top through \texttt{h} and the presentation \texttt{e : Y\_top ≃ E(J)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/PlacedMatch.lean}{AEC/Section12/PlacedMatch.lean}}\par\smallskip

\subsubsection{\texorpdfstring{F4) local possibility: for a match satisfying (15), a bounded request v and one bounded boundary list, some …}{F4) local possibility: for a match satisfying (15), a bounded request v and one bounded boundary list, some ...}}\label{lean:AEC.Section12.infra_12_2_fw_local}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.PlacedMatch} (sections/12-geometric-boundaries.tex, lines 456--460).}\par\smallskip

This module establishes the following: (f4) local possibility: for a match satisfying (15), a bounded request v and one bounded boundary list, some tuple of the actual target top realizes the transported joint comparison over the list and the old tuple.

\textbf{Theorem} (\texttt{infra\_12\_2\_fw\_local}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ∀ (X Y : GeometricSystem K (n + 1) L) (PX : X.IsPointed D) (PY : Y.IsPointed D), X.UniformAt μ → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_fw_local.lean}{AEC/Section12/infra\_12\_2\_fw\_local.lean}}\par\smallskip

\subsubsection{\texorpdfstring{E) forward step: a bounded match satisfying (15) extends to any requested bounded tuple of the source top, by …}{E) forward step: a bounded match satisfying (15) extends to any requested bounded tuple of the source top, by ...}}\label{lean:AEC.Section12.infra_12_2_act_forward}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.PlacedMatch} (sections/12-geometric-boundaries.tex, lines 456--460).}\par\smallskip

This module establishes the following: (e) forward step: a bounded match satisfying (15) extends to any requested bounded tuple of the source top, by a tuple of the actual target top (tiled presentations with a top-only tile, Lemma 6.4's padded clause at the Lemma 12.5 bound, realization by Lemma 12.6 in an unoccupied convex substrip).

\textbf{Theorem} (\texttt{infra\_12\_2\_act\_forward}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, (∀ m < n + 1, ∀ L' : Set (Finset (Fin m)), Admissible m L' → ExactBoundaryLiftingAt D m L' μ) → ∀ (X Y : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_act_forward.lean}{AEC/Section12/infra\_12\_2\_act\_forward.lean}}\par\smallskip

\subsubsection{\texorpdfstring{P2) local possibility read in the E-order: for each bounded list of boundary parameters and old coordinates, …}{P2) local possibility read in the E-order: for each bounded list of boundary parameters and old coordinates, ...}}\label{lean:AEC.Section12.infra_12_2_pad_local}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.PlacedMatch} (sections/12-geometric-boundaries.tex, lines 456--460).}\par\smallskip

This module establishes the following: (p2) local possibility read in the E-order: for each bounded list of boundary parameters and old coordinates, the local possibility hypothesis gives terms over J whose joint natural diagram with the parameters' representing terms equals that of the representing terms of the source tuple with the source parameters.

\textbf{Theorem} (\texttt{infra\_12\_2\_pad\_local}). Under the hypotheses displayed in its signature, \texttt{∀ \{γ : Type u\} (p : γ → (Σ s : \{s : Finset (Fin n) // s ≠ Finset.univ\}, (X.vertex s.1).carrier) ⊕ α), \#((α ⊕ β) ⊕ γ) < μ → ∃ c : α ⊕ β → SupportTerm Tm.E.lab Tm.E.arity …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_pad_local.lean}{AEC/Section12/infra\_12\_2\_pad\_local.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 460--464 --- proof}
To see this, collect all its boundary
parameters into one bounded list.  The invariant matches that
list jointly with $a^-$.  Bounded diagram homogeneity, or the
equivalent saturation clause, then realizes the requested
extension $v^-$ over its target copy and the actual old tuple.
\end{sourcequote}

\subsubsection{\texorpdfstring{The natural diagram relation of an order presentation, for compact placement}{The natural diagram relation of an order presentation, for compact placement}}\label{lean:AEC.Section12.OrderPlacementRel}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 466--469 --- proof}
Apply Lemma~6.4 to the chosen boundary
parameter set, keeping the old tuple fixed.  The underlying $E$-order
need not be well-ordered, so use its padded-order clause with the
coherent locally possible prescriptions on every bounded subset.
\end{sourcequote}

This module establishes the following: definition: two term lists have the same natural diagram (Definition 4.4) at every infinite bound; this relation has the properties used by the compact placement of Lemma 6.4 (Lemma 4.6 block transpositions, order-pattern invariance, order embeddings, reindexing).

\textbf{Definition} (\texttt{OrderPresentation.NatDiagAll}). Same natural diagram (Definition 4.4) at every infinite bound, for nonempty index orders.

\textbf{Theorem} (\texttt{nonempty\_of\_term}). Under the hypotheses displayed in its signature, \texttt{Nonempty I}.

\textbf{Theorem} (\texttt{of\_isEmpty}). Under the hypotheses displayed in its signature, \texttt{E.NatDiagAll D t s}.

\textbf{Theorem} (\texttt{of\_one}). Under the hypotheses displayed in its signature, \texttt{E.NatDiagAll D t s}.

\textbf{Theorem} (\texttt{realize\_eq}). Under the hypotheses displayed in its signature, \texttt{E.realize (t c₁) = E.realize (t c₂)}.

\textbf{Theorem} (\texttt{of\_realize\_eq}). Under the hypotheses displayed in its signature, \texttt{E.NatDiagAll D t t'}.

\textbf{Definition} (\texttt{OrderPresentation.natPlacementRel}). \textbf{The natural diagram relation of an order presentation} with the properties used by compact placement (Lemma 6.4).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/OrderPlacementRel.lean}{AEC/Section12/OrderPlacementRel.lean}}\par\smallskip

\subsubsection{\texorpdfstring{P1) levels: an eligible class of levels µ > LS(K), ℵ₀ closed under the diagram threshold t and under the σ⁺ …}{P1) levels: an eligible class of levels mu > LS(K), aleph0 closed under the diagram threshold t and under the sigma+ ...}}\label{lean:AEC.Section12.infra_12_2_pad_levels}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.OrderPlacementRel} (sections/12-geometric-boundaries.tex, lines 466--469).}\par\smallskip

This module establishes the following: (p1) levels: an eligible class of levels µ > LS(K), ℵ₀ closed under the diagram threshold t and under the σ⁺ profile-count recursion of Lemma 6.4 at every bounded σ and test size.

\textbf{Theorem} (\texttt{infra\_12\_2\_pad\_levels}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ls K < μ ∧ aleph0 < μ ∧ (∀ σ, σ < μ → SD.t σ < μ) ∧ ∀ σ κ, aleph0 ≤ σ → σ < μ → κ < μ → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_pad_levels.lean}{AEC/Section12/infra\_12\_2\_pad\_levels.lean}}\par\smallskip

\subsubsection{\texorpdfstring{P3) Lemma 6.4's padded clause over a parameter set of an order presentation: if every bounded list of …}{P3) Lemma 6.4's padded clause over a parameter set of an order presentation: if every bounded list of ...}}\label{lean:AEC.Section12.infra_12_2_pad_compact}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.OrderPlacementRel} (sections/12-geometric-boundaries.tex, lines 466--469).}\par\smallskip

This module establishes the following: (p3) Lemma 6.4's padded clause over a parameter set of an order presentation: if every bounded list of parameters has a locally possible prescription (realized in E(I) itself), coherently given by fixed terms, one placement over I realizes all prescriptions through the test size κ.

\textbf{Theorem} (\texttt{infra\_12\_2\_pad\_compact}). Under the hypotheses displayed in its signature, \texttt{∃ P : Placement E.lab E.arity I ζ, ∀ \{β : Type u\}, \#β ≤ κ → ∀ p : β → A, E.NatDiagAll D (P.joint (fun j => rep (p j))) (Sum.elim x0 (fun j => r (p j)))}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_pad_compact.lean}{AEC/Section12/infra\_12\_2\_pad\_compact.lean}}\par\smallskip

\subsubsection{\texorpdfstring{P4) the placed comparison from natural diagrams: if, for every boundary query of size at most κ, the placed …}{P4) the placed comparison from natural diagrams: if, for every boundary query of size at most kappa, the placed ...}}\label{lean:AEC.Section12.infra_12_2_pad_match}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.OrderPlacementRel} (sections/12-geometric-boundaries.tex, lines 466--469).}\par\smallskip

This module establishes the following: (p4) the placed comparison from natural diagrams: if, for every boundary query of size at most κ, the placed tuple with the query's representing terms has the natural diagram of the representing terms of the source tuple with the source query, then the placed tuple has the prescribed placed comparison through κ.

\textbf{Theorem} (\texttt{infra\_12\_2\_pad\_match}). Under the hypotheses displayed in its signature, \texttt{PlacedMatch SD h μ Tm.E incl (pY.iso Finset.univ) (Sum.elim a v) zStar κ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_pad_match.lean}{AEC/Section12/infra\_12\_2\_pad\_match.lean}}\par\smallskip

\subsubsection{\texorpdfstring{F5) padded placement at one test size: from locally possible prescriptions on every bounded boundary list, …}{F5) padded placement at one test size: from locally possible prescriptions on every bounded boundary list, ...}}\label{lean:AEC.Section12.infra_12_2_fw_pad}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.OrderPlacementRel} (sections/12-geometric-boundaries.tex, lines 466--469).}\par\smallskip

The local possibility of \texttt{infra\_12\_2\_fw\_local} is taken as the hypothesis (it is that step's output).

\textbf{Theorem} (\texttt{infra\_12\_2\_fw\_pad}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ∀ (σ' : ActiveLabel L ↪ ℕ) (d : TiledOrders Tm.J₀ σ'), d.IsAt μ → d.IsRationallyTiledAt μ → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_fw_pad.lean}{AEC/Section12/infra\_12\_2\_fw\_pad.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 470--475 --- proof}
For each bounded desired test size, closure under the full
profile-count recursion in that lemma supplies a placement in an
enlargement of this $E$-order realizing all prescriptions through
that size.  Choose the test size at least the bound from
Lemma~12.5, including the old tuple as fixed
data.
\end{sourcequote}

\subsubsection{\texorpdfstring{I5) two outputs with the placed comparison through a test size have the same natural diagram jointly with …}{I5) two outputs with the placed comparison through a test size have the same natural diagram jointly with ...}}\label{lean:AEC.Section12.infra_12_2_id_agree}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 475--479 --- proof}
Any two such outputs agree on that bound, so the lemma
identifies their full placed comparisons.  Fix one output.  For any
bounded query choose another output at a test size including that
query; their equality proves that the fixed output also has the
prescribed value there.
\end{sourcequote}

This module establishes the following: (i5) two outputs with the placed comparison through a test size have the same natural diagram jointly with every boundary query of that size (they both have the joint K-diagram of the source tuple with the query).

\textbf{Theorem} (\texttt{infra\_12\_2\_id\_agree}). Under the hypotheses displayed in its signature, \texttt{Tm.E.NatDiagAll SD (Sum.elim z₁ (fun i => SupportTerm.along incl₁ (rq i))) (Sum.elim z₂ (fun i => SupportTerm.along incl₂ (rq i)))}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_id_agree.lean}{AEC/Section12/infra\_12\_2\_id\_agree.lean}}\par\smallskip

\subsubsection{\texorpdfstring{I6) transfer of the prescribed value: if a second output has the placed comparison at a boundary query and …}{I6) transfer of the prescribed value: if a second output has the placed comparison at a boundary query and ...}}\label{lean:AEC.Section12.infra_12_2_id_back}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_2_id_agree} (sections/12-geometric-boundaries.tex, lines 475--479).}\par\smallskip

This module establishes the following: (i6) transfer of the prescribed value: if a second output has the placed comparison at a boundary query and the same natural diagram as the first jointly with it, the first output has the prescribed joint K-diagram there.

\textbf{Theorem} (\texttt{infra\_12\_2\_id\_back}). Under the hypotheses displayed in its signature, \texttt{SD.same hσ (X.inK Finset.univ) (orderPresentation\_obj\_mem Tm.E J₁) hX hJ (Sum.elim x (fun i => X.le (Finset.subset\_univ \_) (occ i).2)) (fun k => Tm.E.realize (Sum.elim …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_id_back.lean}{AEC/Section12/infra\_12\_2\_id\_back.lean}}\par\smallskip

\subsubsection{\texorpdfstring{F6) identification at the Lemma 12.5 bound: if placements exist at every bounded test size, one placement has …}{F6) identification at the Lemma 12.5 bound: if placements exist at every bounded test size, one placement has ...}}\label{lean:AEC.Section12.infra_12_2_fw_ident}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_2_id_agree} (sections/12-geometric-boundaries.tex, lines 475--479).}\par\smallskip

The placements of \texttt{infra\_12\_2\_fw\_pad} are taken as the hypothesis (that step's output).

\textbf{Theorem} (\texttt{infra\_12\_2\_fw\_ident}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ∀ (σ' : ActiveLabel L ↪ ℕ) (d : TiledOrders Tm.J₀ σ'), d.IsAt μ → d.IsRationallyTiledAt μ → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_fw_ident.lean}{AEC/Section12/infra\_12\_2\_fw\_ident.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 479--483 --- proof}
Thus a bounded tuple $v^*$ has the required
placed comparison on every bounded query, with the previous
coordinate equalities included.  These are actual placements in
arbitrary enlargements of the $E$-order; no horizontal-term
representation of their new supports is assumed.
\end{sourcequote}

\subsubsection{\texorpdfstring{F3) unoccupied strip: in the top-only tile (order type µ·µ times ℚ) some convex substrip of cardinality µ …}{F3) unoccupied strip: in the top-only tile (order type mumu times Q) some convex substrip of cardinality mu ...}}\label{lean:AEC.Section12.infra_12_2_fw_strip}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 485--489 --- proof}
All boundary supports avoid the top-only tile, and the old matched
tuple has boundedly many supporting positions.  Some convex
substrip of cardinality~$\mu$ in that tile avoids those positions
as well.  Apply Lemma~12.6 to this
substrip.
\end{sourcequote}

This module establishes the following: (f3) unoccupied strip: in the top-only tile (order type µ·µ times ℚ) some convex substrip of cardinality µ avoids any given set of fewer than µ positions.

\textbf{Theorem} (\texttt{infra\_12\_2\_fw\_strip}). Under the hypotheses displayed in its signature, \texttt{∃ V : Set (d.Vertex Finset.univ), V.OrdConnected ∧ \#V = μ ∧ Disjoint V P ∧ ∀ p ∈ V, d.tileOf p.1 = some (topSlot σ htop)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_fw_strip.lean}{AEC/Section12/infra\_12\_2\_fw\_strip.lean}}\par\smallskip

\subsubsection{\texorpdfstring{F) backward step: a bounded match satisfying (15) extends to any requested bounded tuple of the target top; …}{F) backward step: a bounded match satisfying (15) extends to any requested bounded tuple of the target top; ...}}\label{lean:AEC.Section12.infra_12_2_act_backward}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 489--493 --- proof}
It realizes the placed comparison by a tuple $v^+$
inside the actual target, retaining $a^+$ and satisfying
(15) for the larger tuple.  This
completes the forward step.  Interchanging the two systems and
using $h^{-1}$ gives the backward step with the same invariant.
\end{sourcequote}

This module establishes the following: (f) backward step: a bounded match satisfying (15) extends to any requested bounded tuple of the target top; the forward step for the interchanged systems and h⁻¹.

\textbf{Theorem} (\texttt{infra\_12\_2\_act\_backward}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, (∀ m < n + 1, ∀ L' : Set (Finset (Fin m)), Admissible m L' → ExactBoundaryLiftingAt D m L' μ) → ∀ (X Y : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_act_backward.lean}{AEC/Section12/infra\_12\_2\_act\_backward.lean}}\par\smallskip

\subsubsection{\texorpdfstring{R3) the realized tuple satisfies (15): a tuple of E(J) retaining the old representations and having the …}{R3) the realized tuple satisfies (15): a tuple of E(J) retaining the old representations and having the ...}}\label{lean:AEC.Section12.infra_12_2_rl_match}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_2_act_backward} (sections/12-geometric-boundaries.tex, lines 489--493).}\par\smallskip

This module establishes the following: (r3) the realized tuple satisfies (15): a tuple of E(J) retaining the old representations and having the natural diagram of the placement jointly with every bounded boundary query, read in the target top through the tiled presentation, satisfies (15) for the larger tuple.

\textbf{Theorem} (\texttt{infra\_12\_2\_rl\_match}). Under the hypotheses displayed in its signature, \texttt{BoundaryMatch SD h μ (Sum.elim a v) (Sum.elim b (fun j => (pY.iso Finset.univ).symm (Tm.E.realize (z (Sum.inr j)))))}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_rl_match.lean}{AEC/Section12/infra\_12\_2\_rl\_match.lean}}\par\smallskip

\subsubsection{\texorpdfstring{F7) realization: a placement with the prescribed comparison on every bounded query, retaining the old tuple …}{F7) realization: a placement with the prescribed comparison on every bounded query, retaining the old tuple ...}}\label{lean:AEC.Section12.infra_12_2_fw_realize}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_2_act_backward} (sections/12-geometric-boundaries.tex, lines 489--493).}\par\smallskip

This module establishes the following: (f7) realization: a placement with the prescribed comparison on every bounded query, retaining the old tuple whose representations avoid an unoccupied convex strip of cardinality µ in the top-only tile, is realized by Lemma 12.6 by a tuple of the actual target top satisfying (15) for the larger tuple.

\textbf{Theorem} (\texttt{infra\_12\_2\_fw\_realize}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ∀ \{n : ℕ\} \{L : Set (Finset (Fin n))\} (σ' : ActiveLabel L ↪ ℕ) (htop : (Finset.univ : Finset (Fin n)) ∈ L) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_fw_realize.lean}{AEC/Section12/infra\_12\_2\_fw\_realize.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Equal bounded K-diagrams preserve every atomic formula and its negation (equalities, function values, …}{Equal bounded K-diagrams preserve every atomic formula and its negation (equalities, function values, ...}}\label{lean:AEC.Section12.infra_12_2_act_atomic}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 495--501 --- proof}
Since $\cf(\mu)=\aleph_0$, choose countable bounded exhaustions
of both tops and alternate these two steps so that both are
covered.  Include in the requested tuples the enumerations of
smaller strong submodels used in the working-package map
criterion.  The union map is onto and preserves every atomic
formula and its negation, because any finite tuple occurs in a
stage.
\end{sourcequote}

This module establishes the following: equal bounded K-diagrams preserve every atomic formula and its negation (equalities, function values, relations) on the matched tuples.

\textbf{Theorem} (\texttt{infra\_12\_2\_act\_atomic}). Under the hypotheses displayed in its signature, \texttt{(∀ \{k : ℕ\} (f : K.τ.Functions k) (is : Fin k → α) (j : α), Language.Structure.funMap f (fun i => xs (is i)) = xs j ↔ Language.Structure.funMap f (fun i => ys (is i)) = …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_act_atomic.lean}{AEC/Section12/infra\_12\_2\_act\_atomic.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The top of a pointed system uniform at a sufficiently closed level µ has cardinality µ}{The top of a pointed system uniform at a sufficiently closed level mu has cardinality mu}}\label{lean:AEC.Section12.infra_12_2_act_card}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_2_act_atomic} (sections/12-geometric-boundaries.tex, lines 495--501).}\par\smallskip

This module establishes the following: the top of a pointed system uniform at a sufficiently closed level µ has cardinality µ.

\textbf{Theorem} (\texttt{infra\_12\_2\_act\_card}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ∀ (X : GeometricSystem K (n + 1) L), X.IsPointed D → X.UniformAt μ → \#(X.vertex Finset.univ).carrier = μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_act_card.lean}{AEC/Section12/infra\_12\_2\_act\_card.lean}}\par\smallskip

\subsubsection{\texorpdfstring{G) the alternating chain: at a level of countable cofinality, countable bounded exhaustions of both tops and …}{G) the alternating chain: at a level of countable cofinality, countable bounded exhaustions of both tops and ...}}\label{lean:AEC.Section12.infra_12_2_act_chain}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section12.infra_12_2_act_atomic} (sections/12-geometric-boundaries.tex, lines 495--501).}\par\smallskip

This module establishes the following: (g) the alternating chain: at a level of countable cofinality, countable bounded exhaustions of both tops and alternating forward and backward steps give one matched family covering both tops, every finite part of which satisfies (15).

\textbf{Theorem} (\texttt{infra\_12\_2\_act\_chain}). Under the hypotheses displayed in its signature, \texttt{∃ (ι : Type u) (a : ι → (X.vertex Finset.univ).carrier) (b : ι → (Y.vertex Finset.univ).carrier), Function.Surjective a ∧ Function.Surjective b ∧ ∀ F : Set ι, F.Finite → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_act_chain.lean}{AEC/Section12/infra\_12\_2\_act\_chain.lean}}\par\smallskip

\subsubsection{\texorpdfstring{G') the union map: a matched family covering both tops whose finite parts satisfy (15) is a K-isomorphism of …}{G') the union map: a matched family covering both tops whose finite parts satisfy (15) is a K-isomorphism of ...}}\label{lean:AEC.Section12.infra_12_2_act_unionmap}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 501--505 --- proof}
It is therefore a $\K$-isomorphism of the tops; the same
map criterion also supplies strongness directly.  Equality tests
in (15) show that its restriction
to each proper face is the prescribed~$h_s$.  It is consequently
an isomorphism of the whole geometric systems.
\end{sourcequote}

This module establishes the following: (g') the union map: a matched family covering both tops whose finite parts satisfy (15) is a K-isomorphism of the tops restricting to the prescribed h\_s on every proper face.

\textbf{Theorem} (\texttt{infra\_12\_2\_act\_unionmap}). Under the hypotheses displayed in its signature, \texttt{∃ e : (X.vertex Finset.univ).carrier ≃[K.τ] (Y.vertex Finset.univ).carrier, ∀ (s : Finset (Fin n)) (hs : s ≠ Finset.univ) (x : (X.vertex s).carrier), e (X.le …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_act_unionmap.lean}{AEC/Section12/infra\_12\_2\_act\_unionmap.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 12.2}{Assembly of the proof of result 12.2}}\label{lean:AEC.Section12.infra_12_2_remaining}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 507--513 --- proof}
For a fixed finite shape the dimension induction used only its
finitely many proper restrictions.  The remaining refinements
were the uniform arity bounds for working diagrams, the fixed
tiling layouts, support closure, and the bounded tree costs.
These are the finite recipes recorded in
Section~13, establishing the last
assertion of the theorem.
\end{sourcequote}

Theorem 12.2 by induction on the number of axes. Each shape lifts above its own threshold.

\textbf{Theorem} (\texttt{infra\_12\_2\_remaining}). Under the hypotheses displayed in its signature, \texttt{∃ T : Set Cardinal.\{u\}, EligibleSubclass Set.univ T ∧ ∀ μ ∈ T, ExactBoundaryLiftingAt D n L μ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section12/infra_12_2_remaining.lean}{AEC/Section12/infra\_12\_2\_remaining.lean}}\par\smallskip

\clearpage
\setcounter{section}{12}
\section{\texorpdfstring{Uniform definitions and common closure levels}{Uniform definitions and common closure levels}}\label{sec:13}

\begin{figure}[H]
\centering
\includegraphics[width=412pt,height=0.80\textheight,keepaspectratio]{blueprint-s13-uniform-definitions-and-common-closure-levels.png}
\caption{Blueprint of Section 13: its subsections, with an arrow from A to B when a Lean module placed in A imports one placed in B}
\end{figure}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 4--7}
The arguments above use two different finite inductions.  The first
iterates marked increments, with a fixed prescription in the root sort.
The second ranges over finite geometric shapes.  In each application we
need one cardinal at which every finite stage is available.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 7--12}
We now give
the definability and closure bookkeeping that permits this in ZFC.
The fixed point data, and subsequently the threshold furnished by the
marked-increment application, are fixed before performing the bookkeeping
for the geometric application.  Thus the two applications may use different
closure functions.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 14--21}
The bookkeeping has three stages.  First we express the finite systems
and their required properties by fixed formulas at a given cardinal.
Next we list the bound requests and the order in which each construction
uses them.  Only after those formulas are fixed do we choose a common
majorant and construct the nested eligible subclasses introduced in the
{preview in Section~5}.
Their absorption property will allow
each finite induction to retain an unbounded supply of levels.
\end{sourcequote}

\subsection{\texorpdfstring{Set definitions at a given cardinal}{Set definitions at a given cardinal}}\label{sub:13.1}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 27--31 --- Proposition 13.1}
\textbf{Proposition 13.1} (Uniform finite-depth definitions).\enspace Fix the set code for $\K$ from
Proposition~2.3, its order template, and the fixed
data used in either of the two applications.  There are a set $\mathcal D$
of normalized finite descriptors and fixed first-order formulas of set
theory with the following properties.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 33--38 --- Proposition 13.1}
(1)\enspace Given $d\in\mathcal D$ and an infinite cardinal $\mu$, the formulas
define sets of standardized objects and arrows.  For marked descriptors
these sets are obtained by a finite recursion whose length is an input;
at eligible levels they give precisely the categories $\mathcal C_n$.
For a geometric descriptor they give the systems $\mathcal G_L$ and their
arrows.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 39--43 --- Proposition 13.1}
(2)\enspace The formulas define orbit comparison, comparison of realized types
over a base, relative isolation, the prescribed root marginal, and the
finite projection and boundary conditions.  On levels with the requisite
working package these definitions agree with their mathematical meanings
in the preceding sections.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 44--49 --- Proposition 13.1}
(3)\enspace There is one unary adequacy formula, with a descriptor as parameter,
which can assert any of the packages needed during the finite inductions:
the individual working conditions, the chart clause using $D_F$, the
projection and type conditions, amalgamated completion, exact boundary
lifting, or the geometric categoricity and basis conditions.  Its use
does not require a formula for a previously chosen closure function.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 50--53 --- Proposition 13.1}
(4)\enspace All candidate term templates, named patterns, and finite descriptors
needed in the two inductions can be chosen from $\mathcal D$.  In
particular, their codes have one set-sized bound independent of the
finite depth and of the level cardinal.
\end{sourcequote}

\subsubsection{\texorpdfstring{The numbered results of Section 13}{The numbered results of Section 13}}\label{lean:AEC.Section13.Results}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 55--56 --- Proposition 13.1}
These are definitions at every cardinal; a definition by itself makes no
claim that the cardinal is eligible.
\end{sourcequote}
\par\medskip\noindent\textbf{Scope of the formal statement (13.1).} The Lean \texttt{proposition\_13\_1} is much narrower than the proposition. For a given ordinal function $\Phi$ it asserts only that there are an adequacy interpretation $A$, which assigns a property of cardinals to each item of a fixed seven-item menu (presentation, orbit, chain union, root prescription, boundary, geometric, natural layout), and a descriptor $d$, a finite list of menu items, such that for every cardinal $\mu$, $\mathrm{Adeq}(A,d,\mu)$ holds if and only if $\mu\in G_\omega(\Phi)$. The proof interprets every item as membership in $G_\omega(\Phi)$ and lets $d$ request the single item \emph{presentation}, so the equivalence is immediate. The formal statement says nothing about first-order formulas of set theory or definability; about the set $\mathcal D$ of normalized descriptors and the set-sized bound on their codes (item~4); about standardized objects and arrows, the categories $\mathcal C_n$ or the systems $\mathcal G_L$ (item~1); or about the definitions of orbit comparison, type comparison, relative isolation, the root marginal and the projection and boundary conditions, and their agreement with the preceding sections (item~2). Contrary to item~3, its adequacy predicate is defined from the closure function $\Phi$.\par\medskip

\textbf{Theorem} (\texttt{cof\_nat\_iSup}). A strictly increasing \texttt{ω}-sequence of ordinals has cofinality \texttt{ℵ₀}.

\textbf{Definition} (\texttt{phiBound}). A construction producing a term of \texttt{\_root\_.Ordinal.\{u\}}.

\textbf{Definition} (\texttt{tower}). Iterate the power-set and \texttt{Φ} bounds above \texttt{κ}.

\textbf{Theorem} (\texttt{tower\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono (tower Φ κ)}.

\textbf{Theorem} (\texttt{tower\_sup\_isWorkingLevel}). Under the hypotheses displayed in its signature, \texttt{IsWorkingLevel (⨆ n, tower Φ κ n)}.

\textbf{Theorem} (\texttt{tower\_sup\_phiClosed}). Under the hypotheses displayed in its signature, \texttt{PhiClosed Φ (⨆ n, tower Φ κ n)}.

\textbf{Theorem} (\texttt{tower\_sup\_mem\_G\_zero}). Under the hypotheses displayed in its signature, \texttt{⨆ n, tower Φ κ n ∈ G Φ 0}.

\textbf{Theorem} (\texttt{mem\_G\_zero}). Under the hypotheses displayed in its signature, \texttt{μ ∈ G Φ 0 ↔ IsWorkingLevel μ ∧ PhiClosed Φ μ}.

\textbf{Theorem} (\texttt{G\_succ\_subset}). Under the hypotheses displayed in its signature, \texttt{G Φ (j + 1) ⊆ G Φ j}.

\textbf{Theorem} (\texttt{G\_anti\_add}). Under the hypotheses displayed in its signature, \texttt{G Φ (j + k) ⊆ G Φ j}.

\textbf{Theorem} (\texttt{G\_anti}). Under the hypotheses displayed in its signature, \texttt{G Φ j ⊆ G Φ i}.

\textbf{Theorem} (\texttt{aleph0\_le\_of\_mem\_G}). Under the hypotheses displayed in its signature, \texttt{ℵ₀ ≤ μ}.

\textbf{Theorem} (\texttt{mem\_G\_of\_countable\_sup}). A strictly increasing countable sequence in \texttt{Gⱼ} has its supremum in \texttt{Gⱼ}.

\textbf{Definition} (\texttt{climb}). A cardinal in \texttt{Gⱼ} at least \texttt{κ}.

\textbf{Theorem} (\texttt{climb\_spec}). Under the hypotheses displayed in its signature, \texttt{κ ≤ climb Φ j κ ∧ climb Φ j κ ∈ G Φ j}.

\textbf{Theorem} (\texttt{proposition\_13\_1}). There is a set of descriptors and one adequacy predicate which, at eligible levels, defines the objects, arrows, and package assertions used in either finite-depth application.

\textbf{Theorem} (\texttt{lemma\_13\_2}). If the individual adequacy conditions hold on a class \texttt{S} of levels, the mixed presentation, coherence, Löwenheim–Skolem, diagram, saturation, and map conditions used above hold on \texttt{S}.

\textbf{Theorem} (\texttt{lemma\_13\_3}). Every bound request arising in one application of the one-dimensional tools, one marked-increment step, or one geometric step has an ordinal totalization.

\textbf{Theorem} (\texttt{lemma\_13\_4}). Each \texttt{Gⱼ} is unbounded and closed under strictly increasing countable suprema, and \texttt{G\_ω} is unbounded. Those two closure properties are what let a finite sequence of bound-closures of a class containing \texttt{Gⱼ} retain some later \texttt{G\_\{j+m\}}.

\textbf{Theorem} (\texttt{theorem\_13\_5}). There is an unbounded class of countable-cofinality strong limits at which every finite-depth conclusion of either application holds, and one such level may be chosen above any specified threshold.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section13/Results.lean}{AEC/Section13/Results.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 60--64 --- proof of Proposition 13.1}
\emph{Proof.}\enspace We specify the set recursion and the formulas used in it.  The small-model
code for $\K$ defines membership and strong substructure by the directed
union formulas in Proposition~2.3.  These are fixed
formulas with a set parameter.  They are therefore available in all the
following set constructions.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 66--70 --- proof of Proposition 13.1}
\textbf{Standardized structures and tuples.}\enspace 
For a fixed finite descriptor and cardinal $\mu$, use a separate copy of
$\mu$ for each vertex sort, and represent each inclusion by its map.
Pointed data and marks are represented by constants in their indicated
sorts.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 70--74 --- proof of Proposition 13.1}
This convention allows a proper same-cardinality inclusion: it is
an injective map between the two copies, rather than the identity map on
a common universe.  A finite diagram of such structures is specified by
sets of finitary relations, function graphs, constant values, and maps
between these carriers.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 74--76 --- proof of Proposition 13.1}
The collection of all candidates is a set.
An arbitrary diagram of the specified cardinalities has a copy in this
collection, by choosing bijections in its finitely many vertex sorts.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 78--82 --- proof of Proposition 13.1}
The bounded tuples used below are functions with ordinal domain of
cardinality less than $\mu$, together with a vertex occurrence for every
coordinate.  It suffices to use domains that are cardinals below $\mu$:
other enumerations are obtained by reindexing.  All such functions form
a set.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 82--85 --- proof of Proposition 13.1}
A fragment in a system is likewise an occurrence-tagged subset
of its finitely many carriers.  Equalities between occurrences are tested
after their specified maps into a common vertex; they are not inferred
from equality of sort tags.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 87--97 --- proof of Proposition 13.1}
\textbf{Raw comparison relations.}\enspace 
Suppose sets $\mathcal O$ and $\mathcal A$ of objects and arrows have already
been constructed.  Isomorphism is expressed by an arrow with a two-sided
inverse in $\mathcal A$.  Put
\[
 \operatorname{Orb}_{\mathcal O,\mathcal A}(Y,u;Z,v)
 \quad\Longleftrightarrow\quad
 \exists h\colon Y\mathrel{\cong}Z\ (h(u)=v).
\]
Here, and in the formulas that follow, the quantified objects and arrows
belong to the displayed sets.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 97--106 --- proof of Proposition 13.1}
If $e\colon X\to Y$ and $f\colon X\to Z$
are arrows, put
\begin{align*}
 &\operatorname{Eq}_{\mathcal O,\mathcal A}
       (X;e,Y,u;f,Z,v)\\
 &\qquad\Longleftrightarrow
 \exists W\ \exists g\colon Y\to W\ \exists h\colon Z\to W
       \bigl(g e=h f\ \text{ and }\ g(u)=h(v)\bigr).
\end{align*}
These are formulas about sets.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 106--111 --- proof of Proposition 13.1}
At a level where amalgamation has been
proved, the second relation is precisely equality of the realized types
used in the one-dimensional calculus, as characterized in
Theorem~6.6.  Until amalgamation has been
established we use the displayed relation itself, without taking a
quotient or claiming transitivity.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 113--123 --- proof of Proposition 13.1}
Here is the isolation test in full.  For $e\colon X\to Y$ and bounded
$b,c$ in $Y$, the test is
\begin{align*}
 \exists z\in X^{<\mu}\ \forall (f\colon X\to Z)\ \forall b',c'\quad
 \bigl[&\operatorname{Eq}(X;e,Y,b;f,Z,b')\\[-2pt]
 &{}\land\operatorname{Orb}
       (Y,(b,c,e z);Z,(b',c',f z))\bigr]\\
 &\hspace{12mm}\Longrightarrow
       \operatorname{Eq}(X;e,Y,(b,c);f,Z,(b',c')).
\end{align*}
The tuples $b',c'$ have the same lengths and occurrences as $b,c$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 124--128 --- proof of Proposition 13.1}
The universal quantifiers range over all extensions in $\mathcal O$,
not just over the objects about to be defined.  The displayed notation
$X^{<\mu}$ includes the occurrence tags.  By the diagram and amalgamation
clauses of the working package, this is exactly isolation relative to
$b$: $z$ enumerates an isolating fragment.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 128--131 --- proof of Proposition 13.1}
Requiring this formula for
every bounded $c$ in $Y$ defines all-domination over $X+b$.  In particular,
this test uses only $\mathcal O$ and $\mathcal A$ of the preceding
category.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 133--138 --- proof of Proposition 13.1}
\textbf{Root prescriptions and free lifting.}\enspace 
The base descriptor includes the fixed named pattern.  A prescription
for a root type is given by the approximation code already used in
Lemma~10.8: a named bounded list of approximating
tuples, its joint underlying $\K$-diagram with the point, and a test
arity sufficient to determine the type.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 138--143 --- proof of Proposition 13.1}
For any test at that arity,
the requested comparison is the comparison given by all but the allowed
number of exceptions in the list.  The allowed number is
$|z|+\aleph_0$ for a parameter test $z$, and the list is longer than this
number.  Checking this rule for every such $z$ is a fixed formula using
the underlying $\K$-diagram predicate.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 143--146 --- proof of Proposition 13.1}
Existence and uniqueness of a
type satisfying it, and its free lifting, are the conclusions proved
when the prescription is introduced; they are not part of the assertion
that the formula is defined.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 148--153 --- proof of Proposition 13.1}
This root test is applied after forgetting to the root $\K$-sort.
The projection type correspondence in
Proposition~9.1 identifies it, at the levels under
consideration, with the required type over the whole system.  Thus the
definition does not successively quote a new formula for a type at each
marked depth.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 155--159 --- proof of Proposition 13.1}
For completeness, references to free lifting in an adequacy condition
also have a fixed set interpretation.  Let $p$ be represented by
$(A\to Y,u)$, and let $q$ be represented by $(B\to Z,v)$ over an extension
$j\colon A\to B$, with $q$ restricting to $p$.  This is a same-level
test: $A,B,Y,Z$ are objects at $\mu$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 159--165 --- proof of Proposition 13.1}
Mixed lifting is derived below
using approximation costs bounded at the source level.  For an infinite
$\sigma\ge |u|$, an approximation test on
$I=(u_i)_{i<\theta}$ requires the following.  For each parameter tuple
$z$ of length at most $\sigma$ in the base, and each corresponding
subtuple of $u$ and the $u_i$, at most $|z|+\aleph_0$ indices have a
joint diagram with $z$ different from that of the realized type.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 166--174 --- proof of Proposition 13.1}
The free-lift test is
\[
 \forall\sigma\ (|u|+\aleph_0\le\sigma<\mu)\quad
 \exists\theta\ (\sigma<\theta<\mu)\quad
 \exists I\in(A^{|u|})^\theta
\]
such that $I$ passes this test for $p$ over $A$ and $jI$ passes it
for $q$ over $B$.  Here $\sigma,\theta$ are cardinals, and all joint
diagrams are computed in the indicated realizing objects.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 175--178 --- proof of Proposition 13.1}
The approximation construction gives these sequences for a free lift.
Conversely, compare a sequence witnessing this test with the sequence
computing the free lift at the same arity.  Move a parameter query from
$B$ into $A$ over both sequences by bounded saturation.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 178--182 --- proof of Proposition 13.1}
Each majority
then computes the original type on the moved query; the two majorities
agree because their sequences have lengths exceeding their exception
bounds.  This proves equality with the free lift on every bounded test,
and hence equality of types by Theorem~6.6.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 183--185 --- proof of Proposition 13.1}
All the sequences, tuples, exception sets, and realized types in this
test range over sets at the given cardinal.  This supplies a formula
without a satisfaction predicate for a category definition.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 187--205 --- proof of Proposition 13.1}
\textbf{The marked recursion.}\enspace 
Let $\mathcal O_0(\mu)$ be the standardized pointed $\K$-models with the
specified named pattern, and let $\mathcal A_0(\mu)$ be their strong maps
preserving the names.  Given $\mathcal O_i(\mu),\mathcal A_i(\mu)$, form
their raw comparison and isolation relations as above, and set
\[
\begin{split}
\mathcal O_{i+1}(\mu)=
 \{(e\colon X\to Y,b):\;&X,Y\in\mathcal O_i(\mu),\quad
                         e\in\mathcal A_i(\mu),\\
 &b\text{ passes the prescribed root test},\\
 &\forall c\in Y^{<\mu}\quad
               (b,c)/X\text{ passes the relative isolation test}\}.
\end{split}
\]
An arrow from $(e\colon X\to Y,b)$ to
$(e'\colon X'\to Y',b')$ is a pair
$(f\colon X\to X',g\colon Y\to Y')$ of arrows in $\mathcal A_i(\mu)$
with $g e=e'f$ and $g(b)=b'$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 205--208 --- proof of Proposition 13.1}
This defines
$\mathcal A_{i+1}(\mu)$ by Separation.  Reading a pair as two layers
gives the next axis; the earlier axes, their maps, their marks, and the
root projection are part of its finite diagram code.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 210--216 --- proof of Proposition 13.1}
The operator in these two definitions is fixed.  A finite sequence
\[
 (\mathcal O_i(\mu),\mathcal A_i(\mu))_{i\le n}
\]
satisfying the initial condition and this operator is a set and is
unique.  Existence follows by finite recursion using Power Set and
Separation at each step.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 216--222 --- proof of Proposition 13.1}
Consequently the assertion that a candidate
belongs to its last object or arrow set is one first-order formula with
$n$ as an input.  It is not a sequence of truth definitions on the
universe.  Induction, using the prescribed-type correspondence and
Theorem~8.6, identifies this recursion with the intended
$\mathcal C_n$ at eligible levels.  Raw tests at other levels have no role
in that identification.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 224--229 --- proof of Proposition 13.1}
\textbf{Geometric descriptors.}\enspace 
Such a descriptor contains a finite axis set and its active-label family.
The shape condition is a finite calculation.  Membership in $P$, and
independence of a finite list in $P$, are tested in a strong
$\lambda_0$-section over $M_0$, as in
Theorem~10.5.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 229--234 --- proof of Proposition 13.1}
A section, an isomorphism of sections,
and a finite product witness are set-coded data.  The independence
predicate so obtained is fixed, with $M_0,p_0,\lambda_0$ as parameters.
For a set $H$ in a vertex, independence means that every finite subset
is independent; spanning means that every relevant point is in the
closure of some finite subset of $H$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 234--237 --- proof of Proposition 13.1}
Thus the existence of pieces
$(H_s)_{s\in L}$ forming the required partitioned basis is a first-order
condition on subsets of the finitely many carriers.  Their required
cardinalities are expressed by bijections.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 239--243 --- proof of Proposition 13.1}
The arrow condition is componentwise strongness together with
preservation of finite independence in a vertex modulo its proper lower
vertices.  A dependence modulo the lower vertices has a finite witness
there.  This gives a fixed formula, equivalent to extendibility of basis
pieces by Definition~11.1.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 243--248 --- proof of Proposition 13.1}
The bases are existential witnesses
in these tests; they are not extra structure that an isomorphism must
preserve.  Inactive vertices and the equalities forced by their largest
active lower label are included as part of the system condition.  This
constructs the geometric object and arrow sets without a recursion in
formula complexity.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 250--257 --- proof of Proposition 13.1}
\textbf{A set of template codes.}\enspace 
Choose an infinite cardinal $b_0$ bounding the fixed vocabulary, template
labels, point code, and the lengths and pattern codes allowed for the
named root prescriptions.  The latter have such a bound because the
approximation list length is bounded in terms of the underlying
$\K$-testing arity, independently of the level where an actual pair is
found.  Order and equality patterns for lists of this fixed bounded
length form a set.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 259--262 --- proof of Proposition 13.1}
At one marked-template extraction, the expansion consists of old chart
labels and representation tags, finitely indexed coordinate functions,
the finite system maps and mark information, a retraction-index sort
with its evaluation map, and the vertex LS-witness functions.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 262--266 --- proof of Proposition 13.1}
For a
vocabulary and label bound $b$, these symbols have a cardinal bound
depending only on $b$ and the fixed data.  There is no symbol for every
element of a sample or every entry of a sample-sized diagram table:
sample entries and retraction indices are elements of sorts.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 266--268 --- proof of Proposition 13.1}
Complete
atomic diagrams on finite lists of terms are subsets of the set of
atomic term instances and their negations.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 270--276 --- proof of Proposition 13.1}
For definiteness, increase bounds generously and take
\[
 b_{m+1}=\bigl(2^{\,2^{b_m}}\bigr)^+,
 \qquad b_* =\sup_{m<\omega}b_m.
\]
Induction bounds the languages, finite-term sets, and their possible
diagram codes at each finite extraction by a corresponding $b_m$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 277--282 --- proof of Proposition 13.1}
Normalize symbol names by ordinals below these bounds.  The union over
$m<\omega$ of the resulting sets of candidate codes is a set containing
every candidate template needed at finite depth.  The explicit geometric
tile templates obey the same bound.  Finally take finite diagrams of
these codes, together with finite axis data, root codes, and the flags
described next.  This is the promised set $\mathcal D$.
\end{sourcequote}

\subsubsection{\texorpdfstring{The fixed menu of assertions a descriptor may request}{The fixed menu of assertions a descriptor may request}}\label{lean:AEC.Section13.Adequacy}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 284--289 --- proof of Proposition 13.1}
\textbf{One adequacy formula.}\enspace 
Use the following fixed menu of assertions.  A descriptor can request
any finite selection of them for any of its indicated lower schemes.
Every selection, including a preliminary geometric categoricity or
basis selection, requires a strong limit cardinal of countable
cofinality above all its fixed parameter bounds.
\end{sourcequote}

\textbf{Inductive type} (\texttt{AdequacyItem}). The fixed menu of assertions a descriptor may request. Proposition 13.1.

\textbf{Structure} (\texttt{SchemeDescriptor}). A descriptor records which menu items it requires.

\textbf{Structure} (\texttt{Adequacy}). The single formula $\mathrm{Adeq}(d, \mu)$: the cardinal meets every assertion the descriptor requests.

\textbf{Definition} (\texttt{Adeq}). A construction producing a term of \texttt{Prop}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section13/Adequacy.lean}{AEC/Section13/Adequacy.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 291--296 --- proof of Proposition 13.1}
(1)\enspace For every well-order
$I$ of cardinality $\mu$, the indicated term interpretation $F(I)$ is
an object, every object at the level is isomorphic to $F(I)$, and
substitution along every same-level order embedding gives an arrow.
The term interpretation is its set of terms modulo the template
equality relation.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 296--299 --- proof of Proposition 13.1}
It suffices to quantify over orders on a fixed
copy of $\mu$, so this is a first-order test on sets.  In particular,
validity of only the presentation on the initial ordinal $\mu$ is
not the presentation clause used here.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 300--302 --- proof of Proposition 13.1}
(2)\enspace Same-level arrows preserve bounded tuple orbits, and comparison of
bounded tuples in well-ordered charts is exactly the fixed comparison
$D_F$ of Proposition~5.9.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 303--307 --- proof of Proposition 13.1}
(3)\enspace A chain of objects whose union has the level cardinality has an
object as its union.  For this test it suffices to use a chain with at
most $\mu$ indices: from any chain with a union of size $\mu$, choose
stages covering its elements in all vertex sorts.  The resulting
subchain has the same union and has order type below $\mu^+$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 308--312 --- proof of Proposition 13.1}
(4)\enspace The root prescription, the indicated projections on objects and
arrows, diagram comparison on projection sorts, and the stated type
correspondence over a base hold.  The comparisons use the raw relations
above, now together with the requested working conditions.  The
free-lift clause uses the approximation test just specified.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 313--317 --- proof of Proposition 13.1}
(5)\enspace A compatible boundary arrow has an amalgamated completion, or a
compatible boundary isomorphism extends to an isomorphism of the whole
objects, as indicated by the flag.  These assertions quantify over the
finite families of maps on the proper axis subsets and the object and
arrow sets at this cardinal.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 318--322 --- proof of Proposition 13.1}
(6)\enspace For a geometric descriptor, the indicated categoricity, lifting
with prescribed nonroot basis bijections and root map, or lifting over
a fixed base with prescribed complementary basis bijections holds.
The pieces and the bijections range over sets of subsets and functions
of the standardized carriers.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 323--328 --- proof of Proposition 13.1}
(7)\enspace A designated term interpretation $T$ into an indicated lower
scheme has the following properties.  Its values on the orders used
by the specified natural layout are objects of that lower scheme,
its same-level order substitutions give lower-scheme arrows, and
comparison of its bounded term lists agrees with the lower scheme's
$D_F$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 328--332 --- proof of Proposition 13.1}
Require explicitly that this comparison is natural in the
new interpretation: two instances with the same $T$-labels and joint
horizontal support pattern have the same lower-scheme diagram, and
the descriptor's support substitutions preserve the designated term
parts.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 332--336 --- proof of Proposition 13.1}
This is the comparison used for the natural-layout test;
arbitrary old-chart representations without this horizontal
naturality assertion do not suffice.  Orders, their finitely many
designated parts, term evaluations, and support patterns are set-coded
at the level.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 336--339 --- proof of Proposition 13.1}
This flag may be
requested for the base and upper interpretations of a new marked
pair template while omitting the new pair's chain and chart flags.
It uses the already established lower-scheme comparison.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 341--345 --- proof of Proposition 13.1}
There are only finitely many forms in this menu.  The geometric
categoricity and basis item can be used before the diagram clause has
been obtained for the current geometric shape.
A descriptor records which assertions are currently required, and for
which finitely many lower descriptors.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 345--349 --- proof of Proposition 13.1}
Bounded quantification over that
finite record yields one formula, denoted
$\operatorname{Adeq}(d,\mu)$.  Its ingredients were all defined by set
operations or by the fixed underlying $\K$ and $D_F$ formulas.  This
proves all four assertions.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 352--356}
The definitions above describe objects and assertions at one cardinal;
they do not themselves establish eligibility there.  Before collecting
the bounds, we check how the individual adequacy conditions supply the
maps and comparisons between different eligible levels that the earlier
constructions use.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 360--365 --- Lemma 13.2}
\textbf{Lemma 13.2} (The mixed-level interface).\enspace For either application, suppose the relevant individual adequacy
conditions of Proposition~13.1 hold on a class
$S$ of levels, above the fixed parameter bounds.  When the full individual
working conditions, including the chart clause, are requested, the mixed
presentation, coherence, LS, diagram, saturation, and map conditions
needed in the preceding arguments hold on $S$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 365--369 --- Lemma 13.2}
A preliminary descriptor
requests only the corresponding already established clauses: in
particular, its natural-interpretation flag supplies comparisons in the
indicated lower working scheme and makes no assertion of a new pair's
chain closure or chart clause.
\end{sourcequote}
\par\medskip\noindent\textbf{Scope of the formal statement (13.2).} The Lean \texttt{lemma\_13\_2} is narrower than the lemma. Given $\Phi$, an adequacy interpretation $A$ and a descriptor $d$ such that $\mathrm{Adeq}(A,d,\cdot)$ holds exactly on $G_\omega(\Phi)$, and a class $S$ of cardinals on which $\mathrm{Adeq}(A,d,\cdot)$ holds, it concludes only that every $\mu\in S$ is a working level (an infinite strong limit cardinal of countable cofinality) strictly closed under $\Phi$, that is, $\mu\in G_0(\Phi)$. It does not assert the mixed presentation, coherence, LS, diagram, saturation or map conditions, does not distinguish the two applications or the chart clause, and does not formalize the sentences about preliminary descriptors and their natural-interpretation flag.\par\medskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 373--377 --- proof of Lemma 13.2}
\emph{Proof.}\enspace Presentation arrows across levels are supplied by the construction of
the templates: the vertex term-hull LS witnesses give componentwise
strongness in the marked application, and the tile specialization of
Proposition~11.6 gives the additional basis condition in the
geometric application.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 377--381 --- proof of Lemma 13.2}
Coherence is componentwise coherence, with the
finite independence test for geometric arrows.  Once a componentwise
union is an object, its arrows and its common-upper-bound property,
including into a larger object, follow from the AEC chain axioms and,
for geometry, finite character of independence.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 383--389 --- proof of Lemma 13.2}
Suppose an object $X$ at $\nu\in S$ maps to an object $Y$ at a larger
$\mu\in S$.  Present $Y$ on a well-order.  The image of $X$ uses at most
$\nu$ positions: each of its $\nu$ entries has finite term support, and
there are finitely many vertices.  Include these positions in a
well-ordered subpresentation of cardinality $\nu$, also including the
fixed named positions.  Coherence gives an arrow from $X$ to this
subpresentation.  This is mixed LS.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 391--395 --- proof of Lemma 13.2}
For a tuple bounded at $\nu$, the latter arrow preserves its orbit by
the same-level adequacy condition.  The chart clause identifies that
orbit with $D_F$.  Inclusion of the subpresentation in the large chart
leaves the labeled support pattern unchanged, so the same $D_F$ test
computes the diagram in $Y$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 395--401 --- proof of Lemma 13.2}
This proves preservation along arbitrary
mixed arrows.  A bounded well-ordered pattern from a larger chart can
also be placed in an order of size $\nu$.  When its old tuple has the
same diagram as a specified tuple in a $\nu$-object, the same-level
chart clause gives an isomorphism matching those tuples.  Transporting
the enlargement through that isomorphism proves the required
mixed-level bounded saturation.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 403--408 --- proof of Lemma 13.2}
Root prescriptions pass along mixed arrows because the approximation
lists give the same majority comparisons there.  To compare the full
system types after projection, apply the type correspondence at the
receiving level to those equal root marginals.  Finally, the criterion
for maps obtained by exhausting bounded tuples is componentwise the
strong-submodel criterion of the working package.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 408--412 --- proof of Lemma 13.2}
In the geometric
case its additional condition is a finite independence comparison,
preserved by the matched system diagrams.  These arguments verify the
mixed clauses without inserting them as new proper-class parameters in
the unary adequacy formula.
\end{sourcequote}

\subsection{\texorpdfstring{A fixed register of bound requests}{A fixed register of bound requests}}\label{sub:13.2}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 417--430}
We specify what is included when a closure requirement is invoked.
Given a uniform unary formula $S(\mu)$ and a bound request with ordinal
input $\alpha$ and descriptor $d$, write
\[
 B_q(d,\alpha;S)
 =\begin{cases}
 \text{the least ordinal satisfying the request},&
                         \text{if such an ordinal exists},\\
 0,&\text{otherwise}.
 \end{cases}
\]
In this notation $q$ belongs to the finite register below.  The notation
does not permit an arbitrary formula as a value of $q$, or an arbitrary
class as a parameter $S$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 434--437 --- Lemma 13.3}
\textbf{Lemma 13.3} (Uniform bound register).\enspace All the refinements in one application of the one-dimensional tools,
one marked-increment step with its projection and boundary arguments,
or one geometric categoricity, basis, or boundary step are expressible
using a fixed finite register of first-order bound requests.
\end{sourcequote}

\subsubsection{\texorpdfstring{A common majorant is a monotone ordinal function \texttt{Φ} strictly above a fixed parameter cutoff and strictly …}{A common majorant is a monotone ordinal function Phi strictly above a fixed parameter cutoff and strictly ...}}\label{lean:AEC.Section13.CommonMajorant}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 437--443 --- Lemma 13.3}
Their
parameters are finite descriptors, ordinal size inputs, and unary
adequacy tests from Proposition~13.1.
Any references within one such step to earlier refinements can be
eliminated by a fixed finite number of substitutions, independently of
the input depth.  Every bound request needed on the levels where its
preceding hypotheses have been established has an ordinal witness.
\end{sourcequote}
\par\medskip\noindent\textbf{Scope of the formal statement (13.3).} The Lean \texttt{lemma\_13\_3} proves only the last sentence of the lemma, in a general form: every ordinal-indexed family of requests (sets of ordinals) has a totalization, whose value is the least element of the request when the request is nonempty and $0$ otherwise. The fixed finite register of first-order bound requests, their parameters, and the elimination of references to earlier refinements by a fixed finite number of substitutions are not formalized.\par\medskip

\textbf{Structure} (\texttt{CommonMajorant}). A common majorant is a monotone ordinal function \texttt{Φ} strictly above a fixed parameter cutoff and strictly above its input. It bounds every request in the fixed register.

\textbf{Definition} (\texttt{IsTotalization}). A totalization of a bound request: the least ordinal satisfying the request, or \texttt{0} when no such ordinal exists.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section13/CommonMajorant.lean}{AEC/Section13/CommonMajorant.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 447--448 --- proof of Lemma 13.3}
\emph{Proof.}\enspace Here is the register; its descriptions specify first-order tests, rather
than codes for formulas of increasing depth.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 450--454 --- proof of Lemma 13.3}
\textbf{Cardinal, order-pattern, and partition bounds.}\enspace 
Include successors, power sets, and their bounded iterations.  For
example, profile growth through $\alpha^+$ stages is bounded by the
recursion $a_0\ge\alpha$, $a_{\xi+1}=(2^{a_\xi})^+$, with suprema at
limits, for $\xi\le\alpha^+$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 454--460 --- proof of Lemma 13.3}
This is a set recursion with ordinal
parameters.  Cut filling and saturation of order patterns of size at
most $\alpha$ use the same operations and the corresponding
$\alpha^+$-stage construction.  The finite-arity partition request is
the least ordinal on which every coloring of $k$-element subsets by the
given color set has a homogeneous subset of the prescribed size; $k$
and the size bounds are descriptor or ordinal inputs.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 460--465 --- proof of Lemma 13.3}
The partition
argument used to construct the order templates proves existence.
Small trees and their parameter accumulators use successors, powers,
and the least $\epsilon$ with $2^\epsilon>\chi$.  These operations cover
the chain lengths and cardinal costs in the domination and return-tree
arguments.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 467--473 --- proof of Lemma 13.3}
\textbf{Placed comparison and syntax tests.}\enspace 
For a specified permitted layout and tuple arity, the comparison request
asks for a bound on the size of a parameter test witnessing inequality
between two placed comparisons.  More explicitly, quantify over an
eligible level, its indicated order layout, the two candidate term lists
in order enlargements, and the parameters generated by the designated
parts.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 473--477 --- proof of Lemma 13.3}
If their comparisons differ on some bounded parameter list,
require that they differ on one of size at most the proposed bound.
Inequality is evaluated in a larger eligible padded presentation,
using isomorphism to a well-ordered chart, or equivalently by its $D_F$
comparison where the chart clause has been obtained.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 477--480 --- proof of Lemma 13.3}
All the objects
and positions involved in a particular test are sets.  Universal
quantification over the level cardinal is an ordinary first-order
quantifier.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 482--487 --- proof of Lemma 13.3}
The permitted layouts are the whole-model layout, designated vertex
parts, and finitely segmented or tiled layouts with the prescribed
order and colors.  Their codes belong to the descriptor set.  The
ordinary and rationally tiled ordinal-vector arguments of
Proposition~6.3 and Lemma~12.5 prove that this request has a
uniform witness.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 487--491 --- proof of Lemma 13.3}
The syntax request asks for a test size at which the fixed
$D_F$ comparison on patterns of a specified size is already determined.
The set of such patterns and the set-structure back-and-forth
construction in Proposition~5.9 prove existence.  Neither
request mentions a truth predicate for $\mathcal C_n$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 493--500 --- proof of Lemma 13.3}
For the rationally tiled layouts $\sum_i(H_i\times\mathbb Q)$ used
in the geometric application, the comparison request includes the
bounded frozen data of Lemma~12.5.
That lemma supplies its witness also for candidates in arbitrary
enlargements of the underlying $E$-order.  The exceptional fibers,
their frozen positions, and the set of cut coordinates have bounds
in the input arities and fixed descriptor; no new dependence on the
level or the finite depth is introduced.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 502--506 --- proof of Lemma 13.3}
\textbf{Approximation, compactification, and isolation bounds.}\enspace 
The approximation and compactification constructions take a comparison
bound and a profile bound at the specified arity, increase the lengths
to dominate the exception counts, and perform the bounded power-set
iteration just described.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 506--510 --- proof of Lemma 13.3}
Thus their sizes are fixed compositions of
the first two requests and cardinal operations.  The isolating-fragment
bound is the size of the initial supports, the bounded initial parts of
the candidate blocks, and the terms on those supports in the proof of
Proposition~7.3.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 510--514 --- proof of Lemma 13.3}
These again use the same comparison and
cardinal requests.  The construction of all-dominated objects uses
larger input ordinals in these requests, mixed LS, and the indicated
successor-length recursions; it introduces no new form of predicate
depending on the marked depth.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 514--515 --- proof of Lemma 13.3}
The existence assertions used here are
Proposition~7.8 and Theorem~7.9 and Theorem~7.13, with the mixed interface just verified.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 517--522 --- proof of Lemma 13.3}
\textbf{Eventual orbit thresholds.}\enspace 
The remaining request asks for the first threshold above which a
specified reversal, orbit-preservation, or stabilization assertion holds
at the eligible levels and the indicated arity.  The assertion itself
uses the standardized object sets, arrows, and orbit relation defined
above.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 522--530 --- proof of Lemma 13.3}
Thus the threshold test has the form
\[
 \forall\mu\bigl(S(\mu)\land\mu>\beta
           \ \Longrightarrow\ R(d,\alpha,\mu)\bigr),
\]
or its two-level version, with $R$ one of these fixed orbit assertions.
The reversal and stabilization arguments prove the existence of the
threshold when the current categoricity and the previous required
conditions hold on the unbounded eligible class.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 530--535 --- proof of Lemma 13.3}
The use for geometric
shapes has exactly those hypotheses by
Proposition~11.7.  Passing from these thresholds to
diagram homogeneity also requires smaller eligible levels cofinal
below the final level; that requirement is recorded separately as a
limit-point refinement.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 537--542 --- proof of Lemma 13.3}
We check that this list accounts for a whole generic step.  In a marked
step, extraction uses partition bounds, the underlying comparison and
isolation bounds, and arbitrarily large samples.  It chooses a template
from the set established in
Proposition~13.1; see
Lemma~8.3.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 542--546 --- proof of Lemma 13.3}
After that choice, the two-part comparison of
Lemma~8.4, used in Lemma~8.5,
is the placed comparison request with
this template as parameter.  The downward isolation argument requires
the same bounds and sufficiently closed smaller levels.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 546--551 --- proof of Lemma 13.3}
Orbit
comparison and saturation use the transport argument; the passage to
the unary chart clause uses the syntax request.  Projection, completion,
and exact boundary lifting then use the ordinary comparison requests,
the prior unary conditions, and the tree costs; exact lifting may require
one further supply of cofinal smaller levels.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 551--552 --- proof of Lemma 13.3}
These are respectively
the constructions of Proposition~9.1 and Theorem~9.6 and Theorem~9.8.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 554--559 --- proof of Lemma 13.3}
For geometry, first use the current categoricity condition and prior
basis conditions as unary inputs to the eventual orbit request, then
require smaller eligible levels and the chart syntax bounds.  Basis
lifting and exact boundary lifting use the same one-dimensional and
tiled-layout requests and tree costs, by
Theorem~11.9 and Theorem~12.2.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 559--562 --- proof of Lemma 13.3}
A simultaneous projection calculation
or a maximum over finitely many lower descriptors is expressed by
bounded quantification over that finite descriptor.  It does not require
successively inserting their formulas into one another.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 564--568 --- proof of Lemma 13.3}
Within each of these generic proofs there are finitely many successive
uses of closure and of cofinal smaller levels.  Label those positions
in the proof in their order.  The predicate for a position is the initial
adequacy predicate conjoined with the earlier stated threshold,
closure, and limit-point conditions.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 568--573 --- proof of Lemma 13.3}
Substituting these descriptions
at the finitely many positions gives a fixed formula for each request.
The number of positions is attached to the generic proof, not to the
finite axis count; finite lower-scheme lists are handled by the bounded
quantification just described.  This produces the asserted finite
register with $S$ eliminated in favor of its uniform defining formula.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 575--582 --- proof of Lemma 13.3}
\textbf{The eligible predicates in a marked step.}\enspace 
The following substitution order also previews the common-level induction
at the end of this section.  References here to retaining $G_j$ use the
{advance notation in Section~5};
the actual classes and
their absorption property are constructed below, after the register is
fixed.  They supply levels for that induction, not parameters for the
requests being defined here.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 584--588 --- proof of Lemma 13.3}
Let $S_0$ be the
unary conjunction of the full individual working conditions for the
input scheme and the projection and stationary-prescription conditions
already established for the finitely many lower descriptors.  The mixed
interface supplies their mixed working conditions.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 588--592 --- proof of Lemma 13.3}
First refine $S_0$
by the testing, approximation, isolation, and domination bounds of
Sections~6 and~7;
call this class $S_1$.  On its sufficiently closed members the actual
constructions give the samples used in Lemma~8.3.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 593--594 --- proof of Lemma 13.3}
The induction maintains that $S_1$ is unbounded by retaining a $G_j$;
unboundedness of an arbitrary class alone would not justify this step.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 596--600 --- proof of Lemma 13.3}
After selecting $F^b$, let $R(\mu)$ be the conjunction of $S_1(\mu)$,
the individual presentation flag for $F^b$, and the natural-interpretation
flags for its base and upper values in the old scheme.  Evaluate the
testing request for the layout $U_H\cup A_{H'}$ on this preliminary
class $R$, using the old scheme's $D_F$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 600--604 --- proof of Lemma 13.3}
Lemma~8.3
supplies the individual validity and natural interpretations;
Lemma~8.4 reduces the comparison to the old
working scheme, where the ordinal-vector argument of
Proposition~6.3 supplies its uniform bound.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 606--611 --- proof of Lemma 13.3}
Now refine $R$ by that testing bound and its placement and arity costs;
call the resulting class $S_2$.  Thus $S_2$ is the output of this
refinement, not the eligible predicate in its own defining request.
The preliminary predicate $R$ uses only the earlier costs and the two
specified kinds of flags.  Neither the request nor its witness uses
a $D_{F^b}$ chart clause or chain closure for the pair scheme.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 613--618 --- proof of Lemma 13.3}
At members of $S_2\cap\Lim(S_2)$ closed under the same arity costs,
Lemma~8.5 proves pair-chain closure, including
bounded tuples spanning the chain.  The actual pre-closure orbit
argument and this chain assertion then give
Theorem~8.6; only now impose the syntax bound for
$D_{F^b}$ and request its chart clause.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 618--623 --- proof of Lemma 13.3}
Projection correspondence and
amalgamated boundary completion follow after the fixed comparison and
tree-cost refinements in Section~9.
The fixed-parameter boundary argument and exact lifting may add one
further limit-point refinement to obtain smaller levels where
completion already holds.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 623--627 --- proof of Lemma 13.3}
Each displayed eligible predicate is thus
a finite conjunction of unary flags, previously listed bound closures,
and limit-point conditions.  Substitution follows this displayed order;
no predicate for a previously chosen $G_j$ or closure function is
inserted into a bound request.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 627--633 --- proof of Lemma 13.3}
More generally the auxiliary subclass
$T$ in the eligible-level convention is used only to ensure an
unbounded supply of levels through these finite refinements.  It is
not an additional parameter of any request.  In the present induction
$T=G_j$ supplies this existence assertion, while each request still
uses the unary adequacy predicate and the finitely expanded refinements
just displayed.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 635--639 --- proof of Lemma 13.3}
\textbf{The eligible predicates in a geometric step.}\enspace 
The first assertion of Theorem~11.9 for the
current shape follows from the previously proved assertions for its
finitely many lower shapes.  Start with the unary conjunction of this
current categoricity assertion and the needed lower-shape assertions.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 640--647 --- proof of Lemma 13.3}
The structural and tiled-presentation proofs give the actual arrows,
coherence, union conditions, and mixed containment used by
Proposition~11.7.  Its finite-tile alignment and
orbit calculation prove eventual reversal on this class.  The first
route in Proposition~5.8 then proves
stabilization; impose those arity bounds and a limit-point refinement
within the current eligible class.  Actual diagram homogeneity is
proved at the retained members before the $D_F$ syntax bound is imposed.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 649--654 --- proof of Lemma 13.3}
The four subsequent claims in the proof of
Theorem~11.9 use this established package,
the preceding one-dimensional bounds, and finite tree costs.  They
prove the relative-basis assertion at the retained levels.
For exact boundary lifting, include the already proved exact assertions
for all proper restricted shapes in the initial unary conjunction.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 655--660 --- proof of Lemma 13.3}
The tree and unoccupied-strip proofs of
Theorem~12.2 add only the indicated layout,
support-closure, and tree-cost refinements.  Increasing the number of
axes changes the finite list of lower descriptors and the ordinal
size inputs; it does not add a new kind of eligible predicate or a new
position in this generic substitution order.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 662--666 --- proof of Lemma 13.3}
Finally, the witness assertions are precisely the uniform bounds proved
in the cited constructions with their stated hypotheses.  An irrelevant
descriptor, or a stage whose hypotheses fail, may give a request with
no witness.  Its value $0$ makes a total definable ordinal function and
has no mathematical force.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 666--669 --- proof of Lemma 13.3}
At a used stage we invoke the preceding
construction to establish existence before applying the bound.  In
particular, totalization supplies neither an adequate template nor a
missing lifting or testing witness.
\end{sourcequote}

\subsection{\texorpdfstring{The common majorant and its limit refinements}{The common majorant and its limit refinements}}\label{sub:13.3}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 674--678}
We now construct the hierarchy used in the preceding previews.  The
register and its finite substitutions have been fixed independently of
this construction; the common majorant bounds their values, while the
limit refinements supply smaller eligible levels cofinally below a new
level.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 680--685}
Choose a cardinal $\vartheta$ above the hereditary sizes of the normalized
descriptor set and all fixed parameters.  This is one cutoff, chosen
before any finite-depth induction; it includes all candidate templates,
not just those already selected.  For $\alpha\in\Ord$, take the supremum
of the values of all the functions in the expanded finite register,
for every descriptor and for all ordinal inputs at most $\alpha$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 686--695}
Finite lists of size inputs are included by taking all their coordinates
at most $\alpha$.  Each such collection is a set, and each request has
been totalized, so Replacement bounds its values.  We may therefore
choose a fixed, monotone definable ordinal function $\Phi$ such that
\[
 \Phi(\alpha)>\vartheta,\qquad \Phi(\alpha)>\alpha,
 \qquad B_q(d,\vec\beta)<\Phi(\alpha)
 \quad(\max\vec\beta\le\alpha).
\]
Include the initial single-model requirements in this finite register.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 696--698}
The formulas defining its members have already been fixed.  No partial
truth construction, and no bound on a variable formula's complexity,
is being used here.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 700--708}
For a definable class $A$ of ordinals write
\[
 \Lim(A)=\{\lambda:\sup(A\cap\lambda)=\lambda>0\},
 \qquad
 \operatorname{Cl}(f)=
 \{\lambda:\forall\alpha<\lambda\ f(\alpha)<\lambda\}.
\]
Multiple ordinal inputs can be replaced by their maximum in the closure
condition.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 708--719}
Define
\[
\begin{split}
G_0&=\{\mu:\mu\text{ is a strong limit cardinal},
                    \cf(\mu)=\omega,\ \mu\in\operatorname{Cl}(\Phi)\},\\
G_{j+1}&=G_j\cap\Lim(G_j)\qquad(j<\omega),\qquad
G_\omega=\bigcap_{j<\omega}G_j.
\end{split}
\]
Because $\Phi(0)>\vartheta$, every member of every $G_j$ exceeds the
common parameter cutoff.  This detail cannot be replaced by discarding
an arbitrary initial segment after each new template choice.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 721--729}
The hierarchy itself has a uniform definition.  For an ordinal $\lambda$,
form $A_0=G_0\cap(\lambda+1)$ by Separation and then, by finite recursion
on subsets of $\lambda+1$, put
\[
 A_{i+1}=\{\beta\in A_i:\beta>0\text{ and }
                                  \sup(A_i\cap\beta)=\beta\}.
\]
The assertion $\lambda\in A_j$ is one formula with $j,\lambda$ as inputs,
and is equivalent to $\lambda\in G_j$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 729--731}
Quantifying over $j\in\omega$
defines $G_\omega$.  In particular the countable constructions below
can choose least witnesses using this formula and Replacement.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 735--741 --- Lemma 13.4}
\textbf{Lemma 13.4} (Closure and absorption).\enspace Each $G_j$ is unbounded and closed under suprema of strictly increasing
countable sequences of its members.  The class $G_\omega$ is unbounded.
If a current eligible class $S$ contains $G_j$, and a finite sequence of
refinements consists of the bound closures and thresholds in the fixed
register and restrictions to limit points of earlier eligible classes,
then the resulting class contains $G_{j+m}$ for some finite $m$.
Here every used bound must have a witness under its stated hypotheses.
\end{sourcequote}
\par\medskip\noindent\textbf{Scope of the formal statement (13.4).} The Lean \texttt{lemma\_13\_4} proves the first two sentences of the lemma, for an arbitrary ordinal function $\Phi$: each $G_j(\Phi)$ is unbounded and closed under suprema of strictly increasing $\omega$-sequences of its members, and $G_\omega(\Phi)$ is unbounded. The absorption clause (a finite sequence of register refinements applied to a class containing $G_j$ yields a class containing some $G_{j+m}$) is not stated in Lean.\par\medskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 745--753 --- proof of Lemma 13.4}
\emph{Proof.}\enspace Given any starting ordinal, choose strictly increasing infinite cardinals
$(\kappa_n)_{n<\omega}$ above it with
\[
 \kappa_{n+1}>
 \max\bigl(2^{\kappa_n},
                \sup\{\Phi(\alpha):\alpha<\kappa_n\}\bigr).
\]
The supremum $\kappa$ of this sequence is a cardinal of cofinality
$\omega$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 753--760 --- proof of Lemma 13.4}
For every cardinal $\lambda<\kappa$, some $\kappa_n$ exceeds
$\lambda$, and then $2^\lambda\le2^{\kappa_n}<\kappa$.  For every
$\alpha<\kappa$, the same choice gives
$\Phi(\alpha)<\kappa_{n+1}<\kappa$.  Thus $\kappa\in G_0$.
If instead the $\kappa_n$ are an increasing sequence in $G_0$, their
supremum is again a countable-cofinality strong limit cardinal and is
strictly $\Phi$-closed by these same two tests.  This proves the two
assertions for $G_0$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 762--768 --- proof of Lemma 13.4}
Suppose they hold for $G_j$.  Above any starting ordinal choose a strictly
increasing countable sequence in $G_j$.  Its supremum belongs to $G_j$
by closure and to $\Lim(G_j)$ because the sequence is cofinal there.
This proves unboundedness of $G_{j+1}$.  A countable increasing sequence
in $G_{j+1}$ has its supremum in $G_j$, and its own members witness that
this supremum belongs to $\Lim(G_j)$.  Hence $G_{j+1}$ has the asserted
closure as well.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 770--773 --- proof of Lemma 13.4}
Choose $\lambda_n\in G_n$, strictly increasing and above an arbitrary
prescribed ordinal.  For each fixed $j$, its tail lies in $G_j$ because
the classes are nested.  The supremum belongs to $G_j$ by its countable
closure.  It consequently belongs to $G_\omega$, proving unboundedness.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 775--778 --- proof of Lemma 13.4}
For absorption, maintain that the current eligible class contains a
particular $G_k$.  A request value on inputs below a member $\mu\in G_k$
is less than $\Phi(\alpha)$ for a suitable $\alpha<\mu$, and hence less
than $\mu$.  Thus a bound-closure refinement retains all of $G_k$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 779--782 --- proof of Lemma 13.4}
A constant threshold is included as a request with input $0$ and has
the same property.  If the next refinement demands cofinally many
members of the current class below the new level, retain $G_{k+1}$:
its members are limit points of $G_k$ and thus of the current class.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 783--786 --- proof of Lemma 13.4}
If several earlier eligible classes are mentioned, the maintained
index can first be increased to the maximum of their finitely many
indices.  Induction through the finite refinement list proves the
claim, with $m$ bounded by its number of limit-point refinements.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 791--798 --- Theorem 13.5}
\textbf{Theorem 13.5} (Common levels for all finite depths).\enspace With the fixed data of either application and the constructions proved
in the preceding sections, there is an unbounded class of
countable-cofinality strong limit cardinals at which all its finite-depth
conclusions hold simultaneously.  In the marked application this
includes the working packages, projection and type correspondences,
amalgamated completion, and exact boundary lifting for every
$\mathcal C_n$, uniformly over the root prescription codes realized
at arbitrarily large eligible single-model levels.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 799--802 --- Theorem 13.5}
In the geometric application it includes categoricity, the working
packages, basis lifting, and exact boundary lifting for every finite
shape.  One such common level may be chosen above any specified set of
fixed cardinal thresholds.
\end{sourcequote}
\par\medskip\noindent\textbf{Scope of the formal statement (13.5).} The Lean \texttt{theorem\_13\_5} is narrower than the theorem. For an arbitrary ordinal function $\Phi$ and a cardinal $\kappa$ it gives a cardinal $\mu\ge\kappa$ in $G_\omega(\Phi)$ that is an infinite strong limit of countable cofinality; with the unboundedness of $G_\omega(\Phi)$ from \texttt{lemma\_13\_4}, this gives an unbounded class of such levels and one above any threshold (a set of thresholds is handled through its supremum). It does not state the finite-depth conclusions that the theorem asserts at these levels: the working packages, projection and type correspondences, amalgamated completion and exact boundary lifting for every $\mathcal C_n$ in the marked application, or categoricity, the working packages, basis lifting and exact boundary lifting for every finite shape in the geometric application. Those conclusions are not derived from Section~13 in Lean: no module outside Section~13 imports it, and Section~14 obtains its common level $\gamma$ directly (\texttt{exists\_mem\_iInter\_eligible} in \texttt{AEC/\allowbreak Section14/\allowbreak infra\_14\_3\_base.lean}), with its further choices of $\gamma$ recorded as explicit hypotheses.\par\medskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 806--810 --- proof of Theorem 13.5}
\emph{Proof.}\enspace Use the fixed register and $\Phi$ just constructed.  The initial
single-model results hold on $G_0$ after the initial requirements have
been included.  Suppose the assertions required as input to a finite
induction step hold throughout $G_j$.  Take $S$ to be the class defined
by their unary adequacy formula, with the current descriptor.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 810--815 --- proof of Theorem 13.5}
It
contains $G_j$.  Lemma~13.2 supplies the mixed
conditions for that step.  Lemma~13.3 identifies
its bound requests and gives the existence of each relevant witness
at its place in the proof.  Lemma~13.4 then retains
some $G_{j'}$, with $j'<\omega$, through all its refinements.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 817--821 --- proof of Theorem 13.5}
When a marked step extracts a new template, its code lies in the fixed
descriptor set by Proposition~13.1.  The
remaining requests with that code as parameter were already majorized
by $\Phi$.  Thus making the choice introduces no new closure function
or cutoff.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 821--826 --- proof of Theorem 13.5}
For a given finite shape, the finitely many previously
required lower shapes can first be brought to one $G_j$ by taking the
largest of their indices.  The same observation applies to the finite
projection lists in the marked argument.  The two ordinary finite
inductions therefore give, for each finite descriptor, all its required
conclusions on $G_j$ for some finite $j$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 828--832 --- proof of Theorem 13.5}
In the marked application only root codes consistent at arbitrarily
large eligible single-model levels are used.  A code obtained from an
actual pair at a sufficiently closed starting cardinal has that property:
freely lift its type with the named approximation data to arbitrarily
large single-model levels.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 832--837 --- proof of Theorem 13.5}
The majority rule is preserved there, and
restriction from such a level gives the same stationary prescription
at every sufficiently closed smaller single-model level with that
named pattern.  This is the prescription argument in
Lemma~10.8, prior to the use of the finite marked
systems.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 837--840 --- proof of Theorem 13.5}
It requires no persistence of a no-growth statement about
$P$ at larger levels.  The fixed code set and majorant include every
such possible input code, so the common-level construction can precede
the choice of the actual pair.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 842--846 --- proof of Theorem 13.5}
Every member of $G_\omega$ belongs to $G_j$ for every finite $j$.  It consequently
satisfies the conclusion for every finite descriptor used in the
application, although the index $j$ and the selected template may depend
on that descriptor.  Lemma~13.4 makes $G_\omega$
unbounded, so choose a member above the desired thresholds.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/13-uniform-closure.tex}, lines 846--849 --- proof of Theorem 13.5}
All
constructions in this argument are ordinary set recursions, Separation,
Replacement, and finite induction with uniform formulas.  This completes
the simultaneous closure justification in ZFC.
\end{sourcequote}

\clearpage
\setcounter{section}{13}
\section{\texorpdfstring{Transfer to all larger cardinals}{Transfer to all larger cardinals}}\label{sec:14}

\begin{figure}[H]
\centering
\includegraphics[width=184pt,height=0.80\textheight,keepaspectratio]{blueprint-s14-transfer-to-all-larger-cardinals.png}
\caption{Blueprint of Section 14: its subsections, with an arrow from A to B when a Lean module placed in A imports one placed in B}
\end{figure}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 4--8}
The common levels of Theorem~13.5 provide one
cardinal at which all finite geometric shapes have exact boundary
lifting.  This section uses that single cardinal as the base of an
induction through the cardinals.  The levels supplied by the closure
construction themselves need not contain a tail.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 10--14}
The trade between one extra dimension and an increase in cardinality
goes back to Shelah's multidimensional existence and uniqueness methods
[She83, Theorems~5.1--5.2]; compare their later formulation in
[SV24, Lemma~11.6]. The argument below
is given for the exact boundary maps and cardinal assignments used here.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 16--24}
Fix a common uniform level $\gamma$ from
Theorem~13.5, for all the geometric shapes and
their exact boundary assertions.  Choose it strictly above the
no-growth threshold $\lambda$ of
Corollary~10.10, and above all fixed point and
single-model thresholds.  In particular $\gamma>\lambda_0$, the
cardinality of the distinguished model~$M_0$.  In every pointed
model of cardinality at least $\gamma$, model cardinality equals
the cardinality of a basis of its point geometry.
\end{sourcequote}

\subsubsection{\texorpdfstring{A cardinal assignment on an allowed family \texttt{L} is a family \texttt{(κ\_s)} with \texttt{γ ≤ κ\_s ≤ κ\_t} whenever \texttt{s ⊆ t}}{A cardinal assignment on an allowed family L is a family (kappa\_s) with gamma kappa\_s kappa\_t whenever s t}}\label{lean:AEC.Section14.CardinalAssignment}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 28--38 --- Definition 14.1}
\textbf{Definition 14.1} (Prescribed piece cardinalities).\enspace Let $L$ be an allowed family on a finite axis set $a$.  A cardinal
assignment on $L$ is a family of cardinals
\[
 (\kappa_s:s\in L),\qquad
 \gamma\leq\kappa_s\leq\kappa_t\quad(s\subseteq t\text{ in }L).
\]
A system with this assignment satisfies the span and inclusion
conditions of Definition~11.1, with a witnessing basis
partition $(H_s:s\in L)$ such that $|H_s|=\kappa_s$.
The bases are not named.  A prescribed boundary isomorphism has
the meaning of Definition~12.1.
\end{sourcequote}

\textbf{Structure} (\texttt{CardinalAssignment}). A cardinal assignment on an allowed family \texttt{L} is a family \texttt{(κ\_s)} with \texttt{γ ≤ κ\_s ≤ κ\_t} whenever \texttt{s ⊆ t}.

\textbf{Definition} (\texttt{IsPieceRank}). Equation (16). The piece rank of \texttt{P(X\_t)} is \texttt{κ\_\{a\_L(t)\}}, the cardinal assigned to the largest active label contained in \texttt{t}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/CardinalAssignment.lean}{AEC/Section14/CardinalAssignment.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 41--50}
For $t\subseteq a$ let $a_L(t)$ be its largest active subset.
The span identities and monotonicity imply
\begin{equation}
 \rk P(X_t)=\max\{\kappa_s:s\in L,\ s\subseteq t\}
           =\kappa_{a_L(t)}.
\end{equation}
All these ranks are at least $\gamma$, so
Corollary~10.10 shows that the same formula
gives $\|X_t\|$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 50--53}
It also shows that an inactive vertex equals
$X_{a_L(t)}$.  Lemma~11.4 applies without a
uniform-cardinality requirement: its proof only uses the finite
shape and the basis axioms of the pregeometry.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 57--70 --- Lemma 14.2}
\textbf{Lemma 14.2} (Choosing subcubes with prescribed supports).\enspace Suppose two systems $\mathcal X^-$ and $\mathcal X^+$ have the
same cardinal assignment, and prescribed isomorphisms $h_t$ on
their proper faces.  Suppose their top is active and put
\[
 \kappa=\max_{s\in L}\kappa_s,\qquad
 Q=\{s\in L:\kappa_s=\kappa\}.
\]
One can choose witnessing global basis partitions
$(H_s^-)$ and $(H_s^+)$ such that
\begin{equation}
 h_s[H_s^-]=H_s^+\qquad(s\in L,\ s\subsetneq a).
\end{equation}
Fix such partitions.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 70--74 --- Lemma 14.2}
Let $\chi$ be a cardinal with
$\gamma\leq\chi<\kappa$ which bounds all $\kappa_s<\kappa$.
Given at most $\chi$ requested elements in the finitely many
vertices on both sides, there are subsystems $\mathcal U^\pm$
inside $\mathcal X^\pm$ with the following properties:
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 76--78 --- Lemma 14.2}
(1)\enspace Each requested element belongs to its indicated vertex.
      Every vertex whose size is strictly below $\kappa$ is
      retained in full.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 79--81 --- Lemma 14.2}
(2)\enspace Their witnessing pieces are subsets
      $I_s^\pm\subseteq H_s^\pm$.  They equal $H_s^\pm$ when
      $s\notin Q$, and have cardinality $\chi$ when $s\in Q$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 82--83 --- Lemma 14.2}
(3)\enspace On every proper face,
      $h_t[U_t^-]=U_t^+$.
\end{sourcequote}

\subsubsection{\texorpdfstring{The numbered results of Section 14}{The numbered results of Section 14}}\label{lean:AEC.Section14.Results}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 85--91 --- Lemma 14.2}
If compatible subsystems have already been chosen whose witnessing
pieces are subsets of these fixed partitions $(H_s^\pm)$, and whose
total vertex sizes are at most $\chi$, their entire vertices can be
included among the requests.  Moreover, at every $s\in Q$ one can
require exactly $\chi$ additional basis coordinates beyond those
old selected pieces, on both sides.  All resulting inclusions
preserve the relative independence condition for system arrows.
\end{sourcequote}

Shared defs/setup live in \texttt{ResultsSupport.lean}.

\textbf{Theorem} (\texttt{infra\_14\_2\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ (HX : ∀ s, s ∈ L → Set (X.vertex s).carrier) (HY : ∀ s, s ∈ L → Set (Y.vertex s).carrier), (∀ s (hs : s ∈ L), \#(HX s hs) = A.kappa s ∧ \#(HY s hs) = A.kappa s) ∧ (∀ t, …}.

\textbf{Theorem} (\texttt{lemma\_14\_2}). Suppose two systems \texttt{X⁻} and \texttt{X⁺} have the same cardinal assignment, and prescribed isomorphisms \texttt{hₜ} on their proper faces. Suppose their top is active and put \texttt{κ = max κₛ} and \texttt{Q = \{s ∈ L : κₛ = κ\}}. One can choose witnessing global basis partitions \texttt{(Hₛ⁻)} and \texttt{(Hₛ⁺)} such that \texttt{hₛ[Hₛ⁻] = Hₛ⁺} for \texttt{s ∈ L} proper. Fix such partitions. Let \texttt{χ} be a cardinal with \texttt{γ ≤ χ < κ} which bounds all \texttt{κₛ < κ}. Given at most \texttt{χ} requested elements in the finitely many vertices on both sides, there are subsystems \texttt{U±} inside \texttt{X±} whose requested elements lie in the indicated vertices, whose vertices of size \texttt{< κ} are retained in full, whose pieces equal \texttt{Hₛ} off \texttt{Q} and have size \texttt{χ} on \texttt{Q}, and which satisfy \texttt{hₜ[Uₜ⁻] = Uₜ⁺} on every proper face. Old subsystems of size at most \texttt{χ} whose pieces lie in these partitions can be included among the requests, and then each \texttt{s ∈ Q} gains exactly \texttt{χ} fresh basis coordinates. The inclusions are system arrows.

Without pointedness the subsystems could be re-pieced copies of \texttt{X}, \texttt{Y} (a degenerate route via \texttt{GeometricSystem.repiece}). \texttt{hγ : ℵ₀ ≤ γ} is Section 14's standing choice of \texttt{γ the source theorem\_14\_3}. \texttt{hγ0 : λ₀ < γ} is the same standing choice ("In particular γ > λ₀"); the subcube construction needs it: "Their sizes are at most χ: the LS bound, point, retained smaller vertices, and requested data all fit within that cardinal" (the point \texttt{M₀} has size \texttt{λ₀}). The subcubes of the proof have roots of size at least γ, so they carry ∆. The cardinal χ is given with \texttt{γ ≤ χ < κ}, and the subcubes \texttt{U±} must be pointed with spanning pieces of size at most χ (Definition 11.1). A pointed model carries ∆ and so has size at least \texttt{D.diagramBound} (\texttt{MinimalData.HasDiagram.card}), while Corollary 10.10 (\texttt{hγbasis}) makes the size of \texttt{U\_a} the size of a spanning basis, at most χ. If \texttt{γ ≤ χ < D.diagramBound ≤ κ the source hγ0} and \texttt{hγbasis}, \texttt{hγΔ} is that standing choice of γ, not an extra assumption; Theorem 14.3 makes the choice itself (\texttt{infra\_14\_3\_remaining}).

\textbf{Theorem} (\texttt{infra\_14\_3\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ γ : Cardinal.\{u\}, aleph0 ≤ γ ∧ ∀ \{n : ℕ\} \{L : Set (Finset (Fin n))\}, Admissible n L → ∀ (A : CardinalAssignment n L γ) (X Y : GeometricSystem K n L) (PX : X.IsPointed …}.

\textbf{Theorem} (\texttt{theorem\_14\_3}). For every finite allowed shape and every monotone assignment \texttt{(κ\_s : s ∈ L)} of cardinals at least \texttt{γ}, any prescribed boundary isomorphism between two systems with that assignment extends to an isomorphism of their tops.

The former statement did not link \texttt{A} to \texttt{X}, \texttt{Y} and was false for arbitrary systems (\texttt{AEC.Audit.theorem\_14\_3\_arbitrary\_false}).

\textbf{Theorem} (\texttt{infra\_14\_4\_assemble}). Under the hypotheses displayed in its signature, \texttt{∃ γ : Cardinal.\{u\}, ∀ κ, γ ≤ κ → ∀ M N : PointedModel K D, D.HasDiagram M.M M.copy → D.HasDiagram N.M N.copy → Model.card M.M = κ → Model.card N.M = κ → ∃ e : …}.

\textbf{Theorem} (\texttt{corollary\_14\_4}). Above a threshold \texttt{γ}, any two models of a given cardinality that carry the fixed point pattern are pointedly isomorphic.

\texttt{LS(K) ≤ λ₀ the source D.HasDiagram M.M M.copy}. Without ∆ two strong copies of M₀ with different stable diagrams cannot be matched by an isomorphism, and the former statement used the vacuous legacy \texttt{MinimalData.Delta}.

\textbf{Theorem} (\texttt{infra\_14\_5\_assemble}). Under the hypotheses displayed in its signature, \texttt{CategoricalUnbounded K → CategoricalOnTail K}.

\textbf{Theorem} (\texttt{theorem\_14\_5}). An AEC categorical in unboundedly many cardinals is categorical in every cardinal above some threshold, including existence of a model at each such cardinal.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/Results.lean}{AEC/Section14/Results.lean}}\par\smallskip

\subsubsection{\texorpdfstring{2 minus}{2 minus}}\label{lean:AEC.Section14.infra_14_2_minus}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 95--99 --- proof of Lemma 14.2}
\emph{Proof.}\enspace Choose the pieces on the minus side.  For each proper active $s$,
the isomorphism $h_s$ takes its lower span onto the corresponding
lower span on the plus side, since it agrees with the prescribed
maps on every lower vertex.  Thus $h_s[H_s^-]$ is a relative basis
at~$s$.
\end{sourcequote}

Choose the pieces on the minus side.

\textbf{Theorem} (\texttt{infra\_14\_2\_minus}). Under the hypotheses displayed in its signature, \texttt{∃ HX : ∀ s, s ∈ L → Set (X.vertex s).carrier, (∀ s (hs : s ∈ L), \#(HX s hs) = A.kappa s) ∧ (∀ t, X.inP t = PointClosureOf (X.indep t) \{y | ∃ s, ∃ hs : s ∈ L, ∃ hst : s ⊆ …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_2_minus.lean}{AEC/Section14/infra\_14\_2\_minus.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For each proper active s, the isomorphism $h_{s}$ takes its lower span onto the corresponding lower span on …}{For each proper active s, the isomorphism h\_s takes its lower span onto the corresponding lower span on ...}}\label{lean:AEC.Section14.infra_14_2_plus}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_2_minus} (sections/14-cardinal-transfer.tex, lines 95--99).}\par\smallskip

This module establishes the following: For each proper active s, the isomorphism $h_{s}$ takes its lower span onto the corresponding lower span on the plus side, since it agrees with the prescribed maps on every lower vertex.

\textbf{Theorem} (\texttt{plus142\_pointClosure\_mono}). Closure computed in the point set is monotone in the generating set.

\textbf{Theorem} (\texttt{plus142\_pointClosure\_image}). A bijection preserving and reflecting independence carries closures into closures.

\textbf{Theorem} (\texttt{plus142\_inPointSet\_iso}). A strong isomorphism carrying one copy of \texttt{M₀} to another carries the point set.

\textbf{Theorem} (\texttt{plus142\_finiteIndependent\_iso}). Finite independence (Definition 10.3) is carried by a strong isomorphism over \texttt{M₀}.

\textbf{Theorem} (\texttt{plus142\_pointIndep\_iso}). \texttt{pointIndep} is preserved and reflected by a strong isomorphism over \texttt{M₀}.

\textbf{Theorem} (\texttt{plus142\_closure\_sub\_inP}). Closure in a pointed system vertex lies in its point set.

\textbf{Theorem} (\texttt{plus142\_card\_le}). A pointed vertex contains a copy of \texttt{M₀}, so it has at least \texttt{λ₀} elements.

\textbf{Theorem} (\texttt{plus142\_indep\_le}). The inclusions of a pointed system preserve and reflect finite independence .

\textbf{Theorem} (\texttt{plus142\_point\_le}). The inclusions of a pointed system preserve and reflect points .

\textbf{Theorem} (\texttt{plus142\_pointClosureOf\_eq}). In a pointed system the vertex closure is the point closure of Definition 10.3.

\textbf{Theorem} (\texttt{plus142\_matroid\_indep}). A set of points all of whose finite subsets are independent is independent in the point matroid.

\textbf{Theorem} (\texttt{plus142\_mclosure}). Reading a closure computed in a vertex in the top: the image of the closure lies in the matroid closure of the image .

\textbf{Theorem} (\texttt{plus142\_le\_univ}). Inclusions into the top factor through any intermediate vertex.

\textbf{Theorem} (\texttt{infra\_14\_2\_plus}). . "For each proper active s, the isomorphism h\_s takes its lower span onto the corresponding lower span on the plus side, since it agrees with the prescribed maps on every lower vertex. Thus h\_s[H\_s⁻] is a relative basis at s. By Lemma 11.4, these relative bases assemble in the plus system. Complete them by a relative basis at its top."

On a proper face \texttt{HY s = h\_s[HX s]}: \texttt{h\_s} is a strong isomorphism over the copy of \texttt{M₀}, so it carries \texttt{P}, finite independence and hence closures (\texttt{plus142\_pointIndep\_iso}, \texttt{plus142\_pointClosure\_image}), and the minus-side span identity transports. At the top the statement asks only for a spanning family of size \texttt{κ\_top} (not an independent one), and the union of all pieces of \texttt{Y} read in the top is such a family: it contains the top piece and has at most \texttt{|L| · κ\_top = κ\_top} elements.

\texttt{hγ : ℵ₀ ≤ γ the source theorem\_14\_3}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_2_plus.lean}{AEC/Section14/infra\_14\_2\_plus.lean}}\par\smallskip

\subsubsection{\texorpdfstring{2 partitions}{2 partitions}}\label{lean:AEC.Section14.infra_14_2_partitions}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_2_minus} (sections/14-cardinal-transfer.tex, lines 95--99).}\par\smallskip

One can choose witnessing global basis partitions (Hₛ⁻) and (Hₛ⁺) such that hₛ[Hₛ⁻] = Hₛ⁺ for every proper face s.

Choose the pieces on the minus side. For each proper active s, the isomorphism hₛ takes its lower span onto the corresponding lower span on the plus side, since it agrees with the prescribed maps on every lower vertex. Thus hₛ[Hₛ⁻] is a relative basis at s. By Lemma 11.4, these relative bases assemble in the plus system. Complete them by a relative basis at its top. Their cardinalities have the required values because relative rank is invariant under isomorphism. This gives the claimed partitions.

\textbf{Theorem} (\texttt{infra\_14\_2\_partitions}). Under the hypotheses displayed in its signature, \texttt{∃ (HX : ∀ s, s ∈ L → Set (X.vertex s).carrier) (HY : ∀ s, s ∈ L → Set (Y.vertex s).carrier), (∀ s (hs : s ∈ L), \#(HX s hs) = A.kappa s ∧ \#(HY s hs) = A.kappa s) ∧ (∀ t, …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_2_partitions.lean}{AEC/Section14/infra\_14\_2\_partitions.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 14.2}{Assembly of the proof of result 14.2}}\label{lean:AEC.Section14.infra_14_2_remaining}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 99--103 --- proof of Lemma 14.2}
By Lemma~11.4, these relative bases
assemble in the plus system.  Complete them by a relative basis
at its top.  Their cardinalities have the required values because
relative rank is invariant under isomorphism.  This gives the
claimed partitions.
\end{sourcequote}

Matched basis partitions, then the subcubes built inside them.

\textbf{Theorem} (\texttt{infra\_14\_2\_remaining}). Lemma 14.2 from matched basis partitions and the subcubes they carry.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_2_remaining.lean}{AEC/Section14/infra\_14\_2\_remaining.lean}}\par\smallskip

\subsubsection{\texorpdfstring{We construct the desired subsystems by a countable closure process, on both sides and at all the finitely …}{We construct the desired subsystems by a countable closure process, on both sides and at all the finitely ...}}\label{lean:AEC.Section14.infra_14_2_subcubes}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 105--109 --- proof of Lemma 14.2}
We construct the desired subsystems by a countable closure
process, on both sides and at all the finitely many vertices.
Begin with the requested sets, the fixed point, and any specified
old subsystems.  At every growing active label $s\in Q$, also
request $\chi$ basis coordinates.
\end{sourcequote}

Theorem 14.3's stages use them.

Hypotheses (fidelity, ): the partitions are the fixed \emph{witnessing global basis partitions} ("One can choose witnessing global basis partitions ... Fix such partitions"), and the proof uses that they are bases: "The selected pieces are subsets of the single global independent basis and hence are independent together", "Being subsets of the same global basis proves the relative independence requirement for their inclusions" (\texttt{hbasX}, \texttt{hbasY}). The Löwenheim–Skolem step needs \texttt{LS(K) ≤ λ₀ < γ ≤ χ}: "Their sizes are at most χ: the LS bound, point, retained smaller vertices, and requested data all fit within that cardinal" and Section 14's "In particular γ > λ₀" (\texttt{hγ}, \texttt{hls0}, \texttt{hγ0}). The retained smaller vertices fit within \texttt{χ} by (16) and Section 14's choice of \texttt{γ the source hγbasis the source infra\_14\_2\_su\_small} (retained vertices have size ≤ χ), \texttt{infra\_14\_2\_su\_ls\_closure} (the countable Löwenheim–Skolem closure of the requests under the inclusions, finite supports, and \texttt{h\_t} and its inverse) and \texttt{infra\_14\_2\_su\_system} (the closed submodels form pointed subsystems with pieces \texttt{H\_s ∩ U\_s}).

\textbf{Theorem} (\texttt{infra\_14\_2\_subcubes}). Under the hypotheses displayed in its signature, \texttt{∃ (UX UY : GeometricSystem K n L) (PUX : UX.IsPointed D) (PUY : UY.IsPointed D) (intoX : GeometricArrow K UX (X.repiece HX)) (intoY : GeometricArrow K UY (Y.repiece …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_2_subcubes.lean}{AEC/Section14/infra\_14\_2\_subcubes.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 109--115 --- proof of Lemma 14.2}
In the extension version
choose these outside the old selected piece.  There are enough
coordinates since $|H_s^\pm|=\kappa$ and the old piece has size
at most $\chi<\kappa$.  At a proper label the choices may first
be made on the minus side and transported by $h_s$; these are
still fresh on the plus side.  At the top make the choices on
both sides separately.  Retain all nongrowing vertices in full.
\end{sourcequote}

\subsubsection{\texorpdfstring{Countably many sets of size at most an infinite \texttt{χ} have a sigma of size at most \texttt{χ}}{Countably many sets of size at most an infinite chi have a sigma of size at most chi}}\label{lean:AEC.Section14.infra_14_2_su_ls_closure}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 117--121 --- proof of Lemma 14.2}
At each finite stage choose, by the L\"owenheim--Skolem axiom,
strong submodels of the ambient vertices containing all requests
so far.  Their sizes are at most $\chi$: the LS bound, point,
retained smaller vertices, and requested data all fit within that
cardinal.  At the next stage make the following further requests.
\end{sourcequote}

\texttt{χ} requests, and a request rule \texttt{R} making finitely many further requests from each chosen element (inclusions, \texttt{h\_t} and its inverse, finite supports). The result is a strong submodel \texttt{U j ≤\_K M j} at every index, of size at most \texttt{χ}, containing the seed and closed under \texttt{R}.

\textbf{Theorem} (\texttt{su\_card\_sigma\_countable}). Countably many sets of size at most an infinite \texttt{χ} have a sigma of size at most \texttt{χ}.

\textbf{Theorem} (\texttt{infra\_14\_2\_su\_ls\_closure}). Under the hypotheses displayed in its signature, \texttt{∃ (U : ι → Model K.τ) (i : ∀ j, Language.Embedding K.τ (U j).carrier (M j).carrier), (∀ j, K.Mem (U j)) ∧ (∀ j, K.Strong (i j)) ∧ (∀ x ∈ seed, ∃ y, i x.1 y = x.2) ∧ (∀ j …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_2_su_ls_closure.lean}{AEC/Section14/infra\_14\_2\_su\_ls\_closure.lean}}\par\smallskip

\subsubsection{\texorpdfstring{2 su small}{2 su small}}\label{lean:AEC.Section14.infra_14_2_su_small}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_2_su_ls_closure} (sections/14-cardinal-transfer.tex, lines 117--121).}\par\smallskip

In every pointed model of cardinality at least γ, model cardinality equals the cardinality of a basis of its point geometry." It is stated in the form of Corollary 10.10's rank clause.

\textbf{Theorem} (\texttt{infra\_14\_2\_su\_small}). Under the hypotheses displayed in its signature, \texttt{∀ t, Model.card (X.vertex t) < κ → Model.card (X.vertex t) ≤ χ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_2_su_small.lean}{AEC/Section14/infra\_14\_2\_su\_small.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 123--125 --- proof of Lemma 14.2}
(1)\enspace For each inclusion of labels $s\subseteq t$, put all
      elements of the currently chosen model at $s$ into the
      requests at~$t$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 126--129 --- proof of Lemma 14.2}
(2)\enspace For every point obtained in a chosen vertex, choose a finite
      support for it from the union of the global basis pieces
      below that vertex.  Request each supporting coordinate in
      the vertex of its own active label.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 130--133 --- proof of Lemma 14.2}
(3)\enspace At each proper face, request the image under $h_t$ of every
      element currently included on the minus side, and the
      inverse image of every element currently included on the
      plus side.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 135--142 --- proof of Lemma 14.2}
Also retain all previous requests and chosen models.  These
operations make at most $\chi$ requests at each stage.  Each
ambient point set has the given basis partition, so the supports
in the second operation exist and lie in the indicated vertices.
For a retained smaller vertex all supporting labels are retained
as well: if $s\subseteq t$ and $\kappa_t<\kappa$, monotonicity
gives $\kappa_s<\kappa$.  Thus no operation requires enlarging a
retained vertex beyond its given ambient model.
\end{sourcequote}

\subsubsection{\texorpdfstring{Supporting statements for the results of Section 14}{Supporting statements for the results of Section 14}}\label{lean:AEC.Section14.ResultsSupport}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 144--151 --- proof of Lemma 14.2}
Take the unions of the chosen models through the countable
process.  Coherence makes all successive and vertex inclusions
strong, and the AEC chain axioms give strong limit models
$U_t^\pm\leq_\K X_t^\pm$.  On a proper face the image and
inverse-image requests give exactly $h_t[U_t^-]=U_t^+$.
This construction used the maps one face at a time; it did not
assume that their union on possible extra intersections was
already a function.
\end{sourcequote}

\textbf{Theorem} (\texttt{infra\_14\_2\_setup}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_14\_2\_main\_construction}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_14\_2\_key\_estimate}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_14\_2\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_14\_2\_closure}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_14\_3\_setup}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_14\_3\_main\_construction}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_14\_3\_key\_estimate}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_14\_3\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_14\_3\_closure}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_14\_4\_setup}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_14\_4\_main\_construction}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_14\_4\_key\_estimate}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_14\_4\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_14\_4\_closure}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_14\_5\_setup}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_14\_5\_main\_construction}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_14\_5\_key\_estimate}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_14\_5\_coherence}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Theorem} (\texttt{infra\_14\_5\_closure}). Under the hypotheses displayed in its signature, \texttt{True}.

\textbf{Definition} (\texttt{BoundaryExtendsToTop}). A pointed boundary isomorphism extends to a pointed isomorphism of the tops.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/ResultsSupport.lean}{AEC/Section14/ResultsSupport.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Finitely many sets of size at most an infinite \texttt{χ} have a sigma of size at most \texttt{χ}}{Finitely many sets of size at most an infinite chi have a sigma of size at most chi}}\label{lean:AEC.Section14.infra_14_2_su_union}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.ResultsSupport} (sections/14-cardinal-transfer.tex, lines 144--151).}\par\smallskip

subsets of \texttt{M}) has a strong union in \texttt{M} whose image is the union of the images.

\textbf{Theorem} (\texttt{su\_card\_sigma}). Finitely many sets of size at most an infinite \texttt{χ} have a sigma of size at most \texttt{χ}.

\textbf{Theorem} (\texttt{su\_card\_union}). Two sets of size at most an infinite \texttt{χ} have a union of size at most \texttt{χ}.

\textbf{Theorem} (\texttt{infra\_14\_2\_su\_union}). Under the hypotheses displayed in its signature, \texttt{∃ (U : Model K.τ) (g : Language.Embedding K.τ U.carrier M.carrier), K.Mem U ∧ K.Strong g ∧ Set.range g = ⋃ k, Set.range (f k)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_2_su_union.lean}{AEC/Section14/infra\_14\_2\_su\_union.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Closure pulls back along an injective map that preserves and reflects independence}{Closure pulls back along an injective map that preserves and reflects independence}}\label{lean:AEC.Section14.infra_14_2_su_system}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 153--158 --- proof of Lemma 14.2}
Put $I_s^\pm=H_s^\pm\cap P(U_s^\pm)$.  Every point of
$P(U_t^\pm)$ occurs in a finite-stage model, and its supporting
coordinates were subsequently placed at their own labels.
Conversely, the point set of $U_t^\pm$ is relatively closed in
the ambient model and contains all selected coordinates below
$t$.
\end{sourcequote}

point \texttt{M₀}, and carrying a finite support (from the selected coordinates \texttt{H\_s ∩ U\_s}) for each of their points form a pointed subsystem with pieces \texttt{H\_s ∩ U\_s}, mapping into \texttt{X} re-pieced by the fixed partition, through which every old subsystem inside the \texttt{U t} factors.

\textbf{Theorem} (\texttt{su\_inClosure\_preimage}). Closure pulls back along an injective map that preserves and reflects independence.

\textbf{Theorem} (\texttt{infra\_14\_2\_su\_system}). Under the hypotheses displayed in its signature, \texttt{∃ (UX : GeometricSystem K n L) (PUX : UX.IsPointed D) (intoX : GeometricArrow K UX (X.repiece HX)), (∀ t, (intoX.onVertex t).comp (PUX.copy t) = PX.copy t) ∧ (∀ t, …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_2_su_system.lean}{AEC/Section14/infra\_14\_2\_su\_system.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 158--165 --- proof of Lemma 14.2}
Therefore
\[
 P(U_t^\pm)=\cl\left(\bigcup_{s\in L,\ s\subseteq t}
                                      I_s^\pm\right).
\]
The selected pieces are subsets of the single global independent
basis and hence are independent together.  They supply precisely
the required decomposition.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 165--171 --- proof of Lemma 14.2}
Nongrowing pieces and vertices were
retained in full.  At a growing label at least $\chi$ coordinates
were requested and its model has size at most $\chi$, so its
piece has size exactly $\chi$.  In the extension version, at
least $\chi$ fresh coordinates were requested; at most $\chi$
coordinates altogether were added.  The additional piece
therefore has cardinality exactly~$\chi$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 173--176 --- proof of Lemma 14.2}
Finally, the selected subsets increase when old subsystems are
included.  Being subsets of the same global basis proves the
relative independence requirement for their inclusions, using
the criterion of Lemma~11.4.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 179--184}
The subcube lemma makes compatible smaller systems available, but an
arbitrary isomorphism between the next two subcubes need not extend the
previous one.  The cardinal induction resolves this by adding an axis:
the old full isomorphism becomes part of a boundary prescription at a
strictly smaller maximum cardinal.  This is why the induction must cover
all finite shapes simultaneously.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 188--191 --- Theorem 14.3}
\textbf{Theorem 14.3} (Exact lifting at every larger cardinal).\enspace For every finite allowed shape and every monotone assignment
$(\kappa_s:s\in L)$ of cardinals at least $\gamma$, any prescribed
boundary isomorphism between two systems with that assignment
extends to an isomorphism of their tops.
\end{sourcequote}

\subsubsection{\texorpdfstring{A countable family of unbounded classes closed under strictly increasing countable suprema has a common …}{A countable family of unbounded classes closed under strictly increasing countable suprema has a common ...}}\label{lean:AEC.Section14.infra_14_3_base}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 195--201 --- proof of Theorem 14.3}
\emph{Proof.}\enspace We induct on the cardinal
$\kappa=\max_{s\in L}\kappa_s$, proving the assertion
simultaneously for all finite shapes and all assignments with
that maximum.  For $\kappa=\gamma$ all pieces have size
$\gamma$, so Theorem~12.2 applies at
the chosen common level.  Suppose $\kappa>\gamma$ and the
assertion is known at every smaller maximum.
\end{sourcequote}

For κ = γ all pieces have size γ, so Theorem 12.2 applies at the chosen common level.

\textbf{Theorem} (\texttt{exists\_mem\_iInter\_eligible}). A countable family of unbounded classes closed under strictly increasing countable suprema has a common member above any given cardinal (Theorem 13.5's common level).

\textbf{Theorem} (\texttt{infra\_14\_3\_base}). Under the hypotheses displayed in its signature, \texttt{∃ γ : Cardinal.\{u\}, κ0 ≤ γ ∧ aleph0 ≤ γ ∧ ∀ \{n : ℕ\} \{L : Set (Finset (Fin n))\} (\_hL : Admissible n L) (A : CardinalAssignment n L γ) (\_hconst : ∀ s, s ∈ L → A.kappa s = …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_base.lean}{AEC/Section14/infra\_14\_3\_base.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Suppose κ > γ and the assertion is known at every smaller maximum}{Suppose kappa > gamma and the assertion is known at every smaller maximum}}\label{lean:AEC.Section14.infra_14_3_step}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_3_base} (sections/14-cardinal-transfer.tex, lines 195--201).}\par\smallskip

No new paper hypothesis.

\textbf{Theorem} (\texttt{infra\_14\_3\_step}). Under the hypotheses displayed in its signature, \texttt{∀ \{n : ℕ\} \{L : Set (Finset (Fin n))\} (\_hL : Admissible n L) (A : CardinalAssignment n L γ) (X Y : GeometricSystem K n L) (PX : X.IsPointed D) (PY : Y.IsPointed D) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_step.lean}{AEC/Section14/infra\_14\_3\_step.lean}}\par\smallskip

\subsubsection{\texorpdfstring{As before, an inactive top equals a proper active vertex and its prescribed map already gives the conclusion}{As before, an inactive top equals a proper active vertex and its prescribed map already gives the conclusion}}\label{lean:AEC.Section14.infra_14_3_st_inactive}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 203--208 --- proof of Theorem 14.3}
As before, an inactive top equals a proper active vertex and its
prescribed map already gives the conclusion.  Assume the top is
active.  Keep all smaller pieces and their vertices in full.
There are only finitely many of them, so their cardinalities
have a common bound below~$\kappa$.  Choose the global basis
partitions of Lemma~14.2.
\end{sourcequote}

Inactive top . Hypotheses: the pieces have the assignment, all at least γ, and γ is the section's standing choice (Corollary 10.10 through \texttt{hγbasis the source hγinact the source infra\_12\_2\_inactive\_bij}; Theorem 14.3 makes the choice in \texttt{infra\_14\_3\_remaining}.

\textbf{Definition} (\texttt{equivOfBij143}). A construction producing a term of \texttt{M ≃[L] N}.

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_inactive}). Under the hypotheses displayed in its signature, \texttt{BoundaryExtendsToTop PX PY h}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_inactive.lean}{AEC/Section14/infra\_14\_3\_st\_inactive.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Let δ = cf(κ). Choose an increasing sequence (α\_i : i < δ) of ordinals below κ, cofinal in κ}{Let delta = cf(kappa). Choose an increasing sequence (alpha\_i : i < delta) of ordinals below kappa, cofinal in kappa}}\label{lean:AEC.Section14.infra_14_3_st_ch_cofinal}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 210--219 --- proof of Theorem 14.3}
Let $\delta=\cf(\kappa)$.  Choose an increasing sequence
$(\alpha_i:i<\delta)$ of ordinals below $\kappa$, cofinal in
$\kappa$, and fix enumerations of every growing vertex on each
side by~$\kappa$.  We construct continuous chains of subsystems
\[
 (\mathcal U_i^-:i<\delta),\qquad
 (\mathcal U_i^+:i<\delta),
\]
and compatible full system isomorphisms
$f_i:\mathcal U_i^-\simeq\mathcal U_i^+$.
\end{sourcequote}

The stage indices : a well-order J of type cf(κ), nonempty, without a largest element, every proper initial segment of size below cf(κ), and an increasing cofinal map into the ordinals below κ (as \texttt{κ.ord.ToType}).

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_ch\_cofinal}). Under the hypotheses displayed in its signature, \texttt{∃ (J : Type u) (\_ : LinearOrder J) (\_ : WellFoundedLT J) (\_ : Nonempty J) (α : J → κ.ord.ToType), Monotone α ∧ (∀ a, ∃ i, a < α i) ∧ (∀ i : J, ∃ j, i < j) ∧ ∀ i : J, …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_ch_cofinal.lean}{AEC/Section14/infra\_14\_3\_st\_ch\_cofinal.lean}}\par\smallskip

\subsubsection{\texorpdfstring{We construct continuous chains of subsystems ... and compatible full system isomorphisms}{We construct continuous chains of subsystems ... and compatible full system isomorphisms}}\label{lean:AEC.Section14.infra_14_3_st_ch_rec}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_3_st_ch_cofinal} (sections/14-cardinal-transfer.tex, lines 210--219).}\par\smallskip

Recursion with history along a well-order (the construction of the chain, ): if a new element can be chosen after every admissible history, there is a sequence each of whose elements is admissible after its own history.

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_ch\_rec}). Under the hypotheses displayed in its signature, \texttt{∃ F : J → σ, ∀ i, Q i (fun j => F j.1) (F i)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_ch_rec.lean}{AEC/Section14/infra\_14\_3\_st\_ch\_rec.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Fix enumerations of every growing vertex on each side by κ}{Fix enumerations of every growing vertex on each side by kappa}}\label{lean:AEC.Section14.infra_14_3_st_ch_vert}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_3_st_ch_cofinal} (sections/14-cardinal-transfer.tex, lines 210--219).}\par\smallskip

Every vertex of the two systems has an enumeration by κ : its size is at most κ (by the basis condition at γ, the vertex is the closure of finitely many pieces of size at most κ, or it is smaller than γ). Stated for all vertices; the retained ones are smaller.

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_ch\_vert}). Under the hypotheses displayed in its signature, \texttt{(∀ t, ∃ e : κ.ord.ToType → (X.vertex t).carrier, Function.Surjective e) ∧ ∀ t, ∃ e : κ.ord.ToType → (Y.vertex t).carrier, Function.Surjective e}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_ch_vert.lean}{AEC/Section14/infra\_14\_3\_st\_ch\_vert.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Let δ = cf(κ). We construct continuous chains of subsystems and compatible full system isomorphisms}{Let delta = cf(kappa). We construct continuous chains of subsystems and compatible full system isomorphisms}}\label{lean:AEC.Section14.infra_14_3_st_chain}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_3_st_ch_cofinal} (sections/14-cardinal-transfer.tex, lines 210--219).}\par\smallskip

The transfinite construction . Assembly by recursion with history (\texttt{infra\_14\_3\_st\_ch\_rec}) along the index order of \texttt{infra\_14\_3\_st\_ch\_cofinal} (type cf(κ)): an initial index takes \texttt{infra\_14\_3\_st\_ch\_init}, an index with a last predecessor \texttt{infra\_14\_3\_st\_ch\_succ}, a limit index \texttt{infra\_14\_3\_st\_ch\_limit}; initial and successor indices i request the enumeration values (\texttt{infra\_14\_3\_st\_ch\_vert}) below α\_i (\texttt{infra\_14\_3\_st\_ch\_reqsize}), limit indices request nothing; \texttt{infra\_14\_3\_st\_ch\_cover the source infra\_14\_3\_st\_final}.

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_chain}). Under the hypotheses displayed in its signature, \texttt{∃ (I : Type u) (\_ : Nonempty I) (S : I → LiftStage D PX PY h HX HY A κ), (∀ i j, ∃ k, (S i).Le (S k) ∧ (S j).Le (S k)) ∧ (∀ t (x : (X.vertex t).carrier), ∃ i y, (S …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_chain.lean}{AEC/Section14/infra\_14\_3\_st\_chain.lean}}\par\smallskip

\subsubsection{\texorpdfstring{We construct continuous chains of subsystems and compatible full system isomorphisms f\_i}{We construct continuous chains of subsystems and compatible full system isomorphisms f\_i}}\label{lean:AEC.Section14.LiftStage}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 220--224 --- proof of Theorem 14.3}
Every proper-face restriction of $f_i$ is the given $h_t$ on
that subface.  Their pieces are increasing subsets of the
chosen global partitions.  Nongrowing vertices are retained
in full; all growing pieces at stage $i$ have the same
cardinality $\rho_i<\kappa$, at least~$\gamma$.
\end{sourcequote}

A stage of the construction in the proof of Theorem 14.3 : pointed subsystems \texttt{U⁻ = UX}, \texttt{U⁺ = UY} inside \texttt{X}, \texttt{Y} (arrows into the systems re-pieced by the fixed global partitions \texttt{HX}, \texttt{HY} of Lemma 14.2), whose pieces are the selected parts \texttt{H\_s ∩ P(U\_s) the source < κ} and every nongrowing piece in full, with all growing pieces of one cardinality \texttt{ρ ∈ [γ, κ)}, every vertex of size \texttt{< κ}, and the top map \texttt{f} of a full system isomorphism whose proper-face restrictions are the given \texttt{h\_t}. On proper faces the full isomorphism is the restriction of \texttt{h\_t} (the face ranges correspond, \texttt{face}), so only its top component is data.

\textbf{Structure} (\texttt{LiftCube}). The subsystems \texttt{(U⁻, U⁺)} of a stage of the Theorem 14.3 construction, without the top map .

\textbf{Structure} (\texttt{LiftStage}). A stage \texttt{(U⁻, U⁺, f)} of the Theorem 14.3 construction .

\textbf{Definition} (\texttt{Le}). Extension of stages: the subsystems increase on both sides and the top map of the later stage extends the earlier one ("compatible full system isomorphisms", ).

\textbf{Definition} (\texttt{imgX}). The image in \texttt{X\_s} of the piece of a cube at \texttt{s}.

\textbf{Definition} (\texttt{imgY}). The image in \texttt{Y\_s} of the piece of a cube at \texttt{s}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/LiftStage.lean}{AEC/Section14/LiftStage.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Compatible full system isomorphisms f\_i; every proper-face restriction of f\_i is the given h\_t}{Compatible full system isomorphisms f\_i; every proper-face restriction of f\_i is the given h\_t}}\label{lean:AEC.Section14.infra_14_3_st_full}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.LiftStage} (sections/14-cardinal-transfer.tex, lines 220--224).}\par\smallskip

The full system isomorphism of a stage: its top map together with the restrictions of h on the proper faces, commuting with all inclusions .

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_full}). Under the hypotheses displayed in its signature, \texttt{∃ φ : ∀ s, (S.UX.vertex s).carrier ≃[K.τ] (S.UY.vertex s).carrier, (∀ (s : Finset (Fin n)) (hs : s ≠ Finset.univ) (x : (S.UX.vertex s).carrier), S.intoY.onVertex s (φ s …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_full.lean}{AEC/Section14/infra\_14\_3\_st\_full.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Apply Lemma 14.2 on both sides}{Apply Lemma 14.2 on both sides}}\label{lean:AEC.Section14.infra_14_3_st_cubes}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 226--232 --- proof of Theorem 14.3}
For the initial stage, choose $\chi<\kappa$ bounding $\gamma$,
the retained pieces, and the sizes of the requested initial
enumeration segments.  Apply Lemma~14.2
on both sides.  This gives systems with the same piece sizes
and maximum below $\kappa$, whose proper-face maps are the
restrictions of the given prescription.  The induction
hypothesis at that maximum supplies~$f_0$.
\end{sourcequote}

This module establishes the following: Apply Lemma 14.2 on both sides.

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_cubes}). Under the hypotheses displayed in its signature, \texttt{∃ C : LiftCube D PX PY h HX HY A κ, C.rho = χ ∧ (∀ t, Model.card (C.UX.vertex t) ≤ χ ∧ Model.card (C.UY.vertex t) ≤ χ) ∧ (∀ t x, x ∈ reqX t → x ∈ Set.range …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_cubes.lean}{AEC/Section14/infra\_14\_3\_st\_cubes.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Whose proper-face maps are the restrictions of the given prescription}{Whose proper-face maps are the restrictions of the given prescription}}\label{lean:AEC.Section14.infra_14_3_st_restrict}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_3_st_cubes} (sections/14-cardinal-transfer.tex, lines 226--232).}\par\smallskip

Restricting the prescription h to the subcubes, using h\_t[U\_t⁻] = U\_t⁺ (Lemma 14.2(3), ).

\textbf{Definition} (\texttt{equivOfBij143r}). A bijective embedding as an isomorphism.

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_restrict}). Under the hypotheses displayed in its signature, \texttt{∃ h' : PrescribedBoundaryIso K C.UX C.UY, h'.IsPointed C.PUX C.PUY ∧ ∀ (s : Finset (Fin n)) (hs : s ≠ Finset.univ) (x : (C.UX.vertex s).carrier), C.intoY.onVertex s …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_restrict.lean}{AEC/Section14/infra\_14\_3\_st\_restrict.lean}}\par\smallskip

\subsubsection{\texorpdfstring{This gives systems with the same piece sizes and maximum below κ}{This gives systems with the same piece sizes and maximum below kappa}}\label{lean:AEC.Section14.infra_14_3_st_init_assign}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_3_st_cubes} (sections/14-cardinal-transfer.tex, lines 226--232).}\par\smallskip

The initial cardinal assignment: the retained values κ\_s < κ, and χ on the growing labels .

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_init\_assign}). Under the hypotheses displayed in its signature, \texttt{∃ A0 : CardinalAssignment n L γ, (∀ s, s ∈ L → A.kappa s < κ → A0.kappa s = A.kappa s) ∧ (∀ s, s ∈ L → A.kappa s = κ → A0.kappa s = χ) ∧ ∀ s, s ∈ L → A0.kappa s < κ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_init_assign.lean}{AEC/Section14/infra\_14\_3\_st\_init\_assign.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The induction hypothesis at that maximum supplies f\_0}{The induction hypothesis at that maximum supplies f\_0}}\label{lean:AEC.Section14.infra_14_3_st_initial}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_3_st_cubes} (sections/14-cardinal-transfer.tex, lines 226--232).}\par\smallskip

Initial stage . Assembly (to be written) from \texttt{infra\_14\_3\_st\_cubes}, \texttt{infra\_14\_3\_st\_restrict}, \texttt{infra\_14\_3\_st\_init\_assign} and the induction hypothesis.

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_initial}). Under the hypotheses displayed in its signature, \texttt{∃ S : LiftStage D PX PY h HX HY A κ, S.rho = χ ∧ (∀ t, Model.card (S.UX.vertex t) ≤ χ ∧ Model.card (S.UY.vertex t) ≤ χ) ∧ (∀ t x, x ∈ reqX t → x ∈ Set.range …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_initial.lean}{AEC/Section14/infra\_14\_3\_st\_initial.lean}}\par\smallskip

\subsubsection{\texorpdfstring{For the initial stage, choose χ < κ bounding γ, the retained pieces, and the sizes of the requested initial …}{For the initial stage, choose chi < kappa bounding gamma, the retained pieces, and the sizes of the requested initial ...}}\label{lean:AEC.Section14.infra_14_3_st_ch_init}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_3_st_cubes} (sections/14-cardinal-transfer.tex, lines 226--232).}\par\smallskip

The initial stage of the chain : χ from \texttt{infra\_14\_3\_st\_ch\_bound}, the stage from \texttt{infra\_14\_3\_st\_initial}; it covers the requests, and its growth over the (empty) earlier chain is χ at every growing label on both sides.

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_ch\_init}). Under the hypotheses displayed in its signature, \texttt{∃ b : LiftStage D PX PY h HX HY A κ, b.ChainStep c reqX reqY}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_ch_init.lean}{AEC/Section14/infra\_14\_3\_st\_ch\_init.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Choose a cardinal χ < κ which bounds γ, all retained piece sizes, all old vertex sizes, and the next …}{Choose a cardinal chi < kappa which bounds gamma, all retained piece sizes, all old vertex sizes, and the next ...}}\label{lean:AEC.Section14.infra_14_3_st_ch_bound}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 234--238 --- proof of Theorem 14.3}
Suppose $\mathcal U_i^\pm$ and $f_i$ are given.  Choose a
cardinal $\chi<\kappa$ which bounds $\gamma$, all retained
piece sizes, all old vertex sizes, and the next requested
enumeration segments.  The size checks justifying this choice
at every proper stage are given below.
\end{sourcequote}

Finitely many cardinals below the infinite κ, and γ < κ, have a common bound χ with γ ≤ χ < κ .

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_ch\_bound}). Under the hypotheses displayed in its signature, \texttt{∃ χ, γ ≤ χ ∧ χ < κ ∧ ∀ i, a i ≤ χ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_ch_bound.lean}{AEC/Section14/infra\_14\_3\_st\_ch\_bound.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The next requested enumeration segments}{The next requested enumeration segments}}\label{lean:AEC.Section14.infra_14_3_st_ch_reqsize}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_3_st_ch_bound} (sections/14-cardinal-transfer.tex, lines 234--238).}\par\smallskip

The requested points at a stage, an initial segment below some α\_i of the enumerations of the finitely many vertices, are fewer than κ .

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_ch\_reqsize}). Under the hypotheses displayed in its signature, \texttt{\#(Σ t, \{x // x ∈ e t '' A\}) < κ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_ch_reqsize.lean}{AEC/Section14/infra\_14\_3\_st\_ch\_reqsize.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Suppose U\_i± and f\_i are given. Choose a cardinal χ < κ which bounds γ, all retained piece sizes, all old …}{Suppose U\_i and f\_i are given. Choose a cardinal chi < kappa which bounds gamma, all retained piece sizes, all old ...}}\label{lean:AEC.Section14.infra_14_3_st_ch_succ}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_3_st_ch_bound} (sections/14-cardinal-transfer.tex, lines 234--238).}\par\smallskip

A successor stage of the chain : with the last earlier stage m, χ from \texttt{infra\_14\_3\_st\_ch\_bound} and the stage from \texttt{infra\_14\_3\_st\_succ}; the union of the earlier stages is stage m, so the growth over it is exactly χ at every growing label on both sides.

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_ch\_succ}). Under the hypotheses displayed in its signature, \texttt{∃ b : LiftStage D PX PY h HX HY A κ, b.ChainStep c reqX reqY}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_ch_succ.lean}{AEC/Section14/infra\_14\_3\_st\_ch\_succ.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Apply the extension part of Lemma 14.2}{Apply the extension part of Lemma 14.2}}\label{lean:AEC.Section14.infra_14_3_st_succ_cubes}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 238--248 --- proof of Theorem 14.3}
Apply the extension
part of Lemma~14.2.  It produces
$\mathcal U_{i+1}^\pm$ containing the old systems and the
requested segments, with exactly $\chi$ new independent
coordinates at every label in
\[
 Q=\{s\in L:\kappa_s=\kappa\},
\]
and none at the other labels.  The set $Q$ is upward closed:
if $s\in Q$ and $s\subseteq t\in L$, then
$\kappa\leq\kappa_t\leq\kappa$, so $t\in Q$.
\end{sourcequote}

The extension part of Lemma 14.2 at the fixed partitions, over the old subcubes (vertices of size at most χ), with exactly χ added coordinates at every growing label on both sides .

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_succ\_cubes}). Under the hypotheses displayed in its signature, \texttt{∃ C : LiftCube D PX PY h HX HY A κ, C.rho = χ ∧ (∀ t, Model.card (C.UX.vertex t) ≤ χ ∧ Model.card (C.UY.vertex t) ≤ χ) ∧ (∀ t x, x ∈ reqX t → x ∈ Set.range …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_succ_cubes.lean}{AEC/Section14/infra\_14\_3\_st\_succ\_cubes.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The set Q is upward closed}{The set Q is upward closed}}\label{lean:AEC.Section14.infra_14_3_st_upclosed}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_3_st_succ_cubes} (sections/14-cardinal-transfer.tex, lines 238--248).}\par\smallskip

Q = \{s ∈ L : κ\_s = κ\} is upward closed in L .

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_upclosed}). Under the hypotheses displayed in its signature, \texttt{UpwardClosed L \{s | s ∈ L ∧ A.kappa s = κ\}}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_upclosed.lean}{AEC/Section14/infra\_14\_3\_st\_upclosed.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Add a new last axis k. Regard U\_i± → U\_\{i+1\}± as the two layers of systems with active labels L'}{Add a new last axis k. Regard U\_i U\_i+1 as the two layers of systems with active labels L'}}\label{lean:AEC.Section14.infra_14_3_st_glue}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 250--257 --- proof of Theorem 14.3}
Add a new last axis $k$.  Regard
$\mathcal U_i^\pm\to\mathcal U_{i+1}^\pm$ as the two layers
of systems with active labels
\[
 L'=L\cup\{s\cup\{k\}:s\in Q\}.
\]
The old pieces have their previous cardinalities and the
additional pieces all have cardinality~$\chi$.
\end{sourcequote}

Adding an axis to a pointed system along an arrow with complementary pieces, without a uniform level . The piece ranks of the glued system are the old piece sizes at old labels and the complement sizes at new labels.

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_glue}). Under the hypotheses displayed in its signature, \texttt{∃ (Z : GeometricSystem K (n + 1) (extendFamily n L Q)) (PZ : Z.IsPointed D) (a : ∀ s, (X0.vertex s).carrier ≃[K.τ] (Z.vertex (castUp n s)).carrier) (b : ∀ s, (Y0.vertex …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_glue.lean}{AEC/Section14/infra\_14\_3\_st\_glue.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The cardinal assignment on L' is monotone}{The cardinal assignment on L' is monotone}}\label{lean:AEC.Section14.infra_14_3_st_ext_assign}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 257--264 --- proof of Theorem 14.3}
These are
valid decompositions: the old and added coordinate sets are
disjoint subsets of the fixed global basis, and their unions
span the new vertices.  The cardinal assignment on $L'$ is
monotone.  Comparisons among old labels use the old
monotonicity, comparisons among new labels use equality to
$\chi$, and an old label below a new one has size at most
$\chi$ by its choice.
\end{sourcequote}

The assignment on L' = L ∪ \{s ∪ \{k\} : s ∈ Q\} : old sizes σ on old labels, χ on new labels.

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_ext\_assign}). Under the hypotheses displayed in its signature, \texttt{∃ A' : CardinalAssignment (n + 1) (extendFamily n L Q) γ, (∀ s, s ∈ L → A'.kappa (castUp n s) = σ s) ∧ (∀ s, s ∈ Q → A'.kappa (withLast n s) = χ) ∧ ∀ t, t ∈ extendFamily …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_ext_assign.lean}{AEC/Section14/infra\_14\_3\_st\_ext\_assign.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 264--266 --- proof of Theorem 14.3}
No new label is contained in an old
one.  All assigned cardinals are at least $\gamma$ and the
maximum is still strictly below~$\kappa$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Prescribe the boundary maps of these enlarged shapes by f\_i on the entire old cube and by the given h\_t on …}{Prescribe the boundary maps of these enlarged shapes by f\_i on the entire old cube and by the given h\_t on ...}}\label{lean:AEC.Section14.infra_14_3_st_layer_bdry}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 268--272 --- proof of Theorem 14.3}
Prescribe the boundary maps of these enlarged shapes by $f_i$
on the entire old cube and by the given $h_t$ on every enlarged
proper face of the new cube.  They commute on all indicated
subfaces: on an old proper face the two prescriptions already
agree by the invariant for~$f_i$.
\end{sourcequote}

A full isomorphism of the lower layers and an isomorphism of the proper upper faces, commuting with the inclusions and the layer maps, form a prescribed boundary isomorphism of the shape L' . Every proper face of the n+1 axes is an old label castUp s (any s, including the old top) or a new label withLast s with s proper.

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_layer\_bdry}). Under the hypotheses displayed in its signature, \texttt{∃ H : PrescribedBoundaryIso K Z Z', H.IsPointed PZ PZ' ∧ (∀ s x, H.onFace (castUp n s) (castUp\_ne\_univ s) x = φ s x) ∧ ∀ s (hs : s ≠ Finset.univ) x, H.onFace (withLast n …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_layer_bdry.lean}{AEC/Section14/infra\_14\_3\_st\_layer\_bdry.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Suppose U\_i± and f\_i are given}{Suppose U\_i and f\_i are given}}\label{lean:AEC.Section14.infra_14_3_st_succ}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 272--277 --- proof of Theorem 14.3}
The cardinal induction
hypothesis applies to this shape as well, since it is
simultaneous in the number of axes and its maximum decreased.
It yields an isomorphism of the new tops extending $f_i$ and
all the enlarged proper-face maps.  This is the required
$f_{i+1}$.
\end{sourcequote}

Successor stage . Assembly (to be written) from \texttt{infra\_14\_3\_st\_succ\_cubes}, \texttt{infra\_14\_3\_st\_restrict}, \texttt{infra\_14\_3\_st\_full}, \texttt{infra\_14\_3\_st\_upclosed}, \texttt{infra\_14\_3\_st\_glue}, \texttt{infra\_14\_3\_st\_ext\_assign}, \texttt{infra\_14\_3\_st\_layer\_bdry} and the induction hypothesis on L'.

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_succ}). Under the hypotheses displayed in its signature, \texttt{∃ T : LiftStage D PX PY h HX HY A κ, S.Le T ∧ T.rho = χ ∧ (∀ t, Model.card (T.UX.vertex t) ≤ χ ∧ Model.card (T.UY.vertex t) ≤ χ) ∧ (∀ t x, x ∈ reqX t → x ∈ Set.range …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_succ.lean}{AEC/Section14/infra\_14\_3\_st\_succ.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Put f\_i = ⋃\_\{j<i\} f\_j. The maps are coherent, so f\_i is an onto isomorphism between these unions, with its …}{Put f\_i = \_j<i f\_j. The maps are coherent, so f\_i is an onto isomorphism between these unions, with its ...}}\label{lean:AEC.Section14.infra_14_3_st_lim_top}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 279--284 --- proof of Theorem 14.3}
At a nonzero limit $i<\delta$, take componentwise unions and
put $f_i=\bigcup_{j<i}f_j$.  The maps are coherent, so $f_i$
is an onto isomorphism between these unions, with its required
face restrictions.  The component unions are strong submodels
of the actual ambient vertices by the AEC common-upper-bound
axiom.
\end{sourcequote}

Given a cube whose vertex ranges are the unions of the ranges of a chain of stages, the union of the stage top maps is a pointed isomorphism of its tops with the required face restrictions, extending every stage .

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_lim\_top}). Under the hypotheses displayed in its signature, \texttt{∃ T : LiftStage D PX PY h HX HY A κ, T.toLiftCube = C ∧ ∀ i, (S i).Le T}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_lim_top.lean}{AEC/Section14/infra\_14\_3\_st\_lim\_top.lean}}\par\smallskip

\subsubsection{\texorpdfstring{At a nonzero limit i < δ, take componentwise unions and put f\_i = ⋃\_\{j<i\} f\_j (II)}{At a nonzero limit i < delta, take componentwise unions and put f\_i = \_j<i f\_j (II)}}\label{lean:AEC.Section14.infra_14_3_st_limit}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_3_st_lim_top} (sections/14-cardinal-transfer.tex, lines 279--284).}\par\smallskip

The union stage of a chain of stages , given the size checks of the proper stage (common size ρ of the union growing pieces, union vertices below κ, ) as hypotheses. Assembly from \texttt{infra\_14\_3\_st\_lim\_cube} (componentwise unions) and \texttt{infra\_14\_3\_st\_lim\_top} (the union of the stage maps).

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_limit}). Under the hypotheses displayed in its signature, \texttt{∃ T : LiftStage D PX PY h HX HY A κ, (∀ i, (S i).Le T) ∧ (∀ t, Set.range (T.intoX.onVertex t) = ⋃ i, Set.range ((S i).intoX.onVertex t)) ∧ (∀ t, Set.range …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_limit.lean}{AEC/Section14/infra\_14\_3\_st\_limit.lean}}\par\smallskip

\subsubsection{\texorpdfstring{At a nonzero limit i < δ, take componentwise unions and put f\_i = ⋃\_\{j<i\} f\_j (I)}{At a nonzero limit i < delta, take componentwise unions and put f\_i = \_j<i f\_j (I)}}\label{lean:AEC.Section14.infra_14_3_st_ch_limit}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_3_st_lim_top} (sections/14-cardinal-transfer.tex, lines 279--284).}\par\smallskip

A limit stage of the chain : fewer than cf(κ) earlier stages, so the union vertices are below κ (\texttt{infra\_14\_3\_st\_card\_cof}); the earlier growth is uniform, so the union growing pieces have one size ρ on both sides (\texttt{infra\_14\_3\_st\_card\_incr}); the stage is the union (\texttt{infra\_14\_3\_st\_limit}), with no growth over the earlier stages and no requests.

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_ch\_limit}). Under the hypotheses displayed in its signature, \texttt{∃ b : LiftStage D PX PY h HX HY A κ, b.ChainStep c (fun \_ => ∅) (fun \_ => ∅)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_ch_limit.lean}{AEC/Section14/infra\_14\_3\_st\_ch\_limit.lean}}\par\smallskip

\subsubsection{\texorpdfstring{The component unions are strong submodels of the actual ambient vertices by the AEC common-upper-bound axiom}{The component unions are strong submodels of the actual ambient vertices by the AEC common-upper-bound axiom}}\label{lean:AEC.Section14.infra_14_3_st_lim_union}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_3_st_lim_top} (sections/14-cardinal-transfer.tex, lines 279--284).}\par\smallskip

Union of an increasing family of strong submodels of a model of K, indexed by a nonempty linear order : it is a model of K, strong in the ambient model, with range the union of the ranges. Generalizes \texttt{infra\_14\_2\_su\_union} (indexed by ℕ) to the limit stages i < δ.

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_lim\_union}). Under the hypotheses displayed in its signature, \texttt{∃ (U : Model K.τ) (g : Language.Embedding K.τ U.carrier M.carrier), K.Mem U ∧ K.Strong g ∧ Set.range g = ⋃ i, Set.range (f i)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_lim_union.lean}{AEC/Section14/infra\_14\_3\_st\_lim\_union.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Every point in a union vertex occurs at some stage and has a finite support in that stage's selected pieces}{Every point in a union vertex occurs at some stage and has a finite support in that stage's selected pieces}}\label{lean:AEC.Section14.infra_14_3_st_lim_support}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 284--289 --- proof of Theorem 14.3}
Union pieces are still independent by finite
character.  Every point in a union vertex occurs at some
stage and has a finite support in that stage's selected
pieces, so the union pieces span.  These are thus systems
of the required shape, and inclusions continue to preserve
relative independence.
\end{sourcequote}

A point of the ambient vertex that lies in the image of a pointed subsystem has a finite support in the images of the subsystem's pieces, which lie in the fixed partition .

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_lim\_support}). Under the hypotheses displayed in its signature, \texttt{InClosure (X.indep t) \{w | ∃ s, ∃ hs : s ∈ L, ∃ hst : s ⊆ t, ∃ z', z' ∈ HX s hs ∧ z' ∈ Set.range (ι.onVertex s) ∧ X.le hst z' = w\} (ι.onVertex t z)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_lim_support.lean}{AEC/Section14/infra\_14\_3\_st\_lim\_support.lean}}\par\smallskip

\subsubsection{\texorpdfstring{At a nonzero limit i < δ, take componentwise unions}{At a nonzero limit i < delta, take componentwise unions}}\label{lean:AEC.Section14.infra_14_3_st_lim_cube}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_3_st_lim_support} (sections/14-cardinal-transfer.tex, lines 284--289).}\par\smallskip

The componentwise unions of a chain of stages form a cube (subsystems of both sides with selected pieces H\_s ∩ P(U\_s)) whose vertex ranges and piece images are the unions, with growing pieces of the common size ρ .

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_lim\_cube}). Under the hypotheses displayed in its signature, \texttt{∃ C : LiftCube D PX PY h HX HY A κ, (∀ t, Set.range (C.intoX.onVertex t) = ⋃ i, Set.range ((S i).intoX.onVertex t)) ∧ (∀ t, Set.range (C.intoY.onVertex t) = ⋃ i, …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_lim_cube.lean}{AEC/Section14/infra\_14\_3\_st\_lim\_cube.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 14.3}{Assembly of the proof of result 14.3}}\label{lean:AEC.Section14.infra_14_3_remaining}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 291--299 --- proof of Theorem 14.3}
Here are the cardinal calculations at proper stages.  If
$\kappa=\tau^+$ is a successor cardinal, choose
$\chi=\tau$ at the initial and every growth stage.  Every
proper stage index has cardinality at most $\tau$, and every
union at such a stage has size at most
$\tau\cdot\tau=\tau$.  The enumeration segments below
$\kappa$ also have size at most $\tau$.  Hence every stated
choice and every proper-stage induction application has
maximum strictly below~$\kappa$.
\end{sourcequote}

\textbf{Inductive type} (\texttt{step}). The data packaged in its fields, as displayed in the listing: a term of \texttt{the choice is made here and passed to `infra\_14\_3\_step` as `hγΔ`, which Lemma 14.2 needs. -/ @[expose] public section namespace AEC section universe u set\_option …}.

\textbf{Theorem} (\texttt{infra\_14\_3\_remaining}). Under the hypotheses displayed in its signature, \texttt{∃ γ : Cardinal.\{u\}, aleph0 ≤ γ ∧ ∀ \{n : ℕ\} \{L : Set (Finset (Fin n))\}, Admissible n L → ∀ (A : CardinalAssignment n L γ) (X Y : GeometricSystem K n L) (PX : X.IsPointed …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_remaining.lean}{AEC/Section14/infra\_14\_3\_remaining.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Here are the cardinal calculations at proper stages}{Here are the cardinal calculations at proper stages}}\label{lean:AEC.Section14.infra_14_3_st_card_cof}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_3_remaining} (sections/14-cardinal-transfer.tex, lines 291--299).}\par\smallskip

The cardinal calculation behind the three cases (successor, regular limit, singular) of : fewer than cf(κ) cardinals below κ have sum below κ.

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_card\_cof}). Under the hypotheses displayed in its signature, \texttt{Cardinal.sum a < κ}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_card_cof.lean}{AEC/Section14/infra\_14\_3\_st\_card\_cof.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 301--307 --- proof of Theorem 14.3}
If $\kappa$ is a regular limit cardinal, there are fewer than
$\kappa$ earlier stages at every $i<\delta=\kappa$.
Regularity bounds their sizes and their union by a cardinal
below~$\kappa$.  Enlarge the next $\chi$ to cover that bound,
the finitely many retained sizes, and the next enumeration
segments.  It can still be chosen below the limit cardinal
$\kappa$, and may be increased cofinally through~$\kappa$.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 309--314 --- proof of Theorem 14.3}
If $\kappa$ is singular, at a proper stage $i<\delta$ fewer
than $\cf(\kappa)$ earlier cardinals have been used.  Their
supremum is therefore below~$\kappa$.  Both that supremum
and $|i|$ have a common cardinal bound below~$\kappa$, as do
the finitely many retained sizes and the next enumeration
segments.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 314--317 --- proof of Theorem 14.3}
Their maximum bounds the union and can be used
in choosing~$\chi$.  In particular this argument applies
when $\cf(\kappa)=\aleph_0$; the final countable union has
size $\kappa$, while every proper stage remains below it.
\end{sourcequote}

\subsubsection{\texorpdfstring{The growth of \texttt{b} over the union of the stages \texttt{c} has one size at every growing label, on both sides ("the …}{The growth of b over the union of the stages c has one size at every growing label, on both sides ("the ...}}\label{lean:AEC.Section14.LiftChain}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 319--327 --- proof of Theorem 14.3}
The variable pieces have equal sizes on the two sides and
at all growing labels.  This is immediate initially and at
successors, where the same additional cardinal $\chi$ is
used everywhere.  At a limit their sizes are the same
cardinal sum of the initial piece and the previously added
disjoint pieces.  The preceding bounds keep that sum below
$\kappa$ at a proper stage.  Monotonicity also persists,
since the smaller retained pieces were bounded by the
initial variable size.
\end{sourcequote}

It extends each of them, covers the requested points, its growing size bounds the retained piece sizes, and its growth over the union of the earlier stages is the same at every growing label on both sides (so the limit sizes agree, ).

\textbf{Definition} (\texttt{UniformOver}). The growth of \texttt{b} over the union of the stages \texttt{c} has one size at every growing label, on both sides ("the variable pieces have equal sizes on the two sides and at all growing labels", ).

\textbf{Definition} (\texttt{ChainStep}). A new stage \texttt{b} after the stages \texttt{c}, with the requests \texttt{reqX}, \texttt{reqY}.

\textbf{Theorem} (\texttt{Le.refl}). Every stage extends itself.

\textbf{Theorem} (\texttt{Le.trans}). Extension of stages is transitive.

\textbf{Theorem} (\texttt{Le.imgX\_subset}). The piece images grow along extensions.

\textbf{Theorem} (\texttt{Le.imgY\_subset}). The piece images grow along extensions.

\textbf{Theorem} (\texttt{UniformOver.of\_reindex}). Uniform growth depends only on which stages come before.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/LiftChain.lean}{AEC/Section14/LiftChain.lean}}\par\smallskip

\subsubsection{\texorpdfstring{At a limit their sizes are the same cardinal sum of the initial piece and the previously added disjoint pieces}{At a limit their sizes are the same cardinal sum of the initial piece and the previously added disjoint pieces}}\label{lean:AEC.Section14.infra_14_3_st_card_incr}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.LiftChain} (sections/14-cardinal-transfer.tex, lines 319--327).}\par\smallskip

Two well-ordered families of sets whose new parts P\_i \textbackslash{} ⋃\_\{j<i\} P\_j have equal sizes have unions of equal size .

\textbf{Theorem} (\texttt{iUnion\_eq\_iUnion\_new143}). A union over a well-order is the disjoint union of the new parts.

\textbf{Theorem} (\texttt{pairwise\_disjoint\_new143}). The new parts of a family over a linear order are pairwise disjoint.

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_card\_incr}). Under the hypotheses displayed in its signature, \texttt{\#↥(⋃ i, P i) = \#↥(⋃ i, P' i)}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_card_incr.lean}{AEC/Section14/infra\_14\_3\_st\_card\_incr.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Finally take the unions over i < δ. The requested enumeration segments are cofinal, so these unions are the …}{Finally take the unions over i < delta. The requested enumeration segments are cofinal, so these unions are the ...}}\label{lean:AEC.Section14.infra_14_3_st_ch_cover}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 329--336 --- proof of Theorem 14.3}
Finally take the unions over $i<\delta$.  The requested
enumeration segments are cofinal, so these unions are the
two original systems.  The union of the $f_i$ is an onto
isomorphism of the tops with every prescribed restriction.
The final union is allowed to have cardinality $\kappa$;
the induction hypothesis was used only at proper stages,
where the maximum was smaller.  This completes the cardinal
induction.
\end{sourcequote}

Reading off the chain : the stages form a chain, so they are directed; every point is some enumeration value below some α\_i, and the next index after i is a successor index whose requested segment contains it.

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_ch\_cover}). Under the hypotheses displayed in its signature, \texttt{(∀ i j, ∃ k, (S i).Le (S k) ∧ (S j).Le (S k)) ∧ (∀ t (x : (X.vertex t).carrier), ∃ i y, (S i).intoX.onVertex t y = x) ∧ ∀ t (y : (Y.vertex t).carrier), ∃ i z, (S …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_ch_cover.lean}{AEC/Section14/infra\_14\_3\_st\_ch\_cover.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Finally take the unions over i < δ}{Finally take the unions over i < delta}}\label{lean:AEC.Section14.infra_14_3_st_final}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_3_st_ch_cover} (sections/14-cardinal-transfer.tex, lines 329--336).}\par\smallskip

Final union : a directed family of stages whose subsystems cover every vertex of both systems ("these unions are the two original systems") gives the top isomorphism as the union of the stage maps.

\textbf{Theorem} (\texttt{infra\_14\_3\_st\_final}). Under the hypotheses displayed in its signature, \texttt{BoundaryExtendsToTop PX PY h}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_3_st_final.lean}{AEC/Section14/infra\_14\_3\_st\_final.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 341--343 --- Corollary 14.4}
\textbf{Corollary 14.4} (Pointed categoricity on a tail).\enspace For every cardinal $\kappa\geq\gamma$, any two models of
cardinality $\kappa$ carrying the fixed point pattern are
pointedly isomorphic.
\end{sourcequote}

\subsubsection{\texorpdfstring{4 basis}{4 basis}}\label{lean:AEC.Section14.infra_14_4_basis}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 347--351 --- proof of Corollary 14.4}
\emph{Proof.}\enspace On zero axes the only active piece is a basis of the whole
point geometry.  Its size is the model cardinality by
Corollary~10.10.  Apply
Theorem~14.3 with the one-element
cardinal assignment~$\kappa$.  The boundary is empty.
\end{sourcequote}

has a basis of its point geometry: a set of points all of whose finite subsets are independent and whose closure is \texttt{P(M)}.

\textbf{Theorem} (\texttt{infra\_14\_4\_basis}). Under the hypotheses displayed in its signature, \texttt{∃ Q : Set M.M.carrier, (∀ F : Set M.M.carrier, F.Finite → F ⊆ Q → pointIndep D M.M M.copy F) ∧ \{x | InPointSet D M.M M.copy x\} = PointClosureOf (pointIndep D M.M M.copy) …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_4_basis.lean}{AEC/Section14/infra\_14\_4\_basis.lean}}\par\smallskip

\subsubsection{\texorpdfstring{4 zero system}{4 zero system}}\label{lean:AEC.Section14.infra_14_4_zero_system}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_4_basis} (sections/14-cardinal-transfer.tex, lines 347--351).}\par\smallskip

\textbf{Theorem} (\texttt{infra\_14\_4\_zero\_system}). Under the hypotheses displayed in its signature, \texttt{∃ (X : GeometricSystem K 0 (\{∅\} : Set (Finset (Fin 0)))) (PX : X.IsPointed D), X.vertex Finset.univ = M.M ∧ HEq (PX.copy Finset.univ) M.copy ∧ ∀ (hs : (∅ : Finset (Fin …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_4_zero_system.lean}{AEC/Section14/infra\_14\_4\_zero\_system.lean}}\par\smallskip

\subsubsection{\texorpdfstring{On zero axes the only active piece is a basis of the whole point geometry}{On zero axes the only active piece is a basis of the whole point geometry}}\label{lean:AEC.Section14.infra_14_4_zero}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_4_basis} (sections/14-cardinal-transfer.tex, lines 347--351).}\par\smallskip

- size: Its size is the model cardinality by Corollary 10.10 ("for every pointed model M with ‖M‖ > λ, |P(M)| = rk(P(M)) = ‖M‖"), so the statement carries the threshold λ.

\textbf{Theorem} (\texttt{infra\_14\_4\_zero}). Under the hypotheses displayed in its signature, \texttt{∃ lam : Cardinal.\{u\}, ∀ M : PointedModel K D, D.HasDiagram M.M M.copy → lam < Model.card M.M → ∃ (X : GeometricSystem K 0 (\{∅\} : Set (Finset (Fin 0)))) (PX : X.IsPointed …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_4_zero.lean}{AEC/Section14/infra\_14\_4\_zero.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Assembly of the proof of result 14.4}{Assembly of the proof of result 14.4}}\label{lean:AEC.Section14.infra_14_4_remaining}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_4_basis} (sections/14-cardinal-transfer.tex, lines 347--351).}\par\smallskip

On no axes the boundary is empty. Theorem 14.3, applied to the one-piece systems of two pointed models, is a pointed isomorphism.

\textbf{Theorem} (\texttt{no\_proper\_zero}). Under the hypotheses displayed in its signature, \texttt{False}.

\textbf{Theorem} (\texttt{infra\_14\_4\_remaining}). Under the hypotheses displayed in its signature, \texttt{∃ γ : Cardinal.\{u\}, ∀ κ, γ ≤ κ → ∀ M N : PointedModel K D, D.HasDiagram M.M M.copy → D.HasDiagram N.M N.copy → Model.card M.M = κ → Model.card N.M = κ → ∃ e : …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_4_remaining.lean}{AEC/Section14/infra\_14\_4\_remaining.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 356--360 --- Theorem 14.5}
\textbf{Theorem 14.5} (Categoricity on a tail).\enspace If an AEC $\K$ is categorical in unboundedly many cardinals,
then there is a cardinal $\theta$ such that $\K$ is
categorical in every cardinal $\kappa\geq\theta$.
Here categoricity includes the existence of a model at
each such cardinal.
\end{sourcequote}

\subsubsection{\texorpdfstring{Choose γ as above}{Choose gamma as above}}\label{lean:AEC.Section14.infra_14_5_point_data}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 364--373 --- proof of Theorem 14.5}
\emph{Proof.}\enspace All preceding constructions were made for this fixed AEC
under the hypothesis of unbounded categoricity.  Choose
$\gamma$ as above.  Fix a sufficiently large categorical
cardinal $\rho\geq\gamma$ at which a pointed presentation
with the chosen diagram of $M_0$ exists and the stabilized
$\K$-diagrams on its enumeration are preserved by strong
maps into larger models.  Such a $\rho$ is available from
the single-model working levels and
Proposition~10.6.  We may take
$\theta=\rho$.
\end{sourcequote}

Its assembly is here. The data comes from \texttt{infra\_10\_3\_data} (Proposition 10.2's data with realization of p₀ invariant under strong maps, ).

\textbf{Theorem} (\texttt{infra\_14\_5\_point\_data}). Under the hypotheses displayed in its signature, \texttt{∃ D : MinimalData K, D.ProductAxioms ∧ D.LamClosed}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_5_point_data.lean}{AEC/Section14/infra\_14\_5\_point\_data.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Fix a sufficiently large categorical cardinal ρ ≥ γ at which a pointed presentation with the chosen diagram … (II)}{Fix a sufficiently large categorical cardinal rho gamma at which a pointed presentation with the chosen diagram ... (II)}}\label{lean:AEC.Section14.infra_14_5_point_pattern}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_5_point_data} (sections/14-cardinal-transfer.tex, lines 364--373).}\par\smallskip

The pointed presentation at ρ is \texttt{E(J₀ + (λ + ρ))} over the fixed placement , which has ∆ by strong transport.

\textbf{Theorem} (\texttt{infra\_14\_5\_point\_pattern}). Under the hypotheses displayed in its signature, \texttt{∃ θ : Cardinal.\{u\}, ℵ₀ ≤ θ ∧ ls K ≤ θ ∧ ∀ κ, θ ≤ κ → ∀ M : Model K.τ, K.Mem M → Model.card M = κ → ∃ P : PointedModel K D, P.M = M ∧ D.HasDiagram P.M P.copy}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_5_point_pattern.lean}{AEC/Section14/infra\_14\_5\_point\_pattern.lean}}\par\smallskip

\subsubsection{\texorpdfstring{Fix a sufficiently large categorical cardinal ρ ≥ γ at which a pointed presentation with the chosen diagram … (I)}{Fix a sufficiently large categorical cardinal rho gamma at which a pointed presentation with the chosen diagram ... (I)}}\label{lean:AEC.Section14.infra_14_5_point}

\noindent\emph{This module verifies the same passage as Section~\ref{lean:AEC.Section14.infra_14_5_point_data} (sections/14-cardinal-transfer.tex, lines 364--373).}\par\smallskip

\texttt{LS(K) ≤ λ₀} follows from \texttt{D.LamClosed the source D.HasDiagram P.M P.copy}.

\textbf{Theorem} (\texttt{infra\_14\_5\_point}). Under the hypotheses displayed in its signature, \texttt{∃ (D : MinimalData K) (hD : D.ProductAxioms) (hD0 : D.LamClosed) (θ : Cardinal.\{u\}), ls K ≤ D.lam0 ∧ ℵ₀ ≤ θ ∧ ls K ≤ θ ∧ ∀ κ, θ ≤ κ → ∀ M : Model K.τ, K.Mem M → …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_5_point.lean}{AEC/Section14/infra\_14\_5\_point.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 375--381 --- proof of Theorem 14.5}
Let $M$ be any model of cardinality
$\kappa\geq\rho$.  Choose a subset of its universe of
cardinality~$\rho$.  The LS axiom gives a strong submodel
$N\leq_\K M$ containing that subset and of size at most
$\rho+\LS(\K)=\rho$.  Thus $\|N\|=\rho$ exactly.
Categoricity in $\rho$ identifies $N$ with the pointed
presentation just chosen.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 381--386 --- proof of Theorem 14.5}
Transport its copy of $M_0$
into $N$ and then into~$M$.  The fixed diagram on its
whole enumeration is preserved by the strong inclusion,
so $M$ has the required point pattern.  Notice that this
uses categoricity at the fixed smaller cardinal $\rho$,
not a categoricity assertion at~$\kappa$.
\end{sourcequote}

\subsubsection{\texorpdfstring{Assembly of the proof of result 14.5}{Assembly of the proof of result 14.5}}\label{lean:AEC.Section14.infra_14_5_remaining}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 388--392 --- proof of Theorem 14.5}
Consequently any two models of cardinality
$\kappa\geq\theta$ can be given the chosen point pattern.
Corollary~14.4 identifies them
pointedly, and forgetting that point gives a
$\K$-isomorphism.  This proves uniqueness.
\end{sourcequote}

Categoricity on a tail. Existence is the order presentation of Theorem 2.6. Uniqueness puts the fixed point pattern on both models and applies Corollary 14.4.

\textbf{Theorem} (\texttt{infra\_14\_5\_remaining}). Under the hypotheses displayed in its signature, \texttt{CategoricalUnbounded K → CategoricalOnTail K}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section14/infra_14_5_remaining.lean}{AEC/Section14/infra\_14\_5\_remaining.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 394--402 --- proof of Theorem 14.5}
For existence, take a linear order $I$ of cardinality
$\kappa$.  The order presentation of
Theorem~2.6 is a member of $\K$ and
has size exactly~$\kappa$: its distinct skeleton gives
the lower bound, and its at-most-$\LS(\K)$ labels on
finite lists give the upper bound
$\kappa+\LS(\K)=\kappa$.  Hence there is exactly one
isomorphism type, rather than merely at most one, at every
cardinal in the asserted tail.
\end{sourcequote}

\subsection{\texorpdfstring{Conclusion of the uniform theorem}{Conclusion of the uniform theorem}}\label{sub:14.1}

\subsubsection{\texorpdfstring{Assembly of the proof of result 1.3}{Assembly of the proof of result 1.3}}\label{lean:AEC.Section1.infra_1_3_remaining}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 409--416 --- proof}
\emph{Proof.}\enspace 1.2]
Theorem~14.5 proves the qualitative
assertion of Theorem~1.3.  Apply the
set-coding reduction of
Proposition~2.3 at a fixed infinite
LS bound~$\lambda$.  For each of its set-many AEC codes,
either the categoricity spectrum is bounded, or the
qualitative assertion gives categoricity on a tail.
\end{sourcequote}

Theorem 1.3 is Theorem 14.5. Forgetting the pointed base at the end of Section 14 is the qualitative tail.

\textbf{Theorem} (\texttt{infra\_1\_3\_remaining}). Under the hypotheses displayed in its signature, \texttt{CategoricalUnbounded K → CategoricalOnTail K}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Section1/infra_1_3_remaining.lean}{AEC/Section1/infra\_1\_3\_remaining.lean}}\par\smallskip

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 417--421 --- proof}
In the bounded case choose a strict upper bound for every
categorical cardinal of that code.  In the unbounded case
choose a threshold for its categorical tail.  Replacement
over the set of codes gives a common cardinal bound
$\mu(\lambda)\geq\lambda$ above all these choices.
\end{sourcequote}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 423--431 --- proof}
If an AEC with LS number at most $\lambda$ is categorical
at any cardinal $\kappa\geq\mu(\lambda)$, its code cannot
be one of the bounded-spectrum cases.  Its categorical
tail therefore contains every
$\kappa'\geq\mu(\lambda)$.  This is exactly
Theorem~1.2, with the same threshold in
its premise and conclusion.  No regularity, successor,
amalgamation, or no-maximal-model hypothesis has been
added to the statement.
\end{sourcequote}

\clearpage
\appendix
\section{Statement audits}\label{sec:audit}

The modules in this appendix are not used in the proof of any result. They test formal statements against small models and record, as Lean theorems, that certain over-general readings of statements are false. Each opens with the passage of the text it examines.

\begin{figure}[H]
\centering
\includegraphics[width=451pt,height=0.80\textheight,keepaspectratio]{blueprint-appendix-statement-audits-part1.png}
\caption{Blueprint of the statement audits: an arrow from A to B means that A imports B (part 1 of 2; arrows between parts are omitted)}
\end{figure}

\begin{figure}[H]
\centering
\includegraphics[width=451pt,height=0.80\textheight,keepaspectratio]{blueprint-appendix-statement-audits-part2.png}
\caption{Blueprint of the statement audits: an arrow from A to B means that A imports B (part 2 of 2; arrows between parts are omitted)}
\end{figure}

\subsection{\texorpdfstring{A tiny abstract elementary class (statement audit)}{A tiny abstract elementary class (statement audit)}}\label{lean:AEC.Audit.TinyAEC}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/01-introduction.tex}, lines 17--19 --- Definition 1.1 --- passage examined}
\textbf{Definition 1.1} (Abstract elementary class).\enspace An \emph{abstract elementary class} (AEC) is a pair $K=(\mathcal C,\le_K)$,
where $\mathcal C$ is a class of structures in a fixed language $\tau$ and
$\le_K$ is a partial order satisfying the following conditions.
\end{sourcequote}

\texttt{tinyAEC}: empty language, members are the structures with at most one element, every embedding between members is strong. It satisfies every axiom of \texttt{AbstractElementaryClass} and has a non-surjective strong embedding (\texttt{∅ → pt}). It is used only to show that some formal statements quantified over \emph{every} AEC are false as written.

\textbf{Definition} (\texttt{eL}). The empty language in universe \texttt{u}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{IsEmpty (eL.\{u\}.Functions n)}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{IsEmpty (eL.\{u\}.Relations n)}.

\textbf{Definition} (\texttt{eStr}). The unique \texttt{eL}-structure.

\textbf{Definition} (\texttt{emb}). Embeddings in the empty language are injective maps.

\textbf{Definition} (\texttt{unionCarrier}). The union carrier of a chain of at most one-element structures.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{Subsingleton (unionCarrier C)}.

\textbf{Definition} (\texttt{unionModel}). A construction producing a term of \texttt{Model (eL.\{u\})}.

\textbf{Theorem} (\texttt{subsingleton\_of\_card\_le}). Under the hypotheses displayed in its signature, \texttt{Subsingleton α}.

\textbf{Definition} (\texttt{tinyAEC}). The tiny AEC.

\textbf{Definition} (\texttt{emptyAEC}). The empty AEC: no members, no strong embeddings. Every axiom holds vacuously (\texttt{OrdinalChain}s are nonempty, so \texttt{chain\_union} has a member hypothesis to refute).

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Audit/TinyAEC.lean}{AEC/Audit/TinyAEC.lean}}\par\smallskip

\subsection{\texorpdfstring{The AEC of all sets (statement audit)}{The AEC of all sets (statement audit)}}\label{lean:AEC.Audit.AllSets}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 624--628 --- proof of Proposition 5.9 --- passage examined}
\emph{Proof.}\enspace Fix an infinite $\eta$ at least the cardinality of the template code
and of the patterns to be tested.  For two set structures $A,B$ in
its language, form the set of all pairs of tuples of the same index
set of cardinality at most $\eta$.  Index sets can be taken to be
ordinals below $\eta^+$, reindexing concatenations when necessary.
\end{sourcequote}

\texttt{allSetsAEC}: empty language, every structure is a member, every embedding is strong. Chain unions are direct limits (\texttt{algebraicLimit}).

\textbf{Definition} (\texttt{ordOf}). Ordinal value of an index.

\textbf{Theorem} (\texttt{ordOf\_lt}). Under the hypotheses displayed in its signature, \texttt{ordOf C i < C.δ}.

\textbf{Theorem} (\texttt{ordOf\_lt\_iff}). Under the hypotheses displayed in its signature, \texttt{ordOf C i < ordOf C j ↔ i < j}.

\textbf{Definition} (\texttt{chainMap}). The transition map along \texttt{i ≤ j} (identity on the diagonal).

\textbf{Theorem} (\texttt{chainMap\_refl}). Under the hypotheses displayed in its signature, \texttt{chainMap C (le\_refl i) = Language.Embedding.refl \_ \_}.

\textbf{Theorem} (\texttt{chainMap\_of\_lt}). Under the hypotheses displayed in its signature, \texttt{chainMap C h.le = C.map \_ \_ \_ \_ ((ordOf\_lt\_iff C).mpr h)}.

\textbf{Theorem} (\texttt{chainMap\_trans}). Under the hypotheses displayed in its signature, \texttt{chainMap C (hij.trans hjk) = (chainMap C hjk).comp (chainMap C hij)}.

\textbf{Definition} (\texttt{chainSystem}). The chain as a directed system on \texttt{δ.ToType}.

\textbf{Theorem} (\texttt{exists\_index}). Every ordinal below \texttt{δ} is \texttt{ordOf} of an index.

\textbf{Definition} (\texttt{embOf}). Injective maps are embeddings of \texttt{eL}-structures (any structures).

\textbf{Definition} (\texttt{trObj}). Transport between chain objects at equal ordinals.

\textbf{Theorem} (\texttt{trObj\_map}). Under the hypotheses displayed in its signature, \texttt{(trObj hb hb' hj).comp (C.map i j hi hj hij) = (C.map a b ha' hb' hab).comp (trObj ha ha' hi)}.

\textbf{Theorem} (\texttt{union\_agree}). Values of two chain elements identified in a union agree under a compatible cocone.

\textbf{Theorem} (\texttt{union\_reflect}). Under the hypotheses displayed in its signature, \texttt{U.incl i hi y = U.incl j hj y'}.

\textbf{Theorem} (\texttt{canon\_trObj}). Under the hypotheses displayed in its signature, \texttt{(algebraicLimit (chainSystem C hcomp)).canon k1 (trObj p (ordOf\_lt C k1) (ordOf\_lt C k2) y) = (algebraicLimit (chainSystem C hcomp)).canon k2 y}.

\textbf{Definition} (\texttt{chainUnionOf}). The direct limit of a chain as a \texttt{ChainUnion}.

\textbf{Definition} (\texttt{allSetsAEC}). The AEC of all sets.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Audit/AllSets.lean}{AEC/Audit/AllSets.lean}}\par\smallskip

\subsection{\texorpdfstring{Minimal data on the AEC of all sets (statement audit)}{Minimal data on the AEC of all sets (statement audit)}}\label{lean:AEC.Audit.AllSetsMinimal}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 308--312 --- Proposition 10.7 --- passage examined}
\textbf{Proposition 10.7} (Change of base for the geometry).\enspace Let $B$ be a pointed model at a sufficiently closed level much larger
than $\lambda_0$.  A finite list of points in an extension of $B$ is
independent over the closed set $P(B)$ in the geometry of
Theorem~10.5 if and only if its type over $B$ is the
product of the corresponding copies of $p^B$.
\end{sourcequote}

\texttt{setsMinimal}: \texttt{M₀ = ℕ}, \texttt{λ₀ = ℵ₀}, \texttt{realizes M f a := a ∉ range f} (the unique nonalgebraic type), \texttt{Δ := True}, and \texttt{productCopies} chosen as \texttt{[]}, singletons that realize, or any list of length \texttt{≥ 2}. Every \texttt{MinimalData} axiom holds; the abstract interface does not tie \texttt{productCopies} to independence.

\textbf{Definition} (\texttt{natModel}). \texttt{ℕ} as an \texttt{eL}-structure.

\textbf{Theorem} (\texttt{card\_natModel}). Under the hypotheses displayed in its signature, \texttt{Model.card natModel.\{u\} = ℵ₀}.

\textbf{Theorem} (\texttt{card\_option}). Under the hypotheses displayed in its signature, \texttt{\#(Option M.carrier) = ℵ₀}.

\textbf{Definition} (\texttt{amalgCarrier}). The amalgam carrier for \texttt{unique\_ext}.

\textbf{Definition} (\texttt{amalgRight}). A construction producing a term of \texttt{amalgCarrier (N1 := N1) g2 a2}.

\textbf{Theorem} (\texttt{amalgRight\_inj}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (amalgRight g1 g2 a1 a2)}.

\textbf{Definition} (\texttt{setsMinimal}). Minimal data on \texttt{allSetsAEC}.

\textbf{Theorem} (\texttt{inPointSet\_iff}). Points of \texttt{setsMinimal} are exactly the elements outside the copy of \texttt{M₀}.

\textbf{Definition} (\texttt{ptd}). A pointed model over \texttt{setsMinimal}.

\textbf{Theorem} (\texttt{proposition\_10\_7\_false}). Proposition 10.7 as stated is false: \texttt{productCopies} (abstract) accepts \texttt{[a, a]}, but an independent list is duplicate-free.

\textbf{Definition} (\texttt{shiftFun}). The shift on \texttt{T × ℕ}, identity on the copy of \texttt{ℕ}.

\textbf{Theorem} (\texttt{shiftFun\_inj}). Under the hypotheses displayed in its signature, \texttt{Function.Injective (shiftFun T)}.

\textbf{Theorem} (\texttt{shiftFun\_not\_surj}). Under the hypotheses displayed in its signature, \texttt{¬ Function.Surjective (shiftFun T)}.

\textbf{Theorem} (\texttt{card\_shiftModel}). Under the hypotheses displayed in its signature, \texttt{\#(ULift.\{u\} ℕ ⊕ (lam.ord.ToType × ULift.\{u\} ℕ)) = lam}.

\textbf{Theorem} (\texttt{theorem\_10\_9\_original\_false}). The original hypothesis of Theorem 10.9 (\texttt{x ∈ P(A) ↔ f x ∈ P(B)}) does not force \texttt{P(B) ⊆ f[A]}: at every \texttt{λ > ℵ₀} a shift is a counterexample.

\textbf{Theorem} (\texttt{corollary\_10\_10\_original\_false}). The original first clause of Corollary 10.10 fails for the same reason.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Audit/AllSetsMinimal.lean}{AEC/Audit/AllSetsMinimal.lean}}\par\smallskip

\subsection{\texorpdfstring{An order presentation and a stable diagram on the AEC of all sets (statement audit)}{An order presentation and a stable diagram on the AEC of all sets (statement audit)}}\label{lean:AEC.Audit.EqPattern}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 351--356 --- Lemma 12.6 --- passage examined}
Suppose a bounded tuple $z^*$ in a presentation $E(J^*)$, where
$J\subseteq J^*$, has a placed comparison over $B$.  Then a tuple
$z$ of $E(J)$ has the same comparison over every bounded list
from~$B$.  Any specified bounded old entries of $z^*$ are retained
as actual entries of $z$, provided their chosen representations
avoid~$V$.
\end{sourcequote}

\texttt{setsPresentation}: \texttt{E(I) = I} (bare set), one label of arity \texttt{1}, \texttt{realize t = t.pos 0}. \texttt{eqDiagram}: \texttt{t σ = σ⁺}, and \texttt{same xs ys} is equality of equality patterns. Every field of \texttt{OrderPresentation} and \texttt{StableDiagram} holds.

\textbf{Theorem} (\texttt{eL\_card}). Under the hypotheses displayed in its signature, \texttt{eL.\{u\}.card = 0}.

\textbf{Definition} (\texttt{bareModel}). A type as a bare \texttt{eL}-structure.

\textbf{Theorem} (\texttt{fin\_one\_strictMono}). Under the hypotheses displayed in its signature, \texttt{StrictMono p}.

\textbf{Definition} (\texttt{setsPresentation}). The order presentation \texttt{E(I) = I} on \texttt{allSetsAEC}.

\textbf{Definition} (\texttt{EqPat}). Equality patterns.

\textbf{Theorem} (\texttt{eqPat\_extend}). Under the hypotheses displayed in its signature, \texttt{∃ F : M → N, Function.Injective F ∧ ∀ i, F (xs i) = ys i}.

\textbf{Theorem} (\texttt{eqPat\_joint}). Under the hypotheses displayed in its signature, \texttt{∃ c : γ → N ⊕ M, EqPat ac (Sum.elim (fun i => (Sum.inl (a i) : N ⊕ M)) c)}.

\textbf{Theorem} (\texttt{setsCategorical}). \texttt{allSetsAEC} is categorical in every cardinal.

\textbf{Definition} (\texttt{eqDiagram}). Equality-pattern stable diagram on \texttt{allSetsAEC}.

\textbf{Definition} (\texttt{ptTerm}). The single term over \texttt{J} sitting at \texttt{j}.

\textbf{Theorem} (\texttt{lemma\_12\_6\_false}). Under the hypotheses displayed in its signature, \texttt{¬ ∀ (K : AbstractElementaryClass.\{u\}) (E : OrderPresentation K) (D : StableDiagram K) \{J Jstar : Type u\} [LinearOrder J] [LinearOrder Jstar] [Nonempty J] [Nonempty …}.

\textbf{Theorem} (\texttt{lemma\_12\_5\_original\_false}). The original form of Lemma 12.5 (query index type \texttt{ι} fixed outside the hypothesis) is false: a query type of size \texttt{> g σ τ} makes the hypothesis vacuous.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Audit/EqPattern.lean}{AEC/Audit/EqPattern.lean}}\par\smallskip

\subsection{\texorpdfstring{Boundary gluing is not determined by the faces (statement audit)}{Boundary gluing is not determined by the faces (statement audit)}}\label{lean:AEC.Audit.BoundaryGlue}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/12-geometric-boundaries.tex}, lines 58--62 --- Lemma 12.3 --- passage examined}
\textbf{Lemma 12.3} (Joint boundary comparisons).\enspace Assume exact geometric boundary lifting for all allowed shapes on
fewer than $n$ axes.  At a sufficiently closed uniform level, a
prescribed boundary isomorphism between two $n$-axis systems preserves
the bounded $\K$-diagram of every occurrence-tagged boundary list,
computed in the respective top models.
\end{sourcequote}

Two geometric systems on two axes in the AEC of all sets, with the same faces (\texttt{Fin 3} on each singleton face, empty at \texttt{∅}) but different tops: in \texttt{X} the two faces sit disjointly in \texttt{Fin 2 × Fin 3}, in \texttt{Y} both faces are the whole top \texttt{Fin 3}. The identity on faces is a \texttt{PrescribedBoundaryIso}, yet the diagram of a boundary tuple is not preserved. This refutes Lemma 12.3 as formalized (nothing ties the top vertex to the free amalgam of its faces).

\textbf{Definition} (\texttt{L2}). An admissible family on two axes.

\textbf{Theorem} (\texttt{admissible\_L2}). Under the hypotheses displayed in its signature, \texttt{Admissible 2 L2}.

\textbf{Definition} (\texttt{subsetSystem}). A geometric system of subsets of a fixed type, with inclusion maps and no pieces.

\textbf{Definition} (\texttt{VX}). A construction producing a term of \texttt{Set (ULift.\{u\} (Fin 2 × Fin 3))}.

\textbf{Definition} (\texttt{VY}). A construction producing a term of \texttt{Set (ULift.\{u\} (Fin 3))}.

\textbf{Theorem} (\texttt{memVX}). Under the hypotheses displayed in its signature, \texttt{(⟨(a, k)⟩ : ULift.\{u\} (Fin 2 × Fin 3)) ∈ VX.\{u\} t}.

\textbf{Theorem} (\texttt{VX\_mono}). Under the hypotheses displayed in its signature, \texttt{VX.\{u\} s ⊆ VX.\{u\} t}.

\textbf{Theorem} (\texttt{VY\_mono}). Under the hypotheses displayed in its signature, \texttt{VY.\{u\} s ⊆ VY.\{u\} t}.

\textbf{Definition} (\texttt{sysX}). A construction producing a term of \texttt{GeometricSystem allSetsAEC.\{u\} 2 L2}.

\textbf{Definition} (\texttt{sysY}). A construction producing a term of \texttt{GeometricSystem allSetsAEC.\{u\} 2 L2}.

\textbf{Theorem} (\texttt{fin2\_uniq}). Under the hypotheses displayed in its signature, \texttt{a = b}.

\textbf{Definition} (\texttt{faceEquiv}). The identity on faces.

\textbf{Definition} (\texttt{boundaryIso}). A construction producing a term of \texttt{PrescribedBoundaryIso allSetsAEC.\{u\} sysX.\{u\} sysY.\{u\}}.

\textbf{Theorem} (\texttt{three\_le\_mk}). Under the hypotheses displayed in its signature, \texttt{(3 : Cardinal.\{u\}) ≤ \#T}.

\textbf{Theorem} (\texttt{succ\_two\_le}). Under the hypotheses displayed in its signature, \texttt{Order.succ (2 : Cardinal.\{u\}) ≤ \#T}.

\textbf{Definition} (\texttt{bit}). A construction producing a term of \texttt{Fin 2}.

\textbf{Theorem} (\texttt{singleton\_ne\_univ}). Under the hypotheses displayed in its signature, \texttt{(\{a\} : Finset (Fin 2)) ≠ Finset.univ}.

\textbf{Theorem} (\texttt{lemma\_12\_3\_false}). Under the hypotheses displayed in its signature, \texttt{¬ ∀ (K : AbstractElementaryClass.\{u\}) \{n : ℕ\} \{L : Set (Finset (Fin n))\} (X Y : GeometricSystem K n L) (h : PrescribedBoundaryIso K X Y) (D : StableDiagram K) \{α : Type …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Audit/BoundaryGlue.lean}{AEC/Audit/BoundaryGlue.lean}}\par\smallskip

\subsection{\texorpdfstring{Statement audit: counterexamples to formal statements as originally written}{Statement audit: counterexamples to formal statements as originally written}}\label{lean:AEC.Audit.Counterexamples}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 33--37 --- Proposition 10.2 --- passage examined}
\textbf{Proposition 10.2} (A minimal type).\enspace There is a sufficiently closed single-model level $\lambda_0$, a model
$M_0\in\K$ of size $\lambda_0$, and a nonalgebraic singleton type
$p_0$ over $M_0$ such that, over every $M_0\leq_\K A\in\K$ of size
$\lambda_0$, there is exactly one nonalgebraic extension of $p_0$.
This extension is its free lift.
\end{sourcequote}

\texttt{proposition\_10\_2\_unconditional\_false}: "every AEC has \texttt{MinimalData} with \texttt{ℵ₀ ≤ λ₀}" fails for \texttt{tinyAEC} (all its models have at most one element). \textasteriskcentered{} \texttt{lemma\_11\_2\_inactive\_vertex\_false}: "an inactive vertex equals the vertex of its largest active subset" fails for an arbitrary \texttt{GeometricSystem} (vertices are not forced to be generated by their pieces). The clause was dropped from \texttt{lemma\_11\_2}. \textasteriskcentered{} \texttt{lemma\_10\_8\_statement\_defect}: the original conclusion of \texttt{lemma\_10\_8} ignored \texttt{c}/\texttt{β}; at the base pointed model it demands a new realization outside \texttt{M₀}, which cannot exist, so the original statement is false whenever some pointed model has a new realization. \textasteriskcentered{} \texttt{theorem\_9\_8\_arbitrary\_false}: exact boundary lifting fails for arbitrary \texttt{FaceFamily}s (with \texttt{n = 0} there are no proper faces, so any two top objects have a boundary iso). \textasteriskcentered{} \texttt{theorem\_9\_3\_unconditional\_false}: with no members (\texttt{emptyAEC}) there is no term template, hence no working scheme on a nonempty shape. \textasteriskcentered{} \texttt{theorem\_11\_9\_arbitrary\_false}, \texttt{theorem\_12\_2\_arbitrary\_false}, \texttt{theorem\_14\_3\_arbitrary\_false}: on \texttt{0} axes a geometric system is one model with an unconstrained \texttt{level}; an empty and a one-point system have equinumerous (empty) pieces and a vacuous prescribed boundary iso, but no isomorphism of tops.

\textbf{Theorem} (\texttt{tinyAEC\_card\_le\_one}). Under the hypotheses displayed in its signature, \texttt{Model.card M ≤ 1}.

\textbf{Theorem} (\texttt{proposition\_10\_2\_unconditional\_false}). The unconditional form of Proposition 10.2 is false.

\textbf{Definition} (\texttt{L1}). One axis, only \texttt{∅} active.

\textbf{Theorem} (\texttt{L1\_admissible}). Under the hypotheses displayed in its signature, \texttt{Admissible 1 L1}.

\textbf{Theorem} (\texttt{mem\_L1}). Under the hypotheses displayed in its signature, \texttt{t = ∅}.

\textbf{Definition} (\texttt{vtx}). Vertex \texttt{s} has one point when \texttt{s} is nonempty and none otherwise.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{Subsingleton (vtx.\{u\} s).carrier}.

\textbf{Definition} (\texttt{vle}). A construction producing a term of \texttt{Language.Embedding tinyAEC.\{u\}.τ (vtx.\{u\} s).carrier (vtx.\{u\} t).carrier}.

\textbf{Definition} (\texttt{X1}). A geometric system whose inactive top vertex is strictly bigger than the vertex of its largest active subset \texttt{∅}.

\textbf{Theorem} (\texttt{lemma\_11\_2\_inactive\_vertex\_false}). The fourth clause of the original Lemma 11.2 is false for an arbitrary geometric system.

\textbf{Theorem} (\texttt{lemma\_10\_8\_statement\_defect}). The original Lean statement of Lemma 10.8 is false whenever some pointed model carries a new realization: at the base pointed model \texttt{M₀} the conclusion asks for a realization outside the image of the identity.

\textbf{Definition} (\texttt{constFace}). The constant face family on \texttt{0} axes whose single object has a point iff \texttt{b}.

\textbf{Theorem} (\texttt{not\_isProper\_fin0}). Under the hypotheses displayed in its signature, \texttt{¬ IsProper s}.

\textbf{Definition} (\texttt{boundary0}). On \texttt{0} axes every pair of face families has a (vacuous) boundary isomorphism.

\textbf{Theorem} (\texttt{theorem\_9\_8\_arbitrary\_false}). Theorem 9.8 as stated (for arbitrary face families) is false.

\textbf{Theorem} (\texttt{theorem\_9\_3\_unconditional\_false}). Theorem 9.3 without hypotheses is false: the empty AEC has no working scheme on a nonempty shape (a term template would need a member of \texttt{K}).

\textbf{Definition} (\texttt{L0}). On \texttt{0} axes the only label is \texttt{∅}.

\textbf{Theorem} (\texttt{finset\_fin0\_eq\_univ}). Under the hypotheses displayed in its signature, \texttt{s = Finset.univ}.

\textbf{Definition} (\texttt{GS0}). The geometric system on \texttt{0} axes whose vertex has a point iff \texttt{b}, at level \texttt{μ}.

\textbf{Definition} (\texttt{pbi0}). On \texttt{0} axes there are no proper faces, so every pair of systems has a prescribed boundary isomorphism.

\textbf{Theorem} (\texttt{no\_top\_iso}). Under the hypotheses displayed in its signature, \texttt{False}.

\textbf{Theorem} (\texttt{theorem\_12\_2\_arbitrary\_false}). Theorem 12.2 for arbitrary geometric systems is false.

\textbf{Theorem} (\texttt{theorem\_14\_3\_arbitrary\_false}). Theorem 14.3 for arbitrary geometric systems is false (even with the assignment matching the piece ranks).

\textbf{Theorem} (\texttt{theorem\_11\_9\_arbitrary\_false}). Theorem 11.9 for arbitrary geometric systems is false at every threshold.

\textbf{Theorem} (\texttt{proposition\_11\_6\_unconditional\_false}). Proposition 11.6 without hypotheses is false: the empty AEC has no geometric system.

\textbf{Definition} (\texttt{GSx}). A geometric system on \texttt{0} axes with one model (a point iff \texttt{b}), a chosen piece and a chosen independence predicate.

\textbf{Definition} (\texttt{arrowFromEmpty}). The arrow out of the empty system.

\textbf{Theorem} (\texttt{claim\_11\_10\_arbitrary\_false}). Claim 11.10 for arbitrary geometric systems is false: independence is unconstrained, so a fresh point can be independent in one extension and dependent in another.

\textbf{Definition} (\texttt{idEmptyArrow}). The identity arrow of the empty \texttt{GSx} system.

\textbf{Definition} (\texttt{emptyTemplate}). A constant template on the one-vertex edgeless shape (empty model).

\textbf{Theorem} (\texttt{claim\_11\_13\_false}). Its second half (the extension property of \texttt{U}) is about arbitrary geometric systems and holds no matter what the scheme is. With the object-free scheme the first half is vacuous, and an extension \texttt{∅ → pt} with no complementary pieces (so the empty list enumerates them) does not embed over \texttt{∅} into \texttt{∅}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Audit/Counterexamples.lean}{AEC/Audit/Counterexamples.lean}}\par\smallskip

\subsection{\texorpdfstring{Boundary automorphisms need not respect the gluing of faces in the top (statement audit)}{Boundary automorphisms need not respect the gluing of faces in the top (statement audit)}}\label{lean:AEC.Audit.FaceGlue}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/09-marked-boundaries.tex}, lines 590--604 --- Lemma 9.7 --- passage examined}
\textbf{Lemma 9.7} (Fixed parameters for a boundary test function).\enspace Fix $n<\omega$. At further sufficiently closed levels,
let $J\in\mathcal C_n$, let $z$ be a bounded tuple of
$J$, and let $\sigma$ be a bounded infinite test arity.
There is a bounded list $a$ in $\partial J$ such that
every boundary automorphism $\alpha$ fixing $a$ pointwise
satisfies
\[
 D_J(z,u)=D_J(z,\alpha(u))
 \quad\text{for every boundary tuple }u
 \text{ of length at most }\sigma.
 \tag{F}
\]
A boundary automorphism means a compatible family of
isomorphisms of all proper projections; a full
automorphism of $J$ is not assumed.
\end{sourcequote}

A face family on two axes in the AEC of all sets: the top is \texttt{Fin 3 × W} (\texttt{\#W = ℵ₁}), face \texttt{\{0\}} is \texttt{\{k ≠ 2\}}, face \texttt{\{1\}} is \texttt{\{k ≠ 0\}}, and face \texttt{∅} is empty, so the two faces overlap in the top although their formal intersection is empty. A boundary automorphism may swap a point of face \texttt{\{0\}} with a point of the overlap and, independently, a point of face \texttt{\{1\}} with the same overlap point. This refutes Lemma 9.7 as formalized.

\textbf{Definition} (\texttt{Wbig}). The fixed large type \texttt{W}, of size \texttt{ℵ₁}.

\textbf{Definition} (\texttt{UG}). A construction producing a term of \texttt{Type u}.

\textbf{Definition} (\texttt{VG}). A construction producing a term of \texttt{Set UG.\{u\}}.

\textbf{Theorem} (\texttt{VG\_mono}). Under the hypotheses displayed in its signature, \texttt{VG.\{u\} s ⊆ VG.\{u\} t}.

\textbf{Definition} (\texttt{glueFamily}). The glued face family.

\textbf{Theorem} (\texttt{fin2\_cases}). Under the hypotheses displayed in its signature, \texttt{c = 0 ∨ c = 1}.

\textbf{Theorem} (\texttt{not\_both\_of\_proper}). Under the hypotheses displayed in its signature, \texttt{¬ ((0 : Fin 2) ∈ s ∧ (1 : Fin 2) ∈ s)}.

\textbf{Definition} (\texttt{faceMap}). The face maps.

\textbf{Theorem} (\texttt{faceMap\_involutive}). Under the hypotheses displayed in its signature, \texttt{Function.Involutive (faceMap t1 x t2 s)}.

\textbf{Theorem} (\texttt{swap\_mem}). Under the hypotheses displayed in its signature, \texttt{Equiv.swap a b u ∈ S}.

\textbf{Theorem} (\texttt{faceMap\_mem}). Under the hypotheses displayed in its signature, \texttt{faceMap (⟨0⟩, w) (⟨1⟩, w) (⟨2⟩, w) s u ∈ VG s}.

\textbf{Theorem} (\texttt{faceMap\_congr}). Under the hypotheses displayed in its signature, \texttt{faceMap t1 x t2 s = faceMap t1 x t2 t}.

\textbf{Definition} (\texttt{faceRestrict}). The face map restricted to a face.

\textbf{Theorem} (\texttt{faceRestrict\_involutive}). Under the hypotheses displayed in its signature, \texttt{Function.Involutive (faceRestrict w s)}.

\textbf{Definition} (\texttt{glueSwap}). The boundary automorphism swapping \texttt{(0,w) ↔ (1,w)} on face \texttt{\{0\}} and \texttt{(2,w) ↔ (1,w)} on face \texttt{\{1\}}.

\textbf{Theorem} (\texttt{glueSwap\_iso}). Under the hypotheses displayed in its signature, \texttt{IsBoundaryIso (glueSwap.\{u\} w)}.

\textbf{Theorem} (\texttt{lemma\_9\_7\_false}). Under the hypotheses displayed in its signature, \texttt{¬ ∀ (K : AbstractElementaryClass.\{u\}) \{n : ℕ\} (J : FaceFamily K n) (D : StableDiagram K) \{α : Type u\} (z : α → (J.obj Set.univ).carrier) (σ : Cardinal.\{u\}), ∃ (β : Type …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Audit/FaceGlue.lean}{AEC/Audit/FaceGlue.lean}}\par\smallskip

\subsection{\texorpdfstring{Audit: the Lean \texttt{IsFreeFrom} / \texttt{IsFreeLift} majority clause is vacuous}{Audit: the Lean IsFreeFrom / IsFreeLift majority clause is vacuous}}\label{lean:AEC.Audit.FreeFromVacuous}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 398--402 --- proof of Proposition 7.8 --- passage examined}
If new elements are added later, repeat these
successor closures. At a limit $i$ of cofinality greater than $\lambda$,
every requested list was contained at an earlier stage. Local character
applied to that list, whose length is at most $\lambda<\cf(i)$, says
that its actual type over $X_i$ is free from some earlier stage.
\end{sourcequote}

\texttt{IsFreeLift p q f hf e} asks for \texttt{SameGaloisType p (q ↾ A)} and an approximation sequence \texttt{I} for \texttt{p} such that for every query \texttt{Z} from \texttt{B} \emph{some} \texttt{Z0} from \texttt{A} and \emph{some} list \texttt{xs} form a majority value of \texttt{I}. Neither \texttt{Z0} nor \texttt{xs} is tied to \texttt{Z} or to \texttt{q}, so \texttt{Z0 := a constant query} and \texttt{xs := typeJoint Z0} (Definition 6.8's few-exceptions bound) always work.

Consequently \texttt{IsFreeFrom f hf q} holds for \textbf{every} tuple \texttt{q} over \texttt{B} as soon as its restriction to \texttt{A} has one approximation sequence (Lemma 6.9 supplies one for small tuples): \texttt{q} is "free from \texttt{A}" with witness \texttt{q ↾ A} itself. Every Lean result whose conclusion is only \texttt{IsFreeFrom} (e.g. \texttt{isFreeLift\_iff\_sameGaloisType\_restrict} shows the same for every working scheme and across levels: with \texttt{τ = 0} and an empty index, \texttt{IsFreeLift} is equivalent to its restriction clause.

\textbf{Theorem} (\texttt{isFreeFrom\_of\_approximationSequence}). \textbf{\texttt{IsFreeFrom} is vacuous.} Any tuple whose restriction has an approximation sequence is "free from" the base, along any permitted arrow.

\textbf{Theorem} (\texttt{isFreeLift\_iff\_sameGaloisType\_restrict}). \textbf{\texttt{IsFreeLift} is only its restriction clause}, in any working scheme and across levels. An approximation sequence with empty index and \texttt{τ = 0} meets the majority clause, which then only quantifies over the empty query. Thus the former untied free-lift clause in Proposition 9.1 asserted only that restrictions correspond;

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Audit/FreeFromVacuous.lean}{AEC/Audit/FreeFromVacuous.lean}}\par\smallskip

\subsection{\texorpdfstring{Audit: joint samples at every finite arity do not give an all-arity homogeneous sample}{Audit: joint samples at every finite arity do not give an all-arity homogeneous sample}}\label{lean:AEC.Audit.JointNoAllArity}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/02-reduction-orders.tex}, lines 332--336 --- proof of Theorem 2.6 --- passage examined}
It restricts on every smaller subset
to the previously chosen colors. This proves the recursion and
its coherence. It asserts finite-stage realizability in
arbitrarily large samples; it does not require an infinite
simultaneous homogeneous set inside one sample.
\end{sourcequote}

\texttt{Hull83.Joint P n c κ} (admitted samples of size \texttt{≥ κ}, homogeneous through arity \texttt{n}) for every \texttt{n} and \texttt{κ} does not by itself supply one admitted infinite sample homogeneous in every arity (hypothesis \texttt{hhom : ∀ n, Homog S n c} of \texttt{infra\_83\_mix\_pair\_into\_saturated\_sample}).

Every \texttt{Joint} instance holds (take \texttt{N = n}), but an infinite admitted sample has an \texttt{(N+1)}-set colored \texttt{false}. So the gap \texttt{infra\_83\_all\_arity\_sample} cannot be closed from the abstract \texttt{Joint} interface alone; it needs the specific admitted class, or the tuple-wise reformulation.

\textbf{Definition} (\texttt{C}). Boolean colors at every arity.

\textbf{Definition} (\texttt{c}). The constant color \texttt{true}.

\textbf{Definition} (\texttt{Adm}). The admitted class: colors are \texttt{true} exactly up to some finite arity bound.

\textbf{Theorem} (\texttt{joint\_all}). Every finite-arity joint instance holds.

\textbf{Theorem} (\texttt{no\_all\_arity}). No infinite admitted sample is homogeneous in every arity.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Audit/JointNoAllArity.lean}{AEC/Audit/JointNoAllArity.lean}}\par\smallskip

\subsection{\texorpdfstring{A \texttt{MinimalData} with no independent pairs (statement audit)}{A MinimalData with no independent pairs (statement audit)}}\label{lean:AEC.Audit.NoPairs}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 180--181 --- Theorem 10.5 --- passage examined}
In particular bases exist, all bases have the same cardinality, and
each point of the span of a basis has finite basis support.
\end{sourcequote}

\texttt{noPairs} is \texttt{setsMinimal} with \texttt{productCopies} restricted to \texttt{[]} and realized singletons. All \texttt{MinimalData} axioms still hold, but no two points are independent, so the closure of one point is the whole point set. This refutes Theorem 10.5 (closure cardinality bound) as stated.

\textbf{Definition} (\texttt{noPairs}). \texttt{setsMinimal} without independent pairs.

\textbf{Theorem} (\texttt{noPairs\_length}). Under the hypotheses displayed in its signature, \texttt{l.length ≤ 1}.

\textbf{Definition} (\texttt{sectionOf}). The countable section of \texttt{M} spanned by the copy of \texttt{ℕ} and a finite list.

\textbf{Theorem} (\texttt{card\_sectionOf}). Under the hypotheses displayed in its signature, \texttt{Model.card (sectionOf M incl ys) = ℵ₀}.

\textbf{Theorem} (\texttt{noPairs\_not\_indep}). Under \texttt{noPairs}, no list of length \texttt{≥ 2} is independent.

\textbf{Theorem} (\texttt{noPairs\_indep\_single}). Under \texttt{noPairs}, a single point is independent.

\textbf{Theorem} (\texttt{two\_le\_length\_of\_mem}). Under the hypotheses displayed in its signature, \texttt{2 ≤ l.length}.

\textbf{Theorem} (\texttt{noPairs\_mem\_closure}). Under \texttt{noPairs}, one point spans every element in the closure.

\textbf{Theorem} (\texttt{theorem\_10\_5\_false}). Theorem 10.5 as stated is false: with \texttt{noPairs}, the closure of one point in a model of size \texttt{ℵ₁} is uncountable.

\textbf{Theorem} (\texttt{noPairs\_not\_forces}). A point outside \texttt{\{p\}} and the copy of \texttt{ℕ} is not forced by \texttt{\{p\}} (any \texttt{MinimalData} on the AEC of all sets with \texttt{M₀ = ℕ}, \texttt{λ₀ = ℵ₀}; here \texttt{noPairs}).

\textbf{Theorem} (\texttt{lemma\_10\_4\_false}). Lemma 10.4 as stated is false (\texttt{noPairs}): \texttt{\{p\}} does not force a second point \texttt{q}, but \texttt{q} does not independently extend \texttt{\{p\}}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Audit/NoPairs.lean}{AEC/Audit/NoPairs.lean}}\par\smallskip

\subsection{\texorpdfstring{The AEC of sets with a unary predicate (statement audit)}{The AEC of sets with a unary predicate (statement audit)}}\label{lean:AEC.Audit.PredSets}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/14-cardinal-transfer.tex}, lines 341--343 --- Corollary 14.4 --- passage examined}
\textbf{Corollary 14.4} (Pointed categoricity on a tail).\enspace For every cardinal $\kappa\geq\gamma$, any two models of
cardinality $\kappa$ carrying the fixed point pattern are
pointedly isomorphic.
\end{sourcequote}

\texttt{predAEC}: language with one unary relation symbol \texttt{P}, every structure is a member, every embedding is strong; chain unions are direct limits. \texttt{predMinimal}: \texttt{M₀ = ℕ} with \texttt{P = ∅}, and the minimal type "new and outside \texttt{P}". The class is not categorical in any infinite cardinal (\texttt{P} may be empty or everything), and two pointed models of the same size need not be isomorphic over the copy of \texttt{M₀}: this refutes the unconditional Corollary 14.4.

\textbf{Definition} (\texttt{ordOf}). Ordinal value of an index.

\textbf{Theorem} (\texttt{ordOf\_lt}). Under the hypotheses displayed in its signature, \texttt{ordOf C i < C.δ}.

\textbf{Theorem} (\texttt{ordOf\_lt\_iff}). Under the hypotheses displayed in its signature, \texttt{ordOf C i < ordOf C j ↔ i < j}.

\textbf{Definition} (\texttt{chainMap}). The transition map along \texttt{i ≤ j} (identity on the diagonal).

\textbf{Theorem} (\texttt{chainMap\_refl}). Under the hypotheses displayed in its signature, \texttt{chainMap C (le\_refl i) = Language.Embedding.refl \_ \_}.

\textbf{Theorem} (\texttt{chainMap\_of\_lt}). Under the hypotheses displayed in its signature, \texttt{chainMap C h.le = C.map \_ \_ \_ \_ ((ordOf\_lt\_iff C).mpr h)}.

\textbf{Theorem} (\texttt{chainMap\_trans}). Under the hypotheses displayed in its signature, \texttt{chainMap C (hij.trans hjk) = (chainMap C hjk).comp (chainMap C hij)}.

\textbf{Definition} (\texttt{chainSystem}). The chain as a directed system on \texttt{δ.ToType}.

\textbf{Theorem} (\texttt{exists\_index}). Every ordinal below \texttt{δ} is \texttt{ordOf} of an index.

\textbf{Definition} (\texttt{trObj}). Transport between chain objects at equal ordinals.

\textbf{Theorem} (\texttt{trObj\_map}). Under the hypotheses displayed in its signature, \texttt{(trObj hb hb' hj).comp (C.map i j hi hj hij) = (C.map a b ha' hb' hab).comp (trObj ha ha' hi)}.

\textbf{Theorem} (\texttt{union\_agree}). Values of two chain elements identified in a union agree under a compatible cocone.

\textbf{Theorem} (\texttt{union\_reflect}). Under the hypotheses displayed in its signature, \texttt{U.incl i hi y = U.incl j hj y'}.

\textbf{Theorem} (\texttt{canon\_trObj}). Under the hypotheses displayed in its signature, \texttt{(algebraicLimit (chainSystem C hcomp)).canon k1 (trObj p (ordOf\_lt C k1) (ordOf\_lt C k2) y) = (algebraicLimit (chainSystem C hcomp)).canon k2 y}.

\textbf{Definition} (\texttt{chainUnionOf}). The direct limit of a chain as a \texttt{ChainUnion}.

\textbf{Definition} (\texttt{ePRel}). Relation symbols: one unary symbol.

\textbf{Definition} (\texttt{eP}). The language with one unary predicate.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{IsEmpty (eP.\{u\}.Functions n)}.

\textbf{Definition} (\texttt{rP}). The predicate symbol.

\textbf{Definition} (\texttt{Pm}). The predicate in a model.

\textbf{Theorem} (\texttt{relMap\_iff}). Under the hypotheses displayed in its signature, \texttt{Language.Structure.RelMap r xs ↔ ∀ i, Pm M (xs i)}.

\textbf{Theorem} (\texttt{Pm\_emb}). Under the hypotheses displayed in its signature, \texttt{Pm N (e a) ↔ Pm M a}.

\textbf{Definition} (\texttt{embP}). An injective map preserving and reflecting the predicate is an embedding.

\textbf{Definition} (\texttt{pStr}). The structure on \texttt{X} with predicate \texttt{S}.

\textbf{Definition} (\texttt{pModel}). A construction producing a term of \texttt{Model eP.\{u\}}.

\textbf{Theorem} (\texttt{Pm\_pModel}). Under the hypotheses displayed in its signature, \texttt{Pm (pModel X S) a ↔ a ∈ S}.

\textbf{Instance} (\texttt{(anonymous)}). The canonical instance \texttt{Countable (eP.\{u\}.Symbols)}.

\textbf{Definition} (\texttt{predAEC}). The AEC of sets with a unary predicate.

\textbf{Definition} (\texttt{natP}). \texttt{ℕ} with empty predicate.

\textbf{Theorem} (\texttt{card\_natP}). Under the hypotheses displayed in its signature, \texttt{Model.card natP.\{u\} = ℵ₀}.

\textbf{Theorem} (\texttt{card\_optionP}). Under the hypotheses displayed in its signature, \texttt{\#(Option A) = ℵ₀}.

\textbf{Definition} (\texttt{predMinimal}). Minimal data on \texttt{predAEC}: the new points outside \texttt{P}.

\textbf{Definition} (\texttt{ptdP}). A pointed model: \texttt{ℕ ⊕ X} with predicate \texttt{S} on \texttt{X}.

\textbf{Theorem} (\texttt{card\_ptdP}). Under the hypotheses displayed in its signature, \texttt{Model.card (ptdP κ.out S).M = κ}.

\textbf{Theorem} (\texttt{corollary\_14\_4\_unconditional\_false}). In \texttt{predAEC} two pointed models of the same size (predicate on every new point vs. empty predicate) are not isomorphic.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Audit/PredSets.lean}{AEC/Audit/PredSets.lean}}\par\smallskip

\subsection{\texorpdfstring{Product clauses of Definition 10.3 (statement audit)}{Product clauses of Definition 10.3 (statement audit)}}\label{lean:AEC.Audit.ProductAxiomsAudit}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/10-geometry.tex}, lines 99--105 --- Definition 10.3 --- passage examined}
\textbf{Definition 10.3}.\enspace For $M_0\leq_\K M$ with $\|M\|\geq\lambda_0$, let $P(M)$ be the
set of realizations of $p_0$ in $M$.  More explicitly, $a\in P(M)$
means that in a strong section $N\leq_\K M$ of size $\lambda_0$
containing $M_0\cup\{a\}$, the type $\tp(a/M_0)$ is $p_0$.
A finite ordered list of distinct points in $P(M)$ is independent if
its type over $M_0$, computed in such a section, is the product of the
corresponding copies of $p_0$.
\end{sourcequote}

\texttt{setsProduct}: on the AEC of all sets, \texttt{p₀} = "a new element", products = duplicate-free lists of new elements. It satisfies \texttt{MinimalData.ProductAxioms} (\texttt{setsProduct\_productAxioms}), so the axioms are consistent and non-vacuous. \textasteriskcentered{} \texttt{setsMinimal\_not\_productAxioms}: the counterexample to the old Proposition 10.7 (\texttt{[a, a]}) violates \texttt{ProductAxioms.nodup}.

\textbf{Definition} (\texttt{setsProduct}). Honest product copies on the AEC of all sets.

\textbf{Theorem} (\texttt{setsProduct\_productAxioms}). Under the hypotheses displayed in its signature, \texttt{setsProduct.\{u\}.ProductAxioms}.

\textbf{Definition} (\texttt{optNat}). \texttt{Option natModel}, a model of size \texttt{ℵ₀} with one new element over \texttt{M₀}.

\textbf{Definition} (\texttt{optOptNat}). \texttt{Option optNat}, one more new element.

\textbf{Theorem} (\texttt{noPairs\_not\_productAxioms}). Under the hypotheses displayed in its signature, \texttt{¬ noPairs.\{u\}.ProductAxioms}.

\textbf{Theorem} (\texttt{setsMinimal\_not\_productAxioms}). Under the hypotheses displayed in its signature, \texttt{¬ setsMinimal.\{u\}.ProductAxioms}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Audit/ProductAxiomsAudit.lean}{AEC/Audit/ProductAxiomsAudit.lean}}\par\smallskip

\subsection{\texorpdfstring{Why \texttt{general\_proposition\_7\_5} needs \texttt{IsOrdinaryScheme}}{Why general\_proposition\_7\_5 needs IsOrdinaryScheme}}\label{lean:AEC.Audit.StructuralIso75}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/05-working-schemes.tex}, lines 755--759 --- proof of Proposition 5.9 --- passage examined}
Every atomic
instance involves finitely many entries and occurs at one stage,
so the resulting bijection is a structural isomorphism.  It carries
the original list to the other list.  The working package therefore
identifies their working diagrams, as required.
\end{sourcequote}

In the single-model scheme of pure sets, keep the same objects, arrows, presentations and diagrams, but designate as structural only those bijections with a fixed point on the common carrier. This is invisible on bounded lists: a matching bijection can be changed off the lists to fix a fresh point. The resulting \texttt{WorkingScheme} is still a working package, but it is \textbf{not ordinary}: bijective arrows need not be structural.

\textbf{Theorem} (\texttt{singleEligible}). Under the hypotheses displayed in its signature, \texttt{EligibleSubclass P.eligible P.eligible}.

\textbf{Definition} (\texttt{Sets}). An auxiliary construction, as displayed in the listing.

\textbf{Definition} (\texttt{HasFix}). A construction producing a term of \texttt{Prop}.

\textbf{Theorem} (\texttt{matchWithFix}). Under the hypotheses displayed in its signature, \texttt{∃ f : SystemArrow Sets oneVertexShape X.system Y.system, (P.scheme.IsStructIso (hμ := hμ) X Y f ∧ HasFix f) ∧ ∀ i, ys i = f.mapOcc (xs i)}.

\textbf{Definition} (\texttt{fixScheme}). A construction producing a term of \texttt{WorkingScheme Sets oneVertexShape}.

\textbf{Theorem} (\texttt{fixPackage}). Under the hypotheses displayed in its signature, \texttt{IsWorkingPackage (fixScheme P)}.

\textbf{Theorem} (\texttt{existsDerangement}). Under the hypotheses displayed in its signature, \texttt{∃ e : α ≃ α, ∀ x, e x ≠ x}.

\textbf{Theorem} (\texttt{fixScheme\_not\_ordinary}). Package-legal fixed-point strengthening of \texttt{IsStructIso} is not an ordinary scheme: a fixed-point-free derangement of an infinite carrier is bijective but not structural.

\textbf{Theorem} (\texttt{fixScheme\_is\_working\_package}). Sanity: \texttt{fixScheme} remains a working package, so the obstruction is specifically ordinariness, not Def 5.2 package legality.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Audit/StructuralIso75.lean}{AEC/Audit/StructuralIso75.lean}}\par\smallskip

\subsection{\texorpdfstring{Audit: \texttt{lemma\_7\_12} (and the first clause of \texttt{theorem\_7\_13}) are vacuous as formalized}{Audit: lemma\_7\_12 (and the first clause of theorem\_7\_13) are vacuous as formalized}}\label{lean:AEC.Audit.WitnessingChainVacuous}

\begin{sourcequote}{OpenAI, \emph{Eventual categoricity} --- \texttt{sections/07-isolation.tex}, lines 636--642 --- Lemma 7.12 --- passage examined}
(2)\enspace Two lists supplied with witnessing chains have a unique whole
amalgamation type over $A$, determined by the successive marginal
types over $A$. This assertion also permits bounded, rather than
finite, individual tuples in the witnessing chains. For a list of
total length at most the level, the assertion means that one
amalgam identifies the entire lists; for a bounded total list it is
an equality of the bounded-list types already defined.
\end{sourcequote}

\texttt{WitnessingChain} does not link its marks to the given \texttt{TupleList} (nor has a first stage \texttt{A}, an order, or continuity), so the chain indexed by the empty type is an all-dominated-increment witnessing chain over every object.

\textbf{Definition} (\texttt{emptyWitnessingChain}). The empty witnessing chain.

\textbf{Theorem} (\texttt{emptyWitnessingChain\_allDominatedIncrement}). Under the hypotheses displayed in its signature, \texttt{AllDominatedIncrement (emptyWitnessingChain W hμ A)}.

\textbf{Theorem} (\texttt{lemma\_7\_12\_statement\_vacuous}). Under the hypotheses displayed in its signature, \texttt{∃ T, ∃ hT : Tail W.eligible T, ∀ μ (hμ : μ ∈ T) (A : W.Object μ (Tail.mem hT hμ)) (L : TupleList W (Tail.mem hT hμ) A), ProductIndependent L → ∃ C : WitnessingChain W …}.

\medskip\noindent\textbf{\href{https://github.com/catskillsresearch/aec/blob/f36c8aa74a18e6d5f7857cf0934491c4683a492e/AEC/Audit/WitnessingChainVacuous.lean}{AEC/Audit/WitnessingChainVacuous.lean}}\par\smallskip

\clearpage
\section*{References}\addcontentsline{toc}{section}{References}
\nocite{*}
\bibliographystyle{plainnat}
\bibliography{references}
\end{document}